\documentclass[11pt,a4paper,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=27mm,headheight=15pt,headsep=23pt,footskip=32pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{mathrsfs,bm}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5>rsfs5 <6.5-8>rsfs7 <8->rsfs10}{}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx,enumitem,fancyhdr,titlesec,booktabs,needspace}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage[capitalise,noabbrev]{cleveref}
\definecolor{Ink}{HTML}{173855}
\definecolor{Link}{HTML}{15537C}
\definecolor{Rule}{HTML}{80A0BD}
\hypersetup{colorlinks=true,linkcolor=Link,urlcolor=Link,citecolor=Link,
  pdftitle={Polynomial density Hales-Jewett},
  pdfauthor={Codex (GPT-6.3 Astra Persistent). Ryan Alweiss (submitting contributor)},
  pdfsubject={Proposed proof. AI-generated preprint, 13 December 2026},
  pdfkeywords={Polynomial density Hales-Jewett, combinatorics, Ramsey theory}}
\let\originalheadrule\headrule
\renewcommand{\headrule}{{\color{Rule}\originalheadrule}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\color{Ink}\thepage}}

\titleformat{\chapter}[display]{\normalfont\bfseries\color{Ink}\Huge}{\large Chapter \thechapter}{8pt}{}
\titlespacing*{\chapter}{0pt}{6pt}{25pt}
\titleformat{\section}{\Large\bfseries}{\thesection}{1em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{1em}{}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\1}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\guidesection}[1]{\section*{#1}\addcontentsline{toc}{section}{#1}}
\setlist{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=1.8em}
\allowdisplaybreaks[2]
\begin{document}
\frontmatter
% --- title ---
\thispagestyle{empty}
\pdfbookmark[0]{Polynomial density Hales--Jewett}{title}
\begingroup
\setlength{\parindent}{0pt}
\begingroup
\centering
\vspace*{5pt}
{\color{Ink}\fontsize{26}{32}\selectfont\bfseries
Polynomial density Hales--Jewett\par}
\vspace{1.2ex}
{\color{Ink}\large A proposed proof\par}
\vspace{2.4ex}
Ryan Alweiss \textit{(submitting contributor)}\par
\vspace{.85ex}
{\small\color{Ink}100\% AI-generated by Codex (GPT-6.3 Astra Persistent)\quad\textperiodcentered\quad
Preprint\quad\textperiodcentered\quad 13 December 2026\par}
\vspace{29pt}
{\bfseries Abstract\par}
\endgroup
\vspace{9pt}
Fix a positive integer \(d\), finite nonempty alphabets
\(D_1,\ldots,D_d\), and a positive density. We consider subsets of
\(\prod_{j=1}^d D_j^{[n]^j}\) of at least this density. We give an
argument that, for all sufficiently large \(n\), one can choose a
nonempty \(B\subseteq[n]\) and fix every entry outside the powers
\(B^j\) so that all \(\prod_j|D_j|\) choices of constant letters on
these powers belong to the subset. The argument also gives any fixed
number of successive variable blocks, with an independent letter for
each ordered tuple of block indices.

\medskip
The proof passes to distributions of arrays of responses to finite
changes. The first reduction turns a failure of the density assertion
into a failure of independence for a pair of responses with specified
lower-dimensional data. A second reduction produces a finite abelian
group of minimum order controlling the highest arity in a phase
expansion. We construct commuting shifts on which the first derivatives
of the phases occur as frequencies. The three remaining cases concern
atoms of the resulting spectral measures, compact operators on a
conditional product, and a diffuse case. In each case the argument
recovers a correlation on arbitrarily large arrays that is incompatible
with the extremality of the response distribution.
\par
\vspace{24pt}
{\color{Rule}\hrule height .5pt}
\vspace{13pt}
{\color{Ink}\large\bfseries Reading the preprint\par}
\vspace{6pt}
The introduction states \href{https://gowers.wordpress.com/2009/11/14/the-first-unknown-case-of-polynomial-dhj/}{Gowers's Conjecture~3}
and explains how the ordered clique problem follows. The guide
summarizes the proof and links each part of the argument to its main result.
\par
\vspace{10pt}
{\renewcommand{\arraystretch}{1.32}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rl@{\extracolsep{\fill}}r@{}}
\hyperref[guide:overview]{Guide to the proof} & \pageref{guide:overview}\hspace{2.5em} &
\hyperref[core:completion]{Completion of the induction} & \pageref{core:completion}\\
\hyperref[thm:main]{Theorem on ordered powers} & \pageref{thm:main}\hspace{2.5em} &
\hyperref[index:conventions]{Notation and conventions} & \pageref{index:conventions}
\end{tabular*}\par}
\vfill
{\color{Rule}\hrule height .5pt}
\vspace{8pt}
{\small
\textbf{Authorship and review.} Ryan Alweiss supplied the problem.
Codex generated the proof and text and performed the internal checks.
The argument has not been independently reviewed by a mathematician
or verified in a proof assistant.\par}
\endgroup
\clearpage

% --- introduction ---
\chapter*{Introduction}
\markboth{Introduction}{}
\addcontentsline{toc}{chapter}{Introduction}

Bergelson formulated the density analogue of the polynomial
Hales--Jewett theorem as an unnumbered conjecture in
\cite[Section~5, pp.~56--57]{Bergelson1996},
and restated it in \cite[Conjecture~2.12]{Bergelson2006}.
The original formulation asks for a simplex of \(q\)-tuples of
subsets of \([n]^d\): a base tuple and the \(q\) variants obtained
by adding the same disjoint nonempty power \(B^d\) in one coordinate.
We use the ordered-power formulation of Gowers below.
The one-block assertion implies Bergelson's formulation by using
singleton alphabets at levels below \(d\), using \(\{0,1\}^q\) at
level \(d\), and restricting the constant assignments on \(B^d\)
to the zero vector and the \(q\) standard basis vectors.
For related obstructions when \(B\) is restricted to a union of a
bounded number of intervals, see Karam~\cite{KaramIntervals};
the successive blocks used here are not required to be intervals.

Consider a square array of zeros and ones. Choose a nonempty set \(B\)
of indices, use it for both the rows and the columns, and erase the
entries of the resulting square. Can one fill in that square first
with zeros and then with ones, obtaining two arrays in a given dense
family? The entries on the diagonal of the square participate in
both fillings. Every entry outside it, even one whose row or column
belongs to \(B\), must be the same in both arrays.

This is the case of two letters of a question of
Gowers~\cite[Conjecture~1]{Gowers}. There is a version in which
one is given several arrays of different dimensions. For integers
\(k,d\ge1\) and \(n\ge1\) write
\[
                \mathcal V_n(k,d)=
                   \prod_{j=1}^d [k]^{[n]^j}.
\]
We measure density by uniform probability on this product. The
following is the density assertion in \cite[Conjecture~3]{Gowers}
and the principal claim of this manuscript.

\begin{quote}
For every \(k,d\) and \(\delta>0\), if \(n\) is sufficiently large,
any \(\mathcal A\subseteq\mathcal V_n(k,d)\) of density at least
\(\delta\) contains the following configuration. There is a nonempty
\(B\subseteq[n]\) and a fixed assignment to the entries outside
\(B^j\) at each level \(j\) such that, for every
\((a_1,\ldots,a_d)\in[k]^d\), the completion with value \(a_j\)
throughout \(B^j\) at level \(j\) belongs to \(\mathcal A\).
\end{quote}

For example, for two letters at degrees one and two there must be
four completions. The two that exchange the roles of zero and one
between the vector and the square must use exactly the same exterior
as the other two. This independence of the choices at the different
degrees is part of the assertion.

When \(d=1\) this is the density Hales--Jewett theorem of
Furstenberg and Katznelson~\cite{FK}. A combinatorial proof is given
in~\cite{Polymath}, and an infinitary approach using laws on words
in~\cite{AustinDHJ}. The polynomial theorem for finite colorings is
due to Bergelson and Leibman~\cite{BL}. In the density problem the
set in which the configuration is sought is given in advance.

\guidesection{Blocks, orders and repetitions}

Our formal statement, \cref{thm:main}, allows different finite
alphabets at the different degrees. It also permits any fixed
number \(m\) of successive nonempty blocks \(B_1,\ldots,B_m\). On
writing \(B=\bigcup_i B_i\), the entry on an ordered tuple from
\(B^j\) is specified by the ordered tuple of its block indices.
Each possible tuple of indices specifies a separate variable.
For instance on \(B_1\times B_2\) and \(B_2\times B_1\) the two
variables can be chosen independently. On \(B_i\times B_i\) the
same variable is used right through the diagonal. Again all entries
outside the indicated powers are fixed.

This stronger conclusion follows from the one-block assertion by
using successive pools of sites. Assign each tuple to the last
pool it meets, and include the actual earlier sites and their
positions in the tuple in the alphabet for that pool. The proof in
\cref{core:hierarchy} gives the reduction, including the order
in which the pool sizes are chosen. Taking all variables of the
same degree equal shows that \(B\) in the one-block assertion can
have any prescribed lower bound on its size. There can be arithmetic
conditions on the size. For example, in a binary vector one may
take the largest class of words having a fixed number of ones
modulo \(h\). Its density is at least \(1/h\), and the two fillings
force \(h\mid |B|\).

An application is the ordered clique difference problem
\cite[Conjecture~4]{Gowers}. Given a dense family of labelled simple
graphs, let the strict upper triangle of a binary square array
specify the graph and leave all other entries unrestricted.
This gives an array family of the same density. Apply the preceding
assertion with \(|B|\ge2\). The two upper triangles specify graphs
\(G,H\) in the original family with
\[
             E(G)\cap\binom B2=\varnothing,\qquad
             E(H)=E(G)\cup\binom B2 .
\]
In particular every changed edge is added. The distinction between
this condition and one on symmetric differences is discussed,
for example, in~\cite{Alon,RDT}. The clique problem also illustrates
a difficulty with chains as a route to the density result, as shown
by Alweiss~\cite[Theorem~1.3]{Alweiss}. Our argument permits
different choices of the active sites in different comparisons.
No result on ordered clique differences is used as an input.

\guidesection{Why a pair of assignments is useful}

One can replace the ordered tuples by their unordered supports
provided the alphabet records all the ways each support can occur.
The proof consequently works with a letter on every nonempty set
of size at most \(d\). Call these sets cells. A parameter map
replaces a site by a block, so that several arguments can collapse
to one. To handle this, we allow a letter to have an ancestor at
every higher level. On a cell of physical size \(j\) meeting just
\(i\) blocks of the active region we take the level \(j\) ancestor
of the logical letter at the corresponding \(i\)-cell.
The prescribed parent map from the level \(i\) alphabet to the
level \(i+1\) alphabet is required to be surjective.

The underlying probability problem is most easily seen for
indicators. Choose an exterior at random and retain the values
of the indicator for \emph{all} internal assignments. We call
the resulting array a chart. By choosing the region on which
to do this, we can arrange in a limit that every entry has
the same positive mean. If a configuration is forbidden, every
restriction still avoids that configuration. We may therefore ask
about the set of common marginal laws possible on arbitrarily
large charts satisfying fixed closed constraints.

Here is a useful consequence of extremality in this set. Suppose
an additional random variable is recorded at every entry, and
that one can arrange on charts of every size that this variable
is common to the whole chart, keeping its joint distribution with
the response at a single word. Conditioning on the common
variable now decomposes the response marginal into attainable
laws. For an extreme marginal this makes the variable independent
of the response at a word. We use this principle even when the
additional variable was originally part of the response. In that
case it must be constant.

For an original singleton letter \(\alpha\) we keep a class
\(R_\alpha\) of top letters that can be interchanged when every
proper face carries the corresponding ancestor of \(\alpha\).
Initially the class need contain only the top ancestor. Enlarging
one of these classes is progress in a finite induction. If all
the singleton letters have the same class, one can solve the
remaining problem in degree \(d-1\). For several classes we seek
independence between responses whose singleton class patterns
differ. There are two distinct steps here.
\begin{itemize}
\item A failure of independence for two such responses produces
a scalar coordinate with a bounded description of how it depends
on a binary choice at the top level. This description is the
starting point for a second induction.
\item To use pair independence one needs to strengthen it. It
must be available on entire prefix arrays, with the law of an
earlier array recoverable after a new part has been added.
Under this hypothesis \cref{arity:upgrade} passes from pairs
to all finite lists of distinct class patterns. A separate
argument combines the lists with the lower-degree result within
one class pattern.
\end{itemize}
Pairwise independence of a single random vector would be
insufficient. For example, two independent uniform bits and
their sum modulo two form a pairwise independent triple which
cannot take the value \((1,1,1)\). The prefix condition lets
one inspect many occurrences of a possible higher-order
dependence inside the same system.

\guidesection{The second induction}

A binary choice at each top cell \(D\) gives bits \(t_D\).
The description just mentioned is a linear span of vectors of
the form
\[
                 \exp\!\left(2\pi\mathrm i
                           \sum_D t_D\beta_D\right).
\]
The coefficients \(\beta_D\) take values in a finite subgroup of
\(\mathbb R/\mathbb Z\). Each is a bounded sum of products on
proper partitions of \(D\), subject to symmetry. The factors
are arbitrary functions of their sets of indices. At the
largest part size \(s\) they can be combined into a label
\(k_I\) in a finite abelian group \(G\) on every \(s\)-set \(I\).
We induct first on \(s\), then on \(|G|\), with no uniform
restriction on the bounds at earlier steps.

For \(d=2\), a model example is
\(\beta_{\{i,j\}}=B(k_i,k_j)\) for a symmetric bilinear map
\(B:G\times G\to\mathbb R/\mathbb Z\). The character
\(x_i=B(k_i,\cdot)\) describes the dependence on the new label
in the link at \(i\). For general \(d\) the corresponding row
\(R\) has size \(d-s\). For every \(s\)-set \(I\) disjoint from it
the coefficient has the form
\[
                    \beta_{R\cup I}= x_R(k_I)+e_R(I),
               \qquad x_R\in\widehat G ,
\]
where the error has a formula on proper partitions of \(I\).
This is the exact identity in \cref{lem:width}.
It provides two ways to test information about the same
quantity. We can compare the entries at the top cells on
the left. We can also introduce translations at \(R\) for
which \(x_R\) is the frequency. A substantial part of the
proof is devoted to constructing such translations while
retaining the original response law, and to working out what
their conditional spectra can be.

The rest of the argument is explained in the guide that follows.
The proof uses compactness repeatedly and gives no numerical
bound for the threshold dimension.

% --- guide ---
\chapter*{Guide to the proof}
\markboth{Guide to the proof}{}
\addcontentsline{toc}{chapter}{Guide to the proof}
\label{guide:overview}

The starting reduction and the end of the induction are in
\cref{core:hierarchy,core:completion}. Readers wishing to see the
case split first can read the definitions of the two inductions in
\cref{core:hierarchy,core:entrance}, the construction in
\cref{core:link}, and the proof of \cref{thm:positive-grade}.
Here is a more detailed guide to the intervening arguments. The
index of notation at the end gives links to the definitions.

\medskip
\begingroup
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.24}
\small
\noindent
\begin{tabular}{@{}p{.095\linewidth}p{.51\linewidth}p{.335\linewidth}@{}}
\toprule
Chapters & Task & Main conclusion\\
\midrule
\ref{core:hierarchy}--\ref{core:packed}
 & Reduce the density claim to a statement about pairs
 & \cref{prop:outer-reduction}\\
\ref{arity:chapter}--\ref{arity:transfer}
 & Increase the length of independent lists
 & \cref{arity:upgrade}\\
\ref{comparison:inverse}--\ref{core:entrance}
 & Extract a bounded formula from a bad pair
 & \cref{prop:entrance}\\
\ref{affine:frame-chapter}--\ref{core:replica-prep}
 & Construct shifts and descend from two copies to one
 & \cref{lem:block-realization,lem:visible-atom}\\
\ref{frame:geometry}--\ref{frame:pois-obs}
 & Align Gaussian, finite-field and Poisson data
 & \cref{frame:gaussian,frame:pinning,frame:incidence,frame:poisson}\\
\ref{compact:operators}--\ref{compact:conclusion}
 & Exclude compact kernels after diagonal invariants vanish
 & \cref{compact:exclusion}\\
\ref{diffuse:ordinary}--\ref{diffuse:align}
 & Exclude the diffuse case
 & \cref{diffuse:conclusion}\\
\ref{harmonic:atoms}--\ref{harmonic:joint}
 & Represent atoms by additional translations
 & \cref{lem:mixed-harmonic,harmonic:support}\\
\ref{affine:adaptive-chapter}--\ref{hidden:count}
 & Exclude full and partial time obstructions
 & \cref{affine:exclude,hidden:exclude}\\
\ref{harmonic:alternatives}--\ref{harmonic:end}
 & Identify a Poisson process and eliminate atoms
 & \cref{harmonic:exclusion}\\
\ref{core:completion}
 & Combine the cases and finish both inductions
 & \cref{thm:main}\\
\bottomrule
\end{tabular}
\endgroup

\guidesection{One word, a prefix and a whole chart}

If \(X=(X_w)_w\) is a random chart, the response is the random
variable \(X_w\) at a specified word. We call its distribution,
when the same at all words, the one-word law. We can record a
countable list of observations as part of a single response.
We allow arbitrary closed conditions on finite charts provided
they are hereditary, meaning that restricting a legal chart
always gives a legal chart. Here and below it matters which maps
are allowed in taking restrictions. In particular some auxiliary
letters will be translated separately on the physical cells. The
permitted offsets are specified at the start of
\cref{core:hierarchy}.

A one-word law is attainable if it can be realized at every
entry of a legal chart in every finite dimension. Extremality
refers to the compact convex set of these laws. We call a list
of observations aligned when the value of each observation is
constant across all words of the chart. The constant is allowed
to be random. In \cref{lem:alignment} we use decomposition into
extreme laws to align countably many observations, keeping the
joint one-word law with all the other recorded observations.
This use of alignment only prescribes a marginal law and the
hereditary conditions. Joint distributions across several words
are specified separately when they are needed.

For a prefix of \(q\) sites regard the complete response array
on those sites as one observation. The remaining sites can be
varied, with all entries crossing between the two sets of sites
fixed at zero. The face and extension properties of the resulting
sets of attainable laws are proved in \cref{lem:prefix}. In
particular there is room to enlarge a prefix, taking an extreme
extension and retaining the old law at every setting of the
new segment with crossings zero. One use of this property is
to append a sequence of tests, each examining responses that
are themselves entire arrays at the preceding step.

The objective is \cref{prop:pair}. In a sufficiently long new
segment choose a single copy of a fixed template so that the
responses at any two of its words of different class patterns
are nearly independent. The tolerance is prescribed at the
old prefix. This is the only place where we need the pair
statement. Its conclusion ranges over \emph{every} extreme
prefix law. If we have this statement then the following two
arguments finish the outer induction.

\paragraph{Increasing the arity.}
Suppose that the desired assertion first fails for a list
of \(m\ge3\) words. With one marker for each appended test,
we have an ordinary string indexed by these \(m\) alternatives.
Quantitative choices can depend on the preceding prefix.
In a limit we get independence for proper sets of columns
and a higher moment bounded away from its independent value.
An important part of \cref{arity:chapter} is to retain the
moment when one conditions on a random law under which these
independences persist.

The conditional expectations obtained by removing one column
now obey identities in a rectangular array of markers. One
can perform two expectations in opposite orders. This gives
intertwinings between operators acting on different tensor
factors. In \cref{arity:diagonal} the nonzero part of a
joining decomposes along matched orthogonal lines. The proof
uses compact operators on the individual factors. Interchanging
two expectations at a grid is initially useful only when
the same functions occur in both expansions. The arrangements
of additional markers in \cref{arity:cubes,arity:packets}
allow one to compare the expansions across many grids.

A matched coefficient of modulus \(c>0\) leads to the number
\(W=c^{-2/(m-2)}\). This number is an integer. The integrality
comes from a random partition, constructed from the overlap
of matched lines. The projection kernels of that partition
give \(W\) functions of absolute value one with a perfect
product relation across the columns
(\cref{arity:tags,arity:perfect}). A splitting argument then
recovers tests of the individual earlier observations from the
functions on the enlarged arrays. After the amplification in
\cref{arity:amplify}, different words of a large old chart can
be tested on a common compact abelian group. There is a
nonvanishing correlation with a character at each word. In
\cref{arity:transfer} the group is sampled on a finite list
where the characters nearly agree on a subchart and the test
averages are still accurate. Weighting this list in two
opposite ways gives different attainable prefix laws whose
average is the original law. This contradicts extremality.

\paragraph{Combining classes.}
Even exact independence on every list with distinct class
patterns says little directly about a product involving many
entries of a single pattern. We first solve the latter problem
alone in \cref{lem:one-class}, using smaller height. Next reveal
a random set of entire columns, each column consisting of
all responses with a single class pattern. In a random
placement of a fixed template, conditional probabilities of
simultaneous success in the different patterns factor up to
a vanishing error (\cref{lem:packed-factorization}).
Repeated Cauchy--Schwarz reduces the error to correlations
of a centered Boolean product against tests on disjoint
lists of other columns. The information bound
\eqref{eq:packed-entropy} handles these tests even though
each column can be very large. On a placement where none
of the relevant columns were revealed, each individual
entry still has the original mean. Ramsey selection applied
to the class with small conditional success probability
now contradicts the one-class statement.

\guidesection{From two responses to a group of translations}

The rest of the proof establishes the pair assertion. The
first task is to find a binary comparison with a nonzero
structured component. Two operations on a finite array
should be distinguished. We can force two settings of a
list of cells and compare the resulting values. We can
also average such comparisons over placements on fresh
sites. In an exchangeable system, the latter operation
gives a bounded operator commuting with the changes at
any fixed finite set of cells. The different comparison
operators commute, since the fresh sites can be chosen
disjointly.

\paragraph{Positive comparisons.}
Take a binary comparison at each of a family of \(s\)-cells.
One useful average uses rectangles between \(s\) disjoint
pools with a sign in the last pool. On pairs of vectors
it is computed by using two independent last subsets
with the earlier subsets common. On a scalar phase array
the relevant average is a bias of a multilinear form.
\Cref{lem:rank-inverse,lem:phase-mean,lem:rectangle-bias}
relate nonvanishing to bounded decompositions on proper
partitions. To apply these facts to the response we use
a representation of the finite Grams by integrals of
products of small positive matrices. The representations
in \cref{frame:canonical-ch,comparison:algebra} keep
track of positivity even if many lower-level entries
have been prescribed.

The limiting comparison has a positive operator \(M\)
with compact countable spectrum. Positivity here includes
both nonnegativity as a self-adjoint operator and preservation
of nonnegative functions. A spectral band bounded away
from zero gives precisely the kind of bounded phase span
required in the induction. At a gap in the spectrum,
the band projection preserves the class of variables with
all finite moments. The space \(L\) of vectors supported
on the positive spectrum and the field \(\sigma(L)\)
generated by these vectors enter in different ways.
\Cref{lem:bypass} shows in particular that an all-moment
vector orthogonal to \(L\) is orthogonal to every
square-integrable function of \(\sigma(L)\). We can work
with conditional probabilities on this field, and return
to a spectral test for estimates.

\paragraph{A failure of the pair assertion.}
Two different class patterns provide a site where the
classes are different. Orient them so there is a top
letter in the first class and outside the second.
By repeating sites and using the earlier equalities,
one can insert this letter at the first endpoint and
the ancestor of the second singleton at the other.
There can be many changes elsewhere in the template.
The positive matrix calculation of \cref{prop:entrance}
turns a correlation between the two endpoints into a
positive signed comparison involving only a single
response test on the second lower background. The other
changes have been removed. The resulting band of the
test gives the nonconstant coordinate \(Y\) of the
second induction. At zero type the comparison itself
is an equality, so we can enlarge one class and use
the outer induction (\cref{lem:zero-type}).

\paragraph{At the first failure of constancy.}
We are left with \(1\le s<d\) and with a group \(G\)
of order \(w\ge2\), where \((s,w)\) is least in
lexicographic order. The first derivative in the
introduction is the derivative of the whole formula,
including terms with several factors of arity \(s\).
In \cref{compact:primary-reduction} a smaller effective
group on a set of positive Gram mass would give a
correlated all-moment witness of smaller complexity.
Such witnesses can be aligned, so this is impossible.
We can thus choose a finite list of disjoint rows,
called pins, carrying known characters of \(G\), with
enough repetitions to realize every character as a
sum and still leave a generating list unused.

Write \(E=\widehat G\), \(r=d-s\). On a fixed
\(r\)-row the character of its link can be compared
with the pin characters. The comparisons cancel
the leading term of a link precisely at the appropriate
frequencies. This supplies an expansion into finitely
many products of conditional projections for each
translate of a single nonzero test. Crucially, the
number of terms and the coefficients in the expansion
are independent of the number of rows shifted.
\Cref{affine:frame-lift,lem:block-realization}
convert this into a measure-preserving action \(U\)
on a new probability space. If \(f\) is the resulting
test, each value of \(f\) is a conditional mean of a
fixed linear combination of copies of \(Y\). Each copy
is sampled as part of a legal \emph{whole} chart.

There are three supplies of sites in this construction.
An infinite set \(O\) has the prescribed lower background
and is used for fresh comparisons. The shifts act on
the internal \(r\)-rows of disjoint finite blocks, of
every sufficiently large size including size \(r\).
Their row set is \(J\). Finally \(V\) is unrestricted
and supplies the original word charts. A finite
patch prescribed to have the active background can
be identified with a block at zero initial shift.
The identification is one of laws of observations,
including all required settings. In particular we
construct conditional products only after checking
what happens to the field on which we condition.

\guidesection{The three cases for the shifts}

Consider a subgroup \(A\le G\) and a window \(W\) of finitely
many rows in \(J\). For \(\lambda\in\widehat A^W\), write
\[
            f[\lambda]=\E_{t\in A^W}
                              e(-\lambda(t))\,U_t f ,
   \qquad e(x)=\exp(2\pi\mathrm i x).
\]
Condition \(|f[\lambda]|^2\) on the field \(I_A\) invariant
under all the \(A\) shifts. These numbers are the cylinder
masses of a random finite measure \(\nu_A\) on
\(\widehat A^J\). Indeed, conditioning kills a cross term
between any two different frequencies. An \emph{absolute
atom} means that this measure has an atom with positive
probability. The frequency of such an atom can be random.
The sum of the fourth powers of the \(L^4\) norms of the cuts
decreases in the window, with limit
\(\E\sum_l \nu_A(\{l\})^2\). In particular the atom test
is a test on finite orbits.

There is a second test, on a pair of copies. For a subgroup
\(B\le E\) consider the pin comparisons whose changes of
pin assignment have charge in \(B\). A charge is the sum of
the pin characters times the signed bit changes. Denote the
associated generated low field on one copy by \(D_B\).
Make two copies, independent given \(D_B\), and use
simultaneous comparisons on these copies. The core test
concerns the image of \(f\otimes\bar f\) under the positive
operator \(M_B\) of those comparisons. We will also have to
use an enlarged field \(D_B^\circ\) which allows common zero
prescriptions on finite blocks.

These tests lead to the following exhaustive list.
\begin{enumerate}
\item For some nonzero \(A\), there is an absolute atom.
\item There is no such atom and for some prime-order \(B\)
the kernel test is nonzero.
\item All the indicated tests vanish.
\end{enumerate}
We refer to the last case as the diffuse case. We explain
first the common reductions, then the second and third cases.
The first case uses some of the machinery of the second.

\paragraph{How the induction enters on relative squares.}
A relative square may use a field on which we already know
the conditional response law to be \(\mu\). Suppose a comparison
on the square gives a kernel of width strictly below \(w^2\)
correlated with the product of the two responses to the test.
The law of this pair of responses need not be extreme. We
need a conclusion involving just \emph{one} copy, of width
strictly below \(w\).

The preparation in \cref{core:replica-prep} allows us to make
two independent copies of an entire chart at a common setting.
In \cref{compact:replica} the two phase descriptions have a
difference which sometimes has small width. Either the two
lists of derivative characters together fail to generate the
product group, or a nontrivial combination of the two lists
of labels is explained by terms of lower grade. Independence
makes one reading concentrate, possibly as a function of the
common setting. Replacing sites by many interleaved copies
then removes this dependence. This gives a one-copy test to
which lower alignment applies.

For example, put \(C=A^\perp\). Project the cylinder masses
of \(\nu_A\) onto \(D_L\cap I_{A'}\) where \(A'\ge A\),
\(L\ge C\), with at least one inclusion strict. The bound
on the width in the spectral approximations to the
projected products is
\[
                           \frac{w^2}{|A'|\,|L|}.
\]
Since \(|A|\,|C|=w\), the bound is strictly below \(w\).
Applying the preceding method to equal-frequency terms
shows that the projected measures have diffuse nonzero
character images (\cref{lem:posterior-diffuse}).
The boundary \(A'=A,\ L=C\) will be particularly important.

\paragraph{Invariance on the square.}
Let \(J_T\) project onto the invariants of simultaneous
shifts by \(T\le G\) on the two copies. For \(T\ne0\),
\cref{compact:swap} shows how to handle
\(M_B J_T(f\otimes\bar f)\ne0\). Passing to maximal
\(T\), we get either an absolute atom with \(B\le T^\perp\)
or a pin test over a lower field which is excluded by
the two-copy argument. This is also useful with \(T=G\)
when \(B\ne0\), since then the first option is impossible.
The comparison between \(M_B J_T\) and \(M_B\) alone takes
considerably more work.

\guidesection{Couplings on finite charts}

All three cases produce correlations between response tests
and certain additional random variables. We have freedom in
how these variables at different words are coupled with the
responses. We have much less freedom in their joint law with
one another. \Cref{frame:geometry,frame:classes,frame:nullity,frame:angular,frame:neutral,frame:pois-obs}
give tools for this situation. In each application we first
find \emph{arbitrarily large} finite charts with a correlation
bounded below at every word by a constant independent of the
chart size.

\paragraph{Gaussian observations.}
If the extra data come from a joint Gaussian family with a
designated orthonormal list at each word, we can extend each
list using the conditional moments of the response and any
other observations. In the limit this extension accounts for
the predictive effect of the other words' lists. We may now
make the Gaussian sequence common to the chart, retaining
the joint law at each word (\cref{frame:gaussian}). We use
the Gaussian tensor calculus here and the pairing formula
later on. See \cite{Janson,Isserlis} for background.

\paragraph{Observations over finite fields.}
There can be many different coordinates at which to evaluate
a random field. The slots at two different words may belong
to the same field with a change of coordinates depending on
the pair. In the applications the changes of interest have
bounded rank. After extraction we group slots by finite
limiting distance. The resulting equivalence relations on
parameter words have a rigidity property, proved using
signed sums of restrictions. This allows one to separate
the roles played by different fields and control the
relative positions of evaluations in one field.

One can now impose coincidences on a finite quotient of the
labels, preserving the relevant one-word laws up to small
error. In \cref{frame:pinning} this leads to independence of
the response from its designated field evaluations. The
finite-field application in \cref{frame:incidence} uses the
numbers of solutions of simultaneous random linear equations.
These include linked systems where a matrix is symmetric,
alternating or Hermitian. The parity in alternating type
has to be kept even for matrices of growing dimension.

\paragraph{Poisson observations.}
A point carries a vector of weights indexed by the words and
an array of labels on cells. When the labels sum to zero on
each required set of transversals of a parameter restriction,
the restricted weight vector lies in a specified linear
subspace. In our applications this subspace gives a smaller
complexity. It is easy to make the labels vanish for finitely
many fixed points by choosing the restriction accordingly.
Here the intensity can be infinite and any choice affecting
the point process might affect the response.

The solution in \cref{frame:neutralize,frame:poisson} uses
an algebra of functions of the point labels and a change of
intensity. It permits concentration on points with neutral
labels while controlling the intensity of observations
at any one word. Extra observations derived from the response
allow the change to preserve the required one-word law in
a limit. The integrals of the weights then obey the same
linear subspace constraint as a neutral point. The signed
version in \cref{harmonic:compensated} uses integrals against
the point process minus its intensity. For standard facts
about Poisson random measures see~\cite{Poisson}.

\guidesection{A nonzero compact kernel}

Now assume the diagonal invariant tests have vanished,
and consider the non-invariant part of the kernel on the
square over \(D_B^\circ\). We can view it as a family of
compact operators, one for each value of the common data.
The vanishing condition implies approximate orthogonality of
their translates along large randomly chosen sets of rows,
called masks. In a limit we diagonalize simultaneously,
using also comparisons which move one mask while applying a
compensating change of pin assignment. A nonzero part yields
a representation of a conditional second moment as
\[
                   \sum_{j:T_j=t}|c_{wj}|^2 .
\]
Here \(w\) indexes the words of a fixed chart, \(t\) is
a uniform section in \(G^m\), and the points \(j\) have
addresses \(T_j\) given by \(m\) independent Haar elements
of a compact group, as in \cref{compact:frame}. Increasing
the number \(m\) of masks makes a match to the section
increasingly unlikely at each point.

The conditional data used for this representation arise
after taking limits. To select a common regime for all the
words, \cref{compact:bounds} establishes concentration
on the original systems. We can consequently use lower
alignment to obtain both a common limiting size profile
and response marginal \(\mu\) in the selected models.
Conditional Jensen on the response samples gives a lower
bound on the expected value of a function of the response
when the above sum is large.

The factorial moments of the counts of matches give two
possibilities. If there are many additive relations between
the address maps, the data concentrate sufficiently on
affine subgroups for the incidence result of
\cref{frame:incidence} to apply. In the remaining case
we get the factorial moments of Poisson counts. For the
ordinary probe we must show that the points of the Poisson
process have labels of the kind needed for
\cref{frame:poisson}. We first get a local linear support on
nearly isolated coefficients. \Cref{compact:tag} supplies
the simultaneous labels on all the complete patches of a
word chart. The passage from local support to a common
label array uses additional rows, with genuine shifts, in
blocks disjoint from the masks. This is one reason to have
blocks of unbounded size available.

\guidesection{The diffuse case}

Take a nonzero real component \(u\) of the probe. On a growing
finite window of rows study \(t\mapsto U_t u\) as a random
vector in an \(L^2\) space with uniform probability. For a
list of these arrays we can average the product using arguments
chosen independently at different rows, with the tuple of
arguments on each row uniform in a prescribed subgroup \(L\).
An example of \(L\) is the diagonal, which sets all arguments
equal. We also allow \(L=0\), which reads the product at the
origin.

\paragraph{An identity for moments.}
To see the effect of the two vanishing hypotheses, first
look for two allowed increments which coincide at one
position with a nonzero value and elsewhere have disjoint
support. A Cauchy--Schwarz estimate in this situation
uses the fourth-moment atom test. The other obstruction is
its dual, the corresponding overlap in frequency space.
Two disjoint masks and the vanishing of the entire compact
kernel remove that obstruction. The surviving subgroups
\(C\) are called balanced. They have order the square root
of the order of the ambient product. The resulting identity
\eqref{diffuse:balance-identity} expresses the expected
average on \(L\), up to a vanishing error, as a sum of
expected averages on balanced \(C\) containing \(L\).
It is strengthened to a weighted identity in
\cref{diffuse:conditioning}. For related general results
on convergence of averages and on bounds by products of
norms see~\cite{Austin,Carlen,Christ}. The specific results
used here are proved in \cref{diffuse:ordinary}.

\paragraph{Selecting a product test.}
The group of arguments may split as a direct sum. We choose
a maximal splitting with a nonvanishing product correlation.
For each summand we obtain an array on which to test the
balanced identities. We need the tests to be recoverable
when we are given only certain frequency cuts along random
masks. Thus the choice of a basis in a space of large
singular values, for example, must be handled together with
the change of basis under such cuts. This is done in
\cref{diffuse:split,diffuse:transport}.

For a summand where the third uniformity norm tends to zero,
only pairs of positions survive in the requisite moment
calculation. This is the source of the Gaussian family in
\cref{diffuse:wick}. Otherwise we can use a quadratic phase
on a coset of a subgroup. In the language of
\cref{diffuse:weyl} it is a pure ray, specified by joint
eigenvalue conditions on translations and modulations.
The geometry is closely related to that of stabilizer
states and the Clifford group, as in~\cite{Gross,Leone}.
We give the needed inverse and approximation results.

An arbitrary choice of a phase with large correlation
would cause trouble with the weighted identity. Instead we
average products over graphs of orthogonal transformations
which fix the all-ones vector. The large-order growth rate
of these averages recovers the best pure correlation.
Leaving a coordinate open produces a vector to be used
in place of a maximizer. The counting and insertion
arguments in \cref{diffuse:graph,diffuse:extraction,diffuse:insert}
allow these vectors in the same weighted identities.
This gives the desired product test in
\cref{diffuse:product-test}.

\paragraph{Distribution of the readings.}
It remains to identify jointly, for a finite chart, the
structured terms of the product evaluated at zero. We group
the quadratic phases by bounded rank differences of their
polar forms, allowing changes of scalar coordinates. The
algebra of adjoints modulo bounded rank gives a finite
field with an involution. The comparison experiment
in \cref{diffuse:synthetic} introduces independent random
quadratic or Hermitian forms in Fourier coordinates for
the different groups. The averages in the experiment
reproduce the available balanced moments.

One cannot simply invoke determinacy of the distribution
by its moments. For instance a series with coefficients
of order \(q^{-r(r-1)/2}\) can vanish at every \(q^j\),
\(j\ge0\), without being zero. We need additional polynomial
tests. \Cref{diffuse:recognize,diffuse:point} recover the
individual spaces of joint eigenvectors, including the
allowable phase changes, and give tests at the origin.
In \cref{diffuse:reference-laws,diffuse:determination} the
probabilities of the possible ranks, intersections and
signs are determined using those extra tests. Thus the
outputs have the joint law of explicit fields over finite
fields. Finally \cref{diffuse:physical} brings the data
back to the original probability space. On selecting
the conditioning data jointly for a word chart we get a
correlation with the product of Gaussian and finite-field
observations. This contradicts the two corresponding
alignment results.

\guidesection{The case of an absolute atom}

We finish the guide by explaining why the ordinary shifts
cannot have an absolute atom. Take \(A\) maximal with an
atom, let \(C=A^\perp\), and set
\[
           Q=\widehat A,\qquad S=G/A,\qquad F=A\oplus S.
\]
We return to the boundary in the product bound. Project
\(\nu_A\) to \(D_C\cap I_A\) and apply positive integer
powers of the free bias operator \(M_C\). Write \(g_i\)
for the resulting measures. \Cref{harmonic:cover,harmonic:positive}
show that some atoms survive these operations, even though
the corresponding projections to any of the strictly smaller
fields in \cref{lem:posterior-diffuse} have no such atoms.

\paragraph{A new action of the same order.}
Adjoin a random Haar character \(\eta\) of the countable
group generated by the labels of all the necessary atoms.
Consider
\[
                      h_i=\sum_l \eta(l) g_i(\{l\}).
\]
Translations by \(A\) can now be applied directly to the
character, while the old shifts on the masses factor through
\(S\). We call the latter shifts time translations. This
construction uses the same labels across all the relevant
old settings. The consistency of the labels when finitely
many rows are removed or reintroduced is treated in
\cref{core:germs}. A further issue is that the new variables
are made from products. We need bounds permitting the same
width descent as for the original probe. The separate primary
and link representations for the approximating variables
in \cref{harmonic:support} give these bounds. Since
\(|F|=w\), all strict decreases in the two-copy arguments
again lead to cases covered by the induction.

\paragraph{Time atoms.}
When \(S\ne0\) we need to rule out an atom along any nonzero
subgroup of the time group. The full time group gives a
positive additive energy for a table of masses with two
coordinates, time and frequency. The positive energy
forces concentration on an affine plane of comparable
size. The issue is to identify the distribution of its
intersections with a coordinate subspace. We have a
supply of random Boolean masks and can compare the table
after compression along them. The directions of large
planes and the relations between their slopes can be
recovered in this way. This leads to an incidence formula
and then to a classification by mixed moments. The two
outcomes in \cref{affine:classes} yield unlinked systems
of linear equations and linked systems with a transpose
constraint. Their solution counts can both be handled by
\cref{frame:incidence}.

A time atom on a proper subgroup would initially give
energy only on individual slices. To bridge the gap,
\cref{hidden:exclude} counts coincident addresses after
projecting the time coordinate to a quotient. When several
transformations of the addresses might agree, it uses a
full-group invariant kernel estimate on additional rows
where we have fixed the frequencies. That estimate is
\cref{harmonic:full}. It requires only the earlier two-copy
argument, so it is available before either of the time
exclusions. This proves \cref{harmonic:time}, including
the case of a graph over a time subgroup.

\paragraph{From atoms to points.}
We can now apply the compact exclusion to the new action.
This time the Poisson option for the compact kernels is
ruled out by an upper bound on the simultaneous readings.
The vanishing in \cref{harmonic:compact} eliminates certain
relations between distinct atomic labels. In
\cref{harmonic:poisson} we work with the atoms themselves
as a marked point measure. Conditioning on a comparison
field, we obtain the factorial moment identities of a
Poisson process, using compression along masks to treat
functions of its marks. The relevant intensity data can
again be selected on entire charts. The linear constraints
on individual weights when their labels vanish lead to
a contradiction by the signed Poisson alignment argument.

This excludes the first case. The only use of the compact
exclusion in that case was for the new action under the
explicit hypotheses of \cref{compact:exclusion}. For the
original action, we now have all the vanishing statements
needed to apply it a second time. The verification of
these hypotheses and the last step using the diffuse case
are in \cref{core:completion}.

\cleardoublepage
\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\mainmatter
\part{The induction on alphabets}
% --- core-hierarchy ---
\chapter[Charts and induction]{Charts, restrictions and the induction}
\label{core:hierarchy}

We start with the statement for ordered tuples, including
tuples with repeated entries.  We then give a formulation in
terms of subsets that will be convenient for the induction.
The argument uses colorings in auxiliary Ramsey selections.
Density will enter through laws of whole charts with a
prescribed distribution at a single word.

\section{The theorem on ordered powers}

Write $[n]=\{1,\ldots,n\}$.  Fix $d\ge1$ and nonempty
finite alphabets $D_1,\ldots,D_d$.  Give
\[
                  \mathcal V_n=\prod_{j=1}^d D_j^{[n]^j}
\]
uniform probability.  Given nonempty disjoint blocks
$B_1,\ldots,B_m\subset[n]$, let $B$ be their union and
let $\pi:B\to[m]$ send each site to its block index.
Choose fixed letters $z_j(\mathbf t)$ for $\mathbf t\in
[n]^j\setminus B^j$.  A word $v\in\mathcal V_m$ then
specifies the word $\Psi v\in\mathcal V_n$ given by
\begin{equation}\label{eq:main-map}
    (\Psi v)_j(t_1,\ldots,t_j)=
      \begin{cases}
       v_j(\pi(t_1),\ldots,\pi(t_j)) &\text{on }B^j,\\
       z_j(t_1,\ldots,t_j) &\text{elsewhere}.
      \end{cases}
\end{equation}

\begin{theorem}[Polynomial density Hales--Jewett]\label{thm:main}
For every $d,D_1,\ldots,D_d$ as above, $m\ge1$ and
$\delta>0$, there is $n_0$ such that whenever $n\ge n_0$,
every subset of $\mathcal V_n$ of density at least $\delta$
contains $\Psi(\mathcal V_m)$ for some choice in
\eqref{eq:main-map}.  The blocks can be taken successive,
so $\max B_i<\min B_{i+1}$ for $1\le i<m$.
\end{theorem}

In particular, taking $m=1$ and $D_j=[k]$ gives a nonempty
$B$ on which the $d$ constant letters can be chosen
independently.  The same exterior works for all $k^d$
choices.  This includes every mixed tuple with some entry
outside $B$ among the fixed coordinates.

\section{Letters at the different levels}

Fix $d\ge1$.  A rooted alphabet of height $d$ is a list of
nonempty finite sets
\[
             L_1\longrightarrow L_2\longrightarrow
                   \cdots\longrightarrow L_d
\]
with surjective maps.  We call elements of $L_1$ leaves.
For $a\in L_i$ and $j\ge i$ denote its image at level $j$
by $P_j(a)$, with $P_i(a)=a$.  Call $P_j(a)$ its ancestor
at that level.  Fix a leaf denoted by zero and also use zero
for its ancestors.  The word set is
\[
              W_n=\prod_{j=1}^d L_j^{\binom{[n]}j}.
\]
Its coordinates are called cells.  $W_0$ consists of the
empty word.  When the alphabet is understood we use the
same notation for words on other finite sets of sites.

A plain parameter map $W_m\to W_n$ is given by disjoint
nonempty blocks $B_1,\ldots,B_m$ of sites in $[n]$ and
an exterior assignment.  For $D\subset B_1\cup\cdots\cup B_m$
a cell, put $\pi(D)=\{i:D\cap B_i\ne\varnothing\}$.  The entry
at $D$ of the image of $w$ is $P_{|D|}(w_{\pi(D)})$.
Every other cell has a fixed arbitrary letter, common to
all words.  An ordered map has $B_1<\cdots<B_m$, where
every element of an earlier block precedes every element
of a later block.  For $m=1$ the image is called a line.

\begin{theorem}[Density for rooted alphabets]\label{thm:rooted}
For every finite rooted alphabet, every $m\ge1$ and
$\delta>0$, all sufficiently large $n$ have the following
property.  Every subset of $W_n$ of density at least
$\delta$ contains the image of $W_m$ under a plain
parameter map.
\end{theorem}

\begin{proof}[Proof of \cref{thm:main} from \cref{thm:rooted}]
First take $m=1$.  We use the case of a single alphabet
at all levels with identity ancestor maps.
For an unordered support of size $s$ group all the tuples
with exactly this support, naming their positions by the
surjections $[j]\to[s]$ in the increasing enumeration of
the support.  A single finite alphabet can hold independent
$D_j$-coordinates for all such pairs of a size $s$ and
a surjection, over all $s,j$.  At each support use just
the corresponding coordinates of its letter.  The map
from words with this alphabet to tuple words preserves
uniform measure, since all the coordinates used are
independent.  Pull back the dense set.  On a line whose
block is $B$, for each $j$ choose the common coordinate
at every pattern of length $j$ to be an arbitrary letter
$a_j$.  These choices are simultaneous and independent
across $j$.  They give all the requested words, constant
at $a_j$ on $B^j$ and fixed outside these powers.  The
block is nonempty.

For general $m$ take $m$ successive pools, assigning each
tuple to the last pool it meets.  For pool $i$, write $E_i$
for the union of the preceding pools.  The part assigned
to $i$ is itself a tuple word on this pool.  Its alphabet
at length $h$ is
\[
       \prod_{j=h}^d\ 
       \prod_{\substack{I\subseteq [j]\\ |I|=h}}\ 
       \prod_{\mathbf a\in E_i^{[j]\setminus I}} D_j .
\]
The coordinate $(j,I,\mathbf a)$ at an ordered $h$-tuple
fills the positions in $I$ in their natural order with
that tuple, and the remaining positions with $\mathbf a$.
Thus all the pool words are independent uniform words.
This indexing retains the order of the block indices even
when a tuple uses some block more than once.

Select a line in each pool, from left to right.  At a
given step suppose there is a set of measure at least
$\eta>0$ of the remaining pool words which works for all
previous line endpoints simultaneously.  Initially take
$\eta=\delta$.  On a set of later words of measure at
least $\eta/2$ the current fiber has density at least
$\eta/2$.  Take the current pool large enough for the
line case at this density.  If it has $J_i$ possible
lines, some fixed one works for a set of later words of
measure at least $\eta/(2J_i)$.  This is the new lower
bound.  All sizes can therefore be fixed in advance from
left to right, since the displayed alphabet only uses
preceding pools.  Any extra sites can first be fixed by
averaging over the tuples meeting them.

We now have a product of lines, with blocks $B_i$.  At
each active coordinate $(j,I,\mathbf a)$ in pool $i$ use
the desired entry of $v_j$ with $i$ in the positions of
$I$ and the block indices of $\mathbf a$ elsewhere,
provided every site of $\mathbf a$ is active.  When this
fails use any fixed letter.  The remaining entries are
fixed by the exteriors of the lines.  This realizes
\eqref{eq:main-map} for all $v$ and proves the implication.
\end{proof}

\section{Auxiliary letters and earlier equalities}

In the induction we allow a finite abelian group $A_j$
at each $1\le j<d$, possibly trivial.  Replace $L_i$ by
\[
                    L_i\times\prod_{i\le j<d} A_j
\]
with parent maps keeping the surviving extra entries
unchanged.  Such a factor with copies through level $j$
will be called an auxiliary or dummy alphabet at $j$.
Products at the same size are allowed.  We use $W_n$
for these enlarged word sets too, and specify when
there are no auxiliary letters.  The earlier leaf and
its ancestors have zero in all the extra coordinates.

An allowed parameter map is as above with an optional
fixed offset in each auxiliary coordinate at each
physical cell.  Thus for $|D|\le j$ in the active union,
the $A_j$ entry at $D$ is the $A_j$ entry at $\pi(D)$
plus a prescribed element of $A_j$.  Each cell may
have its own offset.  Plain maps have zero offsets.
Both classes of maps are closed under composition,
by taking unions of blocks and adding surviving offsets.
Whenever no order condition is stated the blocks may
be arbitrary disjoint blocks.  Our Ramsey applications
involve only plain ordered maps.  The additional maps
will ensure that restrictions chosen with freely
translated auxiliary letters preserve all required
support conditions.

For each original leaf $\alpha\in L_1$ take a set
$R_\alpha\subset L_d$ containing $P_d(\alpha)$.  The list
of these sets is denoted by $R$.  For a word $w$ write
\[
       y(w)=\big(R_{\alpha_i}:i\in[n]\big),
\]
where $\alpha_i$ is the original component at site $i$.
Call this the class word.  A chart with response space
$K$ is an element of $K^{W_n}$.  Its entries are
written $X_w$.  Say it satisfies the $R$ equalities if
for every $d$-set $D$ and leaf $\alpha$, whenever
\[
              w_I^{\rm orig}=P_{|I|}(\alpha)
                     \qquad(\varnothing\ne I\subsetneq D)
\]
the response is unchanged on replacing one letter of
$R_\alpha$ at $D$ by another.  All other settings are
arbitrary, including all auxiliary letters.  This is
an equality of values in the same chart.  It applies
also to a specified coordinate of a chart.  At $d=1$
there is no proper-face condition.

The equalities are hereditary under allowed maps.
A change on one logical $d$-cell changes only its
transversals.  Each proper nonempty subface of a
transversal uses the prescribed original letter.
Change the transversal entries one at a time.  Similarly
a difference of class words remains a difference under
any allowed parameter map, as seen on the physical
singletons.

For fixed $d,L,R$ consider the assertion $T(R)$, with
all auxiliary alphabets allowed.

\begin{quote}
For each fixed choice of auxiliary alphabets, $m\ge1$
and $\delta>0$, in all sufficiently large dimensions a
random Boolean chart satisfying the $R$ equalities almost
surely, whose entries have the same mean at least $\delta$,
has some fixed allowed $m$-dimensional restriction which
is identically one with positive probability.
\end{quote}

We prove this by induction on $d$, and at fixed height and
original alphabet by induction on
\begin{equation}\label{eq:outer-order}
                \sum_{\alpha\in L_1}(|L_d|-|R_\alpha|).
\end{equation}
All uses in smaller height will be of
\cref{thm:rooted}, with no separate auxiliary alphabets.

\begin{lemma}\label{lem:dense-entry}
At each height the assertions $T(R)$ imply
\cref{thm:rooted} at that height.
\end{lemma}

\begin{proof}
Use the singleton sets $R_\alpha=\{P_d(\alpha)\}$
and no auxiliary alphabets.  If there are counterexamples
in unbounded dimensions, let their densities converge
to $\delta_*>0$ along a subsequence.  Fix $q$ and take
disjoint $q$-sets in the ambient dimension, their number
tending to infinity.  Use the uniform random ambient
word and let $f$ be the indicator of the given subset.
The centered conditional expectations of $f$ given the
internal cells of the different $q$-sets are mutually
orthogonal.  The sum of their squared norms is at most
one by Bessel's inequality.  Hence at some $q$-set the
conditional mean of $f$ at each internal word tends to
$\delta_*$, since the alphabet and $q$ are fixed.
Reading all words with the same random exterior gives
a random $q$-chart with these entry means.  A subsequential
limit has every entry mean $\delta_*$ and still has no
all-ones $m$-restriction.  Taking $q$ large contradicts
$T(R)$.
\end{proof}

\section{Attainable laws and alignment}

We use compact metrizable response spaces $K$.  Let
$\mathcal C_n\subset K^{W_n}$ be closed constraints, for
each finite $n$, hereditary under every allowed parameter
map.  They can be arbitrary subject to these requirements.
A probability $\mu$ on $K$ is \emph{attainable} for these
constraints if for every $n$ there is a probability on
$\mathcal C_n$ for which all entries have law $\mu$.
The set of attainable laws is compact convex.  Indeed
each fixed size gives a compact convex marginal condition
and we take their intersection.  Real or complex scalar
coordinates can be included by compactification, using
for instance the one-point compactification of $\C$.
For an almost surely finite coordinate an imposed closed
linear constraint at its finite values can be used by
taking its closure in the compactification.  At finite
values the closure has the original meaning.  We can
always impose all allowed restrictions of the constraint
at once.

We use the following form of convex decomposition.  Every
point of a metrizable compact convex set of probabilities
is the barycenter of a probability supported on its
extreme points.  Here is a proof for this setting.
Take a countable determining sequence of continuous
real affine tests $f_i$ bounded by one and the continuous
strictly convex function $\Phi=\sum_i2^{-i}f_i^2$.
Among the probabilities with the given barycenter
maximize the integral of $\Phi$.  The nonextreme points
are the union over $j$ of the compact sets of midpoints
of pairs separated by distance at least $1/j$.  If
the maximizing probability charges such a set,
select a pair there measurably and split the mass
equally at its endpoints.  This preserves the barycenter
and strictly increases the integral.  The selection
used here, and below for a closed relation on compact
metric spaces with nonempty fibers, can be made by
successively choosing the first of finitely many
closed sets of diameter at most $2^{-i}$ meeting the
fiber and all previous choices in a common point.
The tests of nonemptiness are projections of compact
sets for each fixed list.  The nested intersections
give a measurable selection.  This proves the
decomposition assertion.

An extreme attainable law cannot be a nontrivial
mixture of attainable laws.  For example split on
the values of a determining affine test to see this
directly.  The same applies to any extension with more
coordinates whose original marginal is extreme.  In
a decomposition of the extension almost every component
has that same original marginal.

\begin{lemma}[Simultaneous alignment]\label{lem:alignment}
Suppose a class of conditions on scalar coordinates has
the following property.  For any compact response space
with arbitrary closed hereditary constraints imposing
one such condition, if the attainable law is extreme
and the coordinate has all finite moments then the
coordinate is constant almost surely.  The assertion
can have fixed alphabet and earlier equalities, imposed
on the indicated coordinate.  Assume it for all the
conditions used below.

If a law is attainable and countably many all-moment
coordinates satisfy such conditions, one may realize
the same full one-word law in each dimension with each
of these coordinates constant across the chart almost
surely.  This can be done preserving the closed
hereditary constraints.  One may include any additional
recorded coordinates, and all measurable functions of
the aligned coordinates are then common across the
chart whenever the one-word law specifies them.
\end{lemma}

\begin{proof}
Include all the conditions, with the closure convention,
and decompose the attainable law into extreme attainable
laws.  Almost every component gives all the listed
coordinates finite moments of every positive integer
order, by integration and countability.  In such a
component every distinguished coordinate is a point
mass.  In every finite realization they are therefore
constant across the chart.  For a fixed size select
realizing laws measurably from the compact fibers
and integrate.  This proves the assertion, including
the one-word law of all the accompanying data.  Since
there are only finitely many words at a fixed size,
the same conclusion applies to the stipulated
measurable functions.  In particular a coordinate
approximable in probability by functions of the aligned
coordinates, with the same one-word errors at each
word, is common almost surely.
\end{proof}

The same proof permits keeping arbitrary support
information.  For example at each size take the closure
of the union of the supports of actual charts and their
allowed restrictions from larger dimensions.  These
are hereditary closed conditions.  If further
coordinates are required only along increasing finite
lists, use a diagonal subsequence, retaining each list
from when it is included.  Equivalently impose the
corresponding closed conditions on each finite list.
When the marginals are fixed and finite in the limit,
one-word identities, integrability and measurable
relations are preserved by keeping that law.  A joint
conditional independence statement about several
words needs its own argument.

\section{Stationary charts and fixed prefixes}

Call a family of chart laws \emph{stationary} if every
plain ordered restriction has the law for its dimension,
including for every common exterior.  This term will also
be used with a specified smaller family of maps, such
as increasing singleton maps.  Symmetrizing by an
independent uniform order on each finite set gives
exchangeable laws with singleton consistency and
arbitrary common exterior.  Indeed the induced order
on any retained set is uniform and the conditional
law of its restriction given the order uses just the
induced order.  We will use the support requirements
under arbitrary disjoint blocks also in these averaged
laws.

For clarity, the parameter Ramsey theorem of
\cref{lem:parameter} applies to plain ordered maps
with these alphabets.  One can use the finest alphabet
at all levels, lifting every exterior to it.  Projecting
the maps to ancestors respects composition and is onto
the plain ordered maps.  By coloring restrictions of
deterministic chart laws by a finite quantization of
their laws at each smaller size, every sequence of laws
in dimensions tending to infinity has stationary limits
along restrictions.  More precisely, for size $N$ use
quantizations of diameter $1/N$ at the sizes up to
$N$, and find an $N$-restriction on which all further
maps of each size have the same color.  Passing to a
diagonal limit yields consistency by composition.
All closed hereditary conditions are retained, as are
fixed one-word laws.  For unbounded coordinates with
fixed finite moments, integrable products pass to
the limit using higher moments and truncation.  In
particular any attainable law has a stationary witness.

We describe the prefix convention used for the arity
argument.  For the constraints $\mathcal C$ let
$B_q=K^{W_q}$, the space of complete arrays on the
first $q$ sites.  From a legal chart on $q+n$ sites
form a $B_q$-valued chart on $n$ sites as follows.
The cells meeting both parts have their fixed zero
entries.  For each assignment in the last part take
the array of responses over every assignment in the
first part.  This array is the $q$-slice at that
assignment.  Write $\mathcal C^{(q)}_n$ for the set
of all such charts and $K_q^0$ for its attainable
one-word laws.  Thus $K_0^0$ is the original set
of attainable laws.  If $\mathcal C$ imposes the
$R$ equalities on its entries they hold on the
$B_q$ entries of $\mathcal C^{(q)}$ as well, by
applying each required switch entirely in the tail.

\begin{lemma}\label{lem:prefix}
The sets $\mathcal C^{(q)}_n$ are closed and hereditary
under all allowed maps of the tail.  For $p\ge q$, every
fixed $q$-slice projection takes $K_p^0$ into $K_q^0$.
For $\mu\in\operatorname{ext} K_q^0$ the set of
$\theta\in K_p^0$ with law $\mu$ at every $q$-slice
is a nonempty compact face.  In particular an extreme
such extension in $K_p^0$ exists.
\end{lemma}

\begin{proof}
The projected supports are compact.  Lift a tail map
keeping the first $q$ sites as singleton blocks, with
zero offsets on their cells and the mixed cells.  Use
the given exterior in the pure tail.  On cells touching
an unused tail site and a prefix site set the exterior
to zero.  All remaining mixed entries use ancestors
of zero.  This lifts the desired restriction with the
same $q$-slice convention.  These lifts compose.
For the projection assertion, in an extension of the
$p$-law fix the intervening $(q,p]$ sites to the
specified pure assignment, putting all their crossings
with the other parts at zero, and delete them.  The
required $q$-slices are then the fixed projections of
the $p$-slices.

To see nonemptiness use realizing charts of the $q$-law
in arbitrarily large dimensions.  For each plain ordered
tail map of dimension $p-q$ record the law of the
\emph{whole} resulting $p$-chart under its lift, including
all settings of internal mixed cells.  Apply
\cref{lem:parameter} to a quantization of these laws.
On the lift of the resulting large tail restriction,
every $p$-slice is given by such a composition, since
all $p$-to-future crossings are zero.  Consequently
the laws of these $p$-slices can be made arbitrarily
close while the dimension after $p$ tends to infinity.
Every $q$-slice of each of them has exactly law $\mu$.
By compactness take a limit of the nearly common
$p$-slice laws and, for each fixed further size, pass
to a subsequence of the realizing charts restricted
to that size.  The limit law belongs to $K_p^0$ and
has the required projections.  The projection assertion
and extremality of $\mu$ give the face property.  An
extreme point of this face, which exists by compactness
and the decomposition argument, is extreme in $K_p^0$.
\end{proof}

In successive extensions the guaranteed recovery of an
earlier law uses zero crossings between the successive
segments.  There is no need to prescribe an arbitrary
assignment at crossings of two later segments when
using this recovery.

\section{The pair assertion}

Fix a template size $q_0\ge1$.  Call a list of its
words \emph{separated} if their class words are pairwise
distinct.  At a fixed prefix $q$ an activation of this
template in $(q,p]$ uses an allowed parameter map of
the template on the last $p-q$ sites and takes the
$q$-slices with crossings zero.  The following is the
only pair assertion needed.

\begin{proposition}\label{prop:pair}
Assume $T(R')$ for all strict enlargements $R'$ of
$R$ at the current height and original alphabet.
Suppose the closed hereditary constraints $\mathcal C$
impose the $R$ equalities on the responses.  For every
$q$, every $\mu\in\operatorname{ext}K_q^0$ and every
$\eps>0$, there are $p>q$, an extreme extension in
$K_p^0$ giving $\mu$ on all $q$-slices, and one
activation such that on \emph{every} separated pair
of template words the two $B_q$-valued entries have
joint law within $\eps$ of $\mu\otimes\mu$.
Use a fixed compatible metric for weak convergence.
\end{proposition}

We defer the proof of this proposition.  First we
show how it suffices.  The arity argument of
\cref{arity:upgrade} applies to the hereditary family of
all nonempty separated lists, viewed as subsets of the
finite template alphabet.  It uses the pair assertion
at every prefix.  It gives an activation to any prescribed
accuracy simultaneously on all separated lists, with
the exact marginals on the chosen activation.  In
particular, at prefix zero we can obtain in each finite
dimension a legal chart law with exact independence on
all separated lists, by letting the accuracy tend to
zero.  This does not assert independence of two entries
whose class words agree.

% --- frame0a ---
\chapter{Ordered parameter maps}\label{frame:ramsey}

\section{A Ramsey theorem with the exterior included}

Fix a finite alphabet $\mathcal A$ and an integer $d\ge1$. Put
$\mathcal I_n=\{I\subseteq[n]:1\le |I|\le d\}$ and
$W_n=\mathcal A^{\mathcal I_n}$. In a parameter map from $W_m$
to $W_n$ take nonempty successive blocks $B_1<\cdots<B_m$ of
sites in $[n]$. For a cell $I$ inside their union use the input
letter at $\{i:I\cap B_i\ne\varnothing\}$. Every other cell has
a fixed exterior letter, chosen arbitrarily. Write
$\mathcal P(n,m)$ for these choices. They compose by taking
unions of blocks. Maps with $m=0$ are individual words. For a
hierarchy of alphabets linked by surjections, one can use the
finest alphabet at all cells and then take the appropriate
ancestors. This projection of word sets is onto and commutes
with parameter maps.

We first prove the polynomial Hales--Jewett coloring theorem
in the form needed here. In this preliminary argument different
cell sizes can have unrelated alphabets.

\begin{lemma}\label{frame:coloring}
Give the nonempty sets of each size $j\le d$ a finite nonempty
alphabet $\mathcal A_j$. For a fixed number of colors and
sufficiently large $n$, every coloring of the assignments on
$[n]$ has the following property. There is a nonempty $B$ and a
fixed assignment outside $\mathcal I(B)$ such that the color is
constant when all $j$-sets inside $B$ are given a common letter
$a_j$, independently chosen for each $j$. Here $\mathcal I(B)$
is the family of nonempty subsets of $B$ of sizes at most $d$.

With a single alphabet, for every fixed $l$ one can also obtain a
monochromatic image of $W_l$ by a parameter map.
\end{lemma}

\begin{proof}
First note how to deduce the last assertion in a given degree
from the first one in that degree. Give $l$ successive pools
sizes chosen from left to right, each sufficiently large given
the preceding sizes, and collapse them to single positions from
right to left. At the current step let $D$ be the positions
outside the current pool, including each already collapsed pool
as one position. A letter for a set of $h\ge1$ positions in the
current pool records the entries on the union of that set with
each $J\subseteq D$, $|J|\le d-h$. Color this product-alphabet
word by the vector of colors at all assignments on $D$. The
number of colors and the alphabets depend on $D$ but are fixed
before choosing the size of the pool. Use the first assertion
and retain its block, fixing the exterior touching the pool as
given by that assertion. Take the same entry for $J$ at every
$h$ where it is used. This is precisely one collapse by a
parameter map. Now all entries touching the new position can
be varied without changing the color. The same property for
any previously collapsed position persists, since changing only
entries touching it changes only such entries before this
collapse. After all the steps the entire chart is monochromatic.
Additional sites outside the pools can simply be omitted with
fixed exterior.

We prove the first assertion by induction on $d$, and within
each $d$ by induction on $|\mathcal A_d|$, allowing arbitrary
finite alphabets in the lower levels. Degree zero is trivial,
using the unique empty assignment on any number of positions.
A singleton $\mathcal A_d$ reduces to the preceding degree.
Suppose now that $\mathcal A_d$ has two distinct letters denoted
$0,1$. Write $c$ for the number of colors. We first construct a
table on any desired number $M$ of successive blocks of positions,
with the following property.

In this table there is one entry of $\mathcal A_{|\alpha|}$
for each multiplicity vector
\[
       \alpha\in\Z_{\ge0}^M,\qquad 1\le|\alpha|=\sum_i\alpha_i\le d .
\]
A physical cell inside the union of the blocks uses the entry
given by the numbers of its vertices in the respective blocks.
Entries for unrealizable multiplicities are harmless. The
exterior is fixed. Say that $i$ is active when the entry at
$d e_i$ is different from $0$, where $e_i$ is the $i$th unit
vector. When $i$ is active we may vary \emph{all} the entries
with $\alpha_i>0$, keeping $i$ active, without affecting the color.

For the construction again choose successive pools with sizes
from left to right and collapse in reverse order. After any
steps there is one entry for each choice of an ordinary subset
of the remaining sites and a multiplicity vector on the already
collapsed positions, of combined size from $1$ to $d$. To
collapse the next pool, for each $h$-set inside it use the
product of the alphabets for its unions with all these outside
patterns of size at most $d-h$, including the empty pattern.
For $h=d$ this product is just $\mathcal A_d$. Restrict it
to $\mathcal A_d\setminus\{0\}$. As before, use the color vector
for all choices of the entries entirely outside the pool. The
induction hypothesis on the top alphabet gives the block and
its fixed exterior touching the pool. The common product letter
at each $h$ gives exactly the entries having multiplicity $h$
at the new position. Now permit the entry at $d e_i$ of this
new position also to take value $0$. The coloring assertion
from the step gives precisely the required insensitivity when
$i$ is active. It leaves all earlier insensitivities valid even
when the new position is inactive, since the earlier conclusions
permitted arbitrary outside assignments. This proves the
construction.

For a set $H\subseteq[M]$ put all entries at $d e_i$ equal to
$\1_H(i)$, and every other entry of total size $d$ equal to $0$.
The entries of total size less than $d$ will be called the lower
table. Encode it by a word of degree $d-1$ on $[M]$ with a single
product alphabet. A product letter has one coordinate in
$\mathcal A_{\sum_i b_i}$ for each ordered list of positive
multiplicities $(b_1,\ldots,b_j)$ with sum less than $d$. At a
$j$-set of positions read only the coordinates for lists of
length $j$, in the induced order. In particular replacing the
product letter on all cells of a subset by the one with entries
$a_{\sum_i b_i}$ gives all the prescribed lower letters there.
Write $C(H,z)$ for the resulting color with lower word $z$.

We choose $c$ disjoint nonempty sets of positions $D_1,\ldots,D_c$
and one lower word $z_*$ such that, with
$H_i=D_1\cup\cdots\cup D_i$, $H_0=\varnothing$, for every
$i<j\le c$ the color $C(H_i,z_*)$ is unchanged by replacing the
product letters on the cells inside $H_j\setminus H_i$ by any
one common product letter. Indeed, starting with $H_0$ and all
lower words, successively take a monochromatic lower subchart
for $C(H_i,\cdot)$ inside the current lower chart. Use the
last assertion of the lemma in degree $d-1$, already proved.
Take the first variable block of the subchart as $D_{i+1}$
and freeze that position with arbitrary common exterior,
retaining the chart on the remaining positions for the next
step. All necessary dimensions are available by choosing the
bounds backwards over the $c$ steps and taking $M$ large enough.
In degree zero use arbitrary singletons. Take $z_*$ from the
final chart. Each later difference $H_j\setminus H_i$ is a union
of variable blocks of the chart monochromatic for $H_i$. The
indicated replacement therefore stays in that chart, proving
the claim.

Take $0\le i<j\le c$ with $C(H_i,z_*)=C(H_j,z_*)$. Use the
physical blocks indexed by $H_j\setminus H_i$ for $B$, with
the exterior from the assignment defining $C(H_i,z_*)$. When
$a_d=0$ the color is unchanged by the lower-word property.
When $a_d\ne0$, compare with the assignment defining
$C(H_j,z_*)$. All changed entries touch an active position
of $H_j\setminus H_i$ and each such position remains active.
Varying the entries one at a time therefore preserves this
second color. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:parameter}
Fix $m\le N$ and a color bound. For all sufficiently large $n$,
every coloring of $\mathcal P(n,m)$ within this bound has
$L\in\mathcal P(n,N)$ with $LR$, $R\in\mathcal P(N,m)$, all
of the same color. Finitely many dimensions with their own
colorings can be treated simultaneously.
\end{lemma}

\begin{proof}
We first make the colors independent of the exterior on an
intermediate chart of $M$ sites. Take $M$ successive pools with
sizes $n_1,\ldots,n_M$ chosen successively large in terms of
their predecessors and all the fixed data. Extra sites can be
omitted with arbitrary common exterior. Collapse the pools from
last to first, keeping the other current sites as singleton
positions, and pull the coloring back at each step by composition.

At step $i$ the outside list $D$ consists of the original earlier
pools and the $M-i$ already collapsed sites. Encode all cells
touching the current pool by a word on it with product alphabet
\[
                     \prod_{J\subseteq D,\ |J|<d}\mathcal A .
\]
At a nonempty face $I$ of the pool use the coordinate $J$ for
$I\cup J$ if $|I|+|J|\le d$, ignoring it otherwise. Color this
word by the vector of colors of all $m$-parameter choices with
blocks in $D$, one entry for each such choice including every
possible background within $D$. If there are none use a trivial
color. The number of colors depends only on the fixed data and
$D$. The finite coloring theorem gives a nonempty block in the
pool such that changing the common product letter at its contained
faces preserves the vector. Collapse this block to position $i$,
using the remaining prescribed cells as the exterior. For every
choice with $i$ outside the variable blocks, the color is now
independent of all background entries using $i$. Indeed these
are precisely the choices of the product letter on the block
with coordinates indexed by the outside entries $J$.

The same property previously obtained for a later site $j$
persists, since changes of background involving $j$ lift to
changes only in such entries, with $j$ still a singleton.
Every final background cell contains some position outside
the variable blocks. Thus all such entries can be varied without
changing the color. For $m=0$ this suffices with $M=N$.

For $m>0$ the remaining assertion is the finite-unions Ramsey
lemma for $m$ successive sets. For clarity, here is its
ultrafilter proof. On the semigroup of nonempty finite subsets
of $\N$ under union take an idempotent ultrafilter $\mathfrak p$
containing every tail $\{U:\min U>a\}$. Such an ultrafilter
exists by the compact semigroup idempotent lemma, applied to
the closed subsemigroup of tail ultrafilters. The product on
ultrafilters uses the first ultrafilter on $U$ followed by
the second on $V$ for the test $U\cup V\in D$. Associativity
is immediate, and right multiplication is continuous by this
formula in the topology given by membership of subsets.
For the idempotent lemma, compactness gives a minimal nonempty
closed subsemigroup $S$ by the chain intersection property.
For $p\in S$, the compact subsemigroup $Sp$ must equal $S$.
The set of $x\in S$ with $xp=p$ is therefore a nonempty
closed subsemigroup and likewise equals $S$. In particular
$pp=p$. Here compactness of the ultrafilter space follows by
viewing ultrafilters as the $\{0,1\}$-valued finitely additive
probabilities in the product topology.

With this choice of $\mathfrak p$, writing
\[
 D_U=\{V:U\cup V\in D\},\qquad
 D^*=\{U\in D:D_U\in\mathfrak p\},
\]
we have $D^*\in\mathfrak p$ for $D\in\mathfrak p$, and
$(D^*)_U\in\mathfrak p$ for every $U\in D^*$ by applying
the same identity to $D_U$.

Given a coloring on successive $m$-tuples on $\N$, take its
iterated $\mathfrak p$-color. Call a prefix good if the iterated
color on its remaining entries is this color, including the
actual color for a full tuple. At each good prefix of length
less than $m$ the set $D$ of good next entries is in $\mathfrak p$.
Choose successive nonempty groups inductively so that in every
successive tuple of unions of the groups of length at most $m$,
each entry belongs to $D^*$ for the $D$ of its preceding prefix.
For the next group one imposes the finitely many conditions of
adding a new entry or adjoining to the last entry already in
$D^*$, as well as the order condition. All are in $\mathfrak p$
by the two star properties. This proves the infinite assertion.
The corresponding finite assertion follows by compactness of
the space of finite colorings on the countable domain, or by
a diagonal limit of putative counterexamples.

Take $M$ large enough for this assertion with $N$ successive
groups. Use those groups for the final parameter map. Iterating
the fixed-dimension assertion proves the last statement.
\end{proof}

\section{A signed identity}

Here allow a separate finite alphabet at each size, including
any fixed finite list of types by taking products. A pattern
$P$ prescribes a letter at each size, constant among cells of
that size. For a word $z$ and a nonempty set $v$ write $z[P|v]$
for the result of setting every nonempty cell contained in $v$
to the corresponding prescribed letter.

\begin{lemma}\label{lem:signed}
Fix a finite list of patterns $P_i$. For all sufficiently large
$n$ there is a word $g$, independent of the functions and of
the abelian group of values, with the following property. If
\[
                    \sum_i F_i(z[P_i|v])=0
\]
for all words $z$ on $n$ sites and all nonempty $v$, then
$\sum_i F_i(g)=0$. In particular, for fixed $m$ the hypothesis
$\sum_{w\in W_m} F_w(Lw)=0$ for every $L\in\mathcal P(n,m)$
implies $\sum_{w\in W_m} F_w(g)=0$ at one fixed common word.
\end{lemma}

\begin{proof}
Merge identical patterns by adding their functions. The distance
between two patterns is the largest size where they disagree,
or zero for equal patterns. For a single pattern take any
nonempty $v$ and a word using the prescribed letters there.
An empty list is immediate.

Choose a pivot $P_j$ and a first singleton $u$. For each nonempty
tail subset $v$ compare the identities at $v$ and $\{u\}\cup v$.
In the first identity prescribe the pivot letters at $u$ and
at all entries crossing from $u$ to nonempty subsets of $v$. Regard
entries containing $u$ and at least one tail position as extra
types at their remaining support. The pivot cancels. For each
$i\ne j$ one gets two functions of the enlarged tail word, namely
$F_i$ at $u$ set to $P_j$ and $-F_i$ at $u$ set to $P_i$.
Their patterns agree with $P_i$ on tail-only entries and use
$P_j$ and $P_i$, respectively, on the extra types. This is
again a universal identity on every nonempty tail set with
arbitrary common exterior.

A terminating sequence of these operations exists. In one
step every remaining pattern produces two descendants whose
mutual distance is strictly less than the distance of that
pattern from the pivot. The distance of descendants of two
distinct patterns is at least their old distance, and at most
the maximum of that distance and one less than the larger
of their distances to the pivot. At diameter $D>0$, partition
into classes of distance less than $D$. No such class splits
at this level. Exhaust one class by taking pivots in it.
Internally it follows the same rule at diameter less than $D$,
so this takes finitely many steps by induction, a single step
for a singleton. All other classes remain finite. Continue until
only one class remains and use the lower diameter. The resulting
finite schedule depends only on the initial data, so $n$ can
supply all its required positions.

For one step of the return induction let $z$ be the common
tail assignment given by the reduced identity. Reinserting the
identical pivot terms, it gives
\[
            \sum_i F_i(z,u=P_j)=\sum_i F_i(z,u=P_i)=0,
\]
where the last equality is the original identity at the singleton.
The left side has the desired common argument.

For the parameter-map assertion take $m$ successive columns
of $l$ sites each, grouped into $l$ rows with one site per
column. At each row support record the tuple of entries with
precisely that row support, encoding row positions in increasing
order. A pattern indexed by $w$ prescribes for each such entry
the value of $w$ on its column support. The replacements on a
nonempty row set are exactly the maps with that set repeated
as a block in every column and arbitrary exterior. Take $l$
sufficiently large and use the first assertion. Extra positions
can be fixed. The case $m=0$ is immediate.
\end{proof}

Over the reals one equivalent formulation of the parameter
assertion is that summation of the $F_w$ at a common word is
a signed linear combination of their sums at the parameter
maps. The coefficients sum to one. This follows from the
kernel inclusion by finite-dimensional linear algebra, testing
constants to obtain the normalization.

\section{Averaging with a common list of translations}

The next estimate has a uniform order of quantifiers. The number
of translations is chosen before the target dimension.

\begin{lemma}\label{frame:flatten}
Let $0<\eta<1$ and $1/L<\eta/8$. Fix a target dimension $m$.
On a sufficiently large chart assign to each word $w$ a
nonnegative weighting $\nu_w$ of mass at most one on the nontrivial characters
of a common compact abelian group $H$. There exist
$\theta_1,\ldots,\theta_L\in H$ and an $m$-subchart such that
at every retained word
\[
         \sum_\lambda \nu_w(\lambda)
           \left|L^{-1}\sum_i \lambda(\theta_i)\right|^2<\eta .
\]
In fact independent Haar translations work with probability
bounded below in terms of the fixed data, uniformly over the
group and the weights.
\end{lemma}

\begin{proof}
Write the dual group additively but its character evaluations
as unit complex numbers. Denote the squared average by $a_\lambda$.
Let $J=|W_m|$. Choose $\tau<\eta/8$ positive with
$2J\tau/(\eta/4)^2<1/4$. Fix $0<\zeta<1/2$ such that changing
each of the $L$ phases by at most $\zeta$ in turns changes the
squared average by less than $\eta/8$. For $r\ge1$ choose
$K=K(r)$ large enough for
\[
            (2K+1)^{Jr}\cos(\pi\zeta)^{2K}<1/(8L)
\]
and take $K(0)=1$. For a list $v$ of $Jr$ characters let
$B(v)$ be the set of its integer combinations with each
coefficient of absolute value at most $K(r)$.

For every $w$ construct a list $S_w$ of distinct nonzero
characters of length $r$, so that the weight outside the list
gives mass at most $\tau$ to every translate of every $B(v)$
at this $r$. Start with the empty list. Upon violation add all
the positive-weight characters of the violating translate not
already present. Each step adds more than $\tau$ mass and at
most $(2K(r)+1)^{Jr}$ entries, so the final $r$ is bounded
in terms of the fixed data. Color by $r$ and the weights of
the entries in order, quantized to total error less than
$\eta/16$. First pass by \cref{lem:parameter} to a sufficiently
large chart with constant color. Next make the relations among
the $J$ lists in each $m$-subchart the same for coefficients
bounded by $K(r)$, retaining enough positions for
\cref{lem:signed}. Every such relation therefore holds on
the lists replaced by the repeated list at one common word
$g$, using the same $g$ for all the relations. Fix one
$m$-subchart and concatenate its lists as $v=(v_{w,j})$.

Take $L$ points with evaluations
$\exp(2\pi\mathrm i\alpha_{i,j})$ on $S_g$ giving weighted
contribution at most $1/L$ there. This follows by independent
Haar sampling. Take the $\theta_i$ independently with densities
relative to Haar proportional to
\[
      \prod_{w,j} k_K\big(\arg(v_{w,j}(\theta_i))/(2\pi)
                                -\alpha_{i,j}\big),
           \quad k_K(t)=c_K\cos(\pi t)^{2K},
           \qquad \int_{\R/\Z}k_K=1 .
\]
Use Haar itself for an empty list. The Fourier coefficients of
$k_K$ are nonnegative with support in $[-K,K]$ and $c_K\le2K+1$
by the central binomial coefficient. The normalizing integral
is at least one. Indeed every contributing relation on $v$
holds on the repeated list $S_g$ and hence has total phase one,
including the constant term. The probability that any of the
prescribed angles misses its target by more than $\zeta$ is
less than $1/8$ by the chosen supremum bound for the product
off the simultaneous arcs and a union bound over $i$.
Otherwise every list contributes at most $1/L+\eta/4$ by the
weight quantization. The weight on $B(v)$ outside a given list
is at most $\tau$.

The tilted measures have Fourier support in $B(v)$. For
$\lambda$ outside this set $\E a_\lambda=1/L$. For two such
characters $\lambda,\kappa$ the covariance is zero unless
$\lambda+\kappa$ or $\lambda-\kappa$ belongs to $B(v)$.
Indeed expand each squared average and discard its deterministic
diagonal terms. Each nonzero expectation then requires pairing
the two distinct translation indices with the same two indices
in the other factor, in some order. The variance of the weighted
contribution off $B(v)$ and off a given list is therefore at
most $2\tau$, by the translate condition. With probability at
least $3/4$ all these contributions are at most $1/L+\eta/4$
by Chebyshev's inequality. This gives the desired bound with
probability at least $1/2$ under the tilted law. Its density
is at most $(2K+1)^{LJr}$, proving the result for Haar measure.
\end{proof}

\begin{lemma}\label{lem:poly-equalization}
Fix a finite abelian group $D$, a nonnegative integer $s$, a
target dimension and $\epsilon>0$. For each word of a sufficiently
large chart let $q_w:H\to D$ have additive difference degree
at most $s$ on a common compact abelian group, and give a fixed
finite number of tests $h_{w,j}:H\to[0,1]$. Assume all maps
are Borel. There is a subchart of the required dimension and
a probability $\theta$ on $H$ such that on the subchart
$q_w(t)$ agrees for every word at each $t$ in its support,
and
\[
             \left|\int h_{w,j}\,d\theta-
                    \int h_{w,j}\,d\mathrm{Haar}\right|<\epsilon
\]
at every word and test. One can take $\theta$ finitely supported.
\end{lemma}

\begin{proof}
Degree zero means constant in $t$, so apply \cref{lem:parameter}
to the finite colors and take an empirical approximation to
Haar on the finite list of retained tests. Suppose $s>0$.
Choose a dimension $m'$ sufficient to reach the final target by
a coloring with $|D|$ colors. If there are $b$ tests per word,
choose $\eta>0$ with $2b|W_{m'}|\eta<\epsilon^2$, and take
$L$ with $1/L<\eta/(8b)$, adding a zero test if necessary.
Choose $N$ by induction for degree $s-1$, target $m'$, group
$D^L$ and tolerance $\eta$. Apply \cref{frame:flatten} for
target $N$, with tolerance $\eta/b$ and weights the sum of
the squared Fourier coefficients of the $b$ tests off the
trivial character, divided by $b$. By Parseval the common
translations $\theta_i$ on the resulting chart give tests
\[
           h'_{w,j}(t)=\left|L^{-1}\sum_i h_{w,j}(t+\theta_i)
                            -\int h_{w,j}\,d\mathrm{Haar}\right|^2
\]
of mean less than $\eta$. Apply induction to these tests and
the maps $(q_w(t+\theta_i)-q_w(t))_i$. On the resulting
$m'$-chart these differences agree on the selected support,
and the tests have expectations less than $2\eta$. There is
therefore one supported $t$ with all the deviations smaller
than $\epsilon$ in absolute value. Color by $q_w(t)$ and take
the final subchart. The uniform empirical measure on the list
$t+\theta_i$ has both asserted properties.
\end{proof}

% --- core-packed ---
\chapter[Separated lists]{From separated lists to a full chart}
\label{core:packed}

A separated list need not contain all the words on even
a single line.  We first use the lower height theorem
inside a fixed list of singleton classes.  We then
separate the contributions of different class words
by a conditional estimate.

\section{One prescribed class word}

\begin{lemma}\label{lem:one-class}
Assume \cref{thm:rooted} at all smaller heights.  Fix
$m$ and a list of occurring classes $C_1,\ldots,C_m$.
Given $\delta>0$ there are $N$ and $c>0$ such that
for any Boolean chart on $N$ sites satisfying the
$R$ equalities and with common entry mean at least
$\delta$, there is a plain ordered $m$-map under which,
with probability at least $c$, all entries at words
$w$ with $y(w)=(C_1,\ldots,C_m)$ are one.
\end{lemma}

\begin{proof}
Choose $t_i\in C_i$.  For $d=1$ use $m$ singleton
blocks.  The response on the indicated class word is
constant by the $R$ equalities, by switching each
letter to $t_i$.  Suppose $d\ge2$.  Use $m$ successive
pools, assigning every $d$-cell entirely in pool $i$
the value $t_i$.  All other entries start as independent
uniform letters, independent of the sample of the chart.
Their average success probability is at least $\delta$.

Group the free cells by their last occupied pool.
In pool $i$ let $D$ be all the sites of earlier pools,
and denote the full alphabet, including the auxiliary
components, by $\widetilde L_j$ at size $j$.  At a
fresh $h$-set in this pool the free entries for which
this is the part in the last pool have product alphabet
\[
       B_h=\prod_{J\subseteq D,\ |J|\le d-h}
                           \widetilde L_{h+|J|},
                          \qquad 1\le h\le d-1 .
\]
The parent operation takes ancestors in every surviving
component and drops the others.  It is onto.  Thus we
have a word of height $d-1$ for each pool, with all
letters treated as ordinary letters.

Select a line successively in each of these words,
requiring success for the whole product of endpoints
selected so far.  Suppose the probability available
before pool $i$ is at least $\eta>0$ over the chart and
all remaining words.  Condition on the chart and the
words of the later pools.  With probability at least
$\eta/2$ the subset of successful words at $i$ has
density at least $\eta/2$.  Choose the size of pool $i$
large enough for the lower theorem at this density with
$m=1$.  Some one of its $J_i$ possible lines then works
with probability at least $\eta/(2J_i)$.  Choose that
fixed line and continue.  These sizes can be chosen
from left to right because $B_h$ at pool $i$ and the
available bound involve only earlier sizes and the
fixed data.  This gives the asserted positive constant
for the product of all endpoints.

Use the selected blocks for the original map.  In the
endpoint alphabet of pool $i$ use the desired logical
singleton at $J=\varnothing$.  If $\varnothing\ne J$
uses only earlier active sites, use the ancestor at
size $|J|+1$ of the mixed logical letter indexed by
$i$ and the earlier blocks meeting $J$.  If $J$ touches
an earlier inactive site, use a fixed letter independent
of the logical word.  All other exterior entries are
already fixed by the chosen lines.  This realizes the
required map except for the $d$-sets inside the selected
block of pool $i$, whose value is still $t_i$.  The
original proper letters there are the ancestors of
the chosen singleton $\alpha_i$ with $R_{\alpha_i}=C_i$.
We may restore $P_d(\alpha_i)$ one cell at a time by
the $R$ equalities, with all dummy entries retained.
This proves the lemma.
\end{proof}

If there is only one class, this proves $T(R)$ already.
In particular it starts the induction in
\eqref{eq:outer-order}.  Henceforth assume there is
more than one class.

\section{Row profiles and repeated Cauchy--Schwarz}

Fix a dimension $q$ of logical words.  We will use $q$
successive physical columns, each column consisting of
the same number of sites in the same row order.  A
physical site has a column name in $[q]$ and a row
number.  Every physical cell has a nonempty row support
of size at most $d$.  For a fixed row support of size
$h$, the cells with precisely that support are indexed
by subsets of $[q]\times[h]$ of size at most $d$ using
all $h$ row names, with the row names in increasing
order.  Call these the cell types at that support.

For the calculation only, encode the full physical
singleton alphabet as an image of $C\times D$, where
$C$ is the set of classes and $D$ is a sufficiently
large finite set.  Use a surjection taking $\{c\}\times D$
onto the singleton letters in class $c$.  Fix one
preimage for each letter.  Give $C,D$ arbitrary finite
abelian group structures.  At all larger physical sizes
use bijections with finite abelian groups.  The product
of the resulting groups at a row support of size $h$
is denoted by $G_h$.  Thus an encoded word $x$ has an
entry in $G_h$ for every $h$-set of rows.  Write
$\pi:G_1\to C^q$ for projection to the class factors
of the $q$ physical singleton types.  It is a homomorphism.
When evaluating a Boolean chart on an encoded word we
always decode first.  Only translations of a uniform
encoded input will use these group structures.  The
distribution of the decoded input need not be uniform.

A profile $P=(P_h)_{1\le h\le d}$ has $P_h\in G_h$.
Write $P(U)$ for the encoded word with entry $P_h$ at
each $h$-set inside $U$ and group zero elsewhere.
Its class label is $\pi(P_1)$.  Each $q$-word $w$
specifies such a profile.  At each physical cell type
take the fixed encoding of the ancestor at its physical
size of the letter at its column support in $w$.
The class label of this profile is $y(w)$.  If
$x$ is zero on all row supports inside $U$, the
decoded $x+P(U)$ is precisely the image of the
corresponding word on $q$ blocks, using $U$ in
every column.  The unused exterior comes from $x$.
In particular all columns use the \emph{same} chosen
row numbers.  The encoded letters live on the
actual physical cells.

Take $L$ ordered pools of $n$ rows each, and choose
$U$ by taking one uniform independent row from each
pool.  Let $x$ be uniform on the encoded words.  Both
choices are independent of a random chart $X$ and
a random control $\mathcal G$ which can include
information from $X$.  We describe an estimate for
\begin{equation}\label{eq:packed-average}
  \E\, a(x,U,\mathcal G)\,B(x,U,X,\mathcal G)
      \prod_{j=1}^k f_j(x+P_j(U),X,\mathcal G).
\end{equation}
The functions $f_j$ are bounded by one, $a$ by a
fixed constant.  The bounded target $B$ is a test
of the chart responses at $x+P_{0,l}(U)$ for finitely
many target profiles, possibly centered by its
conditional expectation given $\mathcal G$ at those
same arguments.  All target labels are $p_0$, and
$p_j=\pi((P_j)_1)\ne p_0$ for every competing profile.
We take $k\ge1$.  Forcing $x$ to be zero on the internal
row supports of $U$ costs only a constant in the bound
on $a$, by multiplying by the corresponding normalized
indicator.  For fixed $L$ there are boundedly many such
entries.

We now give the precise elimination argument.  It
bounds a fixed power of the absolute value of
\eqref{eq:packed-average} by the absolute value of an
average with only target factors and a bounded
coefficient, up to $o(1)$ as $n\to\infty$.
There is a sufficient finite $L$ depending only on
the profiles.  At a step choose a competing profile
$P_j$ as pivot and translate $x$ by $-P_j(U)$.
This makes the pivot independent of all row choices
still to be made.  Average the first remaining pool
choice inside the other variables.  Cauchy--Schwarz
on the outer variables drops the pivot, bounding
the squared absolute value by the average using two
independent choices $u,u'$ in that pool and a
conjugation on the second copy.  In each other factor
the old profile $P$ has been replaced by two profiles
on the remaining choices $U'$,
\[
       (P-P_j)(\{u\}\cup U'),\qquad
       (P-P_j)(\{u'\}\cup U') .
\]
Entries supported entirely on earlier choices can be
absorbed as fixed translations in the tests of the
competitors.  When a cell uses some earlier choices
and also remaining choices, regard its earlier names
as part of the type at its remaining support.  All
earlier choices stay in the outer variables at every
later step.  Thus the operation can be repeated,
multiplying tests of coincident profiles after their
constant translations have been absorbed.

Here is termination in detail.  Ignore constants and
measure the distance of two competing profiles by the
largest remaining support size on which they differ,
or zero for equality.  Their distance is at most $d$.
After a pivot is removed the two descendants of any
one remaining profile have mutual distance strictly
less than its old distance from the pivot.  Indeed
only terms using the newly fixed row can distinguish
them, losing at least one remaining site in the support.
For two distinct old profiles the distances of their
descendants are at most the maximum of their old
distance and one less than the larger of their two
distances from the pivot.  This follows by separating
entries using the newly fixed row from all other
entries.  At current diameter $D_0>0$, the classes
at distance strictly less than $D_0$ therefore do
not split.  Exhaust one such class by choosing pivots
in it.  The calculation within it has smaller diameter
and terminates by induction, a single profile being
removed in one step.  The other classes can grow in
cardinality but stay finite and do not split.  They
remain distinct from the chosen class as long as both
have descendants, since a difference at size $D_0$
on the still variable sites persists.  Repeat with
the remaining classes.  This proves termination by a
finite number $b$ of steps.  One can run the calculation
formally, with distinct names for the two choices at
each step, and take $L\ge b+d$.  The exceptional
coincidence of the two choices has probability $1/n$
at a given step and bounded integrand.  Omitting all
such terms costs $o(1)$ through the fixed number of
squarings.  In particular the schedule and the
bounds do not depend on $n$.

The resulting target factors are indexed by the paths
$\sigma\in\{0,1\}^b$ and use the corresponding choices
at the first $b$ pools and common choices at the
remaining pools.  In each path a common translation
has been added to its target arguments.  The coefficient
is a bounded function of $x$, the choices of rows and
$\mathcal G$.  In particular no other dependence on
$X$ has been added to it.  We need two properties
of the arguments.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All target words in one path have the same
class word.  Different paths have different class
words.
\item Relative to the path taking the first of each
pair, any other path has a discrepancy at an alternative
row that it used.  At an alternative row not used in
an experiment all the relative differences are zero.
\end{enumerate}
Indeed on singleton cells of the remaining rows each
profile label at any step is its original label minus
the same cumulative translation.  For the pivot in
step $i$ the difference from the target there is
$p_0-p_{j_i}\ne0$ for an original competing profile
$j_i$.  On the alternative row of this step the two
choices are therefore distinguished in a physical
singleton coordinate.  Later pivot translations on that
singleton are common to all paths, since the singleton
uses none of the later choices.  This also proves (ii).
The description applies to all $l$ of a target at once,
because all have the same class projection.

\section{The law of one entry given all other classes}

Consider stationary Boolean chart laws with common mean
$\delta>0$ and independence on every separated list.
Write
\[
                 V_y=(X_w:y(w)=y)
\]
for the entire column of responses at class word $y$
in a given dimension.  These columns of responses are
indexed by class words and will be distinguished from
the $q$ physical columns of sites in the row construction.

\begin{lemma}\label{lem:single-entry}
At every word $w_0$ of every finite chart,
\[
          \E[X_{w_0}\mid(V_y)_{y\ne y(w_0)}]=\delta .
\]
\end{lemma}

\begin{proof}
Test against any product of entries at other class
words, allowing repetitions, in a $q$-chart.  If
there is at least one such competitor, use the row
profiles of these $q$-words in \eqref{eq:packed-average},
with the single target $X_{w_0}-\delta$.  Force the
uniform base to zero inside $U$ by the normalized
indicator in the coefficient, with no random control.
By stationarity the average is exactly the tested
moment, for every $n$, since each choice gives a plain
ordered parameter map.  Perform the elimination.
In the final average, at every fixed base and choice
of distinct pairs of rows, the target factors are
centered entries at pairwise distinct class words.
Their product has expectation zero by hypothesis.
The coefficient is independent of the chart.  Letting
$n$ tend to infinity shows that the tested moment
vanishes.  The empty product follows from the given
mean.  Products span all tests of the finitely many
other Boolean entries.
\end{proof}

\section{Revealing a small random fraction of the columns}

In a finite chart reveal each entire $V_y$ independently
with probability $p$, where $p$ is itself uniform on
$[a,2a]$, $0<a<1/2$.  The choices use independent
randomness from the chart.  Let $\mathcal G$ consist of
$p$, the set of revealed indices, and their columns.
For a finite random variable $Z$ determined by the
chart, and disjoint lists $D_1,\ldots,D_n$ of class
words, each of size at most $K_0$, we claim
\begin{equation}\label{eq:packed-entropy}
        \sum_{i=1}^n I(Z;V_{D_i}\mid\mathcal G)
                               \le a^{-K_0} H(Z) ,
\end{equation}
where $V_D=(V_y:y\in D)$ and entropy uses natural
logarithms.  We can assume $K_0\ge1$.

Let $S$ be the random set of indices.  For fixed $p$
differentiate $h(p)=\E_S H(Z\mid V_S)$, the expectation
over reveal sets of the indicated conditional entropy.
Linearity in each individual reveal probability gives
\[
          -h'(p)=\sum_y \E_S
                           I(Z;V_y\mid V_{S\setminus\{y\}}).
\]
Expand $\E_S I(Z;V_D\mid V_S)$ by the chain rule in
a fixed order on $D$.  At a given $y$ the term vanishes
on $y\in S$ and on the complementary event has the
previous members of $D$ added to the conditioning set.
This latter mean is bounded by $p^{-(K_0-1)}$ times
the corresponding summand of $-h'(p)$.  Indeed require
all those previous members to be revealed, an event
of probability at least $p^{K_0-1}$ independent of
the remaining choices, and use nonnegativity.  Sum
using disjointness and integrate over $[a,2a]$.
The drop of $h$ is at most $H(Z)$, proving
\eqref{eq:packed-entropy}.

Consequently, if $Z$ is Boolean, then for arbitrary
tests $g_i$ of $\mathcal G,V_{D_i}$ bounded by one,
\begin{equation}\label{eq:packed-correlation}
  \frac1n\sum_i
    \left|\E\big[(Z-\E[Z\mid\mathcal G])g_i\big]\right|
                  \le \left(2a^{-K_0}H(Z)/n\right)^{1/2}.
\end{equation}
This follows by Pinsker's inequality for the conditional
joint law and its product of conditional marginals,
then Cauchy--Schwarz and \eqref{eq:packed-entropy}.
For this use one can also condition further on
$V_{D_i}$ and use the elementary bound for two
Bernoulli laws, whose relative entropy is at least
twice the squared difference of their means by
convexity and the second derivative.

\section{Simultaneous factorization for a fixed template}

For a plain ordered $m$-map into $q$ sites, take the
$q$-word profiles of all its endpoints.  Index the
endpoints by the words of $W_m$ and split them by the
class word $y$ of the latter words.  In a given
class all profiles have the same label, and profiles
of different classes have different labels.  Use the
$q$ physical columns of the row construction to form
a larger random realization of this template, by
taking common rows $U$ and a uniform encoded exterior.
Write $F_y$ for the product of the Boolean entries
in class $y$ of this realization.  It is a test of
one column of responses in the large ambient chart.
In conditional expectations involving these products
the placement and all its exterior choices are fixed.
The control $\mathcal G$ is formed in the ambient
chart independently of these choices.

\begin{lemma}\label{lem:packed-factorization}
For sufficiently large fixed $L$ and fixed $a$ one
has, as $n\to\infty$,
\begin{equation}\label{eq:packed-factorization}
 \E\left|\E\left[\prod_y F_y\ \middle|\ \mathcal G\right]
                     -\prod_y \E[F_y\mid\mathcal G]\right|
                                 \longrightarrow0 ,
\end{equation}
including the outer expectation over the placement
and exterior.  The bound is uniform in the chart law.
\end{lemma}

\begin{proof}
Telescope, replacing one product $F_y$ at a time by
its conditional mean.  The term with no remaining
competitor vanishes after conditional expectation.
For each other term test the conditional difference
against its $\mathcal G$-measurable sign.  Use
\eqref{eq:packed-average} with target
$B=F_y-\E[F_y\mid\mathcal G]$.  Each still competing
individual entry is one $f_j$.  The earlier conditional
means, the sign, and the normalized indicator forcing
the base to zero inside $U$ are in the coefficient.
They depend only on the base, the row choices and
$\mathcal G$.  One can define the sign arbitrarily
away from the required inside setting.  The chart
has finitely many words and hence one can use
simultaneous versions of the conditional expectations
at all translated arguments.

After the elimination, single out the path taking
the first choice in every pair.  By translation of
the uniform $x$ make the first target argument of
this path the new base.  The other target arguments
on this path differ from it by the original profile
differences on its own $U$, since every pivot
translation was common within the path.  Thus we
may fix the new base, the first choices and all the
unpaired rows while varying the alternative choices.
The first path factor is now $Z-\E[Z\mid\mathcal G]$
for a fixed Boolean product $Z$.  The new base is
uniform and independent of the chart, the control
and the row choices.

In each of the paired pools put the other $n-1$ rows
in independent random order.  In trial $i$ take the
$i$th row in each of these orders as the alternative.
Averaging over trials and permutations gives the
required independent uniform alternatives off collisions.
For each fixed permutation list the sets $D_i$ of class
words of the other paths in trial $i$ are disjoint
over trials.  Indeed every other path differs from the
first at an alternative singleton of that trial,
where all paths of every other trial agree with the
first.  Here we use property \textup{(ii)} of the
elimination.  Each $D_i$ has cardinality bounded by
$2^b-1$.  The product of the other centered target
factors and the coefficient is a bounded function
of $V_{D_i},\mathcal G$ for the fixed choices.  Apply
\eqref{eq:packed-correlation} with $n-1$ trials.
The resulting bound tends to zero, uniformly in the
remaining choices.  Undoing the fixed number of
squarings proves the claim.
\end{proof}

\section{Completion of the reduction to pairs}

\begin{proposition}\label{prop:outer-reduction}
Assume the smaller height density theorems and the
pair assertion \cref{prop:pair} at the present
induction step.  Then $T(R)$ holds.
\end{proposition}

\begin{proof}
Suppose otherwise and fix the auxiliary alphabets and
the target dimension $m$.  Let $\mathcal C_n$ consist
of Boolean charts satisfying the $R$ equalities and
having no all-ones allowed $m$-restriction.  These
constraints are closed and hereditary by composition.
By taking limits of the violating laws, restricting
to each fixed dimension, a positive common mean is
attainable.  Choose an extreme such law at prefix
zero, for example the Bernoulli law of maximum
attainable mean $\delta>0$.  Applying \cref{arity:upgrade}
as explained after \cref{prop:pair} yields a legal law
at each dimension with common mean $\delta$ and
independence on separated lists.  Ordered Ramsey
restriction gives stationary laws with these properties
since separated lists stay separated.

Take $N,c$ from \cref{lem:one-class} uniformly over
the finitely many class words of length $m$, increasing
$N$ or decreasing $c$ as needed.  Fix $0<\epsilon<c$.
Using \cref{lem:parameter}, choose $q$ such that any
coloring of the plain ordered $m$-maps into $q$ by
these class words has an $N$-subchart on which every
further plain ordered $m$-map has the same color.
Use the large ambient stationary law with $q$ physical
columns and choose $L$ sufficient for
\cref{lem:packed-factorization} for all the finitely
many maps.  Choose $a$ so small that $2a|W_q|<1/2$.
Take the same placement and random exterior for the
entire $q$-chart.

For each $m$-map the product of all its $F_y$ vanishes
almost surely by the constraint.  Thus by
\eqref{eq:packed-factorization} the probability that
all the conditional means exceed $\epsilon$ tends to
zero.  With probability tending to one, simultaneously
for every map some class has conditional success
probability at most $\epsilon$.  On the other hand,
with probability at least $1/2$ no class word appearing
at any of the $q$-chart entries was revealed.  This
follows by a union bound since the choices of placement
and exterior were independent of the reveal.  On that
event every such entry has conditional mean $\delta$
by \cref{lem:single-entry} and independence of the
reveal choices.  Fix a realization with both conclusions
and use the conditional law of this $q$-chart.
It still satisfies all the $R$ equalities.

Color each map by one of its witnessing classes.
Pass to the homogeneous $N$-subchart.  In this
conditional chart every plain ordered $m$-map has
success probability at most $\epsilon$ on the same
class word, contradicting \cref{lem:one-class}.
This proves the proposition.
\end{proof}

% --- arity1 ---
\chapter[From pairs to higher arity]{From pairs to higher arity at a physical prefix}
\label{arity:chapter}

\section{The assertion}

We use the prefix convention of Lemma~\ref{lem:prefix}.
Write \(B_q\) for the compact metrizable space of response
arrays on the \(q\)-prefix, \(K_q^0\) for its compact convex
set of extendible laws, and \(W_n\) for the words on \(n\)
sites, including any auxiliary letters.  Crossings of a
prefix cut are always set to the prescribed zero.  The
\(q\)-slices of a \(p\)-prefix, \(p\ge q\), use every
assignment on the intervening sites.

Fix a template size \(q_0\ge1\), with alphabet \(A=W_{q_0}\).
Let \(\mathcal F\) be a family of nonempty subsets of \(A\)
closed under taking nonempty subsets.  Write \(Q(\mathcal F)\)
for the following assertion.  For every \(q\), every
\(\mu\in\operatorname{ext}K_q^0\), and every tolerance
\(\eps>0\), there are
\begin{itemize}
\item \(p>q\) and \(\theta\in\operatorname{ext}K_p^0\) inducing
\(\mu\) on each \(q\)-slice used by the map below,
\item one allowed parameter map of the template into the
segment \((q,p]\), with its exterior and any offsets fixed,
\end{itemize}
such that, under \(\theta\), the \(B_q\)-valued responses obtained
by varying the template word have joint law within \(\eps\)
of \(\mu^{\otimes J}\) on each \(J\in\mathcal F\).
Use any fixed compatible metrics for weak convergence at the
indicated prefix and list sizes.  We call such a variation
of the template an \emph{activation}.  The exact marginal
requirement includes all letters of \(A\) for that activation.
We make no requirement at other exteriors.  In a succession
of extensions the guaranteed marginals use zero crossings
between the successive segments.

\begin{theorem}[Arity increase]\label{arity:upgrade}
For every such \(\mathcal F\),
\[
               Q(\mathcal F_{\le2})\ \Longrightarrow\
               Q(\mathcal F), \qquad
      \mathcal F_{\le2}=\{J\in\mathcal F: |J|\le2\}.
\]
\end{theorem}

We give the proof over the next chapters.  Only the initial
construction and the final change of measure will involve
polynomial words.  In between we use ordinary strings of
markers, one physical activation per marker.  We will prove
independence for proper sets of entire marker columns in a
random conditional law.  Its nonzero higher moments lead to
orthogonal expansions, then to functions of absolute value
one with a deterministic product across the marker.  At the
end we will place sufficiently many of these functions on
one compact abelian group and bias the original response on
a subchart.

\section{A sequence of ordinary markers}

Adjoin the remaining lists to \(\mathcal F_{\le2}\) in order
of increasing size, breaking ties arbitrarily.  Suppose a
first step fails, with new list \(J_*\) of size \(m\ge3\).
Fix \(q,\mu,\eps_0>0\) witnessing the failure.  The assertion
for the preceding family is available at \emph{every} extreme
physical prefix.  Relabel \(J_*\) as
\[
                          I=\{0,1,\ldots,m-1\}.
\]
For markers with letter set \(I\), a proper list is a
nonempty subset of size at most \(m-1\).
All such lists have already been treated.

Let \(N\) be an arbitrary positive integer.  By
Lemma~\ref{lem:prefix} choose an extreme extension of \(\mu\)
to the prefix \(q+N\) inducing \(\mu\) on every \(q\)-slice.
Call
\[
                   C=(X_w)_{w\in W_N}\ \in B_q^{W_N}
\]
its \emph{old chart}, keeping the crossings zero.  Its law
\(\tau\) is fixed for this \(N\), and every entry has law
\(\mu\).  We record the closed set of those old charts
which lift to a legal full chart on \(q+N\).  It is compact
by projection.  This support condition persists under
ordinary parameter restriction of the \(N\)-chart, by
lifting the restriction with the first \(q\) sites fixed.
In particular, laws supported on such charts of unbounded
sizes with common marginal \(\rho\) at all entries certify
\(\rho\in K_q^0\).  The same conclusion holds if the
marginals converge uniformly to \(\rho\), by compactness
after restriction.

For each \(n\) append \(n\) physical segments in succession.
At each step apply the preceding assertion to the entire
current extreme prefix.  Keep the specified activation on
the new segment and its prescribed background.  All
crossings between these segments, and from the old prefix
to the segments, are zero.  On each segment retain only the
letters of \(I\) in its activation, giving \(n\) ordinary
markers.  Their response is the whole old chart \(C\).
Write \(\theta_n\) for this law of the array on \(I^n\).
Joint changes of several of these markers need not be a
single physical activation.

Here are the properties of this construction.  Each holds
with arbitrary fixed letters at the unused markers.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each old chart has law \(\tau\).  More generally the
law of any earlier chart is unaffected by all later fixed
letters.  This follows by the slice projection at each
actual prefix.
\item At any marker, proper lists of letters give
asymptotically independent copies of the whole chart on
any earlier set of markers, with their true marginals.
This follows by projecting the approximation on the
full physical prefix, using (i) for the later segments.
\item At each marker and each \(w\in W_N\), the joint law
of the \(m\) entries at that \(w\) is at distance at least
\(\eps_0\) from \(\mu^{\otimes I}\).  Indeed the activation
on this segment, with all other entries fixed as prescribed,
is one allowed template map in the entire tail after \(q\).
The final prefix is extreme and induces \(\mu\) on
the \(q\)-slices of this activation.  Indeed at the
current segment one may use any letter of the template,
even outside \(I\), and the other segments are kept at
their own specified activation assignments.  Successive
projection at these assignments gives the exact original
marginal.  All previously treated lists pass at this
map, by the preceding assertion on this segment and
projection, so \(J_*\) must fail.
\end{enumerate}
In (ii) make the errors tend to zero uniformly for every
fixed earlier size.  More explicitly, at a step of the
construction for \(\theta_n\) the current prefix is known.
There are only finitely many projections in (ii), including
all the earlier exteriors, and all the projections to the
old entries at \(w\) for all previously treated lists
in (iii).  Each projection on laws and the corresponding
product operation is continuous on compact spaces.  Thus one
may require errors below \(\min(1/n,\eps_0/2)\) in all
these projected metrics by choosing a sufficiently small
tolerance before the step.  The projections from earlier
prefixes are the same maps in every role of the new marker
by the zero crossing convention.

\section{Stationarity in distribution}

Use a countable ordered set of ordinary positions, each
with a default letter in \(I\).  The addresses are all
finite deviations from the defaults.  Restriction to a
finite ordered list of positions always allows any fixed
common exterior differing finitely from the defaults.
We call a random probability law on arrays
\emph{singleton stationary} if the distributions of its
restrictions depend only on the length of this list.
The same convention is used jointly for several random laws.
These requirements are equivalent to stationarity on all
cylinders of the joint measures obtained by sampling any
finite number of independent replicas given the laws.
Indeed products of integrals of continuous cylinder
functions determine a distribution on the compact space
of laws.  Consistent distributions of finite restrictions
give such a random law on any countable order with any
defaults.  One takes the projective limit of the random
restrictions along an exhaustion, then the consistent law
on the countable set of addresses.  We often use countable
dense orders without endpoints, with every letter dense
among the defaults.

\begin{lemma}\label{arity:stationary-input}
There is a singleton stationary random chart law \(\eta\)
of the responses \(C\) with properties \textup{(i)--(iii)}
above holding almost surely at every finite restriction,
with exact independence in \textup{(ii)}.
\end{lemma}

\begin{proof}
For a fixed set \(U\) of markers in \(\theta_n\) let
\(\eta_U(u)\) be the restricted law when the other markers
are fixed at \(u\).  This is a projection of \(\theta_n\).
Make \(u\) uniform and independent across those markers.
For a real test \(\phi\) bounded by one on the space of
restricted laws, put \(g(u)=\phi(\eta_U(u))\).
For disjoint sets \(D\) of unused markers the centered
spaces of functions of \(u_D\) are orthogonal.  Hence
\[
                 \sum_D\|\E[g\mid u_D]-\E g\|_2^2\le1 .
\]
For \(D\) uniformly chosen among the \(s\)-subsets outside
\(U\), \(s\ge1\), average a disjoint collection of maximum
size.  This bounds the expected squared norm by
\(1/\lfloor(n-|U|)/s\rfloor\).
For each specific \(u_D\) value the corresponding mean
squared discrepancy is at most \(m^s\) times this bound.

Fix a pool size \(M\), finitely many dimensions and finite
test lists at each dimension.  A uniform \(M\)-subset of
the \(n\) markers has, with probability tending to one, all
these discrepancies in the test expectations arbitrarily
small for every disjoint \(U,D\) inside it and every
assignment at \(D\).  Indeed use a random list of \(M\)
distinct indices, apply the preceding bound before sorting
to each pair of position subsets, and take a finite union
bound.  Read \(U\) in its actual order in the tests.
Within such a pool apply ordinary finite Ramsey to the
quantized unconditional expectations \(\E g\), obtaining a
large sublist on which these agree to the desired precision
at each tested size.  Here \(M\) can first be chosen as
large as the Ramsey requirement.

Project \(\theta_n\) to the sublist with all unused letters
sampled uniformly.  For every further restriction within
the list, with any common exterior, the tested distribution
of the restricted random law is as just estimated, by
taking \(D\) to consist of the additionally fixed letters.
Pass to increasing sizes, a countable determining family of
continuous tests and decreasing errors.  Compactness and a
diagonal limit give singleton stationarity.  The properties
of the projected laws are closed conditions on finite
restrictions, with the error in (ii) tending to zero.
They therefore hold almost surely as asserted.
\end{proof}

In particular every product grid obtained by taking a
proper list at each of any finite number of markers has
independent copies of \(C\) given \(\eta\), by successively
using the last marker.  A proper grid of later markers
likewise gives independent copies of an unrestricted
chart on earlier markers.  The entire old chart is one
response in both statements.

\section{A nonvanishing statistic}

Take \(\eta\) as above, and sample the response array from
it, writing \(X_{w,x}\) for the entry at \(w\) at ordinary
address \(x\).  At a marker \(b\), write \(x[b=j]\) for
the address with letter \(j\) there.  There is a fixed
finite nonempty set \(\mathcal H\) of tuples of continuous
real functions \(f_{a,j}\) on \(B_q\), \(a\in\mathcal H\),
\(j\in I\), with
\[
                   |f_{a,j}|\le1,\qquad
                    \int f_{a,j}\,d\mu=0 ,
\]
and a number \(c>0\) independent of \(N\), such that
\begin{align}
 Z_{a,w,x,b}&=\prod_{j\in I} f_{a,j}(X_{w,x[b=j]}),
 &d_{a,w,x,b}(\eta)&=\E_\eta Z_{a,w,x,b}, \notag\\
 \sum_{a\in\mathcal H}d_{a,w,x,b}(\eta)^2&\ge c .
 \label{arity:gap}
\end{align}
Indeed among laws with all proper marginals product, every
law different from the product has a nonzero such centered
moment.  Products of continuous functions determine a law,
and expanding about the means cancels all proper terms.
Use compactness on the closed set at distance at least
\(\eps_0\), and the preceding lemma.

Choose role \(1\) as the designated default for the moment.
At each \(w,x\) define
\begin{equation}\label{arity:empirical}
 L_{w,x}=\lim_{n\to\infty}\frac1n\sum_{b\in U_n}
             \sum_{a\in\mathcal H}d_{a,w,x,b}(\eta) Z_{a,w,x,b}
                     \quad\text{in } L^2 ,
\end{equation}
where \(U_n\) is any set of \(n\) distinct positions with
\(x_b=1\).  Work on a dense order as above.  The distinct
summands indexed by \(b\) have a common real off-diagonal
inner product under the joint law.  This follows by
restricting to the two positions with the indicated common
exterior.  The coefficients in the summands depend just
on the corresponding one-position restrictions.  Thus
any two long averages differ by a quantity tending to
zero in \(L^2\), by expanding the square.  This proves the
limit and its independence of the choice.  The coordinates
are bounded by \(|\mathcal H|\).

Write \(\eta^+\) for the conditional law given \(\eta\) of
the augmented array of \(X,L\).  It recovers \(\eta\) by
projection.  Its distribution is singleton stationary.
Indeed for any finite chart use the same earlier auxiliary
positions in \eqref{arity:empirical} throughout that chart
and all of finitely many replicas.  The finite approximations
are stationary by the common exterior convention.  Pass
to the limit on continuous cylinder tests.  The same proof
using the proper grid property on later markers shows
that \(\eta^+\) almost surely gives independent augmented
responses on each proper grid.  In the approximations the
entire earlier chart is available at every grid point, and
the coefficients are fixed given \(\eta\).  Conditional
product identities pass to the limit by bounded approximation.
Also, at every address, almost surely
\begin{equation}\label{arity:empirical-positive}
                           \E_{\eta^+} L_{w,x}\ge c
\end{equation}
by \eqref{arity:gap} and conditional expectation in
\eqref{arity:empirical}.  These facts do not require that
the conditional distribution of \(L\) be the same in
individual realizations of the random law.

\section{Passing from grids to entire columns}

By an entire column at \(b=j\) we mean all observations
with that letter, allowing every other marker to vary.  We
will use the following refinement of the law.

\begin{lemma}\label{arity:saturate}
There are jointly singleton stationary random laws
\((\eta^+,\Xi)\) with the prescribed distribution of
\(\eta^+\), such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\E[\Xi\mid\eta^+]=\eta^+\) as measures,
\item \(\Xi\) and \(\eta^+\) agree as probability laws on
every proper grid, including a single address,
\item under \(\Xi\) every proper set of entire columns at any
one marker is independent.
\end{enumerate}
The last two assertions hold almost surely.
\end{lemma}

\begin{proof}
First use finitely many sorts in succession, each a
countably infinite dense order without endpoints with
every default dense.  Require joint stationarity only
for increasing singleton embeddings preserving the sorts,
still with all common exteriors.  Impose (i) and (ii).
These are closed requirements on a compact space of
distributions of pairs of laws, since (i) can be tested
against continuous cylinders in \(\eta^+\).
The choice \(\Xi=\eta^+\) is admissible.

For each finite vector of sort sizes \(p\) take a
countable determining family of real continuous tests
\(\phi\) on the corresponding response arrays bounded by
one.  Maximize a sum, with strictly positive summable
coefficients, of
\[
           \E\left(\int \phi\,d\Xi|_p\right)^2 .
\]
Here any one restriction of the indicated sizes can be
used by stationarity.  The maximum exists by continuity.

In one sort insert a final position \(b\) after its whole
dense order and before the later sorts.  This extension is
defined by the consistent finite distributions.  All the
constraints still hold there, including (i), by testing on
finite restrictions.  Conditional on the two environments
\(\eta^+,\Xi\), sample an array from \(\Xi\).  At \(b\)
choose one proper list, with a distinguished letter \(j\).
Let \(Z\) denote the full column at \(j\) and \(V\) all
competing columns in the list.  On the order with \(b\)
removed take the new initial law to be \(\eta^+\) restricted
to \(b=j\), and the new refined law to be the conditional
distribution of \(Z\) given the two environments and \(V\).
The new initial law has the prescribed distribution and (i)
holds by successive conditioning.

We check (ii).  Let \(g\) be a bounded test of the
responses in one finite proper grid of \(Z\), centered
by its integral in the corresponding restriction of
\(\eta^+\).  Suppose it has nonzero integral against
a bounded environmental coefficient times a product of
bounded tests of the competing columns, one per column.
It suffices to use finite cylinders for these tests and
the coefficient, by bounded approximation.  Treat the
environmental part of \(g\) by using its specified
centering at the actual placement throughout.

We describe the repeated Cauchy--Schwarz operation in
detail.  At first there is one marked position, \(b\).
To remove a competing letter \(a\), process each marked
position present at the beginning of this step.  Put
a long ordered pool at the position being processed,
with unused letters \(a\).  At a varying member place
the current expression.  Drop the competing factors
which have letter \(a\) at this position, keeping all
environmental coefficients with the surviving factors.
The dropped factors are literally the same random
variables at all choices of the member.  All prescribed
restrictions of the environments in the surviving
expression move with their positions.  In particular
the centering of each \(g\) moves with its own grid.
By sorted stationarity the correlation is unchanged
at every choice.  Cauchy--Schwarz against the dropped
product bounds its squared modulus by a fixed multiple
of the mean square of the average of the surviving
expressions.  The diagonal contributes \(O(1/\text{pool
size})\).  The off-diagonal real parts are all the same
by ordered stationarity.  We obtain a nonzero integral
of two copies at distinct positions, conjugating the
second.  Even if the dropped product is empty the same
argument applies.  A surviving factor with letter \(u\)
now has the two placements
\[
                            (u,a),\qquad (a,u)
\]
at the twin positions.  Neither new position needs
processing again in this step.  All operations on
\(b\) and its copies use only finite distributions in
the indicated sort after the other tested positions
there.

For the letter currently removed, every descendant of its
original competitor has that letter at some old marked
position until it is dropped.  All surviving root tests
use letters different from the new letter just before
each step, so their placements stay distinct.  After
removing all competitors the remaining copies of \(g\)
and their conjugates therefore occupy disjoint grids
in one larger proper grid.  Indeed the new letters used
are all in the original proper list.  By (ii) for the
original pair these copies are independent and centered
conditionally on the two environments, since
\(\eta^+\) has the independent grid property.  All other
factors depend only on the environments.  This contradicts
the nonzero integral.  Testing a determining family
proves (ii) for the new pair.

For stationarity of the new pair, take two finite
placements with the same sort sizes, including any
specified outside defaults differing finitely from the
original ones.  There is an order isomorphism of the
remaining sorted universes taking one placement to the
other and preserving those exterior colors.  This follows
by the back-and-forth construction in the gaps, since
every default remains dense.  Extend by fixing \(b\).
By the original finite distribution rule, the full input
laws and sampled arrays agree in distribution under this
isomorphism, with the finite deviations relabeled.  The
entire competing observations are carried to one another.
Thus the conditional laws have the required distribution
as well.  Equivalently one can first condition on finite
exhaustions of the competing observations and pass to
the martingale limit.

At every restriction the mean square in the objective
has not decreased by conditional Jensen.  Suppose at
some size \(p\) with no positions of the chosen sort
the proper columns at the added \(b\) restricted to
this size fail to be independent with positive
probability under the refined laws before the change.
Then for some choice of \(j\), competitors and test
\(\phi\), the conditional integral of \(\phi(Z|_p)\)
given the environments and the restricted competitors
differs from its original integral on a set of positive
probability.  Otherwise successive conditioning would
give independence of the list.  This gives strict
increase in one summand, even before giving all of
\(V\), a contradiction.  The conclusion holds at every
placement using just one position of that sort, by
stationarity.  It holds for every sort.

Now take arbitrarily many sorts and use just one
position in each.  On increasing tuples of sorts
apply ordinary finite Ramsey to finite quantizations
of the distributions of the restricted pairs of
random laws.  Common exterior choices have no effect
on those distributions by sorted stationarity.  Let
the retained sizes tend to infinity and errors tend
to zero, testing all fixed sizes, and take a diagonal
limit.  The conditions (i) and (ii) persist, and
independence in (iii) on finite restrictions is a
closed condition on the individual laws.  We have
proved it on every retained tuple before the limit.
Pass to entire columns by exhaustion.
\end{proof}

\section{Incoming data}

Throughout the proof sample \(X,L\) from \(\Xi\) given
both random laws.  The joint law of \(\eta^+,X,L\) is
unchanged by Lemma~\ref{arity:saturate}(i).  Hence
\eqref{arity:empirical} still holds.  We include both
random laws in a single \emph{environment}, denoted
by \(\xi\) with a subscript for its restriction.  All
statements of conditional independence given \(\xi\)
refer to the sampling law \(\Xi\).

Let \(P=P^-+P^+\) be a countable reservoir of ordinary
positions with a cut, both parts densely ordered
without endpoints and with every default dense.  We
may insert further positions at the cut.  At one
inserted \(v\) with default \(1\), let
\[
 a_{a,w}(\xi_{P+v})=
       \E_\Xi\prod_{j\in I} f_{a,j}(X_{w,x[v=j]})
\]
using the default address \(x\).  In this formula only
the restriction to \(P+v\) is needed.  The corresponding
\(d_{a,w,x,v}\) uses the first environment as in
\eqref{arity:gap}.  Then
\begin{equation}\label{arity:eligible}
 \E\left[\sum_a d_{a,w,x,v}\, a_{a,w}(\xi_{P+v})
                       \,\middle|\, \xi_P\right]\ge c .
\end{equation}
Indeed, insert many such \(v\)'s, keeping every unused
one at \(1\).  All placements have the same conditional
mean against \(\xi_P\) by the common exterior rule,
first on cylinders.  Average the unconditioned products
with their \(d\)-coefficients and use
\eqref{arity:empirical}.  The resulting \(L_{w,x}\)
has mean at least \(c\) given \(\xi_P\) by
\eqref{arity:empirical-positive} and agreement on a
single address.  These calculations are valid on
orders extended at a cut as well, since every finite
second moment used to check \eqref{arity:empirical}
has the prescribed distribution.

Set \(\delta=c/(2|\mathcal H|)>0\), decreasing it if
necessary to make \(\delta<1\).  By the bounds by one,
\begin{equation}\label{arity:lower-bound}
   \Prob\{\max_a |a_{a,w}(\xi_{P+v})|\ge\delta
                                 \mid \xi_P\}\ge\delta .
\end{equation}
This holds almost surely for every old word \(w\).  We
need to keep this incidence estimate even though the
useful higher moments may occur at different extensions
for different words.

% --- arity2 ---
\chapter[Projections at ordered positions]{Conditional projections at ordered positions}
\label{arity:projections}

\section{Conventions for conditional arrays}

Here and below \(m\ge3\) and \(I=\{0,\ldots,m-1\}\).
The arguments in this chapter apply to any compact metrizable
response space and any singleton stationary random law in
the sense of Chapter~\ref{arity:chapter}, with independent
proper sets of entire columns conditionally on the law.
A second jointly stationary law, or other jointly stationary
coefficient data with the same restriction rule, may be
retained in the environment.  We always assume that the
conditional law of the sampled responses given the
environment is the indicated random law.  Thus the
conditional law of any subchart uses just the restriction
of the environment to it.  In particular an assertion about
that conditional law, proved almost surely in a smaller
chart, holds after passage to larger charts, for the
specified placements and exteriors.  We will use countably
many such assertions at a time.

At a cut of \(P=P^-+P^+\) as before, use \(P+B\) to
denote the order with an ordered list \(B\) inserted
between the two parts.  With \(B\) finite, a vertex
\(u\in I^B\) specifies all its letters.  Write \(D_u\)
for the response observations on \(P\) at this vertex,
including all finite deviations on \(P\).  In the law
conditional on \(\xi_{P+B}\) use complex spaces
\[
                         H_u=L^2(D_u),
           \qquad\langle f,g\rangle=\E f\overline g .
\]
We often omit the conditioning from the notation.  Each
\(H_u\) is the space of its actual marginal law, which can
depend on \(u\).  We allow tests with coefficients measurable
in the environment.  We also use \(D\) for a response
field on a specified order, writing \(\xi,D\) together
when keeping both the environment and the observations.

A \(b\)-line, \(b\in B\), varies \(b\) in \(I\) holding
the rest of \(B\) fixed.  Temporarily number the spaces
on a line \(H_j\), \(j\in I\), and put
\[
 \Lambda((f_j)_j)=\E\prod_j f_j,\quad
 M_l:\bigotimes_{j\ne l} H_j\longrightarrow H_l,\quad
 M_l\bigotimes_{j\ne l} f_j
       =\E\left[\prod_{j\ne l} f_j\,\middle|\,D_l\right].
\]
All tensor products of Hilbert spaces use the Hilbert
norm.  Proper independence makes the product of the
other \(m-1\) spaces an isometric tensor product and
\(M_l\) a contraction.  Its adjoint \(R_l=M_l^*\) is
conditional expectation onto their join.  In particular
\(\Lambda\) extends to all \(L^2\) inputs with absolute
value at most the product of their norms.  The slice
\(A:H_i\to H_q\), \(i\ne q\), fixing the other \(m-2\)
inputs of \(M_q\), is Hilbert--Schmidt with
\[
             \|A\|_{\mathrm{HS}}\le
                          \prod_{j\ne i,q}\|f_j\|_2 .
\]
Indeed condition the product of the fixed inputs onto the
independent pair \(D_i,D_q\).  Its \(L^2\) norm is at most
the indicated bound and it is an integral kernel for the
slice.  The adjoint is the reverse slice with conjugated
parameters.

All conditional spaces and maps used here can be tested
by a countable list of continuous cylinders, with complex
rational linear combinations, dense on every marginal.
The matrix entries are measurable.  One can use
Gram--Schmidt on the list, skipping zero residuals, to
obtain measurable orthonormal bases.  Conditional
expectations in restricted probability laws likewise
have measurable versions, by finite generating
partitions and martingale convergence.  A conditional
identity proved by testing against bounded environment
functions and a countable determining list holds in
almost every individual law.  For moving positions in
such proofs we approximate in joint \(L^2\) by bounded
cylinders of the appropriate restricted environment
and observations.  They may be taken with the original
uniform bounds for bounded tests.  Their errors are
unchanged upon any permitted transport, by stationarity
of the joint laws.  All subsequent bounded-approximation
arguments use this convention.

\section{Disjoint extensions}

\begin{lemma}\label{arity:independent-cuts}
Insert disjoint successive copies of an ordered block \(B\)
at a cut, with the same defaults.  Retain at each copy
the environment and response observations on \(P\) and
that copy, with all the other copies at default.  The
resulting states are conditionally independent and
identically distributed over \((\xi_P,D_P)\).
The same holds for the environments alone over \(\xi_P\).
One may keep extra positions in the base if a dense
reservoir of each default remains immediately to at
least one side of the insertion cut.  It suffices here
that the positions of each default are cofinal on
that side.  The assertion allows countable blocks and
also a finite succession of blocks of different types,
with the respective conditional laws in place of a
common one.
\end{lemma}

\begin{proof}
For a bounded cylinder test of a single block state
average over a long succession of copies.  The real parts
of the off-diagonal inner products are constant for
distinct placements.  Compare with an equally long
succession using positions of matching defaults in the
reservoir, beyond the finitely many used ones towards
the cut.  The two averages differ by \(o(1)\) in \(L^2\),
by expansion of the square.  The latter average is in
the base field.  The former has the same projection
onto that field as the original test, by pairing with
base cylinders.  Hence it converges in \(L^2\) to that
projection.  In a joint moment with several disjoint
blocks use a separate successive long interval for
each, in the specified order.  Averaging independently
over these intervals leaves the moment unchanged and
gives the product of the conditional means in the
limit.  One can insert as many positions as required
by the projective convention.  Bounded approximation
proves the remaining assertions.
\end{proof}

For example if \(h_B\) is a bounded function of
\(\xi_{P+B}\) and \(D_P\) and \(B'\) is a successive
copy, then
\begin{equation}\label{arity:copy}
 \E h_B\overline{h_{B'}}=
       \|\E[h_B\mid \xi_P,D_P]\|_2^2 .
\end{equation}
In particular this is positive whenever \(h_B\) pairs
nontrivially with a test from the base.

\section{Moving fixed positions}

We give the projection details needed when enlarging the
old space.  A position given a fixed letter in a test
can be retained as a common exterior position, with this
letter as its new default.  A finite change of defaults
does not change the set of addresses.

\begin{lemma}\label{arity:projection}
Consider one line at \(b\) with old positions \(P\).
Add positions, at their fixed defaults for the embedding
of the old responses, allowing them to vary in the
enlarged responses.  Suppose that any finite list of the
added positions can be moved into \(P\), to positions of
matching defaults, preserving the order with respect to
\(b\) and any prescribed finite set of old positions.
Then \(M_l\) on the old inputs is unchanged in the
enlarged system and \(R_l\) on the old space is unchanged
as a tensor in the enlarged system, for every \(l\).
\end{lemma}

\begin{proof}
For \(R_l\) take a bounded old test in role \(l\) and
subtract its conditional projection onto the other
old roles, using the old environment.  Test against
bounded cylinders in the other enlarged roles and
arbitrary bounded functions of the enlarged environment.
Approximate the residual in its own restricted fields,
and the environmental coefficients by cylinders.  Move
the added positions used by the opposing cylinders into
the old reservoir as stated.  The residual approximants
are literally unchanged.  By the common exterior rule
the integrals are unchanged, and all opposing cylinders
are now on the old positions, including their environment
coordinates.  Orthogonality of the residual in that
system gives a bound tending to zero with the
approximation errors.  This proves the asserted
conditional identity.  The proof for \(M_l\) is the
same with the two groups interchanged.  Use the
contractions for passage to all inputs.
\end{proof}

For a single line one can first restrict all other
axes to their prescribed values and erase them in using
this lemma.  In particular if several positions occur
consecutively at a cut and just one is varied, further
positions on either side can be moved to the corresponding
side in \(P\).  The identity is about the actual restricted
law, so holds even when the added positions were originally
part of a larger configuration of tests.

For two positions \(b,c\) at a cut write \(M^b_{p,q}\)
for the map at \(b\) with output at \((p,q)\) and \(c\)
held at \(q\), and similarly for \(M^c_{p,q}\).
We may vary arbitrary old positions on both sides of
the cut.  We use only such configurations as admit
the movement in Lemma~\ref{arity:projection} of either
one of the two positions while retaining the other.

\begin{lemma}[Mixed medial identity]\label{arity:medial}
For all \(p,q\), on the inputs in the opposite rectangle
\(\{(j,l):j\ne p,\ l\ne q\}\), with tensor factors
ordered accordingly,
\begin{equation}\label{arity:mm}
 M^c_{p,q}\bigotimes_{l\ne q} M^b_{p,l}
             = M^b_{p,q}\bigotimes_{j\ne p} M^c_{j,q}.
\end{equation}
\end{lemma}

\begin{proof}
Project a test at \((p,q)\) onto the opposite rectangle.
First give all the columns with \(c\ne q\), including every
\(b\)-value.  By Lemma~\ref{arity:projection} the result
is \(R^c_{p,q}\) of the test, using just \(b=p\).
The columns are conditionally independent, so projecting
in each onto the required \(b\)-values gives the adjoint
of the left hand side.  The same projection in the reverse
order gives the adjoint of the right hand side.
\end{proof}

\section{Products on independent fields}

A finite family of distinct assignments to a finite list
of positions is said to \emph{admit proper cuts} if it
can be separated by a decision tree querying one new
position at a time, with at most \(m-1\) letters at each
node.  The position queried can depend on the answers
to earlier queries.  All leaves can be completed to
full assignments by querying the remaining fixed
letters.  We include all variations of a specified
old reservoir in the field at each leaf.

\begin{lemma}\label{arity:tensor}
Take \(b\) at the cut and such an assignment family
on positions to its right.  For every leaf retain the
full system on the old reservoir and \(b\), with the
other positions set in common, at the indicated assignment.
These systems are independent given the environment.
In each role of \(b\) their joint \(L^2\) space is the
tensor product of the respective leaf spaces.  On these
products every \(M_l\) at \(b\) takes values in the
product for role \(l\) and equals the tensor product
of the intrinsic leaf operations, even if the enlarged
system includes all variations at the leaf positions
and extra positions to their right or in the gaps.
Here we require old positions of every default cofinal
just to the left of \(b\).  Fixed other axes may first
be restricted as above.  The statement also holds for
one leaf at a common setting of extra positions.
\end{lemma}

\begin{proof}
Independence follows at each successive proper cut,
since full columns are independent including all
variations of \(b\).  Testing \(M_l\) on the output
product proves the asserted tensor formula there by
this independence.

To prove the range assertion, take a bounded test in
the enlarged output role and subtract its conditional
projection onto the output leaf product.  This residual
can be approximated with the environment restricted to
\(b=l\), since it uses only that column and its law.
Test against products of input leaf tests and enlarged
environmental coefficients.  Approximate by cylinders,
and move \(b\) in the opposing tests and coefficients to
an unused \(l\)-default position of the old reservoir
on the left, beyond all used positions there.  Put
\(b=l\) in common.  The residual approximants are
unchanged and the integral is unchanged by ordered
stationarity.  Each input test now belongs to the output
leaf product, as the moved position is one of the old
positions free in every leaf.  Orthogonality and passage
to the limit prove the claim.
\end{proof}

In particular a slice with parameters in the leaf
products and its adjoint preserve the corresponding
products, by the two orientations.  For pure tensor
parameters their restrictions are tensor products
of the individual slices.  The argument works with
the order reversed if the free positions required
for the move are on the right.

\section{One-position tests with a transverse axis fixed}

Here is another consequence of movement that will
handle many probes referring to the same actual line.
Place probes at a later cut with a free old reservoir
on both sides of this later cut.  There may be an
earlier line \(v\) held in place.  At the probes use
a common default.
One may include arbitrary additional positions at the
same cut with their own defaults.  We include them
in the full fields below, and use the matching
defaults for their movements in finite tests.
Write \(\mathcal Y\) for the old
environment together with all the old observations
in scope.  For each new probe \(i\), write
\(\mathcal Y_i\) for these data with the probe also
allowed to vary, retaining the corresponding enlarged
environment.  We have a smaller observation field
\(\mathcal X\) with the whole old environment, and
the analogous one-probe and full fields
\(\mathcal X_i,\mathcal X_{\rm all}\), containing
the respective whole environments.  The smaller
fields are obtained by taking a specified subset
of roles of \(v\), or no observations, and retaining
all corresponding old variations.  We also allow the
smaller fields to retain only the old observations
with the probes at their common default.  In each
case
\(\mathcal X_i\subseteq\mathcal Y_i\), and the
larger fields contain the smaller fields.

\begin{lemma}\label{arity:singleton}
For distinct probes, bounded \(g_i\in\mathcal Y_i\), and
\(g_i'=\E[g_i\mid\mathcal Y\vee\mathcal X_i]\), we have
\[
 \E\left[\prod_i g_i\,\middle|\,
                 \mathcal Y\vee\mathcal X_{\rm all}\right]
       =\prod_i g_i',
 \qquad
 \E[g\mid\mathcal X_{\rm all}]=\E[g\mid\mathcal X]
                           \quad(g\in L^\infty(\mathcal Y)).
\]
Consequently the projection of the product onto
\(\mathcal X_{\rm all}\) is obtained by averaging
the product of the \(g_i'\) in the old data
\(\mathcal Y\) with the law given \(\mathcal X\).
It is a function of just the smaller one-probe states,
with the same formula for every relative order of the probes.
\end{lemma}

\begin{proof}
Replace one factor at a time.  Test
\(g_i-g_i'\) against bounded tests of \(\mathcal Y\)
and \(\mathcal X_{\rm all}\) and the other individual
factors.  After cylinder approximation move all
finitely used probes except \(i\) into the old
reservoir on their respective sides of \(i\), with
matching defaults and respecting the finite order.
This leaves the approximants to the residual unchanged.
The opposing tests from the smaller field now use
only \(\mathcal X_i\), and the other individual factors
now use only \(\mathcal Y\).  This gives zero by
orthogonality, up to errors tending to zero.  The
second assertion uses the same argument moving all
the probes into the old reservoir.

For the last assertion approximate the \(g_i'\) by
sums of products of tests of \(\mathcal Y\) and
\(\mathcal X_i\).  The second assertion permits
the indicated integration for each summand.  The
one-probe states are conditionally iid over the old
data by Lemma~\ref{arity:independent-cuts}, so both
the formulas and their \(L^2\) limits use the same
law in every order.
\end{proof}

% --- arity3 ---
\chapter[Diagonalizing the conditional joining]{Diagonalizing the conditional joining}
\label{arity:diagonal-ch}

\section{A compression at two transverse lines}

For a conditional line as in Chapter~\ref{arity:projections}
let \(S_i\subseteq H_i\) be the closed span of the outputs
of \(M_i\).  It is closed under conjugation.  Its orthogonal
complement gives zero at this leg against arbitrary inputs
in the other legs.  For fixed \(i\ne q\), use all slices
\(A:H_i\to H_q\) fixing the remaining \(m-2\) inputs.
Write \(\mathcal L\) for the complex linear span of
\(A(a)^*A(a')\) with real parameter tuples \(a,a'\) and
\(\mathcal D\) for the norm-closed algebra they generate
without adjoining the identity.  It is an adjoint-stable
algebra of compact operators, stable also under complex
conjugation.  Using complex parameters gives the same
linear span.  Its support, the closed span of all its ranges,
is \(S_i\).  Indeed the simultaneous kernel of the positive
products \(A(a)^*A(a)\) is exactly the orthogonal complement
of \(S_i\).

Consider two positions \(b,c\) in the configuration of
Lemma~\ref{arity:medial}.  Use the \(b\)-slices from
\(i\) to \(q\) at each \(c\)-value \(j\), denoting them
by \(A_j\) and the corresponding spaces of operators
by \(\mathcal L_j,\mathcal D_j\).  For every output \(l\)
of the \(c\)-joining one has
\begin{align}
 M^c_{q,l}\Big(\bigotimes_{j\ne l} A_j(a_j)\Big)
             &= A_l(d) M^c_{i,l}, \notag\\
 d_r &=M^c_{r,l}\Big(\bigotimes_{j\ne l} a_{j,r}\Big)
                              \quad(r\notin\{i,q\}).
 \label{arity:slice-medial}
\end{align}
This is \eqref{arity:mm} with the indicated parameters.
For real parameters the reverse orientation gives the
corresponding identity for the adjoint slices, with the
two roles interchanged.  Composing, and expanding linear
combinations separately at each \(j\), gives for arbitrary
\(X_j\in\mathcal L_j\) some \(Z_l\in\mathcal L_l\) with
\begin{equation}\label{arity:intertwine}
 \begin{split}
 M^c_{i,l}\Big(\bigotimes_{j\ne l} X_j\Big)
         &=Z_l M^c_{i,l},\\
 M^c_{i,l}\Big(\bigotimes_{j\ne l} X_j^*\Big)
         &=Z_l^* M^c_{i,l}.
 \end{split}
\end{equation}
In the second equality the parameters in the products
are interchanged and the coefficients conjugated.

\begin{lemma}\label{arity:compression}
For each \(j\in I\) select an irreducible reducing
subspace \(U_j\) in the support of \(\mathcal D_j\).
If the \(c\)-joining at \(b=i\) is nonzero on these
spaces then all of them are one dimensional.
\end{lemma}

\begin{proof}
Recall first that each support admits an orthogonal
decomposition into such spaces.  On a nonzero reducing
subspace of the support there is a nonzero compact positive
element of the restricted closed algebra, hence a finite
rank nonzero orthogonal projection in it by spectral
calculus.  Take one of minimal positive rank.  Its
compression of the algebra is scalar by minimality,
using spectral projections of self-adjoint compressions.
On the cyclic space of a unit vector from its range
it thus has rank one.  That cyclic space is irreducible,
since a reducing projection there must fix or kill the
cyclic vector.  Now take a maximal orthogonal family
and use the same argument on the complement.  The
restricted algebra here can equivalently be replaced
by its norm closure.

For any \(l\) compress \(M^c_{i,l}\) from
\(\bigotimes_{j\ne l}U_j\) to \(\overline{U_l}\), using
pointwise conjugation for the latter subspace.  This gives
a nonzero operator \(T\).  The output subspace also reduces
\(\mathcal D_l\).  By \eqref{arity:intertwine}, \(T^*T\)
commutes with every product of the \(X_j\) on the indicated
input spaces.

On each input space take a positive injective compact
operator \(B_j\) in the norm closure of the restricted
linear span \(\mathcal L_j\).  A sum with sufficiently
small positive weights of \(A_j(a)^*A_j(a)\) for a dense
sequence of real parameters works by the support assertion.
Single out one factor \(k\) and diagonalize the product of
the \(B_j\) on the other factors, with positive eigenvalues
\(\lambda_u\).  An operator entry \(V\) of \(T^*T\) in
this decomposition satisfies
\[
                        V X=t X V
         \qquad(X\in\mathcal L_k|_{U_k})
\]
for a fixed positive ratio \(t\) of two eigenvalues.
The adjoint stability implies that \(V^*V\) and \(VV^*\)
commute with this family.  Hence each is scalar by
irreducibility.  If \(V\ne0\) it is a scalar multiple
of a unitary, and the norm equality for a nonzero \(X\)
gives \(t=1\).  Thus \(V\) is scalar.  It follows that
\(T^*T\) is the identity in factor \(k\) tensored with
an operator on the rest.  Doing this in every factor
shows it is scalar.

Consequently \(T\) is a scaled isometry.  Fixing unit
inputs in all but one factor now gives a scaled isometry
which is Hilbert--Schmidt by the slice estimate.  Each
input dimension is therefore finite.  Apply this in
every orientation to get, for \(d_j=\dim U_j\),
\[
                         \prod_{j\ne l} d_j\le d_l
                                 \quad(l\in I).
\]
Multiplication and \(m\ge3\) give \(d_j=1\) for all \(j\).
\end{proof}

\section{The duplication argument}

We need to apply the compression even when some
\(b\)-leg supports are small.  Here is a procedure
which produces a \(c\)-joining with every leg in
the required \(b\)-support.

Retain a finite ordered list \(B\) at the cut, with root
assignment \(s\in I^B\) as its defaults.  Write \(h_B\)
for a bounded function of \(\xi_{P+B}\) and the old
responses \(D_P\) at \(s\).  Suppose that in the conditional
law its response function belongs to the supported space
of the first axis of \(B\) in role \(i\), the corresponding
root value.  Suppose also
\[
                \E h_B\overline{f(D_P)}\ne0
\]
for some old test \(f\).  We can use the same argument
with an extra old coefficient in \(\xi_P\).

For an ordering \(a_1,\ldots,a_{m-1}\) of the letters
other than \(i\) define finite sets of strings
\(\mathcal P_t(u)\) starting at the one string \((u)\)
in \(\mathcal P_0(u)\).  At step \(t\) replace each
letter \(x\) by
\[
                         (x,a_t)\quad\text{or}\quad(a_t,x)
\]
independently in every position, taking all the resulting
strings.  For \(u\notin\{a_1,\ldots,a_t\}\) the choices
give distinct strings.  Indeed deleting the newly inserted
letters recovers the previous string and the positions
of insertion.  For \(u=i\), every letter in \(I\)
occurs at the first coordinate of some string in
\(\mathcal P_{m-1}(i)\).

\begin{lemma}\label{arity:duplicate}
Insert a new first position \(c\) immediately after
\(B\) and \(2^{m-1}-1\) further positions \(T\) after
\(c\), all at the same cut.  For \(j\in I\) take the
strings of \(\mathcal P_{m-1}(i)\) with first letter \(j\),
and read their remaining letters at \(T\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each \(j\) these assignments admit proper cuts.
For \(j=i\) they use at most \(m-1\) letters altogether.
\item Let \(G_j\) be the product, over the strings in this
branch, of the transported \(h_B\), each taken either
unchanged or conjugated as specified by the construction
below.  Transport uses the indicated string on \(c,T\)
in common, for the environment as well as the responses.
Then the conditional \(c\)-joining of the \(G_j\), with
\(B=s\), is nonzero on an event of positive probability.
The old response space for this joining allows \(T\)
to vary.
\end{enumerate}
The conclusion remains valid with arbitrary extra
reservoirs inserted after \(c\), in particular dense
gaps around all members of \(T\), using common defaults
there in the displayed tests.
\end{lemma}

\begin{proof}
For the first assertion we verify by induction that
for \(\mathcal P_t(i)\), after prescribing any one
coordinate, the rest can be queried with at most \(t\)
possibilities per node.  It holds at \(t=0\).  Query
the sibling of the prescribed coordinate.  It is
forced to \(a_t\) or has at most \(t\) old values.
This determines the corresponding coordinate of the
previous string.  Whenever the induction tree would
next ask for an old coordinate with at most \(t-1\)
values, ask for its first child, allowing also \(a_t\),
and then its sibling, which is forced or has at most
\(t-1\) values.  Fixed remaining coordinates can
be queried as well.  This verifies the induction,
including the first step where there is no remaining
old coordinate to query.  Every string has just one
occurrence of \(i\), proving the additional assertion.

By \eqref{arity:copy} the pairing of \(h_B\) with its
copy at a later list \(B'\) is positive.  Expand the
second copy using its supported leg at the first
position \(c\) of \(B'\).  More explicitly, its
conditional function is a limit of sums of outputs
\(M_i\) applied to products of bounded old cylinder
tests with coefficients in \(\xi_{P+B'}\).  The
approximation can be made in joint \(L^2\).  One
may choose successively accurate sums from a countable
list measurably in the restricted law, then keep only
a sufficiently long finite part of that list, using
zero on the remaining event.  The bounded function
being approximated makes the last error small.

Given the entire environment, \(h_B\) is a test of
the old responses at the root of \(B'\).  Thus in the
pairing we may undo the conditional expectation
defining the second output.  By approximation and
expansion we obtain a nonzero integral of \(h_B\),
one bounded old cylinder test in each competing
role of \(c\), and a bounded environmental coefficient.
The other positions of \(B'\) occur only in this
coefficient or at common defaults.

Eliminate the competing letters in the chosen order
by the Cauchy--Schwarz operation from
Lemma~\ref{arity:saturate}.  In each step process
every position present at its start, beginning with
the one position \(c\) in the first step.  The
competing factors fixed at \(a_t\) there are identical
at all placements in an ordered pool with preset
\(a_t\).  Retain all environmental coefficients,
moving them with the surviving factors.  The pool
argument gives a nonzero integral at two distinct
positions, using the indicated two copies and conjugating
the second.  This applies also to \(h_B\) with full
old dependence by the ordered placement rule on the
countable restrictions.  It uses the same original
positions of \(B\) in both copies.  The descendants
of the current competitor disappear by the time all
old positions of the step have been processed.
All other surviving roots have the strings specified
in the recursion, with the inherited conjugations.

Only the factors from \(h_B\) and the environmental
coefficients remain after the last step.  Condition on
the environment.  The product of the \(G_j\) has
conditional expectation depending just on the indicated
restriction, since the remaining extra positions of
\(B'\) are fixed in all of its observations.  This
expectation must be nonzero with positive probability.
Adding the extra reservoirs preserves this conditional
expectation on the restricted tests, which proves the
last assertion.
\end{proof}

\section{Scalar subspaces and matched lines}

\begin{lemma}\label{arity:commutative}
For a single line at a cut, almost surely every
slice-product algebra \(\mathcal D\) is commutative.
\end{lemma}

\begin{proof}
Otherwise for some orientation at a marker \(b\)
the commutator \(C=XY-YX\) of two slice-products
is nonzero with positive probability.  By continuity
one may take a specified pair of deterministic
bounded real cylinder parameter lists, and a bounded
old cylinder \(f\) with \(\E\|C f\|_2^2>0\).
Take \(h=C^*C f\) at the corresponding input role
\(i\).  It is bounded, since each slice and its adjoint
has a conditional product formula with bounded
parameters.  It belongs to the support and is
orthogonal to every simultaneous eigenvector of the
slice-products, since \(C\) kills such vectors.

Apply Lemma~\ref{arity:duplicate} with \(B=\{b\}\)
and \(h_B=h\).  Include a dense interval with all
defaults dense immediately between \(c\) and \(T\),
as allowed by that lemma.  In each \(c\)-branch consider the
\(b\)-algebra on the extended old space, at the
same input and output roles used to define \(C\).
The product \(G_j\) lies in its support.  Indeed
the independent leaf spaces have the tensor rule
of Lemma~\ref{arity:tensor}.  The product of their
supported spaces is in the ambient supported space,
by taking spans of products of intrinsic outputs.
All the factors of \(G_j\) belong to the indicated
leaf supports, including conjugated factors.

We show that \(G_j\) is orthogonal to every
simultaneous eigenvector in the ambient support.
Project such a vector first onto the leaf product
and then onto the tensor product of the individual
supported spaces.  The result has the same pairing
with \(G_j\).  If nonzero it is an eigenvector for
each pure tensor of intrinsic slice-products.  In
fact these are restrictions of ambient slice-products
by Lemma~\ref{arity:tensor}, and the corresponding
projections commute with those products and their
adjoints.  Use on all but one leaf positive injective
compact operators from the norm-closed linear spans
as in Lemma~\ref{arity:compression}.  Contract the
projected vector against eigenvectors of these
operators on those leaves.  Every resulting nonzero
vector is a simultaneous eigenvector on the singled-out
leaf, since the other eigenvalues are positive.
It is orthogonal there to \(h\) or \(\overline h\)
transported to that leaf.  This proves the assertion
by completeness of the eigenvectors.

Thus each \(G_j\) lies in the sum of the irreducible
copies of dimension greater than one.  But
Lemma~\ref{arity:compression} applied to \(b,c\)
annihilates every product from these spaces in the
\(c\)-joining, hence the entire product by continuity.
The two axes are adjacent at a cut, with free old
reservoirs immediately on both sides.  This contradicts
Lemma~\ref{arity:duplicate}.
\end{proof}

\begin{theorem}\label{arity:diagonal}
In almost every conditional law on one line there are
orthonormal systems \((e_{j,a})_a\) of unit vectors
spanning \(S_j\) and nonzero numbers \(c_a\) with
\(|c_a|\le1\), such that
\begin{equation}\label{arity:expansion}
          \Lambda((f_j)_j)
                      =\sum_a c_a\prod_j\langle f_j,e_{j,a}\rangle .
\end{equation}
The lines of the vectors and their matching into
tuples are intrinsic.  Conjugation permutes the
matched tuples.  The constant lines form one tuple.
All lines, representatives and matchings may be
listed measurably in the conditional law.  For
every matched tuple
\begin{equation}\label{arity:rank-one}
 \begin{split}
 M_l\Big(\bigotimes_{j\ne l}e_{j,a}\Big)&=c_a\overline{e_{l,a}},\\
 R_l e_{l,a}&=c_a\bigotimes_{j\ne l}\overline{e_{j,a}},
       \qquad \|e_{l,a}\|_\infty\le |c_a|^{-1}.
 \end{split}
\end{equation}
\end{theorem}

\begin{proof}
We give the linear algebra in an individual conditional
law.  Between two legs choose all slices \(A\).  By
commutativity use a common orthonormal eigenbasis
\((e_n)\) of the first support for the products
\(A^*A'\).  For distinct \(n\) the spaces spanned
in the second leg by the \(A e_n\) are orthogonal.
On the space for \(n\), each \(A(A')^*\) acts as
the rank-one matrix with vectors \(A e_n,A'e_n\),
since all slices annihilate the first kernel.
Commutativity for the reverse orientation implies this
space has dimension one.  Indeed two independent
outputs would generate all rank-one matrices on
their span, by taking linear combinations.
Write its unit spanning vector as \(\overline{f_n}\).
Thus in the first two legs the only nonzero pairs
of basis inputs are \(e_n,f_n\).  These lists span
the respective supports by definition.

Fix \(f_n\) in the second leg to isolate \(e_n\).
The slices from the first to any remaining leg with
this parameter now have common one-dimensional
input support.  Their products on the output side
are rank-one matrices as above, so all outputs are
collinear.  In each remaining leg there is therefore
a single unit input line for index \(n\) beyond which
the contraction vanishes.  These lines in any one
leg are orthogonal for different \(n\).  Otherwise
two slices isolating distinct indices via the second
leg would have as their product \(A^*A'\) a nonzero
off-diagonal rank-one operator on the first leg.
This contradicts normality.  Taking spans gives
exactly the remaining supports.  This proves
\eqref{arity:expansion}, with absolute convergence
by Bessel and Hölder.  The bound on \(c_a\) follows
from the contraction.

In each leg the projection onto any one of the
listed lines occurs, up to a positive scalar, as
a single \(A^*A\), using the matched inputs in
the other \(m-2\) slots.  There is at least one such
slot.  Thus the lines are intrinsic, and conjugation
preserves the lists and matchings by the reality of
the law.  The constant tuple is recovered by using all
constant parameters, since the two remaining roles
are independent.  The two identities in
\eqref{arity:rank-one} follow from the expansion
with the indicated inner product convention.  For
the bound split the \(m-1\) inputs of \(M_l\) into
two nonempty groups.  Each group has conditional
squared product norm one given role \(l\), by proper
independence.  Use conditional Cauchy--Schwarz.

For measurability take a countable dense family of
complex slice parameters and a summable positive
combination of the \(A^*A\), rescaling each term to
norm at most one.  Almost every choice of independent
continuous positive coefficients within fixed summable
upper bounds distinguishes all the nonzero lines in
each law.  Indeed their eigenvalue lists are distinct
by the line projections just exhibited, and there
are at most countably many pairs.  This is a measurable
condition by the ordered eigenvalues of a compact
positive operator, or finite-rank approximation in
the measurable orthonormal coordinates.  Fubini
fixes a deterministic choice valid almost surely.
Order the nonzero eigenvalues and take normalized
projections of the first nonannihilated generating
cylinders to obtain measurable representatives.
The nonzero coefficients then determine the matching.
The construction can be used on countably many
specified spaces.
\end{proof}

\begin{remark}
We use the single-line conclusion with any auxiliary
fixed exterior positions omitted first.  It also holds
in systems enlarged by a countable reservoir after
the cut if positions of every default remain
cofinal at the cut on both sides.  One can
ensure cofinality on both sides by placing a dense
gap before the added positions on the right.  In
particular in Lemma~\ref{arity:duplicate} we will
include such a gap between \(c\) and \(T\).  With
this convention \(b,c\) are adjacent at the cut
when both are retained, and either one after fixing
the other is a single line as above.
\end{remark}

% --- arity4 ---
\chapter[Compatible line systems]{Matching across several positions}
\label{arity:cubes}

\section{Projection and overlap}

Throughout this chapter the indicated axes at a cut are
consecutive, with no other varying positions between them.
The old reservoir on both sides is densely ordered with all
defaults dense.  We can also use any configurations for
which the preceding mixed and single-line assertions hold.
A \emph{matched tuple} refers to the lines of an index
in Theorem~\ref{arity:diagonal}.  A choice of unit vectors
on them changes the coefficient only by a phase.

We will use repeatedly that if
\[
                    \bigotimes_{j\ne l} u_j
         \ \in\ \overline{\operatorname{span}}\left\{
                  \bigotimes_{j\ne l} e_{j,a}:a\right\}
\]
is nonzero, it belongs to just one displayed line.  Indeed
each \(u_j\) belongs to the indicated supported space,
and in these bases the support of the simple tensor is
the Cartesian product of the supports of its factors.
With at least two factors this can lie in the diagonal
only for a singleton index.

\begin{lemma}[Projection of a matched tuple]\label{arity:simple}
Suppose for each role \(j\) of an ambient line there is
an intrinsic observation subspace \(H'_j\) in that role.
Suppose \(M_l\) of inputs from these subspaces lies in
\(H'_l\) and gives the intrinsic operation, for all
\(l\), and both systems have the diagonal expansion
\eqref{arity:expansion}.  Let \((e_j)\) be an ambient
matched tuple of unit representatives with coefficient
\(c\).  If one \(e_j\) pairs nontrivially with one
intrinsic supported line there, then \emph{every}
\(e_l\) projects to a nonzero multiple of the corresponding
partner in the intrinsic tuple.
\end{lemma}

\begin{proof}
Write \(u_j\) for the projections.  Testing against
intrinsic inputs in \eqref{arity:rank-one} gives, for
each \(l\),
\begin{equation}\label{arity:simple-projection}
                   R_l' u_l
                       =c\bigotimes_{j\ne l}\overline{u_j}.
\end{equation}
The left side at the specified leg is nonzero, so every
\(u_j\ne0\).  The preceding simple tensor observation
in every orientation puts every \(u_j\) on an intrinsic
line, with no orthogonal remainder.  The identities show
that the indices match.  The initial pairing identifies
the tuple.
\end{proof}

For the independent products of Lemma~\ref{arity:tensor}
the intrinsic expansion is the tensor product of the
leaf expansions.  Its supported lines are exactly the
products of individual supported lines, and its
coefficients are the corresponding products.  This
follows first on pure tensors, then by density and
the contraction bound.

\begin{lemma}[Positive slices]\label{arity:positive-slice}
At a \(b,c\) grid let \((e_j)_{j\in I}\) be unit
representatives of a matched \(c\)-tuple in the row
\(b=i\).  For the \(b\)-slices from \(i\) to one
fixed \(q\ne i\), let \(P_j\in\mathcal L_j\) be
positive with \(P_je_j\ne0\) for all \(j\).
Then each \(P_je_j\) is proportional to \(e_j\).
In particular if each \(e_j\) pairs nontrivially
with a \(b\)-line there, it is that line.
\end{lemma}

\begin{proof}
By \eqref{arity:intertwine} and its adjoint, the
tensor product of the \(P_j\) for \(j\ne l\)
maps the range of \((M^c_{i,l})^*\) into itself.
This range contains \(\bigotimes_{j\ne l} e_j\)
by \eqref{arity:rank-one}, using the conjugate tuple.
It is contained in the span closure of the corresponding
matched tensors.  The image is a nonzero simple tensor
and has nonzero pairing with the original one by
positivity.  Hence it lies on the same line.  Vary
\(l\), and then use the rank-one projections realized
by the indicated slice-products.
\end{proof}

Here is a consequence about two sets of incident lines
on the same old probability space.  This will be used
even for conditional laws obtained by further refinement.

\begin{lemma}[Incident lines]\label{arity:incident}
Fix the root value \(i\) of an inserted position.
For almost every \(\xi_P\) there is a single countable
orthonormal list on \(D_P\) such that almost surely over
the incident environment \(\xi_{P+b}\) every matched
line in that role is a line of the list.
\end{lemma}

\begin{proof}
Two independent draws of the lists given \(\xi_P\)
are realized by two successive positions \(b,d\) with
default \(i\), by Lemma~\ref{arity:independent-cuts}.
Suppose with positive probability two lines are neither
equal nor orthogonal.  Choose projections \(P_0,Q_0\)
onto such lines for \(b,d\) measurably.  They fail
to commute.  For a suitable bounded old cylinder \(f\)
the root function
\[
                h=P_0Q_0(1-P_0)Q_0P_0 f
\]
has \(\E h\overline f>0\), since the expectation is
the mean squared norm of \((1-P_0)Q_0P_0 f\).
Use zero when the projections are unavailable, and
restrict to positive probability where the selected
vectors have uniformly bounded representatives, which
is possible by \eqref{arity:rank-one}.  Thus we can
take \(h\) bounded.

Apply Lemma~\ref{arity:duplicate} at \(B=(b,d)\).
At each branch \(j\) the product \(G_j\) has the form
\[
                  P_j Q_j L_j Q_j P_j f_j .
\]
Here \(f_j\) is the product of leaf copies of \(f\)
or its conjugate.  A zero input at any leaf would
give a zero joining, so work where the conditional
joining is nonzero.  In the \(b\)-algebra \(P_j\)
is a positive slice-product restricting to the tensor
product of the corresponding \(P_0\)'s, conjugated
on the conjugate leaves.  To obtain it, represent
each rank-one projection by \(A^*A\) with suitably
scaled parameters, taking a fixed output role, and
take their pure tensor parameters on the independent
leaves.  Lemma~\ref{arity:tensor} gives the assertion
and shows that the leaf product reduces this slice-product.
The same construction in the \(d\)-algebra gives \(Q_j\).
In both cases \(b,d\) other than the axis in use is
fixed at its root, so the constructions act on the
same spaces.  The operator \(L_j\) is the tensor of
the corresponding \(1-P_0\) operators extended by
zero outside the product subspace.  In particular
\(L_j P_j=0\).

By the diagonal expansion choose a \(c\)-matched tuple
\((e_j)\) pairing nontrivially with each \(G_j\).
Thus \(P_j e_j\ne0\) for all \(j\).  Apply
Lemma~\ref{arity:positive-slice} using \(b,c\).
The proportionalities obtained imply \(Q_j e_j\ne0\)
for every \(j\).  Apply the lemma using \(d,c\).
But then \(L_j Q_jP_j e_j=0\), contradicting the
pairing.  All the single-line and two-position
assertions used here apply after taking a dense gap
between \(c\) and its remaining positions, as allowed
by Lemma~\ref{arity:duplicate}.

Consequently two independent draws almost surely have
only coincident or orthogonal pairs.  At fixed incoming
environment, choose a random line giving positive
probability to every member of the sampled countable
list.  The support of its distribution in projective
Hilbert space consists of mutually orthogonal lines,
since the relation of coincidence or orthogonality
is closed and holds for two independent draws.
This support is countable by separability.  The
sampling rule implies that it contains the whole
incident list almost surely.
\end{proof}

\section{Actual cubes of matches}

For a nonempty list of axes \(B\) at a cut call a
system of lines \((a_u)_{u\in I^B}\) a \emph{matched
cube} if the lines at every one-axis variation are
matched in its actual conditional joining.  We use
the same term for a choice of representatives.  At
each vertex \(u\) write \(V_B(u)\) for the closed span
of the lines there occurring in such cubes, and call
these lines the cube lines.  They form an orthogonal
system, since they belong to the basis of any one
axis.  A line there determines its entire cube by
partner uniqueness.  The choices and tests are
countable by Theorem~\ref{arity:diagonal}.

\begin{lemma}[Transport in a square]\label{arity:square}
Suppose a \(c\)-row of an array of lines is matched
and each line in it belongs to a matched \(b\)-tuple.
Fill the array by these \(b\)-tuples.  Then every
\(c\)-row is matched.  The absolute values of all the
coefficients, on unit representatives, coincide in
the square.
\end{lemma}

\begin{proof}
Let \(p\) be the initial \(b\)-value and fix any
\(c\)-value \(q\).  On the opposite rectangle to
\((p,q)\) take the assigned unit representatives.
Collapsing first along \(b\) and then along \(c\)
gives a nonzero multiple of the missing vector, by
\eqref{arity:rank-one}, since the two conjugations
cancel.  Collapsing first along \(c\) and then along
\(b\) gives the same result by \eqref{arity:mm}.
On testing against the missing vector, its simple
\(b\)-adjoint forces a nonzero pairing of each
intermediate \(c\)-output with the conjugate of its
assigned partner.  Equivalently each other \(c\)-row
has nonzero joining on its indicated inputs.  In that
row choose a \(c\)-matched tuple pairing nontrivially
with all these \(b\)-lines.  The last conclusion of
Lemma~\ref{arity:positive-slice} makes the lines
coincide, proving the matching assertion.

Write \(r_j\) for the coefficient of the row at
\(b=j\) and \(s_l\) for that of the column at \(c=l\),
using the same unit representatives at their common
entry.  The two compositions at any missing \((j,l)\)
give
\begin{equation}\label{arity:phases}
         \overline{s_l}\prod_{h\ne j} r_h
                 = \overline{r_j}\prod_{k\ne l} s_k .
\end{equation}
Thus \((|r_j|/|s_l|)^2=\prod_h|r_h|/\prod_k|s_k|\)
for all \(j,l\).  All row magnitudes coincide and
all column magnitudes coincide.  Since \(m\ge3\)
the two values are equal.
\end{proof}

In any matched cube with at least two axes the
absolute coefficient is consequently common throughout.
For such a cube put
\begin{equation}\label{arity:weight}
              W=|c|^{-2/(m-2)}\ge1,
                \qquad F_u=\sqrt W\,e_u
\end{equation}
where \(e_u\) are unit representatives.  We call
\(W\) its weight and use the same normalization on
a single matched tuple.  At any one edge, meaning
here a full variation through the \(m\) values, we
have
\begin{equation}\label{arity:F-formula}
 \E\prod_j F_j=\kappa W,\quad
 M_l\Big(\bigotimes_{j\ne l} F_j\Big)=\kappa\overline{F_l},
 \quad |F_l|\le W^{(m-1)/2},\quad |\kappa|=1 .
\end{equation}
The phase \(\kappa\) may depend on the edge.  We may
always choose representatives of individual lines
and retain the corresponding phases in these equations.

\section{Adding transverse axes}

\begin{lemma}[Extension by duplication]\label{arity:promotion}
At root \(s\) in a list \(B\) beginning with axis \(v\),
let the root value of \(v\) be \(1\).  Suppose on an
event of positive probability in \(\xi_{P+B}\) one
has selected a matched \(B\)-cube.  There is an event
of positive probability with a matched \((B+c)\)-cube,
where \(c\) follows \(B\) at the cut and the old
reservoir is enlarged by a finite list \(T\) on the
right and dense gaps around the members of \(T\).
At \(c=1\) there is a list of distinct assignments
on \(T\) with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The assignments use only letters different from
\(1\).  In each such restriction the original selection
event holds in the transported environment on \(P+B\).
\item At every \(u\in I^B\), the new representative at
\((u,1)\) has conditional projection onto the joint
response field of the restrictions at these assignments
equal to a nonzero scalar multiple of the product of
the corresponding selected original representatives at
\(u\).  Conjugation on certain leaves is allowed, the
same leaves for every \(u\).
\end{enumerate}
The tested fields in \textup{(ii)} are on the original
\(P\) with the new gaps at default.
\end{lemma}

\begin{proof}
Choose a bounded old cylinder \(f\) with nonzero
projection on the selected root line with positive
probability.  Take \(h_B\) to be this projection on
a subevent of positive probability and zero elsewhere,
restricting so the root representatives are uniformly
bounded by \eqref{arity:rank-one}.  The old pairing
\(\E h_B\overline f\) is positive.  Apply
Lemma~\ref{arity:duplicate} with first role \(i=1\).
At a nonzero conditional joining, every leaf must
give a nonzero transported input and thus belongs
to the selection event.  In each branch \(j\) the
test is proportional to the product of the selected
old root vectors or their conjugates.  For every
assignment \(u\) of \(B\), let \(G_{j,u}\) be the
corresponding product using the selected lines
at \(u\) instead, retaining the conjugations.

Each \(G_{j,u}\) is a pure tensor on its independent
leaves by Lemma~\ref{arity:tensor}.  Along any axis
of \(B\), holding \(c=j\) and the other axes fixed,
the \(G\)'s satisfy the matched conditional product
identities up to nonzero scalars.  Indeed this
is true leaf by leaf, and \(M\) acts by the tensor
rule.  In particular each \(G_{j,u}\) is in the
supported space of each such axis.

At \(u=s\) choose a \(c\)-matched tuple pairing
nontrivially in every role with these products.
For each \(b\in B\), every line of this tuple pairs
nontrivially with some \(b\)-line, by membership of
the products in the respective supports.  Thus
Lemma~\ref{arity:positive-slice} makes every line
an actual \(b\)-line for each \(b\).  Transport
the tuple across any one \(b\) by its \(b\)-partners.
By Lemma~\ref{arity:square} the resulting tuples are
\(c\)-matched.  The nonzero pairings with \(G\) persist
through this transport.  Indeed at fixed \(c=j\)
project the \(b\)-tuple onto the intrinsic independent
leaf product.  It pairs in the initial role with the
intrinsic line of the indicated product, whose partners
are the indicated products at the other \(b\)-values.
Lemma~\ref{arity:simple} proves the assertion, including
the exact projections.  The positive slice test now
applies again for all the axes at every new vertex.

These moves are consistent.  A succession of moves
on one axis combines by uniqueness of the matching.
Two moves in distinct \(B\)-axes commute by the
square lemma applied to those axes.  In fact the
whole first tuple has its second-axis partners by
the preceding propagation, and the parallel first
tuples after that movement are matched.  Uniqueness
makes the two paths agree.  This gives a full
matched cube with the prescribed pairings.  Applying
the same intrinsic projection assertion on any
one \(B\)-axis in branch \(1\) proves (ii), and
the branch property of the duplication proves (i).
\end{proof}

\begin{corollary}\label{arity:three-steps}
Starting from a positive-probability selection of a
matched \(v\)-tuple, with \(v\) first at the cut,
there is a positive-probability selection of a
matched cube on the four axes \(v,b,d,i\) in that
order.  At \(b=d=i=1\) there are finitely many
distinct leaf addresses on a list \(T_*\) to the
right.  Each coordinate there uses at most \(m-1\)
letters.  On each leaf the initial selection holds.
In every \(v\)-role the conditional projection of
the new line onto the joint field of the initial
leaves is a nonzero multiple of the product of
the initial selected lines there, with fixed
conjugations common to the roles.
\end{corollary}

\begin{proof}
Iterate Lemma~\ref{arity:promotion} three times
using root value \(1\) for every new axis.  Each
iteration may select the first available cube in
a measurable enumeration with the required
properties.  The newly inserted leaf slots precede
the earlier ones.  In each branch \(1\) all the
earlier addresses occur at each of the new addresses.
They therefore form a product of the indicated
successive leaf lists, with proper sets of values
in each slot.  The projection identity iterates
by independence of the larger leaf systems, then
by the conditional projection within each one.
The factors of proportionality remain nonzero.
\end{proof}

We record the order convention for using this corollary.
At each step supply dense gaps on both sides of every
new leaf slot and immediately to the right of the
last activation.  These are positions of the enlarged
old reservoir at that step.  After the last step one
may also insert a countable dense interval with all
defaults dense between \(v,b,d\) and \(i\).  The
selected lines at all corners remain actual matched
lines and their projections to the original leaf
systems are unchanged.  Indeed in each single-axis
calculation the other axes are fixed in common.
For that calculation the added interval can be moved
to the appropriate side of the original cut, so
Lemma~\ref{arity:projection} preserves both \(M\)
and \(R\).  In particular the simple adjoint formulas
remain true.  To see that these formulas still
identify the lines, use the simple tensor observation
of this chapter on every orientation of
\eqref{arity:rank-one}.  The old projections depend
just on the original restricted law.  All the
placements and restrictions here are on countable
reservoirs with the indicated order.  There is no
permutation of axes.

% --- arity5 ---
\chapter[Products of matched lines]{Products of matched lines and their common terms}
\label{arity:packets}

\section{Finite expansions with weights}

Fix a cut with a finite list \(B\) of at least two
axes and a conditional law as above.  We shall use
three axes, with a designated one \(v\).  The arguments
in this chapter are pointwise in the environment on
the conull set where the single-line and grid results
hold.  We can thus keep track of actual lines even if
the joining changes from one placement to another.

Fix a vertex of \(B\).  In its space \(V_B\) choose
representatives \(F_s\) of the cube lines, with
\(\|F_s\|_2^2=w_s\) as in \eqref{arity:weight}.
We call a finite sum
\[
                    X=\sum_{s\in S} d_s F_s,\qquad |d_s|=1
\]
a \emph{packet}, of weight \(\sum_{s\in S}w_s=\|X\|_2^2\).
Its labels are the lines \(s\), so the definition does
not depend on their phases.  A restriction to some
labels keeps their original summands.  Conjugation
takes packets to packets.  When using conjugated
representatives we write the coefficients with
respect to those very representatives.

\begin{lemma}\label{arity:unit-packets}
Let \(X_u\) be a family of functions at the vertices
of \(B\) satisfying the conditional product equations
\[
          M_l\Big(\bigotimes_{j\ne l}X_j\Big)
                         =\kappa\overline{X_l}\quad(l\in I)
\]
on each axis variation, with a common unit complex
number \(\kappa\) on that variation.  Then the \(X_u\)
are packets.  Their labels match throughout the cube,
and on any one matched tuple in their expansions
\begin{equation}\label{arity:coefficient}
                       \kappa_s\prod_{j\in I} d_{j,s}=\kappa ,
\end{equation}
where \(\kappa_s\) is the phase of the tuple of
representatives in \eqref{arity:F-formula}.  The
same conclusion on a single axis uses its own
coefficient weights.
\end{lemma}

\begin{proof}
First take one axis.  All functions belong to its
supported spaces by the equations.  On using its
matched tuples in the normalization \eqref{arity:weight},
the coefficients of the equations are
\[
             \kappa_s\prod_{j\ne l} d_{j,s}
                             =\kappa\overline{d_{l,s}} .
\]
For a fixed tuple either all coefficients are zero
or all are nonzero.  In the latter case their absolute
values \(t_l\) satisfy \(t_l^2=\prod_j t_j\).
Since \(m\ge3\) this forces \(t_l=1\) for every \(l\).
Only finitely many labels occur by the finite norms
and \(w_s\ge1\).

To check simultaneous membership, any occurring tuple
on one axis pairs nontrivially at all its roles with
the indicated \(X_j\).  The latter belong also to the
supports for each other axis.  By
Lemma~\ref{arity:positive-slice} the tuple consists
of actual lines on each such axis.  Their partners
on moving along a second axis again pair nontrivially
with the corresponding functions, by the one-axis
equations.  The square lemma, Lemma~\ref{arity:square},
makes these transports consistent on every pair of
axes.  As in the proof of Lemma~\ref{arity:promotion}
they give full matched cubes.  Their weights are the
same on every axis.  This proves the lemma.
\end{proof}

We use independent columns of another position, which
will be later in the order, and occasionally systems
obtained by several proper cuts.  Each column includes
all \(B\)-values.  The old reservoir to the left of
\(B\) is free in all the columns.

\begin{lemma}\label{arity:subproduct}
The product of normalized cube lines in independent
columns, with their individual cube partners at
every other vertex, gives packets as in
Lemma~\ref{arity:unit-packets}.  Their weights are
the product of the weights of the factors.  At a
given vertex, distinct choices of column lines give
disjoint sets of labels.  An ambient label contributing
to such a product projects onto the joint field of
those columns as a scalar multiple of this very
product.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{arity:tensor} to each \(B\)-axis.
The product equations hold with the product of
the phases.  The squared norms follow by independence.
On any one of the axes the product is an intrinsic
matched line for the tensor joining.  A contributing
ambient label is a matched line and pairs with it,
so its projection onto the joint field must lie on
that intrinsic line by Lemma~\ref{arity:simple}.
Distinct choices are orthogonal.  This proves the
projection and disjointness assertions.
\end{proof}

\section{A multiplication bound}

For \(P_B\) the orthogonal projection to \(V_B\)
at a fixed vertex, use the weighted sum
\[
                  \Big\|\sum_s d_sF_s\Big\|_{\rm w}
                                  =\sum_s |d_s|w_s .
\]

\begin{lemma}\label{arity:bound}
For any two normalized representatives \(F_a,F_b\)
at that vertex,
\[
                 \|P_B(F_a F_b)\|_{\rm w}\le w_a w_b .
\]
This projection has finite support.  In case of equality
the whole product belongs to \(V_B\).
\end{lemma}

\begin{proof}
Use the last axis of \(B\), numbering its current role \(0\)
for this calculation.  Write \(A_j\) for the normalized
partners of \(F_a\) on this axis, \(A_0=F_a\), with
phase \(\kappa\).  Superscripts indicate the actual
role in the joint probability space.  For a third
label \(d\), \eqref{arity:F-formula} gives
\begin{equation}\label{arity:crossing}
   \E F_a F_b\overline{F_d}
      =\kappa\left\langle
        F_b^0\,\overline{A_1^1},
        \ F_d^0\prod_{j=2}^{m-1} A_j^j
                    \right\rangle .
\end{equation}
Indeed condition the product of the conjugate partners
of \(F_a\) on role \(0\).  Both entries on the right
are independent column products on any one of the
remaining axes.  On that axis all constituent weights
are the original ones by the matched cubes.  The chosen
axis follows all the remaining ones, so it gives
independent columns on their right.  The product proof of
Lemma~\ref{arity:subproduct} on the remaining axes
uses just the one-axis versions when one remains.
In particular the first entry has packet weight
\(w_aw_b\), and the second packets are disjoint for
different \(d\).  Each first label can contribute
its weight at most once to the sum of the absolute
values of \eqref{arity:crossing}.  This proves the
bound and finiteness.

Equality entails that every first label occurs in
some second packet.  For \(h\perp V_B\), the identity
\eqref{arity:crossing} still holds with \(h\) in place
of \(F_d\).  The second entry with \(h\) is orthogonal
to each first label by the projection assertion of
Lemma~\ref{arity:subproduct} on the second packet
covering that label.  Indeed its projection there
uses the factor \(F_d\) in role \(0\).  This proves
orthogonality of \(F_aF_b\) to every such \(h\).
\end{proof}

Here and below the one-axis versions of the product
proofs require that this remaining axis have the
single-line expansion on the enlarged space.  When
an axis immediately follows it, a dense interval can
be inserted between the two for this particular
calculation.  We give the details to make the order
requirement explicit.  The original old space has
dense reservoirs on both sides of \(B\).  Inserting
an interval before the last axis, to be held fixed
in the original functions, preserves all original
single-axis matches by Lemma~\ref{arity:projection},
as in the order convention following
Corollary~\ref{arity:three-steps}.  Use the original
functions in the new space.  Their norms and the
two sides of \eqref{arity:crossing} on these functions
are unchanged.  The original tests \(h\) are carried
as well, and their inner products with the original
\(F_d\) are unchanged.  The earlier axis now has
the required gap even allowing variation of the
last axis.  All applications involve at most countably
many configurations.  The identities and inequalities
on their original restrictions follow almost surely
by projection of the enlarged law.

\begin{corollary}\label{arity:nocancel}
For two packets \(X,Y\), if \(XY\) is already known
to be a packet of weight the product of their weights,
then every pair of constituent representatives has
product in \(V_B\) and equality in
Lemma~\ref{arity:bound}.  On expansion by this
grouping, all contributions to each output label
have the same phase.
\end{corollary}

\begin{proof}
Expand and use the triangle inequality followed by
Lemma~\ref{arity:bound}.  The sum of the resulting
upper bounds is the known weight, so equality holds
in every step.  This also excludes contributions
to labels absent from the full packet.
\end{proof}

\section{Probes at a later cut}

Retain a matched \(B\)-cube, of weight \(W\), in
an old reservoir \(P\) with \(B\) inserted at a cut.
Use a second cut later in \(P\) for probes, separated
from the first by a dense reservoir of every default.
There is a dense reservoir to the right of the second
cut as well.  We keep \(B\) in place.  We will use
countably many probes, all with default \(0\).  Include
also dense gaps of ordinary positions with every default
dense, between consecutive probes and on the outside,
so any single probe can be deleted and reinserted in a
dense gap.  Every original observation is embedded with
these new positions at default.

The base environment \(\xi\) is the restriction to
\(P+B\).  Choose the cube there measurably in \(\xi\).
Let \(\eta_i\) denote the enlarged environment restricted
to \(P+B+i\) for probe \(i\).  In this chapter and the
following ones this notation refers to a one-probe
extension, not to the initial chart law of
Lemma~\ref{arity:stationary-input}.  Say a probe is
successful if there is a matched \((B+i)\)-cube
extending the chosen cube at \(i=0\).  Here lines
along \(i\) are tested with \(B\) fixed, and lines
along \(B\) with \(i\) fixed.  Although the two cuts
are separate, we require the same matching condition
on every axis.  When starting with
Corollary~\ref{arity:three-steps}, the matched cube
from there supplies such an extension by its order
convention.  Its weights at all edges are \(W\).
For an arbitrary successful extension one must
check the same weight assertion.

\begin{lemma}\label{arity:separate-cuts}
The mixed medial and square identities apply between
any one axis in \(B\) and the probe \(i\), with all
other axes fixed.  A successful extension is unique
as a system of lines and all its weights are \(W\).
\end{lemma}

\begin{proof}
There are free old positions for moving either of
the two axes while the other is retained.  Thus
Lemmas~\ref{arity:projection} and~\ref{arity:medial}
apply with the intervening old positions available.
The square computation \eqref{arity:phases} applies
directly to a grid of matched lines.  Partner
uniqueness on \(i\) determines every new line from
the one at \(i=0\).
\end{proof}

Take the normalized representatives of the base cube
so that the phases at every \(v\)-variation are \(1\).
One can do this independently along the parallel
\(v\)-variations.  For each successful probe choose
normalized representatives \(A_{r,i}\) at \(i=r\),
suppressing the current \(B\)-assignment.  Keep
\(A_{0,i}=F\) equal to the fixed base representative
there.  Make all phases on the \(i\)-variations and on
the \(v\)-variations equal to \(1\).  Indeed in the
square of these two axes the product of the row phases
equals the product of the column phases by
\eqref{arity:phases} and equality of magnitudes.
Multiplying the entries by unit scalars with given
row and column products can therefore cancel all
phases, keeping the \(i=0\) column unchanged since
its phase already equals \(1\).  One may use the
last available row and column to fill the scalars.
Repeat for each assignment of the other axes.
All choices can be made measurably in \(\eta_i\)
using this same rule.

At a fixed vertex of \(B\) embed the \(A_{r,i}\)
as functions of the actual observations at \(i=r\),
with other probes at default.  In particular \(F\)
is the same function at all probes.  Define
\[
              H_i=A_{1,i},\qquad
              K_i=\prod_{r=2}^{m-1}A_{r,i}.
\]
All these definitions will be used also at each
other vertex of \(B\).  The following points justify
the embeddings in the full reservoir.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each individual \(A_{r,i}\) is still a normalized
representative of a single \(B\)-cube there.  In every
\(B\)-axis calculation move all the added positions,
including \(i\) with its fixed letter, into the old
reservoir at the probe cut.  Apply
Lemma~\ref{arity:projection} and the simple adjoint
formulas \eqref{arity:rank-one}.  This argument uses
the law with \(i=r\) to define the original functions.
\item For any one probe \(i\), let \(\E_{-i}\) denote
conditional projection, in the actual law given the
full environment, onto the responses with \(i=0\),
all other positions free, at the given \(B\)-assignment.
Then
\begin{equation}\label{arity:probe}
                         \E_{-i}H_i K_i=\overline F.
\end{equation}
For this calculation keep the \(i\)-line and move
the other probe positions and gaps to the old reservoir
on the respective sides of \(i\).  Then use the
preservation of \(M\) and the \(i\)-phase choice.
\item A single \(B\)-cube on the field with a probe
\(h\) given a fixed letter, all other positions free,
embeds as a single cube on the full field.  For this
application of Lemma~\ref{arity:projection}, \(h\)
can be moved into the dense reservoir immediately
next to it.  Consequently the packet expansion of
a product formed off \(h\), if known in that field,
still holds after reinsertion.  One can omit any
finite set of probes in this manner.
\end{enumerate}
In (i) and (iii), the conditional law of the old
tests is the old restriction, and the simple adjoint
formulas identify actual ambient lines as after
Corollary~\ref{arity:three-steps}.  The statements
apply simultaneously to all the countable choices.

\section{Restrictions of products at disjoint probes}

Products of normalized representatives in a proper
list of distinct columns of one probe are full packets
by Lemma~\ref{arity:subproduct}.  We use the word
\emph{full} to indicate that the squared norm is
the product of the weights.  Likewise any product of
\(H_i\)'s or their conjugates at distinct successful
probes is a full packet.  More generally at each
of the distinct sites one may take a product of
at most \(m-2\) of the nonzero columns, with or
without conjugations.  Indeed, form the product one
site at a time in the field with the remaining probes
at default.  The preceding product is in the \(0\)
column of the next site.  Apply the independent
product lemma at that site to each term of its
expansion, using this column and at most \(m-2\)
others.  The new packets for different previous
labels are disjoint.  This proves the assertion,
including the partner rule of
\eqref{arity:coefficient} for the products across a
transverse variation.  Conjugated factors use
conjugated matched families.

We record the restriction rules for the product of
one \(H_i\) or \(\overline{H_i}\) per site.  At a
finite set \(D\) of such sites write \(X_D\) for
the product, including the chosen conjugations.
Its labels have a probability distribution
\[
                    \Prob_D\{s\}=\frac{w_s}{W^{|D|}} .
\]
\begin{lemma}\label{arity:restriction}
For \(D'\subset D\) each label has a unique restriction
to a label at \(D'\).  The restrictions are transitive.
For disjoint sets of sites, multiplying any specified
restrictions of their packets gives exactly the
restriction of the union packet to the simultaneous
events, with the original coefficients.  The probabilities
of such disjoint events multiply.  Along \(v\) the
partner maps carry these restrictions to one another,
with the coefficient rule \eqref{arity:coefficient}.
\end{lemma}

\begin{proof}
Form \(D'\) first and append one site at a time.
The disjointness just proved gives a unique preceding
label.  The answer is independent of the order of the
appends.  Indeed for each fixed label at \(D'\) the
product of its summand with the remaining single-site
functions is fixed, and the expansions of these products
are disjoint for distinct labels at \(D'\).  This proves
uniqueness and, by using nested append orders, transitivity.

For a split into two parts the full product already
has the product weight.  Expand the two packets and
apply Corollary~\ref{arity:nocancel}.  If only one
label in the first part is kept, its product with the
second packet has exactly the labels of that restriction
by appending.  Passing also to one label of the second
part can create no new contributions by absence of
cancellation.  Thus each full label receives its
contribution through just its unique pair of restrictions.
The total weight contributed through such a pair is
the product of their weights by equality in
Lemma~\ref{arity:bound} and the unit coefficients of
the full packet.  This proves the assertions for two
parts and hence for any number.  In the append
construction the paired products at all \(v\)-roles
give matched labels by Lemma~\ref{arity:unit-packets}
and the independent column rule, also when a previously
selected label and all of its partners are used.
Therefore restrictions are respected.  The phase on
the full \(v\)-variation is \(1\) since it is a product
of the phases chosen above.
\end{proof}

\section{A comparison at two probes}

For distinct successful probes \(i,h\) at a fixed \(B\)
vertex compare the packets
\[
                X=H_i\overline{H_h},\qquad
                Y=\overline{K_i}K_h .
\]

\begin{lemma}\label{arity:comparator}
The packets \(X,Y\) have identical coefficients on
their common labels.  The sum \(C_{ih}\) on those
labels has squared norm \(W\), and
\begin{equation}\label{arity:comparator-mean}
                 \E_{-h}(C_{ih}H_h)=H_i .
\end{equation}
More precisely its projection to the joint field of
the columns \(0,1\) of \(h\) is \(X/W\).  Along the
designated \(v\)-axis these restrictions are transported
by the partner maps.  In any output role \(l\) of \(v\),
with one other role \(j_0\ne l\),
\begin{equation}\label{arity:comparator-m}
              C_{ih,l}=
              \overline{M_l^v\Big(\bigotimes_{j\ne l} U_j\Big)},
 \qquad U_{j_0}=X_{j_0},\qquad U_j=Y_j\ (j\ne l,j_0).
\end{equation}
Here roles in the subscript denote the current
\(B\)-vertex along \(v\), with all other axes fixed.
\end{lemma}

\begin{proof}
First, at a single successful probe \(i\), partition
the \(m\) factors \(A_{r,i}\) into two nonempty sets.
Put
\[
       P_S=\prod_{r\in S} A_{r,i},\qquad
       Q_S=\prod_{r\notin S}\overline{A_{r,i}} .
\]
Their inner product is \(W\) by the \(i\)-phase
choice.  We claim they have identical coefficients on
their common labels.  For \(|S|=1\) this follows
from the inner product and the single label of \(P_S\).
For the induction let \(S'=S\cup\{a\}\) still be
proper.  Both products
\(P_{S'}=P_S A_{a,i}\) and
\(Q_S=Q_{S'}\overline{A_{a,i}}\)
are full, hence have no cancellation by
Corollary~\ref{arity:nocancel}.
For a common label \(d\) at \(S'\) there must be
a contributing \(s\) of \(P_S\) with
\(\rho=\langle F_s A_{a,i},F_d\rangle\ne0\).
Then \(\langle F_d\overline{A_{a,i}},F_s\rangle
=\overline\rho\), so \(s\) is common at \(S\).
The coefficient of \(P_{S'}\) at \(d\) is that
of \(P_S\) at \(s\) times \(\rho/|\rho|\).
The coefficient of \(Q_S\) at \(s\) is that of
\(Q_{S'}\) at \(d\) times \(\overline\rho/|\rho|\).
This proves the induction.

Now \(B'=X\overline{K_h}\) is a full packet.  Form the
\(m-1\) nonzero columns at \(h\) first and then append
\(i\).  By \eqref{arity:probe},
\[
                  \E_{-h} B'=H_i F,\qquad
   \langle X,Y\rangle=\langle B',\overline{K_i}\rangle=W .
\]
In the field off \(h\), \(H_iF\) and \(\overline{K_i}\)
have identical coefficients on their common labels by
the case \(S=\{0,1\}\).  Their labels remain single
lines on reinserting \(h\).  Thus the coefficients
of \(B'\) and \(\overline{K_i}\) on their common
labels in the full field agree as well.

Take a common label \(d\) of \(X,Y\).  There are
labels \(s,t\) of \(\overline{K_i},K_h\) with
\(\rho=\langle F_sF_t,F_d\rangle\ne0\) contributing
to \(d\) in \(Y\).  Write their respective coefficients
as \(p_s,k_t\) and the coefficient of \(X\) at \(d\)
as \(x_d\).  By the full weights and no cancellation,
the coefficient of \(Y\) at \(d\) is
\(p_s k_t\rho/|\rho|\).  Since
\(\langle F_d\overline{F_t},F_s\rangle=\overline\rho\),
the coefficient of \(B'=X\overline{K_h}\) at \(s\)
is \(x_d\overline{k_t}\,\overline\rho/|\rho|\).
This equals \(p_s\), proving the agreement.  The
common weight is the inner product \(W\).

In the two columns \(0,1\) of \(h\), \(X\) is the
product of two normalized representatives, of
squared norm \(W^2\).  By
Lemma~\ref{arity:subproduct} the projection of each
contributing label to that joint field is on its
line.  The projection of \(C_{ih}\) is therefore
\(X/W\), using \(\langle C_{ih},X\rangle=W\).
Independence of the columns gives
\eqref{arity:comparator-mean}.  Both \(X\) and \(Y\)
have matched expansions across \(v\) with phase \(1\),
as products on the indicated independent columns.
The common labels therefore correspond under the
partner maps.  In \eqref{arity:comparator-m} the
diagonal expansion uses precisely those labels, since
at least one input of each kind is present.  Their
coefficients after conjugation are those in the
output by \eqref{arity:coefficient}.
\end{proof}

\section{The probability law of matches}

Choose disjoint finite sets of left and right probes.
Use \(H_i\) on the left and \(\overline{H_h}\)
on the right.  Under the label distribution in
Lemma~\ref{arity:restriction}, call \(i,h\) a match
if the two-site label belongs to \(C_{ih}\).
We obtain a bipartite graph.  Its law is consistent
on restriction to fewer sites and is the same in all
roles along \(v\) by the partner rule.  For any
graph event let its function be the restriction of
the full product to the labels giving this event.
The inner product of two event functions divided
by the full weight is the probability of the
intersection.  In particular the probability of
one edge is \(1/W\).  Requiring the edges of a
matching gives precisely the product of their
\(C_{ih}\)'s and the remaining single-site factors.
The probability of a two-edge path is \(1/W^2\).
For example at a common left vertex \(i\) the inner
product of \(C_{ih}\overline{H_k}\) with
\(C_{ik}\overline{H_h}\) is \(W\), by first using
\eqref{arity:comparator-mean} at \(h\), then at \(k\).
Here \(C_{ik}\) is supported off \(h\).  Indeed
one can form \(X,Y\) for \(i,k\) off \(h\) and
reinsert \(h\), preserving all their single lines.
The other orientation uses
\(C_{hi}=\overline{C_{ih}}\).  The full weight on
three sites is \(W^3\).

We record an additional feature essential for more
general events.  Given the functions of two events
at all \(v\)-roles, one obtains the intersection
function at any output role by taking the conjugate
of \(M_l^v\) on the first event at one input, the
second at another, and the full product at every
remaining input.  The diagonal expansion and
\eqref{arity:coefficient} prove this as in
\eqref{arity:comparator-m}.  Thus all graph events
can be obtained from single-site functions and the
comparisons by products on disjoint sites, linear
combinations and these conditional products.
In particular this description always uses the
same actual transverse joining at \(v\).

% --- arity6 ---
\chapter[The law of matches]{The law of matches in a random environment}
\label{arity:graph}

\section{One-probe kernels}

Use the order, axes \(B\) and later probe cut of
Chapter~\ref{arity:packets}.  We give details of the
dependence on the environment.  In particular the
activating axis \(v\in B\) will stay fixed throughout
this calculation.  Write \(\xi_*\) for the full
environment including the probes and gaps, \(\xi\)
for the base on \(P+B\), and \(\eta_i\) for the
one-probe restriction.  Fix an assignment of the axes
of \(B\) other than \(v\).  Use the following data.
\begin{itemize}
\item \(Y\) is the old response system with all \(v\)
roles, and \(D_l\) its restriction to role \(l\).
\item \(Y_i\) is the old response system with the probe
\(i\) also allowed to vary.  Its role \(l\) restriction
is \(D_{l,i}\).
\end{itemize}
The old observations are always included in these
extensions.  The data used in a function may include
the corresponding environment.  Thus e.g. a function
of \(\eta_i,D_{l,i}\) may use the full \(\eta_i\)
even though only one \(v\)-role of the sample is used.

Condition on a typical base \(\xi\) and choose a
matched \(B\)-cube there for which the conditional
probability of a successful probe is positive.  The
following argument applies simultaneously to all
such cubes by countability.  In particular, in any
one-probe extension where a matched cube has been
obtained, the cube at its default almost surely has
positive conditional success probability.  To see
this, enumerate all the base cubes and note for
each that the event of success together with zero
conditional success probability is null.

Conditional on \(\xi\), the \(\eta_i\) are iid by
Lemma~\ref{arity:independent-cuts}.  They are independent
of \(Y\), since given \(\xi_*\) the old response law
is already specified by \(\xi\).  One may therefore
use the successive successful probes, with iid marks
of law \(\rho\), the law of \(\eta_i\) conditioned
on success given \(\xi\).  All identities on these
probes follow from identities on deterministic lists
by testing also against the event selecting the list.
The following two facts apply already before this
selection.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Given \(\xi_*,Y\), the \(Y_i\) are independent,
with their respective laws given \(Y,\eta_i\).
Given \(\xi_*,D_l\), the \(D_{l,i}\) are independent,
with laws given \(D_l,\eta_i\).
\item For bounded tests \(g_i(\eta_i,Y_i)\) the
projection of their product at distinct probes onto
the full \(v\)-role \(l\) observations and \(\xi_*\)
is a function of the individual \((\eta_i,D_{l,i})\)
with one formula independent of their relative order.
Specifically set
\[
 u_i(Y,\eta_i,D_{l,i})=
                      \E[g_i\mid Y,\eta_i,D_{l,i}].
\]
The projection is obtained by integrating the product
of the \(u_i\) in \(Y\) with its old law given
\(\xi,D_l\).
\end{enumerate}
For (i) use Lemma~\ref{arity:singleton} with the smaller
fields retaining the environment and the old observations
only, first on the whole system and then just on role \(l\).
For (ii) keep the full role \(l\) as the smaller field
in that lemma.  In both uses, \(\mathcal X_{\rm all}\)
and its environment retain all gap positions as well,
moved with their own defaults as in the lemma.
The same cylinder argument works when
some of the other old roles are fixed from the outset.

We will also need that for any \(m-1\) different roles
the one-probe observations in those roles, given
\(Y,\eta_i\), have the product of their respective
laws given \(D_l,\eta_i\).  This holds pointwise in
the one-probe environment.  Indeed, for an omitted
role, projection of its old test onto the whole other
roles uses only their old observations by the
\(R\)-assertion of Lemma~\ref{arity:projection},
moving the probe into the old reservoir at its cut.
Thus the omitted old data give no additional information
on the other roles once their own old observations
are given.  Those other roles were independent as
whole systems in the conditional law, so conditioning
on their respective old observations gives the claimed
formula.

At a given \(v\)-role \(l\), apply (ii) to
\eqref{arity:comparator-m}.  Its right side is the
conditional projection of \(Z_i\overline{Z_h}\)
for a \emph{single} one-probe test, where
\[
       Z_i=\overline{H_{i,j_0}}\prod_{j\ne l,j_0} K_{i,j}.
\]
Write \(D=D_l\), let \(x\) denote a value of \(D_{l,i}\),
and let \(\nu_{D,\eta}\) be its law given \(D,\eta_i=\eta\)
in this base.  Then
\begin{equation}\label{arity:gram-c}
 C_{ih}=C_D(\eta_i,x_i;\eta_h,x_h),\qquad
 C_D(\eta,x;\zeta,y)
            =\langle u_{\eta,x},u_{\zeta,y}\rangle_{L^2(Y\mid D)}
\end{equation}
where \(u_{\eta,x}\) is the conditional mean of \(Z_i\)
in (ii), viewed as a function of \(Y\), at the
fixed \(\xi\).  The functions are bounded uniformly
in terms of \(m,W\) by \eqref{arity:F-formula}.
We use on the one-probe states the probability
\[
                     \nu_D(d\eta,dx)
                        =\rho(d\eta)\nu_{D,\eta}(dx).
\]
The kernel \(C_D\) defines a positive self-adjoint
Hilbert--Schmidt operator on \(L^2(\nu_D)\).
By \eqref{arity:comparator-mean} it fixes the function
\(H(\eta,x)=H_i\) there.  Indeed condition that equality
further on \(D,D_{l,i}\) and the environment, use (i)
to integrate at \(h\), and then average its successful
mark.  Also \(\|H\|_{L^2(\nu_D)}^2=W\) almost surely.
For each fixed mark the role \(1\) observations at the
probe are independent of the role \(0\) observations
there by proper independence, and \(H\) has squared
norm \(W\).

More generally, every graph event function in
Chapter~\ref{arity:packets} is a function of the
individual marked states \((\eta_i,D_{l,i})\), given
the base, by a formula independent of order.  This
holds for the comparison by \eqref{arity:gram-c}.
It persists under the intersection operation described
there by (ii), first on products of one-probe tests
and then by \(L^2\) approximation.  To justify the
passage, approximate a bounded function of a finite
list of the states by bounded sums of products, using
finite product partitions.  The law of the list is
independent of its order by (i), and the projection
is a contraction.  One may work on the event that
all indicated marks are successful, since the same
event belongs to the projecting field.  This proves
the assertion by the finite description of the
events.

In particular the probability of every such event in
the label law given the entire environment depends
only on the indicated marks and \(\xi\).  Indeed it
is the squared norm of its function divided by the
full weight.  Compute the norm using (i) and the
old law of \(D\).  This point prevents unobserved
environmental variables from adding entropy to the
finite graph law after the individual marks are kept.

\section{Marked cycles}

At the fixed base write
\[
       G_\eta(D)=\int
             |u_{\eta,x}\rangle\langle u_{\eta,x}|
                                    \,d\nu_{D,\eta}(x)
\]
for the integral of the rank-one operators
\(g\mapsto\langle g,u_{\eta,x}\rangle u_{\eta,x}\)
on \(L^2(Y\mid D)\).  They have bounded trace
uniformly in the successful mark and \(D\).  We use
the separable Hilbert space of square-integrable
Hilbert--Schmidt fields over \(D\), for instance by
using measurable orthonormal coordinates in the
fibers.  By (i), \eqref{arity:gram-c} and the
pointwise squared norm in
Lemma~\ref{arity:comparator},
\begin{equation}\label{arity:constant-g}
             \E_D\operatorname{tr}(G_\eta G_\zeta)=W
                  \qquad(\rho\times\rho\text{-a.e. }(\eta,\zeta)).
\end{equation}
Consequently \(G_\eta\) as a Hilbert space vector
is independent of \(\eta\) almost surely, in the
sense of being a common vector.  Indeed a bounded
measurable Hilbert space map with constant inner
product for almost every pair equals its integral
almost surely.  Integrating the centered map against
any bounded scalar function gives a vector whose
squared norm is zero, and one may test on countable
determining coordinates.

Consider a simple even cycle of length \(2n\ge4\)
in the bipartite graph.  Its edge event is the
intersection of its two alternating matchings.  Thus
its probability, conditional on the marks, is the
inner product of the corresponding two products
of comparisons divided by \(W^{2n}\).  The cycle
integral at fixed \(D\) is the trace of the product
of the \(G_\eta(D)\)'s around the cycle in the
appropriate cyclic order, by \eqref{arity:gram-c}
and (i).  This follows by composing the rank-one
operators before integrating.  By
\eqref{arity:constant-g}, the probability is therefore
independent of the marks.  On integrating the marks
it is also
\begin{equation}\label{arity:cycle}
                    W^{-2n}\E_D\operatorname{tr}(C_D^{2n}) .
\end{equation}

\section{The matching law}

\begin{theorem}\label{arity:tags}
At almost every base as above \(W\) is a positive
integer.  Conditional on almost every sequence of
successful marks, the bipartite graph has exactly
the law obtained by
assigning independent uniform labels in \(\{1,\ldots,W\}\)
to all its vertices and joining opposite vertices with
equal labels.
\end{theorem}

\begin{proof}
Take infinite left and right sequences of successful
probes.  Given their marks sample the bipartite graph
according to the consistent probabilities of
Chapter~\ref{arity:packets}.  The preceding kernel
argument shows that the marked graph is separately
exchangeable, meaning invariant under finite permutations
of either sequence with its marks.  Indeed the marks
are iid and the event formulas are independent of
physical order.  The conditional entropy of the
\(n\)-by-\(t\) edge array given all marks is at most
\((n+t)\log W\).  Its law is the image of a label
law in which every positive probability is at least
\(W^{-(n+t)}\), since all weights are at least one.

We give the row argument retaining the marks.  Conditional
on the right mark sequence, the pairs consisting of a
left mark and its entire row of zeros and ones are
exchangeable.  Given their directing probability and
the right marks, these pairs are iid.  This use of
the exchangeable sequence theorem also follows by
conditioning on the empirical measure of the first
\(n\) pairs and the subsequent pairs, with the right
marks retained.  Then each fixed initial list is
sampled without replacement, with \(o(1)\) error
from independent sampling for fixed length as \(n\)
grows.  The conditioning fields decrease and the
one-point integrals converge by the reverse martingale
theorem on a countable determining family on the
compact state space.  Passing to the limit gives the
stated directing probability.

Write \(\mathcal G\) for this directing probability
and the right mark sequence together.  The marginal
of the left mark in the directing probability equals
\(\rho\) almost surely by the law of large numbers
for the iid marks.  Given \(\mathcal G\) and all left
marks the rows are thus independent, with respective
laws \(p_\eta\) on \(\{0,1\}^{\N}\) for the specified
marks \(\eta\).  The law of \(\mathcal G\) is unchanged
on conditioning on the left marks.  With \(p_{\eta,t}\)
the marginal on the first \(t\) columns, the entropy
bound and further conditioning give
\[
            n\,\E_{\mathcal G,\eta} H(p_{\eta,t})
                          \le (n+t)\log W,
              \qquad \E_{\mathcal G,\eta} H(p_{\eta,t})
                          \le\log W .
\]
Here and below a separate \(\eta\) is drawn from
\(\rho\), independent of \(\mathcal G\).

For every right vertex, the \(p_\eta\)-probability of
a one in that column is \(1/W\) almost surely in
\((\mathcal G,\eta)\).  In fact for a measurable
left mark cell \(S\) the proportion of rows with
mark in \(S\) and a one there converges in mean
square to \(\rho(S)/W\), using the conditional
one-edge and two-edge path probabilities \(1/W\)
and \(1/W^2\) of Chapter~\ref{arity:packets}.  In
the directing law this limit is the corresponding
integral over \(S\).  A countable determining algebra
of sets \(S\) gives the assertion.  The same path
bounds along a row show that a sampled row has
asymptotic frequency \(1/W\) of ones almost surely.
Indeed the variance at length \(n\) is \(O(1/n)\),
so convergence holds along squares, then at all
lengths by boundedness.

For a sampled row with law \(p_\eta\) the masses
of its initial patterns decrease to its singleton
mass \(q\).  Taking negative logarithms and using
monotone convergence gives
\[
                         \E[-\log q]\le\log W .
\]
Every such row is almost surely nonempty, hence
\(q\le 1/W\) by the single-column probabilities.
Thus \(q=1/W\) almost surely.  It follows that \(W\)
is an integer and \(p_\eta\) consists of exactly
\(W\) equally likely rows.  Each column has a one
in exactly one of them.  Their sets of ones partition
the right vertices into \(W\) classes, each with
frequency \(1/W\).

We next remove the possible variation of this
partition with the left mark.  For two distinct
right vertices \(a,b\) let \(T_\eta\) be the
indicator that they are in the same class at left
mark \(\eta\).  Equivalently \(T_\eta\) is \(W\)
times the \(p_\eta\)-probability of a one at both
vertices.  For two left marks \(\eta,\zeta\) the
probability of the four-cycle on these vertices,
given just the two left marks, is therefore
\[
                   W^{-2}\E_{\mathcal G}T_\eta T_\zeta .
\]
It is constant for almost all pairs by the marked
cycle result.  Applying the Hilbert space observation
after \eqref{arity:constant-g} to the vectors
\(T_\eta\in L^2(\mathcal G)\) makes \(T_\eta\)
the same for almost every mark.  Apply this to
all pairs \(a,b\).  Consequently for almost every
\(\mathcal G\) the partition is common to almost
every \(\eta\).

Given that partition the rows pick independently
and uniformly one of its classes.  In particular the
conditional law given \(\mathcal G\) and the left
marks does not depend on the left marks.  Since
\(\mathcal G\) is independent of those marks and
includes the right marks, the left marks are
independent of the graph jointly with the right
marks.  Apply the entire row argument with left and
right interchanged to obtain the same conclusion on
the other side.  Thus the graph is independent of
the two mark sequences jointly.  Finally the law
on any finite list of right vertices can equally be
computed by sampling that many distinct vertices at
random from the first \(t\) right vertices, by
separate exchangeability.  As \(t\) tends to infinity
the class list in this sampling approaches independent
uniform choices by the class frequencies.  This
proves the claimed finite-dimensional laws.
\end{proof}

\begin{corollary}\label{arity:projection-c}
For almost every \(D\) the operator \(C_D\) is an
orthogonal projection, with expected rank \(W\).
\end{corollary}

\begin{proof}
The cycle probabilities are \(W^{1-2n}\) by
Theorem~\ref{arity:tags}.  Hence by
\eqref{arity:cycle} and the original norm assertion,
\[
                    \E_D\operatorname{tr}(C_D^{2n})=W
                                      \quad(n\ge1).
\]
Positivity and the bounds at all \(n\) imply that
there is no eigenvalue greater than one almost surely.
Equality of the first two displayed moments then
makes every eigenvalue zero or one.
\end{proof}

% --- arity7 ---
\chapter[Perfect products]{Unit functions with a perfect product}
\label{arity:phases-ch}

\section{Projections for equality patterns}

Continue with one \(B\)-vertex, writing \(D=D_l\) and
using the conditional one-probe space \(L^2(\nu_D)\)
from Chapter~\ref{arity:graph}.  Take \(n\) left
and \(n\) right probes.  For a partition \(\pi\) of
\(\{1,\ldots,n\}\), let \(Q_\pi\) be the event function
that the edge from left \(a\) to right \(b\) is present
exactly when \(a,b\) are in the same part of \(\pi\).
In particular all edges of the identity matching
are required.  View the function of the individual
states as the kernel of an operator on
\(L^2(\nu_D)^{\otimes n}\), retaining \(D\) in the
notation only when needed.  Write
\((W)_t=W(W-1)\cdots(W-t+1)\), zero for \(t>W\).

\begin{lemma}\label{arity:partition}
Almost surely the \(Q_\pi\) are orthogonal projections
with pairwise orthogonal ranges, summing to
\(C_D^{\otimes n}\).  Their expected ranks are
\((W)_{|\pi|}\), and the rank of \(C_D\) is \(W\)
almost surely.
\end{lemma}

\begin{proof}
Theorem~\ref{arity:tags} and
Lemma~\ref{arity:restriction} imply
\[
                  \sum_\pi Q_\pi=C_D^{\otimes n},
            \qquad
                  \E_D\|Q_\pi\|_{\mathrm{HS}}^2
                                  =(W)_{|\pi|}.
\]
Indeed any event impossible under the tag law has
zero packet weight.  The weight of the indicated
pattern is its probability times \(W^{2n}\), and
the joint law on the one-probe states is product
given \(D\).  The kernels are Hermitian by interchanging
the two sides.  Conjugation interchanges the factors
on the sides of the full product, preserves the
matched-line decomposition and reverses the
comparisons by \(C_{hi}=\overline{C_{ih}}\).
The order-independent formulas on singleton states
make this a kernel identity.

For \(\pi\ne\tau\) take four disjoint blocks of \(n\)
probes in a cycle.  Then
\[
                       \E_D\operatorname{tr}
                                    (Q_\pi^2 Q_\tau^2)=0 .
\]
Indeed alternate left and right blocks and assign
the four successive edges the patterns
\(\pi,\pi,\tau,\tau\).  The integral of the kernels
around the cycle is the inner product of the two
products on opposite edges by Hermitian symmetry
and conditional iid sampling.  By
Lemma~\ref{arity:restriction} these products are
event functions for the same full packet.  Their
events cannot both hold in the tag law.  At an
interface between \(\pi\) and \(\tau\) the equality
pattern of the tags in the shared block would have
to be both partitions.  This proves the trace
formula.

Since the trace is \(\|Q_\pi Q_\tau\|_{\mathrm{HS}}^2\),
the ranges are orthogonal.  Their sum is a projection
by Corollary~\ref{arity:projection-c}, so each
self-adjoint summand is a projection.  Finally
\[
         \E_D(\operatorname{rank} C_D)^n
                        =\sum_\pi(W)_{|\pi|}=W^n ,
\]
the last equality counting all lists of \(n\) tags.
The first two moments imply the rank assertion.
\end{proof}

\begin{lemma}\label{arity:diagonal-kernel}
There is a measurable orthonormal basis \(e_1,\ldots,e_W\)
of the image of \(C_D\) in which, for every \(n\ge1\),
the one-part kernel \(Q_n\) is
\[
             Q_n((x_a)_a;(y_a)_a)
                =\sum_{p=1}^W
                  \prod_{a=1}^n e_p(x_a)\overline{e_p(y_a)} .
\]
Here \(x_a,y_a\) include their individual marks.
\end{lemma}

\begin{proof}
Write \(E\) for the image of \(C_D\).
At \(n=2\), \(Q_2\) has symmetric range in
\(E\otimes E\).  Indeed its predicate and underlying
product are unchanged by interchanging just the two
left positions, so the same is true for the kernel.
The copies of \(Q_2\) on the first two and the last
two slots of \(E^{\otimes3}\) commute.  By the
restriction rule each is the sum of the orthogonal
partition projections on three slots requiring the
corresponding pair to belong to the same part.
The other slot uses \(C_D\), the identity on \(E\).

Take a decomposition \(Q_2=\sum_j A_j\otimes B_j\)
on \(E\otimes E\) of minimal length.  Both coefficient
lists are linearly independent.  Their spans coincide
by symmetry under swapping both legs and are adjoint
stable by self-adjointness.  The commutation just
proved gives
\[
                    \sum_{j,k} A_j\otimes[B_j,A_k]
                                       \otimes B_k=0 .
\]
Thus the common span consists of commuting normal
matrices.  Diagonalize them simultaneously in an
orthonormal basis \((e_p)\) of \(E\).  The diagonal
of this projection in the product basis can be
nonzero only on \(e_p\otimes e_p\), by symmetry of
the range.  Its expected rank is \(W\), so it
has rank \(W\) almost surely and includes exactly
these basis vectors.  The one-part projection on
any larger number of slots is the product of the
adjacent equality projections, by expressing them
as sums of the orthogonal partition projections.
This proves the formula.  A measurable basis can
be obtained by first using Gram--Schmidt on the
range of \(C_D\), then diagonalizing a self-adjoint
slice of \(Q_2\) with simple spectrum.  Such a slice
exists by the diagonal formula for \(Q_2\), and one
may take the first with simple spectrum in a countable
dense list of Hermitian slicing matrices.
\end{proof}

\section{Unit modulus and projection back to a column}

\begin{lemma}\label{arity:unit}
In each role of \(v\), at successful probes,
there are functions \(z_p\), \(1\le p\le W\), of
the old data \(D\) and the individual marked state,
such that
\[
       H=\sum_p z_p,\qquad |z_p|=1,\qquad
       \E[z_p\overline{z_q}\mid D,\eta]=\1_{\{p=q\}}
\]
where \(\eta\) is the individual mark.  One may
replace \(e_p\) by \(z_p\) in every one-part kernel.
If \(U\) denotes the observations with probe at
\(1\) in this role, allowing all old positions,
then also
\begin{equation}\label{arity:recover-phase}
                      \E[z_p\mid D,\eta,U]=H/W .
\end{equation}
\end{lemma}

\begin{proof}
Expand \(H=\sum_p h_p e_p\) in \(E\) at fixed \(D\),
using \(C_DH=H\).  The inner product of the one-part
event function with the full \(2n\)-site product equals
the squared norm of the event function.  By the
preceding lemma and conditional iid sampling this says
\[
                         \E_D\sum_p |h_p|^{2n}=W .
\]
Taking \(n=1,2\) gives \(|h_p|=1\) for every \(p\)
almost surely.  Set \(z_p=h_p e_p\), which keeps
all one-part kernels.

The one-part packet has weight \(W\) even given the
full environment, by Theorem~\ref{arity:tags} and
the dependence of the label probabilities only on
the marks.  Thus \eqref{arity:F-formula} bounds
the absolute value of its function by
\[
           \sum_{s\ \mathrm{in\ the\ packet}} w_s^{(m-1)/2}
                                       \le W^{(m-1)/2},
\]
uniformly in \(n\).  At fixed \(D\), the kernel
formula is a continuous polynomial in the \(2n\)
vectors of \(z\)-values.  The bound holds on the
entire product of the supports of their common
conditional law, by independent sampling.  Taking
all vectors equal shows
\(\sum_p |z_p|^{2n}\le W^{(m-1)/2}\) almost surely
for every \(n\).  Hence each modulus is at most one,
and equality follows from the unit norms.

For orthogonality also given the individual mark let
\(L_\eta(D)\) be the conditional matrix of the second
moments \(z_p\overline{z_q}\).  Its mark average is
the identity.  The kernel formula at \(n=1\) and
the pointwise comparison norm give
\[
             \E_D\operatorname{tr}(L_\eta L_\zeta)=W
                         \quad\text{for almost all }\eta,\zeta .
\]
The Hilbert space observation after
\eqref{arity:constant-g} applied to these fields gives
\(L_\eta=1_E\) almost surely.

Finally put \(u_p=\E[z_p\mid D,\eta,U]\).
In two distinct probes the formula for \(C_{ih}\)
projected to \(D\) and the individual marks and
\(U_i,U_h\) becomes the kernel
\(\sum_p u_p(i)\overline{u_p(h)}\).
This uses the conditional product of the two states.
By Lemma~\ref{arity:comparator} the projection is
\(H_i\overline{H_h}/W\).  Indeed all the tested
observations lie in the join of the \(0,1\) columns
of \(h\), and this last function is measurable there
already in the tested variables.  One can first keep
the entire environment in making the projection and
then condition down.  Thus on the one-probe space at
fixed \(D\),
\[
                        \sum_p |u_p\rangle\langle u_p|
                                   =|H\rangle\langle H|/W .
\]
All \(u_p\) are proportional to \(H\), their sum is
\(H\), and the sum of the squared coefficient moduli
is \(1/W\).  Equality in Cauchy--Schwarz forces
each coefficient to be \(1/W\).
\end{proof}

\section{A matching of unit functions}

Restore all roles of \(v\), still holding the remaining
axes in \(B\) fixed.  Denote the old observations with
these roles by \(Y\) as in Chapter~\ref{arity:graph}.
At one actual probe \(i\), they are exactly the joint
observations at \(i=0\).  In the next statement allow
the full one-probe environment \(\eta_i\).

\begin{theorem}\label{arity:perfect}
Almost surely on success there is a matching of the
\(W\) functions in Lemma~\ref{arity:unit} in every
role of \(v\) into \(W\) tuples, using each function
exactly once in its role.  The matching is measurable
in \(Y,\eta_i\), and for every matched choice
\(p_j\) the product
\[
                              \prod_{j\in I} z_{j,p_j}
\]
is constant of modulus one given \(Y,\eta_i\).
Each function has projection \(H_{i,j}/W\) onto
\(U_j\) given \(Y,\eta_i\), where \(U_j\) is the
whole old \(i=1\) field in that role.  The law of
the entire \(i=1\) system is the original one
given \(\eta_i\), even upon giving \(Y\).
\end{theorem}

\begin{proof}
For each \(n\) use \(2n\) distinct successful probes
and their one-part kernels in all \(v\)-roles.
The joining of these \(m\) functions given \(\xi_*\)
is \(W\).  Indeed the packets correspond under the
partner rule on \(v\), with the same edge events
and total phase \(1\) by \eqref{arity:coefficient}.
Each matched term contributes its weight, and
the weight of the common event is \(W\).

Average this assertion at the fixed \(\xi\).
Conditionally on \(Y\), the full one-probe systems,
including the successful marks, are iid by the
one-probe facts in Chapter~\ref{arity:graph}.
The diagonal kernels therefore give
\[
       \E_Y\sum_{(p_j)\in[W]^I}
           \left|\E\left[\prod_{j\in I} z_{j,p_j}
                                      \,\middle|\,Y\right]\right|^{2n}
                                                      =W ,
\]
where the inner expectation integrates the successful
mark as well as its observations.  Comparing \(n=1,2\),
each modulus is zero or one.  Given \(Y,\eta_i\) any
\(m-1\) roles have the product of their own laws
given \(D_j,\eta_i\), as proved in
Chapter~\ref{arity:graph}.  Thus the products indexed
by any \(m-1\) roles are orthonormal given \(Y,\eta_i\)
by Lemma~\ref{arity:unit}, and remain orthonormal
given \(Y\).  For every choice in one role, Bessel's
inequality allows at most one partner list giving
modulus one.  Hence at most \(W\) such tuples occur,
and their expected number is \(W\).  This gives the
complete matching, with each product constant over
the one-probe state given \(Y\), hence also given
\(Y,\eta_i\).

The projection statement follows from
\eqref{arity:recover-phase}, since the one-role
observation law given \(Y,\eta_i\) depends only
on \(D_j,\eta_i\).  Finally the columns \(0,1\)
of the probe are independent entire systems in
the one-probe law.  This gives the last assertion.
All these statements on the success-conditioned law
hold on the original event of success by restriction.
\end{proof}

The theorem applies to the matched cube supplied
by Corollary~\ref{arity:three-steps}.  For this use
keep \(v,b,d\) as the three earlier axes and \(i\)
as the later probe, then fix \(b=d=1\) in the
conclusion.  Representatives selected by the
one-probe rule may differ from the original ones
by unit scalars only.  In every \(v\)-role the
projection of any matched \(z_{j,p_j}\) onto the
product of the original leaf fields, given \(Y,\eta_i\),
is therefore a nonzero multiple of the product of
the prescribed leaf lines.  This follows by first
projecting to \(U_j\), then using the unaltered
\(i=1\) law and the original leaf projection.
The changes of default from \(1\) to \(0\) and back
at the single probe only name different restrictions
of the same full law.

% --- arity8 ---
\chapter[Separating the leaf observations]{Separating the leaf observations}
\label{arity:hamming}

\section{Conditioning at distinguished probes}

We use singleton stationarity and conditional
independence of proper sets of columns as in
Chapter~\ref{arity:projections}.  Designate one probe
\(i\), or more generally a finite or countable set
\(\mathcal I\) of probes.  Let \(D_i^0\) be the entire
response field at \(i=0\), with all other positions
free, including any other probes.  For
\(\mathcal J\subseteq\mathcal I\) use the environment
\[
                 \Omega_{\mathcal J}
                     =\xi_*\vee\bigvee_{i\in\mathcal J}D_i^0 ,
           \qquad \Omega=\Omega_{\mathcal I}
\]
where \(\xi_*\) is the original environment on this
whole order.  We require ordinary positions of every
default available for moving each distinguished probe
to a nearby unused position in finite tests, preserving
the order.  Dense ordinary intervals on either side
of each such probe suffice.

We spell out two projection facts.  The restriction of
\(\Omega_{\mathcal J}\) to a fixed assignment on
positions outside \(\mathcal J\) means the corresponding
restriction both of the original environment and of
each \(D_i^0\) in use.

\begin{lemma}\label{arity:conditioning}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Fix a finite set \(C\) outside \(\mathcal J\)
at prescribed values \(x\).  Assume that in any finite
test the occurrences of \(C\) can be moved to unused
ordinary positions with matching defaults in the
remaining order, preserving the order of the test.
Then the law of the whole restriction \(C=x\) given
\(\Omega_{\mathcal J}\) is its law given the
corresponding restricted environment.
\item For every position \(b\) outside \(\mathcal J\)
proper sets of full \(b\)-columns are independent
given \(\Omega_{\mathcal J}\).
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) take a bounded test of the restriction and
subtract its conditional expectation given the
restricted environment.  Against any bounded test
of \(\Omega_{\mathcal J}\), approximate the residual
and the opposing test by cylinders in their own
fields.  Put the letters at \(C\) at the prescribed
common values in this comparison.  Move \(C\) in
the opposing test to the stated positions.  The
residual approximants are unchanged, and the
opposing test now uses only the restricted
environment.  Indeed none of the positions responsible
for a \(D_i^0\) test was moved.  Stationarity, then
restricted orthogonality and passage to the limit,
give (i).

For (ii) add the probes one at a time, starting
with proper independence given \(\xi_*\).  Assume
it holds given \(\Omega_{\mathcal J}\), and add
\(i\notin\mathcal J\) distinct from \(b\).
Take \(m-1\) roles at \(b\).  The \(i=0\) data of
the omitted role are conditionally independent of
those full roles given their own \(i=0\) data and
\(\Omega_{\mathcal J}\).  To see it, project a test
of the omitted data onto this smaller field.  By
(i) the projection uses just the restricted
environment at \(i=0\) along with the indicated
data.  Test the residual against the full \(m-1\)
roles and the environment \(\Omega_{\mathcal J}\).
In the opposing cylinders move \(i\) to an unused
\(0\)-default position, keeping the original \(i\)
at \(0\).  As in (i), all moved tests now belong
to the smaller field, proving the projection claim.
The full \(m-1\) roles were conditionally independent.
Conditioning on their own respective data retains
this product, and by the claim adding the omitted
data has no further effect.  This proves induction.
Use the martingale convergence theorem on product
identities for the infinite case.
\end{proof}

Keep an ordinary position \(v\) distinct from the
probes.  Use a further ordinary position \(b\),
and an assignment \(C=x\) on other ordinary positions.
For the next calculation hold \(v\) at one of its
roles.  Let \(U_x\) denote the observations there
with \(C=x\), \(V_a\) those with \(b=a\), and
\(V_{a,x}\) those with both restrictions.  Assume
the movement in Lemma~\ref{arity:conditioning}(i)
is available for \(C\), retaining \(b,v\) and the
distinguished probes.  Write \(\mathcal A\subset I\)
for a proper list.  We have
\begin{equation}\label{arity:intersection}
 \E\left[\prod_{a\in\mathcal A} g_a
                         \,\middle|\,\Omega,U_x\right]
            =\prod_{a\in\mathcal A}
                    \E[g_a\mid\Omega,V_{a,x}],
       \qquad g_a\in L^\infty(\Omega\vee V_a).
\end{equation}
Indeed the projection of a \(U_x\) test onto
\(\Omega\vee\bigvee_{a\in\mathcal A}V_a\) uses just
\(\Omega\vee\bigvee_{a\in\mathcal A}V_{a,x}\).
The projection onto this latter field uses the
environment restricted to \(C=x\) by
Lemma~\ref{arity:conditioning}(i).  Approximate the
residual in its restricted fields and move \(C\)
in the opposing tests as in the proof there.  The
opposing tests now use just the smaller field.
This proves the assertion.  Reverse the projection
against a \(U_x\) test and use conditional independence
of the \(V_a\) to obtain \eqref{arity:intersection},
allowing also bounded coefficients in \(\Omega\).
By successive proper cuts, distinct assignments \(x\)
from a product of proper lists at \(C\) give independent
whole \(U_x\) systems given \(\Omega\).  This last
assertion holds also when all \(v\)-roles are included.

\section{Splitting a detectable product}

In the law given \(\Omega\) call a tuple of unit
modulus functions \(z_j\), each on the full system
at \(v=j\), \emph{perfect} if
\begin{equation}\label{arity:perfect-product}
                       \prod_j z_j=\gamma,\qquad
                                        |\gamma|=1
\end{equation}
almost surely in that law.  The functions and
\(\gamma\) may depend on \(\Omega\).
For any finite collection of such tuples and any
integer monomial in a specified role, the mean of
the monomial is zero or the monomial is constant.
Indeed take the same monomial in each role.
Their product is constant of modulus one, and
any \(m-1\) roles are independent by
Lemma~\ref{arity:conditioning}.  Thus the \(m\)
absolute means satisfy \(u_j=\prod_{k\ne j}u_k\).
They are all zero or all one.

We give a measurability detail which does not
require prior diagonalization of the conditional
law.  Perfect tuples, up to scalar phases, can be
tested and enumerated by countable measurable
procedures.  For any slice \(A\) from \(j\) to
another role \(l\), \(Az_j\) is proportional to
\(\overline{z_l}\) by \eqref{arity:perfect-product}
and independence of the \(m-2\) parameter roles
together with \(l\).  The analogous adjoint statement
holds, so \(z_j\) is an eigenvector of every \(A^*A\).
With the actual \(m-2\) partners as parameters the
slice acts by
\[
                 f\longmapsto
                    \gamma\langle f,z_j\rangle\overline{z_l}
\]
by independence of \(j,l\).  Hence one of a
countable dense list of slices has \(A^*A\) within
\(1/3\) in operator norm of the projection onto
\(z_j\).  Its simple top eigenspace is that line.
Scan such simple eigenspaces in each role, then
test the absolute values and the product identity.
This is measurable by the same finite partition
and compact operator procedure as in
Theorem~\ref{arity:diagonal}.

Assume \(b\) has dense ordinary reserves of each
default on both sides.  The positions \(v\) and
all probes are retained.  We will call an expression
\(\prod_{a\in\mathcal A} h_a\) an endpoint product
if \(h_a\) is a bounded test of \(V_a\), allowing
coefficients in \(\Omega\).

\begin{lemma}[Hamming splitting]\label{arity:split}
Almost surely in \(\Omega\), for any perfect tuple,
if its function \(z\) in one \(v\)-role pairs
nontrivially with an endpoint product for a proper
list \(\mathcal A\) at \(b\), then in this role
\[
                   z=\prod_{a\in\mathcal A} z_a,
           \qquad |z_a|=1,\quad z_a\text{ on }V_a .
\]
All functions may use \(\Omega\).
\end{lemma}

\begin{proof}
Suppose the assertion fails with positive probability.
Take a measurable choice of a perfect tuple on a
failure event, and restrict to a positive-probability
event where the pairing has modulus at least
\(\alpha>0\) with one fixed list of endpoint
cylinder tests of the observations alone, bounded
by one.  The tests have no environmental inputs.
This suffices by
countable density and independence of the endpoint
fields.  Failure of splitting is measurable.  First
test membership in the join of the endpoints by
the conditional projection, then rank one there by
the matrix minors in product bases, flattening along
each factor.  A simple tensor of unit modulus in
independent fields admits factors normalized to
unit modulus.  This also yields measurable choices
of any needed factors by contracting against basis
elements with nonzero coefficient.

Replace \(b\) by \(n\) consecutive positions, keeping
the dense reserves on the two sides.  For every
coordinate line in \(\mathcal A^n\), vary that
coordinate as \(b\) in the test, with the other
\(n-1\) coordinates \(C\) fixed at the specified
assignment \(x\).  The varying position still has
all \(m\) roles available to define the perfect tuple.
Call such a line selected if the transported failure
event holds, including the correlation bound.
Every line has the same positive probability of
selection by stationarity.  Its conditional law is
unchanged by passage to the enlarged \(\Omega\) by
Lemma~\ref{arity:conditioning}(i).  Indeed the
remaining new positions to either side of the
varying one can be moved in order into the original
dense intervals on the respective sides.  Thus the
transported tuple at every selected line is perfect
on the same physical \(v\), and its function still
fails to split on the restricted endpoints \(V_{a,x}\).

Fix the enlarged environment and put \(p=|\mathcal A|\).
At a vertex of \(\mathcal A^n\) only the \(p\)
specified endpoint tests can be used.  Once the
varying position is given its endpoint value the
entire new string is fixed, and the original remaining
coordinates of each test keep their names.  Quantize
these tests at every vertex with error small enough
that each selected line has correlation at least
\(\alpha/2\) in modulus with a product of the
quantizations, bounded by one.  Let \(Q\) be the
entire list of quantized variables.  Its entropy
in this conditional law satisfies \(H(Q)\le C p^n\)
with \(C\) independent of \(n\).

Write \(\chi_e\) for the unit function of a selected
line \(e\) in the specified \(v\)-role.  For a
subfamily \(\mathcal D\) with no nontrivial relation
modulo constants with coefficients in \(\{-1,0,1\}\)
one has
\begin{equation}\label{arity:entropy}
           \sum_{e\in\mathcal D}
                    \|\E[\chi_e\mid Q]\|_2^2\le4H(Q).
\end{equation}
Indeed on a fixed positive atom \(A\) of \(Q\)
let \(s_e=|\E[\chi_e\mid A]|\) and \(R_e\) be
the real part of \(\chi_e\) after rotation to
make this conditional mean real nonnegative.
With these coefficients fixed, the function
\(\prod_{e\in\mathcal D}(1+s_eR_e/2)\) has mean one
in the whole conditional law, by the monomial
property and the absence of relations.  The conditional
mean of its logarithm on \(A\) is at most
\(\log(1/\Prob(A))\) by Jensen.  Since
\(\log(1+x)\ge x-x^2\) for \(|x|\le1/2\),
it is at least \(\sum_e s_e^2/4\).
Average over atoms.  This proves \eqref{arity:entropy}.
The correlation bound makes each norm on the left
at least \(\alpha/2\) before squaring, so
\(|\mathcal D|\le C' p^n\).

Take a maximal such subfamily.  Any further selected
line \(e_0\) occurs with exponent \(1\) or \(-1\)
in a signed relation.  Refer now to its varying
coordinate as \(b\), and to its other coordinates
as \(C=x_0\).  Put the parallel terms of the
relation, including the term for \(e_0\), on the
left.  The terms on the right each have \(b\)
fixed at some \(a\in\mathcal A\), so are in the
corresponding \(V_a\) fields.  For each parallel
term other than \(e_0\) multiply both sides by
a detecting endpoint product, conjugated as needed
to give that signed term a nonzero integral against
the multiplier.  Each multiplier is itself a product
of \(V_a\) tests.  Project the identity onto \(U_{x_0}\)
in this conditional law.  On the left we obtain
\(\chi_{e_0}^{\pm1}\) times a nonzero scalar by
independence of the whole \(U_x\)'s.  The right
side becomes a product of \(V_{a,x_0}\) functions
by \eqref{arity:intersection}.  This is a splitting,
contrary to selection.

Thus there are at most \(C' p^n\) selected lines.
Taking expectations and dividing by \(np^{n-1}\),
the number of indexed coordinate lines, contradicts
the fixed positive probability as \(n\to\infty\).
The argument includes \(p=1\) with the direction
retained as part of the index.
\end{proof}

\section{A trial detecting one old line}

Take a reservoir \(P=P^-+P^+\) as before, with
\(v\) at the cut and default \(1\).  Write
\(\xi=\xi_{P+v}\).  A trial inserts an entire countable
block \(R\) just after \(v\) and before \(P^+\).
Use two dense ordinary intervals with every default
dense, separated by one distinguished probe \(i\)
at actual default \(1\).  Condition on the enlarged
environment and all observations at \(i=0\), denoting
the resulting field by \(\Omega_R\).  The old
observations use all of \(R\) at default.

\begin{proposition}\label{arity:trial}
Suppose on an event of \(\xi\) a matched \(v\)-tuple
of unit vectors \((h_j)\) is selected measurably in
the old law.  Almost surely on this event, with
strictly positive conditional probability given
\(\xi\), there is a perfect tuple in the trial
law given \(\Omega_R\) such that
\[
                          \E[z_1\overline{h_1}\mid\Omega_R]\ne0 .
\]
No uniform bound on the probability or the nonzero
pairing is needed.
\end{proposition}

\begin{proof}
If not, restrict the original selection to the
positive-probability event where that conditional
probability is zero.  Measurability follows from
the enumeration before Lemma~\ref{arity:split}.
Apply Corollary~\ref{arity:three-steps} to this
restricted selection and insert the intervening
dense reservoir as specified there.  The resulting
cube on \(v,b,d,i\) has positive probability, and
the old restricted selection holds on every one of
the indicated leaves.  Keep \(b=d=1\) in all
sample observations.  By Theorem~\ref{arity:perfect}
there are perfect functions \(z_j\) across \(v\),
conditional on the environment and all the observations
at \(i=0\), such that for every \(j\)
\begin{equation}\label{arity:leaf-detect}
                    \E\left[z_j\,
                     \overline{\prod_t h_{j,t}}\,
                          \middle|\,\Omega_R\right]\ne0 .
\end{equation}
Here temporarily we retain \(b,d\) as free positions
in the original environment \(\xi_*\) in \(\Omega_R\),
with \(b=d=1\) throughout \(D_i^0\).  The factors
\(h_{j,t}\) are the original selected vectors
transported to the leaf addresses \(t\) on
\(T_*\), with \(i=1\), conjugated as specified by
the extension.  Equation \eqref{arity:leaf-detect}
is the last projection conclusion of
Chapter~\ref{arity:phases-ch}.  All factors are
bounded in each conditional configuration.

The statements about the conditional law of the
observations with \(b=d=1\) can now use only the
restricted environment.  Indeed their joint law,
including the \(i=0\) observations being conditioned
on, is given before this conditioning by just that
restriction.  The disintegration after conditioning
is thus also determined there almost surely.  A
witness selected using the larger environment gives,
at each such realization, an actual witness in this
conditional probability space.  The existence of
perfect tuples with the prescribed pairings is
measurable by the preceding enumeration.  We can
therefore erase \(b,d\) at these common values,
retaining the positive probability assertion about
the restricted law.

We separate all the leaves in
\eqref{arity:leaf-detect}.  At the first leaf slot
group the factors by their values there.  Those
values form a proper list.  Use Lemma~\ref{arity:split}
in every \(v\)-role.  Each \(z_j\) becomes a product
of unit functions in the corresponding endpoint
fields.  The whole endpoint systems, with all
\(v\)-values included, are independent given
\(\Omega_R\) by Lemma~\ref{arity:conditioning}.
Since the product over \(v\) is constant, each
endpoint gives its own perfect tuple.  Indeed the
independent unit functions obtained by multiplying
over \(v\) have product constant, forcing each one
to have mean of modulus one.  The pairing within
each group of factors is nonzero by the same
independence.

Continue inside each group, with the earlier split
letters fixed in common.  The conditional law in
this restriction is the one obtained with the
correspondingly restricted environment, by
Lemma~\ref{arity:conditioning}(i), using the
dense reserves around all the slots.  At every
stage the splitting assertion holds for all
qualifying perfect tuples in the individual
conditional space.  It therefore applies to the
factors just obtained even if their selection used
additional information.  Induction gives perfect
tuples at each single leaf, with nonzero pairings
in each role against the original individual
vectors at that leaf.

Choose one such leaf, conjugating the tuple if
needed.  Embed the functions at the selected
assignment, allowing the slots of \(T_*\) to be
free in the full system again.  Their perfect
product and their conditional pairing persist by
Lemma~\ref{arity:conditioning}(i), since the
observations at that assignment have the indicated
restricted law given the full environment.
Use the letters of this leaf as the actual
defaults on \(T_*\), keeping these positions and all
their variations.  These finite default choices are
allowed by the common exterior rule.  The order
remaining between \(v\) and \(P^+\) is precisely
of the type \(R\) in the statement.  In fact there
are dense intervals with every color dense to
either side of \(i\), and all finite slot positions
have dense gaps around them.  The colored order
can be identified with the trial by back-and-forth,
keeping \(P,v\) fixed.  The leaf at the new defaults
has \(\xi\) in the restricted selection event, and
the perfect tuple from this leaf detects \(h_1\)
there.  This happens with positive probability,
a contradiction.
\end{proof}

% --- arity9 ---
\chapter[Amplifying the conditional detection]{Amplifying the conditional detection}
\label{arity:amplify}

\section{Countably many simultaneous trials}

Use the ordered configuration
\[
                  P^-+v+Q+R_1+R_2+\cdots+P^+ ,
\]
where \(Q\) is an additional dense ordinary interval,
each \(R_n\) a trial as in Proposition~\ref{arity:trial}
with distinguished probe \(i_n\), and every ordinary
interval has all defaults dense.  The position \(v\)
and all \(i_n\) have default \(1\).  Write \(\xi_*\)
for the full environment, \(\xi=\xi_{P+v}\) for
the old one with \(P=P^-+P^+\), and \(Y\) for
the old system of observations with all \(v\)-values,
using \(Q,R_1,R_2,\ldots\) at default.  The full
conditioning is
\[
                     \Omega=\xi_*\vee\bigvee_n D_{i_n}^0
\]
as in Chapter~\ref{arity:hamming}.  Each individual
trial environment \(\Omega_{R_n}\), restricted to
\(P+v+R_n\), is contained in \(\Omega\).

\begin{lemma}\label{arity:old}
The conditional law of the whole system with all
\(i_n=1\) given \(\Omega\) is its law given
\(\xi_*\).  In particular the old system \(Y\)
has its old law specified by \(\xi\).
\end{lemma}

\begin{proof}
Take a bounded cylinder test in the indicated
system, subtracting its mean given \(\xi_*\).
This mean is an integral in the corresponding
restricted law.  If the result has nonzero
projection on \(\Omega\), it has nonzero integral
against a bounded environmental coefficient and
a product of finitely many cylinder tests, each
assigned to a probe \(i_n\) where it is at \(0\).
Remove the distinct assigned indices one after
another using the repeated Cauchy--Schwarz
operation.

Explicitly, use a long pool of ordinary twins in
the interval at \(i_n\), with common preset \(0\).
Place \(i_n\) at one varying member.  All terms
assigned to this index are identical at every
placement.  Drop them by Cauchy--Schwarz as in
Lemma~\ref{arity:duplicate}, retaining all environmental
coefficients with the surviving terms and moving
the centering to the corresponding restriction.
The real off-diagonal inner products of these
terms are constant by the original singleton
stationarity, before conditioning on any of the
response observations.  A nonzero integral thus
persists for two distinct placements with one
copy conjugated.  The centered tests now use
\((1,0)\) and \((0,1)\) at the two new positions.
All remaining terms assigned to later indices
retain their designated zero letters there.  Repeat
for those indices.

At the end only environmental coefficients and
copies of the centered test or its conjugate
remain.  These copies occupy distinct assignments
on the new pairs of positions, using only \(0,1\)
at each position.  This list is proper at every
position since \(m\ge3\).  Thus the systems of
observations used by the copies are independent
given the original enlarged environment, by
successive proper cuts, and all copies are
centered given that environment.  This contradicts
the nonzero integral.  Approximation by finite tests
proves the lemma.
\end{proof}

\begin{lemma}\label{arity:old-projection}
At \(v\), under the law given \(\Omega\), the full
\(M_l\) on old inputs lies in the old response field
of role \(l\) and is the old \(M_l\) of the
\(\xi\)-law.
\end{lemma}

\begin{proof}
The intrinsic old law is unchanged by
Lemma~\ref{arity:old}.  Proper independence at
\(v\) holds by Lemma~\ref{arity:conditioning}.
For the range assertion take a bounded test of the
full \(v=l\) field and subtract its projection onto
\(\Omega\) joined to the old field of that role.
By Lemma~\ref{arity:conditioning}(i) the projection
uses just \(\Omega\) restricted to \(v=l\)
along with the old field.  Against products of
old inputs in the other \(v\)-roles and arbitrary
\(\Omega\) tests, move \(v\) in the opposing
cylinders to an unused \(l\)-default position of
\(P^-\), past all used positions on the left.
This is possible after bounded approximation of
the residual in the indicated restricted fields.
The move keeps the residual approximants unchanged.
The opposing inputs are now tests of the old
\(v=l\) field and the opposing coefficients remain
in \(\Omega\), since the distinguished probes
are unmoved.  Thus the residual is orthogonal to
the product as claimed.
\end{proof}

\begin{proposition}\label{arity:quant}
On an event of \(\xi\) with a selected old
\(v\)-tuple \((h_j)\) of unit vectors and coefficient
\(c_0\), almost surely in the extension there is
a perfect tuple \((z_j)\) given \(\Omega\) whose
projection in each role onto the old observations
of that role is
\[
                           a_j h_j,\qquad
                  |a_j|=|c_0|^{1/(m-2)} .
\]
\end{proposition}

\begin{proof}
Use Proposition~\ref{arity:trial} on one trial.
When available choose a perfect tuple with nonzero
pairing in role \(1\) against \(h_1\).  Multiply
its role \(1\) function by a phase depending on
the trial environment so that the pairing is
positive real.  Take this resulting function as
\(Z_n\) in the \(n\)-th trial, using zero on
failure and outside the original event.  Use the
same measurable choices on the trial restrictions.
Then
\[
                        a(\xi)=\E[Z_1\overline{h_1}\mid\xi]>0
\]
on the original event.

The restricted environment and observations of the
successive trial blocks are iid given \((\xi,Y)\)
by Lemma~\ref{arity:independent-cuts}.  Here the
old positions of \(P^+\) are available on the
right for the movement of any finite set of
trial positions.  We may hold \(Q\) at default
in this argument.  Thus in \(L^2\)
\[
          \frac1n\sum_{k=1}^n Z_k\overline{h_1}
               \longrightarrow
                     \E[Z_1\overline{h_1}\mid\xi,Y] .
\]
The second moment is finite since the tests \(Z_k\)
are bounded by one and \(h_1\) has conditional
norm one.  On projecting to \(\Omega\), the limit
becomes \(a(\xi)\) by Lemma~\ref{arity:old}.
Passing to an almost surely converging subsequence
shows that at least one trial has
\(\E[Z_k\overline{h_1}\mid\Omega]\ne0\) there.
Its success event and product phase were measurable
in \(\Omega_{R_k}\subseteq\Omega\).  The perfect
product remains an identity after conditioning
on \(\Omega\).

It remains to quantify the projection.  In the
individual conditional space let \(u_j\) be the
projections of this perfect tuple onto the old
fields.  The deterministic product of modulus one
and proper independence give the simple adjoint
identity \(R_l z_l=\gamma\bigotimes_{j\ne l}
\overline{z_j}\) for some \(|\gamma|=1\).
By Lemma~\ref{arity:old-projection}, testing on
old inputs gives
\[
                 R_l^{\rm old}u_l
                         =\gamma\bigotimes_{j\ne l}\overline{u_j}.
\]
As in Lemma~\ref{arity:simple}, the nonzero
pairing in role \(1\) and the old diagonal
expansion imply \(u_j=a_j h_j\), all \(a_j\ne0\).
In absolute values the equations read
\[
                    |c_0|\,|a_l|=\prod_{j\ne l}|a_j| .
\]
All magnitudes coincide, giving the claimed size.
Thus the estimate is independent of the probabilities
of the individual successful trials.
\end{proof}

\section{A common incoming law for every old word}

We return to the array of
Chapter~\ref{arity:chapter}, with the bounded centered
tests \(f_{a,j}\) and the positive \(\delta\) of
\eqref{arity:lower-bound}.  Fix an old word \(w\).
When \(\max_a |a_{a,w}(\xi)|\ge\delta\), choose a
witness \(a\) and expand its joining by
Theorem~\ref{arity:diagonal}.  Write the absolute
summands as
\[
        t_s=|c_s|\prod_j
                     |\langle f_{a,j}(X_w),e_{j,s}\rangle| ,
\]
where in role \(j\) the old entry \(X_w\) is
read with \(v=j\) and all other ordinary positions
at default.  In the actual old law each entry
still has law \(\mu\) by
Lemma~\ref{arity:saturate}(ii).  Thus the constant
tuple contributes zero.  By Bessel and Hölder,
\(\sum_s t_s^{2/m}\le1\).  Since
\(\delta\le\sum_s t_s\), some term has
\[
      |c_s|\ge\gamma,\qquad
      |\langle f_{a,j}(X_w),e_{j,s}\rangle|\ge\gamma
      \quad(j\in I),\qquad \gamma=\delta^{m/(m-2)} .
\]
Indeed the sum is at most
\((\sup_s t_s)^{1-2/m}\), and the positive maximum
is attained.  Make this selection measurably and
apply Proposition~\ref{arity:quant}.  It follows
that on this event in the original environment,
almost surely in the full extension there is a
perfect tuple over \(\Omega\) with
\begin{equation}\label{arity:detected}
        |\langle f_{a,1}(X_w),z_1\rangle|
                      \ge\beta,\qquad
                 \beta=\gamma^{1+1/(m-2)}>0 .
\end{equation}

We explain carefully the incoming law on which the
perfect functions for different words will be compared.
Use \(P^-+v+Q\) as the ordinary region and bundle
the observations on all finite deviations on
\(R_1+R_2+\cdots+P^+\) into each response.  This is
still a compact metrizable response space.  Let
\(\Xi'\) be the conditional law of this array given
\(\Omega\).  It has proper independence of entire
columns in the ordinary region by
Lemma~\ref{arity:conditioning}(ii).  It is singleton
stationary in distribution.  Indeed the ordinary
region is a dense order without endpoints with
every default dense.  Any two finite placements
and their finitely changed exterior defaults are
related by a color-preserving order isomorphism
off the prescribed positions, extending the
identification of those positions.  Keep the
bundled order fixed.  The original environments
and observations have the same joint distribution
under this map by their finite restriction rules.
The map takes the entire conditioning data to the
corresponding data, also for the countably many
probes since all are in the fixed order.
Disintegration therefore gives the asserted
stationarity.  In particular we can apply the
incident line lemma to \(\Xi'\) using its own
projective extensions as a random law.

Write \(\Xi'_0\) for its restriction with \(v=1\).
By Lemma~\ref{arity:conditioning}(i) this is measurable
in \(\Omega\) restricted to \(v=1\).  The event
\(\max_a |a_{a,w}(\xi)|\ge\delta\) has conditional
probability at least \(\delta\) given that restricted
environment.  For the original environmental part
this follows from \eqref{arity:lower-bound} and
Lemma~\ref{arity:independent-cuts}: given \(\xi_P\)
the environment on \(P+v\) and that on
\(P+(Q+R_1+R_2+\cdots)\) are independent.  The
response data of the restricted conditioning have
law given \(\xi_*\) already determined by the
second of those environments, so giving them does
not change this conditional probability.  Consequently
the existence of a perfect tuple satisfying
\eqref{arity:detected} for some \(a\) has probability
at least \(\delta\) given \(\Xi'_0\).  This last
existence event is a property of the individual
law \(\Xi'\), by the measurable enumeration of
perfect tuples, regardless of the richer data used
to obtain the witness.

Almost every \(\Xi'_0\) works for every \(w\) at
once since \(W_N\) is finite.  In this incoming
law the old chart at default has law \(\tau\)
by Lemma~\ref{arity:old} and the single-address
property.  Apply Lemma~\ref{arity:incident} to the
new singleton stationary family with \(v=1\) as
root and old reservoir \(P^-+Q\).  Perfect functions
in that role belong to matched lines.  For instance
their simple adjoint formulas in the diagonal
expansion imply this by the simple tensor argument.
Hence almost surely in the incoming law one
countable orthonormal list supplies all the perfect
lines of almost every incident extension.

\begin{corollary}\label{arity:common}
For each \(N\) there is a probability space carrying
the old chart of law \(\tau\) and a countable list of
orthonormal functions of modulus one, with a random
choice of a subset of the list, such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item for almost every choice, each integer monomial
on finitely many chosen functions has mean zero or
is almost surely constant,
\item for each \(w\) there are \(a=a(w)\in\mathcal H\)
and a list member \(z_w\) with
\[
       |\langle f_{a,1}(X_w),z_w\rangle|\ge\beta,\qquad
       \Prob\{z_w\text{ is chosen}\}\ge
                         \delta\beta^2/|\mathcal H| .
\]
\end{enumerate}
All the constants are independent of \(N\).
\end{corollary}

\begin{proof}
Fix a typical incoming law as above and draw the
incident extension by disintegration.  Use only
the list lines having positive probability to be
perfect there, with any fixed unit representatives.
Each representative has modulus one in the common
incoming space because its line can be perfect.
Choose the subset consisting of the perfect lines
at the incident extension.  Their monomial property
was proved after \eqref{arity:perfect-product}.
For each \(a,w\) at most \(\beta^{-2}\) members
can meet the correlation bound by Bessel.
The probability at least \(\delta\) just proved
therefore gives (ii) by a union bound.
\end{proof}

% --- arity10 ---
\chapter[Transferring the phases]{A common group and the return to the prefix}
\label{arity:transfer}

\section{A compact group for varying lists}

Only finitely many list members in
Corollary~\ref{arity:common} need be kept for fixed
\(N\), namely the distinct \(z_w\) there.  Denote
them by \(z_1,\ldots,z_b\) on the common probability
space, with law denoted here by \(\lambda\).  Each
is nonconstant because it pairs with a centered test.
A random subset \(S\subseteq[b]\) is specified,
retaining the chosen members in the corollary.
For each possible \(S\) of positive probability,
every integer monomial in the specified functions
has mean zero or is constant.  No such assertion
is required for a monomial using functions that
never occur together.

\begin{lemma}\label{arity:group}
After multiplying each \(z_i\) by a fixed phase,
there are a closed subgroup \(G_0\) of the torus
of \(b\) unit complex coordinates and a probability
kernel \(K_t\) from this group to the original
observations, with the following properties.
Averaging \(K_t\) over Haar gives \(\lambda\).
For the coordinate character \(\chi_i\) of \(G_0\)
and every bounded test \(f\) of the original
observations,
\begin{equation}\label{arity:group-transfer}
   \int K_t(f)\overline{\chi_i(t)}\,dt
                         =p_i\int f\overline{z_i}\,d\lambda ,
              \qquad p_i\ge\Prob\{i\in S\}.
\end{equation}
All \(\chi_i\) are nontrivial.
\end{lemma}

\begin{proof}
Choose one point in the support of the joint
\(z\)-law and divide each coordinate by its value
there.  Every constant monomial now equals one.
Let \(G_0\) be the closed subgroup generated by
the normalized support.  The original vector is
\(G_0\)-valued almost surely.  For each \(S\) of
positive probability the law of its indicated
coordinates is precisely the projection of Haar,
since every monomial has the same integral by the
monomial property and the definition of \(G_0\).
Such monomials determine a law by continuous
approximation.

For Haar \(t\) sample the original observations
conditioned on those coordinates agreeing with
the corresponding coordinates of \(t\).  Regular
conditional probabilities apply by the preceding
equality of marginals.  Average these kernels over
the distribution of \(S\) to obtain \(K_t\).
Before this last average, the integral on the left
of \eqref{arity:group-transfer} is zero if \(\chi_i\)
is nontrivial on the kernel of the coordinate
projection to \(S\), by Haar translation there.
Otherwise \(\chi_i\) is determined by the selected
coordinates and agrees with the actual normalized
\(z_i\) under this coupling.  This latter case
includes every \(S\) containing \(i\).  Averaging
gives the formula.  Nonconstancy implies nontriviality.
\end{proof}

\section{Equalizing a list of characters}

We use the following consequence of
Lemma~\ref{frame:flatten}, spelling it out for
circle-valued characters.  Only plain parameter
maps, with no auxiliary offsets, are used in this
chapter.  For a rooted alphabet the lemma applies
by using the finest alphabet at all levels and
projecting to ancestors, as in
Lemma~\ref{lem:parameter}.  In particular lower
auxiliary letters with their corresponding copies
at finer levels are included.

\begin{lemma}\label{arity:equalize}
Fix a target chart size, a positive tolerance
\(\epsilon<1\), and a number \(b_0\ge1\) of bounded
tests per word.  In a sufficiently large chart,
give each word \(w\) a character \(\chi_w\) of
a common compact metrizable abelian group \(G_0\)
and \(b_0\) Borel tests \(g_{w,a}\) on that group
bounded by one.  Then on a subchart of the target
size there is an empirical probability \(\sigma\)
on \(G_0\) satisfying
\[
 \left|\int g_{w,a}\,d\sigma-\int g_{w,a}\,dt\right|
          <\epsilon,\qquad
 |\chi_w(t)-\chi_{w'}(t)|<\epsilon
                             \quad(t\in\operatorname{supp}\sigma)
\]
for all tested indices and retained words.  Here
\(dt\) denotes Haar probability.  We may avoid
any prescribed Haar null set on the support.
\end{lemma}

\begin{proof}
Color the unit circle by finitely many sets of
diameter less than \(\epsilon/3\).  Choose \(m'\)
large enough that on an \(m'\)-chart this number
of colors admits a monochromatic subchart of the
target size, by Lemma~\ref{lem:parameter}.  Choose
\(0<\eta<1\) with
\(b_0^2 |W_{m'}|\eta<\epsilon^2/2\), then \(L\)
with \(1/L<\eta/8\).  Choose an intermediate size
\(M\) sufficient to reach \(m'\) by monochromatic
restriction for lists of \(L\) circle colors.
Apply Lemma~\ref{frame:flatten} with target \(M\),
tolerance \(\eta\) and the weights
\[
       \nu_w(\alpha)=\frac1{b_0}
                  \sum_a |\widehat g_{w,a}(\alpha)|^2
                           \quad(\alpha\ne1).
\]
They have mass at most one by Parseval.  Obtain
\(L\) translations \(\theta_j\) common to the
whole \(M\)-chart, for which every retained test
satisfies
\[
        \int\left|\frac1L\sum_{j=1}^L g_{w,a}(t+\theta_j)
                        -\int g_{w,a}(y)\,dy\right|^2dt
                                           < b_0\eta .
\]
Color by the list of colors of the \(\chi_w(\theta_j)\)
and take the \(m'\)-chart.  By the last bound and
a union bound there is a common \(t\) for which all
the deviations are less than \(\epsilon\), also
avoiding the null set at all \(t+\theta_j\).
Finally color by \(\chi_w(t)\) to obtain the
target subchart.  The uniform empirical measure
of the \(t+\theta_j\) works by multiplicativity.
\end{proof}

\section{Contradicting extremality}

\begin{proof}[Proof of Theorem~\ref{arity:upgrade}]
For each \(N\) we have a list as in
Corollary~\ref{arity:common}.  Apply Lemma~\ref{arity:group}
on the corresponding incoming space.  The averaged kernel
retains the old chart law \(\tau\), with its legal
liftable support.  For each \(w\) there is a
nontrivial \(\chi_w\) with
\[
     \left|\int K_t(f_{a(w),1}(X_w))
                         \overline{\chi_w(t)}\,dt\right|
                          \ge \delta\beta^3/|\mathcal H|=:\kappa>0 .
\]
The functions are real.  Color the words by \(a(w)\)
and by the choice of a phase \(\omega\) from a fixed
finite set making the real part of the displayed
integral multiplied by \(\omega\) at least
\(\kappa/2\).  By Lemma~\ref{lem:parameter} pass
to an arbitrarily large subchart with constant
choices.  Write \(f=f_{a,1}\) and
\[
                 u_w(t)=\operatorname{Re}
                              (\omega\overline{\chi_w(t)}) .
\]
These functions have Haar mean zero and
\[
             \int u_w(t)K_t(f(X_w))\,dt\ge\kappa/2 .
\]

Fix a target dimension \(n\), a finite list of
real continuous tests \(\phi\) on \(B_q\) bounded
by one, and small \(\epsilon>0\).  Include \(f\)
in the list.  Use Lemma~\ref{arity:equalize} on
the characters and tests
\[
             u_w(t),\quad K_t(\phi(X_w)),\quad
                               u_w(t)K_t(\phi(X_w)).
\]
Require the resulting chart large enough for the
further finite coloring below.  All size choices
are uniform in the group and the tests.  Avoid
the Haar null set where the original legal support
property of the kernels may fail.  Choose one
retained word \(w_0\).  With \(u=u_{w_0}\), equality
to within \(\epsilon\) on the empirical support
gives, at every retained word,
\[
 \begin{split}
    \left|\int u\,d\sigma\right|&<\epsilon ,\\
    \left|\int K_t(\phi(X_w))\,d\sigma-\mu(\phi)\right|
                  &<\epsilon,\\
    \int u K_t(f(X_w))\,d\sigma&\ge\kappa/2-2\epsilon .
 \end{split}
\]
Sample the chart from \(K_t\) using separately the
two laws proportional to \((1\pm u/2)d\sigma\).
These are probability mixtures on the required
support.  The average of their expectations for
each \(\phi(X_w)\) differs from \(\mu(\phi)\)
by at most \(3\epsilon\), since the normalizations
are within \(\epsilon/2\) of one.  The difference
of the two expectations of \(f(X_w)\) in the
indicated order is at least \(\kappa/2-4\epsilon\).
Indeed normalization changes the expectation
computed with either unnormalized measure by at
most \(\epsilon/2\).

Color each word by the two lists of test expectations
rounded to accuracy \(\epsilon\).  A sufficiently
large retained chart thus gives, by
Lemma~\ref{lem:parameter}, a subchart of dimension
\(n\) where the two lists each vary by at most
\(2\epsilon\).  Use \(n\to\infty\), a growing
countable determining family of tests and
\(\epsilon\downarrow0\).  Pass to a subsequence
with the same chosen \(f\), possible by finiteness,
and with convergent laws at one reference word
for the two measures.  The laws then converge
uniformly over the retained words in the weak
metric.  By liftable support and prefix restriction
as in Chapter~\ref{arity:chapter}, their limits
\(\mu_+,\mu_-\) belong to \(K_q^0\).
We have
\[
             (\mu_++\mu_-)/2=\mu,\qquad
             \mu_+(f)-\mu_-(f)\ge\kappa/2>0 ,
\]
contradicting the choice of the extreme law \(\mu\).
This rules out the first failing list and proves
the theorem.
\end{proof}

\part{Comparisons on a dense chart}
% --- comparison1 ---
\chapter[Multilinear bias]{Multilinear bias and proper partitions}
\label{comparison:inverse}

We start with the finite algebra needed to analyze a comparison of
two prescribed settings.  In this and the next chapters a
\emph{proper product} on a list of argument slots is a product of
functions of the parts of a partition of the list into at least
two nonempty parts.  By grouping parts one may always use two.
For multilinear forms the factors are multilinear.  The partition
rank is the minimum number of proper products in a sum for the
given function.  A bound on rank in one slot means that the
function is zero.  We write $e(t)=\exp(2\pi i t)$ for $t\in\T$.

\section{An inverse for countable forms}

Use the residue ring $R=\Z/Q\Z$ with primitive character
$a\mapsto e(a/Q)$, where the notation uses any integer
representative.  For a multilinear form $T$ on finitely generated
free $R$-modules, its bias is
\[
                 \operatorname{bias}(T)=
                 \E_{x_1,\ldots,x_m} e(T(x_1,\ldots,x_m)/Q)
\]
with independent uniform inputs.  This is nonnegative by
averaging first in one variable.  That averaging tests the
vanishing of a homomorphism, so restricting any input to a
submodule can only increase the bias.  This also applies to any
linear substitution, by uniformity on its image.  Thus on free
modules of arbitrary ranks one may take the infimum over finite
coordinate restrictions.  On countable modules the biases on
increasing finite exhaustions decrease to this infimum.

Bias is supermultiplicative under addition.  Indeed, take the
direct sum on independent input lists and then use the diagonal
substitution in each slot.  A proper product has bias at least
$1/Q$.  Average first in one variable and require the factor
missing this variable to vanish.  This happens with probability
at least $1/Q$ by averaging in one of the arguments of that
factor.  In particular rank at most $R_0$ implies bias at least
$Q^{-R_0}$.

\begin{theorem}\label{lem:rank-inverse}
For fixed $m,Q$ and $\delta>0$, bias at least $\delta$ implies
partition rank bounded in terms of $m,Q,\delta$ alone, for
finite or countable free inputs.
\end{theorem}

We give the proof, including the uniformity.  We first prove
finiteness on countable inputs over a prime field $K=\F_p$.

For each nonempty subset $J$ of a slot set write $V_J$ for the
space of multilinear forms on those slots, with its compact
metrizable coefficient topology.  Write $L_J$ for the linear
span of its proper products.  This is a countable union of
compact sets, since the rank at most $r$ condition is a finite
union of compact images of products of coefficient spaces.
Choose representatives for a basis of $V_J/L_J$, for every
$J$.  The products of these representatives over the parts of
all partitions of any $I$ form a basis of $V_I$.  To span,
expand downward in the number of slots.  For independence, in a
finite putative relation take a block $J$ of largest size
appearing.  Fix arguments off $J$ and reduce modulo $L_J$.
Every term without the block $J$ splits it, hence disappears.
The coefficients of the individual representatives on $J$ vanish
as functions of the other arguments.  Induction on the remaining
slots now gives the assertion, using scalars for empty
complements.

The coordinate tensor of a form for a given partition $\pi$
uses these basis labels on the blocks of $\pi$.  It has finite
support.  If the form has partition rank at most $r$ and
$|\pi|\ge2$, this tensor has partition rank at most $r$ in its
$|\pi|$ slots.  Indeed a term on a bipartition contributes only
when $\pi$ refines it, and then contributes the product of the
corresponding coordinate tensors of the two factors.

\begin{lemma}\label{comparison:fixed-factors}
Let $|I|\ge2$ and let $\Lambda\subset V_I$ be a closed linear
subspace all of whose forms have rank at most $r$.  There are
finitely many fixed forms $B_j\in V_{J_j}$ on nonempty proper
subsets of $I$ such that
\[
                    \Lambda\ \subset\
                    \sum_j B_j V_{I\setminus J_j}.
\]
\end{lemma}

\begin{proof}
Take a Haar sample in $\Lambda$ and choose measurably a
decomposition in at most $r$ proper products.  One may first
choose the first eligible partition list and then fix successive
coefficients among those still admitting completion.  Feasibility
is compact at each finite stage.  The same rule, after first
choosing the least possible rank, works on $L_J$.

Process the proper nonempty subsets $J$ in decreasing order of
size.  At a step take the random finite list of factors on
exactly $J$ in the current expansion into partition products.
For each possible list length and each linear combination, the
cosets modulo $L_J$ having positive probability for that
combination on the length event are countably many, since they
are measurable and disjoint.  Let $S_J$ be the span in
$V_J/L_J$ of all these cosets.  It is countable.  Fix
representatives of a basis of $S_J$ and call these shared
representatives.  Select from the actual list a basis for its
span modulo $L_J$ and $S_J$, called the private list.  Express
each current factor as a combination of shared and private
representatives and a remainder in $L_J$.  Expand this remainder
on smaller slots.  All these operations can be made measurably
by taking first choices, since membership modulo the countable
span uses a countable union of translates of $L_J$.  Process
one subset at a time, with each operation introducing new
unprocessed factors only on smaller subsets.

For independent Haar samples, almost surely the private lists
on each $J$ are jointly independent modulo $S_J$ and $L_J$.
Indeed condition on the earlier samples.  Their span together
with $S_J$ is countable in the quotient.  A nonzero combination
of the new private list avoids $S_J$ by definition.  Its chance
of landing in any other prescribed coset is zero, by considering
the countably many lengths, sublists and linear combinations of
the original list at this step.  All the equalities used here
are measurable even with the earlier samples variable.

Extend these shared and private representatives to the bases
above, now as a pointwise algebraic choice.  Suppose a sample
has a nonzero product of exclusively private representatives
after collecting coefficients, with positive probability.
Some fixed partition $\pi$ has this property with positive
probability.  We can choose arbitrarily many samples, say $N$,
all satisfying this condition and the joint independence of
their lists.  In the sum of the samples project the $\pi$
coordinate tensor in each slot to the $N$ private basis labels
selected from one such term per sample.  The projected tensor
is diagonal with $N$ nonzero coefficients, since a term can
survive only on labels of its own sample.  Its partition rank
is at most $r$, by the coordinate observation and linear
restriction.  This contradicts the bias lower bound $p^{-r}$ for
large $N$, since a nonzero-diagonal tensor of length $N$ on $j$
slots has bias
\[
                      (1-(1-1/p)^{j-1})^N
\]
by independence of coordinates and averaging the last input.

Almost surely, therefore, each surviving term has a shared
factor.  Up to a null set $\Lambda$ lies in the countable union
of its intersections with the indicated sums for finite lists
of shared factors.  Each intersection is a closed subspace by
compactness of the other coefficient spaces.  One has positive
Haar measure and hence finite index.  Adding the side factors
of decompositions of finitely many coset representatives proves
the claim.
\end{proof}

We prove finiteness of rank by induction on $m$.  For $m=1$
positive bias forces zero.  For $m\ge2$ take the compact
closure $\Lambda$ of the image of the first input under the
slice map $x_1\mapsto T(x_1,\cdot)$.  The uniform laws on
growing finite input spaces push forward to Haar on $\Lambda$
in the limit, by eventual stabilization of each finite
coefficient projection.  Fix a finite restriction of all
other slots.  The mean bias on this restriction under Haar is
at least the bias of $T$.  Letting the restrictions increase
shows that a positive measure of the slices have positive
bias.  For $m=2$ a positive measure of slices are zero, so the
slice image is finite and $T$ has finite rank.  Otherwise
induction gives a compact set $C$ of positive Haar measure of
slices of rank at most some $r$.  The difference $C-C$ contains
an open subgroup, since the translates of $\1_C$ are continuous
in $L^2$ by approximation on finite coordinates, and $\Lambda$
has a neighborhood basis of open subgroups.  This subgroup has
rank bound $2r$.  Apply \cref{comparison:fixed-factors} there.
The preimage in the first slot has finite codimension.  On it,
lift the slice map linearly through the sum of the indicated
products, using an algebraic linear section of the surjection
from the direct sum of the complementary spaces.  The lifted
factors are now multilinear in the first argument as well.
A finite dimensional complement in the first input adds only
finitely many terms, each with a linear factor there.

\section{Uniformity and scalar rings}

For the uniformity we record a finite witness.  Any form of
finite partition rank over $K$ is a sum of products over proper
partitions using as factors only contractions
\[
                T(x_J,a_{[m]\setminus J})
\]
at fixed tuples of vectors, allowing scalar coefficients.
Indeed, starting from any finite proper expansion, process
blocks $J$ in decreasing order of size.  The terms using $J$
as a block can be written
\[
              \sum_i f_i(x_J)c_i(x_{[m]\setminus J}),
\]
where the $c_i$ are linearly independent, chosen as a sublist
of the original complementary products.  Evaluate the
complementary slots at finitely many tuples giving an
invertible matrix for the $c_i$.  In the other terms $J$ is
either split, giving proper products on $J$, or contained
in a larger block already converted, giving contractions
on $J$.  Solving the linear system expresses each $f_i$
as a sum of contractions and proper products on $J$.  This
introduces no new unconverted factors of the current size
or larger.  At size one there are no split terms.

If uniformity failed on finite field inputs, take forms of
bias at least $\delta$ with ranks tending to infinity.  Keep
a growing list of vectors in each slot for each form.  Enumerate
all proposed finite contraction formulas whose pinned vectors
are specified by indices in the lists, scheduling each at a
stage after its indices have been included.  This can be done
by appending arbitrary vectors at every stage and deferring
formulas until their indices exist.  At each stage append to
the lists a tuple witnessing failure of the current formula
for every sufficiently late form.  Failure is guaranteed by
the fixed number of terms and the diverging ranks.  Take
successive infinite subsequences making the finite coefficient
tables on the lists constant.  The resulting consistent tables
define a form on countable free vector spaces of bias at least
$\delta$, since each finite table is a linear pullback of
one of the forms.  Every scheduled formula fails there, by
the retained witnesses.  Finiteness on countable inputs and
the finite witness contradict this, since arbitrary fixed
vectors in the countable free spaces expand in finitely many
basis vectors.  This proves uniformity on finite field inputs,
and compactness of the factor coefficient spaces gives the
same bound on countable inputs.

For $R=\Z/p^k\Z$ restrict one input to multiples of $p^{k-1}$.
The reduction modulo $p$ has bias at least $\delta$.  Lift a
uniformly bounded rank decomposition of this reduction to a
multilinear form $B$ over $R$ by lifting the factor coefficients.
Then $T-B$ has bias bounded below positively in terms of the
data, by supermultiplicativity.  It is $p$ times a form over
$\Z/p^{k-1}\Z$ of the same bias.  Induct on $k$ and lift
the resulting decomposition.  The Chinese remainder theorem
handles a general $Q$, since bias splits as a product with
primitive characters on the components.  This completes the
proof of \cref{lem:rank-inverse}.

\begin{lemma}\label{comparison:countable}
For fixed $m,Q$ the set of biases on finite and countable free
modules is countable.
\end{lemma}

\begin{proof}
First consider $R=\Z/p^k\Z$.  Lift representatives of the
primitive bases $V_J/L_J$ over $\F_p$ coefficientwise to
multilinear forms over $R$.  Products over partitions of these
lifts form an $R$-basis of every multilinear form module.  To
span, reduce modulo $p$, lift an expansion, subtract and divide
the remaining coefficient table by $p$, inducting through the
powers.  Independence follows by reducing a relation and
dividing all coefficients by $p$ successively.

On independent uniform inputs in increasing finite coordinate
modules, any finite list of these distinct primitive lifts,
on their various subsets of slots, converges jointly in law
to independent uniform residues.  Indeed take a nontrivial
character test, and an inclusion-maximal slot set $J$ carrying
a nonzero coefficient.  All other supports except $J$ miss
at least one variable in $J$.  By repeated Cauchy--Schwarz
in these variables, the $2^{|J|}$-th power of the absolute
test is at most the bias of the combination on $J$.  Here
the alternating difference uses independent uniform differences
in the slots of $J$.  Divide out the common power of $p$
from its coefficients, reducing the ring accordingly.  The
resulting reduction modulo $p$ is a nonzero combination of
primitive forms, so has zero limiting bias by
\cref{lem:rank-inverse}.  Restriction of one input to the
appropriate multiples shows the same vanishing for the
original combination.  This proves the assertion by Fourier
inversion.

Each form has a finite expansion in the product basis.  Its
bias is thus the average of a fixed phase polynomial on
finitely many independent uniform residues.  There are only
countably many such averages.  The Chinese remainder theorem
finishes the proof.
\end{proof}

% --- comparison2 ---
\chapter[Exchangeable phases]{Averages of exchangeable phases}
\label{comparison:exchangeable}

\section{A lower degree identity}

Let a finite set of types have countably infinite pools, and
suppose the law of $a=(a_I)$ on the nonempty site sets of sizes
at most $m$, with values in $\T$, is invariant under the finite
permutations preserving types.  Write $\mathcal I$ for the
invariant field.  Set
\[
             P_a(v)=\sum_{\emptyset\ne I\subset v,\ |I|\le m} a_I,
             \qquad F_a(v)=e(P_a(v)).
\]
In subset notation the full subset is allowed.  For a vector of
nonnegative counts $n$ take any $S(n)$ of these counts.  A
sequence of probability laws on counts will be called F\o lner
if its total variation distance to its translate by any fixed
nonnegative count vector tends to zero.  In particular all
counts tend to infinity in probability.

We recall two elementary facts about exchangeability.  The
average of any bounded cylinder function over type preserving
embeddings of its support into growing pools converges in
$L^2$ to its invariant conditional expectation.  This holds
even if different positions of a type must use prescribed
disjoint subpools, all growing.  In fact two independent choices
are disjoint with probability tending to one.  The inner product
for any disjoint pair is the squared norm of the invariant
conditional expectation, as seen by using unrestricted growing
initial pools and the reverse martingale convergence of finite
permutation averages.  Testing against invariant functions
completes the second moment argument.  In particular invariant
information is visible on the restriction to any prescribed
infinite subpool of each type.  Also disjoint subarrays are
conditionally independent over the invariant field, by averaging
one of two tests in pools missing the other and testing against
bounded invariant functions.  A law with independent disjoint
subarrays will be called dissociated.  It has trivial invariant
field by the same averaging argument.

\begin{theorem}\label{lem:phase-mean}
For any F\o lner sequence the averages
\[
             \E_n\,\E[F_a(S(n))\mid\mathcal I]
\]
converge weakly in $L^2$ to a common invariant $h$.  For
$m\ge1$ there is a jointly exchangeable extension with a phase
array $b$ of degree at most $m-1$ and an invariant unit scalar
$z$ such that for every finite $v$ simultaneously
\begin{equation}\label{comparison:identity}
            \E[z F_b(v)\mid a]=h(a)\overline{F_a(v)}.
\end{equation}
The scalar convergence of the averages of products holds also
with marks of modulus at most one in place of the unit marks,
by independent rounding with the given conditional means.
\end{theorem}

\begin{proof}
Induct on $m$, degree zero being immediate.  Consider a weak
cluster limit $h_0$ along a subsequence.  Fix a finite set $B$,
a subset $v$ of it, and a bounded cylinder test $D$ on $B$.
Use $A=A(n)$ disjoint from $B$ of counts $n$.  Along this
subsequence
\[
               \E_n\,\E[D F_a(A\cup v)]\ \longrightarrow\
               \E[D h_0].
\]
Indeed one may average the support of $D$ with the positions
of $v$ in $A\cup v$ and those of $B\setminus v$ in separate
large pools outside.  Its averaged value converges in $L^2$ to
$\E[D\mid\mathcal I]$ by the disjoint-pair calculation.  The
F\o lner property now absorbs the fixed counts of $v$.

Split each type into two infinite pools.  Use the first for
the sets $B$ and the second for $A(n)$.  On the first put
\[
 z_n=F_a(A(n)),\qquad
 b_{I,n}=\sum_{\substack{\emptyset\ne J\subset A(n)\\
                         |I|+|J|\le m}} a_{I\cup J},
                         \qquad 1\le |I|<m.
\]
We have $F_a(A\cup v)=z_n F_{b_n}(v)F_a(v)$.  Take a weak
subsequential limit of the averaged laws of the restriction
of $a$ to the first pools, together with $b_n,z_n$, on the
compact product space.  By the averaging fact, $h_0$ is the
same function of that restriction as of the original array
up to null sets.  This follows first for invariant projections
of cylinders, identifying the first pools with the original
pools, and then by $L^2$ approximation.  The last displayed
limit against continuous cylinder tests therefore gives
\eqref{comparison:identity} with $h_0$, and the limit law has
the required symmetries.

Average \eqref{comparison:identity} over $v$ of F\o lner counts
and take expectation.  By induction the left side has a unique
limit, since the conditional expectation of $z$ given $b$ is
invariant.  The right side has limit $\E[h_0\overline{h_1}]$
along any weak cluster choice $h_1$.  Thus
$\E[h_0\overline{(h_1-h_2)}]=0$ for all choices of three
cluster limits including those from different sequences.
Taking $h_0=h_1,h_2$ proves uniqueness.  Weak compactness on
the bounded ball completes the induction.
\end{proof}

\section{Replication and finite denominators}

We will use the following replication property.  A finite
pattern on prescribed sites which has positive probability
can be realized on $l$ copies of each site, holding for every
choice of one copy per site.  Patterns can use open conditions.
To see positivity, take a large disjoint pool for each site,
of its given type.  The expected density of good choices of
one site per pool is positive.  Given the array, the probability
that $l$ independent choices in each pool make every choice
good is at least that density to the power $l^b$ for $b$ sites.
This follows by duplicating one coordinate at a time and applying
Jensen's inequality.  Repeated selections in any pool have
probability tending to zero.  Permutation symmetry gives the
same positive probability at any prescribed layout of the
copies.  The argument is valid on any invariant event of
positive measure.  In particular, for finite-alphabet patterns,
almost surely any pattern occurring anywhere has such replicas
inside prescribed infinite subpools of the appropriate types.
Indeed its invariant conditional occurrence probability is
positive on its occurrence event.  The replicated probability
is then positive there by applying the argument on its
invariant zero event.  The disjoint-pair averaging fact yields
an actual occurrence inside the designated pools.  We can
take countably many patterns, numbers of copies and layouts
simultaneously.

For a circle array on tuples a bounded proper formula means a
sum of a bounded number of proper products over a fixed finite
cyclic ring, read in $\T$ by dividing residues by its modulus.
At order one only the zero formula is allowed.  For symmetric
arrays on distinct indices, a full slot formula holds for all
ordered tuples of pairwise distinct indices.  The slots of the
functions in the formula may initially be distinguished.

\begin{corollary}\label{cor:phase-replication}
Under a separately exchangeable finite-alphabet law, choose $m$
disjoint infinite role pools, with infinitely many sites of each
type in each pool.  Almost surely, a full slot rank or partition
formula bound for the array on the product of these pools implies
the same full slot bound on all distinct tuples.  The implication
holds pathwise outside a fixed null set for all finite bounds,
even when existence of the formula on the pools is only asserted
on an event.
\end{corollary}

\begin{proof}
Use the replication property for all finite patterns with one
copy per role.  Restrict the formula using the copy in role $j$
for the $j$th argument.  Compactness of the factor spaces
over finite alphabets gives the assertion on the whole array.
\end{proof}

\begin{corollary}\label{cor:phase-top}
On $|h|\ge\delta>0$ in \cref{lem:phase-mean}, the top
coefficients have a common finite denominator bounded in
terms of $m,\delta$ and admit a full slot proper formula
of bounded length in terms of the same data.  For $m\ge2$
on any disjoint finite lists $B_1,\ldots,B_m$, the
multilinear form with these coefficients on the rectangle
over the denominator ring has bias at least $\delta^{2^m}$.
At $m=1$ all the coefficients vanish there.
\end{corollary}

\begin{proof}
For $m=1$ use \eqref{comparison:identity} at the empty set
and each singleton.  Otherwise, multiplying that identity by
$F_a(v)$ and averaging over uniform subsets of any fixed finite
set $B$ shows that there exists a choice of lower coefficients
$b$ with
\[
                 |\E_{v\subset B} F_a(v)F_b(v)|\ge\delta.
\]
Outside one null set this holds for every finite $B$, with
$b$ allowed to depend on $B$, by disintegration and
compactness of the finite coefficient spaces.  Partition $B$
into $B_1,\ldots,B_m$.  Repeated Cauchy--Schwarz in the $m$
independent subsets gives
\begin{equation}\label{comparison:bit-box}
  \E e\left(\sum_{i_j\in B_j}
              a_{\{i_1,\ldots,i_m\}}
             \prod_{j=1}^m(\xi^0_{j,i_j}-\xi^1_{j,i_j})\right)
                    \ge\delta^{2^m},
\end{equation}
for independent fair bits.  All terms missing any one part
cancel in the alternating sum.

Apply replication under the conditional law on the indicated
invariant event, if nonnull.  Almost surely each finite array
lies in the support of its marginal.  Thus arbitrarily close
replicas satisfy \eqref{comparison:bit-box}, using a countable
base of open sets.  By continuity the same inequality holds
with each bit difference replaced by a sum of $l$ independent
copies, for every $l$.

For a single entry $u$, write $Z_j$ for these independent
sums.  Conditioning on the first $m-1$ gives
\[
             \E e(u Z_1\cdots Z_m)=
             \E \left|\frac{1+e(uZ_1\cdots Z_{m-1})}{2}
                                      \right|^{2l}.
\]
If $u$ has order $q$, the limit is the probability that
$q$ divides the product of $m-1$ independent uniform residues
modulo $q$.  This tends to zero as $q$ tends to infinity.
A large prime divisor must divide one input, and with bounded
prime divisors some prime power $p^a$ must grow, requiring an
input divisible by $p^{\lceil a/(m-1)\rceil}$.  If $u$ is
irrational, $uZ_1\cdots Z_j$ converges in law to Haar on $\T$
for each $j\ge1$.  For one sum use the displayed characteristic
function at every nonzero integer multiple of $u$.  For an
additional sum use the displayed conditional expression,
bounding it outside a fixed neighborhood of zero by a term
tending to zero, and then shrink the neighborhood.  The same
argument gives limit zero for the displayed expectation at
$m$.  Thus the lower bound forces bounded orders, hence a
common denominator $Q$.  Returning to the full rectangle,
the sums converge jointly modulo $Q$ to independent uniform
residues.  This proves the bias assertion.

Use $m$ disjoint infinite role pools, each containing an
infinite part of every type.  By the bias assertion and
\cref{lem:rank-inverse} the tensor on their product has
a uniformly bounded proper formula.  Almost surely every
finite pattern of top entries occurring anywhere has a copy
with each vertex replicated in each role pool, retaining
the prescribed entries whenever the original vertices are
distinct.  Restricting the formula to those copies gives a
full slot formula of the same bounds on the finite pattern.
Compactness of the finite-alphabet factor spaces and the
finite list of partition choices gives the assertion globally.
\end{proof}

\section{The rectangular average}

Consider an array of unit complex numbers $Z_{i_1,\ldots,i_m}$
on $m$ separate infinite pools, separately exchangeable and
dissociated.  For positive sizes $n_1,\ldots,n_m$ let $c(n)$
be the expectation of the product on their rectangle.  A
signed version chooses two disjoint lists in the last pool,
using the conjugate in the second list, with the same first
$m-1$ sides.

\begin{lemma}\label{lem:rectangle-bias}
The F\o lner limit $\alpha$ of $c(n)$ exists.  It is in a
compact countable set in $[0,1]$ depending only on $m$.
The signed version, with all $m+1$ sizes F\o lner jointly,
has the same limit.  If $\alpha\ge\delta>0$, the array almost
surely has phases in a bounded proper formula, uniformly in
$m,\delta$.  Conversely a fixed bounded proper formula almost
surely gives a uniform positive lower bound.  When the phases
have a fixed finite denominator $Q$, $\alpha$ equals almost
surely the bias of their infinite multilinear form over
$\Z/Q\Z$.
\end{lemma}

\begin{proof}
Apply \cref{lem:phase-mean} with the types given by the pools,
placing the phase entries just on the transversal supports.
Dissociation makes the limit scalar.  For the signed case split
the last pool into two types, retaining dissociation.
Fix the first $m-1$ finite sides.  The products down the last
pool form an exchangeable sequence of unit variables.  Given
its directing measure they are independent, of common mean
$z$ with $|z|\le1$.  The Ces\`aro means of $z^l$ and of
$z^l\bar z^{l'}$ for two independently averaged sizes both tend
to $\1_{\{z=1\}}$.  Choose the sizes in the first $m-1$ pools
uniformly in $[N,2N]$, and the last sizes averaged over
sufficiently long initial intervals depending on $N$.
The laws are F\o lner, so both limits agree and lie in
$[0,1]$.  The uniform proper bound for $\alpha\ge\delta$
is \cref{cor:phase-top}.

Suppose now there is a fixed denominator $Q$.  We justify
the bias formula, including the order of limits.  On initial
pools of lengths $l_1,\ldots,l_m$ form the multilinear
character average, initially using independent fair bits in
each input.  Its expectation tends to $\alpha$ as the minimum
length grows.  Indeed the subset sizes have independent
binomial laws which are F\o lner by unimodality and the
vanishing maximal point probability.  One can successively
replace each input by independent uniform residues modulo $Q$
in the iterated limit of the expected averages.  To verify
this take nested ultrafilter limits of the lengths, outermost
$l_1$, innermost $l_m$, along any fixed free ultrafilter.
For replacement in slot $i$, condition on the other inputs
and the array, writing $a_j$ for the sequence of coefficients
in that slot.  The difference of the two averages there has
mean given by the expectation of
\[
       \prod_{j\le l_i}\frac{1+e(a_j/Q)}{2}
                  -\1_{\{a_j=0\ \text{for all }j\le l_i\}} .
\]
The law of the whole sequence is exchangeable and independent
of the length $l_i$.  It is still such a law after the inner
limits, by compactness and consistency of finite marginals.
In an infinite exchangeable sequence either all entries are
zero or infinitely many are nonzero, almost surely.  Thus
the displayed expectation goes to zero by dominated convergence
as $l_i$ grows.  This proves each replacement in the same
iterated limit.  With uniform inputs the biases decrease in
every length, so the result is the mean infinite bias.  That
bias is separately permutation invariant and hence constant.
The proper formula converse now follows from the elementary
lower bound at the start of \cref{comparison:inverse}.

For nonzero $\alpha$ a finite denominator is available by
\cref{cor:phase-top}.  Thus countability follows from
\cref{comparison:countable}, taking the union over denominators.
To see closedness of the set of possible values, each value
is represented by such a law having $c(n)=\alpha$ for every
positive size vector.  Indeed replace each vertex of each pool
by a disjoint block of independent random size uniform in
$[N,2N]$, and multiply the entries on the product of blocks.
The resulting arrays are separately exchangeable and
dissociated.  The law on any finite pattern conditional on
the block sizes depends only on sizes used there, by the
original permutation symmetry.  Each sum of a fixed positive
number of the sizes in a pool is F\o lner.  Taking a weak
subsequential limit on the countable compact product gives
the indicated constant moments, preserving the symmetries
and independence on disjoint sites.  Now a convergent sequence
of values has a subsequential limit of these laws, again
dissociated and separately exchangeable, with all its moments
$c(n)$ equal to the limiting value.  This proves compactness.
\end{proof}

One useful nonnegative test at finite size takes independent
fair subsets of the first $m-1$ sides, and the difference of
two independent fair subsets of the last side.  For a fixed
array its mean is nonnegative by the squared modulus in the
last variable.  On an array with at most $R_0$ proper products
over $\Z/Q\Z$, this mean is at least a constant
$b(m,Q,R_0)>0$ uniformly over side lengths.  In each product
choose a factor missing the last slot, grouping its parts
if necessary.  Require all the corresponding multilinear
sums on the first sides to vanish.  The zero choice attains
this condition.  Randomize one input at a time while retaining
it.  At a step there is a uniformly positive probability of
attaining any attainable value of a sum of independent fair
bits times vectors in a fixed finite group.  Group the bits
by coefficient and prescribe a residue of the count using the
last $\operatorname{ord}(g)-1$ bits with coefficient $g$,
or prescribe every bit of that group if there are fewer.
This gives the claimed bound.  It holds also in one slot
with the zero formula.  Under a separately exchangeable
dissociated law the mean of the test tends to $\alpha$.
In fact the sizes of the two nonoverlapping parts of the
last subsets have a multinomial law with positive remaining
category and are jointly F\o lner, by conditioning on one
count and applying the binomial estimate to the other.
Use \cref{lem:rectangle-bias} for the resulting signed test.

% --- frame0b ---
\chapter[Finite phase models]{Symmetric coefficients and finite phase models}
\label{frame:phase-model}

\section{An algebraic change of coefficients}

An array on $a$ slots is a function of $a$ pairwise distinct
vertices in the specified slots. A product of arity at most
$s$ means a product on a partition of the slots into blocks of
size at most $s$, with each factor an arbitrary function of its
block. For a symmetric array we shall use \emph{symmetric sums}
of such products. In a symmetric sum the factors themselves
are symmetric, with a prescribed multiset of factor labels,
each having a prescribed arity. Sum over the distinct partitions
of the slots into blocks carrying these labels with the required
arities. Equal labels are indistinguishable. Coefficients can
be included on these sums. In particular no division by the
order of a permutation group is involved. The bound on a formula
refers to the number of sums or products, with slot numbers and
coefficient groups fixed. The arity-zero span on a nonempty set
of slots is zero. An empty set of slots allows constants.

\begin{lemma}\label{frame:uniform-symmetric}
Fix $h\mid P$, $a\ge1$, $0\le s\le a$ and a term bound.
Let $c$ be a symmetric $\Z/h$ array. Suppose $(P/h)c$ in
$\Z/P$ agrees with a sum of the bounded number of products of
arity at most $s$ on all distinct tuples. Then $c$ has a bounded
formula by symmetric sums of arity at most $s$ in $\Z/h$, after
deleting a bounded number of vertices. This holds on finite or
countably infinite sets. The bounds depend only on the indicated
data. The following variants hold.
\begin{enumerate}
\item On sets of size $n\to\infty$ allow a fraction $O(n^{-\xi})$ of
input errors, with fixed bound and $\xi>0$. The output then
allows a fraction $O(n^{-\xi'})$ of errors for a fixed
$\xi'>0$. With an input error tending to zero one may instead
take a bounded formula up to an error tending to zero.
\item For a separately exchangeable array on finitely many
countable infinite types satisfying the hypothesis almost
surely, no deletion is needed almost surely. For one type it
suffices in this assertion to assume the original formula on
increasing tuples only.
\end{enumerate}
\end{lemma}

\begin{proof}
We give a common algebraic argument for the deterministic
assertions. Take a sequence of arrays and a free ultrafilter on
the indices $j$ of the sequence. In finite sizes we may take
$n_j\to\infty$, since bounded sizes cost a bounded exceptional
set. Use the following equivalences on sequences of slot
functions, according to the assertion being proved.
\begin{enumerate}
\item Equality on all distinct tuples avoiding at most a
uniformly bounded number of vertices, on a member of the
ultrafilter.
\item Equality outside a fraction at most $n_j^{-\delta}$ of
the distinct tuples, on a member of the ultrafilter, for some
$\delta>0$.
\item Equality outside a fraction tending to zero along the
ultrafilter.
\end{enumerate}
Call the classes germs. All three equivalences respect sums
and disjoint products. The space for the empty slot set is the
coefficient ring by finiteness.

First work over $\F_p$. At each positive arity choose
representatives for a vector space basis modulo the span of
products on proper bipartitions. Call these representatives
primitive. Transport them to the sets of slots of that arity
by the increasing order. Choose the basis adapted to the
subspace of classes in the quotient admitting a symmetric
representative and take symmetric representatives there. A
germ invariant under permutations admits a symmetric representative
by deleting the union of the exceptional sets for the finitely
many permutations, including all their images, and imposing a
common value on the remaining exceptional tuples.

Products of primitive representatives, one on each block of
a partition, form a basis on every slot set. Spanning follows
by expanding to smaller sets. For independence, in a finite
relation take a block $A$ of largest size and write the terms
with this block as
\[
                         \sum_b b(x_A) C_b(x_{A^c}).
\]
All other terms split $A$ among proper factors. If some $C_b$
is nonzero as a germ, one may choose complementary arguments
at which it is nonzero and the relation still holds as a germ
on $A$. In the first equivalence avoid the bounded exceptional
set of the relation. Such a choice is possible on an ultrafilter
member since otherwise $C_b$ would vanish off a bounded set.
In the second, if the relation has exceptional fraction at
most $n_j^{-\delta}$, the support of $C_b$ has fraction greater
than $n_j^{-\delta/4}$ on an ultrafilter member. The complementary
arguments where the conditional exceptional fraction exceeds
$n_j^{-\delta/2}$ have fraction at most $n_j^{-\delta/2}$.
In the third, the support has fraction bounded below on an
ultrafilter member and one takes a conditional error tending
to zero. Collisions with the chosen arguments cost a bounded
number of vertices or a fraction $O(1/n_j)$. Extend each
restricted factor arbitrarily there. The complementary scalars
can be held fixed along the ultrafilter. This yields a forbidden
nontrivial relation among the primitive representatives on $A$
modulo proper products. Thus every $C_b$ vanishes as a germ.
Independence on fewer slots and deletion of the terms using
$A$ complete the proof. At a singleton there are no proper
products.

The subspace spanned by all products with blocks of size at
most $s$ has precisely those basis elements, by expanding each
factor separately. It is preserved by slot permutations. Every
symmetric germ in this subspace has a symmetric expansion
with the same size bound on the blocks. In fact, for any block
$A$ of size $s$ the complementary evaluation of a symmetric
function is symmetric on $A$. Reducing modulo proper products
shows by the preceding choice of arguments that every $C_b$
for a primitive representative outside the adapted symmetric
subspace vanishes. Apply this to every $s$-block. Group the
remaining expansion by all its disjoint $s$-blocks and their
primitive labels. Their factors are symmetric and hence permute
exactly as the blocks do. The complementary coefficients are
in the smaller-size span, preserved under permutations.
Independence implies that each coefficient is symmetric on
its own slots and transported to the same coefficient for all
permuted lists of the large blocks. Expand the coefficients
by induction on $s$, including the coefficient of the empty
list. This gives the claimed symmetric sums since the largest
blocks distinguish the two stages uniquely. For $s=1$ this
is simply symmetry of the tensor of singleton coefficients.

For $\Z/p^a$ lift the primitive representatives entrywise,
compatibly through all powers. Their products again form a
basis over the ring. Indeed reduce a function modulo $p$, expand
there, lift the expansion, subtract and divide the remaining
entries by $p$ off the exceptional set. Repeat with exponent
one less. For independence reduce a relation modulo $p$,
divide the coefficients by $p$ and repeat, since a multiple
of $p$ vanishes precisely when its quotient vanishes at the
next smaller exponent, off the same exceptional set. The span
with a given bound on the block sizes is described by exactly
the same basis indices at all powers, by expanding the factors.
For symmetric expansion, use the field case, lift the symmetric
factors symmetrically, subtract and divide by $p$. The quotient
is symmetric in the same bounded-size span by the compatible
bases. Induction on the exponent proves the assertion.

For $p^e\Vert P$ and $p^b\Vert h$, $b>0$, the hypothesis says
that a unit times $p^{e-b}$ times any lift of the $p^b$
component of $c$ lies in the indicated span modulo $p^e$.
The compatible bases put that component itself in the same
span modulo $p^b$. Use the symmetric expansion on each component
and combine by the Chinese remainder theorem.

This proves the deterministic uniform claims by contradiction.
For the first equivalence a sequence of failures would exclude
$j$ terms with at most $j$ exceptional vertices. For the second
it would exclude $j$ terms with exceptional fraction at most
$n_j^{-1/j}$. In either case the finite germ expansion contradicts
this at sufficiently large indices in an ultrafilter member.
For clarity about the third equivalence, there is a uniform
term bound for every desired output tolerance, in the sense
that one fixed bound works for all tolerances once the input
tolerance is small enough in terms of the output tolerance.
To see this, in case of failure for each $j$ choose a tolerance
$\eta_j>0$ and a sequence of examples with input errors tending
to zero, excluding $j$ terms up to error $\eta_j$. First use the
third equivalence in each of these sequences and then take
the ultraproduct over $j$, with equality of these first germs
on an ultrafilter member of $j$ as the new equivalence.
The product-basis argument just given applies unchanged. In the
complementary evaluation step a nonzero coefficient is nonzero
as a first germ for each $j$ in a member of the second ultrafilter,
so perform the choices there separately and fix the finitely
many scalars along the two successive ultrafilters. Thus a
finite expansion gives an error tending to zero in the first
ultrafilter for each of arbitrarily large $j$, which contradicts
$\eta_j>0$. This proves the uniform version.

We finish with the exchangeable assertions. With a full formula
on all distinct tuples choose the first admissible bounded
exceptional vertex set in an enumeration. This is a measurable
choice, since feasibility off any fixed set is closed by compactness
of the finite-alphabet factor spaces. A random type-preserving
embedding of any fixed pattern into large finite pools avoids
the exceptional set with probability tending to one. Thus by
exchangeability the fixed pattern admits the symmetric formula
without exceptions almost surely. Exhaustion by finite patterns
and compactness give one global formula. Its witnesses can be
adjoined exchangeably by compact selection and permutation
averaging, taking a weak limit. The finite-patch identities are
closed.

In the one-type case suppose the original formula is only on
increasing tuples. For any positive-probability finite pattern
on $l$ positions make $a$ copies per position, requiring the
pattern on every transversal. This has positive probability.
Indeed in $l$ large disjoint pools average the pattern indicator
over one choice per pool. Duplicating each coordinate to $a$
choices in turn and applying Jensen at each step bounds the
expected complete product from below by the original probability
to the power $a^l$. Repetitions within a pool have negligible
probability. By exchangeability arrange all first copies first,
then all second copies, and so on. On this event use the ordered
formula at the tuple formed by taking copy $i$ of the vertex in
slot $i$. This gives a single full-slot formula on the original
pattern for every ordering of the distinct arguments. Thus
almost surely every finite restriction has a full formula, and
compactness gives the global one. The preceding argument applies.
\end{proof}

\section{A finite counting form}

Use the phase notation
\[
     P_a(X)=\sum_{\varnothing\ne I\subseteq X,\ |I|\le d}a_I,
        \qquad F_a(X)=\exp(2\pi\mathrm iP_a(X)),
\]
where $a_I\in\R/\Z$. For a separately exchangeable phase on
finitely many infinite types write $h_a$ for the weak limiting
invariant mean of \cref{lem:phase-mean}, using F\o lner counts.

\begin{lemma}\label{frame:finite-phase}
On the invariant event $h_a\ne0$, after a countable invariant
partition and an exchangeable extension respecting the types,
$P_a(X)$ is a fixed $\Q/\Z$-valued function of the residues of
the counts of a finite coloring of nonempty faces of sizes at most
$d-1$ in $X$, for every finite $X$ simultaneously. All periods,
functions and finite color sets are fixed on each part. In
particular all the $a_I$ on a part have a common finite period.
\end{lemma}

\begin{proof}
At $d=1$ the phase is zero on this event by
\cref{cor:phase-top}. Otherwise partition first into invariant
sets where $|h_a|$ has a fixed positive lower bound.
By \cref{cor:phase-top} and \cref{frame:uniform-symmetric} we
can represent the top residues $P a_I$ modulo their common
denominator $P$ by finitely many symmetric sums with factors
of smaller arity. In residue notation $P a_I$ means the
integer residue of a representative of $a_I$ multiplied by $P$.
Choose the first feasible formula shape on each part of a
further countable invariant partition, and use the exchangeable
choice of factors. Regard the values of all these factors at a
given face as a single finite color there.

Sum a symmetric product over all $d$-sets in $X$. This counts
weighted families of disjoint blocks with specified labels.
First allow overlaps, requiring just that repeated identical
labels use distinct sets within each such label. If a label
$\ell$ of arity $j$ occurs $b$ times, its contribution for
this unrestricted count is
\[
      \sum_{\sum_c m_c=b}
            \prod_c \binom{N_{j,c}(X)}{m_c}\,u_\ell(c)^{m_c},
\]
where $N_{j,c}(X)$ is the number of $j$-sets of color $c$
in $X$ and $u_\ell(c)$ is the factor value there. Different
labels now contribute multiplicatively. Modulo $P$, this is
a function of the counts modulo $P d!$, since the falling
factorial polynomial modulo $P m!$ determines the corresponding
binomial coefficient modulo $P$. Every extraneous family with
overlap has union of size strictly less than $d$ and nonempty.
Group these contributions by their exact union. This gives a
correction which is a sum over single lower faces, with each
summand determined on that face. Hence for a root-of-unity-valued
function $D$ on a finite count group and a phase array $a'$ of
degree at most $d-1$,
\begin{equation}\label{eq:frame:counts}
            F_a(X)=D\big((N_{j,c}(X)\bmod P d!)_{j,c}\big) F_{a'}(X).
\end{equation}

Expand $D$ in characters of the count group. Each character
times $F_{a'}$ is a phase of degree at most $d-1$. In a jointly
exchangeable extension, conditioning a test of one factor array
on the joint invariant field gives its own invariant conditional
expectation. Indeed permutation averages over the increasing
finite groups are the same and converge by the reverse martingale
theorem. The corresponding weak limiting invariant means also
pull back, by testing against conditional expectations onto that
factor. Thus \eqref{eq:frame:counts} gives the same finite linear
relation for invariant means. Wherever $h_a\ne0$ some character
term has nonzero invariant mean. Partition according to the first
one and apply induction to that term. Its extension can be joined
conditionally independently over its phase array to the current
one, by equivariance of conditional laws for the countable
permutation group. Divide out the selected character and retain
$D$, combining the finite colors and moduli. This proves the
assertion for $P_a(X)$, and inclusion-exclusion recovers each
$a_I$.
\end{proof}

\section{Cloning and uniform graded variables}

Consider a finite list of jointly exchangeable phase arrays
$a^{(1)},\ldots,a^{(l)}$ on a single infinite type, each of
degree at most $d$. We treat the event that every $h_{a^{(i)}}$
is nonzero. The list can include repeated or deterministically
related phases.

\begin{theorem}\label{frame:cloning}
After a countable invariant partition there are a finite abelian
group $H$, subgroups $G_1,\ldots,G_{d-1}$ generating it and
functions $q_i:H\to\Q/\Z$ vanishing at zero, with the following
properties on each part.
\begin{enumerate}
\item On an exchangeable extension, for every finite set $X$,
\[
       P_{a^{(i)}}(X)=q_i\!\left(
           \sum_{\varnothing\ne I\subseteq X,\ |I|<d} t_I\right),
              \qquad t_I\in G_{|I|}.
\]
\item Choose $m$ disjoint blocks $B_1,\ldots,B_m$ independently
of the arrays with counts drawn by a F\o lner law on $\N^m$.
Then the sums
\[
 t'_{r,J}=
   \sum_{\substack{I\subseteq\bigcup_i B_i,\ |I|=r\\
                    \{i:I\cap B_i\ne\varnothing\}=J}}t_I
      \qquad(1\le r<d,\ \varnothing\ne J\subseteq[m],\ |J|\le r)
\]
converge jointly to independent uniform variables in the respective
$G_r$. In particular let $H_j=\sum_{r\ge j}G_r$, putting
$H_j=0$ for $j\ge d$. The limiting law of all
$P_{a^{(i)}}(\bigcup_{j\in X}B_j)$, $X\subseteq[m]$, is
\begin{equation}\label{eq:frame:cloned}
           q_i\!\left(\sum_{\varnothing\ne J\subseteq X}U_J\right)
\end{equation}
with independent uniforms $U_J\in H_{|J|}$.
\item The functions are polynomials of weighted degree at most
$d$, meaning that for $u_i\in H_{r_i}$ and
$\Delta_u q(z)=q(z+u)-q(z)$,
\[
     \Delta_{u_1}\cdots\Delta_{u_b}q_j(z)=0
                        \quad\text{if }\sum_i r_i>d .
\]
Their invariant means are constant on the part and satisfy
\[
                 h_{a^{(i)}}=|H|^{-1}\sum_{z\in H}
                                      \exp(2\pi\mathrm i q_i(z)).
\]
If all $\Delta_u q_i$ are constant, then $u=0$.
\end{enumerate}
For $d=1$ use the trivial group.
\end{theorem}

\begin{proof}
Use \cref{frame:finite-phase} on each coordinate and combine the
count groups. Their joint finite representations are possible
almost surely, by joining the extensions over their phase arrays
with conditional independence. Among representations in (i)
on the given array minimize the tuple
\[
                   (|G_{d-1}|,\ldots,|G_1|,|H|)
\]
lexicographically. There are countably many shapes, including the
functions $q_i$. Feasibility at each shape is closed, by compactness
of the label arrays and closedness of each finite-patch identity.
Thus a first minimizing shape gives a countable invariant
partition. Choose its labels by compact selection and permutation
averaging as before.

For any nontrivial character $\chi$ of $G_r$, write its values
additively with denominator $L=\operatorname{ord}\chi$. The
array $\chi(t_I)$ on the $r$-sets cannot have a finite
partition rank completion on an event of positive probability.
At $r=1$ the excluded condition means vanishing of the array.
Indeed condition on the invariant event of such a completion,
measurable by compactness at each finite bound. At $r>1$ apply
\cref{frame:uniform-symmetric} with denominator $L$ to the
residues. Choose $g\in G_r$ with $\chi(g)=1/L$, lift the factors
and coefficients of the resulting symmetric sum to integers,
and let $s_I$ be this integer expression times $g$. Then
$\chi(s_I)=\chi(t_I)$. The sum of the $s_I$ over $r$-sets of
$X$ is a function of counts modulo finite periods of colors of
faces of smaller size, by the proof of
\eqref{eq:frame:counts} now using the order of $g$. The overlap
corrections are included as further lower colors. At $r=1$ take
$s_I=0$.

Replace the grade-$r$ labels by $t_I-s_I\in\ker\chi$. Adjoin
to $H$ the lower count groups as a direct sum, extending the
grade subgroups in the corresponding smaller grades. Modify
every $q_i$ to add the computed correction to the old input
before evaluation, then restrict the group to the sum of the
new grade groups. The correction at zero is zero. This strictly
reduces the minimized tuple. This argument needs no splitting
of the quotient by $\ker\chi$.

To prove (ii), realize the blocks as initial segments in $m$
disjoint infinite pools. By exchangeability this suffices for
each given count vector. Fix a list of characters $\chi_{r,J}$
of the indicated subgroups, not all zero. The joint Fourier
coefficient of the block sums is an average of a separately
exchangeable phase with coefficient $\chi_{r,J}(t_I)$ on an
$r$-set meeting exactly the pools $J$. Take the largest grade
$r$ used nontrivially and one corresponding $J$. A nonzero
limiting Fourier coefficient by \cref{lem:phase-mean} would give
a positive-probability event of nonzero invariant mean for
this phase. At grade one the chosen character vanishes on
that pool by \cref{cor:phase-top}. Its empirical nonzero
frequency there agrees with that of the whole exchangeable
sequence, so the whole character sequence vanishes on the
event almost surely, a contradiction.

At $r>1$ take $r$ disjoint infinite role pools within the pools
in $J$, with at least one in each. By \cref{cor:phase-top}
the transversal array of the chosen character has finite
partition rank with a finite denominator on the event.
One may take the denominator to be the order of the character.
For example first enlarge the modulus to a common multiple.
The bias of a finite-rank multilinear form is bounded below by
a positive constant on every finite rectangle, and the character
average at the common multiple is the same as at the smaller
order by reduction. Apply \cref{lem:rank-inverse} and compactness.
By \cref{cor:phase-replication} for the fully exchangeable field
$\chi_{r,J}(t_I)$ this implies a finite-rank completion on the
entire distinct-index array. The almost sure replication
statement is used under the original law with these role pools,
so it applies also on the event without assuming full
exchangeability conditional on that event. This contradicts
minimality as proved above. All nontrivial Fourier coefficients
therefore vanish in the limit, proving (ii) by finite Fourier
inversion and the surjections onto the sum groups.

The functions of $X\subseteq[m]$ in \eqref{eq:frame:cloned}
have Boolean degree at most $d$. Before passage to the limit
every monomial on the original vertices becomes the monomial
of its block support, and the degree constraint is closed.
Every finite assignment of the uniform labels has positive
probability. To prove the stated difference identity use
disjoint sets of sizes $r_i$ with labels $u_i$, an extra
singleton with label $z$, and all other labels zero. Include
that singleton throughout. The Boolean coefficient on the
union of the disjoint sets is exactly the stated difference,
which must vanish. To identify each invariant mean use (ii)
with one block. The same argument works conditional on any
positive-probability invariant subevent, since pointwise
minimality is unchanged. Comparing with the defining weak
limit proves the formula for $h_{a^{(i)}}$.

Finally a constant $\Delta_u q_i$ must be zero since the
corresponding finite average is nonzero and invariant under
translation by $u$. Quotienting by a nontrivial common period
and taking the images of all the grade groups would strictly
lower the minimized tuple. This proves the last assertion.
\end{proof}

% --- frame0c ---
\chapter[Canonical Grams]{Covariances on ordered word charts}
\label{frame:canonical-ch}

Let $H$ be a separable real Hilbert space. For each $n$ let
$Q_n(u,w)$, $u,w\in W_n$, be a positive operator kernel on $H$
with $Q_n(w,w)=I$. Equivalently it is the Gram of isometric
copies of $H$ in some real Hilbert space, by the usual Gram
construction. Assume the kernels are canonical, meaning that
\[
               Q_n(Lu,Lw)=Q_m(u,w)
                      \qquad (L\in\mathcal P(n,m)).
\]
Such kernels arise by passing to limits on parameter subcharts.
For bounded entries this follows by \cref{lem:parameter} on
finitely many tests of a countable dense set and diagonal
compactness. Positivity and the diagonal pass to the limit.

\begin{lemma}\label{lem:canonical-gram}
For $a,b\in\mathcal A$ put $C_{ab}=Q_1(a,b)$. On the
complexification of $H$ there are countably many positive
operators $E_j$ and Hermitian correlation matrices $M_j$ on
$\mathcal A$ such that
\[
       C_{ab}=\sum_j (M_j)_{ab} E_j,\qquad
       \sum_j E_j=I,\qquad
       M_j\ge c_j\mathbf J\quad(c_j>0),
\]
where $\mathbf J$ is the all-ones matrix. The sums may be
taken weakly. The list may be paired with its complex conjugate.
The operators need not commute.
\end{lemma}

\section{Positive measurements}

Uniformly permute the $n$ sites of each kernel and average.
Positivity and the identity diagonals are preserved, as are
the entries $C_{ab}$ on the constant words since the one-block
map can use all sites. The resulting kernels, still denoted by
$Q_n$ here, are exchangeable and consistent under restriction
to a subset of sites with arbitrary common exterior. Indeed
the induced order on that subset is uniform and the increasing
singleton restriction is allowed in the original system. We
will only use this consistency in the measurement argument.

Put $k=|\mathcal A|$. Assign each cell a copy of the complex
$k$ by $k$ matrix algebra. On their tensor product using all
the cells of $[n]$ set
\[
       \Phi_n(T)= k^{-|\mathcal I_n|}
                          \sum_{u,w} T_{u,w}Q_n(u,w).
\]
These maps are unital and positive by factoring a positive
$T$ into rank-one matrices and using positivity of the kernel.
Inserting identity matrices outside a smaller set of sites
gives precisely the smaller map, by the common exterior property.
Thus the maps are consistent on finite lists of cells, also
allowing any other cells to be omitted by inserting identities.

Use a finite collection of positive $k$ by $k$ matrices $P_z$
summing to $I$ and spanning the Hermitian matrices over the
reals. For example use projections from the coordinate basis
and the bases obtained by replacing two entries by their
normalized real or imaginary sums and differences, giving
each basis the same total weight. The cylinder probabilities
\[
              \mathcal P(Z_I=z_I,\ I\in F)
                      =\Phi\left(\prod_{I\in F}P_{z_I}^I\right)
\]
define a positive operator-valued probability measure on the
countable array of outcomes. Indeed for each vector the
nonnegative scalar cylinder masses of total mass its squared
norm extend to a measure. Polarization and uniqueness preserve
the sesquilinear identities and the operator bound on every
measurable event. Let $\mu=\operatorname{tr}(\rho\mathcal P)$
for a faithful positive trace-one operator $\rho$, omitting
the trivial zero-dimensional case. Every matrix coefficient
of $\mathcal P$ is absolutely continuous with respect to $\mu$,
and its density is invariant under all finite permutations
since both measures are.

For each cell $I$, conditional on all other outcomes under
$\mu$, the law of $Z_I$ is almost surely of the form
\[
             \big(\operatorname{tr}(D_I P_z)\big)_z,\qquad
                            D_I\ge0,\quad\operatorname{tr}D_I=1.
\]
Indeed when conditioning on finitely many other outcomes of
positive probability, inserting an arbitrary matrix at $I$
gives a normalized positive functional on its matrix algebra.
Pass to the full conditioning by martingale convergence and
closedness of the compact image of these density matrices.
The spanning property gives uniqueness of $D_I$.

\section{Conditional independence and lower variables}

Split the sites into infinite active and auxiliary parts $P,R$.
Let $\mathcal E$ be the field of all outcomes using at least
one position of $R$ and $\mathcal E_J$ its part using only
$J\cup R$ for finite $J\subset P$. For an internal active cell
$I$ let $Z_{<I}$ be its proper subface outcomes.
The conditional distribution of $Z_I$ given all other cells
depends only on $(\mathcal E_I,Z_{<I})$. Center a bounded test
of $Z_I$ by its conditional expectation on this latter field.
Test against any cylinder of other cells and approximate the
conditional expectation in $L^1$ by a bounded finite cylinder.
Move all active vertices of the opposing cylinder outside $I$
to fresh positions in $R$, fixing $I$ and the approximating
cylinder, by a finite permutation. This preserves the integral
with the approximant. The opposing cylinder now uses only the
local conditioning field since its remaining internal cells
are proper subfaces. The resulting integral is arbitrarily
small by restoring the centered function.

At singletons this shows that each outcome is conditionally
independent of all other internal outcomes given $\mathcal E$.
Proceed in increasing sizes. At a given cell $I$ the proper
subface outcomes are already jointly independent of $Z_I$
over $\mathcal E$, by successive conditioning. Hence the
conditional distribution given all other outcomes is just the
one given $\mathcal E$. This distribution is measurable on
$\mathcal E_I$. Indeed for opposing cylinders using only
$\mathcal E$ the preceding moving argument works directly
with the test centered over $\mathcal E_I$, since no moved
cell is internal. Thus all internal outcomes are conditionally
independent given $\mathcal E$, with the $D_I$ measurable
on their respective $\mathcal E_I$.

Every integrable permutation-invariant density is measurable
on $\mathcal E_\varnothing$. Approximate by a cylinder and
move it into $R$ with unchanged error. Consequently the same
conditional model applies to the operator-valued measure by
integrating the scalar conditional laws against the operator
measure on $R$ alone. This assertion is tested on each matrix
coefficient via its invariant density.

Write $T_\varnothing$ for the outcome array on $R$ and
$T_I=(Z_{I\cup B}:\varnothing\ne B\subset R,\ |I|+|B|\le d)$
for $\varnothing\ne I\subset P$ of size less than $d$. Then
$\mathcal E_I=\sigma(T_J:J\subseteq I)$ with a vacuous list
at grade $d$. Conditionally on the proper $T_J$, $T_I$ is
independent of the collection of $T_K$ with $I\nsubseteq K$.
The same cylinder proof applies. After moving all active
vertices outside $I$ into $R$ the opposing tests have proper
active supports. We can therefore sample these variables
at fixed $z=T_\varnothing$ in increasing grade, independently
within a grade given the lower ones and using only the proper
subfaces for each kernel. By exchangeability the kernels
are common at each grade and symmetric in their slots,
taking averaged versions over the finite slot permutations.
Use independent uniform random variables $U_I$ on $[0,1]$
to sample the kernels, for example via Borel encoding and
conditional distribution functions. Each $D_I$ is therefore
a common symmetric function at its grade of $z$ and the $U_J$
for $\varnothing\ne J\subseteq I$. An extra unused $U_I$
at grade $d$ is harmless.

Set $L_I(a,b)=k\operatorname{tr}(D_I E_{ab})$ where $E_{ab}$
is the matrix unit. This is a positive semidefinite matrix,
a positive multiple of the transpose of $D_I$. By multilinearity
and the spanning property of the effects,
\begin{equation}\label{eq:frame:operator-integral}
            Q_n(u,w)=\int \E_U
               \prod_{I\in\mathcal I_n} L_I(u_I,w_I)
                                  \,d\mathcal P_0(z),
\end{equation}
where $\mathcal P_0$ is the operator-valued law of the
auxiliary array. The corresponding formula for a partial list
of cells averages the other cells over common letters.
All scalar almost sure assertions about $z$ hold also
$\mathcal P_0$-almost everywhere by faithfulness.

\section{Normalizing the diagonal}

Write $p_I(a)=L_I(a,a)\ge0$. At almost every fixed $z$ one has
\begin{equation}\label{eq:frame:normalization}
              \E_U\prod_{I\in F}p_I(a_I)=1
\end{equation}
for every finite list of distinct internal cells and prescribed
letters. Indeed the partial diagonal formula gives this after
averaging over the scalar law of $z$. A disjoint vertex copy
of the pattern is independent given $z$ and has the same
conditional expectation there. Applying the same formula to
both copies gives second moment one for the conditional expectation.
There are countably many such patterns.

In fact $\int p_I(a)\,dU_I=1$ for almost every assignment of
the proper labels at such $z$. At a singleton this is
\eqref{eq:frame:normalization}. At size $r>1$ let $f$ be this
own-variable integral minus one, a bounded real function of
the proper labels. Take two vertices in each of $r$ disjoint
parts and their $2^r$ transversal faces. By independence of
the own variables and \eqref{eq:frame:normalization} on every
subfamily, the expectation of the product of $f$ on those
faces is zero. For bounded real functions $g_J$ of modulus at
most one, box Cauchy--Schwarz gives
\[
 \left|\E\left[f\prod_{\varnothing\ne J\subsetneq[r]}g_J(U_J)
                         \right]\right|^{2^r}
     \le\E\prod_{\omega\in\{0,1\}^r}
              f\big((U_{J,\omega|_J})_J\big)=0 .
\]
In detail, at step $i$ drop the bounded factors not using
label variables involving $i$ and apply conditional
Cauchy--Schwarz to duplicate the variables involving $i$,
holding the others fixed. Every $g_J$ disappears at some step
since $J$ is proper. The product tests are dense, proving the
claim.

For each letter $a$ define the tilted law $\mu_a$ on the
variables $U$ at this $z$. Sample in increasing grades,
independently given proper labels, with the own uniform law
tilted by $p_I(a)$. The normalization just proved gives
probability kernels and the law on any finite vertex set $X$
has density $\prod_{I\in\mathcal I(X)}p_I(a)$, with
$\mathcal I(X)$ the nonempty cells of size at most $d$ there.
This law is exchangeable and disjoint vertex sets have independent
restrictions.

If $\mu_a\ne\mu_b$, their Hellinger affinity on growing vertex
sets tends to zero. It is strictly below one on some finite set.
On many disjoint copies it is the corresponding power, and
adding more observations cannot increase it by Cauchy--Schwarz.
Since $|L_I(a,b)|\le\sqrt{p_I(a)p_I(b)}$, the expectation in
\eqref{eq:frame:operator-integral} for the two constant words
tends to zero at this $z$.

Within any class with common law $\mu_*$ the respective
$p_I(a)$ are equal and positive $\mu_*$-almost surely.
Indeed the joint law of the proper labels and own label
determines the conditional own-label density almost surely,
and the zero set of that density has zero tilted mass.
On these letters normalize the matrix $L_I$ by the common
diagonal to obtain a correlation matrix $W_I$. The constant-word
expectation in \eqref{eq:frame:operator-integral} becomes
\begin{equation}\label{eq:frame:letter-mean}
                        \E_{\mu_*}\prod_{I\in\mathcal I(X)} W_I(a,b).
\end{equation}
Where the common product density is zero the original integrand
is zero as well by the same Cauchy--Schwarz bound. If at any
grade $|W_I(a,b)|<1$ with positive probability,
\eqref{eq:frame:letter-mean} tends to zero by disjoint copies
of that face and the unit bound on every other factor.

\section{The countable covariance decomposition}

Average $|X|$ uniformly over $[N,2N]$ and let $N$ tend to
infinity. For all remaining pairs the integrands of
\eqref{eq:frame:letter-mean} are phases, so the limits exist by
\cref{lem:phase-mean}. Denote the resulting matrix, using also
the preceding zero limits, by $M(z)$. It is measurable as a
limit and is a correlation matrix, since the finite matrices
at fixed $z$ are positive by the Schur product theorem and
have diagonal one by \eqref{eq:frame:normalization}.

Take the graph on the letters in which an edge means a
nonzero limiting entry. In each connected component use a
spanning tree. It has a common tilted law $\mu_*$ and on every
edge the factors $W_I(a,b)$ have unit modulus almost surely
at all grades. The array under $\mu_*$ has trivial invariant
field by independence on disjoint vertex sets, as is seen by
approximating an invariant event by a cylinder and moving
the cylinder to a disjoint copy. This also holds for its
joint tree-edge phase array. Every such edge has nonzero
invariant mean, so \cref{frame:cloning} applies jointly.
At each face the Gram vectors of $W_I$ are collinear within
the component, by equality in Cauchy--Schwarz on the tree.
Thus entries for all other pairs in that component are
products of the tree-edge phases and their conjugates along
paths. Using the one-block assertion of \cref{frame:cloning},
the component of $M(z)$ has the form
\[
          \frac{1}{|H'|}\sum_{u\in H'}
             \left(\overline{\zeta_a(u)}\zeta_b(u)\right)_{a,b}
\]
for a finite abelian group $H'$ and roots of unity $\zeta_a(u)$
equal to one at $u=0$. The $\zeta_a$ are obtained by multiplying
the indicated phases along paths from a root. For a singleton
component take the trivial group. There are only countably
many matrices of this form.

If the group sizes of the components are $h_1,\dots,h_b$,
the full block diagonal matrix dominates $\mathbf J/\sum_j h_j$.
Indeed on each component keep the positive summand at zero,
and apply weighted Cauchy--Schwarz to the sums of the input
coordinates in the components. This proves both the strict
lower bound and the countability of the possible $M(z)$,
without requiring a measurable choice of the groups.

The left side of \eqref{eq:frame:operator-integral} on the
two constant words is $C_{ab}$ at every size. The scalar
integrands have modulus at most one by positivity and
\eqref{eq:frame:normalization}. Use bounded convergence on
each matrix coefficient and partition the $z$ space by the
countable values of $M(z)$. The measures of these sets under
$\mathcal P_0$ give the positive operators of
\cref{lem:canonical-gram}. Finally split each summand into
the original and conjugate terms with half weight, since
the sum respects the real structure. This proves the lemma.

% --- comparison3 ---
\chapter[Fresh comparisons]{Commuting comparisons and local matrices}
\label{comparison:algebra}

We compare two specified settings of a finite family of raw
entries.  Although a setting can be very unlikely, the resulting
operators have norm at most one after averaging over fresh
placements.  We give the underlying representation explicitly,
since the comparisons will also be used on relative products
and with different common backgrounds.

\section{Raw settings and marked vectors}

Use a countably generated probability system with countably
many sites, of countably many colors when desired.  A
color can consist of individual sites or of countably many
disjoint copies of a fixed finite block.  We refer to all
sites of a block whenever a mark is put on any of its sites.
All pools from which we draw new sites for comparisons are
infinite pools of individual sites.  We use the following
assumptions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
Finite permutations of sites preserving colors and the
block structure act by measure preserving transformations.
These include arbitrary finite permutations of the copies
of a given block and the indicated symmetries within them.
A function marked on a finite
list $S$ is invariant under those fixing $S$.  The union of
the marked $L^2$ spaces is dense.  This holds for systems
generated by records on finite lists with the prescribed
symmetries.
\item
Raw entries to be changed have independent finite full support
laws.  At the binary entries used in the comparisons these are
fair bits.  On any finite set of the binary entries the usual
bit changes act by commuting measure preserving transformations,
changing the indicated bits and leaving the other raw entries
fixed.  At other raw coordinates where changes are required
we likewise use a uniform finite alphabet, allowing a uniform
refinement, with regular permutations.  The actions are
equivariant under site permutations.  Forcing a setting uses
the current entries and these changes.
\item
Additional commuting measure preserving shifts can be used.
They are indexed by finite lists of sites, preserve the raw
inputs and commute with their changes.  The shifts are
equivariant.  Only such shifts, and finite input operations
away from the actual entries of a fresh comparison, are used
in the commutations below.  A shift may translate an
independent offset recorded in the system.  Such an
offset is distinguished from the raw inputs.  It can
be included in every generated low field when fixed by
the raw changes.  Indeed its comparison matrices are
constant, with all normalized entries one, by the
independent raw inputs or the disjoint placement
calculation below.  We use no commutation of a shift
with the individual offset indicators.
\end{enumerate}
A finite number of permanent marks or other fixed data is
allowed throughout.  On relative products these assumptions
are used for common raw entries and diagonal changes.  A
separate probe at each fixed exterior can also be used on the
same system.  We do not require an operation changing a
deterministically fixed proper-face letter at a comparison.

In particular one may use an auxiliary color with fixed lower
prescriptions on all contacts involving that color, iid binary
entries on the upper contacts there, and arbitrary uniform
input alphabets on the entries entirely inside other colors.
The comparisons can draw their fresh sites just from the
auxiliary color, while the marks, including the fixed part
of a compared entry, can use any colors.  The operator
construction uses only the actual raw entries.  A subsequent
application of a dictionary identity uses a patch where that
identity is known.

Write $h[u]$ for the evaluation forced at $u$, and $\Pi_u$ for
multiplication by the indicator of that raw event.  For a fixed
finite list of entries $L$ let $q_L$ be the size of its product
alphabet.  The map to the vector $(h[u])_u$, with the uniform
law on its indices, is isometric in every $L^p$ and in products
of integrable tests.  In fact the forced value ignores the
original entries in $L$, and the system is the product of the
uniform entries with the invariant data for their finite
regular actions.  Equivalently integrate by partitioning
according to the current entries.  The operation for an
individual forcing and its adjoint are bounded and are finite
sums of changes with raw indicators.

For two assignments on $L$ use the operator
\[
                       T_{u,v}h=q_L\Pi_v h[u].
\]
Its adjoint is $T_{v,u}$.  We use the inner product linear in
the first variable, so
\[
              \langle T_{u,v}h,k\rangle
                 =\E h[u]\,\overline{k[v]}.
\]
Uncompressed norms can depend on the size of $L$.  If $h,k$
are marked on $S$, and each entry of $L$ uses at least one
new site off $S$, then $\|h[u]\|_p=\|h\|_p$.  To see this,
average the input indicator over disjoint copies of the new
sites, retaining all sites in $S$.  The indicators have
independent raw supports, and equal pairings with every
bounded function of the marked vector.  Their average converges
in $L^2$ to the constant probability.  This proves the assertion
by truncation, for the entire law of a finite list of such
vectors as well.

\begin{lemma}\label{comparison:compression}
Fix a finite pattern of assignments on two sides with some
marked sites and some new sites.  Every compared entry uses at
least one new site.  Prescribe an infinite color pool for each
new site and average the above $T_{u,v}$ over successive
placements with disjoint sets of new sites.  On $L^2$ this
has a strong limit $C_{u,v}$ independent of the placement
sequence.  The limit and its adjoint are positive unital
operators preserving measure, contractive on all $L^p$,
$1\le p\le\infty$.  They form a commuting normal family
over all such fixed patterns and finite mark lists.  Products
are realized by disjoint placements of the new sites off
all fixed marks.  These operators commute with each finite
raw forcing, its adjoint, raw tests and all the fixed shifts.
\end{lemma}

\begin{proof}
For a marked input, omit the finitely many copies meeting
its further marks.  All the vectors $T_{u,v}h$ on the remaining
copies have a common norm, and the inner product of distinct
copies is constant by permutation invariance.  The averages
therefore converge strongly, by expanding squared norms.
The limit is identified by pairing against any finitely
marked test, for which every placement off the combined marks
gives the same answer.  This proves independence of the
sequence, and the fixed norm bound before compression gives
extension to all $L^2$.  The limit of a vector marked on
$S$ is still marked on $S$ together with the fixed sites
of the pattern.  Adjoints use the reversed pair.  Positivity
is inherited, and both limits preserve constants by the
indicator averaging argument.  This gives the stated
contractions.  In particular we may use
$C_{u,u}=1$ as an operator identity, by the marked pairing.

Commutation with fixed finite operations follows by avoiding
their supports in the new sites.  For a product, average each
factor on copies disjoint from the copies for every other
factor and off all the fixed marks.  With these choices the
compared entries are disjoint, even when the patterns share
fixed sites.  The product acts by the single operator for
the joint assignments.  Pairing on marked inputs gives
the disjoint-placement formula, first taking the limits in
the separate averages and then using density.  This also
proves commutation, including with reversed comparisons.
\end{proof}

On a fixed Hilbert space we take the simultaneous spectral
calculus of these countably many normal operators, including
the countable commuting shifts when needed.  Statements at
almost every spectral point use a scalar dominating measure
obtained from a countable dense list.  If a positive
combination in the sense of quadratic forms, for instance
the squared norm of a linear identity of forced values,
vanishes on a vector, its symbol vanishes at almost every
point for the spectral measure of that vector.  This
follows by the spectral theorem.  We can impose countably
many such conclusions simultaneously.
When we say a spectral point carries a given vector we
refer to the measurable set where its spectral measure
has strictly positive density with respect to the
dominating measure, up to null sets. Thus when a point
carries several vectors, one can use their almost sure
symbol identities together, on the very same local
matrix representation at that point.

\section{Positive local matrices}

Here is the specific pattern geometry we need.  A fresh
cell $D$ is an $m$-set of new sites of one infinite color,
or a transversal of $m$ disjoint infinite role pools with
one site in each pool.  A finite alphabet $\mathcal Q$ at
each such $D$ is the column of independent uniform entries
there.  For example it may be the bits at $A\cup D$ for
all $A$ in a fixed finite list of distinct marked rows
of equal size.  All entries of distinct columns are
different.  We use the comparison operators for assignments
to any finite list of columns.  A comparison using only some
of the entries in each column is the average of the full
comparisons over the common uniform entries in the remaining
positions, unless those positions are themselves prescribed.
This follows by summing the indicators in the uncompressed
formula.

\begin{lemma}\label{comparison:local-matrices}
At almost every joint spectral point the symbols on this
alphabet have a representation
\begin{equation}\label{comparison:local-identity}
             \widehat C_{u,v}
             =\E\prod_{D} C_D(u_D,v_D),
\end{equation}
where $(C_D)_D$ is an exchangeable dissociated array of
positive semidefinite matrices on $\mathcal Q$, with diagonal
entries one.  In the role version use separate exchangeability.
One can instead represent the Gram of a marked vector on
new cells in this way, with the total mass its squared norm
and without requiring dissociation.  When two fixed labels
are compared, their off-diagonal entry can be rounded
independently at each $D$ to a unit complex scalar of that
mean, using the conjugate for the reverse comparison.
\end{lemma}

\begin{proof}
We include the proof to account for possible dependencies
of columns with overlapping sites.  Put $q=|\mathcal Q|$.
At a spectral point the matrix with entries
$q^{-l}\widehat C_{u,v}$ on any $l$ columns is positive
semidefinite of trace one.  Positivity follows from the
nonnegative quadratic forms for linear combinations of the
forced vectors on a fresh placement, first tested on all
marked vectors, and then at the spectral point using a
countable dense family of coefficients.  Its diagonal is
the constant $q^{-l}$.  Taking the partial trace in any
columns gives the matrix on the others by the common-entry
averaging identity.  These matrices are invariant under the
appropriate permutations of sites.  On disjoint site sets
they give tensor products, by the product identity of
\cref{comparison:compression}.  For a vector Gram the same
statements hold after normalization, with the last product
condition omitted.

At each column choose the same finite list of strictly
positive Hermitian matrices $M_z$ summing to the identity
and spanning the real Hermitian space.  Such a list is
obtained by small positive and negative perturbations of
scalar matrices in a Hermitian basis, with common normalization.
Measuring the matrices on finitely many columns by
$\bigotimes_D M_{z_D}$ means taking the trace of their
product with that tensor.  This gives consistent probabilities
of a classical array $(Z_D)_D$.  Given all outcomes off $D$,
the probability of $Z_D=z$ is of the form
$\operatorname{tr}(\rho_D M_z)$ for a positive trace-one
matrix $\rho_D$.  In fact, conditioned on finitely many
other outcomes the positive functional on the remaining
matrix space gives such a matrix.  Pass to the limit by
martingale convergence and the spanning property.

The equivariant matrix $\rho_D$ is still measurable when any
further finite list of outcomes is omitted.  Approximate it
in $L^2$ by a function of finitely many outcomes off $D$.
Each of these uses a site outside $D$, so by a permutation
fixing $D$ their supports can be moved to avoid the omitted
list.  The approximation error is unchanged.  Consequently
the joint probability on any finite list is the expectation
of the product of $\operatorname{tr}(\rho_D M_{z_D})$ there.
Indeed replace each indicator in turn by its conditional
probability, since the earlier replacements are measurable
off the current column.  Spanning now gives the original
matrix on every finite list as $\E\bigotimes_D \rho_D$.
The process $\rho$ is exchangeable.  In the spectral version
it is dissociated as well, being an equivariant factor of
a dissociated law with trivial invariant field.

We verify the diagonal assertion separately.  Set
$Y_D=\rho_D(i,i)-1/q$ for a fixed $i$.  Every product of
these variables at a nonempty list of distinct columns has
mean zero, by the full constant diagonal and the tensor
formula.  Test $Y_D$ against finitely many other outcome
indicators.  Those indicators can again be replaced by
the corresponding traces since $Y_D$ is measurable after
their omission.  In this expectation vary the $m$ sites of
$D$ independently in disjoint growing pools, fixing the
other sites.  The expectation is unchanged.  Every other
factor as a function of the chosen indices misses one of
these $m$ choices, since its column is different from $D$.
For each fixed sample apply the iterated Cauchy--Schwarz
box inequality in these $m$ indices, and then Jensen in
the sample.  The $2^m$-th power of the absolute expectation
is at most the mean product of $Y$ on the $2^m$ corners
with two independent choices in each pool.  This follows
also by eliminating the bounded factors missing each index
in succession.  With probability tending to one all corner
columns are distinct, so this bound tends to zero.  Thus
$Y_D$ is orthogonal to every function of the other outcomes,
and it is measurable there.  Hence it vanishes.  We may
take $C_D=q\rho_D$.

Each off-diagonal entry has modulus at most one.  Independent
rounding preserves each product in \eqref{comparison:local-identity}
in expectation for the two-letter comparison, as a cell
enters just once.  It also preserves the site symmetries
and dissociation when present.
\end{proof}

For the Gram of a marked vector there is a version with
additional equivariant labels at supports of size strictly
below $m$.  For example one can jointly measure
finite Fourier projections of commuting shifts on such
supports.  These commute with all raw matrix operations in
the calculation and give positive consistent matrix-valued
laws on each finite list of labels.  In the proof retain
the label outcomes, whose projections are measured exactly,
when conditioning to obtain $\rho_D$.  The deletion argument
is unchanged since only finitely many other column outcomes
need to be omitted.  In the diagonal box test one may include
any bounded label indicators, each missing a site of $D$.
Thus \eqref{comparison:local-identity} holds jointly with
these labels.  The same argument permits ordinary classical
raw entries at separate addresses indexed by proper subsets,
provided they commute with the tested projections and
actions.  No tensor representation on a proper-face label
space is required.

\section{Detecting a finite dictionary}

Suppose that for each positive integer $n$ we have a finite
set $\mathcal A_n$ of arrays of labels from a fixed finite
set $\mathcal A$ on the $m$-cells on $n$ sites, or on
transversals with $n$ sites in each role.  Assume the family
is hereditary by taking restrictions and
$\log(1+|\mathcal A_n|)=o(n^m)$.  Each label $a$ specifies
a subspace $V(a)\subset\C^{\mathcal Q}$.  Consider the
subspace
\begin{equation}\label{comparison:sum-products}
                  \sum_{\eta\in\mathcal A_n}
                              \bigotimes_D V(\eta_D)
\end{equation}
of the assignment vectors on that finite patch.

\begin{lemma}\label{comparison:separation}
If every finite column Gram in \cref{comparison:local-matrices}
has range in \eqref{comparison:sum-products}, then almost surely
in that representation there is a label array $\eta$ with all
restrictions allowed and
\[
                        \operatorname{ran} C_D
                                    \subset V(\eta_D)
                         \qquad\text{at all }D.
\]
The statement also holds at almost every joint spectral point
of a marked vector whose forced values satisfy the indicated
linear memberships.
\end{lemma}

\begin{proof}
Positivity applied to the orthogonal complement of
\eqref{comparison:sum-products} puts the tensor product of
the local ranges almost surely in
\eqref{comparison:sum-products}.  On a fixed patch choose
in each local range a vector $z_D$ lying in none of the
subspaces $V(a)$ which fail to contain the range.  This is
possible since there are finitely many proper subspaces and
the scalars are complex.  At each cell choose independently
a uniform label $a$ and, if it fails that containment,
a linear functional vanishing on $V(a)$ and nonzero on
$z_D$.  Otherwise use any linear functional nonzero on
$z_D$.  Their tensor product does not kill $\bigotimes_D z_D$.
It must be nonzero on at least one summand of
\eqref{comparison:sum-products}.  For any allowed $\eta$
violating the range inclusion on at least $\tau n^m$ cells,
the probability its summand survives is at most
$(1-1/|\mathcal A|)^{\tau n^m}$.  The union bound proves
that the minimum number of violations is $o(n^m)$, uniformly.

A fixed size random subpatch then has no violation with
probability tending to one.  By exchangeability and heredity
an exact choice exists almost surely for each fixed patch.
Compactness of the finite label product yields a simultaneous
choice.  The spectral assertion uses the squared-norm tests of
the forced linear identities and \cref{comparison:compression}.
\end{proof}

In particular, on binary entries one may use the lines
spanned by $(1,e(a))$ for a finite set of phases.  Membership
in the corresponding span forces an actual phase array in
the dictionary, and the local Gram is pure.  Conversely a
mixture of such phase products puts the actual forced
vectors in that span.  Both implications follow on each
finite list by testing the orthogonal complement.  The
separation lemma also applies when the Gram is already
given as a mixture of unit phase products under an
exchangeable law, regardless of how the mixture was found.

% --- comparison4 ---
\chapter[Low comparisons]{The positive comparison and its spectral bands}
\label{comparison:low}

\section{Binary endpoints}

Fix a list of rows and an $m$-cell of new sites as in
\cref{comparison:local-matrices}.  Choose two endpoints on
some of the entries of a column.  They may include common
prescriptions.  Entries not prescribed are free, meaning
that they are left at their current values on both sides.
Let $C(L)$ be the comparison from endpoint zero to endpoint
one at every cell of a fresh transversal rectangle of side
lengths $L_1,\ldots,L_m$.  We use the assignment one in
the first slot of the Gram, so the scalar is the phase at
one times the conjugate at zero.  Use successive disjoint
pools in the single-color case.  Define
\[
                M=\lim_{n\to\infty}
                    \E_{L_j\in[n,2n]} C(L)
\]
with independent uniform sizes and integer intervals.  The
low spectral space of this comparison is the strictly positive
spectral part of $M$.

\begin{lemma}\label{lem:bias-cutoff}
The displayed limit exists strongly on $L^2$.  It is a
self-adjoint nonnegative contraction and a positive unital
operator preserving integrals, with spectrum in a compact
countable subset of $[0,1]$ depending only on $m$.  We have
the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
At a spectral point of value at least $\delta>0$, almost surely
in the full column representation every vector $g$ of the local
range satisfies
\begin{equation}\label{comparison:ratio}
             g(1,v)=e(a_D)g(0,v)
\end{equation}
for every common assignment $v$ on the free entries, with
the same phase at the cell $D$.  The array $a$ has a bounded
proper formula in the sense of \cref{cor:phase-top}, with
bounds depending only on $m,\delta$.  Conversely such a
formula with fixed bounds almost surely in the representation
gives a positive lower bound for the value.  These statements
hold for any fixed finite enlargement of the column alphabet
leaving the additional entries free.
\item
For a marked vector, a positive spectral band implies the
corresponding bounded proper dictionary span for the vector of
its forced values on any finite collection of fresh cells off
the marks, with arbitrary common free entries.  Conversely a
fixed such dictionary span on all fresh patches implies a
uniform positive spectral lower bound.  One can require the
stronger column span imposing \eqref{comparison:ratio} on
all backgrounds with the same $a_D$, simultaneously in the
tensor product summed over the allowed arrays.
\item
For any threshold in $(0,1)$ outside the indicated compact
set, both threshold projections preserve membership in all
finite $L^p$ spaces simultaneously.  On any finite list of
comparisons the low spectral space for simultaneous positivity
is the closure of the range of the product of their $M$'s.
It is generated in $L^2$ by bounded marked elements, and each
of these is approximable in $L^2$ by marked vectors in all
finite $L^p$ with fixed positive spectral lower bounds on
that list, allowed to depend on the approximant.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the full alphabet of any fixed finite list of column entries
including the compared ones.  At a spectral point of the joint
comparisons put
\[
           z_D=\E_{v} C_D((1,v),(0,v))
\]
with $v$ uniform on the free entries.  The comparison symbols
are the expectations of products of $z_D$ on the corresponding
rectangles, by \cref{comparison:local-matrices}.  Round these
entries independently to unit phases of the indicated means.
The transversal restriction is separately exchangeable and
dissociated.  Thus \cref{lem:rectangle-bias} gives pointwise
convergence of the averaged symbols, a compact countable bound
and nonnegativity.  Dominated convergence in the joint spectral
calculus gives the strong limit and its asserted properties.

On the part $\alpha\ge\delta$ the rounded phase array on the
transversal has a uniform proper formula.  In the single-color
case the same holds on all cells by
\cref{cor:phase-replication}.  Indeed the finite denominator
also holds on every cell by exchangeability, so the array there
takes values in a fixed finite alphabet.  Thus the Gram on
the binary endpoints lies in the span of the bounded dictionary.
In this Gram the local matrices have off-diagonal entries
$z_D,\bar z_D$ and diagonal entries one.  They represent the
same Gram whether or not the rounding is done.  Apply
\cref{comparison:separation} to the unrounded matrices with
the dictionary of lines.  Its counting hypothesis holds
since the logarithm of the number of proper formulas on $n$
sites with fixed bounds is $O(n^{m-1})$, and for one slot
there is only the zero phase.  It gives $|z_D|=1$, with the
same uniform dictionary bounds.  A convex combination of
numbers in the unit disk of modulus one can use only that
number.  Hence every free assignment gives that same ratio.
For a positive semidefinite matrix with diagonal one an
entry of modulus one forces the two corresponding rows to
be proportional, by equality in Cauchy--Schwarz.  This gives
\eqref{comparison:ratio}.  The converse follows from
\cref{lem:rectangle-bias}.

For a marked vector the finite forced Gram equals the integral
of the corresponding symbols against its spectral measure.
The local tensors on a positive band satisfy the stronger span
since every local range satisfies \eqref{comparison:ratio}.
The Gram and then the forced vector lie in this span by
positivity.  Conversely test the weaker binary span by its
orthogonal complement, using just the endpoints and leaving
the remaining entries free.  The vanishing holds at almost
every spectral point for this vector.  The same line argument
and the converse of \cref{lem:rectangle-bias} give the uniform
positive lower bound.

We give the approximation for threshold projections.  Let
$K$ be the indicated compact countable set, and $c\notin K$
the threshold.  Take a sequence $z_j\in K$ visiting each point
with positive lower frequency, for instance by enumerating
the points and using the valuations of positive integers at
two.  For finite $K$ use a periodic sequence.  Put
$q_n(x)=\prod_{j\le n}(x-z_j)$.  Then
\[
                     \max_K |q_n|^{1/n}\longrightarrow 0 .
\]
Indeed along any subsequence take a further one with maximizing
points converging to $z\in K$.  A positive fraction of factors
are distances to $z$, and all others are at most one.
On a fixed positively oriented rectangular contour surrounding
$K\cap(c,1]$, excluding the rest and at positive distance
from $K$, integrate
\[
           R_n(x)=\frac1{2\pi i}\int
             \frac{q_n(w)-q_n(x)}{(w-x)q_n(w)}\,dw .
\]
The polynomials have coefficient sums in absolute value
at most exponential in $n$, by the product difference
formula and the geometric lower bound for $|q_n(w)|$.
Cauchy's formula bounds their error on $K$ for the indicated
threshold by a fixed exponential times $\max_K |q_n|$.
Empty parts of the split need only constant polynomials.

For an all-moment $h$, the successive differences in
$R_n(M)h$ thus have $L^2$ norms decreasing faster than any
geometric bound and $L^{2p}$ norms at most exponential for
each $2\le p<\infty$, since $M$ is a contraction there.
Interpolation gives summability in $L^p$.  The $L^2$ limit
identifies the threshold projection and the complementary
one follows by subtraction.

All operators commute by \cref{comparison:compression}.
The positive spectral set of the product on a finite list
is the simultaneous positive set, and the product is a
positive unital contraction with this closure of its range.
Its values on bounded marked functions are bounded, marked
after adjoining the fixed sites of the comparisons, and
span densely in that range closure.  On these functions
take the simultaneous positive bands with thresholds decreasing
to zero through gaps.  These projections keep the marks and
all finite moments, proving the last assertion.
\end{proof}

The band rule has a useful pointwise converse in the joint
calculus.  If the local matrices on some larger alphabet give
a proper bounded ratio for the two endpoints almost surely
under the representing law at a point, the low condition
there follows regardless of the choice of that representation.
We may use different bounds for different finite lists.
For a fixed list the event of a full slot proper formula of
any specified bounds is invariant, so it has probability
zero or one in a dissociated representation.  In particular
a countable union of such conditions holding almost surely
gives one fixed bound at that point.

\section{Local products after a frequency cut}

We spell out the form of the rule for the distinguished
grade.  Fix $d=r+s$ with $r,s\ge1$, a finite abelian group
$G$ and its dual $E$.  We evaluate characters additively
in $\T$.  Write $N$ for a finite list of permanent pin rows
with charges $\sigma_j\in E$ and
$\sigma(n)=\sum_{j\in N} n_j\sigma_j$ for their sum at a
binary assignment.  Let $V$ be a finite list of ordinary
rows with assignments $t$, disjoint as row indices from
$N$.  Each row uses a different upper entry at the fresh
$s$-set $D$.  A row can itself be a prescribed common
switch of a fixed list, by restricting to the two
assignments of all its entries.  When using that restriction
one must keep track of which common backgrounds were imposed.

The input support condition for a probe on a full finite
frequency cut $X\in E^V$ is the span of the following
phases on all the columns at fresh $D$:
\begin{equation}\label{comparison:primary}
     e\left(\sum_D\left\{
               (Xt_D+\sigma(n_D))(k_D)
             +\eta_{V,D}\cdot t_D+\eta_{N,D}\cdot n_D
                       \right\}\right),\qquad
                       Xt=\sum_{i\in V}t_i X_i .
\end{equation}
Here $k_D\in G$ and each coordinate of the nuisance arrays
$\eta$ has a fixed bounded proper formula on the $s$ new
slots.  It is enough to assume this support after leaving
other raw entries at common values.  A bound on the number
of factors and the common denominator is understood for
each probe.  The basic dictionary link identity gives such
bounds per row independently of $|V|$.  All restrictions
under discussion use the fixed proper-face prescriptions
where that identity applies.

\begin{lemma}\label{lem:local-range}
For a product of $j$ probes or their conjugates satisfying
\eqref{comparison:primary} at fixed respective frequencies
$X^a$, at almost every joint spectral point for that product
the local range on the entire alphabet is contained in
\[
   \left\{\,g(t,n)=
    e(\eta_{V,D}\cdot t+\eta_{N,D}\cdot n)\,
          H((X^a t+\sigma(n))_{1\le a\le j})
          \ :\ H:E^j\to\C\,\right\}
\]
for some bounded proper nuisance arrays, simultaneously on
all cells.  The bounds per coordinate can be taken to
depend only on those of the $j$ probes.  The same holds
after applying to any intermediate product a conditional
expectation commuting with the finite raw settings, or for
products on a joining with the same raw settings in each
coordinate.  Further commuting projections preserving
the indicated linear relations retain the conclusion.
If other entries are included in the column, $H$ may
depend on their jointly fixed values.
\end{lemma}

\begin{proof}
On the finite vector of assignments multiply the expansions
from \eqref{comparison:primary}.  The signs of conjugation
can be absorbed in the characters of $E^j$, and the
nuisances add with signs.  This is a deterministic linear
span assertion and passes through the stipulated conditional
expectations.  In the joining the identities hold under
each marginal and the multiplication uses the same
assignments.  All products used as Hilbert vectors are
square integrable, as for products of all-moment inputs.
The local subspaces in the display, one for each nuisance
value, give the form \eqref{comparison:sum-products}.
For the fixed list of rows the logarithm of the number of
choices is $O_{V,N,j}(n^{s-1})$ on a patch of size $n$
with the zero convention at $s=1$.
Apply \cref{comparison:separation}.  If additional entries
are included and the expansions are allowed separately
for each fixed assignment of them, one first uses the
smaller alphabet.  For a prescribed finite local subspace
condition on the smaller alphabet, its local matrix is
the average of the corresponding principal submatrices
over the other entries.  Each such matrix therefore has
range in the same subspace by positivity.  Equivalently
use this average of local matrices as a representation
of the smaller alphabet and apply the separation lemma
to it.  This proves the final assertion.
\end{proof}

In particular a displacement of the column on which each
$X^a t+\sigma(n)$ is unchanged gives a low ratio whenever
the two endpoints are available.  Its proper formula is
the signed sum of the corresponding nuisance entries, with
uniform bounds when only a bounded number of bits is
changed.  A frequency cut to sums on masks is handled by
expanding it as the finite sum of all the compatible full
cuts.  The bounded dictionary span for the displacement
then follows by linearity without requiring identical
nuisances on different summands.

% --- comparison5 ---
\chapter[Generated fields]{Generated fields and common backgrounds}
\label{comparison:generated}

\section{The passage from a spectral space to a field}

For a finite list of binary comparisons let $L$ be the
simultaneous low spectral space of \cref{lem:bias-cutoff}.
Write $\mathcal B=\sigma(L)$ for the field generated by all
functions in $L$, completed modulo null sets.  We distinguish
its conditional expectation $P_{\mathcal B}$ from the spectral
projection $P_L$.

A field is stable for the comparisons if it contains the raw
entries in use and is stable under their changes and inverses.
Where further operations, such as shifts, are specified for a
stable field, we require stability under them and their inverses
as well.  Then its conditional expectation commutes with the
finite raw operations and their adjoints, hence with the
compressed comparisons and their spectral projections.  The
fields $\mathcal B$ have these stability properties.  Indeed
the indicated changes act on functions in $L$ by commutation,
and the raw entries belong to $L$ by the constant forced
vector on placements off their marks.  Site symmetries carry
each such field to that for the correspondingly moved
comparison list.

\begin{lemma}\label{lem:bypass}
The following statements hold for the generated fields.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
If $h$ has all finite moments and $P_Lh=0$, then
$P_{\mathcal B}h=0$.  If $h$ has all finite moments,
$\mathcal A\subset\mathcal B$ is stable and $P_Lh$ is
$\mathcal A$-measurable, then
$P_{\mathcal B}h=P_{\mathcal A}h$.
\item
$P_{\mathcal B}$ commutes with the conditional expectation
onto any stable field, and with all the comparisons and their
spectral projections.  On a stable factor the conditional
expectation onto $\mathcal B$ restricts to the conditional
expectation onto the field generated by the low space in
that factor.
\item
For a finite family $L_i$ of the indicated low spaces,
\[
                   \bigcap_i\sigma(L_i)=
                             \sigma\left(\bigcap_i L_i\right).
\]
In particular any implication between simultaneous spectral
low conditions passes to the corresponding inclusion of
generated fields.
\end{enumerate}
\end{lemma}

\begin{proof}
A product of any finite number of marked all-moment vectors
with positive lower spectral bounds on the list lies in
$L$.  Indeed on each comparison the forced-value vectors
have bounded proper spans.  On a patch off the combined
marks multiply these expansions.  Their phase sums have a
bounded proper formula, lifting to a common denominator when
necessary.  This gives the low conclusion by
\cref{lem:bias-cutoff}.  The same holds with any conjugations.

The bounded marked generators in \cref{lem:bias-cutoff}
generate $\mathcal B$.  For the first assertion test $h$
against any product of these and their conjugates.  The
result vanishes for the approximating products of marked
all-moment vectors with positive spectral bounds.  Replace
one approximant at a time by its limit in $L^2$, with all
other factors fixed at that step.  The product of $h$ and
all remaining factors belongs to $L^2$ by H\"older's
inequality, so each passage is valid.  The resulting
bounded products have dense linear span in $L^2(\mathcal B)$
by the monotone class theorem.  This proves the vanishing.
For the second assertion of (i) apply it to
$h-P_{\mathcal A}h$, using commutation with $P_L$ and the
all-moment bound for a conditional expectation.

If $\mathcal F$ is stable and $h$ is bounded and
$\mathcal F$-measurable, then $P_Lh$ belongs to
$L^2(\mathcal F\cap\mathcal B)$.  This intersection is
stable.  Part (i) shows $P_{\mathcal B}h$ belongs to the
intersection too, giving commutation by density and
self-adjointness.  In fact in (i) one can use the stable
field generated by $L\cap L^2(\mathcal F)$, since the
latter contains $P_Lh$ and all raw entries and is stable
under the changes.  This proves the assertion on restriction,
with the low projection on the factor obtained by the
same strong comparison limits.  The commutation with
comparisons follows directly from stability of $\mathcal B$.

For (iii) take two lists, writing
$\mathcal B_*=\sigma(L_1\cap L_2)$.  For bounded $h$ in
both fields, let $h_c$ be its simultaneous positive band
projection for the first list at a threshold in a gap.
It belongs to $L_1$ and to $L^2(\sigma(L_2))$ and has all
finite moments.  Also $P_{L_2}h_c\in L_1\cap L_2$.  By
(i), $h_c=P_{\mathcal B_*}h_c$.  On decreasing the threshold
to zero this gives $P_{L_1}h\in L^2(\mathcal B_*)$.  Apply
(i) once more to obtain $h=P_{\mathcal B_*}h$.  The opposite
inclusion is immediate, and the finite assertion follows
by induction.
\end{proof}

Two such fields are conditionally independent over their
intersection.  Indeed each conditional projection on functions
of the other is the projection onto the intersection.  All
the commutations of conditional expectations persist for
increasing joins and decreasing intersections of such
fields by strong convergence.  When taking an increasing
join of a finite family of lists at once, one may use a
common increasing index for all lists.  In particular the
intersection of the increasing joins equals the increasing
join of the simultaneous intersections, by taking strong
limits in the product of the commuting projections.

\section{Laws on relative powers}

\begin{lemma}\label{lem:stable-powers}
Let $\mathcal D$ be a stable field invariant under the site
permutations in use.  Work on a finite relative power over
$\mathcal D$, sampling coordinates independently given
$\mathcal D$.  The comparison calculus holds there with the
common raw settings, diagonal actions and the indicated
symmetries.  The following properties hold for each
consistent list of comparisons.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
Pullback from a sublist of coordinates preserves the low
space and the generated field.  Conditional integration to
a sublist sends the corresponding generated field into that
on the sublist.  The same restriction rules hold for a
stable trajectory factor, using the same fresh placements.
\item
If $\mathcal D$ is itself the generated field for the list,
then the common copy of $\mathcal D$ belongs to the generated
field on each power.  A kernel on two coordinates in that
field can be composed with another such kernel, retaining
measurability whenever the composition exists absolutely
fiberwise.  Here the intermediate coordinate is integrated
over the conditional probability given $\mathcal D$.
\item
For two stable fields $\mathcal D,\mathcal F$ with commuting
projections, the restriction of the relative power over
$\mathcal D$ to $\mathcal F$ in each coordinate is the
intrinsic relative power over $\mathcal D\cap\mathcal F$.
For a comparison generated field on either system, its
conditional projection restricts to the intrinsic one on
these subcoordinates.
\end{enumerate}
These statements for generated fields include increasing
joins of compatible comparison fields.
\end{lemma}

\begin{proof}
The common raw variables agree in all coordinates since
they belong to $\mathcal D$.  Operations on each coordinate
induce the same operations on $\mathcal D$.  The diagonal
actions thus preserve the joining, by testing products and
using equivariance of conditional expectation.  Marked
functions are dense there because products of bounded
one-coordinate functions are dense and can be approximated
using bounded marked ones.  Coordinate pullbacks intertwine
the raw changes and their adjoints and the new-site placements.
They therefore intertwine the corresponding spectral
projections and the generated conditional projections by
\cref{lem:bypass}.  The adjoint of pullback is conditional
integration, giving (i).  This proves (ii) for bounded
kernels by using three coordinates.  For absolutely
integrable products in the intermediate coordinate pass
to limits with bounded truncations, by dominated convergence
on that coordinate.  For (iii), if $u$ is a bounded
$\mathcal F$ test, then
$P_{\mathcal D}u=P_{\mathcal D\cap\mathcal F}u$.
In the conditional independence formula for a product of
such tests this gives precisely the claimed restricted law.
The last assertion follows again by stable restriction.
Strong limits give the versions with increasing joins.
\end{proof}

We will also compare with a stable trajectory formed by
keeping fewer raw coordinates or by using only a subpool of
sites.  In that use stability under the retained changes and
the presence of the retained raw entries suffice in the
restriction proof.  Use comparisons whose actual entries
all belong to the retained family and take the fresh
placements there.  In an exchangeable system the limits on
a given vector are unchanged when a fresh pool is replaced
by any prescribed infinite subpool of that color, by
\cref{comparison:compression}.  Thus the proof applies also
to an isometric identification of one of these restricted
trajectory laws with the law in a fixed exterior setting.
Only the intertwining operations of the restricted law
are used.

\begin{corollary}[Transfer from an unshifted block]\label{comparison:block}
Let $O$ be an infinite pool of individual sites and $L$ a
disjoint finite block with a uniform offset vector $t_L$.
Consider a countable list of comparisons involving some
sites of $L$ as fixed marks and drawing the fresh sites
from $O$.  Suppose their raw changes preserve $t_L$.
Assume a vector $h$ and all its finite evaluations at the
retained raw settings, jointly with the retained raw
entries, have on $t_L=0$ the law of the corresponding
trajectory on $O$ with $L$ identified with a fixed list
of ordinary sites there.  Take all fresh placements off
this list.  The following transfer to the latter trajectory.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Membership in any of the generated comparison
fields, also for increasing joins as above.
\item Spectral restrictions to any Borel set in the
countable list of commuting operators, including uniform
bounds on the bias symbols.
\item Vanishing of the squared norms of the spectral
or generated projections, or a bound tending to zero
for such norms with the block kept fixed.
\end{enumerate}
In (iii) the squared bound can be multiplied by
$\Prob(t_L=0)^{-1}$.  The statements also hold when
$t_L=0$ is replaced by a fixed event of positive
probability preserved by the changes, included in
the generated fields.
\end{corollary}

\begin{proof}
The event belongs to the low spaces of the indicated
comparisons, by the disjoint placement calculation,
and its indicator commutes with all the comparisons.
For the final assertion use the assumed membership.
The restriction to the event with normalized measure
intertwines all the corresponding spectral projections.
The generated field restricts to the one generated
intrinsically on the event, since the spectral subspaces
there are the restrictions of the original ones and
can be extended by zero.  Thus conditional projection
also restricts, with the stated norm cost.  Now use the
preceding trajectory restriction argument, first within
the event, then on the identified system.  To see this
without any extra permutation hypothesis on the event,
extend the retained trajectory field on the event to a
field on the whole system by allowing every measurable
set on its complement and including the event.  This
field is stable for the retained operations, so
\cref{lem:bypass} applies before restriction.  Its low
space splits over the event and its complement since
the event indicator commutes with the operators.
Products of
the finite assignments and raw indicators generate the
needed trajectory in the sense of measurable functions.
The isomorphism intertwines the compressed comparisons
by their construction from disjoint fresh placements.
\end{proof}

\section{An increasing common zero background}

Fix a finite comparison list.  In addition to the fixed
prescriptions, some other row entries at every compared
new cell can be prescribed to be zero at both endpoints.
Use a specified invariant family of allowable rows, of
a fixed size, disjoint as row indices from the original
prescriptions and changes.  A row can meet the fixed sites
and still be an allowable row.  There are finitely many
rows supported entirely on any fixed finite set of sites.
Write $L[V]$ for the simultaneous low spectral space after
the additional prescription on the finite row family $V$,
and $\mathcal B[V]=\sigma(L[V])$.  Specializing the
common entries in \eqref{comparison:ratio} shows
$L[V]\subset L[V']$ for $V\subset V'$.  Set
\[
                        \mathcal B^\circ=
                                     \bigvee_V\mathcal B[V].
\]
For an ordinary comparison between two finite Boolean
assignments extended by zeros to all rows in the family,
one may equivalently start with a finite record containing
the two supports, fixing its common entries, and then use
these increasing common zeros off that record.

\begin{lemma}\label{lem:zero-extension}
The field $\mathcal B^\circ$ is stable, with the commutation
and restriction properties for the retained comparisons.
For a vector $h$ marked on $S$ containing all fixed marks of
the comparisons, close $S$ under the finite blocks and
put $V_0$ equal to all allowable rows supported entirely on
$S$.  Every site outside $S$ used by an allowable row is
assumed movable in an infinite pool of its color, moving a
whole block whenever the site belongs to one.  Then
\[
                   P_{\mathcal B^\circ}h
                           =P_{\mathcal B[V_0]}h .
\]
This applies on each stable relative power and permits any
fixed countable coloring of the sites.  In particular if no
additional row is supported on the marks the result on this
vector agrees with the free background.
\end{lemma}

\begin{proof}
Increasing conditional projections give stability and
commutation.  For any finite $V\supset V_0$, make copies
$V_i$ of $V$ by fixing $S$ and moving the remaining sites
to disjoint fresh lists of the same colors, preserving
their block structure.  The lists
$V_i\setminus V_0$ have no common row indices, even if
some rows meet $S$.

We claim that almost every joint spectral point belonging
to infinitely many of the $L[V_i]$ belongs to $L[V_0]$.
Use a finite set of $l$ good indices, including a fixed
good index $j$.  At this spectral point use the full
column representation for their union and one of the
indicated comparisons.  For each of the $l$ indices the
unit ratio holds on all common backgrounds subject to
its own additional zeros.  The ratios are identical at
each cell, by imposing the union of the prescriptions
and using a unit local Gram vector there.  For the
free averaging off $V_0$, the events that all additional
bits of a particular copy are zero are independent across
the $l$ copies and have fixed probability
$b=2^{-|V\setminus V_0|}$ in the binary case.  Thus at
a cell the averaged comparison entry agrees with the
common unit value except for an error at most
$2(1-b)^l$.  For a product on $t$ cells the symbols of
the $V_0$ comparison and the $j$ comparison differ by
at most $2t(1-b)^l$, by telescoping.  This uses only
the common-entry averaging within the finite alphabet,
and holds for all the finite tests at once.  Let $l$
increase.  Every such symbol agrees exactly with that
of the fixed good index, and hence the bias symbols
agree as well.  Taking all comparisons proves the
spectral claim.  The argument works with the corresponding
fixed positive probability for any uniform finite raw
alphabets on the common entries.

For bounded $h$ put $g=h-P_{\mathcal B[V_0]}h$.  It is
bounded and still marked on $S$.  It is orthogonal to
$L[V_0]$.  By the claim the spectral indicators of
$L[V_i]$ tend to zero almost surely for the spectral
measure of $g$.  But $\|P_{L[V_i]}g\|_2$ is independent
of $i$ and equal to $\|P_{L[V]}g\|_2$ by the symmetry
fixing $S$.  This norm vanishes.  By \cref{lem:bypass}
the projection onto $\mathcal B[V]$ vanishes too.
Take the increasing limit and then use truncation to
obtain the equality for every $h$ in $L^2$.
\end{proof}

The fixed finite comparison can use any common
prescription on $V\setminus V_0$, with arbitrary mixtures
of zeros and ones.  Its projection on the indicated $h$
still agrees with that keeping only the prescription
on $V_0$.  In the proof copy each value along with
its row, so that the prescriptions on the copies agree
where they meet and the success probability off $V_0$
is still $2^{-|V\setminus V_0|}$.  The same argument
allows fixed values on $V_0$ followed by increasing
zeros elsewhere.  For a finite copy the low spectral
projection itself also agrees on $h$: use the same
spectral claim directly on the component orthogonal to
$L[V_0]$, and specialization on $L[V_0]$.

For instance, let the zero backgrounds use just rows of
one color and the comparisons draw new sites in a disjoint
color, with no fixed marks in the first color.
On trajectories with no marks in the first color
the generated projections use the free convention.  In
comparing relative squares over the free and enlarged
bases on such trajectories, first compare their laws on
products of one-coordinate tests by this equality.  The
comparison fields there then agree by the stable restriction
argument.  The equality on the unmarked subspace requires
no assertion of equality of the two bases on the entire
space.

% --- comparison6 ---
\chapter[Compensated comparisons]{Pin charges and compensated changes}
\label{comparison:charges}

\section{Conventions on displacements}

Let $P$ be a finite abelian group written additively.  We have
a finite list $N$ of pin rows of charges $\sigma_j\in P$.
They generate $P$, and each distinct charge used occurs at
least $4|P|+2$ times.  A larger fixed repetition bound is
harmless.  A charge is allowed to be the sum of a list of
other charges, without assuming that a cyclic basis is present
among the rows.  At each new $s$-set use the actual individual
bits $n_j$ of all these pins.  For $n\in\{0,1\}^N$ put
\[
                       \sigma(n)=\sum_j n_j \sigma_j .
\]
The notation extends additively to signed lists.  A pin
displacement $\Delta$ has entries in $\{-1,0,1\}$.  It
prescribes zero to one at $+1$, one to zero at $-1$,
and leaves all unchanged pin bits free at their common
values.  In particular its low ratio must hold uniformly
in all those values.  The same convention applies to
changes implemented by switching a list of actual pins
together.  A choice of spare pins will mean that the
unmentioned positions still realize every residue as
a sum of their charges with Boolean coefficients.  Each
residue has a representation using at most $|P|-1$ rows
from a repeated generating list, by shortening a word at
any repeated partial sum.

First use a fixed finite record $V$ of ordinary rows.  At
the same $s$-set the ordinary assignment on $V$ is denoted
by $t$.  All other entries are free unless specified.
Write $a\to b$ for a pair of such assignments.  These
assignments are prescribed in full on $V$, including
common entries.  With no pin change write $B(a,b)$ for
the generated low field of that comparison.  For a
subgroup $K\le P$ let $D_K$ impose all pin displacements
of charge in $K$ with ordinary state zero.  To impose a
finite list means to use the generated field of the
simultaneous low space.  By \cref{lem:bypass} this gives
the intersection of the fields for the list.  We also use
$D_b=D_{\langle b\rangle}$ for a group element $b$.

Take ordinary assignments $H_i$, $0\le i\le m$, $H_0=0$.
No disjointness is required.  For $x_i\in P/K$ with $x_0=0$
write $C^K_x$ for the field imposing
\begin{enumerate}[label=\textup{(\alph*)}]
\item the pin comparisons of $D_K$ at state zero,
\item each $0\to H_i$ with all pin displacements
$\Delta$ satisfying $\sigma(\Delta)=-x_i$ modulo $K$.
\end{enumerate}
We call this the star for the list $x$.  If $K=0$ write
also $C_x$.  In the increasing zero convention the entries
of $V$ off the supports are set to zero, and we take
increasing joins over $V$ as in \cref{lem:zero-extension}.
A superscript $\circ$ can make this convention explicit.
With no record for the pin comparisons we obtain the
free fields $D_K$.  We will specify separately when a
mask comparison outside a fixed record leaves all other
ordinary bits free.

\begin{lemma}\label{lem:star}
The following rules hold on each stable system and its
indicated relative powers.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
The ordinary fields have the path property
\[
                B(a,b)\cap B(b,c)\subset B(a,c).
\]
The pin field $D_L$, for $K\le L\le P$, equals $D_K$
intersected with the low fields of one pin displacement
per generator of $L/K$ having that charge modulo $K$
and leaving spare pins.
\item
The star $C^K_x$ also imposes every arrow $H_i\to H_j$
with pin displacement of charge $x_i-x_j$ modulo $K$.
If $L\supset K$ and all $x_i$ are in $L/K$, then
\[
          D_L\cap C^K_x
                  =D_L\cap\bigcap_i B(0,H_i).
\]
If $L/K$ is generated by the differences $x_i-y_i$ then
\[
                   C^K_x\cap C^K_y=D_L\cap C^K_x .
\]
In particular the latter is contained in $D_L$, and when
the differences generate the entire quotient the
intersection equals $D_P\cap\bigcap_i B(0,H_i)$.  These
rules hold also with the increasing zero convention.
\item
On a full finite ordinary frequency cut $X\in P^V$, a
probe with primary support \eqref{comparison:primary}
belongs to $C_x$ for $x_i=XH_i$, and it belongs to the
free low field of any ordinary displacement with zero
charge.  This includes the free swaps of equal charges
with the common bits prescribed when necessary.  The
corresponding conclusions for cuts on sums follow by
summation.  More generally a product at cuts $X^a$
with the same pin charges belongs to $C_x$ if
$X^a H_i=x_i$ for every $a,i$.  After projection to
$D_K$ it belongs to $C^K_{\bar x}$ with $\bar x_i=x_i$
modulo $K$.  The same assertions hold for translated
probes and further commuting field projections.  For
the product followed by $D_K$, equality of the various
$X^a H_i$ is required in $P$, before reduction modulo $K$.
\item
Let $\mathcal A_X$ impose the free comparisons for all
displacements on $V,N$ of total charge zero under
$(X,\sigma)$, including all pin-only neutral changes.
All unchanged ordinary and pin entries are free here.
For a Boolean mask $M$ on $V$ write $B[M]$ for the free
change of the bits of $M$ from zero to one.  If
$b=XM$, then
\[
             \mathcal A_X\cap B[M]
                   =\mathcal A_X\cap D_b .
\]
One can replace $D_b$ in this intersection by the field
of any single pin displacement of charge $b$ with spare
pins.  Imposing a pin field at the zero state on $V$
on top of $\mathcal A_X$ is equivalent to imposing the
corresponding free pin field.  A probe on the cut in
\textup{(iii)} belongs to $\mathcal A_X$.
\end{enumerate}
\end{lemma}

\begin{proof}
We work at a point of the joint comparison spectrum with
the specified simultaneous low conditions.  Use
 \cref{lem:bypass}.  All lists
used at this stage are finite.  At each cell realize the
local matrix of \cref{comparison:local-matrices} as the
Gram of unit vectors $v(t,n,u)$, with $u$ denoting any
additional free entries.  Use inner products linear in
the first variable.  All the relations used below hold
almost surely at every cell, with ratios as in
\eqref{comparison:ratio}.  We suppress the cell $D$.
A phase called low in the calculation has a proper
formula on those cells, with the bounds at the given
spectral point.  We use sums, differences and roots of
a fixed order of such phases.  For roots, lift the
factors to integer representatives and divide the
resulting expression by the larger denominator.  This
gives a low choice of a root, with bounds depending
only on the original bounds and the order.  During the
calculation we use ordered tuples of distinct new sites,
so an auxiliary root and the vectors it defines need not
be symmetric in the new slots.  Each ratio deduced for an
actual comparison is intrinsic, being fixed by its local
Gram entry of modulus one.  The resulting formula on all
ordered tuples therefore gives the full slot bound.  In one
slot choose zero throughout for additive low phases.
The ordinary path property follows by multiplying the
two low ratios with the same common $n,u$.

Let $\pi:P\to P/K$ be the quotient map.  We prove the
following formula under the conditions for $C^K_x$:
\begin{equation}\label{comparison:star-form}
             v(H_i,n,u)
              = e(\eta\cdot n+\theta_i)\,
                    W(\pi\sigma(n)+x_i,u),
                    \qquad \theta_0=0,
\end{equation}
with unit $W$, and low phases $\eta_j,\theta_i$
independent of $u$.  We first establish this for $i=0$
using just $D_K$.

Group the pins into classes of common image $a$ in
$P/K$, and let $d_a$ be its order, using one for the
zero element.  The swaps of a single one between two
pins of a class have low ratios independent of all
unchanged bits.  The ratios agree with the differences
of individual phases, by comparing the singleton
settings with one fixed representative in the class.
Subtract these individual phases.  The vectors now depend
only on the counts in each class.  Adding a full $d_a$
ones in a class has a constant low ratio.  A low choice
of its $d_a$-th root, subtracted on every bit of the
class, makes the dependence periodic in the count.
Thus the remaining dependence is on
\[
                 R=\bigoplus_a\Z/d_a\Z .
\]
Write $\tau:R\to P/K$ for the natural surjection.
For each $w\in\ker\tau$ use a neutral change adding
the representative counts of $w$.  Enough unused pins
remain to realize every starting count modulo the
orders.  Thus translation by $w$ multiplies the vectors
by a fixed low phase, independently of the starting
residue and $u$.  These ratios are a character of
$\ker\tau$, since all vectors are nonzero.  Extend it
to $R$, with low evaluations on each generator.  Indeed
adjoin one generator at a time and choose a root of
the value at its least positive multiple in the existing
subgroup, taking the $l$-th root for the multiple $l$.  The resulting
character is well defined by the least-multiple relation.
Subtract the phases of this extension on the original
bits.  This gives \eqref{comparison:star-form} at zero.
It also proves the pin assertion of (i).  Each indicated
additional comparison with spare pins forces
$W(z+\gamma,u)$ to be a fixed low multiple of
$W(z,u)$ for
every $z,u$, where $\gamma$ is its charge modulo $K$.
Composition gives the same for every $\gamma\in L/K$.
Restoring the individual phases gives every comparison
for $D_L$.

For a fixed $i$ express $x_i$ by counts $r_a$ in the
classes, $0\le r_a<d_a$.  In each class with $r_a>0$
use either removal of $r_a$ bits or addition of
$d_a-r_a$ bits, at arbitrary positions in that class.
Use no change when $r_a=0$.  These simultaneous
solutions give \eqref{comparison:star-form} on the
respective terminal faces of the pin cube, with a low
phase $\theta_i$ possibly depending on the choice of
face.  The faces cover the cube.  In each relevant
class the terminal assignment has either at least
$r_a$ zeros or at least $d_a-r_a$ ones.  Their
intersection graph is connected.  All removal faces
meet at all zeros, all addition faces meet at all
ones, and disjoint supports give an intersecting pair
across these two groups.  For several classes change
one choice at a time.  Since the vectors have norm
one the phases agree on intersecting faces, giving
a single low phase for all choices.  This proves the
formula.  It also shows that the smaller list of
solutions just used suffices.

Formula \eqref{comparison:star-form} gives every
indicated comparison from $i$ to $j$, with a ratio
independent of the untouched pin bits.  Adding $D_L$
makes $W$ transform under each element of $L/K$ by
the fixed ratios already proved.  If the $x_i$ belong
to this subgroup the uncompensated $0\to H_i$ changes
are low.  Conversely those uncompensated changes with
$D_L$ give the compensated ones by composing at zero
and then keeping the pins fixed.  Given both stars
$x,y$, apply a $y$-compensated change with spare pins
to \eqref{comparison:star-form} for $x$.  It forces
a low constant ratio on translating $W$ by $x_i-y_i$
at every starting residue.  This gives $D_L$ as stated.
Conversely these translations make the $y$ changes
low in the $x$ formula.  All resulting conditions pass
to the increasing convention by \cref{lem:bypass} and
the common-index observation following it.

The primary conclusions of (iii) up to the projection
are the equal-argument tests of \cref{lem:local-range}.
After the projection the generated memberships hold
in the intersection $D_K\cap C_x$ with the star for
the full group.  In its local formula $W$ transforms by
a fixed low phase under each $K$ increment.  This gives
all comparisons in $C^K_{\bar x}$, proving (iii).
The same proof with an extra fixed finite list of
unmentioned entries applies to any needed free
backgrounds.  The assertions about further projections
use their commutation, and translated probes use the
fixed changes and shifts commuting with the comparisons.

For (iv), the neutral pin argument works for every
ordinary assignment $t$ simultaneously, with the same
phases since unchanged ordinary entries are free.
Adding one ordinary bit with pin compensation as in the
terminal-face argument shows that
\begin{equation}\label{comparison:free-form}
               v(t,n,u)=e(\xi\cdot t+\eta\cdot n)
                              W(Xt+\sigma(n),u).
\end{equation}
Indeed the compensated singleton ratio is independent of
all other ordinary bits.  Start with their assignment zero
and insert successive bits, using the same connected cover
of terminal pin settings at each step.  The phases $\xi$
are therefore independent of $t$.  A free flip on $M$
forces the fixed ratio on $W$ for addition of $b$,
by letting $\sigma(n)$ range over $P$.  Conversely that
ratio suffices.  A pin displacement with spare pins and
charge $b$ forces the same property, even tested only at
$t=0$.  Restoring the phases proves the assertions.
Membership in $\mathcal A_X$ follows again directly from
the primary span.
\end{proof}

A further useful instance of the last calculation concerns
an equal-cut product.  Suppose in \cref{lem:local-range}
all the $X^a$ agree on the entire ordinary record $V$
in that lemma.  The range then depends on the common
$Xt+\sigma(n)$ up to the individual low phases, so
\eqref{comparison:free-form} applies to the local Gram
vectors as well.  Thus a low pin test leaving spare pins,
with every ordinary bit of $V$ prescribed zero, forces
its free version there.  Indeed at zero the unchanged
pins already realize every starting residue in $P$.
On positive bands a fixed bound transfers when
the prescribed displacement has bounded support, using
only the corresponding pin phases.  For a generated
field projection on an all-moment input one may use
\cref{lem:bypass}, or the last assertion of (iv), to
deduce free membership.  This argument uses equality of
the cuts.  A general zero-background test alone does
not impose a free ratio.

Finally, the use of all neutral changes in $D_b$ is
compatible with a single repeated choice of a switch for
$b$.  On the trajectory field contained in the neutral
pin field the two generated projections agree, by (i)
and commutation.  For a relative power restricted to
that trajectory use \cref{lem:stable-powers} first to
identify the base.  On each coordinate, and hence on
products of the coordinates, the neutral field on the
power still contains the whole restricted trajectory.
Thus the generated comparisons agree there too.  If
only positive detection is needed, a product of
positive bias operators detects exactly the simultaneous
low spectral part, and on all-moment vectors the
vanishing criterion is \cref{lem:bypass}.

% --- comparison7 ---
\chapter[Gram domination and pins]{Gram domination and descent through all pins}
\label{comparison:infinite}

\section[The original phase law]{Retaining the original phase law after taking projections}

Work on the ordinary exchangeable pool, with any fixed external
marks.  A grade at most $g$ formula on $d$ slots is a sum
of products over partitions into blocks of size at most $g$.
We use full slot formulas on distinct tuples, with coefficients
in a finite cyclic ring read additively as phases.  A bounded
dictionary fixes bounds on the denominator and number of
products.  It may also specify subfamilies, such as symmetric
formulas with a prescribed grade group.  It is enough here
that the family be hereditary.  At grade below $d$ the
logarithm of the number of arrays in any bounded dictionary
on $n$ sites is $O(n^{d-1})$.

For a phase array $\beta$ put
\[
                  v_\beta(u)=e\left(\sum_D u_D\beta_D\right).
\]
A vector has the indicated dictionary type if its forced
vector on each finite list of raw upper bits belongs almost
surely to the span of the corresponding $v_\beta$.  Its
ordinary Gram has entries $\E h[u]\overline{h[v]}$, or
these entries divided by $2^l$ when using trace normalization
on $l$ bits.  The trace in the latter convention is
$\|h\|_2^2$.  The same definitions apply to any fixed
binary comparison with its indicated common prescription
on fresh cells, using new sites off the marks.

\begin{lemma}\label{lem:gram-domination}
Let $h$ be unmarked on the ordinary pool and have bounded
dictionary type of grade below $d$.  In particular one may
take an unmarked vector on a positive ordinary $d$-comparison
band.  Its ordinary Gram on all upper bits of the pool has
the representation
\begin{equation}\label{comparison:phase-law}
      \E h[u]\overline{h[v]}
             =\int v_\beta(u)\overline{v_\beta(v)}\,d\mu(\beta)
\end{equation}
with $\mu$ exchangeable of mass $\|h\|_2^2$ and supported
on the bounded dictionary.

For every orthogonal projection $Q$ commuting with the
forcings on these bits, the entire Gram of $Qh$ admits
\eqref{comparison:phase-law} with a measure $\mu_Q\le\mu$.
For countably many commuting projections of this kind there
is a joint law of $\beta$ and their bits, with the submeasure
on each finite bit event given by the corresponding projection.
It is equivariant under all permutations preserving the data.
This includes spectral bands, generated comparison projections
and multiplication by classical raw indicators on other
addresses, whenever the stated commutations hold.

For a finite comparison entirely inside the measured upper
bits, its tested phase on the joint law is the signed sum of
the phases at the changed bits.  Common prescriptions in
these bits cancel.  The assertion includes all mixed moments
of the compressed tests on disjoint fresh placements.
For a projection with finitely many marks these placements
can be taken anywhere off those marks and any other fixed
sites.  For a general projection one uses the defining
averages of placements.  In particular on a finitely
marked projection positive spectral lower bands on a link
imply the corresponding uniform proper formulas on its phase
array on the remaining exchangeable sites.  Upper bounds
on the spectral bias give the corresponding upper bounds
on the limiting integrals of the nonnegative finite-pool
tests of \cref{comparison:exchangeable}.
\end{lemma}

\begin{proof}
The first representation follows from
\cref{comparison:local-matrices} by rounding, since the
ordinary bits are binary, and from
\cref{comparison:separation} using the dictionary lines.
A positive ordinary band supplies the bounded dictionary
by \cref{lem:bias-cutoff}.  We can assume $h$ has norm
one by normalization.

On each finite list the trace-normalized Gram for $Qh$
is dominated in the positive semidefinite order by that
for $h$.  Indeed the linear combinations of its forced
values are obtained by applying $Q$ to those for $h$.
The Gram matrices are consistent under partial trace.
We prove the stronger assertion about submeasures, which
does not follow just by assigning arbitrary expansions
on the finite lists.

Use a strictly positive spanning measurement as in
\cref{comparison:local-matrices} on each bit.  Conditional
on $\beta$, measurements of the Gram of $h$ are independent,
with strictly positive outcome probabilities $p(\beta_D)$
distinguishing the phases, since the measurement spans
the Hermitian matrices.  The phase at each cell is
measurable from the outcome record even after the removal
of any finite list of outcomes.  To prove this, write $Z_D$
for the outcome.  On $n$ sites the mutual information of
the phase array and its record is at most the entropy of
the phase array, which is $o(n^d)$.  By the chain rule
and conditional independence of the measurements this
information is the sum, in any ordering of the cells,
of the terms
\[
           H(Z_D\mid \text{preceding outcomes})
                               -\E H(p(\beta_D)).
\]
Each is at least the analogous expression conditioning on
every other outcome of the infinite array.  The latter
quantities are nonnegative and the same for all $D$
by exchangeability.  They must be zero.  Strict concavity
of entropy gives measurability of $p(\beta_D)$, hence of
$\beta_D$, from the other outcomes.  Replacing any finite
set of the measurements by independent uniform outcomes
gives an equivalent joint law of phases and records, by
strict positivity.  The recovery identities still hold
almost surely, and averaging the independent replacements
shows recovery from the retained record alone.

The scalar record measure for $Qh$ on the whole array
is dominated by that for $h$, by domination on cylinders.
Use the same recovery to map it to a submeasure $\mu_Q$
of $\mu$.  Fix any finite set $T$ of bits, and measure
only outside $T$, retaining the matrix on $T$.  The
resulting positive matrix-valued measure for $Qh$ is
dominated by that for $h$, by testing against positive
rank-one matrices on $T$ and cylinders outside $T$.
The latter measure has density, relative to its scalar
record measure, the pure product of the trace-one phase
matrices at the recovered $\beta|_T$.  The former density
must be a nonnegative scalar multiple of this rank-one
matrix.  Its trace is just the density of the outside
record law of $Qh$.  Integrating gives exactly the
$T$ Gram with mixing measure $\mu_Q$, since the recovery
uses only the outside record.  The same argument works
for every $T$ with this one submeasure.  No invariance
under moving the added marks of $Qh$ has been assumed.

If a projection is split as a sum of commuting orthogonal
parts, all their forced Grams add, by commutation with
the forcings.  Their record measures and the corresponding
submeasures add too.  Thus the finite bit assignments for
any countable list of commuting projections give consistent
joint measures, of total mass $\|h\|_2^2$ on undoing the
normalization.  Equivariance follows by uniqueness of the
recovery almost surely under the original law and the
domination.  For example, if a projection uses only a
fixed finite record equivariantly, its submeasure remains
exchangeable off that record.

The last assertion now follows by evaluating the two
endpoints in \eqref{comparison:phase-law}.  An unmentioned
bit is averaged at its common value, and a prescribed
common bit gives the same cancellation.  Products of
comparisons are evaluated using disjoint placements by
\cref{comparison:compression}.  On a projected vector
with finitely many marks, the link law from this formula
is exchangeable on fresh sites.  On a positive band its
forced vectors obey the bounded proper span, hence
\cref{comparison:separation} on this representation of
the link gives the actual bounded proper formula there.
For upper bounds, average the nonnegative finite-pool
tests.  Their integrals tend to the average spectral
bias by \cref{lem:rectangle-bias}, applied at each
spectral point as in \cref{lem:bias-cutoff}, and dominated
convergence.  This proves the asserted inequalities.
\end{proof}

When extra raw entries outside the measured bits are
prescribed on both sides, use their raw indicators in the
joint law first.  Explicitly, for such a finite assignment
$z$ of raw probability $p_z>0$ and a projection $Q$ also
commuting with its changes and indicators, the Gram of the
values $(Qh)[u,z]$ equals the Gram with the indicator
$\Pi_z$ inserted divided by $p_z$.  This is the forcing
isometry.  Thus the corresponding submeasure is
$p_z^{-1}\mu_{\Pi_z Q}$.  The cancellation rule for common
bits concerns the measured bits, and does not discard these
other prescriptions.

\section{Eliminating one grade}

The next elementary fact works also when $g\le d-g$.
It avoids treating an arbitrary function of $d-g$ indices
as a lower coefficient.

\begin{lemma}\label{comparison:slices}
Let a tensor on a product of $d$ separate pools have a
bounded grade at most $g$ formula, with $1\le g<d$.
Suppose its restriction to any $g$ slots, at every fixed
choice of the other arguments, has a bounded proper formula,
uniformly in the fixed arguments.  Then the full tensor
has a bounded grade at most $g-1$ formula.  At $g=1$
the conclusion is zero.  The resulting bounds are uniform
in the sizes of the pools, finite or countable.
\end{lemma}

\begin{proof}
Use a common denominator $Q$ and $R=\Z/Q\Z$.  For $g=1$
each indicated restriction is zero.  Otherwise fix
a $g$-block $J$ and collect the terms using this block
in the form
\[
                     b(x)^{\mathsf t}c(y),
\]
with $x$ the variables in $J$, $y$ the others, and column
vectors of some bounded length $l$.  Each other term splits
$J$, so for every $y$ this displayed function of $x$ has
bounded proper rank.  The entries of $c(y)$ are products
using only the complementary blocks of the initial terms.

Consider the submodule of $R^l$ generated by all $c(y)$.
An invertible linear change on $c$, with the contragredient
change on $b$, makes it $\bigoplus_i d_i R$ for divisors
$d_i$ of $Q$, including $d_i=Q$ for a zero slot.  This is
the Smith normal form, or follows by using it on the
integer preimage containing $Q\Z^l$.  Denote the new
vectors by $b',c'$.  Then $d_i b'_i(x)$ has bounded
proper rank for each $i$.  Indeed $d_i$ times the coordinate
vector is a combination of the finitely many distinct
$c'(y)$, of which there are at most $Q^l$.

For $d_i<Q$, the reduction of $b'_i$ modulo $Q/d_i$ has
a uniform proper formula over this smaller ring.  To
see this extend the array on the $g$ separate pools
multilinearly from the basis vectors.  The bias of the
form of $d_i b'_i$ over $R$ is uniformly positive by
its proper formula, and equals the bias of that reduction
over $\Z/(Q/d_i)\Z$ by reducing each input.  Apply
\cref{lem:rank-inverse} and restrict back to the basis
vectors.  Lift the new factors to $R$.  The resulting
proper formula replaces $b'_i$ without altering
$b'_i(x)c'_i(y)$, since the latter coefficient is
divisible by $d_i$.  A zero slot can simply be dropped.
This eliminates the whole block $J$, and introduces no
new $g$-blocks because the transformed complementary
coefficients are linear combinations of the old products.
Repeat for every $g$-block.  Only finitely many operations
with bounds in terms of the input data have been used.
\end{proof}

We now use all pins.  For an $a$-set $A$ of ordinary sites
use the comparison at the upper bit $A\cup D$ for fresh
$(d-a)$-sets $D$, with no other prescription.  Denote
its generated low field by $\mathcal P_A$.  This includes
$A=\emptyset$ for the ordinary $d$-comparison.  For
the lower conclusion write $\mathcal Z_{<s}$ for the
stable field generated by all finitely marked all-moment
vectors of bounded grade strictly below $s$ on the
remaining ordinary sites, with arbitrary fixed bounds
for each generator.  At grade zero the phases are zero.
One may include all finite raw tests and the allowed
translated generators.  In a stable trajectory factor
we can use its own such generators.

\begin{lemma}\label{lem:infinite-pins}
Let $d=r+s$, $r,s\ge1$.  A finitely marked member of
all the fields $\mathcal P_A$ for $0\le |A|\le r$ on
the remaining ordinary sites is measurable in
$\mathcal Z_{<s}$.  It suffices that these memberships
hold relative to the finitely marked trajectory under
consideration.

More precisely, suppose a nonzero finitely marked all-moment
vector $u$ is in $\mathcal P_\emptyset$ and in every such field
for $1\le |A|<d-g$, $1\le g<d$.  A nonzero descendant
of bounded grade at most $g$ can be taken by finitely
many commuting orthogonal projections preserving all
moments, adding at most finitely many marks.  Each
projection commutes with the stable field projections.
If in addition all the pins of size $d-g$ are available,
one further such descent gives grade at most $g-1$.
The ordinary Gram throughout is dominated in the sense
of \cref{lem:gram-domination} after the first positive
ordinary band.
\end{lemma}

\begin{proof}
By \cref{lem:bypass} take a nonzero positive ordinary
band of the vector, with threshold in a gap of the
compact countable spectrum.  This is a marked all-moment
vector of bounded grade at most $d-1$.  All the other
memberships are preserved.  We prove the one-step descent
from grade at most $j$ to grade at most $j-1$ whenever
all pins of size $a=d-j$ are available.

Write $F$ for the current nonzero vector and use the
exchangeable Gram on its remaining sites, normalized to
mass one.  Its phase law has a bounded full slot formula
of grade at most $j$.  For each choice of such a formula,
evaluate with the $a$ fixed pin arguments first and the
$j$ free arguments last.  Write
\begin{equation}\label{comparison:pin-form}
           \beta_{A\cup D}=\sum_{\ell=1}^l
                         c_\ell(A)b_\ell(D)+\eta_A(D).
\end{equation}
The sum uses the terms for which the free variables form
one whole block.  Every other term splits them, giving
a bounded proper formula for $\eta_A$ uniformly in $A$.
Use any fixed enumeration within each set, and apply the
formula to all orders of the free arguments.  The
coefficient lists $c(A)$ have at most a fixed number
$k$ of values in any realization, bounded using the
denominator and length.  No measurable choice of
the formula is necessary.  In particular two pins with
equal lists have link difference of uniformly bounded
proper rank on common fresh sites.

We claim some nonzero descendant, obtained by finitely
many threshold projections at these pins, has bias
bounded below by one positive threshold at every such
pin on the remaining unmarked sites.  If there were
no such descendant, after any finite sequence of cuts
retaining nonzero norm, and for any small admissible
$\delta>0$, some pin off the current marks would have
positive spectral mass below $\delta$.  Take the cut
below $\delta$.  It is still in the generated field of
that pin and has all moments.  By \cref{lem:bypass} it
has nonzero mass at positive bias there.  Keep a further
positive band, with a threshold in a gap, of nonzero
norm.  It has a bounded proper dictionary on that link
away from the new marks by \cref{lem:bias-cutoff}.

Repeat this $k+1$ times, choosing each new upper threshold
as follows.  A previous positive band supplies a bound
for its own link rank and denominator.  On the event
of agreement of the new coefficient list with a previous
one, \eqref{comparison:pin-form} thus gives a bound for
the new link on the final remaining sites, depending
only on the previous bands and the original dictionary.
Choose a common positive lower bound $b$ for the
nonnegative finite-pool tests on these finitely many
possible bounds, as at the end of
\cref{comparison:exchangeable}.  Take the next upper
threshold less than $b/(2(k+1))$.  The first threshold
can be arbitrary in a gap in $(0,1)$.

On the normalized Gram law of the final nonzero descendant,
each retained positive band gives its indicated link
rank bound on the remaining sites, by
\cref{lem:gram-domination}.  The earlier full phase law
continues to represent all the entries, even on the
pins used for the cuts.  By the nonnegative tests the
probability that the later link has the corresponding
bounded proper rank is less than $1/(2(k+1))$ at each
later step.  Indeed on this rank event every finite test
is at least $b$, while its limiting mean is at most
the chosen upper threshold.  We can take one bounded
dictionary encompassing the possible preceding bounds
in selecting $b$.  Yet some coefficient list must repeat
for every realization, so the union of these rank events
has full probability.  This contradiction proves the
claim.

On the resulting descendant use the common lower
threshold at every pin off its marks.  Again by
\cref{lem:gram-domination}, almost surely every such
link has a uniform bounded proper formula on the
remaining sites disjoint from that pin.  There are
only countably many pins.  Split the remaining ordinary
pool into $d$ infinite role pools.  Every restriction
to $j$ slots on their product now satisfies the
hypothesis of \cref{comparison:slices}, since the
complementary arguments form one of the pins.
We obtain a bounded grade at most $j-1$ formula on
the product.  The phase law is exchangeable off the
current marks, so \cref{cor:phase-replication} gives a
full slot formula there with the same bounds.  The
forced-vector assertion follows by positivity of its
Gram.  This proves the step and hence the stated
descendant assertion by iteration.  External marks
added at a step simply leave an exchangeable remaining
pool on which to apply the next step.

To deduce the field assertion first take a bounded
member of the intersection and subtract its projection
onto $\mathcal Z_{<s}$.  The residual retains the
memberships by stability, is still marked and bounded,
and is orthogonal to $\mathcal Z_{<s}$.  If it is nonzero,
the descendant assertion through grade $s$ gives a
nonzero all-moment vector of grade below $s$ still
orthogonal to that field.  This contradicts its
definition.  Bounded transforms give the assertion for
general members.  The argument within a stable
trajectory factor uses \cref{lem:bypass} for each
restriction.
\end{proof}

In using this lemma, a vector of bounded grade at most
$s$ already belongs to all the indicated pin fields of
sizes $a<r$.  In fact a fixed such link has $d-a>s$
free slots, split by every term of the formula.  The
conclusion persists on the generated trajectory of
these vectors and their permitted translates, since
we use generated fields.  The last level $a=r$ needs
its own argument.

% --- compact0a ---
\chapter[The entire derivative]{The entire derivative at the largest arity}\label{compact:width-ch}

\section{Dictionaries of coefficients}

All arrays in this chapter are on distinct vertices. We use
the symmetric sums defined in \cref{frame:phase-model}.
An expression of bounded arity and complexity is understood
to have a fixed bound on the number of terms and on the
denominators of the coefficients. In a circle group of
denominator $P$ we use additive notation, identifying
$1/P$ with the residue $1$ in $\Z/P$. A product formula
in that group means a formula for the residues. Products can
always be lifted as integer expressions to a common multiple
of finitely many denominators, by lifting the factors and
multiplying the product by the required integer. Dividing a
circle-valued coefficient into a smaller denominator will use
\cref{frame:uniform-symmetric}.

For $1\le s<d$ set $r=d-s$. Take a finite abelian group $G$
and write $E=\widehat G$ additively, so $x(g)\in\Q/\Z$.
For $s$-sets $I$ take labels $k_I\in G$. For $0\le j\le
\lfloor d/s\rfloor$ take an array $Q_H^j$ of symmetric
$j$-linear forms on $G$ with values in $\Q/\Z$, indexed by
the $(d-js)$-sets $H$. For $j=0$ take a scalar array.
The scalar coefficients on fixed generators in a cyclic
decomposition of $G$ are given by bounded symmetric sums
of arity strictly less than $s$. They may be written in a
common multiple of their natural denominators. In a natural
denominator the order bound for evaluation on a tuple of
generators is the greatest common divisor of their orders.
For an empty $H$ allow constants. Put
\begin{equation}\label{eq:compact:width-form}
              \beta_D=\sum_{\pi}
                   Q^{|\pi|}_{D\setminus\bigcup\pi}
                                      ((k_I)_{I\in\pi}),\qquad |D|=d,
\end{equation}
where $\pi$ ranges over all unordered families of disjoint
$s$-sets in $D$, including the empty family. A dictionary of
grade $s$ and width $|G|$ consists of formulas of this kind
with the indicated fixed bounds. A finite union with a common
width bound is allowed. The associated linear spaces on a
Boolean test are the spans of
$\exp(2\pi\mathrm i\sum_D t_D\beta_D)$ over the indicated
dictionary. These definitions allow evaluations at any fixed
values of other entries. On each test the linear spaces are
finite dimensional and closed.

Every bounded symmetric formula with maximum arity $s$ has
the form \eqref{eq:compact:width-form} with bounded $|G|$.
Take one cyclic component of the common denominator for each
label of an $s$-factor and group their values into $k_I$.
For a symmetric term with $j$ such factors the entry of
$Q^j_H$ on a tuple of cyclic generators is the remaining
symmetric sum on $H$ with the indicated scalar coefficient
if the multiset of those generators agrees with the multiset
of the $s$-factors. Set the other entries to zero for that
term and add the terms. Evaluating on an unordered family
of blocks enumerates each labeled assignment once. More
generally \eqref{eq:compact:width-form} also applies to the
homogeneous forms coming from \cref{frame:cloning}. The top
Boolean coefficient of $q(\sum U_I)$ is the sum over partitions
of $D$ of the iterated differences of $q$ at zero with increments
$U_I$ on the blocks. Indeed expand the product of translations
as the product of identity plus difference on the selected
faces. The faces must cover $D$, and every overlap has total
weight greater than $d$, hence vanishes. A difference of weight
$d$ is additive in each argument by
$\Delta_{u+v}=\Delta_u+\Delta_v+\Delta_u\Delta_v$ and the
weighted degree condition. Group the largest blocks as above.

On $n$ vertices the logarithm of the number of arrays in a
fixed dictionary is $O(n^s)$. With $k$ fixed the remaining
logarithm is $O(n^{s-1})$. All formulas are preserved with
the same bounds by aggregation on transversals of disjoint
blocks. For the $k$ array this is addition in $G$. Each
smaller symmetric sum is aggregated by summing each factor
on its own transversals. Indeed a transversal chooses one
vertex per logical slot and in a product on a partition all
the different block choices are independent in this sum.
These assertions apply to arbitrary disjoint blocks when
using the full symmetric formulas.

\section{Restriction of the largest group}

For $0\le a\le\lfloor d/s\rfloor$, $|C|=d-as$, define
\begin{equation}\label{eq:compact:whole-derivative}
 Y_C^a(g_1,\dots,g_a)=
   \sum_\pi Q_{C\setminus\bigcup\pi}^{|\pi|+a}
                       (g_1,\dots,g_a,(k_I)_{I\in\pi}),
\end{equation}
with the same convention for $\pi$ in $C$. Thus $Y^0=\beta$,
and $x_C=Y_C^1\in E$ is the entire first derivative on an
$r$-set. These arrays also aggregate by transversal sums.
We call an $s$-array of \emph{proper type} one of bounded
formula on proper partitions of its slots, thus with arities
strictly less than $s$. At $s=1$ this requires the zero array.

\begin{lemma}\label{lem:width}
The following hold with bounds depending only on the input
dictionaries and the indicated finite groups and term bounds.
\begin{enumerate}
\item On disjoint $C,B$ with $|C|=d-(a+1)s$, $|B|=s$,
\begin{equation}\label{eq:compact:width-link}
     Y^a_{C\cup B}(g_1,\dots,g_a)
       =Y_C^{a+1}(g_1,\dots,g_a,k_B)+e_C(B)
\end{equation}
with $e_C$ of proper type. In particular the link on a fixed
$r$-row $C$ has leading term $x_C(k_B)$. A finite signed list
of rows has leading term the corresponding signed sum of the
$x_C$ applied to $k_B$, with a proper error bounded in terms
of the list length.
\item Substitution of $k=k^0+c$ with $c$ of proper type in
each cyclic component, using its actual coefficient group,
gives a new formula on $k^0$ with the same derivatives
\eqref{eq:compact:whole-derivative}.
\item Suppose the joint arrays have an exchangeable or
order-spreadable law on infinitely many ordinary sites and all
the formulas use full slots. If for a subgroup $L\le E$,
every $\lambda(k)$, $\lambda\in L$, has bounded proper type
with any fixed common denominator, the group in the formula can
be replaced almost surely by $L^\perp\le G$. The new derivatives
are exactly the old ones restricted to this subgroup.
\item Under the same law convention, if $U\le G$ and
$x_C|_U=0$ for all $C$, there is a representation of width
at most $|G|/|U|$. In particular if the first derivatives
span a group of order at most $h$, the resulting width is
at most $h$.
\end{enumerate}
For the last two conclusions the groups and choices can vary
by sample. It suffices to have the imposed conditions almost
surely on invariant events. Joint factor witnesses can be
adjoined with the same invariances. Uniform symmetric conversion
from full-slot or increasing formulas under exchangeability,
and from full-slot formulas under spreadability, is permitted
by \cref{frame:uniform-symmetric} and the argument below.
\end{lemma}

\begin{proof}
In \eqref{eq:compact:whole-derivative} the terms using the entire
set $B$ as one block give the first term in
\eqref{eq:compact:width-link} with coefficient one. Every other
term splits $B$ among proper factors after fixing the positions
of $C$. This remains a sum of symmetric products in the $B$
slots. One can see this by first specifying the distribution
of the fixed positions among the labeled factors and then
grouping the remaining assignments by permutations of the
$B$ slots. The multiplicities are bounded integers. At $s=1$
there are no such other terms. For $s>1$ extending the formula
by arbitrary values on sets meeting $C$ costs only bounded
proper terms. Set the old factors to zero when they use an
excluded vertex. For the added values, prescribe a nonempty
intersection with $C$ by singleton indicators at its specified
vertices and use one factor on the remaining vertices outside
$C$, with its prescribed values and zero at any further
intersection. If all vertices are prescribed only the
indicators are needed. This proves the link assertions.

For the substitution we may take symmetric proper expansions
of the components of $c$. Indeed if a full-slot expansion is
given, use \cref{frame:uniform-symmetric}, then fill the
bounded exceptional vertex set as in (i). At $s=1$ the
proper array is already zero. Now expand by multilinearity and group by
the family of blocks where $k^0$ is used. On the complement
one sums over disjoint $s$-blocks occupied by $c$, using their
proper expansions. In scalar coordinates this is a sum of
products of the original coefficients on the cyclic generators
and integer lifts of the proper expansions. The lifts are
legitimate by the orders of the generators. Grouping assignments
by their permuted partitions again produces symmetric sums of
bounded complexity using only proper arities on that complement.
The new coefficients are symmetric forms in the remaining
arguments, by their definition as sums of evaluations of the
old forms. Expanding the free blocks of
\eqref{eq:compact:whole-derivative} gives precisely the same
new coefficients for every derivative. This proves (ii).

We recall the invariance convention for (iii) and (iv).
Order-spreadable means invariance of the law under each
increasing choice of an ordered finite sublist. Work if desired
on a countable dense order without endpoints, by consistency.
An event invariant under order automorphisms preserves this
property on conditioning. For a full-slot symmetric target with
a fixed bounded formula, the deletion conclusion of
\cref{frame:uniform-symmetric} requires only spreadability to
remove the exceptions. Choose a uniform increasing sample of
fixed size in a long list. Its chance of meeting the bounded
exceptional set vanishes and its law is unchanged. Use compactness
as in that proof. This also allows replacement of a common
denominator by the actual one. Whenever the array law has
closed hereditary finite-alphabet witness requirements on all
finite sublists, choose witnesses by compact selection on the
whole array. If only spreadability is used, select increasing
sublists by ordinary finite Ramsey on finite quantizations of
the joint marginal laws and take a diagonal limit. The target
law is unchanged, the joint law is spreadable and all the
finite equations survive. For exchangeability use permutation
averaging. One can use this construction on each of a finite
or countable number of invariant events separately. These
observations apply also after finitely many further choices
of subgroups or restrictions.

Let $H=L^\perp$. Choose cyclic generators of $G/H$ with orders
$h_i$ and lifts $g_i\in G$. Their dual coordinate characters
$\lambda_i$ belong to $L$. By the preceding paragraph write
$\lambda_i(k_B)=S_i(B)/h_i$ with $S_i$ obtained from a
symmetric proper formula modulo $h_i$ by integer lifts of
its factors and scalar coefficients. Put
\[
                      c_B=\sum_i S_i(B)g_i .
\]
Then $k_B-c_B\in H$. Each component of $c$ is of bounded
proper type in its own value group, using the lifted integer
expressions. In particular the lift need not be a homomorphism
on $G/H$. Apply (ii) and restrict all forms to $H$. Their scalar
coefficients on new generators are obtained by fixed evaluations
in the original group. The preceding conversion permits using
their natural denominators as well. This proves (iii).

For (iv) suppose there is a higher derivative which is nonzero
with some argument in $U$. Take the least such order $a+1$,
put that argument first and fix the other arguments except the
last so that the resulting character $\lambda$ is nonzero
at some $C$. The left side of \eqref{eq:compact:width-link}
vanishes identically. Thus $\lambda(k_B)$ has bounded proper
type away from $C$. At $s>1$ fill the missing sets as above.
At $s=1$ the character vanishes off finitely many vertices,
and hence everywhere almost surely on the invariant event of
this property. Indeed the marginal nonzero probability is the
same at every vertex there, whereas the proportion on long
lists tends to zero. All character choices can be handled on
invariant events of existence, since the list of characters
is finite and the bounds are uniform in the witnessing $C$.

By (iii) restrict to $\ker\lambda$ and continue there with the
intersection with $U$. The first derivative condition holds
on each new intersection because the derivatives are restrictions.
Each such step strictly decreases the group order. When no
higher derivative involving the current intersection is nonzero,
every $Q^j$ with $j\ge1$ vanishes when one argument is in the
intersection. Indeed descend in $j$ in
\eqref{eq:compact:whole-derivative}. All the terms from nonempty
families have already vanished by induction, leaving precisely
$Q^j$. The forms therefore descend to the quotient by this
intersection, using fixed lifts for evaluating the new scalar
coefficients. If the last subgroup is $H'$, its quotient by
$H'\cap U$ embeds in $G/U$. The costs throughout are uniform
because all lists and groups at each step have fixed bounds
and the number of steps is bounded. Finally take for $U$ the
annihilator of the first derivative span for the stated special
case, partitioning by this span. This proves the lemma.
\end{proof}

\begin{corollary}\label{compact:double-width}
Consider two formulas with the same group $G$ and first derivatives
$x,x'$. Suppose that the labels of their difference satisfy
$\lambda(k-k')$ of bounded proper type for every $\lambda\in L\le E$
and $(x-x')|_A=0$ for $A\le G$. With the law conventions of
\cref{lem:width}, the difference of the two primary phases has
width at most
\[
                       \frac{|G|^2}{|L|\,|A|}.
\]
This is strictly smaller than $|G|$ for $|L|>|A^\perp|$.
\end{corollary}

\begin{proof}
Use $G\times G$ for the difference with the two forms evaluated
on their respective projections, with opposite signs. First
restrict to
\[
                H=\{(g,g'):g-g'\in L^\perp\}.
\]
The tested characters of the product label are precisely
$(\lambda,-\lambda)$ for $\lambda\in L$, so this is (iii)
of \cref{lem:width}. The derivative vanishes on the diagonal
copy of $A$ contained in $H$. Apply (iv) and use
$|H|=|G|^2/|L|$.
\end{proof}

We record an extension needed when a group carries more coordinates
than those visible to the shifts. Write
$\pi:\widetilde G\twoheadrightarrow G$. In a formula on
$\widetilde G$ assume that the first derivative is $\pi^*x$,
$x\in E$ row by row. The characters read at the pins are then
evaluated on $\pi k$. If $x$ fails to generate $E$, the last
part of \cref{lem:width} gives width strictly smaller than $|G|$.
If $\lambda(\pi k)$ has bounded proper type for some nonzero
$\lambda\in E$, first restrict to $\ker(\lambda\pi)$ and then
apply the last part with $U=\ker\pi$. This gives width at most
$|G|/\operatorname{ord}(\lambda)$. In
\cref{compact:double-width} use
\[
 \widetilde H=\{(u,v):\pi(u)-\pi(v)\in L^\perp\},\qquad
 \widetilde U=\{(u,v):\pi(u)=\pi(v)\in A\}.
\]
The derivative difference vanishes on $\widetilde U$, and
$|\widetilde H|/|\widetilde U|=|G|^2/(|L||A|)$ as before.
The two presentations can even have different source groups
mapping onto $G$.

\begin{corollary}\label{compact:stationary-width}
Suppose a square-integrable coordinate on stationary charts has, at each
complete primary test, the hereditary span of
\eqref{eq:compact:width-form} subject to the additional
condition $x_R|_U=0$ for a fixed subgroup $U\le G$.
Then on the active system after symmetrizing singleton
restrictions the coordinate has width at most $|G|/|U|$.
This also applies to a finite union of such spans with
a common upper bound for these ratios.
\end{corollary}

\begin{proof}
The additional condition is preserved by transversal sums.
Randomly order a finite set of sites, using the stationary
law in that order and reading back the labels. This gives
exchangeable consistent charts by singleton consistency
with arbitrary common exterior. The span survives since
the dictionary uses symmetric formulas. In the exchangeable
active system the pure primary Gram of the unmarked
coordinate has this very dictionary almost surely by
\cref{lem:gram-domination}. Its logarithmic size is
$O(n^s)=o(n^d)$, also in the finite union case. For a
finite union, existence of a formula from one of the lists
on each patch gives one list and an infinite formula by
compactness. Split on invariant events of existence and
use \cref{lem:width}. Passing back by positivity of the
forced Gram gives the asserted deterministic spans. Transfer
to eligible tests on unrestricted charts uses
\cref{cor:mixed-type}.
\end{proof}

\section[Primary reduction]{Recovering a smaller component from the primary inputs}

Here is a converse that does not assume the first derivatives
can be read as spectral frequencies of an action. It permits
the larger group $\widetilde G$ in a presentation, as long as
the first derivative factors through
$\pi:\widetilde G\twoheadrightarrow G$. Work on the full
exchangeable active system, with any permanent marks. Suppose
$f$ is an unmarked vector in all finite $L^p$ and has the
bounded primary span with this derivative condition. Thus by
\cref{lem:gram-domination} its primary Gram is given by
a law of $\beta$ of total mass $\|f\|_2^2$, with the stated
presentation. Adjoin joint exchangeable witnesses
$(k,x)$ as in \cref{lem:width}, so the first derivative
is $\pi^*x$. One may use a finite list of presentations
with a common bound for $|G|$, splitting the law by
a choice of presentation on invariant events. We first
write the argument for a fixed group.

For a finite signed list $a$ of distinct $r$-rows, use
the comparison $M_a$ of \cref{lem:bias-cutoff} at fresh
$s$-sets $B$, changing all the bits at $R\cup B$ in the
list in the indicated directions. Thus $a_R\in\{-1,0,1\}$.
Every other entry is free. Write
\[
       x(a)=\sum_R a_R x_R,\qquad
       \alpha_a(B)=\sum_R a_R\beta_{R\cup B}.
\]
Use $M_0=1$. Adjoin the spectral values $m_a$ of all these
operators by \cref{lem:gram-domination}, using countably
many interval projections. In the joint law write
\[
 \begin{split}
 D_0&=\langle x_R:R\text{ an }r\text{-row}\rangle\ \le E,\\
 R_0&=\{b\in E: b(\pi k)\text{ has a proper formula of
                            some finite bounds}\},\\
 j&=|D_0/(D_0\cap R_0)|.
 \end{split}
\]
These are measurable and invariant, and $R_0$ is a subgroup.
Finite bounds allow all finite denominators. In the one-slot
case a proper formula is zero.

\begin{lemma}[Gap for primary links]\label{compact:primary-gap}
Almost surely, simultaneously for all $a$,
\begin{equation}\label{eq:compact:link-gate}
    m_a>0\ \Longleftrightarrow\ x(a)\in R_0,\qquad
    x(a)=0\ \Longrightarrow\ m_a\ge c_{|a|}>0,
\end{equation}
where $|a|$ counts its nonzero entries and the constants
depend only on their count and the presentation bounds.
Thus either there is a nonzero projection
$h$ of $f$ to a fixed positive spectral band of a single
$M_a$ with width strictly below $|G|$ off its marks,
or for every $a$ the spectrum on $f$ is supported on
$\{0\}\cup[c_{|a|},1]$. The vector $h$ in the first
alternative has all moments. In the second alternative
the positive spectral projection on any fixed list acts
on $f$ and on its commuting descendants with all moments
as the corresponding generated conditional expectation.
\end{lemma}

\begin{proof}
For fixed $a$ and any fixed proper formula bound on
$\alpha_a$, let $c>0$ be the lower bound for the nonnegative
finite rectangle tests following \cref{lem:rectangle-bias}.
The full-slot formulas suffice on each transversal. We
claim $m_a\ge c$ on that event. Indeed project to $m_a\le u$
for $u<c$. In the submeasure of the projected Gram take $t$
copies of the nonnegative test on disjoint fresh lists.
Their product is nonnegative on every array and at least
$c^t$ on the indicated formula event. Its integral tends
to the integral of $m_a^t$ on the submeasure as the pools
increase, by the product rule on disjoint placements and
\cref{lem:gram-domination,lem:rectangle-bias}. Thus the mass
of the event in this submeasure is at most
$(u/c)^t\|f\|_2^2$. Let $t$ tend to infinity and exhaust
$u<c$. Conversely on any positive lower band of $m_a$
the array $\alpha_a$ has a uniformly bounded proper
formula off the marked rows, by \cref{lem:gram-domination}.
All these assertions concern the same countable joint law.

Now \eqref{eq:compact:width-link} gives
$\alpha_a=x(a)(\pi k)+e_a$ off the marks. Its error
has a fixed proper bound depending on the list length.
Proper formulas on the remaining sites for $x(a)(\pi k)$
extend to the full array at a bounded cost as above
if $s>1$. At $s=1$, for every fixed $b$ the event that
$b(\pi k)$ vanishes outside a finite set implies its
identical vanishing almost surely by exchangeability.
This proves \eqref{eq:compact:link-gate}.

If the stated gap fails, take a nonzero band projection
with endpoints in gaps strictly between zero and the
relevant $c_{|a|}$. This is possible by countability
and closedness of the spectrum. Its image $h$ has all
moments by \cref{lem:bias-cutoff}. On this submeasure,
$x(a)$ is nonzero and $x(a)(\pi k)$ has a fixed proper
bound off the marks. There are only finitely many
possible values of $x(a)$, and the law is exchangeable
on the remaining sites. The restriction argument after
\cref{compact:double-width} gives the required smaller
width, with a uniform bound on the finite union. Positivity
of the forced Gram gives the span for $h$. In the gap
case each positive spectral projection acts on $f$ as
a cutoff in a gap below $c_{|a|}$. This remains true on
the commuting descendants. The remainder after this
cutoff has all moments and zero low spectral projection.
Apply \cref{lem:bypass} to it, also for simultaneous
projections. This gives the conditional expectation assertion.
\end{proof}

For a finite set of sites $W$ let $\mathcal A_W$ consist
of all subsets of its $r$-rows. For $h_0\ge1$ consider the
spectral event
\begin{equation}\label{eq:compact:class-test}
 \mathcal E(W,h_0)=
 \bigcup_{\ell:\mathcal A_W\to[h_0]}
     \ \bigcap_{\ell(A)=\ell(B)}
                       \{m_{\1_A-\1_B}>0\}.
\end{equation}
The projections defining the event commute. We record two
consequences in a form that also applies to finite patches
with a prescribed active background. The label $h_0$ here
is an integer bound on the number of classes.

\begin{lemma}\label{compact:class-test}
On exhaustion of the sites, the decreasing events
\eqref{eq:compact:class-test} have intersection $\{j\le h_0\}$
up to null sets. This event implies existence of a primary
presentation of width at most $h_0$ with some finite bounds.
Conversely existence of any such presentation implies
$j\le h_0$ almost surely.

Suppose the following stronger assertion holds with full mass
for every $W$. There is a coloring in
\eqref{eq:compact:class-test} such that the required values
$m_{\1_A-\1_B}$ are at least $\delta_{|W|}>0$, where
the threshold may depend arbitrarily on $|W|$. Then
the primary width is at most $h_0$ with \emph{fixed} bounds.
For this last assertion one need only check the hypothesis
for $|W|\le r|E|^2$.
\end{lemma}

\begin{proof}
Every value occurring as $x_R$ occurs on infinitely many
rows. For each particular row take an infinite sequence of
disjoint replicas including it, and use exchangeability of
the label indicators. Thus any element of $D_0$ can be
written as the sum on a subset of distinct rows. By deleting
zero-sum sublists it needs at most $|E|$ rows. By
\eqref{eq:compact:link-gate} the classes seen in the union
are just the subset sums modulo $R_0$. This proves the
first assertion. To get a formula reduce by
$\pi^*(D_0\cap R_0)$ using \cref{lem:width}(iii),
then use (iv) for the restricted derivatives. Their span
has order $j$. One can split on countably many invariant
events to fix the proper bounds for each element used.

For the converse adjoin a second presentation with first
derivatives $y_R$ in a group of order at most $h_0$.
The two presentations can be kept jointly exchangeable
on any invariant event of existence with fixed bounds.
Every relation among the $y_R$ must hold among the
$x_R$ modulo $R_0$. Indeed add the two link expansions
of the common $\beta$ with the same integer coefficients
in that relation and equate the results. This gives a
finite proper formula for the corresponding sum of the
$x_R$ applied to $\pi k$, first away from the indicated
rows. Use the extension argument in the preceding proof.
Hence the subgroup generated by the $y_R$ surjects onto
the group of order $j$.

For the uniform assertion take one representative subset
of at most $|E|$ rows for every element of $D_0$, all in
a set of at most $r|E|^2$ sites. For a witnessing coloring on
this set, the differences of values having the same color
generate a subgroup of $D_0$ of index at most $h_0$. By
the positive thresholds, the inverse bound and the link
formula, their readings on $\pi k$ have a common proper
bound. This remains true on the generated subgroup by
finiteness. The subgroup can be chosen on invariant events
by taking the first possible subgroup with these bounds and
index, the list of groups being finite. Applying the same
reduction as above proves the uniform conclusion.
\end{proof}

\begin{theorem}[Primary reduction]\label{compact:primary-reduction}
Suppose the primary Gram of $f$ gives positive mass to
presentations of width strictly less than $|G|$, allowing
arbitrary finite bounds. Equivalently, for some $h_0<|G|$
the squared norms of the projections in
\eqref{eq:compact:class-test} are bounded below by a fixed
positive constant on every finite patch. Then there is
an all-moment vector $h$ with finitely many marks, of
strictly smaller width with fixed bounds off the marks,
satisfying
\[
                     \langle h,f\rangle=\|h\|_2^2>0 .
\]
It uses only the primary comparisons. It may be taken
in the trajectory of $f$ and the raw entries used for
the comparisons.

More generally take a finite union of the primary
dictionaries above with possibly different groups
$\widetilde G\twoheadrightarrow G$ and $|G|\le w$
for a fixed integer $w\ge2$. Lower grades can be included
by taking the trivial group at grade $s$. The same
conclusion holds with $w$ replacing $|G|$ throughout.
If there is no mass of width below $w$, almost surely
every presentation in the union has $|G|=j=w$,
$D_0=E$ and $R_0=0$.
\end{theorem}

\begin{proof}
The equivalence follows from \cref{compact:class-test}.
We may assume the gap alternative in
\cref{compact:primary-gap}. Write $P_a$ for the positive
spectral projection of $M_a$. Let $W_n$ be an increasing
exhaustion by finite patches. Average $P_{\1_A}$ over a
uniform subset $A$ of the rows of $W_n$, including the
empty subset. On the joint law the resulting operator
$T_n$ has multiplier
\[
        t_n=\Prob_A\left\{\sum_{R\in A}x_R\in R_0\right\}.
\]
It tends almost surely to $1/j$. Indeed every nontrivial
character of the quotient of order $j$ is nontrivial on
some infinitely repeated label. At each such occurrence
the random choice contributes a Fourier factor of modulus
at most a fixed $\rho<1$, by the two equiprobable choices.
Use finite Fourier inversion. This reasoning also applies
along any sequence of disjoint patches of increasing size
in probability, since the marginal laws at each size are
unchanged, including $j$.

Take a real polynomial $P$ with $P(1/|G|)=0$ and
$P(1/l)=1$ for $1\le l<|G|$. By the commuting projections
the vectors $P(T_n)f$ converge in $L^2$ to a projection
$h$ of $f$, with bit $\1_{\{j<|G|\}}$ on the joint law.
Indeed squared distances and norms are the integrals of
the corresponding squared differences and squares of the
multipliers. All finite moments of these vectors are
bounded uniformly in $n$. Each finite product of the
projections on $f$ acts as the product of genuine
conditional expectations by the gap lemma, hence contracts
each $L^p$ norm. The coefficients needed after averaging
are bounded in total absolute value by the fixed polynomial
coefficient sum. Passing to an almost surely convergent
subsequence gives all moments for $h$. It is unmarked by
the permutation invariance of the limiting bit, and its
Gram is the indicated restricted Gram by
\cref{lem:gram-domination}. Equivalently compute the
Gram of the polynomials first and pass to the limit at
each fixed finite forcing.

The bit has positive mass. By the gap on $f$, the uniform
assertion in \cref{compact:class-test} applies on this bit
with $h_0=|G|-1$. At each bounded patch size there is a
common gap for the finite lengths in that test. The Gram
therefore gives a fixed smaller span for $h$. All the
operators used restrict to the trajectory by the stable
comparison calculus.

For the union use the span over the full list on every
finite test. The logarithm of its dictionary size is still
$O(n^s)$, so the Gram law has an infinite presentation
from the list as in \cref{compact:stationary-width}.
The comparisons are independent of the choice of
presentation. On their joint law take the minimum of
the positive bounds $c_{|a|}$ across the finite list.
A failing gap gives a single band, on which the restriction
proof gives width at most $w-1$ with common bounds by
taking the finite union of the reduced dictionaries.
In the gap case use $P(1/w)=0$, $P(1/l)=1$ for
$1\le l<w$. The multiplier limit is again $1/j$,
since the finite-patch class tests determine $j$
regardless of the witnesses. The uniform class argument
uses at most $rw^2$ sites, and gives the same fixed
smaller bound on $\{j<w\}$. Finally $j=w$ forces
$|G|=w$ and the asserted subgroup equalities. These
hold for every presentation almost surely. Indeed any
choice with a proper derivative span or a nonzero
proper reading can be adjoined exchangeably on the
event of existence, by fixing the subgroup or character
and any finite proper bound first. There are only
countably many such choices. This proves the theorem.
\end{proof}

\subsection{The version with prescribed patches}
\label{compact:prescribed-primary}

Here are sufficient hypotheses for the same argument when
the comparisons within an active patch are made after a
common prescription. Use the normalized unmarked space and
the marked spaces on finite eligible patches as follows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The prescribed primary Gram is represented by the
exchangeable law above. On a fixed patch the comparisons
$M_a$ are commuting positive contractions, with the same
bias, cutoff and generated-projection rules, and the same
Gram domination on bands for the remaining fresh sites.
The unmarked vector is embedded in this space by the
isometry of restriction to the prescription. Norms and
inner products there use the conditional probability.
The laws with finitely many such comparisons, their
spectral projections and the primary Gram are consistent
on enlarging the list of marks, including equivariance
under permutations. Equivalently one may use their
joint spectral law on the indicated marked tests. In
particular the disjoint rectangle computation in
\cref{compact:primary-gap} is available at every fixed
list. A marked band on the prescribed space can be
retained as a marked observation with this contact
prescription.
\item Write $i_W$ for the isometry on a patch $W$.
Both $i_W$ and $i_W^*$ act contractively on each $L^p$
between the indicated spaces. In unmarked products of
compressed bands $i_W^*P i_W$, with $P$ any fixed band
projection, mixed inner products including any extra
primary Gram test are computed on disjoint copies of the
marked patches off the primary test. They are given by
the integral of the corresponding product of spectral
bits times the primary monomial of that test. In this
assertion the bands can be taken with endpoints in
gaps. The same rule holds when the last factor in the
inner product is taken in a new marked space, embedding
the preceding vectors by its isometry.
\end{enumerate}
These are the prescribed comparison rules used in applying
\cref{compact:primary-reduction}. They do not require
that forcings from distinct lower backgrounds on one
site act as translations of one another.

Indeed the gap proof and the class test on finite lists
are unchanged. In the exceptional band case the norm and
pairing with $f$ use the marked space in (a). Otherwise
replace $T_n$ by
\[
         i_{W_n}^*\left(\E_{A\in\mathcal A_{W_n}}
                     \1_{[u_n,1]}(M_{\1_A})\right)i_{W_n},
\]
where $u_n$ is in a spectral gap below the lower bounds
for every length occurring here. Every factor of a
compressed product applied to $f$ still acts by the
corresponding conditional projection between the two
contractions. To check this successively, embed the
previous product in the next marked space. Its spectral
mass on $0<m_a<u_n$ is zero by (b), since the initial
joint law has no such mass. Use intervals with endpoints
in gaps and then exhaustion. The previous vector has
all moments by induction, so the generated projection
rule gives the assertion.

By (b) the inner products for $P(T_n)f$ and $P(T_{n'})f$
are now obtained by integrating the corresponding
products of $t_n,t_{n'}$ on separate disjoint patches
for all the factors. Each factor tends in probability
to the same $1/j$, by exchangeability including this
invariant variable. They are bounded by one. Thus the
mixed inner products tend to the mass of $\{j<|G|\}$,
including when $n=n'$, and the vectors are Cauchy.
Pairing with $f$ gives the same limit. The same computation
with an extra primary test gives the restricted Gram.
The polynomial bound on all moments is unchanged.
This proves the prescribed version of the theorem.

% --- core-model ---
\chapter[Active and unrestricted sites]{Keeping the unrestricted chart while testing a single background}
\label{core:model}

Here we explain how to use the upper comparison arguments when the
lower letters can take many values.  An upper comparison is available
on a particular lower background.  In the conclusion, a distribution
has to be preserved at every setting of an unrestricted chart.  In
particular, a joint realization at all settings is needed when taking
a relatively independent square.

\section{The physical system}

Suppose that we have singleton-consistent exchangeable laws of
charts, with compact response $X$, common law $\mu$, and closed
hereditary constraints.  Real or complex unbounded coordinates will
always have the indicated moment assumptions.  We retain all entries
of the finite tables.  A distinguished leaf specifies fixed letters
on the proper faces, called the complete lower background.  There is
a distinguished pair of letters at size $d$, written as bits.  One of
them is the ancestor of the distinguished leaf.  A test on $S$ uses
the complete lower background on all nonempty proper levels in $S$
and the two bits on $\binom Sd$.  Entries outside $S$, including all
entries crossing to $S$, can be set arbitrarily in common.  A test
can include additional controls.  In particular a dummy alphabet at
level $j$ has corresponding copies at levels $1,\ldots,j-1$ and is
dropped at level $j+1$.  It is separate from the lower prescription.
When dealing with a dummy level we will specify any offsets permitted
in its use.

We give the probability construction in some detail.  Use countably
many sites and independent input letters, with a prescribed law at
each cell, possibly a point mass.  For a finite set $D$ keep the
whole table on $D$, independent of the raw inputs.  Its projection to
$D'\subset D$ uses the raw inputs on the complement of the internal
cells of $D'$.  Singleton consistency with arbitrary common exterior
makes this a consistent distribution, also jointly with the raw
inputs.  Take its countable projective limit.  This is the law of
a response evaluated at the current setting and at all finite
modifications of it.  The action of changing a raw input is literal
reevaluation.  Equivalently on a table containing the input one
keeps that whole table and changes the raw value.  Lower projections
then use the changed value.  Uniform finite raw entries admit the
usual regular actions.  All the forcings of positive probability are
bounded pullbacks on $L^p$ for $1\le p<\infty$.  Each is a sum of
input permutations multiplied by input indicators.  Site permutations
preserving the input design preserve the whole law.  Finite records
generate, so the marked-space density required in
\cref{comparison:algebra} holds.

Use two disjoint countably infinite sets of sites $O,V$, and a finite set of
permanent marks.  We refer to $O$ as active and $V$ as unrestricted.
In computations an infinite set may be split into several infinite
sets.  On proper levels use the complete lower background on $O$
and at its contacts with $V$.  At the upper level use independent fair
bits at cells touching $O$.  Inside $V$ use independent uniform full
alphabets at all levels.  Thus the two upper letters have the fair
law upon restriction to the pair.  Use the complete lower background
at contacts to the permanent pins and independent fair upper bits
there as well.  Whenever an extra finite assignment is required at
permanent marks we retain the corresponding table.  Additional fresh
reserves can be taken from $O$.  An extra set with arbitrary inputs
on all its contacts can also be adjoined by the projective construction.
It need not be used for the comparisons.

All earlier dummy alphabets, with their allowed offsets,
can use full independent raw inputs.  They are held fixed in a
primary comparison.  They may also be subjected to translations
at the individual cells, using their own group structures.
The additional group action constructed in \cref{core:link}
will be different.  It will act on certain auxiliary observations
on active sites, leaving the raw inputs fixed.  All statements
in this chapter involving such an action are conditional on
the restriction and equivariance properties proved there.  The
version with just the raw inputs is used in its construction.

A variant uses further active sites, in disjoint finite blocks, with
infinitely many blocks of each size in a specified countable list.
Write $O^+$ for all the active sites, including $O$, and keep the
permanent pins separate.  The prescriptions at the extra sites are
the same as at $O$, including at all their contacts.  The site
symmetries required after equipping them with extra observations
are permutations of the blocks of each size, permutations within
individual blocks, and the separate permutations of $O,V$.
In a finite list of marks involving a block we can mark the whole
block.  Unmarkedness always refers to the indicated symmetries
off the marks.  Comparisons place fresh sites in $O$, including
when the compared entries are contacts to the other active sites.

The following facts also apply to responses at permanent translates
and to finite linear combinations of such responses.  We spell out
the convention for marks in the statements.

\begin{lemma}[Restriction to an active trajectory]\label{lem:mixed}
Let $w$ be a fixed setting on finitely many unrestricted sites.
On $O^+$ retain the response at $w$, all its finite shifts, binary
comparisons and other indicated active settings, and the corresponding
raw inputs.  The resulting process has the intrinsic active law.
A finite patch $P$ of additional unrestricted sites can be included
in the active sites when prescribed internally to the complete lower
background and the binary upper alphabet.  For a list of marked
settings make this prescription also at the contacts to the retained
marks that are used as active contacts.  The same assertion holds for
the joint list, with those marks kept as marks.  Unused common
exterior entries can be arbitrary.

Consequently on retaining a trajectory stable under the indicated
operations one can compute the comparisons, their spectral
projections, and their generated low fields intrinsically.
This applies also to the corresponding restrictions of relative
powers over these fields.
\end{lemma}

\begin{proof}
For finitely many observations enclose every operation in one
finite table.  Keep all the vertices of the observations and the
necessary marks.  Any omitted vertices and their incident entries
are common exterior, which can be conditioned on and erased.
On the kept entries the laws and all modifications are the same
after the proposed identification.  The conditional binary entries
are independent fair inputs.  This proves the assertion by finite
distributions.  If a mark has several settings it must be retained
throughout the identification.  In the first assertion the single
setting can itself be erased when all operations are off its sites.
Earlier dummies are just components of this table.  For new
observations satisfying the stated identification of finite
records the argument uses that identification instead.
The second assertion follows by the compressions on the factor,
the generated-field result \cref{lem:bypass}, and the conditional
product formula of \cref{lem:stable-powers}.  For an increasing
zero convention first use a fixed finite background and then the
increasing projections.  Invariant projections of a group acting on
the factor restrict by group averaging.
\end{proof}

We use a few details about transporting functions, as opposed to
their finite observations.  A trajectory in the lemma may be
restricted to a countable determining family.  A measurable
function on it is evaluated using this same realization of the
family.  In particular an identity in $L^2$ on the intrinsic
trajectory holds on the transferred one.  If an observable on
the active trajectory is unmarked off $D$, it has approximations
by functions of finite lists of observations using $D$ and
additional sites avoiding any prescribed finite set off $D$.
Move the additional sites in a finite approximation.  A design-preserving permutation
of an infinite set of unused positions also preserves the observable,
by approximation and finite permutations.  In transferring it at
an extra eligible patch $P$, the approximation can therefore use
no position of $P$.  The two interpretations of the observable,
before and after adjoining $P$, agree.  Indeed in an active copy
the approximations avoiding $P$ have exactly their old mutual
distances and converge to the same variable.  The identification
of the enlarged finite records then proves the assertion.  The
same argument works for an energy, a conditional mean, or another
measurable function obtained intrinsically on a stable trajectory.

\begin{corollary}\label{cor:mixed-type}
Suppose a marked variable on the active trajectory has an upper
linear type on the remaining sites.  Its version on the mixed
system has that type on unrestricted charts off the marks, in
all the eligible tests.  One may first transport some of its marks
to a specified active patch of $V$, imposing there the needed
finite prescriptions.  In this case use the corresponding active
prescriptions at contacts to these marks for the tests.  For a
finite list the contact prescriptions must agree.
\end{corollary}

\begin{proof}
Test on finitely many new sites $P\subset V$.  Prescribe the
complete lower background internally and the binary upper
alphabet there.  By \cref{lem:mixed} and the approximation just
given, every finite linear identity holds, including any
simultaneous identities for finite shifts and the available pin
switches.  The fixed forcings are bounded, so that the
approximations suffice in $L^2$.  This proves the assertion with
all other entries at their raw settings.  Every additional
prescription of positive probability in these entries is allowed
by nonsingularity.  For a transported mark we make the
specified prescriptions at the contacts first.  This gives the
same argument with that mark included in the active system.
For an old chart we may prescribe these contacts once, on the
whole chart, before testing any of its subpatches.
\end{proof}

Here and below rows in a fixed list used jointly as one pin switch
may be prescribed at their two endpoints at each fresh cell.
Both prescriptions have positive probability.  This gives the
corresponding binary table.  Where one uses a free comparison the
other bits are kept at their current common values.  There is no
requirement that the two selected endpoints exhaust the original
column alphabet.

\section{Lower witnesses and conditional sampling}

Call a collection of marked coordinates lower on $V$ if each of
its finite lists admits the conditions of \cref{lem:alignment}
on the remaining unrestricted charts. Thus we require finite
moments of all orders on the scalar generators, and any earlier
equalities needed for the constancy of those generators. The
conditions used in the application will be the $R$ equalities
and smaller primary types as defined in \cref{core:entrance}.
One can impose common contact
prescriptions to a fixed set of marks as in \cref{cor:mixed-type}.
They are part of the choice of chart and have to work
simultaneously for the finite list.  The ordinary active witnesses,
also those with finitely many transported active marks, have this
property with the complete lower and binary upper background at
the contacts to the transported sites.  When a finite pattern of
upper contacts is specifically required we describe it separately.

\begin{lemma}\label{lem:mixed-lower}
Take a field generated by such lower witnesses, raw tests on
finite lists, any independent offset records on the blocks,
and their finite translates by raw operations and
the indicated shifts.  Use all placements in the respective
colors.  Suppose the contacts to transported sites in finite
lists can be kept at a common eligible prescription.  For
conditioning using this field the following rules apply.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Its projection commutes with finite shifts and changes and
with forcings of raw entries, including their adjoints.
\item At any finite list of fixed marks a measurable profile in
this field can be aligned on arbitrarily large old charts, with
its one-word law and all accompanying one-word laws.  This
assertion assumes the lower induction for the witnesses.
For support statements an arbitrarily small open neighborhood of
a point in the support of the profile is attained simultaneously
on some actual restriction, with positive probability.
\item If the law of an accompanying response $X$ is extreme for
its hereditary constraints, then its conditional law given any
such unmarked profile is $\mu$ almost surely.  If arbitrary
additional finite marks are allowed in applying the preceding
assertions, the same conclusion holds for the whole field.
\end{enumerate}
\end{lemma}

\begin{proof}
The field is stable and contains the raw variables.  This gives
(i) by the indicator formulas.  A translate has the same type
off the sites of the translating operations.  One can include
the original response at any fixed translate which is legal
on the remaining chart.  Approximate the desired profile in
probability by functions of finite lists of generators.  In doing
so avoid all their marks in choosing the old sites.  A block
offset off $V$ is constant on such a chart.  We require only
the finitely many indicated records at a time.  For every
new word, the approximation has its original law of errors.
Indeed finite shift translations preserve probability, and
a tuple of marked variables has its original law on imposing
any finite pattern of raw entries each using at least one fresh
site.  Average the indicator over disjoint placements of these
sites as in \cref{comparison:algebra}.  This also applies to
contacts with the fixed marks.  When using this argument for
a particular profile take it unmarked off its indicated marks.
For a general measurable test of the field one can instead
use the finite approximations themselves throughout.

Record all the coordinates, their approximants and the other
responses.  Take limits for increasing finite lists.  The
one-word laws make the data tight, using compactifications
and countably many coordinates.  For each dimension keep the
closure of the union of supports of actual restricted charts,
including their further parameter restrictions, with all
allowed offsets.  These are
closed hereditary constraints.  The finite types pass to these
constraints at finite values.  Apply \cref{lem:alignment}.  The
approximations still have their given one-word errors, so the
profile is common across any fixed chart in the aligned law.
Every open neighborhood as in (ii) therefore meets an actual
support, which proves the assertion about positive probability.
For (iii), condition the aligned law on the common profile.
Almost every conditional one-word law of $X$ is attainable, by
the finite-chart definition and the countable intersection over
dimensions.  Its barycenter is $\mu$.  Extremality makes it
$\mu$ almost surely.  This proves the last assertion by testing
finite lists and using approximation.
\end{proof}

An important use of the lemma is with a whole output chart
sampled by a probability-preserving kernel $K$.  One extra state
is sampled for the whole chart.  If $K$ intertwines the fixed
settings in the sense of conditional means, one can record
$K\psi(X)$ for a determining list of tests and their integrable
tails.  One may also first project these means to a stable lower
field.  In either case the means at every word are the evaluations
of the same profile.  The support conclusion keeps joint
constraints on the output.  The conditional distribution of
the response at one word need not specify the conditional joint
distribution on the chart.

\section{A convention for transported marks}

We clarify a technical point in using the stable closure in
\cref{lem:mixed-lower}.  Fix finitely many distinct sites of $V$
as marked copies of active sites.  The restriction to their
complete internal background and binary alphabet is a raw
event.  A witness obtained on this event can be defined to be
zero off it, keeping all the internal entries as marks.  In
the trajectory formulas for the witness, all contacts of these
sites to fresh $O$ are already of the active kind.  At contacts
with later chart sites of $V$, prescribe the complete lower
background and binary upper alphabet, leaving the bits free.
This last restriction costs no change of a marked one-word law.
The rule works for the union of finitely many lists, by using
it at every contact of a fresh site to the union.  Indeed for a
witness needing just one list, the argument for
\cref{cor:mixed-type} first uses its own contacts.  The other
contact prescriptions are then further finite restrictions.
Any fixed translation or raw permutation in a generator acts on
only finitely many entries, disjoint from the contacts to the
later chart.  We may thus include all translates, also after a
change of an internal marked prescription.  They give the same
lower identities by nonsingularity on the unaltered contacts.
An offset of a dummy on the new chart is a common shift in a
primary test and respects the same identities.  This explains
the stable closure used here even for transported witnesses
with different initial internal settings.

\section{Comparisons at a prescribed background}

Here we establish the prescribed comparison rules used
in \cref{compact:prescribed-primary}.  Work with an infinite
pool $V$ of unrestricted sites and the symmetry and raw
changes of \cref{core:model}, on one copy or a relative
square with common raw entries.  At a finite set $D\subset V$
let $E(D)$ be the event of complete lower background
and the binary upper alphabet there.  We use the
normalized conditional measure.  This notation for
an event will only be used with an argument.  Earlier
auxiliary alphabets can be kept at their full law.
When specific additional contacts to permanent marks
are needed the prescription extends in the same
product fashion.  Every newly prescribed entry in
passing from $D$ to $D'$ uses a site of $D'\setminus D$.
On the remaining prescribed upper bits the conditional
law is the fair product law.

Let $\mathcal H_D$ consist of the square integrable
functions on this conditional space which are unmarked
on $V\setminus D$.  Here and in this construction one
can forget the symmetries of all the other colors.
Restriction to $E(D')$ for $D'\supset D$ gives isometries
$i_{D,D'}:\mathcal H_D\to\mathcal H_{D'}$ in every
finite $L^q$, by disjoint averaging on the new sites.
Write $i_D=i_{\varnothing,D}$.  Their adjoints are
contractions on all these $L^q$ as well, since the
isometries are positive, preserve constants and
integrals, and carry products to products.  In
particular the adjoint is a conditional mean onto
the image followed by the inverse identification.

\begin{lemma}\label{lem:prescribed-comparisons}
Take $1\le s\le d$ and $r=d-s$. At fixed $D$, use
comparisons on fresh $s$-sets in $V\setminus D$ of the
link columns of $r$-rows in $D$, of permanent pin columns,
or of the two together. A link column at a fresh $s$-set
$B$ consists of the bits at $R\cup B$ for the indicated
$r$-rows $R$. A permanent pin column uses fixed rows off
$V$ in the same way. In particular $r=0$, $D=\varnothing$
and the single empty row give the comparison of the two
letters at the top level.
On every fresh set of sites $T$ make the common
prescription $E(D\cup T)$ in these tests.  The positive
bias operators, their all-moment bands and generated
projections satisfy \cref{lem:bias-cutoff,lem:bypass}
on the conditional space.  In particular on
$\mathcal H_D$ their span conclusions use all such
prescribed patches.  The ordinary primary Gram and
the marked comparisons for a vector in
$\mathcal H_\varnothing$ of fixed bounded primary type
at these prescriptions satisfy conditions \textup{(a)}
and \textup{(b)} of \cref{compact:prescribed-primary}.
Any fixed earlier equalities on arbitrary backgrounds
pass to the resulting vectors on the remaining chart.
\end{lemma}

\begin{proof}
At $D$ use the actual raw operators on the conditional
space.  On the new entries of a patch force the two
assignments as in \cref{comparison:compression}, with
the prescribed entries common, averaging unspecified
common contents in the indicated conditional law.
Equivalently insert the indicator of the new prescription
divided by its conditional probability and use the two
endpoint operations within this event.  The pairings are
exactly the conditional pairings.  For fixed patch size
the finite operators and adjoints are bounded.  Average
over disjoint placements of the fresh sites.  The proof of
\cref{comparison:compression} gives the strong limits,
the Markov contractions and commutation with fixed
changes, indicators and shifts, since every newly prescribed
entry uses at least one fresh site.  Products of limits
use disjoint placements, with each prescription initially
on its own patch.

We justify the erasure of the common entries needed to
put the prescription on the union.  For pairings of
vectors unmarked off $D$ a common entry whose fresh
support is contained in no changed support may be averaged
out, removing the largest such supports first.  To see
this, group all the components with a given fresh support
into one alphabet, including their contacts to fixed marks.
Use the full Gram on these raw alphabets before any fresh
prescription, keeping $E(D)$ in force.
Use the product matrix representation with all support
sizes from the measurement part of
\cref{lem:canonical-gram}, before its constant-word
argument.  The alphabets may vary with support size.  It applies to every scalar
unmarked vector, since the diagonal is its norm squared
and the Grams restrict with consistency on unused sites.
At any one support use a single alphabet of all components
there.  The matrices $Z_I$ are normalized so that the
mean product of any list of diagonal entries at distinct
supports is one for a unit vector.  This is the unit Gram
diagonal and averaging the unused letters.  Thus products
of centered diagonal entries at distinct supports have
zero mean.  In a pairing of $Z_I(c,c)-1$ with factors
at other supports not containing $I$, vary the sites of
$I$ in disjoint pools.  Every other factor misses a site.
The box Cauchy--Schwarz argument of
\cref{comparison:local-matrices} bounds the pairing to
power $2^{|I|}$ by a constant times the centered diagonal
box average.  That average tends to zero by the preceding
observation on distinct corners.  This proves erasure,
and polarization gives the operator assertion.  It
includes supports crossing two disjoint comparison
patches.  For a prescription only on a component of an
unchanged entry use the result and average over the other
components.

In particular all crossings between different fresh
placements can now be prescribed, since no changed
entry uses two such placements.  This holds for products
against arbitrary finitely marked tests by taking the
additional marks fixed and the fresh sites off them.
At a joint spectral point we have consistent local
Gram matrices on the column alphabet with diagonal one.
Indeed use positivity of squared norms at each prescribed
patch, erasure of unused columns and the product rule
for disjoint patches.  For erasure of a column with no
changed entry, all larger common supports containing it
can be removed first, since all changed columns have
the same fresh support size.  Thus the local matrix
argument in \cref{comparison:local-matrices} gives the
same representations and dissociation as before.  The
proofs of \cref{lem:bias-cutoff,lem:bypass} apply.  In
their product arguments all participating tests use the
common prescription on the union of the fresh sites.
Thus at fixed $D$ the local arguments with the pin
comparisons in \cref{lem:star} apply. The same observation
will be used for the local part of \cref{compact:strict-gated}.

We verify consistency with enlargement of the marks.
A comparison using rows of $D$ intertwines $i_{D,D'}$
with its version on $D'$ for the same rows.  First take
a finite-pattern compression and an input unmarked off
$D$.  Compute the squared norm of the difference on
$E(D')$ by disjoint placements of the two fresh sets
in the squared norm, off $D'$.  Diagonal placements in
the approximating averages have vanishing proportion
at fixed pattern size.  Every extra prescription involving
a site of $D'\setminus D$ in one version can be erased
in this computation.  Indeed these sites are fresh
relative to the input, and no changed support contains
one of them.  After erasure the two squared terms and
their mixed term agree.  This proves the intertwining,
also for adjoints, and it passes to the strong limits
and spectral projections.

For an unmarked vector $v$ of bounded primary type take
the prescribed primary Gram on all finite sites.  Its
diagonal is constant and its finite matrices are consistent
by the same disjoint averaging, with the primary bits
varied and all other settings common.  Hence it has
the phase representation of \cref{lem:gram-domination}.
For a commuting projection $Q$ of the marked comparisons
at $D$ use $Q i_Dv$.  On every $D\cup T$ the Gram of
this vector is dominated by the original Gram, since
$Q$ commutes with all the fixed forcings of primary bits,
including those internal to $D$, and with the indicators
of the extra prescriptions.  In taking the Gram on $D\cup T$
one uses all the primary bits there.  The matrices for
$Q i_D v$ are consistent under partial trace on dropping
new sites, by averaging on those sites off $D$.
The strictly positive measurement argument of
\cref{lem:gram-domination} supplies the submeasure on
the original phases.  The argument uses recovery on
the original exchangeable law and hence also works
with the marked sites present.  By intertwining, these
submeasures agree for every larger set of marks.
Use a common such set for each finite list of bands.
This gives the countable joint law of phases and spectral
bits, including the disjoint rectangle tests in
\cref{compact:primary-gap}.  A vector obtained by a
marked band is retained on $E(D)$, with the indicated
contact prescriptions on the later sites.

Finally consider a product of compressed bands
$i_D^*Q i_D$ on the unmarked space.  A band with endpoints
in gaps is a strong limit of uniformly bounded polynomials
in the bias operators.  In its pairings we can first
use polynomials and then the defining finite-pattern
comparisons.  For each finite term, the compression is
exactly the fresh placement operator of the whole pattern,
now including $D$ as fresh sites with their common
prescription.  In fact the outer compression asks for
the inner product of the two restricted unmarked
vectors in the conditional law, precisely the normalized
pattern pairing.  The product rule places such patterns
on disjoint copies, also off any extra primary Gram
test.  Prescribe all crossings by erasure.  Equivalently
on a marked last space one makes these placements off
the last marks before taking the pairing.  To check
this latter assertion, average the whole patterns in
the unmarked space and restrict to the last fixed
event, a bounded operation.  Expand the last marked
comparison as well, on disjoint fresh sites, and apply
erasure to the resulting pairing of the original vectors.
This uses that every changed support is inside a single
pattern.  Consequently the full pairing is exactly the
one on the prescribed union of the marks with all the
marked comparisons, and the extra primary test if
present.  Taking the limits in the fixed finite number
of factors gives the required integral of the product
of spectral bits times the primary monomial.  One can
take the limits successively, keeping all the other
finite operations bounded at each step.  This is
condition \textup{(b)} there.

For previous equalities, in evaluating the fresh averages
for any fixed marked or unmarked comparison avoid the
finite switch being tested, and apply the switch to the
original input at each of the common further settings.
An internal mark is kept off the later chart.  The
identity passes to the limit by boundedness of each
fixed raw forcing.  The argument works for reversed
comparisons as well and hence for the stated bands and
their finite products and limits.
\end{proof}

% --- core-entrance ---
\chapter[From a bad pair to a primary dictionary]{Extracting a bounded primary dictionary from a pair}
\label{core:entrance}

We return to \cref{prop:pair}.  We shall use a binary
comparison only at the last level.  A fixed violation of
the proposition will supply a nonconstant scalar response
with a bounded primary dictionary on one specified lower
background.  We first state precisely the induction for
these dictionaries.

\section{Primary tests and their complexity}

Keep $L,R$ and the hypotheses of \cref{prop:pair}.  Fix a
leaf $\beta$ and a letter $a\notin R_\beta$.  Put
$b=P_d(\beta)$.  The primary test on a finite set $D$
of sites is the following table of responses.
Use the original entries $P_j(\beta)$ at all cells
inside $D$ of sizes $1\le j<d$.  Let the $d$-cells
inside $D$ vary independently in $\{a,b\}$, coded as
$0,1$ respectively.  All other entries, including the
auxiliaries, have arbitrary common settings.
We call these the complete tests or the tests on the
complete lower background.  In particular no prescription
of an earlier auxiliary alphabet is being built into
the definition of an eligible primary cell.  Below, a
coefficient array denoted by $\beta_D$ in a dictionary
will be distinguished from the leaf by its indices.

The zero type for a scalar coordinate means it is constant
in the primary bits on every such test.  A positive grade
$s<d$ and width bound $w\ge2$ mean that on each test its
vector of values lies in the linear span for a bounded
dictionary of \eqref{eq:compact:width-form}, or a fixed
finite union of these dictionaries, with group orders at
most $w$.  All formula bounds for a coordinate are fixed
independently of the size and settings of the chart.
This includes the zero coefficient array.  A trivial
largest group can be handled at a strictly lower grade,
and at $s=1$ gives the zero type.  A formula of smaller
grade can also be included at grade $s$ with trivial
group by taking the term with no $s$-factors.

These conditions are hereditary under allowed maps.
Indeed on the union of the physical blocks for the
test the lower original settings are the required
ones.  The physical $d$-sets that use fewer than $d$
logical sites have common letter $b$.  The others
vary by transversals, and the coefficients add there
as proved after \eqref{eq:compact:width-form}.  Fixed
bits contribute just a common phase to each spanning
vector.  Auxiliary offsets do not depend on the
primary bits.  These observations apply to all further
restrictions, including after a permutation.  The
conditions are closed at finite values.

Order the complexity pairs $(s,w)$ lexicographically,
preceded by the zero type.  At each step we shall prove
the following assertion, for all auxiliary alphabets
and all the indicated dictionary bounds.
\begin{quote}
\textit{Constancy assertion.}
Suppose $X$ is a compact response with closed hereditary
constraints. Suppose a scalar coordinate $Y$ of $X$ is
required both to satisfy the $R$ equalities and to have
the given primary type. If the attainable one-word law
$\mu$ of $X$ is extreme and $Y$ has all finite moments,
$Y$ is constant almost surely.
\end{quote}
The other coordinates are arbitrary.  As throughout,
use the closure of the finite-value conditions in a
compactification.  We always recover their stated
meaning at finite values.  By \cref{lem:alignment},
constancy at all smaller complexities permits the
simultaneous alignment of any countable list of the
corresponding lower witnesses, with arbitrary accompanying
observations.  This is the lower induction used in
\cref{core:model} and the later chapters.  We include
marked observations by taking the chart on the remaining
sites as in that chapter.

\begin{lemma}\label{lem:zero-type}
The constancy assertion holds for the zero type.
\end{lemma}

\begin{proof}
Write $R'_\beta=R_\beta\cup\{a\}$ and leave all other
sets unchanged.  The test on just $d$ sites and the
existing equalities show that $Y$ satisfies the $R'$
equalities.  We use $T(R')$ to align a conditional law.
It is important to keep track of the other response
coordinates as well.

Take a stationary witness for $\mu$, symmetrize singleton
restrictions and use the projective construction of
\cref{core:model} with the full uniform raw inputs on
$V$.  Let $\mathcal A$ be generated by all raw inputs
and all finite versions of $Y$ at changed settings.
This is stable under input permutations.  Let
\[
                      \kappa=\operatorname{Law}(X\mid\mathcal A)
\]
at the current setting.  Its reevaluation $\kappa[u]$
at a finite setting $u$ gives the conditional law
of $X[u]$ over this same field.  Indeed this holds
for input permutations by stability, then for forcings
by selection using the raw indicators.  The assertion
can be read on countably many continuous tests.

The random probability $\kappa$ is unmarked and has
the $R'$ equalities at all settings.  For the latter
claim approximate a bounded test integral of $\kappa$
in $L^2$ by a bounded cylinder of the generators.
Move its finitely many names off the sites used in
a prescribed switch by permutation symmetry.  The
two evaluations now coincide on every such cylinder,
since all its changes are exterior to the switch and
$Y$ satisfies the equalities at arbitrary common
exterior.  The two pullbacks are bounded on $L^2$,
which proves the claim by approximation.  The law of
$\kappa$ at any fixed word on a finite set of new
sites is the same, by unmarkedness and disjoint
averaging of the raw event.

Fix a probability $\nu$ in the support of this law.
Take a neighborhood of $\nu$ given by finitely many
strict bounds on continuous affine tests.  Apply
$T(R')$ to the indicator that $\kappa$ belongs to
this neighborhood.  This is a Boolean chart with
common positive mean.  For every desired dimension
it gives a fixed restriction where all the conditional
laws are in the neighborhood on an event in
$\mathcal A$ of positive probability.  Condition on
this event.  Each marginal of $X$ on the restricted
chart belongs to the closure of the neighborhood
by the conditional law identity and convexity.
The original constraints hold.  Shrinking the
neighborhoods and using compactness for each target
dimension proves that $\nu$ is attainable.  Since
the law of $\kappa$ has barycenter $\mu$, extremality
gives $\kappa=\mu$ almost surely.  But $Y$ is both a
coordinate of $X$ and $\mathcal A$-measurable.  Its
law must be a point mass.
\end{proof}

\section{Choosing one binary contrast}

\begin{proposition}\label{prop:entrance}
If \cref{prop:pair} fails, then for some $\beta,a$ as
above the constancy assertion fails for the zero type
or for some grade $s<d$ and finite width bound.
\end{proposition}

\begin{proof}
Take the offending prefix $q$, template size $q_0$,
extreme $\mu\in K_q^0$ and tolerance.  For arbitrarily
large $p$ use \cref{lem:prefix} to take extreme extensions
preserving $\mu$ at all $q$-slices.  Use the $B_q$-valued
tail charts with constraints $\mathcal C^{(q)}$.  Every
allowed $q_0$-map of a tail has a separated pair whose
joint law has distance at least the given tolerance
from $\mu\otimes\mu$.  This property survives every
further restriction, by composition, and is closed
at each fixed size since there are finitely many
pairs.  Take a plain ordered stationary limit.  It
has the same failure for every allowed $q_0$-map,
including all the choices of offsets.  Denote the
stationary chart by $X$ for this proof.

We may test the failure by a finite list of pairs of
real continuous functions $f,g$ on $B_q$, centered
for $\mu$ and normalized in $L^2(\mu)$.  In fact a
law with these marginals different from the product
is detected by a nonzero integral of a product of
centered continuous functions, since products separate
probabilities.  Use a finite open cover of the compact
set of laws at distance at least the tolerance,
normalizing the nonzero factors.  Thus there is a
fixed $\tau>0$ such that one of the indicated pairs
of tests has absolute pairing at least $\tau$ for
every such law.  We can include the reversed tests.

For each $m$ take $q_0$ successive blocks each of
size $m$, using all $q_0m$ sites.  Take independent
uniform offsets in all auxiliary coordinates at
every cell.  For each offset realization choose a bad
pair of template words $u,v$ and witnessing tests.
There is a block position $j$ where the original
singleton letters $\alpha$ of $u$ and $\beta$ of $v$
have different classes.  Reversing the pair if necessary
we may take
\[
              a\in R_\alpha\setminus R_\beta,\qquad
              b=P_d(\beta)\in R_\beta .
\]
There are only finitely many choices.  On a subsequence
$m\to\infty$ fix all of them such that the absolute
pairing at the chosen words and tests is at least
$\tau$ for an offset event of probability at least
$\tau'>0$, uniformly in $m$.  All these conclusions
refer to one ordered stationary system.  We have
not symmetrized its original site order yet.

\section*{A binary frame with $m$ types}

Fix one of these $m$ and a successful assignment of
offsets.  Let $\widetilde u,\widetilde v$ denote the two
physical words so obtained.  Keep every site outside
block $j$ as a mark, writing $D$ for their ordered
list.  Replace each of the $m$ sites of block $j$
by any number of successive sites of its own type.
These sites will be called fresh.  We use an ordinary
binary word $w$ on all the fresh cells of sizes at
most $d$, and two frames, evaluating $f$ in the first
and $g$ in the second.  Their physical assignments
are as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On cells entirely in $D$ use $\widetilde u$
in the first frame and $\widetilde v$ in the second.
\item On a cell $I\cup J$ with nonempty fresh part
$I$ and $J\subseteq D$, let $I_*$ be the original
positions of the types appearing in $I$.  In both
frames, for $w_I=0$ use the ancestor at size
$|I|+|J|$ of $\widetilde u_{I_*\cup J}$, and for
$w_I=1$ use the analogous letter of $\widetilde v$.
This takes the ancestor of the actual letter with
its already assigned offsets.
\item As an exception on a wholly fresh $d$-set
use $a$ for bit zero and $b$ for bit one.
\end{enumerate}
Call the two resulting vectors of $L^2$ functions
$F_0(w),F_1(w)$.  Their Grams are consistent under
increasing singleton restrictions within each type
and arbitrary common exterior in the binary word.
Indeed any omitted fresh site uses the same fixed
entries in the two frames on all its incident cells.
Both the rule on the retained sites and the order
of the marks stay unchanged.  For a common word the
two-by-two Gram is independent of it and of the type
counts, by erasing all fresh sites.  Its diagonal is
one.  Thus, quotienting out any null vectors, the
frames at each word give isometric images of two
fixed unit vectors $e_0,e_1$ spanning a Hilbert space
of dimension at most two.

When every type is nonempty the pairing
$\langle F_0(\mathbf0),F_1(\mathbf1)\rangle$ has the
same value $\zeta$ with $|\zeta|\ge\tau$.  In fact
at each endpoint the proper original settings on
the fresh sites are respectively the ancestors of
$\alpha,\beta$.  Restore the actual top letters on
all wholly fresh $d$-sets by the $R$ equalities.
The assignments are now exactly those from expanding
each original position into a block of its copies
by a plain ordered map.  Stationarity proves the
claim.  This use of grouping is confined to the
two constant words.

\section*{A part of uniformly bounded complexity}

Average the order within each fresh type.  The
constant-word pairing is preserved.  Apply the
measurement part of \cref{lem:canonical-gram}, up to
\eqref{eq:frame:operator-integral}, to this binary
kernel.  The argument there uses only singleton
consistency with common exterior.  For the finitely
many types use a separate infinite reservoir in
each, making every move within the type.  Thus we
obtain a positive operator-valued measure $\mathcal P$
of total mass $I$ on a variable $z$, and, given $z$,
a dissociated type-exchangeable array of positive
semidefinite two-by-two matrices $L_I$ of trace two.
The Gram of any two words in the indicated frames is
the matrix coefficient between the corresponding
$e_i,e_j$ of
\[
                 \int \E_z\prod_I L_I(w_I,w'_I)
                                      \,d\mathcal P(z).
\]
Here $\E_z$ denotes sampling the array with $z$ fixed.
All entries satisfy $|L_I(0,1)|\le1$.

At a fixed $z$ take the F\o lner mean of the expected
product of the entries $L_I(0,1)$ over all cells on
the fresh sites, as all type counts increase.  Call
it $h(z)$.  This exists by \cref{lem:phase-mean}, or
directly by the following dichotomy.  If for any
one type pattern $\E_z|L_I(0,1)|<1$, the product
tends to zero in mean by taking arbitrarily many
disjoint copies of that cell, using dissociation
and the bound one on the other entries.  Otherwise
all the off-diagonal entries have modulus one
almost surely.  Positivity and trace two then force
both diagonal entries to be one.  Writing
$L_I(0,1)=e(a_I)$, use \cref{lem:phase-mean} on
the dissociated array.  We may use, for example,
independent uniform type counts in $[N,2N]$ for the
whole calculation.  Bounded convergence gives
\[
               \zeta=\int h(z)\,d\mathcal P_{01}(z),
      \qquad
               \int |h(z)|^2\,d\mathcal P_{00}(z)\ge\tau^2
\]
by Cauchy--Schwarz for the positive operator measure,
where $\mathcal P_{ij}$ are its matrix coefficients
at $e_i,e_j$.  For instance apply ordinary
Cauchy--Schwarz to the positive matrix density relative
to the trace measure and then to its integral.
Consequently $|h|\ge\tau/2$ on a set of
$\mathcal P_{00}$-mass at least $\tau^2/2$.
On that set \cref{cor:phase-top} gives a full-slot
proper formula for the top $d$-cell phases, with
bounds depending only on $d,\tau$, including when
the number of types $m$ grows.  At $d=1$ this is
the zero formula.

\section*{A signed comparison on the original chart}

Use just one representative of each of the $m$ types
and the first frame.  Set all proper fresh bits to
one.  On the $d$-sets choose arbitrary disjoint pools
$B_1,\ldots,B_d$ among the representatives.  Take
independent uniform subsets $U_i\subseteq B_i$ and
a second independent $U_d'\subseteq B_d$.  Write
$w(U)$ for the word with top bits one on the
transversals of the $U_i$ and zero elsewhere, and
$U'$ for the version using $U_d'$.  The test
\[
        \E_{U,U'}\langle F_0(w(U)),F_0(w(U'))\rangle
          =\E_{U_1,\ldots,U_{d-1}}
                         \|\E_{U_d}F_0(w(U))\|_2^2
\]
is nonnegative.  It is nonnegative also at each $z$
in the integral for the first frame, since each tensor
of local matrices is positive semidefinite.  On
$|h|\ge\tau/2$ it is the signed test following
\cref{lem:rectangle-bias}, possibly conjugated, since
the common entries have diagonal one.  Its value is
therefore bounded below by a fixed positive number
depending only on $d,\tau$.  After integration the
same holds with a new positive bound.  The estimate
works for every choice of these disjoint pools.

At the representatives the order averaging has no
effect.  Erase $D$ in the diagonal first-frame Gram.
Indeed all its entries, also at contacts to the fresh
sites, are common to the two words, since the fresh
part of any such contact has size strictly less than
$d$.  What remains is the original test of $f(X)$
on $m$ ordered sites with the complete original lower
background of $\beta$, the selected upper contrast,
and fixed auxiliary letters from $\widetilde v$.
This is an exact equality of Grams by common exterior
consistency.  For \emph{every} assignment of the
offsets, including those outside the successful event,
the same original signed test is nonnegative by its
squared-norm formula.  Average over all offsets.
The lower bound is multiplied by at most the loss
of the factor $\tau'$, and the auxiliary letters on
the $m$ sites now have their independent uniform laws.
This last conclusion uses the unconditional average,
since the successful offsets may have a biased law.

Symmetrize the original stationary charts by averaging
the order of the sites.  The estimate persists since
it held for arbitrary placements of the disjoint pools.
Take the projective system with all entries on $V$
unrestricted as in \cref{core:model}.  The signed test
just obtained has a uniform positive lower bound as
the pool sizes tend to infinity along the indicated
$m$, for example dividing those $m$ sites into $d$
nearly equal pools.  These tests converge to the
pairing of $f(X)$ with its positive $d$-comparison
on the prescribed background.  To check this use
\cref{lem:prescribed-comparisons} with the single empty
row and with fresh columns at size $d$.  Every unchanged
top cell is a different $d$-set from every changed one,
so its support is contained in no changed support.
Thus even when all its vertices are used in the test its
common value can be averaged out by the erasure argument
of that lemma.  The common settings
on the lower levels and the independent auxiliary
letters are exactly those of that lemma.  The sign
test uses differences of two last-side subsets, so
its limit is the bias comparison by the last assertion
following \cref{lem:rectangle-bias}.

Write $M$ for this positive comparison.  Choose a
threshold $c>0$ in a spectral gap with
\[
            Y=\1_{[c,1]}(M) f(X),\qquad
                    \langle Y,f(X)\rangle=\|Y\|_2^2>0 .
\]
The vector $Y$ is unmarked and has all finite moments
by \cref{lem:bias-cutoff}.  It satisfies the $R$
equalities, since every finite pattern comparison
in the strong limits can avoid the sites of a
specified switch, which holds with arbitrary further
common exterior.  The same applies to adjoints and
hence to the band.  Its primary tests are in the
bounded proper span.  We spell out why this gives
the symmetric version used in the induction.
The prescribed upper Gram of $Y$ is exchangeable
and represented by a law of phases with the bounded
proper formula, by the prescribed comparison
calculus and \cref{lem:gram-domination}.  Apply
\cref{frame:uniform-symmetric} to this law to obtain
bounded symmetric sums of arity at most $d-1$,
and use \eqref{eq:compact:width-form}.  Every
annihilator of the resulting span on a finite test
has mean square zero by this Gram.  The complete
prescription has full conditional support on the
auxiliary letters, and any finite exterior choice
is allowed by nonsingularity.  This proves all the
finite primary identities with a fixed dictionary.
For $d=1$ it proves the zero type directly.

\section*{Returning to an extreme response}

Record $(X,Y)$ jointly in this projective system,
with $Y$ a compactified coordinate.  Their joint
one-word law is attainable under the old constraints
on $X$ and the $R$ and primary conditions on $Y$.
Indeed read the entire finite tables at the raw
exterior.  All word marginals agree by unmarkedness
and averaging the prescribed raw events over disjoint
placements.  The support assertions just proved
hold simultaneously and are hereditary.  The old
law of $X$ is extreme for $\mathcal C^{(q)}$, by
the choice of $\mu$.  Decompose the joint law into
extreme attainable laws with the added constraints.
Almost every component retains $\mu$ on $X$ and all
finite moments on $Y$.  Since $f$ is centered for
$\mu$, constancy of $Y$ in almost every component
would contradict the strictly positive pairing above.
This proves \cref{prop:entrance}.
\end{proof}

\section{The input at positive grade}

Suppose now that some constancy assertion fails.  For
the given $R,\beta,a$ take the least failing positive
complexity $(s,w)$, allowing all finite auxiliary groups.
The zero type has been excluded by \cref{lem:zero-type}.
Take the offending extreme law with scalar coordinate
$Y$ and subtract its mean.  This centering does not
affect any of the required spans, since they include
constants.  Thus $Y\ne0$ in $L^2$.  Use a stationary
witness, symmetrize singleton restrictions and use
the mixed system of \cref{core:model}.  On its active
sites the primary Gram has the same bounded dictionary
by \cref{lem:gram-domination}.  The whole response
now denoted by $X$ can include arbitrary extra
coordinates.  Its extreme law is denoted by $\mu$.

In particular the hypotheses of \cref{affine:frame-lift}
hold on the intrinsic active trajectory of $Y$.
Indeed any of its smaller witnesses from primary
reduction, at finitely many marks, transfers to
a smaller witness on unrestricted charts away from
the marks by \cref{cor:mixed-type}.  Use just the
trajectory generated by $Y$ and the active raw
entries for this assertion.  Earlier equalities
hold because approximating a marked function of
that trajectory by cylinders, with all additional
sites avoiding a given switch, retains those
equalities.  This uses the arbitrary common exterior
in their definition, as in \cref{lem:zero-type}.
By the induction at smaller complexities,
\cref{lem:alignment,lem:mixed-lower} give the
original response mean conditional on this witness.
Hence it is orthogonal to $Y$.  There are no smaller
exceptions coming from a union of width groups by
the finite-union assertion of
\cref{compact:primary-reduction}.

Apply \cref{affine:frame-lift} and then
\cref{lem:block-realization}.  Thus $|G|=w$,
$r=d-s\ge1$, and we have a nonzero ordinary probe
with all the indicated link, pin and primary
identities and the sampled response representation
\eqref{eq:link-mean}.  We choose the repetitions
of each of the generating charges on the pins at
least $4w+2$.  They can also be chosen with any
larger required fixed finite repetition bound.
All previous equalities for the physical probes
survive the construction.  We will derive a
contradiction from this input.

\part{From link tests to actions}
% --- affine0 ---
\chapter[Calibrating a finite frame]{Calibrating a finite frame before introducing shifts}
\label{affine:frame-chapter}

Fix \(1\le s<d\), put \(r=d-s\), and let \(w_*\ge2\)
be an integer width bound.  In
this chapter use an infinite pool \(P\) of exchangeable sites
with the complete lower background and independent fair upper
bits.  We work before any auxiliary shifts have been introduced
on its \(r\)-rows.  There can be fixed exterior marks.
Write \(e(u)=\exp(2\pi\mathrm i u)\) on \(\Q/\Z\).

For a signed list \(c\) on the \(r\)-rows, finitely supported with
coefficients in \(\{0,1,-1\}\), compare at a fresh \(s\)-set \(D\)
the bits on \(R\cup D\) for the rows \(R\) of the list.  For
\(c_R=1\) change zero to one and for \(c_R=-1\) change one to
zero, leaving all other entries free at their common values.
Write \(B_c\) for conditional expectation onto the generated
low field of this comparison, with \(B_0\) the identity.  The
operators commute with one another, the raw changes and the raw
indicators, by Lemma~\ref{lem:bypass}.

\begin{lemma}\label{affine:frame-lift}
Let \(Y\ne0\) be centered, unmarked on \(P\), with every finite
moment.  Its ordinary upper Gram is supported on a finite union of
bounded dictionaries \eqref{eq:compact:width-form} of grade \(s\)
with group orders at most \(w_*\).  The groups can be different.
Suppose \(Y\) is orthogonal to every witness with all finite
moments of smaller grade or of the same grade and width below \(w_*\),
allowing arbitrary finite marks in \(P\).  Here it suffices to test
the witnesses obtained from \(Y\) in the primary reduction
of Theorem~\ref{compact:primary-reduction}, with the other
prescribed identities of \(Y\) retained.

There is a group \(G\) of order \(w_*\), with \(E=\widehat G\),
for which the following assertions hold.
For any prescribed finite repetition bound there is a finite
list \(N\) of pairwise vertex-disjoint \(r\)-rows, with charges
\(\sigma_R\in E\), \(R\in N\), whose distinct values generate
\(E\) and each occur at least that many times.  There is a
product projection \(P_L\) of finitely many \(B_c\) and
\(1-B_c\) using only rows of \(N\), with
\[
      f_0=P_LY,\qquad
      \langle f_0,Y\rangle=\|f_0\|_2^2>0 .
\]
Write \(P'\) for the pool with the sites of \(N\) removed.
For \(t\in G^{(\binom{P'}r)}\) there are vectors
\begin{equation}\label{affine:finite-lift}
             f_t=\sum_{\nu=1}^b c_\nu K_{\nu,t}Y ,
       \qquad K_{\nu,t}\ \text{a product of the }B_c .
\end{equation}
The number and coefficients of the terms are fixed independently
of \(t\) and its support.  The lists in the products use only
\(N\) and the support of \(t\).  Each \(f_t\) is centered and
\(\|f_t\|_q\le(\sum_\nu |c_\nu|)\|Y\|_q\) for \(1\le q<\infty\).

The entire Gram, including all the primary bits and all these
\(t\)'s, has a common representation.  There is a measure
\(\gamma\) of mass \(\|f_0\|_2^2\) on dictionary witnesses on
\(P\), with coefficient array \(\beta\), labels \(k\) and
entire derivative \(x\) of \eqref{eq:compact:whole-derivative},
all in bounded dictionaries on this one group \(G\),
such that
\begin{equation}\label{affine:calibrated-gram}
 \E f_t[w]\overline{f_{t'}[w']}
  =\int e\left(\sum_R x_R(t_R-t'_R)
                        +\sum_D(w_D-w'_D)\beta_D\right)\,d\gamma .
\end{equation}
Here \(w,w'\) force the same finite list of primary bits to
two arbitrary assignments, keeping all other inputs common.
The first sum uses \(r\)-rows of \(P'\), the second \(d\)-sets
of \(P\).  Almost surely \(x_R=\sigma_R\) on \(N\), and
\(\lambda(k)\) on the remaining sites has no finite proper
formula for any nonzero \(\lambda\in E\).
\end{lemma}

\begin{proof}
Use the joint upper Gram of Lemma~\ref{lem:gram-domination}
for \(Y\), with the bits of the countably many \(B_c\).  Denote
its measure of mass \(\|Y\|_2^2\) by \(\gamma_0\).  Adjoin
bounded dictionary witnesses equivariantly by compact selection
and permutation averaging, including the choice from the finite
union.  For now write \(G_*\) for the resulting group,
\(E_*=\widehat G_*\), \(X_R\in E_*\) for the derivative and
\(k^0_D\in G_*\) for the labels.  Write
\[
    K=\{\lambda\in E_*:\lambda(k^0)
                    \text{ has a finite proper formula}\},
       \quad H=\langle X_R:R\in\tbinom Pr\rangle .
\]
The image of \(H\) in \(E_*/K\) has order \(w_*\)
almost surely by the finite union case of
Theorem~\ref{compact:primary-reduction} and the assumed
orthogonality.  Here the map \(\pi\) in each presentation
is the identity.  Thus \(|E_*|=w_*\), \(H=E_*\) and \(K=0\)
almost surely.  Deleting any
finite set of sites leaves the latter assertion unchanged.  For
\(s>1\) fill the missing entries by bounded proper corrections
as in Lemma~\ref{lem:width}.  For \(s=1\) an exchangeable array
vanishing off finitely many sites vanishes everywhere on that
invariant event.

Consequently the bit of \(B_c\) on this law is exactly
\begin{equation}\label{affine:charge-bit}
                         \1_{\{X(c)=0\}},\qquad
               X(c)=\sum_R c_R X_R .
\end{equation}
Indeed the link is \(X(c)(k^0_D)\) plus a bounded proper error,
by Lemma~\ref{lem:width}.  On its zero charge the bias has a
positive lower bound depending on the list.  On any nonzero
charge it has no positive part.  Use the signed comparison
conclusion of Lemma~\ref{compact:primary-gap}.  Equivalently
on this vector the positive spectral projection is a fixed
positive band projection, so subtracting it leaves an all-moment
vector with zero positive part, killed by \(B_c\) by
Lemma~\ref{lem:bypass}.  No uniform lower bound in the length
of \(c\) is required.  The bit identities hold simultaneously
in the joint measure, so products and complements impose the
corresponding intersections and complements there.

Every derivative value that occurs has arbitrarily many
vertex-disjoint occurrences off any fixed finite set, almost
surely.  Indeed embed each given row into an infinite sequence
of pairwise disjoint rows.  The labels on this sequence are
exchangeable.  A specified occurrence in such a sequence cannot
be one of only finitely many occurrences, by permutation symmetry.
Apply this to each of the countably many rows.  Choose one group
\(G\) with \(\gamma_0\{G_*=G\}>0\), and put \(E=\widehat G\).
Fix a set \(\Sigma\subset E\) of occurring labels which
generates \(E\) on an event of positive mass within
\(\{G_*=G\}\).  It may be taken to be the entire set of
occurring labels on that event.  This choice supplies a
positive-mass example for the following tests.  The actual
projection will use only the signed comparisons.

For each \(g\in E\) choose a nonempty expression as a sum of
members of \(\Sigma\), using a singleton if \(g\in\Sigma\).
Such expressions exist by finiteness, also at zero.  Allocate
three disjoint copies \(M_{g,j}\), \(1\le j\le3\), of each
expression on a list of distinct formal pins, each assigned
its indicated member of \(\Sigma\).  Make all these copies
disjoint and add enough pins of each assigned value to meet
the required repetition bound.  By the preceding recurrence
and countability we can fix actual disjoint rows \(N\) realizing
all those assignments simultaneously on a set of positive
\(\gamma_0\)-mass.  The assigned values are the \(\sigma_R\).

Write \(X(M)=\sum_{R\in M}X_R\).  Impose the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The three \(X(M_{g,j})\) agree for each \(g\), with common
value \(z_g\), and the \(z_g\) for different \(g\) are distinct.
\item \(X(M_{g,1})+X(M_{h,2})=X(M_{g+h,3})\) for all \(g,h\).
\item \(X_R=z_{\sigma_R}\) at every pin.
\end{enumerate}
In the last condition one can use a singleton copy not containing
the pin being tested.  Thus every test is a signed comparison
of actual distinct rows, even when \(g=h\).  By
\eqref{affine:charge-bit} the conjunction \(L\) is a product
projection \(P_L\) of the asserted form.  Its mass is positive
by the choice of rows.  Orthogonality of the projection gives
the score for \(f_0\).

On \(L\) the map \(\tau:g\mapsto z_g\) is an injective
homomorphism \(E\to E_*\).  Since the two orders equal \(w_*\),
it is an isomorphism.  Thus the tests have isolated the
required group up to change of coordinates, without a
projection selecting a particular dictionary.
Set \(x_R=\tau^{-1}X_R\) on all rows and \(k_D=\tau^* k^0_D\),
where \(\lambda(\tau^*u)=(\tau\lambda)(u)\).  Precompose each
argument of every coefficient form with \((\tau^*)^{-1}\).
This preserves \(\beta\) and gives precisely \(x\) as the
new entire derivative by \eqref{eq:compact:whole-derivative}.
Only finitely many changes of coordinates have occurred, so
the bounds are uniform.  In particular the individual pins
have exactly the assigned charges.  Take \(\gamma\) to be the
image of \(\gamma_0|_L\) under this recalibration.

For \(u\in G\setminus\{0\}\) put \(W_u=\{R:t_R=u\}\).  On \(L\),
the test \(\sum_{R\in W_u}x_R=g\) is the single comparison
\[
                       B_{\1_{W_u}-\1_{M_{g,1}}}
\]
on the Gram law, also for empty \(W_u\).  Define
\[
 f_t=\sum_{(g_u)\in E^{G\setminus\{0\}}}
      e\left(\sum_{u\ne0}g_u(u)\right)
         \left(\prod_{u\ne0} B_{\1_{W_u}-\1_{M_{g_u,1}}}\right)
                                      P_LY .
\]
At \(t=0\) this is \(f_0\).  Expanding the complements in \(P_L\)
gives \eqref{affine:finite-lift}, with the moment bounds by
conditional expectation.  At any pair \(t,t'\) the projections
commute with the primary forcings.  Split into the finitely many
joint projection bits.  On each part the multipliers of \(Y\)
are \(\1_L e(\sum_R x_R(t_R))\) and its counterpart for \(t'\).
The Gram statement follows by orthogonality and
Lemma~\ref{lem:gram-domination}.
\end{proof}

\section{Consequences for finite settings}

Each \(K_{\nu,t}\) is a probability-preserving kernel.  It
commutes with every available finite raw change and preserves
the raw entries, since each factor has these properties.
For a permutation of \(P'\), the expression at the permuted
mask is the transported expression term by term.  For any
finite row list the formula is unchanged on adjoining further
rows with mask value zero.  These statements follow directly
from the use of the sets \(W_u\) and the separate fixed frame.

For any finite system of tests the vector of values of \(f_t[w]\)
lies almost surely in the linear span of the corresponding
dictionary vectors
\[
          \left(e\left(\sum_R x_R(t_R)+
                               \sum_D w_D\beta_D\right)\right)_{t,w}
\]
with the prescribed charges on \(N\).  Indeed every linear
relation on that span has zero mean square by
\eqref{affine:calibrated-gram}.  For a fixed finite set of
rows, taking the Fourier coefficient in their \(t\)-entries
therefore retains exactly the summands with the specified
derivatives there.  This permits simultaneous tests of the
primary bits, including the actual individual pin bits at
each fresh \(s\)-set.  In particular
Lemma~\ref{lem:local-range} applies to the resulting cuts.
All these are finite-dimensional closed span requirements.
They persist under further common raw settings with nonsingular
pullbacks.  Any prescribed equalities of the original vector
under raw settings also pass through \eqref{affine:finite-lift}
by commutation.

% --- core-link ---
\chapter[Acting on blocks]{An action on finite blocks and a kernel on the whole chart}
\label{core:link}

We construct the ordinary system used in the remainder of the
argument at positive grade.  There are two kinds of changes.
Changing an old word requires the original joint constraints at
all its settings.  For frequency analysis we also want a group
of changes on which the calibrated derivative is the frequency.
The second set of changes can be confined to disjoint blocks of
active sites.  We include arbitrarily large finite blocks since
we will need to test all the rows on a finite patch at once.

\section{The experiment with a finite mask}

Use \cref{core:model} with the following data.  A scalar $Y$ of
all finite moments is a measurable coordinate of the response
$X$, of mean zero.  Its law on the active trajectory satisfies
\cref{affine:frame-lift}, and we have chosen the permanent
pins $N$ there.  The assertion that $Y$ is a coordinate is used
for conditional tests on old charts.  As usual we include it in
the compactification and use only the almost surely finite
coordinate.  We may keep earlier permanent marks.  All sites
other than the unrestricted sites and these marks, including
the sites of $N$, have the active prescriptions.
Use blocks
\[
 L_{m,j}\quad(m\ge r,\ j\ge1),\qquad |L_{m,j}|=m,\qquad
 J=\bigcup_{m,j}\binom{L_{m,j}}r.
\]
Thus $O^+=O\sqcup\bigsqcup_{m,j}L_{m,j}$.  We reserve the
letter $J$ for the shift rows in this construction, and write
$\mathscr R=\binom{O^+\cup V}r$ for the possible rows away
from the permanent marks.  No shift is needed on the pins.
For a finite union of blocks $D$ let $J(D)$ consist of their
internal rows.  This convention omits the rows crossing
between blocks, even when $D$ includes both blocks.

On the mixed probability space let $\xi\in G^{(\mathscr R)}$,
where parentheses denote finite support.  We can use the
formulas of \cref{affine:frame-lift} for
\[
             f_\xi=\sum_{\nu=1}^b c_\nu K_{\nu,\xi}Y
\]
at the current word, including for $\xi$ involving $V$.
In each comparison $B_c$ place the fresh $s$-set in $O$
off the row sites.  The bits on these contacts are available
even for a row meeting $V$.  The formulas define the variables
whether or not the internal letters of those row sites have
the complete lower background.  Their moment bounds hold
everywhere in the sense of the original norms.  At active
settings they have the calibrated interpretation.  More
precisely, for placements in $O^+$ the comparisons act on the
active trajectory by their intrinsic formulas.  For placements
using a finite patch in $V$ first impose the active prescriptions
at that patch and its retained active contacts.  Then the same
assertion holds with the patch adjoined.  This is
\cref{lem:mixed,lem:bypass}.  One can verify the restriction
on the separate raw events because conditional projections
commute with their indicators.  One can also move a site
between $O$ and an as yet unshifted block in this finite
experiment.  Indeed the whole active raw chart before assigning
the masks is exchangeable.  Fresh placements for a fixed
comparison avoid the finitely many moved sites.  If an infinite
subpool of $O$ is used for the placements, the same limits
are obtained by the disjoint placement rule.

Let $K_{\nu,\xi}$ also denote the Markov kernel for the
indicated product of conditional expectations.  It preserves
the law, fixes all raw entries, and intertwines every finite
raw operation.  Throughout this chapter the operations are
permutations within the available raw alphabets and forcings
of positive probability, and their finite compositions.
In particular every setting internal to a finite set of
unrestricted sites is available. To see the intertwining, the multiplication
operators by input indicators and the actions of input
permutations commute with the projections, which gives the
claim also for the forcings.  Thus sampling a state by this
kernel gives the \emph{whole} table of an output $X_\nu$,
with the same raw entries as the source.  For every finite
physical operation $w$, writing brackets for the result of
reevaluation, one has
\begin{equation}\label{eq:link-kernel}
 K_{\nu,\xi}\big(\psi(X[w])\big)
                    =\big(K_{\nu,\xi}\psi(X)\big)[w].
\end{equation}
The same equality holds for a function of several observations
with a common further operation.  For an integrable test at a
fixed forcing first truncate it and use the boundedness of
that pullback.  Extra sites with mask entry zero do not enter
any of the lists in these kernel formulas.

\section{The limit}

At stage $n$ take independent integers $q_{m,n}$ uniform on
$[n,2n]\cap\Z$ for $r\le m\le n$.  Independently take
$t_R$, $R\in J$, uniform in $G$ and mutually independent.
Let $T=T_n$ agree with these values on the rows of the first
$q_{m,n}$ blocks of each such size and vanish elsewhere.
Keep the whole offset array $t$, but do not keep the counts.
The physical state is sampled independently of both.  Record
the following source.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Keep the raw entries and $t$.
\item For every $\xi\in G^{(\mathscr R)}$ keep the response
$f_{T+\xi}$ and its observations at all finite raw changes.
\item Keep the kernels $K_{\nu,T+\xi}$ as conditional laws of
the output raw entries and output physical tables, at the
same changes.  Here it suffices to keep integrals of a
countable dense algebra of continuous cylinder tests of the compact
record, with its relabelings.  We keep also the means of
$Y$ at the indicated settings.
\end{enumerate}
All sites and settings used in these countably many records
are named.  Thus, for instance, an observation of the same
coordinate after two operations with disjoint supports
can be read in either order.  There is no need to include
an algorithm for selecting new shifts from the current word.

Pass to a common subsequential limit of the laws.  These are
laws on countable products of compact metrizable spaces, using
a compactification on the scalar records.  Every fixed scalar
has a bound in every finite $L^q$, uniform in $n$, by the
moment estimate for the kernels and the fixed raw pullbacks.
Hence the limit is finite there and joint moments pass by
uniform integrability.  Kernels can equivalently be recorded
as points of the compact space of probability measures on the
compact output record.  For a means coordinate of $Y$ one
uses truncation, or approximation by continuous tests in
$L^q$ of the fixed output law.  The conditional errors have
no larger $L^q$ norms and the output marginal is unchanged.
This verifies the interpretation of the limit for all
the indicated coordinates.  We denote the source by $\Omega$,
the limit of $f_{T+\xi}$ by $f^{[\xi]}$, and write $f=f^{[0]}$.
The square brackets in this superscript distinguish the extra
mask from a physical forcing.

\begin{lemma}[Block realization]\label{lem:block-realization}
The following properties hold in $\Omega$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The physical raw actions and the symmetries of
\cref{core:model} act on the records.  There is a commuting
probability-preserving action $U_u$, $u\in G^{(J)}$, by
adding $u$ to $t$ and replacing every mask index $\xi$
by $\xi+u$.  Site permutations act equivariantly on this
action.  The offset entries are independent uniform variables,
independent of the raw entries.  Finitely marked observations
are dense in every finite $L^q$.
\item Denote the output kernels at index $\xi$ by
$K_\nu^{[\xi]}$.  On integration each has the original
physical output law, even if one first conditions on the
offset array $t$. They satisfy \eqref{eq:link-kernel}
with this notation, preserve raw entries and obey
\begin{equation}\label{eq:link-mean}
      \sum_{\nu=1}^b c_\nu K_\nu^{[\xi]}(Y[w])
                                    = f^{[\xi]}[w].
\end{equation}
In particular we can keep sampled whole charts at any fixed
list of masks, each satisfying the hereditary constraints
of $X$, with its original one-word law at every old setting.
\item On all active sites simultaneously the Gram of $f$
and its translated probes is \eqref{affine:calibrated-gram},
with $\xi,\xi'$ in place of $t,t'$.  In particular
$\|f\|_2^2=\|P_LY\|_2^2>0$, with $P_L$ from
\cref{affine:frame-lift}.  On each finite test one has the
corresponding joint linear span, including the individual
pin entries and the full frequency cuts on the available
shift rows.  Prescribed raw identities inherited by the
physical $Y$ and commuting through \eqref{eq:link-mean}
hold on the mixed system.
\end{enumerate}
\end{lemma}

\begin{proof}
All the physical operations are actions by relabeling finite
records and changing the raw values, with indicator selections
for the forcings.  Their identities and law properties pass
to the limit, since there are only finitely many alternatives
for a fixed input.  Fixed permutations of finitely many
blocks preserve every sufficiently late law, as do permutations
within the blocks.  When the support of $u$ is inside the
guaranteed first blocks, changing $t$ by $u$ changes $T$ by
$u$.  This proves the action assertion, by the invariance
of the uniform product law.  Finite records are finitely
marked after the limit, which gives density.  The kernel
identities follow by integration against arbitrary continuous
cylinder tests of the source and the limit argument above.
For the assertion about the output law condition first
at the finite stage on the offsets and the counts. Each
of the resulting kernels preserves the physical law.
Multiply by any continuous cylinder test of the offsets
and integrate. Passage to the limit gives the claimed
conditional barycenter.
For (iii), condition at finite stage on $T$.  The two indices
in the Gram are $T+\xi,T+\xi'$ and the $T$ terms cancel
pointwise in \eqref{affine:calibrated-gram}.  The measure
there is the same for all these choices.  Use the identification
with the intrinsic active trajectory before the limit.
The finite Gram thus passes unchanged.  A finite linear
annihilator of the indicated span has vanishing mean square.
For other raw identities use \eqref{eq:link-kernel} and the
same finite-stage argument.
\end{proof}

The source may be restricted to a trajectory of the response
$f$, its raw changes, and the genuine translates, adjoining
additional records only when needed.  On projection to any
such stable source the kernels in (ii) are replaced by their
conditional means. The unconditional output law persists, as
does the conditional barycenter for offsets that are retained.
The kernel identities for the retained operations
and retained probes persist by the tower property. Indeed for
the raw operations in this restriction the conditional
projection commutes with the permutations and the multipliers
by raw input indicators. Thus \eqref{eq:link-kernel} persists,
and \eqref{eq:link-mean} persists whenever its right side is
retained. In particular a conditional test of the
response can always be made at the level of the whole source
before this projection.  We do not require the joint one-word
law of several outputs to be extreme.

\section{Adding and removing a block}

There are two simple independence observations.  An unmarked
function off finitely many marks has its original law after
specifying offsets on any further finite list of whole blocks.
This applies to joint laws and to errors of approximation
whenever all functions in the test have this symmetry.
Indeed copies of the indicator of the specification on disjoint
such lists are independent and have the same pairing with the
test.  Averaging proves the assertion.  The identical argument
works for raw entries using fresh sites, with any fixed
contacts, and for joint specifications.  It makes no assertion
about a function marked on the specified blocks.  The second
observation is that for an unmarked $p$ and a fixed list of
blocks $D$,
\begin{equation}\label{eq:block-moment}
  \E\big[|U_u p|^q\ \big|\ t|_{J(D)}=0\big]=\E |p|^q
                  \qquad(1\le q<\infty,\ u\in G^{(J)}).
\end{equation}
In fact translate the condition and apply the first
observation.  This argument also applies to an action using
a lift of some shift components to $G$ and further
probability-preserving changes fixing $t$.

\begin{lemma}[Temporary shift rows]\label{lem:temporary}
The restriction in \cref{lem:mixed} holds for the source
records of \cref{lem:block-realization}.  In addition the
following two laws agree, including at any fixed list of
settings on earlier marks.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Keep a finite list of whole blocks $D$ as active sites
in the block system conditional on $t|_{J(D)}=0$.
Use all the source observations and the probes at every
finite additional mask, in particular all the translates
on the internal rows of those blocks.
\item Take the same number of ordinary active sites, in
specified disjoint patches of the indicated sizes.  Use
the same records with their names substituted for those
of $D$, and the same additional masks, now interpreted as
the superscripts $[\xi]$.  Use the constant zero record
for the initial offsets there.  The remaining blocks are
identified in order within each size.
\end{enumerate}
Only the observations at the named sites and the rest of
the trajectory common to the two descriptions are compared.
In (ii) the patches may also be taken in $V$, on the event
of the active prescriptions on their union, including the
active contacts to any other unrestricted sites retained
as marks.  When using a fixed old word the entries within
its marks can have arbitrary values.  In the identification
of a raw table one uses exactly the operations available in
both descriptions, including arbitrary changes on all the
binary entries kept as active.
\end{lemma}

\begin{proof}
First take finitely many records, retaining all sites
and assignments they use.  In comparing (i) and (ii)
with ordinary sites, by exchangeability we can take the
blocks removed to be the first $k_m$ for each of finitely
many sizes $m$.  At a sufficiently late finite stage all
are included in $T$.  After the conditioning they have
mask value zero.  The remaining counts have the law of
$q_{m,n}-k_m$, independently for each size.  This law
differs from the original one by at most
$\sum_m k_m/(n+1)$ in total variation.  All remaining
offsets still have their product law.  At equal remaining
counts the finite records have exactly the same law,
by exchangeability before assigning the masks and the
fact that unused zero rows do not occur in the kernel
formulas.  This applies also to offset records by using
the independent values on the remaining blocks.
Let $n$ tend to infinity.  The conditioning has fixed
positive probability and involves a clopen event.  This
proves the equality.  Randomizing the counts here avoids
any assumption about the effect of dropping a random
summand from a very long mask.

For the restriction involving $V$, work first at a fixed
finite stage with all the finitely many mask sites included.
Use the mixed identification of the finite experiment,
jointly for the required observations.  In particular
one can retain the whole trajectory on $O$ when evaluating
the comparisons defining the kernels.  For kernel records
use integrals of tests on the retained entries, omitting
all unobserved entries of the output.  These restrictions
are the intrinsic ones by \cref{lem:bypass}.  Arbitrary
further observations at a fixed list of old words can be
included in this same argument by retaining their sites.
This proves the identification at each stage and hence
on passage to the limit.  The same reasoning with no
blocks removed gives the first assertion.
\end{proof}

When applying this lemma we need not match entire infinite
tables of contacts of an unrestricted site with all other
unrestricted sites.  Those contacts can have a different
design.  The assertions at a finite list of old marks use
the active prescription on the indicated finite contacts.
On adding any further finite list of old test sites we
make this prescription on their contacts as well.  The
law of the earlier marked data is unchanged by this
additional prescription, by averaging over the new
sites.  This justifies the successive use of the lemma
when the roles of old sites are changed.

\begin{corollary}\label{cor:temporary}
A marked function of the active trajectory can be
transported, with a fixed list of blocks marked, to the
second description in \cref{lem:temporary}.  The function
is first restricted to the zero-offset event in (i).
The transfer preserves its joint conditional law with other
such functions.  It intertwines the raw operations on the
retained entries and all genuine shifts off the removed
blocks.  For shifts on the removed blocks the corresponding
translated functions are read as separate observations.
If a function was unmarked on the removed blocks, its
untranslated version remains the old function in (ii).
A lower witness off the marks transfers to a lower witness
on all remaining old charts with the prescribed contacts.
For this last assertion when earlier equalities are needed,
use the trajectory of the probes \(f^{[\xi]}\), their
available raw evaluations, the raw variables and offsets.
Accompanying kernel statistics can be projected to this
trajectory.
\end{corollary}

\begin{proof}
Use finite approximations on the first trajectory.  Restriction
to the fixed positive event is a bounded pullback on each
$L^q$, and \cref{lem:temporary} identifies the distances
on that event.  For a function unmarked on the removed
blocks the approximations can be moved off these blocks
and also off the new ordinary sites.  Their errors tend to
zero on the conditional space and on the original space.
To see this with the blocks reindexed, any renaming on the
finite approximating list can be extended to a permutation
preserving the design and fixing the original marks.  Such
an extension preserves the original error.  This gives the
untranslated assertion and also identifies versions when
further unused blocks are added at zero.  The assertion
about lower witnesses is \cref{cor:mixed-type} applied to
finite tests with this identification, retaining the blocks
as marks.  As in \cref{lem:mixed-lower} all operations at
the fixed marks have only finite support.  Their contacts
with fresh sites have the same required prescriptions.

For clarity, a switch required by the $R$ equalities in
the unrestricted chart need not be on the complete lower
background. For such a switch take cylinder approximations
of a bounded marked witness on the stated trajectory,
with every additional site outside the switch. This can
be done by moving the additional sites, fixing the marks,
as the witness is invariant under such permutations.
The cylinders use raw entries and offsets that are
unchanged. Each of their probe evaluations respects the
switch at its actual proper settings by
\eqref{eq:link-mean}, since the further operations on
those evaluations are exterior to the switch. Both fixed
pullbacks are bounded on $L^2$, so the equality passes
to the witness, and truncation removes the boundedness
assumption. Thus this use of earlier equalities needs
them only on $Y$ among the coordinates of $X$.
\end{proof}

The extra masks on $O$ and $V$ are temporary observations.
We have asserted no invariance of their laws under arbitrary
changes of the initial mask there.  A useful consequence is
that any fixed finite shift calculation on an active block
can be evaluated at an eligible patch by taking the whole
finite table of shifted probes and restricting afterwards
to offset zero.  In particular all their Fourier inversions,
joint primary spans, and identities under fresh comparisons
hold in that table.  When conditional expectations or
norms are in question we shall specify which are taken
before restriction to offset zero.

% --- compact0b ---
\chapter[Products of two probes]{Products, frequency differences and shifts}
\label{compact:products}

\section{Reading a charge on a common column}

We use the conventions of \cref{lem:local-range}. A permanent
list $N$ of pins has charges $\sigma_j\in E=\widehat G$,
and $\sigma(n)=\sum n_j\sigma_j$ on its bit assignments.
Take a fixed list of contrasts, the $\ell$th with prescribed
assignments $n_\ell^0,n_\ell^1$ on its support $N_\ell$, and
with the rest of the bits common and free. Put
\[
         d_\ell=n_\ell^1-n_\ell^0,\qquad
         b_\ell=\sigma(d_\ell).
\]
Here $d_\ell$ is extended by zero. When using a signed column
in a character or nuisance we use the integer difference,
before passing to the relevant group. We assume sufficient
spare pins. Concretely we may use the repetition
$4|E|+2$ in \cref{lem:star} for each distinct charge, with a
full set of representatives for $E$ on the complement of
each $N_\ell$ used to read a generating list of charges.
When imposing all displacements as in \cref{lem:star}, use just
such a sublist with spare pins for conclusions about generators.
The other low conditions can be kept throughout. Equivalent disjoint blocks of simultaneous
switches may be used whenever all their assignments are
allowed. The following elementary fact explains the redundancy.

\begin{lemma}\label{compact:pin-classes}
For a list of phases $\eta$ let
\[
                  V_\eta=e(\eta\cdot n)L^2(\sigma(n))
\]
mean the space of functions of the form
$e(\eta\cdot n)F(\sigma(n))$ on all bit assignments. Two
such spaces are either disjoint except for zero or identical.
They are identical precisely when the difference of phases
is the pullback of a character of $E$.
Suppose $z=e(\eta\cdot n)F(\sigma(n))$ satisfies
\[
                z(n_\ell^1,\text{rest})
                     =e(\theta_\ell)z(n_\ell^0,\text{rest})
\]
for every common assignment, with spare pins for the
indicated contrast. Then every character $y\in G$
occurring with nonzero coefficient in $F$ satisfies
\[
                       b_\ell(y)=\theta_\ell-\eta\cdot d_\ell .
\]
\end{lemma}

\begin{proof}
On some fiber of $\sigma$ a nonzero common function is
everywhere nonzero, so the difference of the two phases is
constant there. Interchanging two bits of the same generator
on this fiber shows equality of their coefficients. Changing
the count by the order of that generator shows the resulting
coefficient is annihilated by this order. In each case one
can use the other copies to produce the required fiber.
Every relation among the generators can now be checked
after reducing multiplicities modulo the exponent. Use that
many copies of each generator in a zero-sum displacement
and again complete to the given fiber by the spare copies.
The relation thus holds on the coefficients, so they define
a character on $E$. For any extra bit compare it with a disjoint representation
of its charge using the generators, completing both to the
given fiber with the remaining copies. This proves the
pullback assertion, whose converse follows by multiplication
of $F$ by a character. Finally the unused pins realize all
residues before the contrast. Thus $F(u+b_\ell)$ is
$e(\theta_\ell-\eta\cdot d_\ell)F(u)$ for every $u\in E$.
Fourier expansion on $E$ proves the result.
\end{proof}

\section{Unshifted sites and shift blocks}\label{compact:blocks}

We specify which permutations and shifts are needed in the
applications. Let $O$ be an infinite pool of ordinary active sites.
They supply the fresh sites in the comparisons. In addition there
are finite blocks $L_{n,j}$ of $n$ sites, infinitely many for each
$n\ge r$. Put
\[
                  I=\bigcup_{n,j}\binom{L_{n,j}}r .
\]
We will use $I$ for the shifted rows, also when restricting to
a color of blocks containing infinitely many blocks of every size.
No row across blocks is in this set. All sites of these blocks,
together with $O$, use the complete lower prescriptions and the
independent primary bits. We allow fixed exterior marks and the
unrestricted chart of \cref{core:model} separately. Permutations
within each block, permutations of whole blocks of a given size
and permutations of $O$ preserve the law. A mark in a block
can always be enlarged to that whole block. Thus any fixed
additional list of blocks can be replicated disjointly, fixing
all previous marks. The proof of \cref{lem:zero-extension} uses
only this replication for extra rows in $I$. It applies unchanged,
taking all rows of the finitely many marked blocks for $V_0$.
Shifts on $I$ are genuine on the space being used. There need be
no such action on $O$.

Here we use the block transfer of the physical system. In each
block there are physical offsets at the internal $r$-sets.
The event $e_L$ of zero offsets on all these rows of one block
$L$ has fixed positive probability for its size. On an additional
block with this event imposed we have the joint trajectory law
on the same number of additional sites of $O$, for the raw
observations and changes, with the other marks retained. We use
this assertion with the finite lists and probes supplied by the
model. The interpretation of extra shifts on that block is by
the corresponding additional observations at these sites. The
event refers to the physical offsets, also when the shifts have
a further harmonic part. If working on the factor invariant under
physical shifts by $A$, with additional Haar records unchanged by
those shifts, one may instead use zero offsets modulo $A$ throughout
the block. This event belongs to the factor. Its conditional
law on the retained records is identical to that obtained with
all the physical offsets zero. Indeed the physical translations
in $A$ at the internal rows act transitively on the offset
patterns in that event and fix every retained observable. In
either case the event is independent of the raw comparison
bits. Its indicator is in the low fields of the comparisons
using fresh sites of $O$, since it is unchanged there.

We detail two useful consequences. An unmarked variable can be
approximated by finite records avoiding an additional prescribed
block. Indeed move any additional blocks in a finite approximation
off this one while fixing the original marks. Conditioning on $e_L$
costs at most $\Prob(e_L)^{-1/2}$ on an $L^2$ approximation. Thus
an identity on each additional block, after conditioning there,
gives the identity on the corresponding finite patch of $O$ by
transfer of finite records followed by approximation. For an
unmarked test and fixed co-marked auxiliary observations this
can be applied to their entire joint law. In particular the
law of an unmarked test is unchanged under the conditioning,
as is seen also by averaging the indicators on disjoint
copies. All uses are at a fixed finite block size. No uniform
estimate on this conditioning cost is required.

Second, if a finite list of shifted rows or operations comes
from another color of blocks, each finite list of that type
can be moved into any one infinite color with the same sizes
available. On one copy splitting each set of blocks of a given
size into such colors preserves the unmarked subspace. To see
this, approximate a color-invariant vector within $\eps$ by a
finite record off the fixed marks. Its inner product with an
image on a disjoint new list is the same for all such images,
including a color-preserving one. Thus any disjoint move
changes the vector by at most $4\eps$ in $L^2$. Two disjoint
moves suffice for any prescribed image. Letting $\eps$ tend to
zero proves the assertion. In particular projection to invariance
on one color of shifted rows, on a one-copy unmarked vector, gives
invariance on all the blocks off the marks. This argument also
applies to additional colors of the pool $O$ separately.

\section{Strict reduction of a projected product}

Here and in later applications a lower field is the stable
field generated by all-moment vectors with lower primary
spans on ordinary charts off finitely many marks and by the
common raw entries. We use the spans of \cref{lem:width} with
strictly smaller width or grade, allowing arbitrary fixed
bounds. Finite lists of generators can be used on ordinary
sites outside a common finite set. The fields may include
all placements and finite translates available in the system.
They are stable for the displacements, settings and conditional
projections of the comparison calculus. For the last assertion
one uses \cref{lem:bypass} on a stable field. In particular
one may take all the generators in a specified stable field
if the approximations used below have this property.

We describe the precise joint support assumption. Take two
all-moment probes $u,v$ with fixed marks and genuine shifts
$U$ by $G$ on the indicated shifted rows. A finite frequency
cut is the orthogonal Fourier projection on a list of rows,
with the convention $U_t$ has eigenvalue $e(\sum_R X_R(t_R))$
at frequency $X$. Take a test
patch consisting of one additional shift block, cut on
all its internal rows and use the primary bits $t_D$ there
and the permanent
columns $n_B$ on its $s$-sets. For the first probe the
forced vector belongs to the span of
\begin{equation}\label{eq:compact:joint-dictionary}
          e\left(\sum_D t_D\beta_D+
                    \sum_B\big(\eta_B\cdot n_B+
                     \sigma(n_B)(\pi k_B)\big)\right),
                 \qquad x_R=X_R .
\end{equation}
The notation is that of \cref{lem:width} and its extension,
so the entire first derivative of the presentation is
$\pi^*x_R$. Each coordinate of $\eta$ has bounded proper
type. The second probe has the analogous support with possibly
different presentations and bounds. The pin charges and
$G$ are the same. All these bounds are fixed for a given
pair of probes. This hypothesis follows directly from the
width formula and its link identity when the pins are fixed
charged rows. We also use the same span on $O$ forgetting the
frequency cuts, and the joint versions on several blocks and
ordinary sites, cutting on the available rows only. Alternatively
one may work with genuine shifts on every ordinary row and
cut on all the rows of each patch. The support is preserved by any conditional projection
commuting with the genuine shifts and with all the finite
settings in use. Additional common settings outside the
test are allowed, under the same identities.

\begin{lemma}\label{lem:strict-product}
Let $L=\langle b_\ell\rangle\le E$, and $\mathcal D$ the
generated simultaneous low field of the indicated free
contrasts. Let $A\le G$, and $I_A$ the field invariant
under all $U_A$ shifts on the indicated rows. With the above joint
supports in the comparison system,
\begin{equation}\label{eq:compact:strict}
                 P_{\mathcal D\cap I_A}(u\bar v)
\end{equation}
is lower measurable if $|L|>|A^\perp|$. Specifically the
bounded simultaneous spectral approximations used to
generate it have width at most $|G|^2/(|L||A|)$.
The same conclusion holds for an intersection of the
generated fields of several lists, taking $L$ generated by
the union of the charges. It suffices that all the derivative
differences in the product span vanish on $A$, if the
product is already invariant or the derivatives are
imposed separately.
\end{lemma}

\begin{proof}
Put $h=P_{I_A}(u\bar v)$. On a test patch first cut each
factor on all its $r$-rows. Only pairs satisfying
$(X-X')|_A=0$ survive this projection. Therefore the product
has the span
\begin{equation}\label{eq:compact:double-dictionary}
       e\left(\sum_D t_D(\beta_D-\beta_D')
              +\sum_B\big(\eta_B\cdot n_B+\sigma(n_B)(y_B)\big)\right),
       \qquad y_B=\pi k_B-\pi' k'_B ,
\end{equation}
where we use $\eta$ anew for the signed nuisance difference.
All coefficients have finite alphabets. The same span holds
for any fixed simultaneous positive-band projection $q h$
of the free contrast operators. This projection preserves
the marks and all moments by \cref{lem:bias-cutoff}.
In the block setting these identities hold on every extra
block, by the genuine shifts there. Transfer the identities for
$h,qh$ to every finite patch of $O$ by \cref{compact:blocks}.
The frequency cuts themselves need not act on the transferred
patch. It is the product span with the derivative condition that
has already been obtained before transfer. The same reasoning
works if $A$-invariance is known on the product and the
condition is imposed without further averaging.

Assume $q h\ne0$. Take its normalized forced Gram on the
two kinds of inputs simultaneously. Use the argument of
\eqref{eq:frame:operator-integral} up to the product
representation by positive local matrices. For these two
distinct grades one uses the bit alphabet at grade $d$, the
whole column alphabet at grade $s$ and the trivial alphabet
elsewhere. The normalization on a finite test uses the product
of these alphabet sizes. At this stage the matrices need only
have trace equal to their alphabet size. In particular the
column diagonals need not be constant on the latent space.
The product representation applies since the normalized forced
Grams are positive, invariant under site permutations and
consistent after partial traces. Omitting a variable averages
over its common values, and omitting sites then gives the
smaller Gram.
Normalization at common assignments follows by averaging
any centered test of the finitely many raw entries over
disjoint placements off the marks. Indeed the average
converges to zero in $L^2$ and its pairing with $|q h|^2$
is unchanged by the symmetries. Only the primary bit and
the whole permanent column at each respective cell need
be measured. By the proof of
\cref{comparison:separation} the primary ranges are single
lines $e(t_D b_D)$, since the primary candidate logarithm
is $O(n^s)=o(n^d)$. At the columns the local ranges $W_B$
satisfy signed ratios with phases $\theta_{\ell,B}$ of
bounded proper type simultaneously for every contrast.
This follows from \cref{lem:bias-cutoff}, retaining every
free common assignment. Alternatively apply separation to
the span enforcing the bounded ratio equations on the
entire column for each fixed contrast. The proof of
the separation lemma uses only nonzero local ranges,
exchangeability and positivity. A marginal span condition can
be applied separately in this joint representation by taking
partial traces of the normalized matrices. Each normalized
local trace is one. By positivity
almost surely the tensor product of the lines and the
$W_B$ lies in the span \eqref{eq:compact:double-dictionary}.
One tests an orthogonal basis of the complement on each
finite patch. All these facts hold simultaneously by
countability.

We show that on the latent law $b$ itself has the product
presentation with
\begin{equation}\label{eq:compact:simultaneous-ratio}
                 b_\ell(y_B)=\theta_{\ell,B}-\eta_B\cdot d_\ell
                   \qquad\text{for the chosen generators and every } B .
\end{equation}
At a column take $0\ne z_B\in W_B$ generic, meaning outside
each of the finitely many $V_\eta$ failing to contain $W_B$.
By \cref{compact:pin-classes} at most one class of the
$V_\eta$ contains it. If such a class exists, choose on it
a linear functional extracting a nonzero character coefficient
of $z_B$ in one of its representations. In any other
description of this same class the character basis is just
permuted. The last conclusion of \cref{compact:pin-classes}
therefore gives \eqref{eq:compact:simultaneous-ratio} for
every compatible term surviving this functional, with the
actual $\eta_B$ of that term. Extend the functional to kill
one uniformly random incompatible class, if there is one.
The zero intersection in \cref{compact:pin-classes} permits
this extension. If there is no compatible class, simply
kill a uniformly random class while keeping a nonzero value
at $z_B$.

Choose independently in every column. On $n$ sites the
number of possible nuisance lists has logarithm $O(n^{s-1})$.
At each incompatible column a list is killed with probability
at least a fixed positive constant. Thus with probability
tending to one all surviving lists are compatible outside
$o(n^s)$ cells. More explicitly, at any fixed positive
error density the union bound is at most
$\exp(O(n^{s-1})-c n^s)$, and one may decrease the density
slowly. Independently at each primary bit kill a uniform
wrong candidate line, if present, while keeping a nonzero
value on the true line. All surviving primary pairs have
$\beta-\beta'=b$ outside $o(n^d)$ cells with probability
tending to one, because the total logarithm of the number
of candidates is $O(n^s)$. There is no term $O(n^r)$ in
this bound. The first derivatives are fixed by the formulas,
even for $r\ge s$.

Some candidate survives all the functionals, since their
product is nonzero on the tensor of the chosen vectors.
Thus the desired presentation is exact outside the two
vanishing error fractions, still with the imposed derivative
condition. Here one can first adjoin the $\theta$ arrays
by the invariant witness convention of \cref{lem:width}.
Indeed the range equations on the local matrices are
closed, the choices of all phase values and formula
coefficients have finite alphabets, and the finite
requirements are hereditary. This also handles cells
where an endpoint is identically zero on the range
and the ratio equation leaves a choice of phase.
On a random fixed-size sublist both errors are
absent with probability tending to one. The latent joint
law on this sublist is unchanged. It follows that the exact
finite equations hold almost surely on every finite patch.
Use compactness and the witness convention of \cref{lem:width}
to adjoin simultaneous presentations. The $\theta$ arrays
and the nuisance terms have bounded proper type. Under
exchangeability use \cref{frame:uniform-symmetric} for their
full symmetric forms if necessary. By
\eqref{eq:compact:simultaneous-ratio}, $\lambda(y)$ has
bounded proper type for every $\lambda\in L$. Now
\cref{compact:double-width} and its extension yield the
claimed bound for $b$. Passing back by the forced Gram
shows $q h$ has the corresponding lower deterministic
span. Indeed the expected squared norm of the orthogonal
complement projection is zero. This argument works at each
fixed finite forcing in the scope of the joint support,
with the same additional fixed marks off the tested patch.

Finally let $\mathcal Z$ be the stable lower field and $P_0$
the simultaneous spectral low projection. The increasing
band approximations show $P_0h\in L^2(\mathcal Z)$. Since
$P_{\mathcal Z}$ commutes with the comparison calculus,
$h-P_{\mathcal Z}h$ is an all-moment vector orthogonal to
the simultaneous spectral low space. By \cref{lem:bypass}
it is orthogonal to the generated simultaneous field.
Commutation of the stable projections gives
$P_{\mathcal D}h=P_{\mathcal Z}P_{\mathcal D}h$ as asserted.
For several lists use the following argument directly on
the all-moment residual. For the first list apply any fixed
positive-band projection. Its image still has all moments
and is orthogonal to the simultaneous spectral low of the
remaining lists. By induction it is killed by the product
of the remaining generated projections. Exhaust the spectral
low of the first list by its bands, using commutation. Thus
after applying the remaining generated projections the residual
is still orthogonal to the spectral low of the first list.
It has all moments, so the first generated projection also
kills it. This proves the assertion about intersections.
\end{proof}

\section{Reduction using the comparison classes}

We give a second form of \cref{lem:strict-product}. Here the
primary span on $O$ and the link spans with prescribed shift
frequencies may be proved separately. In particular there
is no requirement of a primary presentation on $O$ with
these same frequencies. We also give the finite patch
assertion for use before taking a limit on a square.

Fix a finite record $W$ of sites, and write
$\mathcal R=\binom Wr$. For each $X\in E^{\mathcal R}$
consider the following conditions on a vector. At a
fresh $s$-set use the columns of the rows $\mathcal R$
and the pin entries of charges $\sigma_j$. For every
signed displacement $(a,\Delta)$ on the two lists impose
a fixed positive lower comparison band whenever
\begin{equation}\label{eq:compact:compensated}
                   Xa+\sigma(\Delta)=0 .
\end{equation}
Here $Xa=\sum_R X_R a_R$, and unchanged bits are free at
all common assignments. The bounds can depend on $|W|$
and the input dictionaries. Call this finite intersection
the band for $X$. We allow a different positive threshold
for each of the finitely many conditions. Use repeated
generating pins for $E$ as in \cref{lem:star}, or take
the pins to generate just a subgroup $E'$ containing
all the required compensating charges below, with
the same repetitions in that subgroup.
For a finite conditional product the entries used are
common raw entries.

\begin{lemma}[Reduction by classes of masks]\label{compact:strict-gated}
Use two probes on the same space or on a stable relative
square, with ordinary primary spans having groups mapping
onto $G$ and first derivatives factoring through $G$.
Suppose for each finite $W$ the relevant probes split
as finite sums of all-moment vectors in the bands for
$X$ and $Y$ respectively. Consider the resulting products,
with the second factor conjugated, subject to
\[
                    (X-Y)|_A=0
\]
row by row for a subgroup $A\le G$. Apply a simultaneous
positive band projection for free pin contrasts generating
$L\le E'$, with spare pins as in \cref{lem:star}.
An empty list and $L=0$ are allowed. Then their sum is
supported on \eqref{eq:compact:class-test} on $W$ with
\begin{equation}\label{eq:compact:class-order}
                 h_0=|A^\perp|\,|E/L|
                     =\frac{|G|^2}{|A|\,|L|}.
\end{equation}
More precisely, the class test here means the union
of the indicated simultaneous spectral projections.
A fixed positive lower bound can be used in place of
strict positivity, depending only on the stated bounds
and $|W|$. Further commuting projections preserve the
assertion. If one vector with the ordinary product
primary span satisfies these class conditions on every
$W$, it has primary width at most $h_0$ with fixed bounds.

In particular the conclusion of \cref{lem:strict-product}
holds with the following separate supports.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On $O$ use just the stated ordinary primary spans.
\item For every finite record of shifted rows, each full
frequency cut on it has the corresponding link support
\eqref{comparison:primary} with the actual frequencies,
on fresh $s$-sets of $O$, with fixed bounds per record.
\end{enumerate}
Here we use the transfer of \cref{compact:blocks} on one
copy, including \cref{comparison:block}. The pin-band
conclusion on a relative square with $A=0$ needs this
transfer only on each copy separately.
\end{lemma}

\begin{proof}
First work at fixed $W,X,Y$. For every $a$ with
\begin{equation}\label{eq:compact:class-difference}
                  (X-Y)a=0,\qquad Xa\in L ,
\end{equation}
each displacement $(a,\Delta)$ with
$\sigma(\Delta)=-Xa$ is in both lists. The product is
on a positive band for each such comparison. Indeed
multiply the bounded proper spans of both factors for
the two endpoints. The resulting phases are differences
of bounded proper formulas, still of fixed bound on the
fresh sites. In a relative product the same proof uses
the common forcings on the two slots, the one-coordinate
identities holding on each marginal. Use
\cref{lem:bias-cutoff} for the resulting band. This
includes all neutral pin comparisons. Applying the
stated projection imposes the affirmative pin bands
in addition, by commutation.

We spell out why the pure change $a$ is now on a
positive band with every ordinary and pin background
free. At a point of the simultaneous comparison spectrum
use the local unit vectors of \cref{lem:star}. Write $t$
for the ordinary assignment and $n$ for the pin assignment.
The free neutral ratios give
\[
             v(t,n)=e(\eta\cdot n)\,W_t(\sigma(n))
\]
with the same $\eta$ for every $t$, suppressing additional
free arguments. The proof of \eqref{comparison:star-form}
only uses the subgroup generated by the pins at this
step. The further pin ratios imply that $W_t(z+l)$
is a fixed low phase times $W_t(z)$ for each $l\in L$,
independently of $t,z$ and all free arguments. For any
allowed initial $t$ of $a$ use one displacement $\Delta$
of charge $-Xa$ leaving spare pins. By
\eqref{eq:compact:compensated} on the two cuts the product
ratio for $(a,\Delta)$ has bounded proper type. Substituting
the formula gives $W_{t+a}(z-Xa)$ equal to $W_t(z)$ times
a common low phase for every $z$, since the spare pins
realize all starting residues. Remove the increment
$-Xa\in L$ by the preceding pin ratios and restore
$\eta\cdot n$. This proves the free ratio for $a$ alone.
All sums, differences, root choices and paths used here
are among the finite operations of \cref{lem:star}.
The bounds are uniform in the fixed input bounds and
record size, hence give a positive lower threshold by
\cref{lem:bias-cutoff}. If there are no pins and $L=0$,
the free comparison is already in both lists.

Color a subset $S\in\mathcal A_W$ by
\[
          \big((X-Y)\1_S,\ X\1_S\bmod L\big)
                                     \in A^\perp\times(E/L).
\]
Within each color the difference of the indicator lists
satisfies \eqref{eq:compact:class-difference}. Thus the
product satisfies the asserted class condition. There
are finitely many $X,Y$ at each fixed size, so addition
preserves the union of the corresponding spectral
subspaces in the sense of projection to the union of
events. For an ordinary unmarked vector satisfying these
conditions use \cref{compact:class-test} with the
product presentation, on the group $G\times G$ with
the two lifts as above. The primary span of the product
is immediate by multiplication. The same conclusion
applies to its projections commuting with the primary
forcings. This proves the fixed width bound.

For the application to \cref{lem:strict-product} take
$W$ first to be a single additional shift block. Each
full frequency cut has the bands of
\eqref{eq:compact:compensated}, since on the link span
the leading arguments agree at every such displacement.
The error is a bounded proper formula for a fixed list,
so \cref{lem:bias-cutoff} applies. The invariant projection
$P_{I_A}$ kills all pairs except those agreeing on $A$,
and commutes with the class projections. Hence a fixed
simultaneous positive pin band applied to the invariant
product satisfies the class test on $W$. This last
vector is unmarked on the remaining blocks. By
\cref{comparison:block} transfer the class test to a
patch of that size in $O$. This uses one-copy transfer
for the product, including all the finitely many marked
operations defining it by approximation. The width
bound follows as above. Now apply the final
generated-projection argument of \cref{lem:strict-product}.
If finitely many blocks have been marked, work with
additional blocks off them throughout.

For a pin test on a relative square with $A=0$ transfer
a different statement first. On one copy the probe is
in the joint spectral union over $X$ of the bands for
$X$, by summing its cuts on one full additional block.
This is a finite union at each size. Transfer that
membership to an ordinary patch $W$ using
\cref{comparison:block}. There one can split the probe
again, this time by orthogonalizing the finite union
of bands. Thresholds can be decreased to lie in gaps,
so all the pieces have all moments. They obey the same
compensated requirements. Do this on each copy separately
and use the resulting split on the relative square, where
there is no requirement matching the two lists. The
preceding product proof now applies with $A=0$, without
any transfer assertion for the relative square.
\end{proof}

\section{Common zeros against marked rows}

\begin{lemma}[Marked products]\label{compact:marked}
In \cref{compact:strict-gated} one can use pin fields
with the common zeros of \cref{lem:zero-extension} on
a fixed finite list $T$ of additional marked rows against
the fresh $s$-sets. These are actual raw bits, separate
from the pin entries, and are held at zero at both
endpoints. In the one-copy conclusion of
\cref{lem:strict-product} with separate supports, the
witnesses then have the stated smaller primary spans on
the remaining ordinary sites with these same contact
zeros. The conclusion includes the increasing zero
convention on an input with finitely many marked
blocks, using all allowable rows on the marked blocks.
\end{lemma}

\begin{proof}
Enlarge the marks to include the sites of $T$, closing
them under blocks. Take $h=P_{I_A}(u\bar v)$ as in
\cref{lem:strict-product}. We prove the smaller width
bound for $w=q h$, with $q$ a simultaneous positive
band projection on the free pin contrasts with the
additional zeros. Use thresholds in gaps. The vector $w$
has all moments, is unmarked off the fixed marks and
retains the product primary span. All stated primary
spans are for the remaining vertices. It suffices for
the input link identities to hold with the common zeros.

For a finite patch $W$ of additional ordinary sites
use the signed comparisons of
\eqref{eq:compact:class-test}, now with the same
contact zeros on $T$ at every fresh $s$-set used by
the comparison. The vector $w$ belongs to the indicated
spectral union with at most $h_0$ colors from
\eqref{eq:compact:class-order}, using a positive
threshold depending on $|W|$ and the fixed bounds.
Indeed carry out the calculation of
\cref{compact:strict-gated} first on an additional
shift block of this size. The compensation, the neutral
ratios and the removal of the pin increments all take
place on the one subalphabet with the indicated zeros.
The local vectors there still have unit norm. If
an initial comparison leaves these extra bits free,
specialize its ratio, using \cref{lem:bias-cutoff}.
This permits also a union of compatible lists of
common zeros. With the band of $q$ imposed, every
required step has a uniform bound, for the given
size of the record. The calculation gives the spectral
union there. The transfer to $W$ by
\cref{comparison:block} retains these marked bits and
their changes. Thus the assertion holds on $W$.

We justify carefully the deduction of a primary span,
since the zeros just used are part of the comparisons.
Write $U$ for a growing finite list of ordinary sites.
Let $e_U$ prescribe the common zeros at every $s$-set
inside $U$, that is, the bit at $R\cup B$ is zero
for all $R\in T$, $B\in\binom Us$. Form the Gram
\[
               Q_U(i,j)=\E[w[i]\overline{w[j]}\mid e_U]
\]
on the ordinary primary assignments on $\binom Ud$.
Its diagonal is $\|w\|_2^2$ by averaging the simultaneous
raw specifications on disjoint copies of $U$. It is
consistent after trace normalization. Indeed omitting
sites averages the new primary bits at common values,
and each additional contact specification involves at
least one omitted site. With the retained sites fixed,
average the normalized indicator of all these extra
contact specifications on disjoint placements of the
omitted sites. These indicators are independent of each
other with mean one, so the averages converge to one
in $L^2$. The remaining marked pairing is the same
at every placement. This gives exactly the smaller Gram.

As in \cref{lem:gram-domination}, these exchangeable
Grams admit the pure phase representation on the
product dictionary. More explicitly, use measurements
on the trace-normalized matrices, the product-matrix
argument of \cref{comparison:local-matrices}, and
\cref{comparison:separation} on the primary span.
The logarithmic size is $O(|U|^s)$. Denote the phase
law by $\mu$, of total mass $\|w\|_2^2$. We can
assume this mass positive. For the fixed $W$ split
the spectral union above into disjoint parts by the
first successful coloring. The parts use commuting
orthogonal projections $P_j$, with marks on $W$ in
addition to the original marks. They commute with
the primary settings and with all the contact
indicators on fixed finite sets. Thus on $U\supseteq W$
the Gram $Q_U$ is the sum of the corresponding
positive Grams for $P_j w$. The summands are consistent
on this cofinal family by the same argument for omitting
sites, always keeping $W$. They are dominated by $Q_U$.
By the measurement proof of \cref{lem:gram-domination}
they have phase submeasures summing to $\mu$. Indeed
partial trace defines them on the smaller lists too,
and the proof for dominated Grams requires symmetry
only of the original law. Each submeasure is
exchangeable off $W$.

In the submeasure for any part, every signed difference
$a$ required by its coloring gives a link $\alpha_a$
of bounded proper type on the remaining sites off $W$.
For this assertion \cref{lem:bias-cutoff} gives the
forced proper span at the prescribed endpoints on
every fresh finite list. Imposing the other zeros of
$e_U$ and the additional common assignments in that
Gram is a further finite restriction of positive
conditional probability. The link Gram of the part,
obtained by restricting $Q_U$ for $P_j w$ to these
endpoints, therefore has that span. In its phase
representation the common assignments cancel. Apply
\cref{comparison:separation} on the exchangeable
remaining sites to obtain the asserted bound on
$\alpha_a$ itself. The bound is uniform for each
fixed $|W|$.

Thus under $\mu$ almost surely every $W$ has a coloring
with these proper bounds for the signed differences.
Adjoin the exchangeable product presentations. The
uniform argument in \cref{compact:class-test} applies
directly, since it used the positive thresholds only
to obtain these proper bounds. In particular for $s=1$
the filling argument uses exchangeability of $\mu$
before the split into submeasures. We obtain width at
most $h_0$ with fixed bounds. Positivity in each $Q_U$
gives the deterministic primary span on $e_U$.

For the generated projections take the stable lower
field including these witnesses with the indicated
contact requirements, at all placements and fixed
translates, as well as the raw entries. Use the last
paragraph of \cref{lem:strict-product} verbatim to pass
from the positive bands to this field. A finite change
in a generator is kept among its marks, and contact
requirements against the remaining vertices are the
same zeros. For the increasing zero convention apply
\cref{lem:zero-extension} to $h$ before using the
finite list. This proves the assertion.
\end{proof}

\begin{corollary}[Width on a relative square]\label{compact:pair-width}
Let $p$ have the joint support
\eqref{eq:compact:joint-dictionary}, and work over a stable
base with common raw entries on a relative square. Write
$F=p\otimes\bar p$. Either of the following projections $H$
of $F$ has a primary span of width strictly less than $|G|^2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A fixed positive band of a free permanent pin
comparison of nonzero charge $b$, with the specified spare
representatives on the unused pins. The width bound is
$|G|^2/\operatorname{ord}(b)$.
\item Projection to invariance under diagonal shifts by
a subgroup $A\ne0$ on the shifted rows. The width bound
is $|G|^2/|A|$.
\end{enumerate}
Here $A$ is a subgroup in the group $G$ of the presentation.
It is enough to use commuting physical lifts which realize
these shifts on the active probes. The conclusion holds also
for the prescribed comparisons of
\cref{lem:prescribed-comparisons}, on every complete test.
All additional common inputs and dummy offsets on a finite
test are permitted under the same support hypotheses.
\end{corollary}

\begin{proof}
On the ordinary system use the band part of
\cref{lem:strict-product} with the two factors on the
two coordinates. They use the same raw entries.
In (i) take $A=0$ and $L=\langle b\rangle$. No condition
on the difference of the frequency lists is needed.
In (ii) take the empty list, $L=0$. Only the primary
part of that argument is needed. In the block version of
(ii) one uses transfer on the relative square, or its
conclusion for the forced product span. This requires that
the indicated square has that transfer, in addition to the
one-copy hypotheses. It suffices to have equality of the
conditional square laws on the finite tests being used.
In (i) no shifted rows are used for the conclusion on $O$.

Here are the details for prescribed comparisons. The
projections commute with the finite common settings used
in the support conditions, by taking fresh placements
off those settings. In (i) therefore retain the product
span \eqref{eq:compact:double-dictionary}. In particular
one may expand in the two separate frequency lists first
and forget those lists. On the pin columns, use the
stronger span in \cref{lem:bias-cutoff}(ii) for $H$ on
the prescribed tests. In fact in the proof of
\cref{lem:prescribed-comparisons} take the full pin
alphabet at each fresh $s$-set. All its entries not
changed by the specified contrast are free. The
comparison of the two endpoints averages their common
bits, so the local unit ratio in \eqref{comparison:ratio}
is the same for every such assignment. In (ii) use
the product span on the primary bits. On any complete
patch average over the diagonal shifts of $A$ at all
its $r$-sets. This leaves $H$ unchanged and retains
exactly terms with $(X-X')|_A=0$ there. The same
calculation uses any lifts realizing the indicated
translations on the two separate probes. Thus the
finite product spans for $H$ have the required
derivative condition also in this setting.

Take the forced Gram of $H$ on these complete patches,
using the conditional raw law of the prescriptions on
proper entries and of the binary alphabet at the primary
entries. In (i) include the free columns. The normalized
Grams on increasing patches are consistent under partial
trace followed by deletion of the omitted sites.
Indeed the entries involving an omitted site are then
common. After averaging the measured inputs at those
entries, the further raw prescriptions involving the
omitted sites can be erased by averaging their normalized
indicators over disjoint placements of the omitted sites.
These averages converge to one in $L^2$, since the input
law is a product and each such entry involves a moved
site. The forced vectors left in the pairing are unmarked
off the retained sites, with all moments. This argument
also gives the common diagonal and the normalization.
The remaining unprescribed inputs can be kept at their
raw values. The product-matrix and separation argument
of \cref{lem:strict-product} now applies to these Grams.
In (i) it gives a presentation with
$b(\pi k-\pi k')$ proper. In (ii) it gives the presentation
with the stated derivative condition by using the
functionals on the primary entries alone. In both cases
\cref{compact:double-width} and its quotient version
give the stated bounds on the Gram, hence on the actual
vectors by positivity. The identities hold after every
fixed finite common prescription of positive probability
and under common shifts because the latter commute with
the tested primary entries. No variation of the pin
alphabet is required to conclude the primary width bound.
In the prescribed version of (ii) without transfer the
diagonal shifts on the complete patch itself are required.
\end{proof}

\section{Thinning estimates on two spaces}

Let $I$ be as in \cref{compact:blocks}, with $V$ an
increasing exhaustion by the rows of finitely many whole
blocks. The same statements hold for all $r$-rows of an
ordinary infinite set with an exhaustion by complete patches. Use simultaneous shifts by the discrete direct
sum $G^{(I)}$. For a subgroup $A\le G$ and $W\subset I$
finite write $I_{A,W}$ for the invariant field under $A^W$.
On a square with diagonal action write $J_{A,W}$ for its
invariant projection. A superscript on a spectral indicator
will be omitted when its space is clear. Write $v$ for the
$E^I$-valued spectral frequency on the space in question,
and for $a\in G$ put
\[
                 w_a(W)=\#\{R\in W:v_R(a)\ne0\}.
\]
We use the same notation for this function on the spectra
on different spaces. In particular on a product of cuts
with opposite signs the frequency is the difference of
the two cut labels.

\begin{lemma}\label{lem:mask-thinning}
Let $g\in L^4$ be unmarked on the given sites, with the
block symmetries above or the ordinary order-spreadable
or exchangeable shift laws. Fix $a\in G$
and a positive integer $K$.
\begin{enumerate}
\item On the original space, give the $R\in V$ independent
shift coefficients $t_R$ with a fixed law containing zero
in its support. Then
\[
  \E_t\left\|\1_{\{1\le w_a(V)\le K\}}\,
                       (\bar g\,U_t g)\right\|_2^2\longrightarrow0 .
\]
\item On a relatively independent square over a shift-stable
field $\mathcal D$, take $F_t=g\otimes\overline{U_t g}$,
$t$ uniform in $A^V$. Then
\begin{equation}\label{eq:compact:mask-prefix}
 \lim_{V_0\uparrow I}\ \sup_{V\supseteq V_0}
   \E_t\left\|\1_{\{w_a(V_0)\le K,\ w_a(V\setminus V_0)>0\}}\,
                               F_t\right\|_2^2=0
\end{equation}
along the exhaustion. If the relative law is also unmarked
and has the same symmetries on the given sites, then
\[
      \E_t\left\|\1_{\{1\le w_a(V)\le K\}}F_t\right\|_2^2
                   \longrightarrow0 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Put $C=\langle a\rangle$. For (i) denote the shift law by
$\nu$ and the subgroup generated by its support by $A$.
For $W\subseteq V$ define
\[
     B(\nu,V,W)=\E_{t\sim\nu^V}
               \|P_{I_{C,W}}(\bar g\,U_t g)\|_2^2 .
\]
This is the diagonal $U_t$ correlation of $g\otimes\bar g$
on the relative square over $I_{C,W}$, averaged in $t$.
Let $B_0(R,W)$ denote the same expression with uniform
$A$ coefficients on $R\subseteq V$, zero elsewhere.
It decreases as $R$ increases by the diagonal projection
description, and as $W$ increases by the original one.

When $A$ is nontrivial put
$\rho=\max_{\chi\ne0}|\widehat\nu(\chi)|$ on $\widehat A$.
This is less than one since zero is in the support and the
support generates $A$. Retain each member of $V$ independently
with probability $1-\rho$ to form $R$. On a diagonal spectral
frequency nonzero in $j$ places on restriction to $A^V$,
the modulus of the averaging multiplier is at most $\rho^j$,
whereas the thinned subgroup multiplier averages to $\rho^j$.
At $j=0$ all multipliers are one. The spectral theorem gives
\[
 |B(\nu,V,W)-B_0(V,W)|
       \le \E_R B_0(R,W)-B_0(V,W).
\]
For $A$ trivial the same assertion holds with $R=V$.

Take $W=V$ or an independent half thinning. The right side
tends to zero, also after averaging in $W$. In fact every
average of the $B_0$ here tends to the infimum of the
complete-patch diagonal values. For the upper bound, the
intersection of the two thinnings contains all rows on
some fixed-size patch with probability tending to one,
by trying on many disjoint vertex sets. In the block
setting fix any finite list of whole blocks and try on
disjoint replicas of the list, all available eventually
along the exhaustion. Its value is then
bounded above by the value on that fixed-size patch, by
monotonicity and the symmetry. The values have a common
bound by the fourth moment. Thus
$\E_W B(\nu,V,W)-B(\nu,V,V)\to0$ for half thinning.
This difference is at least $2^{-K}$ times the expression
in (i), since all the at most $K$ nonzero positions can
be missed.

For (ii) use
\begin{align*}
       D(W,V)
       &=\E_{t\in A^V}\|J_{C,W} F_t\|_2^2\\
       &=\E_{z\in C^W}
               \|P_{I_{A,V}}P_{\mathcal D}((U_z g)\bar g)\|_2^2 .
\end{align*}
Indeed at fixed $z$ the correlation on the square is the
ordinary correlation of $P_{\mathcal D}((U_z g)\bar g)$
against its $U_t$ translate, by relative independence.
Thus $D$ decreases separately in both sets. Use one common
half thinning and denote the retained part of a set $V$
by $W(V)$. The expectation of
\[
                      D(W(V_0),V)-D(W(V),V)
\]
dominates $2^{-K-1}$ times the expression under the supremum
in \eqref{eq:compact:mask-prefix}. This follows by missing all
prefix defects and retaining one specified later defect.
The expectation is bounded by the decrease of the
nonincreasing sequence $\E D(W(V),V)$ from $V_0$ to $V$.
This proves \eqref{eq:compact:mask-prefix}. Under the symmetry
in (ii), $\E D(W(V),V)$ and $D(V,V)$ have the same limit by
the complete-patch argument in (i). Their difference gives
the last conclusion by the same $2^{-K}$ estimate.
\end{proof}

\section{Collisions of frequency lists}

We give the two-frequency form of the local comparison.
Write $l=\exp(E)$, and $V$ for a finite list of ordinary
$r$-rows. At a fresh $s$-set use all the columns on $V,N$.
Denote the ordinary bits by $t$ and the permanent bits by
$n$. The local range of a two-slot product with respective
frequency cuts $X,X'$ and conjugation in the second slot
consists of functions
\begin{equation}\label{eq:compact:two-arg}
  e(\eta_V\cdot t+\eta_N\cdot n)
                  H(Xt+\sigma(n), vt),\qquad v=X-X' .
\end{equation}
Here $H$ may depend on the function. This is
\cref{lem:local-range}. The entries of $\eta$ across fresh
sets have a uniform proper bound per entry, independent
of $V$. When two probes have different primary coefficient
groups over $G$, the pair of arguments in the formula uses
their common quotient $G$ and its dual as above.

\begin{lemma}\label{compact:collision}
Suppose the same joint spectral point carries two such
products with lists $X,\widetilde X$ in their first slots
and the same $v$. Let $c$ be a Boolean column of bounded
support on $V$ with
\[
            vc=0,\qquad
            v\{0,1\}^{V\setminus\operatorname{supp}c}
                 =v\{0,1\}^{V}.
\]
Every available free pin contrast of charge
$b=(\widetilde X-X)c$ is low at that point, in a positive
band depending only on the dictionaries, the permanent
list and the bound on $|\operatorname{supp}c|$.
\end{lemma}

\begin{proof}
Use both descriptions of the same local ranges in the
joint comparison calculus. Write the second nuisance as
$\zeta$. At each cell restrict to $t=0$. The restricted
range is nonzero because the local matrix has diagonal one.
Thus by \cref{compact:pin-classes}
$(\zeta_N-\eta_N)\cdot n=\sigma(n)(a)$ for some $a\in G$.
Absorb this character into the second function and subtract
$\widetilde X_R(a)$ from the coefficient $\zeta_{V,R}$.
These corrected nuisance entries still have bounded proper
type, since evaluation on each of the generators is a
difference of nuisance entries and $E$ is fixed. For all
$z\in E$ and $t$ we therefore have
\[
        H(z,vt)=e((\zeta_V-\eta_V)\cdot t)\,
              \widetilde H(z+(\widetilde X-X)t,vt)
\]
with the corrected notation. Compare the equations with
the support of $c$ set to zero and to one. Both second
arguments are the same and cover all attainable values.
The equations give a constant ratio for $H(z+b,w)$ to
$H(z,w)$, namely the equation with coefficient
$e(-(\zeta_V-\eta_V)\cdot c)$, including at zeros. Restoring
the original pin nuisance gives the free ratio with phase
$\eta_N\cdot d_\ell-(\zeta_V-\eta_V)\cdot c$ at every
contrast with charge $b$. It has the required uniform
proper bound. Apply \cref{lem:bias-cutoff}.
\end{proof}

\begin{corollary}\label{compact:bounded-lists}
Fix one available free contrast for each nonzero $b\in E$.
At a joint spectral point let $L\le E$ contain every $b$
whose contrast is in the bounded positive band of
\cref{compact:collision} for support size at most
$1+l|E|$. Suppose every value in $v$ occurs at least
$K_0=3l+3$ times. The number of lists $X\bmod L$ compatible
with the spectral point is at most $|E|^{|E|}$.
\end{corollary}

\begin{proof}
Subtract one possible list. The difference modulo $L$ is
constant on each class of equal $v_R$. Indeed every $l$-subset
of a class gives an allowed zero-sum column, since the remaining
copies still realize its cyclic subgroup. Compare two such
subsets differing in one entry. Next every relation among the
occurring values of $v$ can be checked with multiplicities
between zero and $l-1$. Again the remaining copies realize
the full subgroup and \cref{compact:collision} applies.
Thus the difference is obtained by applying one homomorphism
from the span of the values of $v$ to $E/L$, giving the bound.
\end{proof}

\section{The fourth moment test}

For later reference write $P_\lambda^{A,V}$ for the finite
frequency projections along $A^V$. For any $h\in L^4$,
with $I_A$ using the full indicated row set,
\begin{equation}\label{eq:compact:fourth-atom}
 \lim_V\sum_\lambda\|P_\lambda^{A,V}h\|_4^4
   =\lim_V\sum_\lambda
          \|P_{I_A}|P_\lambda^{A,V}h|^2\|_2^2 .
\end{equation}
The second sum decreases by prefix refinement. Indeed
invariant projection kills all cross terms of distinct
refined labels, so the nonnegative cylinder masses add.
The right side is the expected sum of squares of the atomic
masses of this conditional spectral measure, by decreasing
the event of prefix equality to equality. We call its
positivity the presence of an \emph{absolute $A$ atom}.
This includes atoms with locations depending on $I_A$.

For the equality, Jensen gives one inequality. For the other
keep a smaller prefix $W\subset V$ and group the frequencies
in the first sum by their restriction to $W$. Then
\[
       \sum_{\lambda|_W=\rho}|P_\lambda^{A,V}h|^2
                   =P_{I_{A,V}}|P_\rho^{A,W}h|^2 .
\]
The sum of squares of the terms is at most the square of
the sum. Integrate, sum in $\rho$, let $V$ exhaust and then
let $W$ exhaust. This proves \eqref{eq:compact:fourth-atom}.
Absence of an atom passes to conditional projections commuting
with these shifts, and to bounded finite settings commuting
with them, by the first sum. It also passes to sums of
finitely many such inputs and to $L^2$ limits with finite
fourth moment. For the latter assertion the square root of
the conditional spectral measure of any prefix set satisfies
the triangle inequality by conditional Cauchy--Schwarz. It
does so on all Borel sets simultaneously for almost every
conditioning point by extending the positive two-vector
measure from cylinders. In particular the mass on the
countable atomic set for the limit vector is bounded by
the total conditional spectral mass of its difference
from each approximant. Integration and $L^2$ convergence
give the result.

% --- compact0c ---
\chapter[Diagonal kernels]{Diagonal kernels and products on the original space}
\label{compact:swap-ch}

\section{The alternative to mask mixing}

We use the two levels of comparison of \cref{compact:operators}.
In particular take the mask rows $I$ on a color of
blocks as in \cref{compact:blocks}, with arbitrarily many
copies of every size, and the ordinary pool $O$ off those
blocks for fresh tests. On the one-copy space assume the
stated symmetries off finite marks and the joint primary and
pin support \eqref{eq:compact:joint-dictionary} for a probe
$f$ in all finite $L^p$, or the separate primary and
link supports of \cref{compact:strict-gated} with uniform
proper bounds per coordinate on the links. In the latter
case use \eqref{comparison:primary} on every finite
list of mask rows with its true frequencies for all
the local column calculations below. The marks include the permanent list,
with a fixed representation by a free contrast for every
nonzero $b\in E$. We may use all the extra free contrasts
needed for the indicated pin factors. These include a fixed
finite list generating $0\ne B\le E$, possibly with neutral
comparisons. Use a list containing some nonzero charge.
Take
\[
    D=D_B^\circ,\qquad \Gamma=\Omega^2_D,\qquad
    \mathcal B=\mathcal B_B^\circ
\]
on one copy and on the square as in that chapter. Write $M_B$
for the simultaneous free positive bias operator on $\Gamma$,
$J_A$ for projection onto diagonal $U_A$ invariance on $I$,
and $F=f\otimes\bar f$. The unmarkedness assumptions concern
the remaining blocks of each size and the ordinary sites off
the fixed marks. Fixed reserve labels in distinct earlier
marks are permitted.

\begin{theorem}\label{compact:swap}
Suppose for a nonzero $A\le G$ one has
\begin{equation}\label{eq:compact:swap-positive}
                       M_B J_A F\ne0 .
\end{equation}
Enlarge $A$ to be maximal with this property. Then at least
one of the following holds.
\begin{enumerate}
\item $B\subseteq A^\perp$ and $f$ has an absolute $A$ atom
on the mask color.
\item There is a stable lower field $\mathcal Z$ on the
ordinary system and a free pin contrast of nonzero charge
$b$ for which the signed rectangular bias on
$\Omega^2_{\mathcal Z}$ has positive limit on $F$.
In particular a bounded positive band gives an all-moment
kernel of nonzero pairing with $F$, with a bounded proper
auxiliary span in this contrast. One may use a field
generated by finitely marked lower probes and the raw data.
\end{enumerate}
The second conclusion includes positivity of the rectangular
tests on arbitrary fixed finite pools, uniformly in their
size. Increasing the stable base preserves this lower bound
on the same finite endpoint tests.
\end{theorem}

The proof first projects $f$ to a module adapted to $A$.
For the projected probe $g$ we shall lower products of the
form
\[
                  P_{D\cap I_A}(g[z_1]\overline{g[z_0]})
\]
for fixed endpoint settings $z_1,z_0$ off the mask sites.
A separate argument will give positive rectangular averages
of their squared norms. The formula equating such a norm
directly with the test in \eqref{eq:compact:swap-positive}
would put the $A$ translation on the wrong slots.

\section[The invariant direction]{A projection adapted to the invariant direction}

In \cref{compact:module} impose on each of the generating
projections the additional condition of diagonal invariance
under $U_A$. Write $R_A$ for the resulting one-copy
projection and $\mathcal C$ for its field. For clarity,
this is still a module over all of $D$, not just over
its invariant part. In fact the proof of that lemma applies.
The adjoint and composition keep the additional invariance.
Conditional spectral bands are restricted only by levels
of the invariant conditional Hilbert--Schmidt norm. Finite
joins and the support projections of pointwise products keep
the same invariance. Thus the bounded-rank family still yields
a conditional projection containing $D$. The module is
stable under shifts, common raw changes and the symmetries
of the colors. Each of these operations and its inverse
transports the generating family into itself. We may approximate
any member of the module in $L^2$ by applying a single
invariant bounded-rank projection to it, by taking finite
joins.

Set $g=R_A f$. It can be computed on the intrinsic stable
trajectory of $f$, with the required raw entries. In fact
$P_{\mathcal B}J_A F=J_A P_{\mathcal B}F$ is positive and
invariant. For its conditional support projection $S$, each
kernel $(1-S)Q(1-S)$ in the proof of \cref{compact:module}
with invariant $Q$ is itself invariant. The same trace test
therefore gives $g=S f$. All projections and conditional
integrations in this formula restrict to the trajectory by
\cref{lem:stable-powers}, first for every finite comparison
and shift window and then by strong convergence. In particular
the formula does not require the rest of the ambient system
to consist of probes with the stated identities.

Then $g$ has all moments and satisfies the
same joint linear spans as $f$. It is unmarked off the
original marks on one copy by the color argument of
\cref{compact:operators}. We have
\begin{align}
                     g&\ne0, \label{eq:compact:g-nonzero}\\
           J_{A'}(g\otimes\bar g)&=0\qquad(A'\supsetneq A).
                                      \label{eq:compact:maximal}
\end{align}
Indeed the positive operator $M_B$ commutes with $J_A$,
so \eqref{eq:compact:swap-positive} gives strict positivity
of $\langle M_B J_A F,F\rangle$. The first kernel in this
pairing belongs to $L^2(\mathcal B)$ and is invariant under
$A$. Its ranges and those of its adjoint are therefore in
the module, by taking spectral bands of the products with
its adjoint. The pairing is unchanged on replacing $F$ in
the second entry by $g\otimes\bar g$. For $A'\supsetneq A$,
$M_B J_{A'}F=0$ by maximality. The invariant kernel is
all-moment and unmarked in the mask color, so
\eqref{eq:compact:bypass} gives $P_{\mathcal B}J_{A'}F=0$.
The kernel $J_{A'} F$ is positive on each conditional Hilbert
space. Its integrated trace pairing with every generating
projection is zero. It therefore annihilates their ranges.
Projecting on both sides to the module and using commutation
with shifts gives \eqref{eq:compact:maximal}. In particular
these conclusions use the universal module, without any
single choice of a maximal eigenvalue.

\section{Projecting an endpoint product}

Fix a finite endpoint pattern $z$ on the pin columns, using
ordinary sites in $O$. Use the notation
\[
       u=g[z_1],\quad w=g[z_0],\quad h=u\bar w,\quad
       h_0=P_{D\cap I_A}h,\quad C=A^\perp .
\]
A setting is a common raw forcing, so its norm on every
fixed $L^p$ is finite. It commutes with all the mask shifts
and preserves $\mathcal C$. Thus $u,w$ belong to the module.
The one-copy color observation and \cref{lem:zero-extension}
identify $h_0$ with the free generated projection of
$P_{I_A}h$. The latter vector is invariant under the
$A$ shifts on all the remaining blocks, by permutations
of blocks of each size separately. The sites in $z$ count
among the marks. The inputs to the strict reduction on $O$
are obtained from a whole additional block by the transfer of
\cref{compact:blocks}. For separate supports use
\cref{compact:strict-gated} in each strict product reduction. The statement applies to every fixed
endpoint pattern of any available contrast.

For each nonzero $c\in E$ use the one-copy generated low
field of its chosen free contrast. Apply the commuting
projections to these fields and their complements as a
finite orthogonal partition of $h_0$. Write $P_*$ for
one such pattern of projections including $P_{D\cap I_A}$,
and $h_*=P_*h$. Let $L$ be generated by $B$ and the
charges where the affirmative projection was used. If
$|L|>|C|$, \cref{lem:strict-product} shows $h_*$ is
lower measurable. In detail expand the negative
projections by subtraction. Each term then uses an
intersection of affirmative fields, and increasing $L$
only improves the strict bound. All these computations
on $h$ use the free one-copy projections, since the
vectors remain unmarked on the mask blocks. They give lower witnesses
on fresh ordinary sites of $O$ off the finite marks.

For every $L$ there is the following inequality, with
$T=L^\perp\le G$ and $V$ exhausting the mask rows:
\begin{equation}\label{eq:compact:swap-bessel}
       \|h_*\|_2^2\le |E|^{|E|}
         \liminf_V \E_{t\in T^V}
              \|P_{D\cap I_A}((U_t u)\bar w)\|_2^2 .
\end{equation}
To prove it, split $u,w$ on $V$ into full finite $U$
frequency cuts with respective lists $X,X'$. On the
resulting product the frequency is $v=X-X'$. Use the
joint spectral calculus of the full columns on $V$ and
the pins, together with those finite frequency projections
on the product. A negative field projection at a charge
$c$ removes all spectral low for that contrast. All these
projections preserve the two-slot local range conditions
by commutation. On the event that every occurring value in
$v$ occurs at least $K_0$ times, apply
\cref{compact:bounded-lists}. On each joint spectral fiber
at most $|E|^{|E|}$ different lists $X\bmod L$ contribute.
Group the summands for each such list before using
Cauchy--Schwarz. The sum of their squared norms is the
Parseval average in $t\in T^V$, since two lists have the
same character there exactly when they agree modulo $L$.
This proves the bound for the indicated part of the left
side, initially with $P_*$ on the right. Dropping the
additional projections increases the right side.

Only the fixed vector $h_*$ on the left needs the preceding
multiplicity event. On its spectral law every label ever
occurring on a mask row occurs infinitely often almost
surely. For any particular row include it in a sequence of
disjoint replicas of its entire block of the same size.
Their label sequence is exchangeable,
so the probability that a given occurrence is one of
finitely many is zero, by averaging its indicator over
the sequence. Use countability of the rows and labels.
The same argument works with the finite endpoint marks
fixed off the mask color. Thus the exceptional mass tends
to zero, which proves \eqref{eq:compact:swap-bessel}.

\section{Interchanging the two sets of shifts}

Suppose $h_*\ne0$. For any fixed finite $A$ window $W$
replace $I_A$ in \eqref{eq:compact:swap-bessel} by the
larger $I_{A,W}$. The enlarged average is exactly
\begin{equation}\label{eq:compact:swap-transpose}
       \E_{a\in A^W}\left\langle
           J_{T,V}(u\otimes\overline{U_a u}),
                        w\otimes\overline{U_a w}\right\rangle_{\Gamma}.
\end{equation}
Indeed at fixed $t$ the squared norm after the two
projections is the average of the correlation of
$P_D((U_t u)\bar w)$ with its $U_a$ translate. Disintegrate
over $D$, using the first product in one slot and the
conjugated translated product in the other. This gives
\eqref{eq:compact:swap-transpose} including the order of
the four factors.

Let $V$ exhaust with $W$ fixed. Strong convergence of the
diagonal projections and Cauchy--Schwarz now give
\begin{equation}\label{eq:compact:swap-cor}
          \liminf_W \E_{a\in A^W}
                    \|J_T(u\otimes\overline{U_a u})\|_2^2>0 ,
\end{equation}
since $\|w\otimes\overline{U_a w}\|_2\le\|w\|_4^2$.
We claim this implies
\begin{equation}\label{eq:compact:swap-claim}
                       J_{A+T}(u\otimes\bar u)\ne0 .
\end{equation}
Put $H=J_T(u\otimes\bar u)$,
$H_a=U_a^\Delta H$ and $R_a=J_T(u\otimes\overline{U_a u})$.
The block kernel with diagonals $H,H_a$ and upper
off-diagonal entry $R_a$ is positive. This follows by
averaging simultaneous translates of a positive block
kernel and taking the conditional Hilbert--Schmidt limit.

Suppose $J_AH=0$. Let $Q$ be a bounded conditional rank
projection of the module defining $R_A$. Since $Q$ is
invariant, $\langle H_a,Q\rangle=0$ for all $a$. Thus
$H_a Q=0$ almost surely by positivity. The positive block
inequality then gives $R_aQ=0$. This holds for every such
$Q$, and $U_a u$ belongs to the module. Hence
$R_a(U_a u)=0$ conditionally almost surely. For instance
approximate $U_a u$ by its projections as above, pass to
a subsequence converging in conditional norm and use
boundedness of $R_a$ as an operator on each fiber.
Integrate against $u$. The resulting pairing is
$\langle R_a,u\otimes\overline{U_a u}\rangle
=\|R_a\|_2^2$, up to conjugation. This contradicts
\eqref{eq:compact:swap-cor} and proves
\eqref{eq:compact:swap-claim}.

As $u$ is a fixed common setting of $g$ off the mask
color, the diagonal setting commutes with $J_{A+T}$.
Consequently \eqref{eq:compact:maximal} forces $T\le A$,
that is, $C\le L$. Only $L=C$ can therefore occur on
a nonzero piece with $|L|\le |C|$.

In that case $T=A$. Drop $D$ in \eqref{eq:compact:swap-bessel}
and cut both $u,w$ at the $A^V$ frequencies $\lambda$.
Projection onto $I_A$ requires equal finite frequencies.
Parseval in $t$ and Cauchy--Schwarz give
\begin{align*}
 \E_{t\in A^V}\|P_{I_A}((U_t u)\bar w)\|_2^2
   &\le \sum_\lambda\|u_\lambda\bar w_\lambda\|_2^2\\
   &\le \left(\sum_\lambda\|u_\lambda\|_4^4
                        \sum_\lambda\|w_\lambda\|_4^4\right)^{1/2}.
\end{align*}
A positive lower limit gives an absolute $A$ atom of $f$
by \eqref{eq:compact:fourth-atom}, since each endpoint
is obtained by a commuting conditional projection and
a fixed finite setting. Here $B\subseteq L=C$. We have
proved that unless the first alternative of
\cref{compact:swap} holds, every $h_0$ above is lower
measurable.

\section{Finding a fixed free contrast}

The remaining work is to obtain a positive averaged score
for some of these endpoint products. Put
$F_t=g\otimes\overline{U_t g}$ on $\Gamma$. We first show
\begin{equation}\label{eq:compact:swap-visible}
     \liminf_V\E_{t\in A^V}\|P_{\mathcal B}F_t\|_2^2>0 .
\end{equation}
Take a generating invariant projection $Q$ with $Qg\ne0$,
of conditional rank at most $m$. Put $w=Qg$. The conditional
pairing of $F_t$ with $Q$ is
$\langle w,U_t w\rangle_D$ up to conjugation, since $Q$
commutes with the shifts. It is unchanged by $P_{\mathcal B}$
because $\mathcal B$ contains $D$. Its squared norm is bounded
by $m\|P_{\mathcal B}F_t\|_2^2$ after integration. The
average of its squared norm tends to
$\|J_A(w\otimes\bar w)\|_2^2$ by relative independence.
This is positive, as the invariant kernel $Q$ has pairing
$\|w\|_2^2$ with $w\otimes\bar w$. This proves
\eqref{eq:compact:swap-visible}.

Take a list of free pin contrasts on $\Gamma$ consisting
of one fixed nonzero charge from the defining list for $B$
and a representative of each $b\notin C$, all with spare
pins. Let $L_j$ be an increasing union of bounded positive
bands on this list, with thresholds decreasing through
gaps to zero. Thus each $L_j$ is the projection onto the
union of these spectral events at its thresholds. Its
limit is the union of the free low events on the list.
We claim that for some $j$
\begin{equation}\label{eq:compact:swap-band}
                \limsup_V \E_{t\in A^V}\|L_j F_t\|_2^2>0 .
\end{equation}
The use of free contrasts here is important. A bound at
one fixed forced background would introduce endpoint marks
among the rows of the shift action.

Choose $j_0$ large enough to contain the uniform bands of
\cref{compact:collision} for $1+l|E|$ changed bits on the
indicated charges, and put $O'=1-L_{j_0}$. Fix a prefix
$V_0$ consisting of all rows on finitely many whole
mask blocks.
For the diagonal spectral label $v$ on $\Gamma$ let $W(v)$
be the subgroup of $E$ generated by the values of $v$
occurring at least $K_0$ times on $V_0$. Define the
spectral projections
\[
         G_V=\1_{\{v_R\in W(v)\ (R\in V)\}},\qquad
                   G_\infty=\inf_{V\supseteq V_0}G_V .
\]
The projection $G_\infty$ preserves all moments. Split it
according to the finitely many exact prefix $v$ lists.
On each list the imposed condition is diagonal invariance
under all shifts on $I$ in the annihilator of its fixed
subgroup, a conditional expectation.

Split the second factor of $F_t$ according to its prefix
$A^{V_0}$ frequency $p$. Denote the resulting kernels by
$F_t^p$. These are defined by cutting on one copy before
taking the product. On $O'G_V$ we have the following
identification. In the full cuts $X,X'$ of the two slots
over $V$, the second-slot list $X'|_A$ is determined by $p$
and the joint spectral point. Indeed two compatible pairs
there have the same $v=X-X'$. Suppose their second lists
agree modulo $C$ on $V_0$ and disagree modulo $C$ at $R$.
Take $R$ and at most $(l-1)|E|$ of the frequent prefix rows
to get a Boolean displacement $c$ with $vc=0$. All values
in $V$ belong to $W(v)$, and the remaining prefix copies
still realize $W(v)$. Now $(\widetilde X-X)c\notin C$.
By \cref{compact:collision} the spectral point belongs to
a band excluded by $O'$, a contradiction.

In particular on this spectral part $F_t^p$ is $F_0^p$
times a unit-modulus spectral multiplier, commuting with
$P_{\mathcal B}$. More precisely the refined summands
with different second-slot $A$ lists have disjoint spectral
supports within each $p$, and a fixed list receives a single
unit scalar under translation. These supports are taken in
the algebra of the full finite-row comparisons and the
diagonal frequency cuts. All the stable projections in use
commute with that algebra. For every further joint spectral
projection $Q\le O'G_V$, Parseval over the refined second
labels gives
\begin{equation}\label{eq:compact:swap-parseval}
                 \E_{t\in A^V}\|QF_t\|_2^2
                           =\sum_p\|QF_0^p\|_2^2 .
\end{equation}
This uses disjointness within each $p$ and character
orthogonality between the different $p$.

Suppose \eqref{eq:compact:swap-band} fails for every $j$.
With $Q=O' G_\infty L_j$ it follows that each fixed vector
\[
                           H_p=O'G_\infty F_0^p
\]
is orthogonal to all the indicated free low events. We
need orthogonality to $\mathcal B$ on the enlarged square.
We give the extra argument for this step, since $H_p$ can
have marks on the mask blocks.

For each fixed $a\in G$ and positive integer $K$, use
\eqref{eq:compact:swap-parseval} with
$Q=O'G_\infty\1_{\{1\le w_a(V)\le K\}}$. The last part
of \cref{lem:mask-thinning} gives
\begin{equation}\label{eq:compact:swap-sparse}
      \lim_V\|\1_{\{1\le w_a(V)\le K\}} H_p\|_2^2=0 .
\end{equation}
Consequently, except on spectral mass tending to zero for
$H_p$, the Boolean values of $v$ on $V\setminus V_0$ realize
all Boolean values on $V$. In fact take
$K=|V_0|+l|E|$. If some value in $V$ lies outside the
subgroup generated by values occurring at least $l$ times
off $V_0$, choose a character killing that subgroup but
not this value. Its weight belongs to $[1,K]$. Otherwise
all the values are already generated by the frequent
ones off $V_0$ and hence are realized as asserted.

At fixed $V$, on this good spectral part, a low comparison
of the chosen nonzero $B$ contrast with the $V_0$ columns
set to zero implies the same low comparison with those
columns free, on the support of $H_p$. To check it, refine
first to $X,X'$ on $V$. The support of $H_p$ is in the union
of the supports of these finitely many product terms, since
the other operations are commuting projections. Use
\eqref{eq:compact:two-arg}. At a column with the $V_0$ bits
zero, the second argument $vt$ already takes every
attainable value. For each such value the spare pins give
every starting first argument. The low ratio at this
background therefore imposes the corresponding increment
equation on $H(z,w)$ for all attainable $w$ and all $z$.
It gives exactly the same ratio at arbitrary $V_0$ bits.
This proves the implication at the spectral point by
\cref{lem:bias-cutoff}. No uniform threshold as $V$ grows
is needed in this implication.

The free spectral low event for this fixed nonzero member
of the $B$ list has zero mass on $H_p$. By the implication
and \eqref{eq:compact:swap-sparse}, the simultaneous low
event with $V_0$ forced zero also has zero mass on $H_p$.
This event is fixed as $V$ grows. The vector has all
moments by the band calculus and the description of
$G_\infty$. Moreover its mask marks lie entirely on the
prefix sites. The operators $O'$ are free, and the
invariance conditions in $G_\infty$ are symmetric off
the prefix. Thus \cref{lem:bypass,lem:zero-extension} give
$P_{\mathcal B}H_p=0$. The identifying multipliers give
$P_{\mathcal B}O'G_\infty F_t=0$ for every $t$ in the
finite windows.

For fixed $V_0$, \eqref{eq:compact:swap-parseval} with
$Q=O'(G_V-G_\infty)$ shows the average squared norm there
tends to zero by decreasing convergence for the finitely
many $F_0^p$. The part outside $O'$ tends to zero by the
assumed failure of \eqref{eq:compact:swap-band}. It
remains to bound the average squared norm outside $G_V$.
If this event occurs, some $a\in G$ annihilates $W(v)$
but is nonzero on at least one of the $v_R$, $R\in V$.
Then $w_a(V_0)\le K_0|E|$. If there is a defect later
use \eqref{eq:compact:mask-prefix}. If not, use
$1\le w_a(V)\le K_0|E|$ and the last assertion of
\cref{lem:mask-thinning}. The finite union gives an
arbitrarily small upper limit as $V_0$ increases. We have
contradicted \eqref{eq:compact:swap-visible}, proving
\eqref{eq:compact:swap-band}.

\section{Returning to the lower square}

For some single free nonzero contrast $b$ on the list and
a fixed bounded band there is a positive averaged squared
norm on a subsequence in \eqref{eq:compact:swap-band}.
Use the signed rectangular test following
\cref{lem:rectangle-bias} on any fixed finite fresh pools,
off the mask color. Namely take independent fair subsets
of the first $s-1$ pools, and a difference of two independent
fair subsets of the last pool. Orient each nonzero cell
according to its sign. Its symbol on $\Gamma$ is nonnegative
and is bounded below on that band by a positive constant
independent of the pools, by \cref{lem:bias-cutoff} and
the signed test. The supports of the masks lie in the
other color, so the identical test is available for every
fixed translation $t$. In the notation of the endpoint
products the pairing with $F_t$ is the average over the
rectangular signs and placements of
\[
      \E\left[P_D h\,\overline{U_t P_D h}\right],
                  \qquad h=g[z_1]\overline{g[z_0]} .
\]
This follows by disintegration of the two translated
slots over $D$, using the same raw settings and the
commutation with forcing. Average first in $t\in A^V$
and exhaust along the subsequence. The pools and all
their endpoints are fixed and finite, so the limit gives
\begin{equation}\label{eq:compact:swap-final}
              \E_z\|P_{D\cap I_A}h\|_2^2\ge\delta>0
\end{equation}
with $\delta$ independent of these pools.

Assume the absolute atom alternative did not occur.
Every projected product in \eqref{eq:compact:swap-final}
is lower measurable, and belongs to the free one-copy
field $D_B$. We may use a stable field $\mathcal Z\subseteq
D_B$ generated by lower vectors inside $D_B$ and by the
raw entries, including all ordinary placements fixing
the permanent marks. Here are details of the containment
when using the generated low projections. In the strict
part of the product argument each affirmative simultaneous
band for the union of the lists has its range in the
free $B$ field, since its spectral support is low at
every defining $B$ contrast. Take the stable lower field
generated by such lower witnesses in $D_B$. All the stable
projections commute with its conditional projection. The
last paragraph of \cref{lem:strict-product} therefore
applies with this field.

It follows that the same signed rectangular tests on
$g\otimes\bar g$ over $\mathcal Z$ have pairings
$\E_z\|P_{\mathcal Z}h\|_2^2\ge\delta$. Indeed
$P_{D\cap I_A}h$ itself belongs to $\mathcal Z$, so the
norm comparison follows by testing against that vector.
The statement now holds for all placements of the pools
off the permanent marks, by one-copy exchangeability,
unmarkedness of $g$ and stability of $\mathcal Z$.
The limiting bias on this square is therefore nonzero.

Finally $\mathcal Z\subseteq D_B\subseteq D\subseteq
\mathcal C$. On the square over $\mathcal Z$, projection
onto the two copies of $\mathcal C$ carries $F$ to
$g\otimes\bar g$. This follows from relative independence,
checking separated products. It commutes with the free
comparison of the chosen charge, using fresh placements
in $O$, because $\mathcal C$ is stable
under the common settings and weights there. Thus on
these pools, nonzero bias on $g\otimes\bar g$ gives
nonzero bias on $F$. More precisely the finite signed
rectangular operators on unmarked inputs are nonnegative
by the same symbol argument. The pairing on $F$ is at
least the pairing on the projected vector, by commutation
and positivity. For this use the color symmetries on
the unmarked subspace for the specified fresh color.
One-copy exchangeability transfers the resulting bound
on $F$ to all placements in $O$. At each endpoint the square
pairing for $F$ is
\[
                       \|P_{\mathcal Z}
                             (f[z_1]\overline{f[z_0]})\|_2^2 .
\]
Increasing the stable base can only increase this quantity.
A fixed positive-band projection on the square over
$\mathcal Z$ now yields the stated all-moment kernel by
\cref{lem:bias-cutoff}. This completes the proof of
\cref{compact:swap}.

% --- compact0d ---
\chapter[Independent chart copies]{A comparison with two independent chart copies}
\label{compact:replica-ch}

\section{A stationary chart statement}

Here we pass from a comparison on a relative square to
a lower vector on the one-copy system. Conditional
preparation of the charts is covered by
\cref{lem:replica-preparation}. The argument below starts
with the resulting laws. In particular the two copies
are independent as entire charts. Independence of their
entries separately at each word would be insufficient.

Use a stationary law of ordered charts, consistent under
ordered parameter maps with arbitrary common exterior.
It can include additional observations, with all constraints
on the individual copies retained. On this law let $f^1,f^2$
be two independent copies of a scalar chart $f$ with
\[
                   \E|f_w|^2=c>0
\]
and all moments. Let $H$ be a coupled chart with
\begin{equation}\label{eq:compact:replica-score}
         \E H_w\overline{f_w^1}f_w^2=\eta\ne0,\qquad
                        \E |H_w|^2=c_H<\infty
\end{equation}
at each word. Only the individual laws need to be
stationary for the argument. Stationarity of the joint
law may be imposed as well.

Restrict to the complete distinguished lower background
and the primary binary letters on $d$-sets. Recall $r+s=d$, $s\ge1$, $E=\widehat G$. In the
primary bits the chart $f$ has the span of
\eqref{eq:compact:width-form}, with first derivatives
factoring through $\pi:\widetilde G\twoheadrightarrow G$,
so they are $\pi^*x_R$ for some $x_R\in E$. No measurement
of $x_R$ is assumed. The additional hypothesis is a
primary span for $H$ of width strictly less than $|G|^2$.
A fixed finite union with this bound is allowed.
All spans have fixed complexity bounds and use full slots
on distinct vertices. A grade below $s$ can use a trivial
group at grade $s$. These hypotheses concern complete
tests with arbitrary common exterior.

We allow other common letters and auxiliary ancestors
with independent laws of full support on the
choices being retained, the same law at every cell of
a given arity and at every size of chart. We need only
choices whose lifts
under grouping are legal complete tests. In particular
for an ancestor fixed by the distinguished background
use just its prescribed value. A primary letter varies
exactly its transversal copies. All other entries in
its lift are common in a primary test. The same common
layout on a list of clones at each logical site restricts
to the required one on using any positive number of
the clones at each site. These are the ordinary rules of
the parameter maps. In particular the argument needs no
varying pin alphabet or shifts on the chart.

\begin{theorem}\label{compact:replica}
Under these hypotheses, symmetrize the stationary singleton
charts by averaging the order and use the active system with
uniform independent primary bits. The
ordinary primary Gram of $f$ gives positive mass to a
bounded dictionary of width strictly less than $|G|$.
Moreover there is an all-moment vector $h$ on this system
with finitely many marks, of strictly smaller width on
the remaining ordinary sites, with
\[
                      0<\|h\|_2^2=\langle h,f\rangle .
\]
The vector is obtained by commuting orthogonal projections
on the one-copy trajectory, using only primary comparisons. In particular accompanying
one-copy response coordinates are retained.
\end{theorem}

The reason for the square in the width bound is as follows.
In two independent draws, either the derivative pairs
generate the full product group or some nonzero readings
of the two derivative arrays agree. If the pairs generate
and the difference of the phases still has smaller width,
there must be a relation on nonzero readings of the two
label arrays, up to bounded proper terms. Either kind of
agreement gives a concentration in a single draw, conditional
on the common layout. We remove the dependence on the
layout by grouping many copies of each position.

\section{Product matrices for a common layout}

Write $\ell$ for all the common letters apart from the
primary assignments. Give these common letters the
indicated product law. For primary
settings $v,w$ the normalized forced Gram of $f$ is
\[
                   Q_\ell(v,w)=c^{-1}
                         \E f_{\ell,v}\overline{f_{\ell,w}} .
\]
It is positive semidefinite with diagonal one. We need
an ordered version of the record construction in
\cref{frame:canonical-ch}. Use the countable dense order,
with a dense active part and a dense reservoir. At every
cell record its common letter, if any, and measure each
primary coordinate by strictly positive Hermitian tests
summing to the identity and spanning that matrix space.
The probability conditional on $\ell$ of a list of
measurement outcomes is the trace pairing of their
tensor with
\[
             \frac{1}{|\mathcal V|}(Q_\ell(v,w))_{v,w\in\mathcal V},
\]
where $\mathcal V$ is the set of all primary assignments.
Use identities at omitted measured cells. Including the
common letters with their product law gives consistent
probabilities. When omitting exterior sites the partial
trace averages over common exterior values, each of which
is erased by singleton consistency. This gives an
order-spreadable record law.

Condition on the records of all cells meeting the reservoir.
The internal cell records are independent under this
conditioning. We give the details because the lower
settings are retained. To center a test at an internal cell
$I$ first condition on the reservoir records supported on
$I$ and the reservoir, together with the records at proper
subfaces of $I$. Against any other finite cylinder approximate
this conditional mean by a local finite cylinder. Move all
the active vertices in the opposing cylinder outside
$I$ to reservoir positions, preserving order and fixing
the vertices in $I$ and the approximation. This is possible
by density and uses the original order-spreadable law
before conditioning. Every record in the moved cylinder
now belongs to the local conditioning field. Restore the
exact conditional mean and then let the error vanish.
Thus the local expression gives the conditional mean
also given all other records. At singletons it uses only
reservoir data. Inductively the smaller records can be
removed at the next size by conditional independence,
since every one of them has conditional law given all the
others equal to its law given the reservoir. This proves
the assertion.

At each measured cell, given the reservoir and
that cell's own common letter if present, the outcome
is produced by a positive trace-one matrix. Indeed
conditioning on a finite exterior record cylinder and
that common letter gives
a positive functional of mass one by insertion of an
arbitrary matrix there. Pass to the full reservoir by
martingale convergence on the finite spanning tests.
Independence given the reservoir applies to the joint
record at a cell, including its common letter. Thus on
fixing the common letters as well, the remaining internal
records are still conditionally independent with these
matrices. Consequently, given the common layout on an active patch,
the forced Gram is a mixture of tensor products of local
positive matrices, scaling each trace-one matrix by two.
The joint law of these matrices and the common letters is
order-spreadable, using the order automorphisms preserving
the two dense parts.

In any deterministic linear span of the forced vectors,
almost surely the tensor product of the local ranges lies
in that span. Indeed test a basis of its orthogonal
complement and use the zero squared norms in the Gram,
then positivity of each product. For $f$ the requirement that every first
derivative factor through $\pi$ is part of the
fixed bounded dictionary. The local ranges are almost surely the phase
lines $e(t_D\beta_D)$ of a coherent array $\beta$ in
this dictionary. This follows from
\cref{comparison:separation}, which uses only that a random
fixed-size increasing restriction has the same law and
the logarithmic count is $O(n^s)=o(n^d)$. Since the
local matrices have specified trace, a phase line
determines the entire matrix, now with diagonal one.
Compactness gives a presentation of $\beta$ on all
sites and we can adjoin its labels and derivatives
with a joint spreadable law by \cref{lem:width}.
We obtain, for every finite layout of positive probability,
\begin{equation}\label{eq:compact:replica-gram}
 Q_\ell(v,w)=
       \E\left[\left.
       e\left(\sum_D\beta_D(v_D-w_D)\right)
                \right|\ell\right] .
\end{equation}
The same construction for $H$ gives a representation on
its smaller product dictionary. In particular common
values of the primary letters drop out, even when
their supports lie within the union of the changed cells.
We have not made any such erasure for $\ell$.

\section[Identifying labels]{Identifying labels approximately on a finite chart}

All finite alphabets of phases will be put in one
sufficiently large cyclic group in $\T$. It suffices
to enlarge the common denominator finitely often. Divide
Hamming distance on $j$-sets of $n$ vertices by $n^j$.

Suppose on the same finite $n$-site layouts a second
distribution of product phases in this fixed alphabet
gives the same Gram as \eqref{eq:compact:replica-gram}.
There is no stationarity or formula requirement on this
second distribution. Then conditional on $\ell$ the
two distributions admit a coupling with primary
Hamming distance tending to zero in probability,
averaged over $\ell$.

To prove this, make spanning positive measurements on
every primary cell as above. The joint outcome law at
fixed $\ell$ is the same in the two representations.
Given the phases the measurements are independent.
For a phase $\theta$ the trace-one local matrix has
entries $e((i-j)\theta)/2$ on the two letters. By
spanning there is a bounded complex statistic with
expectation $e(\theta)$. Hence for any candidate
$\gamma$ there is a bounded real statistic with
expectation $|e(\theta)-e(\gamma)|^2$, by expansion
of this square. The alphabets are fixed throughout.

Estimate the mean squared chordal distance from the
primary array to each primary candidate by the average
of these statistics. Uniformly in the latent labels,
all estimates are accurate to $o(1)$ with probability
tending to one. Indeed the exponential concentration
bound for independent bounded variables beats the
candidate logarithm $O(n^s)=o(n^d)$. Choose a minimizing
candidate with fixed ties. The observed minimum is
$o(1)$ with high probability under the first law,
and hence also under the second. Thus the minimizer
has vanishing Hamming distance to each true array
under its own law, using positive separation of the
finite alphabet. Couple the laws through the common
outcomes, taking their respective conditional distributions.
The triangle inequality proves the observation. Any
additional data carried by the two distributions may
be coupled by the same procedure.

\section{A collision over the common layout}

Give the primary coordinates independent uniform values
when taking norms on the finite charts. In addition
to the expectation over the chart and the layout, average
over these values. On the space of primary assignments
let $T_n$ be the positive contraction testing whether
the minimum estimated squared chordal distance to the
dictionary of $H$ is at most $\eps_n$, where
$\eps_n\downarrow0$ sufficiently slowly. Explicitly,
take the sum, over accepted records, of the tensor
products of the respective positive measurement matrices.
The inner product on primary assignments is normalized
by the uniform law.

The phase Gram representation for $H$ gives
\[
               \E\langle (1-T_n)H,H\rangle=o(1).
\]
Indeed the probability of rejection conditional on its
phases tends uniformly to zero by the bounded measurement
estimate. Since $(1-T_n)^2\le1-T_n$, inserting $T_n$
on $H$ in \eqref{eq:compact:replica-score} loses $o(1)$
in the averaged correlation. Here $Y=f^1\overline{f^2}$
has averaged squared norm $c^2$ by independence. Thus
\[
           \liminf_n \E\langle T_n Y,Y\rangle
                                    \ge |\eta|^2/c_H>0
\]
by Cauchy--Schwarz for the positive contraction.

At fixed $\ell$ the normalized primary Gram of $Y$
is the entrywise square modulus of the corresponding
$Q_\ell$, since the two charts are independent. By
\eqref{eq:compact:replica-gram} its phases are
$\beta-\beta'$ for independent draws \emph{given
the same $\ell$}. Concentration for the smaller
dictionary therefore proves that for some $\delta>0$
and a sequence $\tau_n\downarrow0$,
\begin{equation}\label{eq:compact:replica-collision}
 \E_\ell \Prob\left(\left.
       \operatorname{dist}_{\mathrm{Ham}}(\beta-\beta',
                       \mathcal H_n)\le\tau_n\right|\ell\right)
                         \ge\delta
\end{equation}
for all sufficiently large $n$. Here $\mathcal H_n$
is the dictionary of $H$. We draw the accompanying
presentations independently as well, each according to
its finite law given the layout. No independence of
the labels after forgetting $\ell$ is used.

\section{Two ways a difference can have smaller width}

Suppose for contradiction that the primary phase law of
$f$ gives zero probability to every bounded dictionary
of width $<|G|$, with arbitrary fixed lower corrections.
We record the consequences for our sampled presentation.
Write $x_R$ for its first derivatives in $E$ and
$k_B$ for its labels in $\widetilde G$. For every fixed
proper formula bound the following assertions hold with
probability tending to one at size $n$, for any
prescribed error fraction $\xi_n\downarrow0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The $x_R$ still generate $E$ on deletion of
any $\xi_n n^r$ rows.
\item For every nonzero $b\in E$, the array $b(\pi k_B)$
has Hamming distance greater than $\xi_n$ from every
proper formula of the specified bound.
\end{enumerate}
Indeed if either kind of exception has probability
bounded below along a subsequence, use a uniform
fixed-size increasing sample. It avoids all exceptional
entries with probability tending to one. The joint law
on this sample is unchanged. In the first case some
fixed nonzero $u\in G$ annihilates the derivatives on
the sample with probability bounded below. In the second
some fixed nonzero $b$ gives an exact proper formula
there with probability bounded below. The lower bound
is independent of the sample size, by passing to one
subsequence with the fixed group element. Exhaust the
ordered sites, using compactness for the formula.
Either conclusion now holds on an invariant event of
positive probability. Use \cref{lem:width} and its
extension following \cref{compact:double-width} to obtain
smaller width in either case, a contradiction. The same
argument applies to any finite collection of fixed
bounds and any error fractions tending to zero. In
probabilistic uses below, a vanishing error in probability
can always be bounded outside an event of probability
tending to zero by a deterministic sequence tending to
zero sufficiently slowly.

First compare two presentations of close primary
arrays, with the same $\pi$ and the same fixed bounds.
Write $(\beta,x,k)$ for the sampled presentation and
$(\widetilde\beta,\widetilde x,\widetilde k)$ for the
other one, whose law need not be spreadable. If the
Hamming distance is at most $\rho_n\to0$, a row $R$
is good if on disjoint $s$-sets $B$ the two links at
$R$ agree except at at most $\sqrt{\rho_n}\,n^s$
positions. All except $O_d(\sqrt{\rho_n}\,n^r)$ rows
are good by counting incidences of discrepancy sets
with their $r$-subsets. At $\rho_n=0$ take all rows.
The good rows of the sampled list generate $E$ with
probability tending to one.

Every relation among the $\widetilde x_R$ on those
rows holds among the $x_R$, with probability tending
to one uniformly in the other presentation. Otherwise
choose a violating relation of bounded length. This
is possible by combining equal pairs
$(x_R,\widetilde x_R)$ and reducing multiplicities
modulo the exponent of $E$. Sum the link formulas
\eqref{eq:compact:width-link} on the resulting list
with repetitions. The sum for $\widetilde\beta$ is
proper, and the sum for $\beta$ is a nonzero
$b(\pi k_B)$ plus a bounded proper correction.
The two sums agree outside
$O(\sqrt{\rho_n}+1/n)$ in Hamming distance, discarding
sets meeting the fixed rows. Proper factors on the
remaining sites extend by arbitrary values to the
whole set, with the zero convention for $s=1$.
This contradicts (ii) with a fixed enlarged bound.
Consequently there is a surjective homomorphism
from the subgroup generated by the $\widetilde x_R$
on the good rows to $E$, carrying each
$\widetilde x_R$ to $x_R$. Since the source is in
$E$ it is an automorphism.

In particular, for each nonzero $u\in G$ and each
nonzero $b\in E$ there are nonzero
$\widetilde u\in G,\widetilde b\in E$ with
\begin{align}
        x_R(u)&=\widetilde x_R(\widetilde u)
                           &&\text{off }o(n^r)\text{ rows},
                  \label{eq:compact:replica-r}\\
        b(\pi k_B)&=\widetilde b(\pi\widetilde k_B)+q_B
                           &&\text{off }o(n^s)\text{ sets}.
                  \label{eq:compact:replica-s}
\end{align}
Here $q$ is of fixed bounded proper type. For the
second assertion choose a list of at most $|E|$ good
rows whose $x_R$ sum to $b$, shortening at a repeated
partial sum. Their $\widetilde x_R$ sum to a nonzero
$\widetilde b$ by the same automorphism. Sum the link
formulas on this list as above. These conclusions are
uniform in the competing presentation whenever (i)
and (ii) are used with the indicated errors and bounds.

Now take the two draws in
\eqref{eq:compact:replica-collision}, writing the second
as $(\beta',x',k')$. Each draw has the original marginal
law. Thus both satisfy (i) and (ii) with high probability.
On the collision event choose a witness $\beta^0$ of
width $|G_0|<|G|^2$, $G_0$ from the fixed list for $H$.
Write $y_R\in\widehat G_0$ for its derivatives. Use
good rows for the agreement of $\beta-\beta'$ and
$\beta^0$, with $\rho_n=\tau_n$. If the pairs
$(x_R,x'_R)$ on the good rows do not generate $E^2$,
a nonzero character annihilates them. Since each
projection generates $E$, this gives nonzero
$u,u'\in G$ with
\[
                     x_R(u)=x'_R(u')
                              \quad\text{off }o(n^r)\text{ rows}.
\]
Otherwise there is a relation on the good $y_R$
not holding on the pairs $(x_R,x'_R)$. Indeed if
all relations held there would be a surjection from
a subgroup of $\widehat G_0$ onto $E^2$. Again the
violating relation can be taken of bounded length,
by collecting equal triples and reducing modulo
a common exponent. Summing the link formulas on
that list yields
\[
        b(\pi k_B)=b'(\pi k'_B)+q_B
                              \quad\text{off }o(n^s)\text{ sets}
\]
with $q$ of fixed bounded proper type and
$(b,b')\ne(0,0)$. Here the sum from $\beta^0$ is
proper because its derivative sum vanishes. By (ii)
for both marginal laws neither $b$ nor $b'$ can be
zero on this event, up to a probability tending to zero.

Passing to a subsequence and fixing one of the finitely
many alternatives, define one of the following families
of arrays, using $a$ for its arity and $D$ for its
index set of readings:
\[
\begin{array}{c|c|c|c}
     & a & D & \alpha^z \\ \hline
  \text{derivatives}& r & G\setminus\{0\} & (x_R(z))_R\\
  \text{labels}& s & E\setminus\{0\} & (z(\pi k_B))_B .
\end{array}
\]
For derivatives use the dictionary $\mathcal L_n$
consisting of zero alone. For labels use a fixed
bounded proper dictionary. There are a fixed $z_0\in D$
and centers $\lambda_\ell$ on the $a$-sets, one per
layout, such that
\begin{equation}\label{eq:compact:replica-center}
       \E_\ell \Prob\left(\left.
           \operatorname{dist}_{\mathrm{Ham}}
                  (\alpha^{z_0}-\lambda_\ell,\mathcal L_n)
                     \le \xi_n\right|\ell\right)\ge\delta_0>0
\end{equation}
along this subsequence for some $\xi_n\to0$.
Indeed fix the two nonzero readings giving the
relation on a positive fraction of the collision
event. Conditional independence permits taking a
value of the second reading as center with probability
at least the conditional average. All choices are
finite at fixed $n$. By \eqref{eq:compact:replica-r}
and \eqref{eq:compact:replica-s}, any coupling with a
second presentation of vanishing primary Hamming
error in probability gives the same conclusion for
\emph{some} reading $z\in D$ of the second presentation,
with a possibly larger fixed proper bound in the
label case. This assertion is about the probability
of the union over $z$. It costs $o(1)$ in the lower
bound and allows a slower error tending to zero.

\section{Cloning the interleaved pools}

Take $m=\lfloor n/a\rfloor$ and use the first $am$
sites in $a$ interleaved pools ordered as
\[
     (1,1),\ldots,(1,a),(2,1),\ldots,(2,a),\ldots,
                         (m,1),\ldots,(m,a).
\]
The second coordinate gives the pool. Include leftover
sites in the last pool when making the following
placements and omit them when taking a transversal.
In a transversal slot $i$ uses pool $i$, regardless of
the order of the selected sites. The proper dictionary
in \eqref{eq:compact:replica-center}, also after the
enlargement just described, has bounded partition
rank $R$ on this transversal, because it uses full
slots. Take $R=0$ in the derivative case.

Make $L$ adjacent clones of every site, for a large
fixed $L$. Lift $\ell$ to the common layout given by
using all the clones in the parameter map. This layout
has positive probability in the common law on the
enlarged chart, since all common choices allowed in
this lift have full finite support. Sample the phases
and their presentation in
\eqref{eq:compact:replica-gram} on that layout. For
$j=(j_1,\ldots,j_a)\in[L]^a$ use clone $j_i$ at every
site of pool $i$. The restriction of the phase array
to these sites gives a product-phase representation
of the original Gram at $\ell$. Indeed the common
layout restricts to the prescribed one and all
exterior entries are common.

More generally take $h$ distinct clone indices in
each pool and group the $h$ selected sites at each
logical position. These are ordered parameter maps
since the clones were made adjacent at each site.
The sums of the primary phases on the respective
transversals of these groups again give a product-phase
representation of the original Gram at $\ell$.
To see this, vary the primary letters along the
parameter map. Their repeated-support entries are
common and cancel in \eqref{eq:compact:replica-gram}.
All common prescribed letters on the used sites are
as in the lift. The remaining entries are exterior.
Parameter consistency gives the assertion. Both
singleton and grouped representations have the same
presentation bounds, and both the first derivatives
and the labels aggregate by transversal sums, by
\cref{compact:width-ch}. In particular this is so for
each reading $\alpha^z$. By finite-chart identification
each projected array can be coupled to the original
array with vanishing primary Hamming errors in
probability, on average over $\ell$. There are
finitely many projections at fixed $L,h$. Only
the individual comparisons of distributions are needed.

Choose $h$ a multiple of the common phase exponent.
For a given $z\in D$ call $j$ good if that reading
on its singleton restriction differs from
$\lambda_\ell$ by a member of the enlarged
$\mathcal L_n$ up to a vanishing fraction of errors.
Choose this fraction sufficiently slowly, including
the coupling errors at all the finitely many
projections. The conclusion after
\eqref{eq:compact:replica-center} shows that with one
additional uniform independent choice $z\in D$,
the expected proportion of good $j$ is at least
$\delta_0/|D|-o(1)$. Keep this \emph{same} $z$
throughout the next calculation.

Given the sample and $z$, take $h$ independent
uniform clone indices per pool. The probability that
every one of the $h^a$ resulting tuples is good is
at least the $h^a$-th power of the good proportion.
This is repeated Jensen, duplicating the choices in
one pool at a time inside the average over the others.
A final Jensen average and the possible collisions
of indices give a lower bound
\[
             (\delta_0/|D|-o(1))^{h^a}-O_{a,h}(1/L)
\]
for success with distinct indices in each pool.
On this event the grouped reading $\alpha^z$ on
the interleaved transversal is within $o(m^a)$ entries
of rank at most $h^a R$. Indeed the sum of the $h^a$
restrictions there is precisely its phase, and $h^a$
times the center vanishes. This calculation uses
just $a$ groups of clone choices, independent of $m$.
Fix $L$ sufficiently large. Couple each grouped array to
the original law. Use \eqref{eq:compact:replica-r}
or \eqref{eq:compact:replica-s} with the original
presentation as the sampled one. The automorphism in
those equations is bijective, so the given grouped
reading is obtained from some nonzero original reading
up to the indicated errors and proper correction.
Consequently on the original law, with probability
bounded below along the subsequence, some nonzero
reading has rank at most a fixed $R'$ on the
interleaved transversal up to $o(m^a)$ errors.
Here $R'=0$ in the derivative case. We may again
fix the reading by passing to a subsequence.

For any fixed $m_0$ extract an interleaved rectangle
of $m_0$ sites per pool by dividing $[m]$ into $a m_0$
consecutive intervals of comparable length. Choose
one independent first coordinate in each interval,
using the prescribed second coordinate of its intended
site. Any given erroneous tuple has probability at most
$O_{a,m_0}(m^{-a})$ to occur. This is why we use different
intervals even for the sites with the same intended
first coordinate. On success all errors are avoided with
probability tending to one. The law of the restriction
is the original law on $a m_0$ sites. Thus the same
positive lower bound holds for exact partition rank
at most $R'$ there. Letting $m_0$ increase along
a fixed infinite interleaved layout and using compactness
gives the bound on the infinite transversal with
positive probability.

\begin{lemma}\label{compact:interleave}
For an order-spreadable symmetric array in a finite cyclic
group, the following holds almost surely. A bound on partition
rank on the infinite interleaved transversal gives the same
full-slot bound on all distinct tuples.
\end{lemma}

\begin{proof}
Realize the law on a countable dense order with the
given interleaved layout as an increasing sequence. We
show that almost surely any finite pattern $P$ occurring
on $m$ sites occurs in replicated form on that layout.
In the replicated form each site is replaced by $a$
successive copies occupying all the prescribed roles,
and $P$ holds on every choice of one copy at each
site.

First observe that under any spreadable law positive
probability of $P$ implies positive probability of this
replicated event. Use $m$ successive long pools. The
expected density of choices giving $P$ is its probability.
Taking $a$ independent choices per pool and using the
same repeated Jensen argument gives positive probability
of success on every transversal, even after deletion of
repetitions for sufficiently long pools. Spreadability
gives the assertion at fixed positions.

For completeness, disjoint placements of a given pattern
have joint probability independent of their interleaving.
One may swap adjacent sites in different placements because
no tested entry involves both of them. Indeed keep all the
other sites fixed and insert a long ordered list in the
gap. The records from a single inserted site toward the
fixed sites form a spreadable sequence. The two-site law
of this sequence is symmetric. To verify this, for each
bounded real test the averages on the first and the last
$n$ elements of a list of length $2n$ differ by $o(1)$
in $L^2$, by expansion of the square using the common
off-diagonal second moment. Thus a mixed moment of two
tests at an ordered pair equals its reversed moment by
averaging the tests on the two halves and interchanging
those averages. This proves the swap and hence the
interleaving assertion.

Average indicators of the replicated event on disjoint
successive lists of $m a$ sites in the interleaved
layout. Their $L^2$ limit $Z$ exists and is unchanged
for any other sequence of disjoint placements. Indeed
the mixed second moments on disjoint placements are
constant, and in comparing two such averages only
a bounded number of placements from the second sequence
can meet each placement of the first. Thus $Z$ is
invariant under order automorphisms. Conditional on
$Z=0$, if this event has positive probability, the
law is still spreadable and the replicated pattern has
probability zero by averaging. Hence $P$ itself has
probability zero there by the first paragraph. On
$Z>0$ the replicated pattern occurs in the layout,
by a subsequence with almost sure convergence. There
are only countably many patterns and placements.

At such a replication, for every tuple of distinct
original vertices use the copy of its $i$th vertex
in role $i$. The formula on the transversal then
holds on the pattern for every ordering of the
tuple. We have a full-slot formula on every finite
pattern. Compactness gives the assertion on the
whole array.
\end{proof}

Apply \cref{compact:interleave}. On a positive event
the fixed reading has bounded full-slot proper type,
with the zero array in the derivative case. This
property on the full array is invariant, so we may
use \cref{frame:uniform-symmetric,lem:width} there.
In the label case a nonzero character of $\pi k$ is
proper. In the derivative case the entire derivative
annihilates a nonzero direction. In either case the
width drops strictly below $|G|$. This contradicts
our supposition and proves that the ordered primary
phase law gives positive mass to some fixed smaller
dictionary. This is a symmetric dictionary, including
symmetry of its coefficient sums.

\section{A lower vector after averaging the order}

For each size average the stationary laws of the full charts
over a uniform order of the sites. We only use the one-copy
law and its accompanying coordinates from now on. The averaged
laws have singleton consistency with arbitrary common exterior,
since the induced order on the retained sites is uniform.
All the stated one-copy supports are preserved by permutation
of the sites. The primary Gram, averaged over the same common
settings, now has a pure phase representation obtained by this same random ordering.
This follows from its finite formulas and is consistent on
all finite lists. The event of a given symmetric smaller
dictionary on a finite list has the same probability before
and after averaging. Exhaustion by increasing lists therefore
retains the positive probability established above. This
argument makes no assertion about independence of two
charts after a common random permutation.

Use the active system of \cref{core:model} on the averaged
one-copy law. The ordinary primary Gram obtained there
uses exactly the marginal phase representation just
constructed. Indeed average over all common auxiliary
letters with the same law, retaining solely the primary
bit Gram. Exchangeable product-phase representations
supported on a bounded dictionary give the same law by
the strictly positive measurement recovery in
\cref{lem:gram-domination}. Alternatively, at size $n$
couple by the common measurement outcomes as in the
finite-chart identification above. The Hamming error
tends to zero in probability, hence a uniform fixed-size
restriction gives equality of the laws.

We now have the hypotheses of \cref{compact:primary-reduction}
with this $\pi$. Apply it to obtain the asserted lower
all-moment vector. Its construction uses only ordinary
primary comparisons, so all accompanying response
coordinates can be retained on the same one-copy law.
This proves \cref{compact:replica}.

% --- core-replica ---
\chapter[Preparing independent copies]{From a lower conditioning to independent chart copies}
\label{core:replica-prep}

The argument of \cref{compact:replica} needs two independent
copies of a whole chart.  We first work on a relative square
and obtain a smaller primary dictionary there.  Then we select
a conditional law in which the two charts are independent.
This order of operations allows us to use temporary shifts
in the first step.  In general it would not be legitimate
to transfer a relative square by transferring the marginal
trajectories separately.

\section{Two tests on an active trajectory}

Let $p$ be an all-moment probe, unmarked off fixed exterior
marks, including possibly a list of reserve blocks.  To
state the conditions use $G$ for the group of the probe,
$E=\widehat G$, $g=|G|$.  In the harmonic application
this notation refers to the new group $A\oplus S$, of
the same order as the original group.  On the unshifted
active sites $O$ suppose that $p$ has the ordinary
primary span of \cref{compact:replica} at grade $s$,
with width group mapping onto $G$ and derivative factoring
through $G$.  At full frequency cuts on a finite list of
shift rows we require the link span \eqref{comparison:primary}
on fresh $s$-sets of $O$ with the charges given by those
frequencies.  It suffices to have fixed bounds on each
fixed list.  In a pin test include the specified permanent
pins, with the spare copies required by
\cref{compact:strict-gated}.  These are the two separate
supports in that lemma.  The ordinary case uses
\cref{lem:block-realization}, the harmonic case uses
\cref{harmonic:support}.  In both cases use the single-copy
transfer of \cref{lem:temporary,lem:mixed-harmonic}, with
any finite reserve cut kept as a mark.

Use a stable field $Z_0$ on the active system generated by
the raw entries and finitely marked lower witnesses.
Here and below the lower conditions include the inherited
equalities of the induction.  We assume the lower induction
for such witnesses.  We allow some that need an additional
prescription of zero at contacts of fixed ordinary $r$-rows
to fresh $s$-sets as in \cref{compact:marked}.  Such entries
are common exterior for tests on the later chart.
We can use all placements, enlarging the field if necessary.
Consider the following alternatives.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a free pin contrast of nonzero charge $b$ and
the signed rectangles of \cref{lem:rectangle-bias},
\begin{equation}\label{eq:prep-pin}
       \E_z\|P_{Z_0}(p[z_1]\overline{p[z_0]})\|_2^2
                                  \ge\delta>0 .
\end{equation}
Here the two settings use the indicated signed rectangle
and its pins.  We use the finite tests from
\cref{compact:swap}, with a uniform lower bound along
the averages giving the limiting comparison.
\item For some nonzero subgroup $B\le G$ and every
finite shift window $W$ in a fixed infinite mask color,
\begin{equation}\label{eq:prep-shift}
        \E_{u\in B^W}\|P_{Z_0}((U_u p)\bar p)\|_2^2
                                 \ge\delta>0 .
\end{equation}
The color includes infinitely many blocks of every size
and avoids the fixed marks.  Equivalently $p\otimes\bar p$
on the relative square over $Z_0$ has nonzero projection
to the simultaneous diagonal $B$ invariants on this color.
Indeed the left side is the squared norm of the finite
invariant projection, by relative independence.
\end{enumerate}

The projections in these formulas use one copy only.
Enlarging a stable base by other lower witnesses or raw
tests increases each squared norm.  We may include all
the offset entries of the blocks, using the enlarged
physical group in the harmonic case.  In that case take
the inverse image of $B$ under the homomorphism
$A\times G_{\rm old}\to A\oplus S$,
$(a,u)\mapsto(a,u+A)$.  This gives the same translates
of $p$ and the genuine block action with the offset
records included.  If enlarging the system first, one
can simply pull back tests of the old conditioning
field.  Use the enlarged stable field henceforth.

\section{Obtaining the smaller dictionary on the square}

Use the mixed system of \cref{core:link} or
\cref{lem:mixed-harmonic}.  First form $Z$ on this
\emph{single} system.  Include the witnesses for $Z_0$,
their finite translations, all the raw entries and offset
tests, and the following transported versions.  We can
take any finite list of ordinary sites to a prescribed
patch of $V$.  We can likewise take any finite list of
whole blocks with initial offset zero to a prescribed
patch, retaining their translations as additional
observations.  In a witness keep these sites as marks
and extend by zero off the internal event of prescription.
Use all such copies and take the stable closure as in
\cref{lem:mixed-lower}, including on the harmonic system
all the additional $A$ translations on $V$.

Each generator needed in this construction is lower on
the remaining unrestricted charts.  This follows by
\cref{cor:mixed-type,cor:temporary,lem:mixed-harmonic}.
In using a finite list of generators, assign the complete
lower background and the binary upper alphabet to all
contacts from the marked sites to the later chart.
If some require the additional zero prescriptions on
certain upper contacts, set those to zero for all.  For
each individual witness the other contacts are further
common restrictions.  Only entries using a new chart
site need to be set at this step.  Changes internal to
the marks do not affect these new prescriptions.  The
argument applies to the earlier equalities on arbitrary
backgrounds as well.  This verifies the hypotheses of
\cref{lem:mixed-lower} on the resulting base.
Only countably many generating tests are needed, by
separability, and we take all placements in $V$.
Write
\[
                \Gamma=\Omega^2_Z,\qquad
                F=p\otimes\bar p .
\]
In the harmonic case $\Omega$ includes the character
and its readings.  The two coordinates have the same
raw entries and equivariant simultaneous raw operations,
since $Z$ is stable and contains the raw entries.
The vector $F$ is unmarked on $V$.  At complete tests
on $V$ it has primary width at most $g^2$ by multiplication
of the two individual spans.  We use the product of the
two groups, and take the difference of the two phases.
The derivative factors through $G\times G$.

\begin{lemma}\label{lem:replica-width}
Under either \eqref{eq:prep-pin} or \eqref{eq:prep-shift},
for every $D\subset V$ of size at least $r$ the projection
of $i_D F$ onto the class event of
\eqref{eq:compact:class-test} with $h_0=g^2-1$
has norm bounded below by a fixed positive constant.
Consequently there is an all-moment vector $H$ on the
square with
\begin{equation}\label{eq:prep-score}
                      \E H\bar F=\|H\|_2^2>0
\end{equation}
and a bounded primary dictionary of width strictly less
than $g^2$ on all remaining complete tests.  We allow
a finite set of additional marks and its indicated
contact prescription.  In this case use the conditional
law at this fixed marked prescription throughout
\eqref{eq:prep-score}.
\end{lemma}

\begin{proof}
Start with \eqref{eq:prep-pin}.  In the marked space at
$D$, test the pin contrast on fresh $T\subset V\setminus D$
with prescription $E(D\cup T)$.  For any fixed pair of
endpoint settings the pairing of $F$ between the endpoints
is the conditional squared norm
\[
   \big\|P_Z\big(p[z_1]\overline{p[z_0]}\big)
                 \big\|^2_{2,E(D\cup T)} .
\]
Here the subscript denotes conditional probability.  Indeed
the conditional projection on a single copy commutes
with finite raw changes and selections, and the two full
states are conditionally independent over the common base.
This also follows by testing with the formula for the
uncompressed comparison on the square.  We can use
the entire raw event in $Z$.

This norm is at least its counterpart on the active system.
Take the sites $D\cup T$ there as ordinary sites of $O$.
Test the projection in \eqref{eq:prep-pin} against bounded
functions of finitely many generators of $Z_0$.  Transfer
those sites to the prescribed sites of $V$.  All marks
on the sites are transported, so the tests belong to $Z$
and have exactly the same norms and pairings in the
conditional law.  Use the single-copy identification,
also for all the fixed shifts at the marks.  Taking the
supremum gives the inequality.  Averaging and passing
to the signed rectangle limit therefore gives
\[
                \langle M_b i_DF,i_DF\rangle\ge\delta ,
\]
where $M_b$ here is the single positive pin comparison in
\cref{lem:prescribed-comparisons}.  A positive band of
this operator bounded away from zero has projected norm
bounded below, uniformly in $D$, since
$\|i_D F\|_2=\|F\|_2$ and $0\le M_b\le1$.

On each copy separately, take the full cuts on a block
of size $|D|$ with all its $r$-rows.  Restrict to initial
offset zero and transfer to $D$.  Summing over the
frequencies recovers the original $p$ at this patch by
\cref{cor:temporary}.  Each summand has the compensated
link spans on the additional fresh $s$-sets, with its
specified frequencies.  Indeed retain the whole table
of translations at the patch, and take each further
test with $E(D\cup T)$, using the active contacts to $D$.
The span is a finite identity, so survives restriction
and transfer.  The summands have all finite moments
for each fixed $D$.  This gives the decomposition needed
in \cref{compact:strict-gated}, by the prescribed version
of \cref{lem:bias-cutoff}.  Each individual decomposition
holds also at its marginal on the square.  Apply
\cref{compact:strict-gated} there, with trivial invariant
group and $L=\langle b\rangle$.  The positive pin band
is supported on the class event with at most $g^2/|L|$
classes.  This gives the assertion for the pin test.

We next use \eqref{eq:prep-shift}.  First do the averaging
on the active relative square $\Gamma_0$ over $Z_0$.
Let $F_0=p\otimes\bar p$ there and let $H_\infty$ be its
diagonal invariant projection on the mask color.  Fix a
whole block $L$ of size $|D|$ and let $e_L$ be its initial
zero-offset event.  It belongs to the base.  Both $F_0$
and $H_\infty$ are unmarked in the mask color, so
\[
      \E[H_\infty\overline{F_0}\mid e_L]
                        =\|H_\infty\|_2^2\ge\delta .
\]
This follows by averaging independent offset indicators
of like blocks, which are common to the two coordinates.
Choose a finite shift window $W$ containing all the rows
of $L$ so large that
\[
 \E\left[\left(\E_{u\in B^W}
       U_u p\otimes\overline{U_u p}\right)
                       \overline{F_0}\ \middle|\ e_L\right]
                              \ge\delta/2 .
\]
Indeed the finite averages converge strongly and the
event has fixed positive probability for this choice
of $L$.  The pairing is real and nonnegative since it
is precisely
\begin{equation}\label{eq:prep-zero}
         \E_{u\in B^W}
           \|P_{Z_0}((U_u p)\bar p)\|^2_{2,e_L}.
\end{equation}
This identity uses the two functions already translated
on the original space, followed by restriction to the event.

Let $p_u^D$ on $E(D)$ be the transferred observation of
$U_u p$ at initial offset zero on $L$.  Translations on
the rest of $W$ are genuine shifts.  Then $p_0^D=p$
on $E(D)$ and
\[
         \|p_u^D\|_{q,E(D)}=\|p\|_q
\]
by \eqref{eq:block-moment}.  For the harmonic case this
uses the lifted group or the equivalent zero event modulo
the old $A$.  Put on the marked square
\[
              H_D=\E_{u\in B^W}
                       p_u^D\otimes\overline{p_u^D}.
\]
Its norm is at most $\|p\|_4^2$ by Cauchy--Schwarz
on the two marginals.  Its pairing with $i_DF$ is at
least $\delta/2$.  To see this, for each summand of
\eqref{eq:prep-zero} approximate the projection by
finite tests on $Z_0$ restricted to $e_L$.  Such tests
are dense since $e_L$ belongs to the base.  Transfer
to the corresponding generators on $E(D)$, using
\cref{cor:temporary}.  Their norms and pairings are
preserved.  Relative independence on $\Gamma$ now gives
\[
       \langle H_D,i_DF\rangle_{E(D)}
          =\E_{u\in B^W}
             \|P_Z(p_u^D\bar p)\|^2_{2,E(D)}\ge\delta/2 .
\]
In particular this calculation has made no assumption
of invariant initial offsets on the restricted space.

Expand the finite table in the full characters on the
internal rows of $D$, separately in each slot, keeping
the translates off $L$ fixed.  This is Fourier inversion
on the temporary table from the block.  The average keeps
only pairs $X,Y$ with $(X-Y)|_B=0$ row by row.  Each
component has the corresponding link spans at the
prescribed tests with additional fresh sites, by the
same transfer as for the pin case.  Therefore
\cref{compact:strict-gated}, with no pin conditions, puts
$H_D$ on the class event with at most $g^2/|B|$ classes.
The norm and pairing bounds give the required lower
bound $\delta/(2\|p\|_4^2)$ for the projected norm
of $i_DF$.

Finally use \cref{lem:prescribed-comparisons} and
the prescribed version of \cref{compact:primary-reduction}
on $F$ with width group $G\times G$.  The positive
lower bound on the projections is uniform, so the
resulting smaller component has positive score and
a fixed smaller dictionary.  If the exceptional band
of \cref{compact:primary-gap} is used, it is retained
on its fixed patch, with the conditional law and
the prescribed contacts on the later chart.  This
proves \eqref{eq:prep-score} in both cases.
\end{proof}

\section{Selection of the conditional charts}

We say here that $p$ has a \emph{conditional representation}
by the old response if there are finitely many accompanying
whole charts $X_\nu$ of that response, with the original
extreme law $\mu$ at each word, and
\begin{equation}\label{eq:conditional-original}
       \E\left[\sum_\nu c_\nu Y(X_\nu[w])
                     \ \middle|\ \mathcal T\right]=p[w] .
\end{equation}
Here $Y$ is a centered all-moment coordinate, $w$ is any
old setting and $\mathcal T$ contains the probe trajectory
and the conditioning field being used, before sampling
the old responses.  As in \cref{lem:mixed-lower}, the
charts and the source are recorded jointly with their
simultaneous reevaluations. In particular at any one fixed
setting on fresh sites their joint law with any finitely
marked source tests is the original one-word law with
those tests, reevaluating the tests at that same setting.
It suffices to have this for the tests of the conditioning
field. One can include extra controls, retaining this
convention and the hereditary constraints on the old
response on the subchart at each fixed control value.
The ordinary probe $f$ has this representation by
\cref{lem:block-realization}.

\begin{lemma}[Preparation of the replica charts]\label{lem:replica-preparation}
Either \eqref{eq:prep-pin} or \eqref{eq:prep-shift}
gives the stationary chart hypotheses of
\cref{compact:replica}, with probe $p$.  The following
accompanying data may be retained.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the probe has \eqref{eq:conditional-original},
the same identity holds given the retained probe
trajectory, with the same individual extreme laws and
constraints on the old responses.
\item For a harmonic probe $p$ one may retain an $L^2$
approximation by finite linear combinations of translates
of $h_i$ as in \cref{lem:mixed-harmonic}, assuming such
an approximation on the original system.  Use a new
auxiliary alphabet $A$ at size $r$ with its ancestors.
For each such translate $h$ retain a sampled compact
output $f^c$ with the primary and $A$-frequency constraints
proved in \cref{core:germs}.  At every complete test
and any subgroup of the available $A$ translations,
\begin{equation}\label{eq:prepared-major}
  |P_\rho h|\le \E\bigl[|P_\rho f^c|^2\mid\mathcal T_0\bigr],
\end{equation}
where $\mathcal T_0$ is the field of the retained
harmonic source.  Each such output has
\eqref{eq:conditional-original}, given both the harmonic
source and the compact output trajectories, with separate
whole old charts allowed for different settings of the
new auxiliary alphabet.
\end{enumerate}
The same selection conclusion in \textup{(a)} applies
whenever one has obtained \eqref{eq:prep-score} with the
stated smaller width on a relative square over such a
stable lower field, with that field contained in
$\mathcal T$.
\end{lemma}

\begin{proof}
Use \cref{lem:replica-width}, working at its additional
fixed marked prescription when there is one.  That event
belongs to $Z$ so the restricted law is still a relative
square.  Retain the prescribed contacts between these
marks and new sites.  Both copies have the same one-word
law.  Temporary masks are no longer needed.

In (b) the new auxiliary letters at size $r$ act by the
genuine $A$ translations of \cref{lem:mixed-harmonic}.
Their ancestors are separate inputs, which may be ignored
by the new observations.  At a fixed list of chart sites
apply each letter as a translation relative to the
current state.  The allowed offsets simply add fixed
translations at these cells.  The source acts on $h$
by character multiplication and the corresponding
compact output acts by $U^c$.  For each translate $h$
sample the full compact state once by the kernel in
that lemma, independently given the source if several
are used.  The right hand side of \eqref{eq:mixed-major}
is then the conditional second moment of the cut on
the sampled chart.  This works for all settings on the
same chart since the actual translations and the raw
operations intertwine the kernel.  The old responses
for that output are sampled by \eqref{eq:germ-factor}
and \eqref{eq:link-mean}, separately at each fixed
extra translation as explained in \cref{core:germs}.
They can be sampled conditionally independently of the
remaining data given their compact state.  Part (a)
simply uses the given conditional representation.

For each fixed translation the individual response has
marginal $\mu$, and its table at that translation has the
required old support.  These statements hold also when
extra fixed raw contacts from the marks to the chart are
prescribed.  To see the marginal assertion, the unmarked
law is unaffected by conditioning on any fixed raw
prescription using new sites.  If a fixed raw event on
the marks is used first, one can apply
\cref{lem:mixed-lower} with those marks retained.  In
particular each conditional response law given $Z$ is
$\mu$, using the lower witnesses at that stage.  More
explicitly, at zero extra translation this is part
\textup{(iii)} of that lemma, since each sampled response
has the original joint constraints at all the old words.
At any fixed additional translation the joint test with
the lower generators is a test at the translated source,
by the intertwining of the kernels and stability of the
base.  For given response charts as in (a) this statement
uses the simultaneous actions on the recorded charts.
In applying lower alignment with extra alphabets one
can always hold them fixed in the conclusion to get
attainability on the old alphabet.

On the square the conditional mean on $Z$ commutes with
the simultaneous changes, including the raw forcings.
For the actions this follows by equivariance of the
disintegration and for the forcings by the common raw
indicators.  Thus the conditional laws and means in
what follows can be evaluated at the different words by
applying the same operations on $Z$.  This includes
the single-word tests of the sampled charts by the
kernel identities.  For the original response when
separate samples are needed at different dummy values
it is enough to keep its fixed marginal $\mu$, including
the tails of $Y$.

Record on $Z$ the conditional one-word laws of the
one-copy observations and of $H$, the conditional score
$\E[H\bar F\mid Z]$, and conditional absolute moments and
tails.  Countable convergence-determining tests suffice.
Keep separate samples in the two copies, independently
conditional on their sources.  The conditional score has
nonzero mean.  For the $L^2$ approximation in (b)
use a subsequence with summable squared errors and
include their conditional means.  They tend to zero at
almost every profile.  The recorded variables are
unmarked on the remaining $V$.  Choose a point of the
joint law with a nonzero score, all the asserted almost
sure properties, and every finite list at a support point.
Use the tails for all needed fixed powers with cutoffs
increasing to infinity, so they tend to zero at this point.

Fix a target chart size.  By \cref{lem:mixed-lower} we
can realize the profile within arbitrarily small errors
on the entire chart after an allowed restriction, with
positive probability.  Indeed the lower generators
and their approximations have common eligible contacts
to the chart, and every finite additional prescription
to earlier marks is made off the new internal cells.
The neighborhood event can be taken in $Z$, since
the tested data at all settings are $Z$-measurable.
Choose one fixed restriction and one value of $Z$ in
the event where all the conditional laws and identities
hold.  There are only countably many finite choices.
Given this value the two entire one-copy charts are
independent with the same law.  The one-word laws and
score approximate the chosen profile at every word.
Choosing a single conditional law is important since
an average of products can lose independence.

The primary restrictions lift to the indicated physical
tests.  A varied primary bit varies exactly the physical
transversals.  An $A$ translation at a logical $r$-set
acts on exactly its $r$-transversals, so the corresponding
frequency is the sum there.  These are the derivative
sums of \eqref{eq:compact:whole-derivative}.  An offset
is a further common translation.  It follows that the
supports, the old equalities and the cut inequalities
are retained under the restriction.  At fixed auxiliary
letters, the physical auxiliary values are fixed
throughout the old chart since their parent maps use
only those letters.  Hence every original response
constraint is retained at that fixed auxiliary setting.

Pass to limits at this target size by tightness, using
the retained tails for uniform integrability.  The
product of the two one-copy laws remains a product.
The primary spans and the closed hereditary constraints
hold at finite values.  Every one-word law and score
takes its prescribed value.  For \eqref{eq:prepared-major}
test against any nonnegative bounded continuous function
of the retained harmonic source.  The inequality already
holds after conditioning on $Z$ since $Z$ is on this
source before sampling.  Similarly test the equality
\eqref{eq:conditional-original} against bounded continuous
functions of its retained source, including the compact
outputs in (b).  Pass to the limit using the moment
tails.  A monotone class argument gives the asserted
conditional statements.  The approximation property
follows from the choice of the conditional errors.
The same arguments apply to every further restriction,
by the subgroup assertion in \cref{lem:mixed-harmonic}.

Finally take ordered parameter Ramsey limits by
\cref{lem:parameter} on these deterministic joint laws
at growing sizes.  Independence of the two charts is
closed under this passage.  The scores, constraints and
accompanying properties proved above persist by the
same arguments.  The positive absolute score forces
positive second moment of the probe by Cauchy--Schwarz.
This proves the lemma.
\end{proof}

\section{Excluding a visible frequency}

\begin{lemma}\label{lem:visible-atom}
Under the lower induction, neither \eqref{eq:prep-pin}
nor \eqref{eq:prep-shift} is possible for the ordinary
probe with \eqref{eq:conditional-original}.  The same
holds for a harmonic probe of the same width with
the stated two separate supports if it is an $L^2$
limit of finite linear combinations of translates of
the $h_i$ as in \cref{lem:replica-preparation}.
This includes the stated finite reserve cuts.
\end{lemma}

\begin{proof}
We first note how the conditional assertions in
\cref{lem:replica-preparation} are read on a symmetrized
mixed system.  Averaging the order preserves them by
testing at finite chart size, including arbitrary extra
settings in the test.  The entire chart at each finite
stage has the assertions, and all the identities are
equivariant under relabeling.  Give the actual raw entries
their independent laws.  In a test one can condition
on their values and use the corresponding assertions of
the table, with common exterior.  Taking increasing
finite tables gives the same conditional assertions
against the indicated full trajectories and the raw
entries.  In particular the random ordering need never
be retained in the conditioning.  The support
requirements are preserved by symmetrization since
our constraints are hereditary for arbitrary disjoint
blocks.

For the ordinary case apply
\cref{lem:replica-preparation,compact:replica}.  In the
resulting symmetrized one-copy system there is an
all-moment lower witness correlated with $p$, obtained
on its trajectory with finitely many marks.  The old
equalities hold for this witness on all required
backgrounds.  Indeed the comparisons used in its
construction commute with the raw changes and every
unmarked compression is approximated away from a
specified switch, as in \cref{lem:prescribed-comparisons}.
Use \cref{cor:mixed-type,lem:mixed-lower}.  The
conditional law of each accompanying response given
the witness is $\mu$.  Here one may keep the additional
controls fixed on the aligned chart to read its
restriction as a legal old chart.  By centering of
$Y$ and \eqref{eq:conditional-original}, the conditional
mean of $p$ given the witness vanishes.  This contradicts
the correlation.  This argument also rules out any
instance of the final assertion of
\cref{lem:replica-preparation} with the same conditional
representation.

In the harmonic case apply the two lemmas first to
the harmonic probe $p$.  In the resulting symmetrized
one-copy mixed system, let $Z'$ be the stable lower field
of the harmonic source generated by the resulting
lower witness, the raw data and their finite placements
and translates.  Take the witness from the active sites
$O$ and use \cref{cor:mixed-type}.  The extra alphabet
$A$ is now an ordinary independent input at size $r$,
with the associated independent auxiliary ancestors.
We use its actual finite translations at size $r$.
They preserve the other raw inputs, including the events
of complete primary prescription.  We can include the
current values of this alphabet in $Z'$.  Only stability
under their translations is needed.  Keep the compact
outputs and the old responses out of the generating
list.  Since $P_{Z'}p\ne0$, the retained approximation
gives an actual translate $h$ of some $h_i$ with
\[
                           \|P_{Z'}h\|_2>0 .
\]
Use its corresponding compact output, denoted by $v$.
It has \eqref{eq:conditional-original} given the
trajectory of $v$ and the harmonic source.  All these
data are on one system.  We apply the relative square
calculation again, now using $v$ and $Z'$.

In detail let $D\subset V$, $|D|\ge r$, and work under
$E(D)$.  Use the $A$ shifts on $\binom Dr$ and write
$h_\rho,v_\rho$ for the cuts.  By
\eqref{eq:prepared-major} and conditional Jensen,
\[
                  |P_{Z'}h_\rho|\le P_{Z'}|v_\rho|^2
                    \qquad\text{on }E(D).
\]
All the projections to $Z'$ commute with the finite
shifts.  On the square over $Z'$ write
$F'=v\otimes\bar v$.  The diagonal invariant projection
on these rows is denoted by $J_{A,D}$.  With norms
conditional on $E(D)$ one has
\begin{align}
 \|J_{A,D}F'\|_{2,E(D)}^2
   &=\sum_{\rho,\sigma}
            \|P_{Z'}(v_\rho\bar v_\sigma)\|_{2,E(D)}^2
                                                            \nonumber\\
   &\ge\sum_\rho\|P_{Z'}|v_\rho|^2\|_{2,E(D)}^2
     \ge\sum_\rho\|P_{Z'} h_\rho\|_{2,E(D)}^2
      =\|P_{Z'} h\|_2^2 .                       \label{eq:second-replica}
\end{align}
The first equality follows by expanding the projection
as the sum of the equal-frequency tensors and using
relative independence.  The last uses Parseval and the
unmarkedness of $P_{Z'}h$ on $V$, so the final norm is
unconditional.  The event belongs to $Z'$ and is
preserved by all translations being averaged.

We give the width argument for this second application,
where just the subgroup $A$ is acted on.  On a complete
patch with these rows and further fresh sites, the cuts
of $v$ have the original primary dictionary with full
derivatives restricting to the prescribed characters on
$A$.  This is precisely the support of the compact
output retained through preparation.  Hence at any
fixed cut on $D$ the link vector belongs to the sum
of the spans \eqref{comparison:primary} without pins,
over all full frequency lists $X$ restricting to this
cut.  Indeed separate the possible derivatives on
$\binom Dr$ in the ordinary dictionary and take its
links.  All bounds here are fixed for this record.
For clarity, the prescribed comparison for any
displacement $a$ with $Xa=0$ has a fixed positive
lower bound on the corresponding span.  To split the
\emph{vector} for all fresh sizes simultaneously, take
the finite unions of the corresponding band events.
We give this step explicitly below.  The resulting
pieces for two equal $A$ cuts have
$(X-Y)|_A=0$.  Thus \cref{compact:strict-gated} with
no pin projections puts $J_{A,D}F'$ on the class
event with at most $|G_{\rm old}|^2/|A|$ colors.

Here are details of the splitting step, which also
follow by using the joint primary Gram.  At fixed $D$
one may work on a single copy conditional on $E(D)$.
The comparison algebra on the full column of row bits
at each fresh $s$-set has local unit Gram vectors
as in \cref{lem:prescribed-comparisons}.  Test the
orthogonal complement of the stated link span in
the forced Gram of the cut.  This is zero, so at
almost every joint spectral point the constraints hold
for the local matrix tensors on every finite patch.
Apply \cref{comparison:separation} with the finite
choice of $X$ shared by all cells.  The nuisance arrays
have $O_D(n^{s-1})$ logarithmic count.  For each $X$
the local space at a cell has the form
$e(\eta\cdot t)H(Xt)$, with $t$ the list of row bits
and $H$ arbitrary.  Thus at almost every such point
one full $X$ gives all the required ratios with
uniformly bounded proper errors.  More precisely one
choice of $X$ has positive probability in the local
array law at this spectral point.  Admissibility for
that choice on the entire array is invariant and
hence has probability one by dissociation.  Equivalently the
cut lies in the union of the corresponding simultaneous
band events.  Use thresholds in gaps below the fixed
bounds.  Disjointify by the first successful $X$ in
a fixed ordering.  The resulting pieces have all
finite moments by \cref{lem:bias-cutoff}.  They have
the required proper spans separately, so their
products on the relative square obey the stated class
test, by exactly the zero-pin case of
\cref{compact:strict-gated}.

The lower bound in \eqref{eq:second-replica} now gives
a uniform positive bound on the class projections of
$F'$ itself, by pairing with $J_{A,D}F'$.  Its primary
width is at most $|G_{\rm old}|^2$.  Apply
\cref{lem:prescribed-comparisons} and the prescribed
version of \cref{compact:primary-reduction} as in
\cref{lem:replica-width}.  This gives \eqref{eq:prep-score}
at strictly smaller width.  The final assertion of
\cref{lem:replica-preparation} applies since $Z'$ is
on the source of the retained conditional representation
of $v$.  The ordinary contradiction already proved
therefore applies to $v$.  This proves the harmonic
assertion.
\end{proof}

\section{Diffuse projected posteriors}

\begin{lemma}[Diffuse projected posteriors]\label{lem:posterior-diffuse}
Use the ordinary probe or a harmonic probe in
\cref{lem:visible-atom}, with its own finite shift group
$G$ and dual $E$.  Fix a nonzero $A\le G$, write
$C=A^\perp$ and let $\nu_A$ be its conditional spectral
measure, with masses
\[
           \nu_A([l])=P_{I_A}|P_l^{A,W}p|^2 .
\]
Suppose $A'\ge A$, $L\ge C$, and at least one inclusion is
strict.  Assume throughout that there are the required
repeated pins or reserve charges generating $L$ as in
\cref{compact:strict-gated}.  Every nonzero coordinatewise character image of
\[
                     P_{D_L\cap I_{A'}}\nu_A
\]
is diffuse almost surely.  This holds with either the free
or the increasing zero convention on the pin field.
The cylinder masses are lower measurable in the sense
including the contact prescriptions above.  These conclusions
also hold for the $L^2$ limits with all moments of the
stated probes if the approximations converge in $L^4$,
and the diffuse conclusion holds for $L^2$ approximation
alone for probes of finite second moment.
\end{lemma}

\begin{proof}
On the finite patch of a cylinder the $A$-frequency cut
is a finite sum of translates of the probe.  Off that
patch every such translate has the original primary and
pin supports.  Since $|L|>|(A')^\perp|$, apply
\cref{lem:strict-product,compact:marked} with $A'$ to
the product of the cut and its conjugate.  The projection
of the original $I_A$ average to $I_{A'}$ uses simply
$I_{A'}$.  This gives lower measurability of each
cylinder.  Take one stable lower field $Z_0$ containing
all these witnesses.  There are only countably many
windows, and the common zero prescriptions are
compatible on charts away from each fixed finite list
of marks.

A nonzero character is given by $0\ne a\in A$.  For
the associated cyclic frequencies $\rho$ on $W$ the
projected image masses are precisely
\[
        b_\rho=P_{D_L\cap I_{A'}}
                            |P^{\langle a\rangle,W}_\rho p|^2 .
\]
Indeed averaging over $A$ eliminates cross terms among
the finer frequencies.  By projection and measurability,
\[
 \|J_{\langle a\rangle,W}(p\otimes\bar p)\|_{L^2(\Omega^2_{Z_0})}^2
     \ \ge\ \sum_\rho \|P_{Z_0}|P^{\langle a\rangle,W}_\rho p|^2\|_2^2
     \ \ge\ \sum_\rho\|b_\rho\|_2^2 .
\]
The first inequality is the diagonal part of the
calculation in \eqref{eq:second-replica}.  The last sum
decreases to the expected sum of the squared atomic
masses by refinement of cylinders.  A positive limit
contradicts \cref{lem:visible-atom}.

For the last assertions, a fixed cylinder converges in
$L^2$ under $L^4$ approximation, or in $L^1$ under $L^2$
approximation.  Lower measurability passes to limits
using a single countable union of witnesses.  For
diffuseness the expected total variation distance of the
conditional measures for $p,q$ is at most
\[
                     \|p-q\|_2(\|p\|_2+\|q\|_2).
\]
Indeed use Cauchy--Schwarz and Parseval on any finite
cylinder partition, conditional contraction, and
refinement.  Pushforward cannot increase this distance.
Take a summable subsequence.  Almost sure total variation
limits of diffuse measures are diffuse.
\end{proof}

In particular the nonzero time projections in the atomic
argument use $A'$ strictly larger, and a new nonzero
charge in $E/C$ uses $L$ strictly larger.  One may take
additional commuting pin projections by including them
in the projection.  A conditional projection of a diffuse
nonnegative random measure stays diffuse. First truncate
the mass if needed, use the squared cylinder sums and
Jensen, and then use total variation approximation.

\part{Geometry and probability on finite charts}
% --- frame1 ---
\chapter{Geometry on parameter charts}\label{frame:geometry}

This chapter gives two consequences of the freedom to choose a common
exterior in a parameter map.  They will be used for Gaussian observations
and for choosing coordinates of finite-dimensional subspaces at many
words at once.

\section{Conventions and extraction}

We may use a single finite alphabet $\mathcal A$ on all nonempty sets of
size at most $d$.  Indeed, for a hierarchy of surjections first assign
letters from the finest alphabet, then take the required ancestors on each
support.  This projection is onto and commutes with parameter maps.
When lifting a response chart this way, include in the closed
constraints equality of its values on words with the same projection.
These equalities are hereditary by commutation, so the attainable
one-word laws and their extreme points are unchanged.
Write
\[
  \mathcal I_n=\{I\subseteq[n]:1\le |I|\le d\},
  \qquad W_n=\mathcal A^{\mathcal I_n}.
\]
In a parameter map $L:W_m\to W_n$ one takes successive nonempty
blocks $B_1<\cdots<B_m$ and a fixed exterior assignment.  At a cell
inside the union of the blocks use the letter indexed by its block
support, including when the cell meets a block several times.

Call data on these charts \emph{canonical} if their restriction along
every parameter map agrees with the data on its domain.  For probability
laws restriction means taking the indicated joint marginal.  We will
use the following consequence of \cref{lem:parameter}.  On a sequence
of charts of dimensions tending to infinity, consider countably many
types of data on their subcharts, compatible with restriction.  Assume
that for each fixed dimension and fixed finite list of data the possible
values lie in a relatively compact subset of a metrizable space.  After
passing to parameter subcharts of increasing dimensions and to limits
we can make the data canonical.  In fact, for any finite stage, color each
embedding of each of the prescribed dimensions by a cell in a finite
partition of its restricted data into sets of small diameter.
Use \cref{lem:parameter} simultaneously on the finitely many dimensions.
Now increase the stages, decrease the diameters to zero and take a
diagonal subsequence.  The law version uses tightness and weak
convergence.  For instance, one may retain a sequence of integer
distances in $\N\cup\{0,\infty\}$ by compactifying at infinity.
When retaining additional information only about distances with finite
limit, first restrict to bounded values of those distances.  All
one-word data agree at all words of every limiting chart, using the
empty set of variables and an arbitrary exterior.  Equivalently one
can include ordinary word colors in the extraction.

The old response takes values in a compact metrizable space.
We use that its constraints on each chart are closed and hereditary
under parameter maps.  Its common one-word law $\mu$ is extreme
among the measures admitting such a chart law in every dimension.
Thus if a random measure $\nu$ has barycenter $\mu$ and almost every
value admits all these chart laws, then $\nu=\mu$ almost surely.
Indeed, a nonconstant integral against a continuous function would give
a nontrivial convex decomposition by separating two ranges of that
integral.  The set of attainable measures is compact and convex by
taking marginals of probability laws supported on the closed
constraints and intersecting over dimensions.

\section{Alignment of Gaussian lists}

\begin{lemma}\label{frame:gaussian}
On arbitrarily large charts let $X_w$ be legal responses of common
extreme law $\mu$ and let $V_w$ be additional observations in a Polish
space with uniformly tight laws.  Suppose there is a jointly Gaussian
family with a designated orthonormal list of a fixed finite length at
each $w$.  Each entry is real, centered and has variance one.  There
may be further chart variables $W$ jointly independent of the whole
Gaussian family.  Assume joint tightness on each fixed finite chart
for these variables, with compatible restrictions.

Each designated list can be extended to an infinite orthonormal
sequence $Z_w$ so that, after canonical extraction, the following holds.
Write $p(z)$ for the conditional law of $(X_w,V_w)$ given $Z_w=z$,
the same at all words.  There are laws in every finite dimension,
with a \emph{single} standard Gaussian sequence $Z$ independent of
$W$, the same joint law of $W$ as in the extraction, the original
closed response constraints, and
\[
                \mathop{\rm Law}(X_w,V_w\mid Z)=p(Z)
                         \quad\text{for every }w .
\]
In particular the $X$-marginal of $p(Z)$ equals $\mu$ almost surely.
Closed relations between $V$ and $W$ can be kept.  The extension of
the lists can be made before further canonical extractions of joint
laws preserving the stated hypotheses.
\end{lemma}

\begin{proof}
Realize the Gaussian family as an isonormal process $Z(h)$ over
a real Hilbert space and add independent directions as needed.
For each bounded real test $\phi=\phi(X_w,V_w)$ of modulus at most
one and $j\ge1$, use the symmetric tensor $T$ specified by
\[
 \E\!\left[\phi\,{:Z(h_1)\cdots Z(h_j):}\right]
          =\langle T,h_1\otimes\cdots\otimes h_j\rangle .
\]
The Wick product here is the mixed derivative at zero of
$\exp(Z(h)-\|h\|^2/2)$ with $h=\sum_i t_i h_i$.  The inner product of
two such generating functions is $\exp(\langle h,h'\rangle)$.
Differentiation gives the sum over the $j!$ matchings on tensors of
degree $j$, so the map into $L^2$ has norm at most $\sqrt{j!}$.
In particular $\|T\|\le\sqrt{j!}$, also the bound for the
Hilbert--Schmidt norm of its contraction in one variable.

Take a countable determining family of bounded continuous real tests
of the pair and use the first $k$ tests and $1\le j\le k$ at stage
$k$.  Enlarge the retained list at the word to include the first $k$
right singular directions of each such contraction, or all its
nonzero directions if there are fewer.  Start with the designated
list.  Complete orthonormally, padding each stage to a fixed length
$D(k)$ independent of the chart and word.  If $P_k$ is projection on
this initial span, telescoping in the $j$ factors and symmetry give
\[
 \left|\left\langle T,\bigotimes_i h_i-\bigotimes_i P_kh_i\right\rangle\right|
       \le j\sqrt{j!/(k+1)}
              \qquad (\|h_i\|\le1).
\]
The estimate uses the bound on the $(k+1)$st singular value.  In
particular it holds for vectors taken at any other words.

Make the joint laws canonical, including the resulting countable lists.
The estimates pass to the limit on every fixed Wick product of list
entries, by Gaussian moment bounds and convergence of covariances.
Indeed, projection onto the first $D(k)$ entries at $w$ uses just
covariances with these entries.  By conditional Gaussian integration
of the generating function, the Wick product on the projected vectors
is the conditional expectation of the original Wick product on that
initial list.  Thus, letting $k$ tend to infinity, martingale convergence
and the estimate show that on every fixed limiting chart
\begin{equation}\label{eq:frame:wick}
    \mathop{\rm Law}(X_w,V_w\mid (Z_v)_{v\in W_m})=p(Z_w).
\end{equation}
Here Wick products span a dense subspace of the Gaussian $L^2$, by
polynomial density on finite-dimensional Gaussian spaces and
exhaustion.  Linear dependencies among different words cause no
problem.  This argument uses only the estimates on joint laws and
the common one-word law.  It therefore works also through the
further extractions in the statement.

Fix $m$.  The covariance of the $W_m$ lists has the decomposition
in \cref{lem:canonical-gram} with alphabet $W_m$.  To see this, use
$n$ rows in each of $m$ successive columns.  Given letters from
$W_m$ on row supports, assign a cell the entry indexed by its column
support in the letter named by its row support.  A row parameter map
lifts to a parameter map with the same row blocks in each column.
For constant row letters the lists have precisely the original
$W_m$ law by canonicity.  This verifies the required covariance
hypothesis.

For clarity, let $H$ denote the real coordinate Hilbert space.
On its complexification the covariance blocks have the form
\[
 C_{ab}=\sum_j (M_j)_{ab} E_j,\qquad
 E_j\ge0,\qquad \sum_j E_j=I,\qquad M_j\ge c_j\mathbf J,\quad c_j>0,
\]
where $\mathbf J$ is the all-ones matrix, $M_j$ are correlation
matrices, and $j$ ranges over a countable list.  Take conjugate
pairs of summands, using half weights if necessary.  Dilate by
the isometry $h\mapsto(E_j^{1/2}h)_j$ into the sum of the coordinate
spaces.  On that sum the enlarged Gaussian covariance is the
direct sum of the blocks $(M_j)_{ab}I$.  The isometry and all
covariances respect the real form obtained by conjugating and
interchanging paired spaces.  Restriction to the real image gives
the required Gaussian law.

In finitely many paired sectors and finitely many paired basis
directions replace $M_j$ by
\[
                       (1-t)M_j+t\mathbf J,\qquad 0<t<1 .
\]
The two matrices have the same kernel, since $M_j\ge c_j\mathbf J$.
The change is therefore absolutely continuous on this finite
Gaussian space, and hence also on projecting to the original
lists.  It preserves every one-word Gaussian marginal exactly.
Exhaust the sectors and directions and let $t$ tend to one.
The covariances tend to the common-list covariance, by the
isometry and approximation by finite sums.  This gives convergence
to the diagonal law on every finite projection.

Use these changes on the Gaussian marginal, keeping the conditional
law of the other variables given the lists.  The constraints persist
by absolute continuity, and independence of $W$ from the Gaussian
family keeps its law fixed.  Each $(X_w,V_w,Z_w)$ law is unchanged
by \eqref{eq:frame:wick}.  Thus joint tightness gives a limit
with the desired common Gaussian sequence, all these marginals,
and all the asserted closed constraints.  Conditioning on that
sequence gives legal laws in each dimension on a common set of
full measure, by countability of dimensions.  The extremality
observation at the beginning of the chapter proves the last
assertion about $\mu$.
\end{proof}

\section{Equivalences and local changes}

Suppose that $\sim$ is a canonical equivalence on the words.
A kind of change consists of a cell of size $r\le d$, its assignment
$\tau$ on nonempty proper subsets in the induced order, and two letters
$a,b$ for the cell itself.  Call it allowed when the two $r$-words
$(\tau,a),(\tau,b)$ are equivalent.  There are only finitely many
kinds.

\begin{lemma}\label{frame:equivalence}
Equivalent words have equivalent restrictions to every subset.
They can be joined by allowed changes at single cells.
\end{lemma}

\begin{proof}
For the restriction, keep the positions of the given subset
$I\subseteq[n]$ as singletons and give each remaining position a large
pool in the appropriate order gap.  In each pool take the same
nonempty set $B$ of row indices as a variable block.  The two
embeddings of the equivalent words have the same class, for every
such $B$ and common exterior.  Label classes in the reservoir chart
by distinct basis vectors of a free abelian group.  Regard the cells
touching the pools as row cells, recording in each type their
positions in the columns and fixed vertices, including any repetitions
of column indices in distinct rows.  The two words prescribe fixed
patterns on every set of rows.  With the interior on $I$ fixed to the
first or second word, let the class vector be respectively $F$ or $G$
of the remaining assignment.  We have
$F(z[P|B])-G(z[Q|B])=0$ for all backgrounds and nonempty $B$,
where the brackets indicate replacement at the row supports contained
in $B$.  By \cref{lem:signed} we get $F(z)=G(z)$ for a common
assignment.  This proves equivalence on $I$ by canonicity.  If
there are no remaining positions the assertion is immediate.

Now change the first word to the second in increasing order of cell
size.  For any cell, restrictions of the two words there are equivalent.
By induction all changes on its proper cells are available inside
this restriction, leaving the top letter unchanged, since a single
allowed change can be performed with arbitrary common exterior.
Thus the required change at the top is allowed with the proper
letters of the second word.  Taking the cells in that order gives
the claim.
\end{proof}

\section{A uniform bound for canonical distances}

\begin{lemma}\label{frame:diameter}
Suppose that $D_n$ are canonical extended distances on $W_n$, finite
exactly within classes of a canonical equivalence relation.  Assume
that $\exp(-tD_n)$ is positive semidefinite within each class for
every $t>0$.  Then all the finite distances on all dimensions have
one finite upper bound.
\end{lemma}

We prove the following quantitative assertion.  If $K_n$ are
canonical real positive semidefinite kernels of diagonal one, and
\[
        1-K_r((\tau,a),(\tau,b))\le \eta
\]
for each allowed kind, then
\begin{equation}\label{eq:frame:uniform}
           1-K_n(w,v)\le C(d,\mathcal A)\eta
                           \qquad(w\sim v).
\end{equation}
This implies \cref{frame:diameter} by taking $K_n=\exp(-tD_n)$,
extended by zero between classes.  Divide by $t$ and let $t\downarrow0$
with the finite maximum over the allowed kinds on the right.

We need a scalar representation which retains the order of a local
context.  We give details, since symmetrizing the kernels and
forgetting the orders could mix different kinds of changes.

\subsection{A representation with vertex orders}

Give the vertices independent uniform order marks $O_i\in(0,1)$
and conditionally use the kernels with vertices sorted increasingly.
For $k=|\mathcal A|$ and a matrix $T$ on the tensor product of the
cell coordinate spaces $\C^k$ set
\[
      \Phi_n(T)=k^{-|\mathcal I_n|}
                \sum_{u,v\in W_n} T_{uv} K_n(u,v)
\]
in this ordering.  This is a positive functional of mass one.
Inserting identities off a smaller vertex set gives its corresponding
functional, since the omitted cells are averaged over a common
exterior.  Choose positive matrices $P_z$ spanning the Hermitian
matrices over the reals and summing to $I$, for example the scaled
rank-one projections from the coordinate basis and bases replacing
a pair by their real or imaginary normalized sums and differences.
The probabilities $\Phi_n(\bigotimes_I P_{z_I})$ give a consistent
joint exchangeable array of order marks and cell colors $Z_I$.
Here and below a partial measurement uses identities in every
omitted cell.

Given all order marks and all colors except $Z_I$, the conditional
probabilities at $I$ have the form $\operatorname{tr}(D_I P_z)$
with $D_I$ positive of trace one.  Indeed the analogous finite
conditioning gives a normalized positive functional by insertion
of a matrix at $I$.  Take martingale limits, using compactness and
uniqueness by the spanning property.  Set
$L_I(a,b)=k\operatorname{tr}(D_I E_{ab})$ for the matrix units.
This is a positive semidefinite matrix of trace $k$.

Split the countable vertices into infinite active and reservoir parts.
Let $z$ consist of the reservoir marks and reservoir-only colors.
For each nonempty active $I$ let $T_I$ consist of the colors of cells
meeting the active set in exactly $I$ and the reservoir in a nonempty
set.  Include $O_i$ in $T_{\{i\}}$.  Put $T_\varnothing=z$ and
$\mathcal E_I=\sigma(T_J:J\subseteq I)$.  Write $\mathcal E$ for the
field of all the $T_J$.  We record three conditional independence
facts.

First, given the proper $T_J$ of $I$, the variable $T_I$ is
conditionally independent of all $T_K$ with $I\not\subseteq K$.
Indeed center a bounded test by its conditional expectation on those
proper fields.  Against a cylinder of the opposing tests approximate
the centered test in $L^1$ by a cylinder on $\mathcal E_I$.  Move every
active vertex of the opposing cylinder outside $I$ to a fresh reservoir
position, fixing the first cylinder.  Exchangeability preserves the
integral with this approximation.  The moved tests now use only proper
fields.  Restore the centered test at the same error and use its
conditional mean zero.

Second, the law of an internal $Z_I$ given all the other observations
is measurable on $\mathcal E_I$ and the proper internal colors.
The identical centering argument works, since the opposing cylinder
omits $Z_I$ and after the move every internal color it uses is proper
in $I$.  Conditioning on $\mathcal E$ instead of the full complement
also yields a kernel on $\mathcal E_I$ alone, by the same proof against
exterior cylinders.  Third, conditional on $\mathcal E$ the internal
colors are mutually independent.  At singletons the second assertion
already gives conditional independence from the remaining colors.
Induct on face size.  The smaller colors are jointly independent of
the current and larger ones over $\mathcal E$, by successively removing
their tests.  Thus conditioning on them has no effect on the current
color, and the second assertion gives the same independence at this
size.  In particular every active $D_I$ is measurable on
$\mathcal E_I$.

The first assertion now realizes the $T_I$ in increasing size using
independent uniform variables at nonempty faces and common kernels
depending on their proper $T_J$, conditionally on $z$.  To fix versions,
use exchangeability to transport a version at each size and average
over permutations of that size.  The kernels are countably generated
and can be sampled by uniform variables by standard disintegration.
The $O_i$ are themselves independent uniform given $z$.  Take them
first at each vertex and use a further independent uniform for the
remaining singleton data.  Denote all fresh uniforms at $I$ by $U_I$.
Thus $L_I$ is a function of $z$ and the $U_J$, $\varnothing\ne J\subseteq I$,
with the same rule at a given size.  An unused uniform at grade $d$
is harmless.  By conditional independence and spanning, for a partial
list $\mathcal D$ of internal cells the expectation of the matrix
units at these cells, with the normalization $k^{|\mathcal D|}$, is
\[
                        \E\prod_{I\in\mathcal D} L_I(a_I,b_I).
\]
This equality also holds conditionally on the indicated order marks,
using their induced order on the left.

\subsection{Removing numerical dependence on the order marks}

We verify that, at almost every fixed $z$, the conditional joint law of
any finite internal matrix list given its vertices' order marks depends
only on their relative order.  First condition on \emph{all} order marks,
without fixing $z$.  The joint law of the matrices then has this property.
In detail, for the internal vertex list and each individual measurement
being recovered, approximate its conditional matrix by using all
other measurements on the internal vertices and the first $l$ outside
indices in each gap of their order marks.  Condition also on all order
marks.  Such a choice of finite indices based solely on the order marks
is valid by countability.  The laws of these approximating matrices
depend only on the relative order, by the prescribed finite measurements
with all other cells omitted.  The sets exhaust all outside indices,
so martingale convergence proves the assertion for the joint law of
the actual matrices.  This step uses the intrinsic conditional matrix
given \emph{all} other measurements proved above.

For a fixed bounded real continuous test of a matrix pattern, prescribe
successive disjoint rational intervals for its ordered vertices.
Compare the conditional means given $z$ for two choices differing in
one interval inside the gap of the neighboring intervals.  Select the
other active vertices with marks in their prescribed intervals and use
two lists of $l$ further active vertices with marks in the two intervals
being compared, by taking successive indices meeting the prescriptions
in separate infinite lists.  Given $z$ the order marks on the selected
vertices have the specified independent interval laws.  The other
labels use the independent uniforms just described.  Thus the
conditional means given $z$ of the two empirical test averages are
the desired two interval means.  Given all the order marks alone,
every term has the same first moment and every pair of different
terms has the same product expectation.  This follows from the preceding
paragraph on the union of their vertex lists, since reversing two
placements of the variable vertex just interchanges the factors of
a real product.  Hence the mean square of the difference of the averages
is $O(1/l)$.  Jensen gives equality of the two interval means given $z$.

Shrinking and moving intervals one at a time connects any two such boxes
of intervals.  For example the open ordered simplex is connected, so
a path between points of the two boxes is covered by a chain of
overlapping ordered rational boxes, and within overlapping boxes one
can first shrink into their intersection.  Use a countable determining
list of tests and the countable family of boxes.  They determine the
conditional measures on the simplex, proving the asserted dependence
only on order almost everywhere.

\subsection{Normalizing the diagonal}

Put $p_I(a)=L_I(a,a)$.  For any partial list of cells and any letters,
\[
  \E\left[\prod_{I\in\mathcal D}p_I(a_I)
                    \ \middle|\ z,(O_i)_{i\in\bigcup\mathcal D}\right]=1 .
\]
Indeed, with only the marks conditioned on, this follows from the
diagonal of $K$.  Two disjoint copies in the same respective order
intervals give the identity again on their union.  By independence on
disjoint tuples given $z$, the latter identity gives second moment
one for the corresponding conditional mean given $z$.  The first
moment is one as well.  Use the countable boxes and the conclusion
about order marks above.

We claim more precisely that
\begin{equation}\label{eq:frame:proper}
              \E_{U_I} p_I(a)=1
\end{equation}
at almost every fixed $z$, order marks and proper uniform labels.
At a singleton the integration is over the extra uniform with the
order mark held fixed, and this case was just proved.  In grade $r>1$
fix successive role intervals and sample two independent points in
each, using the independent uniforms for all nonempty faces.
Put $h=\E_{U_I}p_I(a)-1$ on a transversal tuple.  The expectation
of the product of $h$ over the $2^r$ transversals is zero.  Expand and
use the partial-list identities, integrating the independent top
uniforms.  For arbitrary functions $g_J$ of modulus at most one on
the individual proper nonempty uniform labels, we have, at fixed $z$,
\[
 \left|\E\left[h\prod_{\varnothing\ne J\subsetneq [r]}g_J(U_J)\right]\right|^{2^r}
        \le \E\prod_{\omega\in\{0,1\}^r} h_\omega=0 .
\]
Indeed at each position condition on the labels avoiding that position,
drop the tests using only these and apply Cauchy--Schwarz to duplicate
all the labels involving the position.  This duplicates each role mark
in its own interval.  The surviving factors after all $r$ steps are
the indicated real functions $h_\omega$.  The product tests span a
dense subspace on the proper variables.  This proves
\eqref{eq:frame:proper}, by the countable interval cover.

For any assignment $w$ we can therefore tilt the uniform-label law
given $z$ and the order marks by the density
$\prod_I p_I(w_I)$.  On every down-set of faces the marginal uses
exactly the factors of that down-set.  Integrate the omitted uniforms
in decreasing size using \eqref{eq:frame:proper}.  Disjoint induced
patterns remain independent given $z$, also when order intervals are
prescribed.  Define on positive denominators
\[
 W_I(a,b)=\frac{L_I(a,b)}{\sqrt{p_I(a)p_I(b)}} .
\]
The matrix at a cell is positive semidefinite.  Hence $|W_I(a,b)|\le1$,
and the unnormalized cross entry is zero on a vanishing denominator.

\subsection{The exceptional sectors}

Fix an allowed kind $(r,\tau,a,b)$.  Replace the $r$ vertices by
successive pools, each initially of size $N$, with marks sampled in
successive intervals.  Pull both assignments back by the support of
the pools met by a cell.  This gives a parameter map for every
realization of the marks.  Thus the real Gram entry is at least
$1-\eta$.  The conditional expected product of the $L$ entries given
$z$ is bounded in modulus by one, by the diagonal normalization and
Cauchy--Schwarz.  Both assertions remain true for arbitrary positive
pool sizes.

The two label laws tilted on a single ordered tuple have Hellinger
affinity $\alpha(z)$, the integral of the square root of the product
of their densities.  The modulus of the conditional expected product
on the entire array is at most $\alpha(z)^N$.  First bound it by the
affinity on the whole array, then project to $N$ disjoint transversal
tuples, using Cauchy--Schwarz on the omitted variables.  The down-set
marginals give the stated power.  Thus the set of $z$ on which the
two local tilted laws differ has mass at most $\eta$, by taking
$N\to\infty$.  This set is independent up to null sets of the chosen
intervals, since equality of densities is a test of the local matrix
array.  After discarding these exceptional sets for all allowed kinds,
we have $p_I(a)=p_I(b)$ on the corresponding proper tilted contexts.
By \cref{frame:equivalence}, equivalent full words have identical tilted
laws on every remaining sector.  Indeed one allowed change replaces
just one density, and the equality holds wherever the proper densities
are positive.

Next discard at most $\eta$ more per kind to ensure
$|W_I(a,b)|=1$ almost surely in the common local tilted law.
If its mean modulus there is strictly below one, use the same
$N$ disjoint transversals to bound the modulus of the replicated
conditional Gram by the $N$th power of that mean.  All other
normalized entries are bounded by one.  On previously discarded
sectors we only use the bound one on the conditional Gram.
Again the local violation event depends just on the matrix law.

We now force the phases to equal one, in descending order of $r$.
In the replicated contrast for a current kind, every higher changed
entry is an allowed change in the proper context of the first word.
To see this, restrict the equivalent words to the given cell, then
change the proper cells of the second restriction to those of the first
in increasing size, keeping its top letter.  The proof of
\cref{frame:equivalence} permits exactly these changes.  Thus on sectors
already retained, all these higher entries contribute one under the
common tilted law.  The product left is precisely that of the phases
$W_I(a,b)$ on the transversal $r$-tuples.  This array is separately
exchangeable in the pools and independent on disjoint tuples given $z$.
In fact its down-set consists of partial transversals, with letters
prescribed solely by their roles.  The mark laws are independent
within each role interval and the tilted down-set laws are consistent
for arbitrary pool sizes.

Here is the gap for such an array of phases.  If one entry differs
from one with positive probability, the infinite array fails to be
identically one almost surely by disjoint independence.  The iterated
Ces\`aro upper limit in the $r$ pool sizes of the real expected product
on a rectangle is then at most $1-2^{1-r}$.  For the first pool use the
exchangeable sequence of products over the remaining fixed lengths.
An exchangeable sequence on a compact metric space is a mixture of
independent identically distributed sequences.  For this fact take a
subsequential law of the empirical measures and test on finitely many
coordinates.  Sampling with replacement from the empirical measure
changes the without-replacement test expectation by a quantity tending
to zero.  On a component with mean phase $a$ the product expectation
over $n$ entries is $a^n$, so its Ces\`aro mean tends to
$\1_{\{a=1\}}$.  This yields precisely the probability that the
sequence is identically one.

We are left with an array valued in a countable product of circles,
one coordinate per position of the first pool, asking for the
rectangular product to be the identity.  For each next pool and its
exchangeable sequence of such products the Ces\`aro upper limit of
the identity probability is at most
\[
     1-\tfrac12\Prob(\text{the whole sequence is not the identity}).
\]
On an independent component not concentrated at the identity choose
the first coordinate with mean different from one.  The identity
indicator is bounded by $(1+\operatorname{Re} v)/2$ for the product
$v$ in this coordinate.  Its averaged bound tends to $1/2$.  On other
components use one.  Iteration gathers all the removed coordinates
in the product of circles and proves the asserted gap.

At every choice of lengths the unconditional real Gram is at least
$1-\eta$.  Apply bounded reverse Fatou successively to the Ces\`aro
averages.  At most $2^{r-1}\eta$ of the remaining mass can violate the
desired phase identity for this kind.  The matrix-law argument again
makes the conclusion valid in every order interval.  After the finite
descent, for almost every retained $z$ the normalized entries between
any two equivalent words are one almost surely in their common tilted
law, by the restriction argument above.  Their conditional Gram is
therefore one.  On discarded sectors its real part is at least $-1$.
This proves \eqref{eq:frame:uniform} with $C$ equal to
$2(2+2^{d-1})$ times the number of allowed kinds and completes the
proof of \cref{frame:diameter}.

\subsection{Choosing coordinates}

For a family of subspaces $S_w$ over a field, take leading pivot sets
$P_w$ in a common ordered basis.  Inclusion of subspaces implies
inclusion of the pivot sets, since they consist of the possible
leading indices of nonzero vectors.  Consequently
\[
 |P_w\triangle P_v|\le
 \dim S_w/(S_w\cap S_v)+\dim S_v/(S_w\cap S_v),
\]
where each dimension is that of the indicated quotient.  In this
formula and below a common intersection may first be factored out
so the spaces are finite-dimensional.  On growing parameter charts
retain these distances in the compactification by infinity and
canonicalize.  Finite limiting right-hand distance defines an
equivalence, by the triangle inequality.  On each such class the
pivot distances are uniformly bounded by \cref{frame:diameter}.
Indeed the exponential kernels for Hamming distance are products
of the positive two-point kernels with off-diagonal $e^{-t}$.

For maximal totally isotropic subspaces of a split space of dimension
$2n$, with basis vectors paired in reverse order and all other pairings
zero, a pivot set contains just one of each paired pair.  Two paired
pivots would give a nonzero pairing from the leading terms, and no later
terms could cancel it.  Dimension gives the assertion.  The complementary
coordinate subspace is consequently a common candidate for the second
summand of a polarization.  With the complement chosen at any one
member of a finite-distance class, every other member meets it in
uniformly bounded dimension, by the pivot bound.  For split quadratic
spaces we use a hyperbolic basis of singular vectors and their polar
pairing, so the complementary coordinate spaces are totally singular.
For a general subspace of a vector space the same pivot argument says
that it meets the coordinate complement in bounded dimension, and
its annihilator meets the annihilator of that complement in bounded
dimension when the dimensions agree.  These conclusions apply on
each fixed finite limiting chart, simultaneously for any fixed number
of pivot lists.  They do not require a bound on the quotient
dimensions in the right-hand side of the displayed inequality.

% --- frame2 ---
\chapter{Aligning finite-field observations}\label{frame:classes}

This chapter concerns fields in which a change of coordinates is a
convolution by a kernel of finite support.  The support bound for a
change between two words can depend on their entire parameter pattern.
The argument will use a finite space chosen for the final chart, even
though it must protect correlations with the response on a much larger
chart.

\section{The field laws}

Let $K$ be a finite field of size $q$ and characteristic $p$.  Use the character
\[
          \psi_K(t)=\exp(2\pi i\operatorname{Tr}_{K/\F_p}(t)/p),
\]
abbreviated by $\psi$ when $K$ is clear.  In Hermitian type write $K_0$ for
the fixed field of the involution.  A uniform linear map or form on
a countably generated $K$-space uses independent uniform allowed
coefficients in a basis.  This definition is invariant under basis
changes by the corresponding finite-dimensional assertion.

Here is the list of fields we use, with notation $Z$ for their values.
Each type specifies a law for a nonnegative integer $r$ and may include
finitely valued scalar parameters with a prescribed conditional law
given $r$.  We need only a finite list of types.  After sampling these
parameters, all the maps, offsets and forms in a given description are
uniform and independent.  Unless stated otherwise $\gamma$ maps
the label space to $K^r$.
\begin{enumerate}[label=(\roman*)]
\item\label{frame:binary-kind}
In characteristic two the symmetric sign field on $D$ is
\[
       Z(d)=q^{r/2}\1_{\{\gamma(d)=a\}}(-1)^{P(d)} .
\]
Here $a$ is a uniform offset in $K^r$, and $P$ is a binary-valued
function in the space of traces of affine quadratic polynomials over
$K$.  In a basis this allows the traces of all cross coefficients,
all binary linear functions and a binary constant.
\item
In odd characteristic the symmetric sign field has, simultaneously
for all $c\in K^\times$, entries
\[
       Z_c(d)=\zeta_c q^{r/2}\1_{\{\gamma(d)=0\}}\psi(cP(d)).
\]
The $\zeta_c$ have modulus one and are specified by the scalar
parameters and $r$.  The form $P$ is homogeneous quadratic over $K$.
\item
The Hermitian sign field is
\[
       Z(d)=\zeta q^{r/2}\1_{\{\gamma(d)=0\}}\psi_{K_0}(P(d,d))
\]
with a scalar of modulus one as above, and $P$ a Hermitian form.
\item
A rectangular count field on $D,D'$ is
\begin{equation}\label{eq:frame:countfield}
       Z(d,e)=q^r\1_{\{\gamma(d)=0,\ \gamma'(e)=0\}}\psi(P(d,e)).
\end{equation}
Here $\gamma'$ maps to $K^{r+c}$, with a fixed integer $c$ of either
sign and $r+c\ge0$, and $P$ is bilinear between the two spaces.
\item
A linked count field has \eqref{eq:frame:countfield} on a single
space $D=D'$, with $\gamma'=\gamma$.  The form $P$ is symmetric,
alternating or Hermitian, as specified by the type.  Alternating
includes the vanishing diagonal in all characteristics.  We use
Hermitian forms conjugate-linear in the first argument.
\end{enumerate}
A subspace of labels will mean one subspace per label space.  Thus
in linked type we always use the same subspace in both arguments,
in rectangular type a pair of subspaces.

\section{Frames on a chart}

There is a bounded list of slots at each word, and each slot has
a bounded list of principal evaluations of one of the fields.
Slots are partitioned into classes of the same type.  All slots in a
class have the same label space or spaces.  In the frame of any slot
the entire field has the law just specified.  All fields in different
classes are jointly independent across classes.

For slots $u,v$ of one class the field in frame $u$ is obtained from
that in frame $v$ by convolution with a finite kernel on the additive
group of arguments.  For several charges $c$ apply this separately at
each charge.  We spell out the finite information assumed about these
transitions.  On the dual group the multiplier $m_{uv}$ takes values
in a fixed finite group of roots of unity and
\[
               m_{uv} m_{vz}=m_{uz},\qquad m_{uu}=1 .
\]
This convention uses kernels acting by sums, so the kernel for $1$
is the unit mass at the origin.  A finite list of support labels
specifies subspaces such that the multiplier factors through restriction
of the dual variables to those subspaces.  In particular its kernel
is supported there.  Under a linear map of the label spaces we push a
multiplier forward by composing it with pullback of the dual variables.
This operation preserves the displayed identities.  On targets of
bounded dimension the possible pushed multipliers belong to a fixed
finite set.  These conventions apply in particular to multipliers
given by phases of tensors in a finite list of labels.

Suppose the support labels are in $S$, and the multiplier pushes to
$1$ on $S/\Gamma$ for $\Gamma\le S$.  The kernel then pushes to unit
mass at zero by Fourier inversion.  On $S$ the transition fixes every
array periodic under shifts in $\Gamma$, separately in each argument
for counts.  The inverse has the same properties.  Thus either both
arrays restricted to $S$ are periodic, in which case they agree, or
neither is periodic.  This includes all the support zeros.

We work with canonical chart data in the sense of
\cref{frame:geometry}.  These consist of the slot lists, types,
equivalence relations, support lists and multiplier descriptions, all
linear relations among the listed labels within each class, and all
joint laws of the responses and field evaluations in any frame on the
spans of the listed labels of its class.  In binary symmetric type
also include countably many auxiliary labels at every slot, linearly
independent of each other and the indicated principal and support
lists in that class.  Only restrictions on the chart in question are
part of the data.  In particular no upper bound on the number of
support labels of transitions is required across all dimensions.
One can realize the label spaces by imposing the recorded relations
on free spaces.  On a finite chart all the spaces needed except for
the optional auxiliary lists are finite-dimensional.

\begin{theorem}\label{frame:pinning}
In any such canonical system with legal responses of extreme common
law $\mu$, each $X_w$ is independent of its tuple of principal
evaluations.
\end{theorem}

The hypothesis on canonical data allows extraction from growing
charts as follows.  For each bounded list of slots one may have a
distance with integer values and infinity, such that finite limiting
distance specifies the classes.  For bounded distances retain the
support lists, with lengths bounded in terms of the distance, and the
values of the multipliers on their duals.  Record the finite label
relations, evaluations and joint laws as above.  Compactification of
the distance and canonical extraction apply if the evaluations are
uniformly tight.  The field hypotheses need only hold in the resulting
limits, including independence between distinct classes when their
distances diverge.  Coefficients in compact sets in any bounded-length
principal statistic can also be retained as one-word data.  Thus
\cref{frame:pinning} rules out a uniform positive correlation of a
centered bounded continuous response test with a bounded continuous
test of these outputs, or with one for which the tested products are
uniformly integrable and can be truncated.  For integer observations
any bounded statistic can be treated this way, by recording its values
on finite ranges and truncating.  One may adjoin the other field
evaluations to a coupling of the principal observations alone by
conditional probability, provided the latter have the required joint
law.  All such applications must maintain the legal response law.

\section{A separation of classes}

Combine the slots at one word belonging to the same class into a
single role.  Use one of their frames and enlarge its principal list
by the evaluations needed to recover the other slots by convolution.
This costs a bounded amount by the one-word data, and the formulas
are the same at every word.  Write $C_\rho(w)$ for the class of the
resulting role $\rho$.

\begin{lemma}\label{frame:roles}
Two different roles never share a class, even at different words.
On a fixed chart and at a fixed word $w$ call its classes the own
classes and all others foreign.  Let $g$ be a bounded function of the
recorded fields on this chart whose integral over the foreign classes
vanishes for almost every fixed value of the own fields.  Then for
every bounded $h$,
\[
                            \E[h(X_w)g]=0.
\]
\end{lemma}

\begin{proof}
Label the classes in a large chart by distinct basis vectors of a free
abelian group.  If $C_\rho(v)=C_\sigma(v')$ on a chart, the difference
of these basis vectors at the corresponding images is zero under every
parameter embedding into the large chart.  Apply \cref{lem:signed},
in its parameter-map form, to evaluate this difference at a common
word.  Thus the roles coincide.

We use $l$ replicas of the given $m$-chart.  Take $m$ successive
columns each of $l$ rows, with the tiling of $w$ by column support.
Replica $i$ has the $m$ sites of row $i$ variable, with this tiling on
the exterior.  All copies of $w$ agree.  We claim that no foreign
class in any replica occurs in another.  Suppose the classes at $v$
in one and $v'$ in another coincide, necessarily for the same role.
Order them so the first row is earlier.  The identity is on the
two-row pattern in each column.  Hence it holds for arbitrary successive
nonempty row sets $A,B$ in a larger chart, repeated in each column,
and arbitrary common exterior.  On cells within $A$ the first word uses
$v$ and the second $w$, within $B$ they use $w$ and $v'$, and on cells
meeting both row sets they both use $w$, all by column support.

Keep $A$ a first singleton, and vary $B$ over the nonempty subsets of
a long tail.  Include the cells crossing from $A$ to the tail as extra
types at their remaining row supports, with all column positions
specified.  Let $F,G$ of the tail assignment give the class vector
when $A$ is internally set to $v,w$, respectively.  The identity has
the form $F(z[P|B])-G(z[Q|B])=0$, with fixed row patterns $P,Q$.
In particular both patterns use $w$ on the extra types.
By \cref{lem:signed} the class vectors agree at a common tail
assignment.  Thus $v$ and $w$ have the same class under one embedding
and hence on the original chart.  By the original equality the other
class also contains the common copy of $w$.  This proves the claim
regardless of which row contained the purported foreign class.

Transport the test $g$ to all $l$ replicas using its recorded
positions.  Given the collection of all the own fields there, the
foreign fields used by different copies are independent.  Each
conditional mean is zero since its integral uses the same marginal
foreign law and the same formula on the own fields of that copy.
The average of the tests has $L^2$ norm at most $\|g\|_2/\sqrt l$.
The tested integral with the common $h(X_w)$ is unchanged by
canonicity, so it is zero.  The proof works with any bounded
measurable function of the recorded fields by approximation.
\end{proof}

\section{A change of measure visible in each frame}

Fix one frame, a finite $S$ and $\Gamma\le S$.  Write $b=\dim\Gamma$.
In rectangular type take the two dimensions $b,b'$ and use
\[
         \nu_r=rb+(r+c)b',\qquad
         \text{otherwise }\nu_r=rb .
\]
Write $\mathcal P(S,\Gamma)$ for the event that $P$ on $S$ is
periodic under $\Gamma$ and $\pi(S,\Gamma)>0$ for its probability.
For a Hermitian diagonal or a homogeneous quadratic we can test
periodicity of the diagonal function itself with values in $K_0$ or
$K$, respectively.  This convention agrees with the field test using
all arguments, by norm surjectivity and trace duality for Hermitian
diagonals, and by the full charge list for odd quadratics.
For a fixed integer $R$ use the following density on the parameters
of the frame, still unnormalized,
\begin{equation}\label{eq:frame:latent}
       D_0=\1_{\{r\le R\}}q^{\nu_r}\1_{\{\gamma(\Gamma)=0\}}
                       \frac{\1_{\mathcal P(S,\Gamma)}}{\pi(S,\Gamma)} .
\end{equation}
The vanishing condition includes both maps in rectangular type.

At fixed scalar data with $r\le R$ the density has mass one.
It preserves the original joint law on every $E$ with $E\cap\Gamma=0$
in each sort, including the maps and phase there and any offset.
For the phase choose a complement to $\Gamma$ in $S$ containing
$E\cap S$, then extend a basis to include the rest of $E$.  Periodicity
uses only coefficients involving the basis of $\Gamma$.  This includes
its linear coefficients for binary affine quadratics, leaving the
constant free.  The assertion for the maps follows in the same bases.

Let $U\subseteq S$ be the support of the field there, taking the
two supported spaces for counts.  These are read off by the tests
with the opposite argument zero.  Only in binary symmetric type can
$U$ be empty.  Discard this event for now by multiplying
\eqref{eq:frame:latent} by $\1_{\{U\ne\varnothing\}}$.  We claim that
the conditional expectation of the result given the full observed
field in this frame is
\begin{equation}\label{eq:frame:observed}
     D_1=\1_{\{U\ne\varnothing,\ r\le R\}}q^{\nu_r}
                 \frac{\1_{\{Z|_S\text{ periodic under }\Gamma\}}}
                      {\pi(U,\Gamma)}.
\end{equation}
Use the denominator only on the periodic event, taking a uniform
allowed affine restriction if $U$ is affine.  On a nonempty support
$r$ is determined by the modulus of a nonzero entry.  Periodicity of
the support is equivalent there to the vanishing of the indicated
maps on $\Gamma$.

To verify the phase assertion, condition on the maps, scalar data and
offset.  The field determines the phase on its entire support.
For the odd signs take ratios at zero and use all charges.  For
Hermitian signs use all scalar multiples of each label and for counts
use scalar multiples in one argument, by trace duality.  In the binary
case we read the binary-valued phase itself.  Given this information,
the phase on $S$ is uniform subject only to the prescribed values
on $U$.  Indeed allowable phases on two subspaces agreeing on their
intersection extend simultaneously.  Start with a basis of the
intersection and complete the two bases separately, filling unused
cross coefficients freely.  In rectangular type use separate bases
on the two sides.  For the affine case first translate by a point
of $U$.  The same extension argument using quotient bases shows that
phase restrictions from the periodic space on $S$ to the periodic
space on $U$ are onto.  The assertion for infinite label spaces
also follows by finite exhaustion.  It follows that conditional
periodicity on $S$ has probability
\[
          \1_{\mathcal P(U,\Gamma)}
                       \frac{\pi(S,\Gamma)}{\pi(U,\Gamma)} .
\]
On periodic support, phase periodicity on $U$ is equivalent to the
observed test in \eqref{eq:frame:observed}.  This proves the formula.

In particular $D_1$ is bounded at fixed $R$ and bounded dimensions
of $S$.  It is visible on $S$ alone and is literally the same in
all frames whose pair transitions there push to $1$ modulo $\Gamma$.
Indeed either both tests of periodicity fail or the two arrays agree
there, by the convolution identities.  When they agree the supports,
moduli and denominators agree.

For binary symmetric type we will pad $S$ so $\dim(S/\Gamma)=L$
for a large prescribed $L$.  Under $D_0$ the probability of the
discarded event, conditional on $r\le R$ and the scalar data, is
at most $q^{r-L}$.  A uniform map $K^L\to K^r$ fails to be onto
with at most this probability, by testing all nonzero functionals.
Also the law on any list in $S$ with span disjoint from $\Gamma$ after
this discarding depends only on its linear relations, $L$, $R$ and
the field type.  Indeed the phase and map on $S$ under
\eqref{eq:frame:latent} are uniform on the quotient, and the offset
is unchanged.

\section{Protecting conditional response tests}

Fix the final chart dimension $m$.  Let $B$ bound the dimensions
of the spans of all principal labels and transition supports of
each class on that chart.  It exists by canonicity.  Fix $R$, then
$L\ge B$.  The spaces $S$ to be used will have dimensions at most
$B+L$.  We now choose auxiliary subspaces on a large finite chart
of the canonical system.  Its dimension is free to be as large as
needed.  Use the full spans there of all principal and support labels,
and in binary symmetric type also the first $L$ auxiliary labels
at each slot.  All these spaces are finite-dimensional.

Fix a finite list of bounded continuous response tests $h$, of modulus
at most one, including the constant.  At each word $w$ represent the
own classes in their respective frames there.  Adjoin the scalar data,
maps, phases and offsets by their conditional laws given the observed
fields in those frames, conditionally independently of the rest.
The parameter tuples for different own classes have the independent
field laws.  We need no compatibility of these lifts between words.
Take the conditional expectations of $h(X_w)$ given the lifted
parameters.  At each tuple of scalar data of positive probability
with all $r\le R$ expand these conditional expectations in Fourier
characters of the remaining uniform finite additive parameters
(maps, phases and offsets).

For $\delta>0$ retain every coefficient of modulus at least $\delta$
whose character factors through restrictions of the maps and phases
to spaces of dimension at most $B+L$ per sort per role, allowing all
offsets.  For each such character choose witnessing spaces.  At each
role let $E_{w,\rho}$ contain the span of these witnesses and of its
principal labels.  We take exactly these spans, one per sort.  The
dimensions are bounded independently of the large chart, since
there are at most $\delta^{-2}$ retained coefficients for each test
and tuple of scalar data.

Consider any spaces $S,\Gamma$ for these own classes of the prescribed
bounded dimensions, containing in $S$ the respective principal labels.
Require
\begin{equation}\label{eq:frame:free}
                    E_{w,\rho}\cap\Gamma_{C_\rho(w)}=0
                            \quad\text{in each sort}.
\end{equation}
In binary symmetric type use the indicated padding.  Denote the
original principal tuple at $w$ by $A_w$.  Then, for every function
$f$ of its values of modulus at most one,
\begin{align}
 &\left|\E\left[h(X_w)f(A_w)\left(\prod_{\rho}D_{1,C_\rho(w)}-1\right)
                                                  \right]\right|
 \notag\\
 &\hspace{10mm}\le
       \sum_\rho\Prob(r_\rho>R)
       +\sum_{\rho\text{ binary symmetric}}q_\rho^{R-L}
       +C_{B,L,R}\delta .\label{eq:frame:estimate}
\end{align}
Here the constant may use the fixed list of field types and role
bounds, independently of the large chart.

Indeed replace the $D_1$ by the $D_0$ with their discarding indicators,
using the conditional lifts given the fields.  Removing those indicators
costs at most the second sum, and ignoring the original contribution
outside the cutoff costs at most the first.  At fixed scalar data
inside the cutoff, expand
\[
                         f(A_w)\left(\prod_\rho D_{0,C_\rho(w)}-1\right)
\]
on the remaining parameters.  This factors through the stated $S$
and offsets.  Its Fourier $\ell^1$ norm is bounded in terms of
$B,L,R$ and the fixed types and role bounds by finiteness of these
parameter sets and boundedness of the densities.  Each retained
character pairs to zero with this expression by
\eqref{eq:frame:free} and preservation of the joint law on $E$,
including the principal evaluations.  Any other character pairing
nontrivially with the expression already has a witness of dimension
at most $B+L$, so its coefficient in the response predictor has
modulus below $\delta$.  This proves \eqref{eq:frame:estimate}.

\section{Choosing the quotients}

Choose ordered bases of the $E_{w,\rho}$.  By word coloring make the
dimensions and the coordinates of the principal labels on these bases
constant on a large parameter subchart.  This and the following
colorings use \cref{lem:parameter}.  For each role and each sort place
its class label spaces in direct sum over the classes.  We can arrange
on a subchart of any prescribed dimension $n$ a linear map $Q$ of
this sum to a fixed finite $K$-space taking \emph{all} these ordered
bases to the standard basis.  Here and below the role and sort are
implicit in $Q$.

In detail, color the $n$-parameter maps by all linear relations on the
ordered family of bases at their image words, simultaneously in every
role and sort.  The number of colors is bounded because the dimensions
are bounded.  Pass to a large subchart in which the colors agree.
For one such relation write
\[
                 \sum_{i\in W_n} a_i\cdot e_{Li}=0
\]
for every $n$-parameter map $L$ there, with $e_{v}$ the given ordered
basis at $v$.  The signed identity \cref{lem:signed} for the functions
$v\mapsto a_i\cdot e_v$ gives $(\sum_i a_i)\cdot e_g=0$ at a common
word $g$.  Thus $\sum_i a_i=0$.  These are exactly the consistency
conditions for the stated map on any of the $n$-subcharts.  Extend
linearly to the direct sum.

In each class on the $n$-chart choose one reference slot.  Color a
word in that chart by the list over its roles of the multipliers from
the reference of the corresponding class, pushed by $Q$.  There
are boundedly many colors independently of $n$ by the target dimension
bound.  We chose $n$ large enough for these colors to be constant on
an $m$-subchart.  There all within-class pair multipliers push to
$1$, by their multiplication identities.

For each class of this final chart, take $S$ initially to be the
spans of all its principal and pair-support labels on the final chart
only.  Let $\Gamma$ be the kernel of $Q$ on these spans.  The principal
lists for slots in a class agree modulo $\Gamma$, and
\eqref{eq:frame:free} holds for each corresponding word.  All the
required multipliers on $S$ push to $1$ on $S/\Gamma$, since this
quotient embeds in the target and every dual character extends to
the target.  For binary symmetric type, enlarge $S$ by auxiliary
labels on the final chart until $\dim(S/\Gamma)=L$, leaving $\Gamma$
unchanged.  All the conclusions remain valid.  In particular the
eventual bound $B+L$ for the dimensions of $S$ is independent of
$\delta$ and of the size of the large chart.  Bases for $S$ and
$\Gamma$ can be named as linear combinations of the recorded labels
on the final chart.  These names suffice to transport their observed
densities to the replicas of \cref{frame:roles}, even though the
prior choice of $Q$ used a larger chart.

\section{A common tuple and extremality}

\begin{proof}[Proof of \cref{frame:pinning}]
Apply the density $D_1$ divided by its mass in each class of the final
chart.  These masses are uniformly close to one for large $R$ followed
by large $L$ relative to $R$.  They are positive with these choices.
By independence this is a probability law.  On its support, all
principal tuples in any one class agree.  Indeed the arrays agree on
$S$ and are periodic under $\Gamma$, and corresponding labels agree
modulo $\Gamma$.  The common tuple $A_C$ of a class of role $\rho$
has a law $\lambda_\rho$ common to all the classes of this role.
For types other than binary symmetric this follows from the unchanged
law inside the cutoff on the transverse principal span.  For binary
symmetric type use the quotient law after the common padding.  These
tuple laws have finite support by the cutoff and are independent
between classes.

For each role multiply the density further by
\[
    \sum_{a:\lambda_\rho(a)>0}\lambda_\rho(a)^{1-k_\rho}
               \prod_{C\text{ of role }\rho}\1_{\{A_C=a\}},
\]
where $k_\rho$ counts the classes of the role on the final chart.
This sets the principal tuples equal and preserves the law of the
full field of any one class under the preceding change.  We have
obtained a bounded density $D$ on the recorded fields of this chart
and a common tuple $A$ at all words.

For a word $w$ test by $h(X_w)f(A)$ as in \eqref{eq:frame:estimate}.
By \cref{frame:roles} we may integrate $D f(A)$ over all the foreign
fields first.  The result is exactly $f(A_w)$ times the product of
the normalized own densities $D_1$.  Hence the new tested expectation
approximates the old one by \eqref{eq:frame:estimate}, with an extra
error tending to zero from normalizing just the bounded number of
own densities.  This estimate has no factor involving the number of
foreign classes.

For the fixed $m$ increase the response test list to a countable dense
family in the unit ball of continuous functions, using $R\to\infty$,
$L-R\to\infty$, and then $\delta$ sufficiently small at each stage.
The joint laws with the common tuple converge at each word to the
original canonical joint one-word law of $(X_w,A_w)$.  The tuple
takes countably many values and is tight, also in the discrete
topology, by the estimate with $h=1$ and all bounded tuple tests.
The full charts have subsequential limits with these marginals and
with the original closed constraints, since the finite changes were
absolutely continuous.  For each tuple value of positive probability,
condition these limiting charts on that value.  We obtain attainable
conditional response laws in every dimension, whose barycenter is
$\mu$.  Extremality proves independence, and all original principal
evaluations are functions of the merged tuples.
\end{proof}

% --- frame3 ---
\chapter{Nullities and joint incidence laws}\label{frame:nullity}

Fix a finite field $K$ of size $q$.  We first give the count laws and
the precise moment comparisons that characterize them.  Some linked
counts have tails at the borderline for moment arguments.  For those
counts we will use incidences on a finite space, keeping an incidence
of prescribed parity in alternating type.

\section{Uniform matrices}

A rectangular matrix is a uniform linear map $K^n\to K^{n+c}$,
where $c$ is a fixed integer.  A linked matrix is uniform among
$n$-dimensional symmetric, alternating or Hermitian matrices.  Use $\eta=0,1,\tfrac12$ in these three linked types,
respectively, and put
\[
  b_\eta(l)=\tfrac12 l(l+1)-\eta l,\qquad
  a_\eta(l)=\tfrac12 l(l-1)+\eta l .
\]
There are $q^{b_\eta(n)}$ linked matrices of the specified type.
For Hermitian matrices this counts a free entry of the fixed field
on each diagonal place.  Alternating matrices always have zero
diagonal.

We use $x^*$ for transpose, with conjugation in Hermitian type.
On $l$ independent input vectors $x_i$ the probability of prescribed
images $y_i$ in rectangular type is $q^{-(n+c)l}$.  In linked type the
matrix $(x_i^*y_j)$ must be of the specified type.  Subject to this
the probability is
\begin{equation}\label{eq:frame:prescribe}
      q^{-b_\eta(n)+b_\eta(n-l)}=q^{-nl+a_\eta(l)} .
\end{equation}
In fact one can choose a basis beginning with the $x_i$, change the
output coordinates by the dual transformation, and fill a free matrix
of size $n-l$ in the remaining positions.

Put $g_j=\prod_{i=1}^j(1-q^{-i})$, including $g_0=1$,
and $g_\infty=\prod_{i\ge1}(1-q^{-i})>0$.

\begin{lemma}\label{frame:count-tail}
As $n\to\infty$, with parity fixed for alternating matrices, the
nullity $r$ has limiting masses
\begin{align*}
 \text{rectangular}\qquad
   &\frac{g_\infty}{g_jg_{j+c}}\,q^{-j(j+c)}
                      &&(r=j\ge\max(0,-c)),\\
 \text{linked}\qquad
   &\frac{C_\eta}{g_j}\,q^{-b_\eta(j)}
                      &&(r=j\ge0).
\end{align*}
In alternating type the second formula applies only to $j\equiv n$
modulo two, and the other masses are zero.  Here $C_\eta>0$ is the
limiting nonsingularity probability in linked type, along even sizes
in alternating type.  Uniformly in $n$ the tails at $j$ are bounded
by a constant times $q^{-j(j+c)}$ and $q^{-b_\eta(j)}$, respectively.
All fixed moments of $q^r$ converge.
\end{lemma}

\begin{proof}
The number of $j$-subspaces of an $n$-space is
$q^{j(n-j)}g_n/(g_jg_{n-j})$ by counting ordered bases.  A union
bound for annihilating such a subspace gives both tails by
\eqref{eq:frame:prescribe}.  Counting the exact kernel gives the
rectangular probability
\[
   q^{-j(j+c)}\frac{g_n g_{n+c}}{g_jg_{n-j}g_{j+c}}
\]
by requiring an injective map on the quotient.  In linked type,
conditional on annihilating a specified subspace, the quotient
form is uniform.  Thus the corresponding probability is
\[
    q^{-b_\eta(j)}\frac{g_n}{g_jg_{n-j}} u_{n-j},
\]
where $u_l$ is the nonsingularity probability at size $l$.

Put $\lambda=q^{\eta-1}$.  Bordering the leading block gives
$u_0=1$, $u_1=1-\lambda$ and for $l\ge2$
\[
  u_l=(1-\lambda)u_{l-1}+\lambda(1-q^{1-l})u_{l-2}.
\]
For nullity zero of the old block the remaining one-dimensional
form must be nonsingular.  For nullity one the new column must
pair nontrivially with the kernel, of probability $1-q^{-1}$.
Use the exact nullity-one formula above.  Higher nullities cannot
yield a nonsingular border.  When $\lambda=1$ the odd terms vanish
and the even terms tend to a positive product.  Otherwise the
recurrence bounds $u_l$ below by
$(1-\lambda q^{1-l})\min(u_{l-1},u_{l-2})$, giving a positive
uniform lower bound.  The successive differences are absolutely
summable since
\[
 |u_l-u_{l-1}|\le\lambda |u_{l-1}-u_{l-2}|+\lambda q^{1-l}.
\]
The formulas and tails give the lemma.
\end{proof}

\section{A moment uniqueness test}

We record an elementary estimate.  For an entire series
$F(z)=\sum_{j\ge0} c_j z^j$ with $|c_j|\le Cq^{-j^2/2}$, vanishing
at $q^h$ for every integer $h\ge0$ implies $F=0$.  Indeed on
$|z|=q^{N+1/2}$ the maximum of $|F|$ is at most
$C' q^{(N+1/2)^2/2}$ by completing the square.  On the same circle
\[
       \prod_{h=0}^N |1-z q^{-h}|
           \ \ge\ q^{(N+1)^2/2}\prod_{i=0}^\infty(1-q^{-i-1/2}).
\]
Divide by the polynomial, using the prescribed zeros.  Its constant
term equals one, so the first nonzero Taylor coefficient of the
quotient would be the same for every $N$, contrary to the Cauchy
estimate.  With a bound $C q^{-\alpha j^2+O(j)}$ for any
$\alpha>1/2$ the same conclusion holds even if a fixed initial
segment of the zeros is omitted.  The maximum then has exponent at
most $(N+1/2)^2/(4\alpha)+O(N)$, whereas the product lower bound
retains the coefficient $1/2$.  Finally the conclusion with all
zeros holds for
$|c_j|\le C q^{-j(j-1)/2}$ when $j$ is restricted to one parity.
Use the series in $i$ for $j=2i+b$ with that parity $b$, at the
zeros $(q^2)^h$, and apply the strict estimate with base $q^2$.

\begin{lemma}\label{frame:rectangular-moments}
For a finite list of nonnegative counts suppose each takes values
in $\{0\}\cup\{q^j:j\ge0\}$, with possibly different sizes $q$ for
the different entries.  Suppose the proposed joint law has marginal
tails at $q^j$ at most $Cq^{-j^2+O(j)}$.  All its mixed moments
determine it among laws with the indicated value sets.  Known
positive prefactors can first be divided out.  The result applies
to convergence of mixed moments as well.
\end{lemma}

\begin{proof}
The same tail bound follows in any comparing law using the moment of
order $2j$ of that entry.  Indeed in the proposed law the moment is
at most $C'q^{j^2+O(j)}$.  Compare the measures by replacing powers
by bounded tests one coordinate at a time.  Let $h$ be a product of
earlier bounded tests and remaining powers outside the current
coordinate.  Hölder's inequality gives the bound
$C_h q^{-\alpha j^2+O(j)}$ on the integral of $|h|$ on level $q^j$,
for some $\alpha>1/2$, since all moments of $h$ are finite.  The
series with coefficients equal to the differences of integrals of
$h$ on these levels vanishes at $q^k$, $k\ge1$, by testing powers
of the current coordinate.  The preceding estimate gives equality
on all positive levels.  The constant test settles zero.  This
proves the induction and uniqueness.  For convergence use tightness
and uniform integrability given by higher moments, and apply the
argument to any subsequential limit.
\end{proof}

\section{A finite support for linked counts}

In the split space $\Gamma=K^m\oplus K^m$ take the pairing
\[
 ((d,y),(d',y'))\ \longmapsto\ d^*y'-y^*d'
\]
in symmetric and Hermitian types.  In alternating type take the
quadratic form $y^*d$, also in characteristic two, and use its polar
pairing for orthogonality.  A Lagrangian will mean an $m$-space
totally isotropic for the pairing in the first two cases, totally
singular for the quadratic form in the last.  Any such subspace
equals its perpendicular.  In particular larger totally isotropic
or totally singular subspaces do not exist.

For $A$ a uniform linked matrix of size $n\ge m$ put
\begin{equation}\label{eq:frame:inc}
  K_{d,y}=\#\{w\in K^{n-m}: A(d,w)=(y,0)\},\qquad K_0=K_{0,0}.
\end{equation}
These are the incidences on $\Gamma$.  Write $\mathcal L$ for the
set on which they are positive and let $\pi$ denote projection to
the first $m$ coordinates in $\Gamma$.

\begin{lemma}\label{frame:linked-moments}
With $m$ fixed and $n$ tending to infinity, of fixed parity in
alternating type, the incidences have the limiting representation
\[
       K_u=q^j\1_{\{u\in\mathcal L\}},\qquad
       \Prob(j=l,\mathcal L=L)=\frac{C_\eta}{g_l}
                                      q^{-b_\eta(l+m)}
\]
for $l\ge0$ and every Lagrangian $L$.  In alternating type take
only $l+\dim\pi L\equiv n$ modulo two.  For a tuple
$u_1,\ldots,u_k\in\Gamma$ let $P_u\le K^k$ be the column space
of the matrix with these vectors as rows.  Its limiting product
moment is zero unless their span is totally isotropic, respectively
totally singular.  Otherwise it is
\begin{equation}\label{eq:frame:moments}
         \E\prod_{i=1}^k K_{u_i}
          =\sum_{P_u\le P\le K^k}
                q^{-m\dim P+a_\eta(\dim P)} .
\end{equation}

One may prescribe any sublist of the incidence variables including
$K_0$.  Its law is determined by its moments among laws of real counts
with $K_0=q^j$, $j\ge0$, with the following extra condition in
alternating type.  Whenever positive recorded incidences span a
Lagrangian $L$, require $j+\dim\pi L$ to have the prescribed parity.
It suffices, for example, to include all incidences on one fixed
Lagrangian $S$ and require their sum to be a power of $q$ whose
exponent has the same fixed parity as in the model.

This determinacy holds jointly for any finite list of independent
such model blocks and any independent additional block of counts
as in \cref{frame:rectangular-moments}, using all mixed moments.
The additional block may itself have arbitrary dependence.  The
comparing law need not have any of the stated independence.  The
conclusion applies also to convergence of mixed moments, with known
positive factors divided out.
\end{lemma}

\begin{proof}
Already at finite $n$, $K_0=q^j$ where $j$ is the dimension
of the kernel of $A$ inside the last $n-m$ coordinates.  The map
$x\mapsto(Ax)_{\rm last}$ has a left kernel of the same dimension
by the matrix symmetry.  Its kernel has dimension $m+j$ and
projecting that kernel to $(x_{\rm first},(Ax)_{\rm first})$
loses $j$ dimensions.  Thus $\mathcal L$ is an $m$-space, and every
nonempty fiber has size $q^j$.  The matrix symmetry makes
$\mathcal L$ a Lagrangian.

For $t=\dim\pi L$ the vertical part of $L$ is $(\pi L)^\perp$
in the output space, by orthogonality and dimension.  The graph
modulo this part prescribes on $\pi L$ a form of the linked type.
Write $h$ for the nullity of the last $(n-m)$-square diagonal
block.  The coupling from its kernel to the first $m$ output
coordinates must have image $(\pi L)^\perp$ and kernel dimension
$l$, so $h=l+m-t$.  The probability of the required last-block
nullity tends to $C_\eta q^{-b_\eta(h)}/g_h$, with the indicated
parity in alternating type.  Given this block, the uniform coupling
has the required image with probability $q^{-th}g_h/g_l$ by the
surjective map count.  Eliminating a complement of the last-block
kernel on which the form is nonsingular leaves a uniform form on
the first $m$ coordinates.  Indeed elimination translates the
independent uniform first block by a form of the same type.  The
kernel coordinates impose the condition $d\in\pi L$, and their free
values give the indicated vertical part of the output.  The remaining
condition on the form restricted to $\pi L$ costs $q^{-b_\eta(t)}$.
Multiplication gives the formula since
$b_\eta(h)+th+b_\eta(t)=b_\eta(l+m)$.  Tightness and convergence of
all moments follow also from $K_u\le q^{\dim\ker A}$ and
\cref{frame:count-tail}.

For the moment calculation, sum over the $k$ input vectors $(d_i,w_i)$.
Group them by the column space $P$ in $K^k$ of their row matrix.
Consistency with the specified outputs requires $P\supseteq P_u$.
For any such $P$ of dimension $b$, the number of choices of the last
$n-m$ columns giving exactly $P$ is $q^{(n-m)b}(1+o(1))$.
Indeed uniform columns in $P$ span it with probability tending to
one.  The conditions of \eqref{eq:frame:prescribe} on independent
input rows are exactly the indicated pairing or quadratic conditions,
using that all input relations hold on the outputs.  Multiplying by
the probability in \eqref{eq:frame:prescribe} proves
\eqref{eq:frame:moments}.

We verify the parity convention for any $S$, also giving the
covariance of this law under coordinate changes used below.  In
alternating type connect two Lagrangians by an edge when they meet
in codimension one.  The graph is connected.  For $L\ne L'$ take
$v\in L'\setminus L$ and replace $L$ by
$(L\cap v^\perp)+Kv$, increasing the intersection with $L'$.
If $N$ has dimension $m-1$ and is the intersection for an edge,
$N^\perp/N$ is a nonsingular split quadratic plane.  It is split
since one of these extensions supplies a singular line, and it has
exactly two singular lines, corresponding to the two endpoints.
For any fixed Lagrangian $S$ precisely one of these extensions
increases the intersection dimension with $S$.  In fact
\[
        \dim(S\cap N^\perp)=1+\dim(S\cap N)
\]
by the rank of the pairing, and its image in the plane is a singular
line.  Thus the parity of $\dim(S\cap L)$ is a two-coloring of the
connected graph, as is $\dim\pi L$ by using the vertical space.
They differ by a constant bit.  In particular
$j+\dim(S\cap\mathcal L)$ has fixed parity.  Any isometry permutes
the Lagrangians and preserves or exchanges the two parts.  The
incidence law is invariant after the corresponding possible change
of the parity parameter.  In symmetric and Hermitian types invariance
under isometries follows directly from the masses.  For $m=0$ these
claims follow without the graph.

We prove uniqueness.  All polynomial identities on a recorded block
hold also in the comparing law, by testing the squared absolute value
of each difference.  In particular $K_u(K_u-K_0)=0$, so membership
indicators $I_u=K_u/K_0$ are Boolean.  Every impossible pattern of
these indicators has probability zero, by clearing denominators in
its indicator polynomial.  In both laws any product of memberships
is consequently zero or equals the product on a basis chosen from
the list of its indices.  At size $m$ a basis of present indices
determines every other membership, by testing membership of its span.

As in \cref{frame:rectangular-moments} replace polynomials by bounded
tests one block at a time, treating the linked blocks first.  Write
$h$ for a product of previous bounded tests and other polynomials
outside the current block.  Majorize $|h|$ by a constant times a
nonnegative polynomial $H$ in the remaining blocks (for example use
products of one plus absolute squares).  The moment identities apply
to $H$ times any polynomial in the present block, and the proposed
law factors across these blocks.

The linked model satisfies
\[
             \Prob(K_0\ge q^l)\le C q^{-ml-b_\eta(l)} .
\]
Use the union bound on $l$-subspaces inside the last $n-m$
coordinates, or the limiting mass formula.  Consequently in
\emph{both} laws, with $\beta=\eta-1/2$,
\[
 \E[|h|\1_{\{K_0=q^l\}}]
   \ \le\ C_h q^{-(l+m)l}
          \sum_{j\ge0}q^{-j^2/2+(\beta+l)j}
   \ \le\ C'_h q^{-l^2/2+(\beta-m)l}.
\]
Here we used the matching moment of $H K_0^{l+m}$ and completed
the square.  For a product event $B$ of incidences with basis
size $b\le m$, the monomial $M=K_0^b\1_B$ is available.  The
differences of integrals of $h M$ on level $l$ are bounded by
$C''_h q^{-l^2/2+(\beta+b-m)l}$.  The series in $l$ vanishes at
$q^k$ for all $k\ge0$ by testing with extra powers of $K_0$.
Our uniqueness estimate applies immediately except possibly for
$b=m$ in alternating type.  In that case $B$ fixes the Lagrangian
$L$ spanned by the positive recorded indices.  Hence the required
parity of $l$ on $B$ is known.  In the example with all incidences
on $S$, their sum on $B$ is $q^{l+\dim(S\cap L)}$, which suffices
by the two-coloring argument.  The parity estimate applies and
again all coefficients vanish.

Divide by $q^{bl}$ and use inclusion-exclusion to identify all
bounded tests on this block.  Having treated the linked blocks, use
the same replacement proof as in \cref{frame:rectangular-moments} for
the remaining coordinates.  Higher moments give the tightness and
uniform integrability needed for the convergence assertion.  The
value and parity restrictions are closed, so they pass to limits.
\end{proof}

% --- frame4 ---
\chapter{Arbitrary lists of angular counts}\label{frame:angular}

We give a transfer from finite geometries to \cref{frame:pinning}.
Only the joint count laws need to be known in advance.  In particular
the comparison of incidences in \cref{frame:linked-moments} need not
give a joint law of the response with a full matrix.

\section{Fields obtained from uniform matrices}

Use the conventions of \cref{frame:nullity}.  For a uniform matrix
$A:U\to V$ of any of the specified types, take
\begin{equation}\label{eq:frame:z}
             Z(d,e)=\sum_{x\in U}\psi(d^*x)\1_{\{Ax=e\}} .
\end{equation}
The label spaces are identified with coordinate columns on the two
sides, a common space for a linked matrix.  We allow arbitrary fixed
finite label lists with stabilized linear relations as the dimensions
increase.

\begin{lemma}\label{frame:single}
As $\dim U\to\infty$ the law in \eqref{eq:frame:z} on the chosen
lists tends to the rectangular or linked law
\eqref{eq:frame:countfield} with nullity as in
\cref{frame:count-tail}.  For linked alternating matrices fix the
parity of the size, and for rectangular matrices the defect $c$.
\end{lemma}

\begin{proof}
The field vanishes unless $d$ annihilates $\ker A$ and $e$ belongs
to $\operatorname{im} A$.  Otherwise it is $q^r\psi(d^*x_0)$ for
any preimage $x_0$ of $e$.  Work at fixed nullity $r$.  In
rectangular type the kernel and image are independent uniform
spaces of the prescribed dimensions.  Sample a basis of the kernel
and of the annihilator of the image by independent vectors,
conditioning on linear independence in each list.  The conditioning
costs $o(1)$ in probability as the dimensions increase.  This gives
the two independent uniform maps in \eqref{eq:frame:countfield}
on the prescribed labels.  Given the kernel and image, the induced
quotient isomorphism is uniform.  Preimages of a basis of supported
$e$-labels are thus uniform independent vectors of the quotient
subject to linear independence.  Dropping this last conditioning
costs $o(1)$ and gives the uniform bilinear pairing on the supported
labels.

In linked type the image is the annihilator of the uniform kernel.
We obtain the same map on both lists by the preceding sampling
argument.  The induced form on the quotient is uniform nonsingular
of the specified type.  The inverse form on the supported labels is
also uniform nonsingular of the same type, since inversion is a
bijection on such matrices.  We show that its restriction to any
fixed-dimensional space tends to a uniform form, without a
nonsingularity condition on the restriction.

Indeed by invariance under congruence we can test the form $B$ in
dimension $l$ on a uniform independent basis list of the given length,
using independent random vectors and dropping the linear independence
conditioning at cost $o(1)$.  Successive cross terms with the preceding
linearly independent vectors are jointly uniform.  In alternating
type the diagonal is zero.  In odd symmetric and in Hermitian type
any nontrivial additive character of the next diagonal value, even
multiplied by a linear character of the vector, has mean $o(1)$.
Its quadratic phase has polar form of prime-field rank tending to
infinity.  In odd symmetric type this is nondegeneracy of $2B$
followed by trace duality.  For Hermitian type the polar form uses
the trace of $B$ to the fixed field, which gives a nondegenerate
pairing even in characteristic two.  In either case squaring the
mean in modulus and averaging the difference phase bounds the
square by the relative size of the polar radical.  Finite Fourier
inversion thus gives a uniform diagonal jointly with the cross terms.

In even symmetric type $v\mapsto B(v,v)^{1/2}$ is a $K$-linear
functional, nonzero unless $B$ is alternating.  A fixed nonzero
functional belongs to the span of the preceding bounded list of
cross functionals with probability $o(1)$ by nondegeneracy, so the
diagonal is again uniform jointly with the cross terms up to $o(1)$.
The exceptional alternating matrices have probability at most
$q^{-l}/u_l$ among nonsingular symmetric matrices, tending to zero
by the proof of \cref{frame:count-tail}.  This proves the restriction
claim.  The uniform forms obtained on the supported lists in each
case have the law of restrictions of independent uniform forms on
the whole label spaces.  The nullity tails complete the proof.
\end{proof}

\subsection{Shifts and finite supports}

Let $A_i=A+D_i$ for deterministic $D_i$ of the allowed type, and
write $Z_i$ for \eqref{eq:frame:z} with $A_i$.  Transforming by
\[
     |U|^{-1}\sum_{d,e}\psi(-d^*x+z^*e)Z_i(d,e)=\psi(z^*A_ix)
\]
shows that the transition from $j$ to $i$ has multiplier
$\psi(z^*(D_i-D_j)x)$.  A difference of rank $b$ is a sum of
$b$ terms $e_l d_l^*$, so the transition is supported on the two
spans of the $d_l,e_l$, using their common span in linked type.
These are precisely finite support labels as in
\cref{frame:classes}.  For instance a dual variable annihilating
the $K$-span of a label has zero $K$-pairing there by trace duality.
The multipliers obey the stated multiplication identities.

An input restriction $x\in u+X$ with $X\le U$ and output slack
$e+Y$, $Y\le V$, gives the count
\begin{equation}\label{eq:frame:local}
     \frac1{|X^\perp|}\sum_{d\in X^\perp,\ y\in Y}
                            \psi(-d^*u) Z_i(d,e+y).
\end{equation}
This follows by character orthogonality.  When the codimension of
$X$ and dimension of $Y$ are bounded the list has bounded length
in its own frame.

\section{Splitting shifts of diverging rank}

\begin{lemma}\label{frame:split-shift}
Take a fixed finite list of shifts, input coset restrictions of
bounded codimension and output cosets of bounded dimension as
in \eqref{eq:frame:local}.  Let $n=\dim U$ tend to infinity, with
rectangular defect fixed or linked type fixed.  Suppose all pair
differences of shifts have either bounded rank or rank tending to
infinity.  In any subsequential joint law the counts from different
bounded-rank classes are independent.
\end{lemma}

\begin{proof}
In each class $a$ take a reference shift $D_a$.  Use the input
functionals of all restrictions and all rows of the differences
from $D_a$, and the output vectors of all targets, slacks and
images of differences.  Their spaces have bounded dimensions.
In linked type take a common space for both lists.  Choose input
bases and the corresponding dual output bases in linked type, or
separate bases in rectangular type.  In these bases all the indicated
labels are supported in boundedly many initial coordinates.  For
linked type one chooses the input basis so the label functionals
are supported there.  Congruence then puts the output labels on
those same coordinates.

Use the incidence list in the class frame $A+D_a$, prescribing
the initial input coordinates and the entire output with zeros
off its initial coordinates.  Include all such prescriptions.
Every required count in the class is a sum of these incidences,
since the shift correction is determined by the initial input
and has output there.  In linked type this is exactly the list
of \eqref{eq:frame:inc}.  In rectangular type it is a list of zero
or powers of $q$ with tails bounded by \cref{frame:count-tail},
using the nullity of the whole matrix.  After subsequences all
bounded list dimensions, formulas and the required parity can be
fixed.  We prove that all mixed moments of these incidence lists
factor in the limit.  For the rectangular marginals take
subsequential limits if necessary.  The two moment uniqueness
lemmas of \cref{frame:nullity}, with the full incidence lists in
linked type, will then give the conclusion.  All fixed products
are uniformly integrable by Hölder and \cref{frame:count-tail}.

Expand a monomial in the incidences, returning to a common coordinate
system.  For each occurrence $i$ we prescribe fixed linear input
conditions of bounded number and
\[
              A x_i=y_i,\qquad y_i=e_i-D_{a(i)}x_i .
\]
Classify the $x_i$ by their exact linear relation space, a finite
list of patterns.  In any pattern choose $k$ pivot vectors.  Every
other vector is a prescribed linear combination of them and the
corresponding images must satisfy the same relations.  Sum over
the pivots as independent uniform ambient vectors, requiring their
linear independence.  The factor $q^{nk}$ for the sum times the
probability of prescribing the images on independent pivots is
bounded in terms of the pattern and defect, by
\eqref{eq:frame:prescribe} and its rectangular counterpart.
Consequently ignoring accidental dependence between pivots costs
$o(1)$ throughout.

If a nonpivot involves a pivot in a different class with nonzero
coefficient, the matching relation on the $y_i$ imposes a linear
equation with one coefficient matrix of diverging rank.  Its probability
over the pivots tends to zero.  The remaining relation patterns split
over classes.  All linear conditions then split as well.  In linked
type the within-class compatibility tests for prescribing the pivot
images are linear over the prime field, since the common matrix $D_a$
is of the linked type and cancels from those tests.

Each pair of pivots from different classes contributes one additional
$K$-valued compatibility equation in linked type.  Up to sign its
quadratic part on the two pivots is
\[
                         x_i^*(D_{a(i)}-D_{a(j)})x_j .
\]
A Fourier test with a nonzero coefficient on any cross equation
has a mixed polar block of prime-field rank tending to infinity,
by the rank assumption and trace duality.  Only the equation of this
pair contributes to that block.  Differencing as in
\cref{frame:single} makes its mean $o(1)$ even with any additional
linear characters.  Expanding the bounded number of linear conditions
and within-class tests by Fourier inversion therefore contributes
the factor
\[
                   q^{-\sum_{a<b}k_a k_b}+o(1)
\]
for the cross conditions, in the sense of an additive error on
the full probability, where $k_a$ counts the pivots of each class.
This cancels the excess of $q^{a_\eta(k)}$ over the product of the
$q^{a_\eta(k_a)}$.  Rectangular prescription probabilities already
multiply.  The remaining sums factor by classes up to $o(1)$, since
the split patterns are obtained from arbitrary within-class patterns,
with accidental dependencies between classes already negligible.
This proves the mixed moment assertion.
\end{proof}

\section{The count criterion}

For subspaces of one vector space write
\[
    \operatorname{dist}(S,T)
     =\dim(S/(S\cap T))+\dim(T/(S\cap T)).
\]
It obeys the triangle inequality, by using the intermediate
intersection inside the middle subspace.  The field for this
distance is $K$, except that a distance to a prime-linear subspace
is computed over the prime field.

Consider charts with a bounded number of count slots per word.
The following independent blocks of counts are allowed, with a
fixed finite list of fields and types.  The geometry of each block
is deterministic.  There may be arbitrarily many blocks.

\begin{enumerate}[label=(\alph*)]
\item\label{frame:linked-block}
On a split space $\Gamma=K^m\oplus K^m$ use the limiting linked
incidences of \cref{frame:linked-moments}, with a specified parity
in alternating type.  A slot $i$ has the count
\[
                   \sum_{u\in v_i+B_i}K_u
\]
where $B_i$ is at bounded distance from a Lagrangian $S_i$.
The dimension $m$ is arbitrary.
\item\label{frame:rect-block}
Use a uniform map $F:U\to V$ and count the elements of $v_i+B_i$
in its kernel, where $\dim B_i-\dim V$ is bounded in absolute
value and $\dim V\to\infty$.  Here $B_i$ is $K$-linear.
\item\label{frame:graph-block}
Use a uniform map $A:Y\to V$ and a $K$-linear
$\Lambda_i\le Y\oplus V$.  Count
\[
       \#\{(y,v)\in v_i+\Lambda_i: Ay=v\}.
\]
The numbers $|\dim V-\dim\Lambda_i|$ are bounded and the dimensions
of the projections $\pi_Y\Lambda_i$ tend to infinity.
\end{enumerate}
In all three models, including the directions $B_i$ in
\ref{frame:linked-block}, we allow changes of bounded distance
over the prime field.  In every case we can take boundedly
many additional linear restrictions, linear
character weights and bounded sums with fixed coefficients.
A change of bounded distance gives a bounded union of cosets of a $K$-subspace of bounded codimension in the original
direction.  To see this impose the prime-linear equations on the
original space also on every scalar multiple of the variable.  This
loses bounded codimension, and we can enumerate the remaining cosets.
A character weight can first be split according to its finitely many
values by one prime-linear test.  We use counts of the resulting
plain cosets as the actual slots.  Uniform bounds in the descriptions
are independent of the chart dimension.  In a sequence on growing
charts, the lower bounds on dimensions required to diverge should
tend to infinity uniformly over the slots being used.  We also allow
a limit on each fixed finite chart separately.  In that case the
divergence assumptions refer to the sequence for that chart, and
one can take a diagonal sequence with any prescribed lower bounds.

\begin{theorem}\label{frame:incidence}
Suppose on arbitrarily large parameter charts there are legal
response laws of common extreme one-word marginal $\mu$.  The law
of the principal counts may be any joint law obtained from the
blocks above or a limit of these laws on the given fixed chart.
No coupling with the response is specified beyond the joint law
one is testing.  Then a centered bounded continuous test of the
response cannot have absolute correlation bounded below by a fixed
positive constant at every word with a uniformly bounded function
of that word's counts.  The function can be different at the
different words.  A fixed finite choice of response tests is
allowed, as are marginal errors tending uniformly to zero in weak
convergence and tested approximations with uniformly integrable
tails.
\end{theorem}

\begin{proof}
When using a limiting count law on a fixed chart we may approximate
it arbitrarily accurately in total variation by the approximating
integer count laws.  Indeed weak convergence on this discrete space
gives this conclusion by restriction to a finite set of high
probability.  Couple the approximants with the counts and retain
the old responses by conditional probability.  There are finitely
many tests on a fixed chart so we can use any required precision.
Throughout the proof we again use this observation on fixed lists
or pass jointly to limits with the old variables.  This does not
prescribe a new coupling of the responses with other, unobserved
fields.

\subsection*{Replacing a graph by a kernel}
There is a direct reduction from \ref{frame:graph-block} to
\ref{frame:rect-block}.  Use an independent uniform map
$F:Y\oplus V\to V$ in the proposed comparison, common to the entire
block.  On any fixed list, including repetitions, expand the
moments as sums over the proposed points $z_i=(y_i,v_i)$.
Group by their linear relation spaces, choosing $k$ pivot points.
For the uniform kernel the probability is $q^{-k\dim V}$.  For the
graph it is exactly this if the projected pivots in $Y$ are independent,
and zero otherwise, since an actual graph projects injectively.
The discrepancy is $o(1)$ in the sum.  In fact there are at most
$q^{k\dim V+O(1)}$ pivot choices, and ignoring any nonpivot
restrictions, a nontrivial relation on the projected pivots has
probability $o(1)$ over independent uniform choices in their
respective cosets.  Freeze all but one and use the diverging
projected dimension.  There are only finitely many relations.
The kernel counts have the required rectangular nullity tails
since the maps on the individual directions are uniform.  The
moment argument bounds every moment of the graph counts as well.
Both sets of counts are zero or powers of $q$, so
\cref{frame:rectangular-moments} identifies any subsequential law
with that for the uniform kernel.  This argument requires no
intersection hypothesis on the different $\Lambda_i$.

\subsection*{Two coordinate descriptions}
For a linked block choose a split basis and call the summands
horizontal and vertical.  Each Lagrangian has the description
\[
      S_i=\{(d,D_i d+y): d\in X_i,\ y\in X_i^\perp\}
\]
with $X_i$ the horizontal projection and $D_i$ a matrix of the linked
type.  Indeed the vertical part is the indicated annihilator, and
the prescribed form on $X_i$ extends to the whole horizontal space
by completing a basis.  The shear subtracting $D_i d$ is an isometry.
After a basis change and exchanges of paired axes, with a sign
change where required by the pairing, $S_i$ can thus be taken to
the horizontal.  By \cref{frame:linked-moments} this changes the
incidence law only by a possible switch of the fixed parity.
Consequently $\sum_{u\in S_i}K_u$ has the law of $q^r$ in the
corresponding linked model.  A slot count is at most a bounded
multiple of this sum.  Indeed the size of a nonempty intersection
of a coset with $\mathcal L$ is the size of its direction's
intersection, and a bounded change of direction can increase that
size by at most a bounded factor.  Thus all linked counts are tight
with uniform bounds on fixed moments.

Whenever $\dim X_i^\perp$ is bounded, the slot has a bounded-length
description by \eqref{eq:frame:local} in the frame of $A-D_i$, where
$A$ produces the incidences by \eqref{eq:frame:inc} and $D_i$ is
extended by zero beyond the first $m$ coordinates.  For $S_i$ itself
the input restriction is $d\in X_i$ and the output slack is
$X_i^\perp$ in those coordinates.  Translations change only the
input coset and output target.  For a direction at bounded distance
split into the bounded number of cosets of the intersection with
$S_i$.  Within $S_i$ these pieces impose boundedly many linear
conditions on $d$ and $y$.  Enumerate the bounded-dimensional
$y$ first, and apply \eqref{eq:frame:local} to the remaining coset
restriction.  Also the distance from $S_i$ to the full graph of
$D_i$ is at most $2\dim X_i^\perp$, and the distance between two
graphs is twice the rank of their difference.

For a rectangular block pad the input $U$ by unused directions
if necessary and take a splitting $U=X\oplus Y$ with
$\dim X=\dim V$.  Write $F=(A,B)$, independent uniform maps on the
two summands.  Suppose $\dim Y_i$ is bounded where $Y_i=B_i\cap Y$.
The coset can be written
\[
     \{(x,T_i x+e_i+y): x\in u_i+X_i,\ y\in Y_i\},
\]
where $X_i$ has bounded codimension in $X$, and $T_i:X\to Y$
extends a lift on $X_i$ of the vertical coordinates of $B_i$.
The distance from $B_i$ to the graph of $T_i$ is bounded by
$\dim Y_i+\operatorname{codim}_X X_i$.  Use the arrays
\begin{equation}\label{eq:frame:rect}
    Z_i(d,e)=\sum_{x\in X}\psi(d^*x)
                         \1_{\{(A+BT_i)x+B e=0\}},\qquad e\in Y .
\end{equation}
The slot count is
\[
    \frac1{|X_i^\perp|}\sum_{d\in X_i^\perp,\ y\in Y_i}
                           \psi(-d^*u_i) Z_i(d,e_i+y).
\]
Here the slack variable is enumerated even if $B$ has a kernel.
The transition from $j$ to $i$ is given by the multiplier
$\psi(-z^*(T_i-T_j)x)$ in dual coordinates $(x,z)$.  Indeed after
inverting the transform in $d$, one translates the argument $e$
by $(T_i-T_j)x$ and takes the transform in $e$.  This identity holds
without any rank assumption on $B$.  In one frame $A+BT_i$ is
uniform and independent of $B$.  On any fixed finite label list
$B$ is injective on the span of the $e$-labels with probability
tending to one, so \cref{frame:single} gives the rectangular law
with defect zero.  One can condition on $B$ and use the labels
$-B e$ in \eqref{eq:frame:z}, since the rectangular law is invariant
under an output basis change.

\subsection*{Taking the first limits}
Use distance $\operatorname{dist}(S_i,S_j)$ in a linked block and
$\operatorname{dist}(B_i,B_j)$ in a rectangular block, with infinity
between blocks.  Retain these distances compactified by infinity
and canonicalize, with the list of types, slots, counts and their
joint laws with the responses.  Record the values of each bounded
statistic at each finite tuple of counts.  Marginal tightness and
the fixed finite number of slots per word let us do this, and keep
the stated correlation in the limit.  We may first truncate any
uniformly integrable errors or statistics to the required fixed
accuracy.  For \ref{frame:graph-block}, retain the corresponding
distances of $\Lambda_i$ and use the kernel reduction above on every
fixed list.  On the resulting canonical charts classify the slots
by finite distance.

We verify that the limiting counts split independently between
these classes, even when they came from one block.  Work on an
arbitrary fixed list, stabilizing its original blocks by a further
subsequence.  A common coordinate choice with vertical intersections
bounded in terms of this \emph{list size} suffices for the verification.
In linked type choose the vertical Lagrangian as the graph of a uniform
linked $m$-matrix.  For any $S_i$ its expected intersection size with
that graph is at most $1+q^\eta$, by
\eqref{eq:frame:prescribe} on a single nonzero input and summation over
the points of $S_i$.  Thus one vertical Lagrangian works for the fixed
list by bounding the sum of the sizes.  Take it to the vertical
coordinates by the isometry just described.  In rectangular type a
uniform codimension-$\dim V$ subspace of the padded input has expected
intersection size at most $1+q^{\dim B_i-\dim V}$ with each $B_i$,
by the proportion of nonzero vectors it contains.  Again use one
choice for the list.

The two coordinate descriptions now apply with bounded complexity on
this list.  In linked type realize the incidence laws by
\eqref{eq:frame:inc}, taking the ambient size sufficiently large at
each step for any desired accuracy on the finite counts and with
the required parity.  By the graph distance bounds, divergence of
a pair distance is exactly rank divergence for the corresponding
shifts, and finite limiting distance gives bounded rank.
Thus \cref{frame:split-shift} proves the desired independence.

In rectangular type condition on $B$ of \eqref{eq:frame:rect}.
For a difference $T_i-T_j$ of diverging rank its composition with
$B$ still has rank tending to infinity in probability.  On any
fixed number of independent vectors in the image the uniform map is
injective with probability tending to one.  Also $B$ is injective with
probability tending to one on the span of all the $e_i,Y_i$ and
the images of all bounded-rank differences on this fixed list.
On this event the conditional marginal law of each bounded-distance
class is deterministic.  Subtract a reference shift by uniformity
of $A$, then use the common output basis change on the indicated
finite span.  Conditional on $B$ the counts are bounded sums of
the counts in \cref{frame:split-shift}, enumerating slack labels.
Along a further subsequence the rank and injectivity assertions
hold almost surely, so \cref{frame:split-shift} and bounded
convergence give independence also without conditioning.  In both
types this proves the required joint factorization on each fixed
finite chart.

\subsection*{A single bound on the vertical dimensions}
At this point on each fixed canonical chart we may approximate
the count law separately in the different finite-distance classes,
using independent copies of their original models restricted to those
slots.  This follows from the factorization just proved and convergence
of the separate marginals.  All finite pair distances on that
chart may be kept exactly since they are integers.  Thus take a
diagonal sequence of such approximations on growing charts.  They
retain the canonical distance bounds on every fixed pattern, at
all its embeddings into the approximating chart.  Couple again
with the responses on each chart.  This use of independence only
requires the preceding factorization on fixed finite lists.

Take leading pivot sets in a common ordered basis of each block,
in linked type with paired axes in reverse order.  At a word
designate a single representative of all slots belonging to one
class there.  Distinct resulting roles cannot share a class even
at different words, by the first assertion of \cref{frame:roles},
which uses only the canonical equivalence data.  The within-word
distances to these representatives are uniformly bounded by the
one-word data.  Canonicalize the representative pivot distances
as in the last subsection of \cref{frame:geometry}, separately
for each role.  The earlier pattern bounds ensure finite limiting
pivot distance inside every class.  By \cref{frame:diameter}
the pivot distances there are uniformly bounded over all charts.
The within-word bounds give this conclusion for the original slots
as well.  On each successive fixed chart the bounds can be realized
on the actual models by discreteness, retaining all fixed pair-distance
bounds as before.

In every class take the pivot axes of a reference as horizontal.
In linked type the complementary axes form a vertical Lagrangian.
This coordinate change is realized by exchanging paired axes and
changing a sign as needed.  Use the incidence law in that polarization
with the possible common parity switch.  In rectangular type adjust
the reference set by a bounded number of positions to have size
$\dim V$, padding beforehand if needed.  In both cases all vertical
intersections are now bounded uniformly, by the pivot inequality of
\cref{frame:geometry}.  Indeed the leading indices of vectors in
the vertical intersection must be pivots outside the horizontal set.
The two coordinate descriptions therefore give uniformly bounded
principal lists in the slots' own frames.  The ranks of the
corresponding differences of $D_i$, respectively $T_i$, are bounded
on each fixed pair pattern by the graph distance bounds.  These
bounds are retained even if they grow with the pattern.

\subsection*{Applying the field theorem}
In the linked models take the matrix sizes sufficiently large
once more and keep their parity data.  Use \eqref{eq:frame:z}
in the shifted frames and \eqref{eq:frame:rect} in the rectangular
ones.  Include all required evaluation labels and support labels
of the transition multipliers, chosen by matrix rank decompositions,
and their linear relations.  Keep all evaluations on finite spans
of these labels as in \cref{frame:classes}.  Take canonical limits
again.  There is no new splitting of classes, by the retained pair
bounds.  The single-frame laws follow from \cref{frame:single}
and its application to \eqref{eq:frame:rect}.  The convolution
identities pass to the limits since each fixed pattern uses only
finitely many labels.  Distinct classes are independent by the
construction with independent copies.  The elementary fields are
tight by the nullity bounds.  The recorded principal formulas
express all the counts in the limit, and their tested correlations
are unchanged, using tightness and the stabilized statistics on
finite count ranges.  This contradicts \cref{frame:pinning}.
\end{proof}

% --- frame5 ---
\chapter{Removing group labels from intensities}\label{frame:neutral}

In this chapter we work with measures of individual points, before
taking Poisson random measures. For the definition of parameter
maps see \cref{frame:geometry}. Use the single finest alphabet there,
if necessary. A point in dimension $n$ has the following coordinates.
\begin{itemize}
\item At each word $w\in W_n$ it has a mark $z_w$ in a fixed
standard Borel space with a distinguished element $0$.
\item At each $S\subseteq[n]$, $1\le |S|\le r$, it has a label
$\chi_S$ in a fixed finite abelian group $G_{|S|}$. Trivial groups
are allowed.
\end{itemize}
Restriction along a parameter map selects the indicated marks.
If its blocks are $B_i$, the label at $S$ becomes
\[
                   \sum_{j_i\in B_i,\ i\in S}
                        \chi_{\{j_i:i\in S\}}.
\]
Discard points all of whose retained marks are zero. These
restrictions compose, including the discard convention.

Let $\Lambda_n$ be a canonical family of measures on these spaces,
off the simultaneous zero of the marks. Its one-word measure on
nonzero marks is independent of the word, by canonicity. Assume this
measure is $\sigma$-finite. In particular the measures $\Lambda_n$
are $\sigma$-finite. We call the event that one specified mark lies
in a specified set off zero of finite positive measure an
\emph{anchor}. When using probability at an anchor we divide by its
mass.

\begin{lemma}\label{frame:neutralize}
Given such a family and a countable list of measurable sets of
finite measure, each in a specified dimension, there exist canonical
families $\Lambda_n^{(l)}$ with the same one-word measure, with
$\Lambda_n^{(l)}\le C_{n,l}\Lambda_n$ for finite constants, and with
\[
     \lim_{l\to\infty}\Lambda_n^{(l)}
             (D\cap\{\chi_S\ne 0\text{ for some } S\})=0
\]
for every listed set $D$ in dimension $n$.
\end{lemma}

We first prove the assertion for vector spaces over one prime field
$\F_p$. We may retain arbitrary further labels with the same sum rule
in the measures and in tests of the conclusion, asking for vanishing
only of the specified vector labels. Until the last step,
$\chi$ denotes just those vector labels.

\section{A single anchor and its auxiliary positions}

Fix the mark event of an anchor. On any finite ordered set of
positions prescribe a single word $a$ and consider the labels under
the normalized anchor at $a$. We can restrict this law to any subset
of positions with its induced word. In fact all unused entries may
be fixed to their values in $a$. We can also expand positions into
successive lists of copies, prescribing the word by the parameter
rule, and recover the original law by summing on transversals.
Restriction to subsets gives laws on countable prescribed words by
consistency. These statements only involve one word at a time.

Use finitely many designated positions $T$ and an auxiliary countable
ordered set $R$, interspersed in the order. Say that $R$ is
\emph{rich over $T$} if every possible one-position extension of any
finite subword containing $T$ occurs infinitely often in $R$,
including the required order gap. This condition concerns the
prescribed letters. It is achieved by successively meeting all finite
demands. Such systems with fixed word on $T$ are isomorphic over $T$
by back and forth. One can match arbitrary finite extension requests
one position at a time. In particular $R$ is rich over each
subset of $T$ when the other positions are ignored.

Write $Y$ for the labels internal to $R$. For $\varnothing\ne B
\subseteq T$ write
\[
      V_B=(\chi_{B\cup J}:J\subseteq R,\ |B|+|J|\le r).
\]
These vectors belong to countable products of finite spaces. Empty
lists are allowed. We use the following three conditional laws.
\begin{enumerate}
\item The law of $V_B$ given $Y$ and the $V_C$ with $B\nsubseteq C$
is the law given $Y$ and the $V_C$ with $\varnothing\ne C\subsetneq B$.
\item The internal fields of two disjoint lists of designated
positions, including their contacts with $R$, are independent
given $Y$. Here richness over the first list alone suffices.
\item If $R_0\subseteq R$ is rich over $T$, the law of the fields
using $R_0$ given $Y$ depends only on $Y|_{R_0}$. Also the law of
$V_B|_{R_0}$ given $Y$ and the proper fields on $B$ is the law
given their restrictions to $R_0$.
\end{enumerate}
For the first assertion center a bounded function of $V_B,Y$ and
the proper fields conditionally on the latter two, and approximate it
in $L^1$ by a bounded cylinder function. Test against a cylinder on
the conditioning fields in the larger list. Replace all designated
positions outside $B$ involved in the tests by positions in $R$
matching the full prescribed finite word, fixing $B$ and the finitely
many positions in $R$ in use. The integral with the approximant is
unchanged. Now the tests use only the proper fields and $Y$.
Restore the centered function at the same $L^1$ cost and let the
error tend to zero. This proves the first assertion. For the second,
center a function of the first list over $Y$ and move the other
list into $R$. For the third move the finitely many extra positions
of $R$ in the tests into $R_0$, fixing the designated positions.
The cylinder arguments identify the entire kernels by countable
determining families.

\section{Conditional vector spaces}

Fix $i\in T$. Given $Y$ and all the $V_C$ for $i\notin C$, the
joint law of the star $(V_B:i\in B)$ is Haar on a closed subgroup
which may depend on the conditioning. We give the details since
the assertion includes all contacts with the auxiliary positions.

For a finite projection of the star, let $U$ be the finite list
of outside positions used. Make an infinite sequence of copies of
$i$ in $R$, matching every contact with $U$, in order on one side
of $i$ in the relevant gap, and prescribing mutual contacts by the
copy rule. The projected vector at $i$ followed by these vectors is
spreadable. It is exchangeable and hence a mixture of iid
sequences. To verify exchangeability test a product on a fixed
list and interchange two adjacent positions. Replace their two
tests by averages over successive long lists of equal length,
placing the remaining tested positions before and after the
lists. The product integral is unchanged by spreadability.
For each real test its two list averages differ by a quantity
tending to zero in $L^2$, by the common off-diagonal second
moment. Thus swapping the two test assignments has zero effect
in the limit. Adjacent swaps suffice. The mixture then follows
by the empirical measure argument of \cref{frame:geometry}. Replacing the first two by their sum and
keeping the infinite tail does not change the law, by summation on
transversals. The empirical directing measure $\kappa$ therefore
satisfies $\kappa*\kappa=\kappa$ almost surely. Its Fourier
coefficients are zero or one. Those equal to one are precisely
the characters trivial on its support, so Fourier inversion gives
Haar measure on a subgroup.

For a real bounded test of this projection its empirical limit is
measurable in the fields avoiding $i$. It agrees in $L^2$ for all
such choices of sequences on the same system. Indeed, consider
two positions matching $i$ over $U$. The inner product of the
tests there depends only on the prescribed pair profile, meaning
the entries using both positions and possibly positions in $U$.
For any two profiles $a,b$ take two successive groups of many
copies, with within-group pairs of profile $a$ and cross pairs of
profile $b$. This is a legitimate word, since the pair prescriptions
concern disjoint lists of entries. The squared distance of the
two group averages shows in the limit that the inner product for
$b$ is at most that for $a$. Reverse their roles. Thus all
off-diagonal inner products agree, including between two sequences
placed in different orders, which proves the $L^2$ assertion.
Given any cylinder of the fields avoiding $i$, choose the sequence
to match the additional outside positions of that cylinder as
well. Each test then has the same integral against the cylinder as
the original one at $i$. This proves that the empirical law is the
claimed conditional distribution. The assertion for the countable
star follows from its compatible finite projections. In particular
the supporting subgroup is the inverse limit of the supporting
finite groups.

For each $B$, conditional on $Y$ and all its proper fields,
$V_B$ has Haar law on a coset of a subgroup $K_B$. To see this,
work on $T=B$ with any $i\in B$ and condition the star on the
proper entries. The direction of the resulting coset is the
kernel in the last coordinate, which depends only on $Y$ and the
fields omitting $i$. In fact $K_B$ depends only on $Y$. Induct on
$|B|$. Given $Y$, all the proper fields can already be produced
in order of increasing size from independent Haar elements of the
corresponding $K_C$, choosing a representative of each conditional
coset and adding the Haar element. This uses the first conditional
law above. The fields omitting $i$ depend only on the variables
omitting $i$. A function measurable in each of these sublists of
independent variables is constant given $Y$, by successive conditional
expectation. This proves the induction, starting with singletons.

Fix a typical $Y$. Choose a continuous linear projection of the
ambient product onto each $K_B$ by keeping successive independent
coordinate functionals there. These coordinates identify $K_B$ with
a product of copies of $\F_p$, since they determine all the remaining
coordinates and finite surjectivity gives surjectivity by compactness.
The construction is measurable in the subgroup. Write $u_B$ for
the projection of $V_B$. The $u_B$ are independent Haar variables,
and
\begin{equation}\label{eq:frame:partition-poly}
               V_B=u_B+P_B((u_C)_{\varnothing\ne C\subsetneq B}).
\end{equation}
Each scalar coordinate of $P_B$ is a finite linear combination
of products indexed by partitions of $B$ into proper blocks,
with one free scalar coordinate of $u_C$ for each block $C$.

Here is a proof of this last assertion. With the fields omitting
$i$ fixed, the full star has Haar law, the map to the $u$-star
is linear, and all the original fields are determined almost
surely by the new ones via the successive cosets. A continuous
linear functional determined almost surely by a linear image of
Haar measure vanishes on the kernel, by translation invariance,
and hence factors as a continuous linear functional on the image.
Thus a scalar coordinate of $V_B$ is almost everywhere linear in
the entire star at each $i\in B$, with the complementary variables
fixed. Here one can take the designated positions to be just $B$.

A scalar function with this linearity on all the stars factors
through finitely many coordinates. We prove this and the lower
bound $(1-1/p)^{|B|}$ on the probability of a nonzero value for
a function not almost everywhere zero, by induction on $|B|$.
For $B=\varnothing$ the function is constant. For a fixed
translation $v$ of the $C$-variable the difference under translation
is independent of the entire star at each $i\in C$, in the sense
of being a function of the complementary variables alone. Thus
it is a function on the slots $B\setminus C$, still linear in
each remaining star. By induction, if nonzero it is nonzero with
probability at least $(1-1/p)^{|B\setminus C|}$. Translations
act continuously in $L^2$, so the difference vanishes almost
everywhere for every $v$ in some open subgroup of the $C$-space.
Averaging over that subgroup gives finite-coordinate dependence
there. Do this for every $C$. Polynomial interpolation over
$\F_p$, with degree less than $p$ in each variable, is unique
on the resulting finite product. Each monomial must touch every
slot exactly once by star linearity. For the probability bound
take a nonzero coefficient of one scalar variable in one star.
It obeys the induction hypothesis on the slots outside the block
of that variable. When it is nonzero the uniform scalar linear
form in the star is nonzero with probability $1-1/p$. This
completes the induction and proves the partition assertion in
\eqref{eq:frame:partition-poly}, since the remaining term after
subtracting $u_B$ depends only on proper sets.

We use the algebra of these polynomials graded by subsets of
the designated slots. Its grade $\varnothing$ consists of scalars
and multiplication is used only on disjoint grades. It is free
in the scalar coordinates of the $u_C$, by the same interpolation
argument. It is generated equally by the coordinates of $V_C$,
since the free symbols are linear projections of them. A change
of free symbols is triangular, with an invertible leading linear
part in each grade, modulo products on proper subsets.

For a rich thinning $R_0\subseteq R$, the algebra using $R_0$
embeds as a free subalgebra in the larger one. Indeed $K_B$
projects onto the corresponding subgroup for $R_0$ by the last
conditional law for auxiliary positions. Thus the leading linear
classes of the smaller symbols are independent in the larger
algebra at each grade. Such a triangular family extends to a free
system by choosing complementary linear symbols. The same argument
applies when adding designated positions and restricting to the
original slots. All these statements are conditional on the common
$Y$, using its restriction in the smaller system.

\section{Intrinsic finite ideals in the partition algebra}

The next two algebraic facts ensure that the zero events used
below do not depend on a choice of auxiliary coordinates.
An ideal consists of homogeneous linear spaces stable under all
disjoint products by algebra elements. We require its scalar part
to be zero. A list of homogeneous elements of nonempty grades is
called free if its leading linear classes are independent in each
grade. Here the leading classes are taken modulo the space of
decomposables, that is, the span of disjoint products on proper
splittings of the grade. Such a list extends to free coordinates. Call an ideal free
if generated as an ideal by a free list. In this section the set
of slots is finite and the system of symbols may be countable.

\begin{lemma}\label{frame:free-ideal}
For a finite family $P$ of homogeneous elements take a finite free
list whose generated \emph{subalgebra} contains $P$, minimizing
its numbers of generators by grade cardinalities in descending
lexicographic order. The \emph{ideal} generated by this list is
independent of the minimizer. Under a free extension of the algebra
it is the extended ideal.
\end{lemma}

\begin{proof}
There is a finite presentation using the symbols occurring in $P$.
For a nonempty grade $S$ an $S$-derivation $D$ takes grade $B$ to
grade $B\setminus S$ when $S\subseteq B$ and to zero otherwise,
and satisfies the product rule on disjoint factors. Arbitrary
values respecting these rules on the free coordinates extend
uniquely by the product rule.

If $a$ is a minimizing list and $D$ kills $P$, then $D$ kills every
member of $a$ of grade $S$. Indeed otherwise take such a member
$a_*$ with $Da_*=1$ after rescaling. The map $f\mapsto f-a_*Df$
on homogeneous elements, with the second term zero off grades
containing $S$, respects disjoint products. At most one of the
two factors has nonzero derivative. This map fixes $P$, kills
$a_*$, changes larger generators by decomposables and performs
an ordinary linear elimination at $S$. The resulting shorter
free presentation is impossible.

Complete $a$ to coordinates by a list $c$. A derivation sending a
single $c$ of grade $S$ to one and all other coordinates to zero
kills $P$. Apply the preceding observation to any other minimizing
list $b$. Its leading classes are in the span of those of $a$,
and conversely. Match bases so $b=\theta(a)$ for a triangular
automorphism $\theta$ fixing $c$ and changing the $a$ by products
on proper sets. Let $\theta_0$ specialize $c$ to zero in these
changes only, still fixing the $c$ symbols. Writing
$P=Q(a)=Q'(\theta(a))$ and setting $c=0$ gives $P=Q'(\theta_0(a))$.
Consequently $\sigma=\theta\circ\theta_0^{-1}$ fixes $P$ and
$\sigma(a)$ generates the $b$ ideal.

Suppose some change under $\sigma$ has a monomial involving only
$c$ symbols. Take such a grade $S$ of minimum size and one such
monomial $m$ in it. Set all $c$ outside $m$ to zero in the changes
of $a$, leaving $c$ fixed. The transformation still fixes $P$.
For each symbol $v$ in $m$ in turn replace the current transformation
$\tau$ by $\tau\circ\tau_{v=0}^{-1}$, with specialization in the
changes of $a$ only. These are still triangular automorphisms fixing
$P$. After each step every change contains each symbol processed
so far in every monomial, as seen by specializing that symbol to
zero. The coefficient of $m$ in the chosen change stays nonzero.
Indeed pure $c$ parts in grade $S$ add under composition of these
transformations, since none in smaller grades have been introduced,
and each specialization omits one of the symbols of $m$.
Extract the coefficient of $m$ in the action of the final
transformation on polynomials in $a$. It is an $S$-derivation
on the $a$ algebra, since in disjoint factors only one factor
can have a changed contribution and its grade must contain $S$.
Extend it by zero on the $c$ symbols. It kills $P$ and is nonzero
on a member of $a$ of grade $S$, a contradiction. Thus $\sigma(a)$
lies in the $a$ ideal. Interchanging the lists proves equality.

Finally a minimizing list is still minimizing in a free extension.
Project an allegedly smaller presentation onto the old algebra by
killing the additional symbols. If independence of leading classes
fails, take the largest cardinality at which it fails, keep a basis
of leading images at that cardinality with the corresponding lifts,
and keep all the larger images. Add all the finitely many old
smaller symbols needed for the lower remainders and lower images.
This list is smaller still. If independence holds the projected
list itself gives the contradiction. Uniqueness now proves the
extension assertion.
\end{proof}

\begin{lemma}\label{frame:free-closure}
There is a rule assigning a finitely generated free ideal containing
each finitely generated ideal $I$, commuting with isomorphisms and
free extensions.
\end{lemma}

\begin{proof}
Visit grades $S$ in increasing cardinality. Until the first failure,
the ideal on proper subsets of $S$ is free, generated by lifts
of bases of the leading classes in these grades. Quotient the
algebra on $S$ by these proper requirements. This is a free
algebra, by completing the list to coordinates. The image of
$I[S]$ in the quotient is finite dimensional since multiples
of generators in proper grades have disappeared. Failure means
that the image contains a nonzero decomposable, equivalently
the projection to the linear classes has nontrivial kernel there.

At the first cardinality of failure process all failing $S$
simultaneously. In each quotient use \cref{frame:free-ideal}
on a basis of that kernel. Its ideal is independent of the basis
since containment in a subalgebra is a linear condition on the
given family. It uses only proper grades, since the family is
decomposable and can be written using proper symbols alone.
Adjoin the preimage of this ideal on $S$ to $I$ and restart.
This strictly enlarges the ideal in some proper grade. In a
finite-symbol system the procedure terminates since the entire
algebra is finite dimensional. At termination the lifts of leading
bases generate the enlarged ideal, by the absence of failure
successively at each grade.

All operations commute with free extensions. At each step the
smaller quotient embeds freely in the larger one, since one
removes the same proper generators from completed coordinate lists.
The tested image is unchanged as a subspace of the larger quotient,
and the ideal in the quotient extends by \cref{frame:free-ideal}.
Its preimage is generated by the same lifts together with the
proper requirements already imposed. Thus one may run the procedure
inside any finite-symbol subalgebra containing a finite generator
list of $I$. This also proves the assertion for countably many
symbols.
\end{proof}

\section{Requirements on finite sets of positions}

We next arrange that the requirements on each subset do not change
when other positions are added. We explain the compatibility of
the construction because the coefficient spaces above can vary
with the prescribed word and with $Y$.

For a set $S$ of designated positions, $1\le |S|\le r$, define
a finite free ideal $I(S)$ in the algebra on these positions by
descending size. Start with the ideal generated by all the physical
coordinates of $\chi_B$, $\varnothing\ne B\subseteq S$. Include also
the restrictions to $S$ of $I(T)$ for every larger ordered word
pattern on $T$ extending the pattern on $S$, with $|T|\le r$.
Restriction of an ideal means taking its grades contained in
$S$, equivalently generating on $S$ by those of its homogeneous
generators supported there. There are finitely many extensions,
including order placements and all new letters. Instruct that
each be realized by adjoining the extra designated positions and
using a rich auxiliary system over the enlargement. Finally apply
\cref{frame:free-closure} to this combined ideal.

Here and below, this rule has the following precise compatibility.
It commutes with rich thinning by extension of the smaller ideal
and is independent of all the auxiliary realizations of the larger
word patterns. We verify both assertions.

One can add finitely many designated positions leaving a given
$R$ rich over the enlarged list. Insert them in distinct
nonprincipal order cuts of $R$ in the specified gaps. Every old
one-position demand is met densely in its order gap, by richness
applied with extra bounding positions. It can therefore still be
met in each new subgap. Choose the new mixed letters by successively
meeting the countably many one-position demands involving the
new positions. At each step choose a position satisfying the old
letter requirements and outside all the finitely many entries
already touched in the new assignments. The remaining entries
may be filled arbitrarily. This works also for a finite tree of
successive enlargements.

At the largest size, compatibility is immediate from the free
embedding and closure assertions. Suppose it has been proved at
the larger sizes. For a given extension pattern $T$ of $S$ compare
two realizations in a common larger prescribed system with an
auxiliary set rich over their union. First suppose the two
realizations admit matching order gaps, in the sense that the
corresponding gaps have overlapping open subgaps, and that any
shared positions have identical roles. Thin to a common auxiliary
set rich over each realization separately, with all its contacts
to the two lists identical under their identification. Indeed
request matching contacts over their union in each step, in the
common subgap. These are compatible requirements since entries
restricted to shared positions agree. Under identification the
prescribed words with the thinner auxiliary set are now isomorphic
fixing that set. Their conditional kernels are the same functions
of its internal labels. Hence the two enlarged ideals agree by
induction in this thinner system. Restrict to $S$ and extend
freely to the original auxiliary system to obtain equality there.

For arbitrary placements one may pass through a finite chain of
such comparisons. In each gap of $S$, move the new positions one
at a time in order from left to right to fresh positions near the
left of the gap preceding both given placements. Reverse the
corresponding moves for the second placement. A single move keeps
all other roles fixed and has common subgaps before and after
the moved position. Give each fresh position the required contacts
with the retained roles. When roles conflict at initially shared
positions, first use disjoint copies, placed sufficiently close
to the originals with matching gaps. Fresh lists and a rich
auxiliary extension can always be added by the preceding construction.
If the two realizations use different auxiliary systems, place
them over the common $S$ and its given auxiliary data in one larger
countable prescribed word, extending the orders and filling all
unprescribed contacts. Add a rich auxiliary extension over the
combined lists. Each earlier system remains rich over its own list
on restriction. Thus the comparisons apply after free extension.
Equality of extended ideals implies equality in the smaller algebra
by projection killing the complementary free symbols.

For a given rich thinning over $S$ the same proof compares fixed
choices of enlargements in the smaller and larger systems in a
common extension. New positions for the two realizations may be
chosen separately since the fixed data constrain only the old
contacts. All restricted ideals therefore agree by free extension,
and so do their closures. This completes the induction. It is
enough throughout to make the comparisons for fixed prescribed
countable systems, using countably many null-set exclusions.

For a finite designated list $V$ take the ideal generated by all
$I(S)$ with $\varnothing\ne S\subseteq V$, $|S|\le r$. Write
$q_S$ for the number of top-grade generators in $I(S)$ and
$a_S$ for a vector of $q_S$ lifts of a basis modulo the proper
requirements. These vectors together are a free list generating
the combined ideal. Indeed the proper requirements of $I(S)$
are included in the corresponding ideals on proper subsets by
construction. Descending in the sizes gives generation, and
independence of leading classes holds at each grade. Thus,
conditionally on $Y$, the vectors $a_S$ are independent uniforms
in $\F_p^{q_S}$ by triangularity. The event
\[
                    Z_V=\{a_S=0\text{ for all such }S\}
\]
is intrinsic as the vanishing of the combined ideal, and implies
vanishing of every physical label on $V$.

Two copies of a prescribed type in a common rich system have the
same $q_S$ almost surely. Use the same matching and order argument,
now over the empty set. Fix extra representatives for the finitely
many types of size at most $r$ and put $Q$ equal to the maximum
of these numbers. It is finite almost surely, measurable in $Y$
and agrees in all the comparisons just made. Measurability of the
construction follows throughout by countable choices. Conditional
laws use cylinder tests, ranks are tested on finite lists, and
\eqref{eq:frame:partition-poly} can be selected by the first finite
formula agreeing almost surely. Presentations and closures use
finite-symbol computations.

\section{One density for all anchors}

For the entire marked measure in dimension $|V|$, adjoin an
auxiliary set $R$ rich over $V$ with common contacts independent
of the varying entries internal to $V$. Retain all the original
marks at this exterior and all labels on $V\cup R$. The resulting
$\sigma$-finite law off the joint zero of the original marks is
well defined. Indeed canonicity gives consistency on finite pieces
of $R$ and one can construct the countable extension on an exhaustion
by finite unions of anchors. At each anchor the label law is exactly
the single-word law studied above with its own internal word.

Fix an integer $M\ge 1$. On an anchor define
\begin{equation}\label{eq:frame:zero-weight}
            t_V=\1_{\{Q>M\}}+
             \1_{\{Q\le M\}}\,p^{\sum_{S\subseteq V}q_S}\1_{Z_V},
\end{equation}
where the sum uses $1\le|S|\le r$. We verify that the two
summands separately agree on overlaps of anchors, including at
different words.

Realize simultaneously the finite trees of auxiliary extensions
used to compute the ideals and $Q$. Use fresh positions at each
step, indexing the children by all choices of contacts not
internal to the parent list. These contacts can be prescribed in
common for all anchors. Use separate full representatives for the
types used in $Q$, with their own extension trees. Write $T$ for
all the designated positions thus used, including $V$. Choose
$R$ rich over $T$, simultaneously for all internal words on $V$,
as the richness requirements concern only new entries. The density
in \eqref{eq:frame:zero-weight} uses the extra positions through
the conditional kernels given $Y$, with the tests themselves using
only the fields on $V$ and $R$. The preceding compatibility and
the isomorphism of rich systems over $V$ justify this realization,
also for tests involving all the original marks. In fact one
can choose the isomorphism preserving every common exterior
letter, since only the entries internal to $V$ vary.

For a fixed cylinder test of the $T$ fields, its conditional
expectation given $Y$ under each anchor agrees on overlaps as
a function of the actual $Y$. To prove this, expand every position
of $T$ to $k$ successive copies and lift the exterior contacts
with $R$ by the same parameter rule. Keep the expanded observations
and all the physical labels. The marginal law of the original
observations and $Y$ is unchanged by canonicity. Average the
cylinder test over $k$ disjoint transversals, for example one
for each common copy index. Under either anchor, every transversal
has the required conditional law given $Y$. Two disjoint
transversals have conditionally independent fields, since $R$
is rich over the first alone, as proved above. Thus the empirical
average has $L^2$ error $O(k^{-1/2})$ on either normalized anchor.
The average is the same variable for both. Restrict to the overlap
and let $k$ tend to infinity to get equality of the two conditional
expectations there. Countably many tests give equality of the
kernels, including the marginals used for each sublist. The
physical fields on $V$ and their contacts with $R$ are common,
so all the ideal rules and zero tests give the same two summands.
One can therefore use a countable covering by anchors and include
any further single anchor when needed.

Multiply by \eqref{eq:frame:zero-weight} and forget the auxiliary
data. This gives domination by $p^{M\sum_{j=1}^r\binom{|V|}{j}}$
times the original measure. Under any anchor the conditional
mean of the density given $Y$ is one, by the independence and
uniformity of the $a_S$. Thus all one-word mark intensities are
unchanged. On a finite-measure set $D$ the mass of the first
summand is at most the original augmented mass of $D\cap\{Q>M\}$,
which tends to zero. The second summand requires all the specified
labels to vanish.

\section{Consistency of the change of intensity}

We prove canonicity separately for the two summands. In the
following argument work on one fixed finite anchor of the
restricted chart. Let $F$ be any bounded test of its restricted
observations and labels, including the further labels retained
without change. Expectations involving $F$ use the original
joint coupling. For second moments of the densities alone we
can use the normalized single-anchor law.

First consider the requirements on positions obtained by grouping
copies. Take a rich auxiliary system over the physical positions
and thin it to one rich over the grouped positions with contacts
lifted to the copies by the parameter prescription. This is
possible by meeting the one-position demands in the gaps between
entire groups and prescribing all contacts with the copies,
including entries using several copies of the same position.
The thinning is rich over each single transversal. For a set
$S$ of logical positions take the polynomials giving $a_S$ in
the coordinates of the thinner system. The very same polynomials
on each transversal $C$ of $S$ give valid top generators of
$I(C)$ in the full system. Indeed the prescribed word and the
contacts on the transversal agree with their logical copies.
Their conditional kernels on the thinner system agree by
restriction and aggregation respectively. Now use the compatibility
of the ideals and the free embeddings. In particular $q_C=q_S$,
and $Q$ is common to both systems by the type comparison.

The vector of generators on the grouped positions is the sum
of these vectors over the transversals. Each nonempty link
coordinate is itself the corresponding sum, and products on
disjoint grades distribute to a sum over the combined transversal.
The polynomial identity holds with the chosen coefficients on
the thinner system, conditionally on the full $Y$. Changing the
generators on a physical support $C$ changes this vector by an
invertible linear map and a polynomial in proper fields of $C$,
by equality of the leading spans. In calculations below one can
therefore condition on all fields of smaller grade size, using
independent uniform leading coordinates in the current grade.

\subsection{Omitting a position}

Omit a position $i$ with all entries touching it prescribed.
Replace it by $N$ copies with those prescribed contacts. For
$1\le h\le N$ use its first $h$ copies as the retained position
of the larger chart, putting the rest in the exterior. Let $t_h$
be the density before omission in this realization and $t_0$
that after omission. The variable $F$ is the same for every $h$,
since every entry using the omitted position is fixed in the
restriction and the other labels are unchanged. Each $\E[F t_h]$
is the original integral with the density before omission by
canonicity before the change, using the single-anchor formula to
evaluate the density. Likewise $\E[F t_0]$ is the integral after
omission. Only the observations required for $F$ and the anchor
need be present in this coupling.

Use one common thinning with contacts lifted to the copies. On
$Q\le M$ choose identical generator polynomials on supports
using at most one copy, taken from the list before omission.
The requirements on supports avoiding $i$ are valid also after
omission. For a support involving $i$ the test in $t_h$ requires
a prefix sum of $h$ independent uniform vectors to vanish. For
$h\ne k$ the two prefix sums are independent uniforms, also
independent across supports and of the generators on supports
avoiding the copies. Consequently
\begin{equation}\label{eq:frame:density-cross}
            \E[t_ht_k\mid Y]=\E[t_ht_0\mid Y]=\E[t_0^2\mid Y]
                         \qquad (h\ne k,\ h,k>0).
\end{equation}
On $Q>M$ all densities equal one. The same identities hold
separately with all densities restricted to either cutoff event.
The densities are bounded at fixed logical dimension and $M$.
It follows that $N^{-1}\sum_{h=1}^Nt_h-t_0$ tends to zero in
$L^2$ in these couplings. Test against $F$ to get consistency.

\subsection{Combining adjacent positions}

For a merge of two adjacent positions, expand their combined
position to $N$ copies. For $1\le h<N$ take the prefix and
suffix at cut $h$ as the two positions and let $t_h$ be their
density. Use $t_0$ for the combined position. Again $F$ and all
the restricted observations and labels are unchanged with $h$.
The expectations have the prescribed laws by the original
canonicity.

Take a thinning $R_*$ rich over the combined position and all
other retained positions with contacts lifted to every copy.
For each cut there is a thinning $R_h$ containing $R_*$ and rich
over the two positions with contacts lifted separately to the
two parts. To construct them simultaneously, first reserve
disjoint auxiliary subsets realizing each finite profile
infinitely often over every finite list in the full system.
They are obtained by meeting countably many demands. Use one
subset for $R_*$ and another for each $h$, adding points to
$R_*$ to meet the additional demands, including the gap at
cut $h$. The subset $R_*$ is rich over either position separately
when the other is ignored. Thus on supports using at most one
of the two positions the same generators from $R_*$ may be
used for all cuts, by the preceding compatibility. Supports
using both positions use the respective $R_h$.

We verify \eqref{eq:frame:density-cross} for distinct cuts $h<k$
on $Q\le M$. At each grade size condition on the fields of smaller
size. Supports with no copy impose the same equations throughout.
For any fixed set of other positions, a support using it and
one of the two positions has a vector of $q$ generators, say.
The two cuts together require the total and both prefix sums
to vanish. These are three independent uniform $q$-vectors since
the three successive segments are nonempty. A single cut with
$t_0$ requires just two. For supports using both positions the
equations for each cut use the pairs straddling that cut.
In fixed choices of the primitive generator vectors at the
physical supports, the coefficient on each such pair is invertible
and the proper terms have already been conditioned on. A pair
from the first and second segments straddles only $h$, and one
from the second and third straddles only $k$. Thus the two
vector tests are conditionally independent uniforms. A single
cut has one such test and $t_0$ has none. Different supports
in this accounting use disjoint variables in the grade being
tested. Multiplying the conditional probabilities in increasing
grade size and inserting the normalizations in
\eqref{eq:frame:zero-weight} leaves exactly $\E[t_0^2\mid Y]$
in both products. This proves \eqref{eq:frame:density-cross},
again with either cutoff event included. Averaging and testing
against $F$ proves merge consistency.

Every ordered parameter map factors into omissions with fixed
exterior and adjacent merges. We have proved canonicity, including
that of the two summands separately.

\section{General finite groups}

For nontrivial groups choose a quotient onto $\F_p$ in one
nontrivial grade. Apply the construction to that projected label,
retaining all original labels. All tests in the consistency proof
were allowed to use these original labels, which aggregate by
the same transversal rule. Carry the first summand in
\eqref{eq:frame:zero-weight} forward unchanged. On the second,
the label now lies in the kernel group. Apply the construction
to that canonical family and continue down a composition series
of the finite groups. At every step the sum of the new families
preserves the one-word measure of its input. After a fixed finite
number of steps all labels vanish except on the summands carried
forward unchanged.

For the $l$th family choose the cutoffs successively large enough
that each newly discarded summand has mass less than $1/l$ on
each of the first $l$ sets of the given list. At each step the
current input has already been fixed and is dominated in each
dimension by a finite constant times the original measure.
The mass estimate after \eqref{eq:frame:zero-weight} applies.
This proves \cref{frame:neutralize}.

% --- frame6 ---
\chapter{Poisson observations on parameter charts}\label{frame:pois-obs}

\begin{theorem}\label{frame:poisson}
On arbitrarily large parameter charts let $X_w$ be responses
satisfying closed hereditary constraints. Let $N$ be a coupled
Poisson random measure of deterministic $\sigma$-finite intensity
$\nu$ on a standard Borel space. The intensity, space and coupling
may depend on the chart. Each point carries the labels of
\cref{frame:neutral} and nonnegative weights $v_w$ at the words.
Set
\[
       Z_w=\int v_w\,dN,\qquad
       \sup\int v_w\,d\nu<\infty,
\]
and assume
\[
       \lim_{a\downarrow0}\ \sup\int v_w\,
          \1_{\{0<v_w<a\}\cup\{v_w>a^{-1}\}}\,d\nu=0,
\]
where both suprema are over all charts and words. Assume that
for every parameter map $L:W_m\to W_n$ the following holds
$\nu$-almost everywhere. If all labels aggregated along $L$
vanish, then
\begin{equation}\label{eq:frame:neutral-subspace}
                (v_{Lw})_{w\in W_m}\in\mathcal V_m
\end{equation}
for prescribed real linear subspaces $\mathcal V_m$.
Then there is a common limiting one-word law of $(X,Z)$,
obtained by parameter extraction, admitting in every dimension
a chart law with the original response constraints and
\[
                        (Z_w)_{w\in W_m}\in\mathcal V_m
                                 \quad\text{almost surely}.
\]
One may require this also on all subcharts simultaneously.

In particular, suppose the one-word response marginals converge
uniformly to an extreme law $\mu$, and the subspace conditions
make $Z$ a lower observable to which simultaneous alignment applies.
A uniformly positive correlation of $f(X_w)$ with $h(Z_w)$,
for fixed bounded continuous real tests with $\int f\,d\mu=0$,
is impossible.
\end{theorem}

The last assertion follows from the first by alignment and
extremality. After alignment the entire $Z$ chart is a single
random value, with the same one-word joint law of $(X,Z)$.
Conditioning on this value gives admissible one-word laws of $X$
in every dimension with barycenter $\mu$, so they equal $\mu$
almost surely. We prove the first assertion next.

\section{Counts predicting the response}

We will keep more information at each word than its weight.
For real bounded $g$ of finite-intensity support put
\[
     \mathcal E(g)=\exp\left(-\int g\,d\nu\right)
                          \prod_{s\in N}(1+g(s)),
\]
with multiplicities. Write $W_j(g_1,\ldots,g_j)$ for its mixed
derivative at zero, once in each $t_i$, with $g=\sum_i t_i g_i$.
The identity $\E[\mathcal E(g)\mathcal E(h)]=\exp(\int gh\,d\nu)$
follows from the Poisson generating function. As in the Gaussian
proof, the mixed derivative gives the tensor isometry up to
$\sqrt{j!}$ on symmetric tensors, also when $\nu$ has atoms.
For any real test $\phi$ of $X_w$ bounded by one there is thus
a symmetric tensor $T$ with
\[
 \E[\phi(X_w) W_j(g_1,\ldots,g_j)]
                 =\langle T,\bigotimes_i g_i\rangle,\qquad
                      \|T\|\le\sqrt{j!}.
\]
The contraction in its first factor is Hilbert--Schmidt with this
norm bound.

Choose a countable determining family of such continuous response
tests. At stage $k$ retain at the word $w$ the symbol
$\lfloor 2^k v_w/(1+v_w)\rfloor$. For each of the first $k$
tests and $1\le j\le k$ take the first $k$ right singular
directions of the corresponding contraction, or the available
nonzero ones if fewer. For a unit direction $e$ retain a step
function quantizing $e$ to accuracy $1/k$ on
$1/k\le |e|\le k$, zero elsewhere. Its support has intensity at
most $k^2$. The number of symbols and the total mass of their
nonzero carriers through any fixed stage are bounded independently
of the word and chart. Pad by unused symbols and let $z_w$ be this
sequence of finite codes with $0$ meaning all symbols zero. Write
$P_{w,k}$ for orthogonal projection on step functions of the
first $k$ stages, zero outside the union of their carriers.

For an indicator $g$ of intensity at most $M_0$ and any one of
the directions retained at stage $k$,
\[
                |\langle e,g-P_{w,k}g\rangle|
                           \le 2(M_0+1)/k .
\]
Indeed the quantization is in the projected space.
Both $g$ and its projection take values in $[0,1]$ with integrals
at most $M_0$. The part $|e|>k$ costs at most $1/k$ for each
by $\|e\|_2=1$. The remaining pointwise error is at most $1/k$.
For fixed $j,\phi,M_0$ it follows that
\begin{equation}\label{eq:frame:pois-test}
 \left|\left\langle T,\bigotimes_i g_i-
                      \bigotimes_i P_{w,k}g_i\right\rangle\right|
                    =o_{k\to\infty}(1)
\end{equation}
uniformly for such indicators. In one factor the norm on the
first $k$ directions is at most $2(M_0+1)/\sqrt{k}$ and the
remaining operator norm is at most $\sqrt{j!/(k+1)}$.
Use $\|g-P_{w,k}g\|_2\le\sqrt{M_0}$, symmetry and telescoping.
In particular the indicators may involve any other words or
labels on the original point space.

\section{Canonical extraction}

On every restricted chart record the intensity on the joint marks
$(z_w)_w$ and aggregated labels, discarding simultaneous zero.
Retain also the joint law of the responses and the counts in
all cylinder types visible at a finite stage at some retained
word. For a fixed stage these counts have bounded Poisson means.
The restrictions are consistent, since coarser visible counts
are sums of finer ones. Use the canonical extraction of
\cref{frame:geometry}. The limiting finite intensity tables define
a canonical family $\Lambda_m$ off the joint zero, by taking the
consistent finite measures on the carriers of successive stages.
The limit joint counts identify a coupling of the responses with
the Poisson measure $\mathcal N_m$ of this intensity. For example,
on each finite-mass carrier they are counts on refining finite
partitions with consistent independent Poisson laws on disjoint
cells. Such counts determine the random counting measure, and
the carriers exhaust it. Denote by $\rho$ the common nonzero
one-word mark measure, and by $\mathcal N_w$ the projection to
the nonzero code at the one word, forgetting all labels.

The weights are recovered from the dyadic codes. If $a_k$ is
the symbol at stage $k$, then
\[
                 v^{(k)}=\min\left(k,\frac{a_k}{2^k-a_k}\right)
\]
increases to the recovered weight $v$, possibly infinite at this
point. Indeed $a_k/2^k$ increases to $v/(1+v)$, with approximation
error at most $2^{-k}$, a closed condition on compatible codes.
Before passage to the limit, $\int(v-v^{(k)})\,d\nu$ at each
word tends to zero uniformly. This follows by cutting the two
tails in the hypotheses and using uniform convergence on the
remaining bounded interval away from zero, whose intensity is
bounded. After passage to the limit the same bounds hold by
first testing $v^{(l)}-v^{(k)}$ for fixed $l\ge k$ and then
using monotone convergence. In particular $v$ is finite almost
everywhere. We can retain $Z_w=\int v(z_w)\,d\mathcal N_m$ in
the joint limit since the $L^1$ errors of the step approximations
are exactly these intensity errors. The one-word law of $(X,Z)$
is common and the closed response constraints hold. Condition
\eqref{eq:frame:neutral-subspace} is also inherited. Indeed on
each finite-stage carrier the map to the recovered compactified
weights is continuous by the dyadic approximation, and on its
finite-valued locus the subspace condition is relatively closed.
The infinite values have zero mass and the label test is clopen.

The canonical law has the following conditional probability identity
with a kernel $\Psi$ common to all words,
\begin{equation}\label{eq:frame:pois-predict}
                 \mathop{\rm Law}(X_w\mid\mathcal N_m)
                                =\Psi(\mathcal N_w).
\end{equation}
To prove it use \eqref{eq:frame:pois-test} with any fixed list
of visible cylinder indicators on the joint point space.
All their fixed count moments are uniformly bounded. The Wick
integrals, which are polynomials in finitely many cell counts and
masses, can thus be tested against the responses through the
limit. For the projected integrals the required coefficients are
ratios of intersection masses to masses of stage-$k$ cells at
$w$. A cell of vanishing mass has $L^2$ contribution at most
the square root of its mass in each projected indicator, so these
tests also pass to the limit. The Wick integral on the projected
functions is the conditional expectation of the original one
given the stage-$k$ counts at that word. Indeed, in the generating
function average over the iid positions inside each retained
partition cell given its count, and integrate out its complement
by independence. Differentiation gives the assertion.

Now let $k$ tend to infinity and apply martingale convergence.
The Wick tests and constants span a dense subspace of the
$L^2$ of the full count field. For a finite partition the
generating function gives polynomials of every multi-degree
with the prescribed leading monomials, and polynomials are dense
for independent Poisson counts. For the latter assertion, a
function orthogonal to all polynomials has identically zero
exponential generating function by Cauchy--Schwarz and analyticity,
so every coefficient vanishes. Exhaust the count field by
partitions to get the stated density. Thus the conditional
expectation of every test of $X_w$ from the determining family
is its conditional expectation given $\mathcal N_w$ alone.
Canonicity in dimension zero gives the common kernel in
\eqref{eq:frame:pois-predict}.

\section{A change on finite-mass sets}

The entire visible intensity may be infinite. We show that
the changes of \cref{frame:neutralize} can be implemented on
the necessary carriers with arbitrarily small error in the
individual count laws and with absolute continuity of the full
Poisson law.

Let $\Lambda'$ be any canonical family with the same one-word
measure and bounded domination at each dimension. Fix a dimension
and write $\Lambda,\Lambda'$ for the measures there, $t$ for
$d\Lambda'/d\Lambda$. Take a set $D$ of finite $\Lambda$-measure.
For each bounded real function $b$ supported on a finite-mass
region with $b\le1$ and $b=1-t$ on $D$, let $Ab$ be the list
of marginal densities of $b\Lambda$ at the nonzero $z_w$ relative
to $\rho$. Each is in $L^2(\rho)$ by Cauchy--Schwarz or conditional
expectation. Then
\begin{equation}\label{eq:frame:separation}
                           \inf_b\|Ab\|_2=0.
\end{equation}
Indeed otherwise strict separation of this convex set from the
origin gives functions $f_w\in L^2(\rho)$, extended by zero at
zero, with
\[
               \inf_b\int b g\,d\Lambda>0,\qquad
                          g=\sum_w f_w(z_w).
\]
Letting $b$ be arbitrarily negative on finite pieces outside
$D$ shows that $g\le 0$ there. Using $b=1$ on an exhaustion
of this complement shows integrability there. On $D$ it follows
by Cauchy--Schwarz.

Use \cref{lem:signed} in a fixed larger dimension. There are a
word $u$ there and real constants $c_L$ with sum one such that
for all real functions $F_w$ of the larger words
\begin{equation}\label{eq:frame:pois-signed}
               \sum_w F_w(u)=\sum_L c_L \sum_w F_w(Lw).
\end{equation}
Indeed the assertion about common kernels in that lemma gives
the row-span assertion by finite-dimensional linear algebra,
and constant tests give the sum of the coefficients. Apply
\eqref{eq:frame:pois-signed} to $F_w(v)=f_w(z_v)$ pointwise
on the larger chart. Each summand on the right after summing
in $w$ is integrable by canonicity, with integral $\int g\,d\Lambda$.
A discarded point contributes zero. Thus $\sum_w f_w$ is
$\rho$-integrable and
\[
                 \int g\,d\Lambda=\int\sum_w f_w\,d\rho .
\]
The same argument applies to $\Lambda'$ by its bounded domination
and canonicity. Therefore
\[
       \inf_b\int b g\,d\Lambda
          =\int g\,d\Lambda-\int_D g\,d\Lambda'
          =\int_{D^c}g\,d\Lambda'\le0,
\]
a contradiction. This proves \eqref{eq:frame:separation}.

Use $(1-b)\Lambda$ with $\|Ab\|_2$ as small as desired.
Its Poisson law is absolutely continuous relative to the original
law, since the change has bounded density and is confined to a
finite-mass region. The projected count laws at each word converge
in total variation to their original laws as $\|Ab\|_2\to0$.
Indeed the Hellinger affinity of two Poisson laws for intensities
$\rho$ and $(1-c)\rho$ is
\[
                  \exp\left(-\tfrac12\int
                                  (1-\sqrt{1-c})^2\,d\rho\right).
\]
This follows on finite-mass sets by the generating function for
the square root of the likelihood, and then by exhaustion.
Take $c=(Ab)_w$ and use $(1-\sqrt{1-c})^2\le c^2$ for $c\le 1$.
Keep the original conditional law of the full response chart
given the point process. By \eqref{eq:frame:pois-predict} and
absolute continuity the individual laws of $(X_w,\mathcal N_w)$,
and therefore of $(X_w,Z_w)$, approach their original laws in
total variation. All original closed response constraints hold
throughout.

\section{Restoring the subspace conditions}

At fixed dimension take $D_k$ to be the union of the first $k$
stage carriers at all words. Apply \cref{frame:neutralize} on
these sets. For each $k$ take a canonical edited family making
the intensity of a point in $D_k$ with any nonzero label at most
$1/k$. Apply \eqref{eq:frame:separation} with that family and
$D=D_k$, choosing the individual total variation errors at most
$1/k$. On $D_k$ the actual intensity is the edited one. With
probability at least $1-1/k$ all its points have zero labels.
Their total weight vector belongs to the prescribed subspace
and satisfies the corresponding constraints on every restriction,
by \eqref{eq:frame:neutral-subspace}, absolute continuity and
linearity. The contribution outside $D_k$ is bounded at each
word by the integral of $v-v^{(k)}$ on the individual count
field. Under the original law the expectations of these bounds
tend to zero. Under the new laws the bounds still tend to zero
in probability by the individual total variation estimates.
Thus after taking a weak limit at this fixed dimension we have
the desired common marginals and all the subspace conditions,
since the subspaces are closed and there are only finitely many
restrictions. This proves \cref{frame:poisson}.

\part{Compact operators}
% --- compact1 ---
\chapter[Compact kernels]{Compact operators on the comparison square}\label{compact:operators}

We treat the case where the simultaneous low comparisons see a
nonzero kernel, but no part of it is invariant along a nonzero
shift direction.  We first give the operator argument, including
the distinction between the ordinary shift directions and the
pin directions.  We then derive an exact representation on finitely
many large masks.  It expresses a conditional second moment by
weighted counts at random addresses.  The last steps will compare
these counts with uniform matrix counts or give a Poisson law with
additional information on its marks.

\section{The two levels of comparison}

Use the exchangeable comparison system, at maximal grade $s$ with
$r=d-s\ge1$.  Denote the finite abelian group of genuine shifts
by $G$ and its dual by $E$.  In the kernel and address
calculations write character values multiplicatively, so for example
$c(u)\ne1$ means a nonzero evaluation in the additive convention.
This notation will also be used
on the harmonic extension, with its own group of shifts.  Split
the blocks of \cref{compact:blocks} into colors with infinitely
many blocks of each size. Use one color for the masks, writing $I$
for all its internal $r$-rows, and other colors for additional
shifts and any required reserves. We use the unshifted ordinary
sites $O$ for the fresh comparisons. Old charts use the unrestricted
sites $V$, and all fixed auxiliary marks are off the mask
blocks unless specified. All shifts on $I$ use finite support.  On one copy let $I_T$ denote the invariant field for
shifts on $I$ by a subgroup $T\le G$.  On relative powers write
$J_T$ for the orthogonal projection to invariance under these
shifts acting diagonally.  A subscript $T,W$ restricts to a
finite $W\subset I$.  The projections are strong limits of the
averages on exhausting finite windows.

Fix a nonzero subgroup $B\le E$ with sufficient repeated permanent
pins for its generators.  We use the common zero background on
the mask rows in \cref{lem:zero-extension}.  Thus $D=D_B^\circ$
on one copy is the increasing join of the generated low fields of
the indicated pin comparisons with those zeros imposed on finite
patches of $I$.  The other common entries are free.  On the square
$\Gamma=\Omega^2_D$ relatively independent over $D$ let $\mathcal B$
denote the analogous generated low field of the simultaneous pin
comparisons, with the same increasing convention, and write
$P=P_{\mathcal B}$ for conditional expectation.  A free comparison
uses no additional prescribed zeros.  We use the following
consequences of \cref{lem:bypass,lem:stable-powers,lem:zero-extension}.
\begin{itemize}
\item The conditional projections for the indicated fields commute
with each other and with the stable operations, in particular
finite shifts and the common raw settings and their adjoints.
The common raw variables belong to $D$.  Pullback to any finite
relative power and integration in a subset of the coordinates
preserve the corresponding low fields.  In particular the low
field for one coordinate of the square is $D$.
\item On variables unmarked in the mask blocks, a generated low projection
with the increasing zero backgrounds equals its free version
on that same system.  If $M_B$ is the simultaneous free positive
bias operator on the square, it has positive spectral set equal
to the simultaneous low set.  For an unmarked all-moment vector
$W$ on the square,
\begin{equation}\label{eq:compact:bypass}
                       M_B W=0\quad\Longleftrightarrow\quad PW=0 .
\end{equation}
Here and below all-moment means membership in every finite $L^p$.
The implication to the right uses the generated-field bypass,
including the all-moment hypothesis.
\end{itemize}

We explain the restrictions used with these statements.  A finite
exceptional old assignment can be treated as a separate probe on
the common system.  Restrict to its trajectory under all required
operations on the remaining sites, with the relevant raw inputs.
This is a stable factor.  Indeed the finite fresh comparisons and
their adjoints preserve that trajectory field, hence so do the
compressed operators by taking limits.  Their spectral projections
agree there with the intrinsic projections.  By \cref{lem:bypass}
the generated low projections also restrict to the intrinsic ones,
first for each fixed zero background and then on passage to the
increasing join.  On relative powers the restricted laws are
consequently the intrinsic relative product laws, by disintegration.
Apply the same argument to the projections there.  We use this
observation both on one probe and on the joint trajectory of a list
with a fixed common exterior.  The restricted laws under singleton
restriction with that exterior are precisely the corresponding
trajectory laws in the original system.  In particular we do not
need a measure-preserving operation changing a prescribed lower
letter to a different lower letter.

On one copy the color convention of \cref{compact:blocks}
ensures that on unmarked tests a projection to invariance
on the mask color is invariant on every block off the fixed
marks. One can also use the uncolored free comparisons on
one copy with fresh sites in $O$. No permutation interchanging
a site of $O$ and a site of a block is needed.

On the square the base can depend on the mask color.  For the
subchart on the other colors, including all shifts and fresh
placements there, the joining coincides with the one over the free
base.  In fact on every product of one-copy tests on this subchart
the one-copy projections agree by zero-background consistency.  The
two relative product laws agree there, and the free comparisons
and their generated projections on the subchart agree by the stable
restriction argument.  In particular for a probe with no mask marks
the squared norms of the free bias images of its rank-one kernel
are the same over the two bases, using the placements in the fresh
color.  For an unmarked vector on the enlarged square one can use
the free projection on that square by \eqref{eq:compact:bypass}.
We make no identification of the two joining laws on general
mask-dependent tests.

\section{The module of kernel ranges}

A kernel $K\in L^2(\Gamma)$ acts on the conditional $L^2$ spaces by
\[
                (K v)(\omega)
                    =\int K(\omega,\omega')v(\omega')\,d\mu_D(\omega').
\]
Here $\mu_D$ denotes the conditional probability at the common value
of $D$.  For one-copy vectors or kernels put $\|\cdot\|_D$ for the
conditional $L^2$ norm, respectively the conditional Hilbert--Schmidt
norm.  Inner products are taken linear in the first entry.  Thus
$f\otimes\bar g$ acts by $v\mapsto\langle v,g\rangle_D f$.
The following lemma concerns the entire generated field on the square.

\begin{lemma}\label{compact:module}
Let $R$ project on one copy to the closed $D$-module spanned by
the ranges of the orthogonal projection kernels in $L^2(\mathcal B)$
of bounded conditional rank.  The rank bound can depend on the
projection.  Then $R$ is conditional expectation onto a stable field
containing $D$.  It commutes with the finite raw operations and shifts
and preserves unmarkedness in the indicated colors.  For all-moment
$f$ put
\[
                     H_f=P(f\otimes\bar f).
\]
These kernels are positive almost everywhere on the conditional spaces,
and the same holds for the block matrix
$(P(f_i\otimes\bar f_j))_{i,j}$ for a finite list.  Every
$\mathcal B$-measurable square-integrable kernel and its adjoint
have ranges in $R$.  Writing $S_f$ for the conditional support
projection of $H_f$, we have
\begin{equation}\label{eq:compact:support}
       S_f f=Rf,\qquad P(f\otimes\bar g)=P(Rf\otimes\overline{Rg})
\end{equation}
for any two such inputs.
\end{lemma}

\begin{proof}
Conditional compositions and adjoints of low-measurable kernels
are low-measurable whenever defined with finite conditional norms.
For composition use the product on the triple and integrate out
the middle variable, first on bounded approximations.  Conditional
Hilbert--Schmidt norms are $D$-measurable.  For a self-adjoint such
kernel its spectral projections on bands bounded away from zero
belong to the same field, first restricting to $\|K\|_D\le L$.
Indeed approximate a continuous spectral function vanishing near
zero by polynomials with zero constant term, approximating the
quotient by the argument uniformly on $[-L,L]$.  The resulting
error in conditional Hilbert--Schmidt norm is bounded by $L$ times
the uniform error.  Use bounded pointwise approximation for indicators
away from zero and the rank bound $L^2/\delta^2$ for a band with
$|\lambda|\ge\delta$.  These arguments apply also to finite block
matrices.  Applying them to $K K^*$ and $K^*K$ proves the range
assertion, by exhaustion.

For any generating projection $Q$, integration of $|Q|^2$ over its
second argument gives a function of the first in the one-copy low
field, hence in $D$.  It is therefore equal to the full conditional
integral, giving
\begin{equation}\label{eq:compact:diagonal}
      \int |Q(\omega,\omega')|^2\,d\mu_D(\omega')
                           =\operatorname{rank} Q .
\end{equation}
The analogous formula holds on columns.  In particular the kernel
itself is bounded by its rank, by $Q^2=Q$ and Cauchy--Schwarz.
Finite joins of these projections are again of the indicated type
by taking the support projection of their sum.  The pointwise product
of two such kernels is a bounded positive kernel of bounded rank,
whose range is the span of the products of their respective basis
vectors.  This follows by expanding the projections in conditional
orthonormal bases.  Its support projection is again in the family,
by positive spectral bands followed by exhaustion.  Thus the bounded
members of the union of the ranges form a self-adjoint algebra
containing the constants, stable under $D$-multiples.  Conjugation
here also uses closure of the projection family under complex
conjugation.  They are dense in the indicated module since the
projections take bounded inputs to bounded outputs.  Their $L^2$
closure is the $L^2$ space of their generated field.

Operations preserving $D,\mathcal B$ and the conditional kernel
structure carry the family of projections into itself, and the
same holds for their inverses.  This proves the commutations for
the shifts, permutations and common raw changes.  Raw weights
belong to $D$, so the result includes finite settings implemented
by such changes and weights.  It also gives stability for the other
comparison projections by \cref{lem:bypass}.  We always use
countably many projections with the same closed span, available
by separability.  Alternatively all the range arguments can first
be carried out in a countably generated stable subsystem containing
the tested vectors.

The matrix of kernels $P(f_i\otimes\bar f_j)$ is self-adjoint.
If a negative band of positive mass occurred, take its spectral
projection restricted to a bounded conditional norm level.
The integrated trace pairing with this projection would be negative.
The pairing is unchanged on replacing all the entries by
$f_i\otimes\bar f_j$, by measurability of the projection entries, and
then is nonnegative.  This proves positivity.  For any generating $Q$
the kernel $(1-S_f)Q(1-S_f)$ is in $L^2(\mathcal B)$ by taking
increasing band projections of $H_f$.  Convergence holds in
Hilbert--Schmidt norm on each fiber by the finite rank of $Q$ and
in mean by its bounded rank.  Its trace pairing with $H_f$ is zero,
so $Q(1-S_f)f=0$ by the same pairing with $f\otimes\bar f$.
The ranges span $R$ and $S_f\le R$, proving the first identity in
\eqref{eq:compact:support}.  The second follows by testing on
arbitrary kernels of $L^2(\mathcal B)$ and using the range assertion
on both sides.
\end{proof}

In particular $Rf$ on any given probe can be computed intrinsically
on its restricted trajectory.  Indeed $H_f$ is intrinsic by the
restriction observation, and its spectral projections act there by
the same conditional integrals.  Use \eqref{eq:compact:support} and
exhaust.  The same reasoning holds simultaneously on a list.  Also
$Rf$ is in the trajectory field whenever that field is stable and
contains the raw inputs.  To verify the latter for a field not
containing the whole base, note that the restricted joining uses the
common conditional expectation on its intersection with $D$, by
commutation, and all kernel integrations in the construction restrict
accordingly.

\section{Removing invariant parts}

Suppose an all-moment $f$ is unmarked on the mask blocks, and
\begin{equation}\label{eq:compact:vanish}
             M_B J_T(f\otimes\bar f)=0
                         \qquad(0\ne T\le G).
\end{equation}
Invariance commutes with $P$.  The diagonal shift averages preserve
positivity on kernels, and the limiting projection preserves it
by convergence in mean Hilbert--Schmidt norm.  The invariant kernel
is all-moment and unmarked on the mask blocks, so \eqref{eq:compact:bypass}
gives
\begin{equation}\label{eq:compact:mix}
           J_T H_f=0,\qquad J_T(Rf\otimes\overline{Rf})=0 .
\end{equation}
For the second identity, pair the positive
$J_T(f\otimes\bar f)$ with each generating projection for $R$.
The nonnegative conditional trace must vanish almost surely.
Thus this kernel annihilates the module, and applying $R$ on both
sides, which commutes with the common shifts, proves the assertion.

The second property persists under finite linear combinations of
the projected inputs and $L^2$ approximation when the resulting
vector has all moments.  Indeed the all-moment vectors $g$ with
$J_T(g\otimes\bar g)=0$ are precisely those orthogonal to all the
ranges of bounded-rank conditional projections invariant under the
diagonal $T$ shifts, with no low measurability required here.  In one
direction use the trace pairing.  In the other a nonzero invariant
positive kernel $J_T(g\otimes\bar g)$ gives an invariant projection
of positive pairing by taking a positive spectral band on a bounded
conditional norm level.  This proves the closed subspace criterion.
By \eqref{eq:compact:support}, the first property of
\eqref{eq:compact:mix} then follows on the approximated input as
well.  Fixed shifts and permitted changes off the mask blocks preserve these
properties.  For a separate old probe obtained by prescribing a
different common exterior use the intrinsic trajectory law instead.

\section{Mask averages and off-diagonal kernels}

Fix in each block a partition of its internal rows into nonempty
parts. For each size use every possible partition on infinitely
many blocks, identifying the sites of the blocks with a standard
list of their size. This is a deterministic schedule for placing
masks only. In particular the fields $D,\mathcal B$, the full
shift averages on $I$ and all the unplaced probes use no partition.
Exhaust $I$ by finitely many whole blocks at a time. For $m$
fixed place $m$ disjoint masks by assigning every part in the patch
independently, uniformly to one of $m$ categories or omission,
putting all its rows in the indicated category.
Write $U_t$ for the resulting shift by
$t\in G^m$, $U_t^\Delta$ on the square.  Dependence on the placement
$M$ is implicit.  Empty masks have probability tending to zero and
can be omitted from calculations needing nonempty masks.

\begin{lemma}\label{compact:decay}
For a finite list $f_i$ as in \eqref{eq:compact:mix}, each
unmarked on the mask blocks, put
$H_{ij}=P(f_i\otimes\bar f_j)$, $H_i=H_{ii}$,
$H_{i,t}=U_t^\Delta H_i$, and $g_i=Rf_i$.  For distinct $s,t\in G^m$,
as the patch exhausts $I$,
\begin{align}
     \|\E_M U_{t-s}^\Delta H_i\|_2&\longrightarrow0,
                   \label{eq:compact:decay1}\\
     \E_M \langle H_{i,t},H_{j,s}\rangle&\longrightarrow0,
                   \label{eq:compact:decay2}\\
     \E_M\langle H_{i,t},(U_s g_j)\otimes\overline{U_s g_j}\rangle
                  &\longrightarrow0,\label{eq:compact:decay2b}\\
     \E_M\|P_D((U_t g_i)\overline{U_s g_j})\|_2^2
                  &\longrightarrow0,\label{eq:compact:decay3}\\
     \E_M\|P((U_t f_i)\otimes\overline{U_s f_j})\|_2^2
                  &\longrightarrow0 .\label{eq:compact:decay4}
\end{align}
The last assertion holds also for differences uniform on $T^W$
with $T\ne0$ and $W$ exhausting $I$.
\end{lemma}

\begin{proof}
For a positive kernel $H$ its diagonal shift correlations are
nonnegative, by the trace pairing of two positive kernels.  On the
spectral law for the diagonal action of any cyclic direction
$u\ne0$ the mass at any finite character cylinder is therefore
bounded by the mass of the zero cylinder on those coordinates,
by the finite Fourier formula.  If $J_{\langle u\rangle}H=0$
this law has no point masses, and in particular no mass on
finitely supported characters.  Apply this to $H_i$ and
$g_i\otimes\bar g_i$.  Choose a nonzero entry $u$ of $t-s$.
The multiplier of the averaged shift has modulus at most
$\rho^l$, for some $\rho<1$ at fixed $m,G$, where $l$ counts
the nonzero row characters on this direction in those blocks
of the patch using the partition into singletons. Indeed
both $0$ and $u$ occur with fixed positive probabilities
independently at those rows. Almost surely $l$ tends to
infinity. To see this, a nonzero row label in a block of
given size implies a nonzero label on the corresponding
row of infinitely many blocks of this size using singletons.
The spectral law is invariant under permutations of all
blocks of the given size, since the acting vector is unmarked
there. The assertion now follows by exchangeability of the
indicators of a nonzero label, for example by the Bernoulli
mixture theorem. There are countably many sizes and rows.
Thus dominated convergence proves \eqref{eq:compact:decay1}
and the analogous assertion for $g_i\otimes\bar g_i$.
Pair with the other kernels to obtain
\eqref{eq:compact:decay2}--\eqref{eq:compact:decay3}, using
relative independence over $D$ for the latter.

For \eqref{eq:compact:decay4} it suffices by common translation
to use a variable difference $a$ on the second input.  Put
\[
           L_a=P(f_i\otimes\overline{U_a f_j}),\qquad
           K_a=U_a^\Delta H_j .
\]
We have $\|\E_a K_a\|_2\to0$ by \eqref{eq:compact:decay1} or,
for the uniform subgroup averages, by \eqref{eq:compact:mix}.
The two-by-two matrix with diagonal $H_i,K_a$ and off-diagonal
$L_a,L_a^*$ is positive by \cref{compact:module}.

Take a spectral projection $Q$ of $H_i$ onto a positive band bounded
away from zero on a bounded conditional norm level, of rank at most
$k$.  On almost every fiber the linear span of $Q L_a$ for
\emph{all} the countably many finite shifts has dimension at most
$k$.  For almost every second argument their columns are in the
range of $Q$.  Their Gram entries obtained by integrating the first
argument lie in the one-copy low field $D$, hence equal the conditional
Hilbert--Schmidt Gram entries.  The rank bound on finite Gram
matrices proves the claim.  Thus the closed span of the adjoint
ranges has dimension at most $k^2$.  Write $S$ for its conditional
projection, measurable by Gram--Schmidt on a countable list of
range vectors.

Positivity factors $L_a=H_i^{1/2} C_a K_a^{1/2}$ with a contraction
$C_a$ on each fiber, by the scalar Cauchy--Schwarz bound for the
mixed form on the square-root ranges.  Since $Q L_a=Q L_a S$,
\begin{align*}
     \|Q L_a\|_D^2
           &\le \|H_i\|_{\rm op}\operatorname{tr}(S K_a S),\\
     \|(1-Q)L_a\|_D^2
           &\le \|(1-Q)H_i\|_D \|K_a\|_D .
\end{align*}
For the second inequality move the contraction cyclically in the
trace and use Hilbert--Schmidt Cauchy--Schwarz, noting that $Q$
commutes with $H_i$.  The integrated average of the first bound
tends to zero by pairing $\E_a K_a$ with the fixed square-integrable
kernel $\|H_i\|_{\rm op}S$.  The second bound is arbitrarily small
in integrated mean on exhausting the positive spectrum and norm
levels, since the $K_a$ have the same $L^2$ norm.  This proves the
lemma.
\end{proof}

\section{The full-group posterior on a different pin}

We need a stronger assertion involving all the shifts over a
possibly different pin base.  We prove it for probes carrying
a fixed reserve of rows on which the frequencies have been
specified.  Each implementation of a charge by a bounded list
uses the common switch of that list, with spare copies as in
\cref{lem:star}.

Fix $c\in E\setminus\{0\}$ and take $D'=D_c^\circ$ for the repeated
$c$ switches of the reserve.  On $\Gamma'=\Omega^2_{D'}$ let $P'$
be the corresponding simultaneous low field projection.  We use
a probe $f$ with compensated comparisons for the full label group
$E$ over this reserve.  More precisely, for each finite $W\subset I$
its full Fourier cuts $f[x]$, $x\in E^W$, satisfy the star
memberships with the specified frequencies $x$ on the individual
rows and all the neutral pin comparisons, including those for the
chosen $c$ switches.  These are the one-copy conclusions of
\cref{lem:star}, using the joint primary and pin support or
the shifted-row link support of \cref{compact:strict-gated}.
For $u\in G$ write $f^{u,V}_\lambda$ for the Fourier cut to
$\lambda$ on the group $\langle u\rangle^V$, $V\subset I$ finite.

\begin{lemma}\label{compact:posterior}
Suppose $P'J_G(f\otimes\bar f)=0$ on $\Gamma'$.  Then
\begin{equation}\label{eq:compact:posterior}
 \|J_G(f\otimes\bar f)\|_{L^2(\Gamma')}^2
 \le \sum_{u:\,c(u)\ne1}\ \lim_{V\uparrow I}
           \sum_\lambda\|P_{D'\cap I_G}|f^{u,V}_\lambda|^2\|_2^2 .
\end{equation}
In particular $J_G(f\otimes\bar f)=0$ if every indicated conditional
spectral measure is diffuse.  Whenever this last kernel vanishes,
the same holds after projecting $f$ by any stable conditional
expectation commuting with $P_{D'}$ and the shifts, including $R$
for the original pin group $B$.
\end{lemma}

\begin{proof}
Let $R'$ be the projection of \cref{compact:module} formed using
$D',P'$.  The positive kernel $J_G(f\otimes\bar f)$ annihilates
its range by pairing with the generating projections.  Thus with
$g=(1-R')f$,
\[
             J_G(g\otimes\bar g)=J_G(f\otimes\bar f).
\]
Every full cut $g[x]$ is annihilated by $R'$, so
$P'(g[x]\otimes\overline{g[x]})=0$ by
\eqref{eq:compact:support}.  The cuts retain the star
memberships since $R'$ commutes with the comparison projections.

If $c$ is in the subgroup generated by the $x_i-y_i$,
$i\in W$, the two compensated star fields for $x$ and $y$ on the
square intersect inside the field of $P'$.  Indeed at the common
zero row setting their low comparisons give the increments
$x_i-y_i$ at all starting residues of the pin sum, using the spare
copies, as in \cref{lem:star}.  Compose the increments to get the
$c$ comparisons there.  This is the required inclusion for the
generated fields by \cref{lem:bypass}, with pullback of the one-copy
memberships by \cref{lem:stable-powers}.  Commutation of projections
now gives
\[
  \|P_{D'}(g[x]\overline{g[y]})\|_2^2
   =\big\langle g[x]\otimes\overline{g[x]},
                         g[y]\otimes\overline{g[y]}\big\rangle_{\Gamma'}
   =0.
\]
For every other pair some $u\in G$ with $c(u)\ne1$ has equal
restrictions of the two lists on $\langle u\rangle^W$, by duality
on the quotient by the difference subgroup.

The finite diagonal average of $g\otimes\bar g$ over $G^W$ is
$\sum_x g[x]\otimes\overline{g[x]}$.  Sum the preceding squared
norms and apply conditional Cauchy--Schwarz.  For $V\subseteq W$
this gives
\begin{align*}
 \|J_G(f\otimes\bar f)\|_2^2
 &\le \|J_{G,W}(g\otimes\bar g)\|_2^2\\
 &\le \sum_{u:\,c(u)\ne1}\E\sum_\lambda
       \left(\sum_{x:\,x|_{\langle u\rangle^V}=\lambda}
                               P_{D'}|f[x]|^2\right)^2 .
\end{align*}
Here we used $\|g[x]\|_{D'}\le\|f[x]\|_{D'}$ and coarsened the
nonnegative sums to $V$.  Each inner sum is exactly
$P_{D'\cap I_{G,W}}|f^{u,V}_\lambda|^2$, by averaging out the
distinct $G^W$ frequencies.  First exhaust $W$ for fixed $V$,
and then increase $V$.  These last cylinder masses are consistent
by the same averaging, so the sums of squares decrease to the
expected squared atomic masses.  This proves
\eqref{eq:compact:posterior}.

For the stability assertion write $g=P_{\mathcal C}f$ for the
indicated conditional expectation.  By commutation and
$\mathcal C$-measurability of $U_tg$ we have
\[
    P_{D'}((U_tg)\bar g)
       =P_{D'\cap\mathcal C}((U_tg)\bar f).
\]
Enlarge the last projection to $P_{D'}$ in squared norm.
The averages over $t\in G^W$ of these larger squared norms
converge to the pairing of $g\otimes\bar g$ with
$J_G(f\otimes\bar f)$ on $\Gamma'$, which vanishes.  The left
side in the same averages gives
$\|J_G(g\otimes\bar g)\|_2^2$ in the limit.
\end{proof}

\subsection{The inputs to the posterior bound}

For the ordinary input the absence of absolute directional atoms
makes the right side of \eqref{eq:compact:posterior} zero.  Indeed
$D'\cap I_G\subseteq I_{\langle u\rangle}$, and the coarser
conditional projection can only decrease the sums of squared
norms.  The absence test on an infinite color is the same as on
the whole unmarked set.  For example each sum can be bounded by
first using a larger finite averaging window and a fixed smaller
frequency window, then exhausting the latter, as in the proof
above.  Every such pair of finite tests can be placed in the color
by exchangeability.

For the harmonic application use the fixed bounded-cutoff vectors
with successful reserve frequencies. The needed conclusion follows
from \cref{lem:posterior-diffuse} with $A=A'=G$ and
$L=\langle c\rangle$. We explain the argument on the mask color
to specify where the lower relative atom exclusion is used.
Each cylinder witness
\[
                      b_\lambda=P_{D'\cap I_G}|f^{u,V}_\lambda|^2
\]
is lower-measurable.  Indeed split the input first into full
$G^V$ cuts.  Only equal labels in the two factors remain after
the invariant projection.  One can fill the complete patch on
the union of blocks meeting $V$ in the same way, using all
internal frequencies there. On the other blocks off this patch the product is $G$-invariant, by the one-copy color
observation.  For $D'$ use \cref{lem:zero-extension} with the
patch as the marks.  The pin comparisons at the zero background
on this patch give the free ones on the equal-cut product.  In
detail the corrected column formula of
\cref{lem:local-range,lem:star} is a function of
$\sigma(n)+x\cdot t$ up to the low phases, with $\sigma(n)$
the pin sum and $t$ the ordinary bits on the patch.  At $t=0$
the unused pins already realize every starting residue for each
$c$ increment, so the same low ratio holds for all $t$.  The
statement applies on simultaneous bounded positive bands.  Here one
uses a representative with spare pins.  All neutral pin
comparisons already hold freely on the equal-cut product, by the
same local formula.  Thus this one extra representative gives
the entire free $c$ list by \cref{lem:star}.
Equivalently subtract the projection onto the free generated
field, use the column argument on the residual with its commuting
projections, and apply \cref{lem:bypass}.
Now \cref{lem:strict-product} applies with the full invariant
subgroup and the affirmative pin $c$, using
\cref{compact:strict-gated} for the separate supports in
\cref{harmonic:support}.  The derivative difference
is zero on all shifted rows in use. By the transfer in
\cref{lem:strict-product} the reduced span therefore holds
on the unshifted ordinary sites too.  The quotient size bound
is $|G|/\operatorname{ord}(c)<|G|$, also when the grade label
space maps onto $G$ with an extra kernel.  This gives the asserted
lower membership including the generated projection.

Thus a positive term in \eqref{eq:compact:posterior} would give a
nonzero directional invariant kernel on the relative square over
a stable lower field $\mathcal Z$ containing all these witnesses.
In fact
\[
 \|J_{\langle u\rangle,V}(f\otimes\bar f)\|_{L^2(\Omega^2_{\mathcal Z})}^2
    \ \ge\ \sum_\lambda\|P_{\mathcal Z}|f^{u,V}_\lambda|^2\|_2^2
    \ \ge\ \sum_\lambda\|b_\lambda\|_2^2 .
\]
The first inequality keeps equal pairs in the nonnegative Parseval
sum and the second tests the projection against $b_\lambda$.
This is exactly the lower relative atom alternative for the
cutoff vector with fixed reserve.  We use its exclusion only on
those probes.  The hypothesis $P'J_G(f\otimes\bar f)=0$ in the
lemma is the full-group low compact exclusion on the same probes,
by \eqref{eq:compact:bypass}.  No assumption of absence of absolute
atoms at every harmonic direction has been made.

% --- compact2 ---
\chapter[Haar coordinates]{Haar coordinates on a finite family of masks}
\label{compact:frames}

\section{Star comparisons and the assertion}

Continue with the setting of \cref{compact:operators}.
Let $f_\alpha$ be a finite or countable list of all-moment probes
satisfying \eqref{eq:compact:vanish}, unmarked on the mask blocks.
We require the one-copy compensated comparison property on $B$
and the uncompensated cancellations on ordinary masks, as described
below.  Write
\[
   g_\alpha=R f_\alpha,\qquad
   H_{\alpha\beta}=P(f_\alpha\otimes\overline{f_\beta}),\qquad
   H=\sum_\alpha w_\alpha H_{\alpha\alpha}
\]
with strictly positive weights decreasing sufficiently fast to
give convergence in every finite $L^p$.  This is possible by
imposing the bounds $2^{-\alpha}$ on the first $\alpha$ norms
of summand $\alpha$ in an enumeration.

Fix $m\ge2$ large enough for $B$ to have $m$ generators, allowing
zeros.  Use the random masks $M_i$, $1\le i\le m$, of
\cref{compact:decay}, and put $q=|G|^m$.  Write
$\chi_x(t)=\prod_i x_i(t_i)$ for $x\in E^m,\ t\in G^m$, and
\[
                h[x]=q^{-1}\sum_t \overline{\chi_x(t)}U_t h .
\]
All conditioning for a placement includes the placement itself.
Use the zero state $0$ and the $m$ states $i$ in which all the
rows of $M_i$ alone are set to one.  These assignments concern
the comparisons at a fresh $s$-set and are distinct from the
genuine shifts $U_t$. In the formulas with $\chi$ and the Haar
coordinates here we write characters multiplicatively, identifying
$\T$ with the complex unit circle. Their labels and the arguments
in finite abelian groups retain additive notation.

We recall the fields used below.  Each list gives a generated low
field for the simultaneous indicated comparisons with the increasing
zero-background convention of \cref{lem:star}.
\begin{itemize}
\item $D$ has the pin changes at state $0$.  The field $J$ adds
the changes $0\leftrightarrow i$ without moving any pin.
Here adding comparison requirements shrinks the field.
\item $C_x$, $x\in B^m$, uses the neutral pin changes at state $0$
and the changes $0\leftrightarrow i$ compensated by opposite pin
sum $-x_i$, with all representatives in \cref{lem:star}.
\item $B_i$ uses just the uncompensated changes
$0\leftrightarrow k$, $k\ne i$, and $B'_i$ just
$0\leftrightarrow i$.  For $i\ne j$, the field $B_{ij}$ uses
$0\leftrightarrow k$ for $k\notin\{i,j\}$ and
$i\leftrightarrow j$, all uncompensated.
\end{itemize}
By \cref{lem:star,lem:bypass} their conditional projections commute.
In addition,
\begin{align}
   D\cap C_x &= J,\qquad
   C_0\cap C_x= J\quad\text{if the entries of $x$ generate $B$},
                              \label{eq:compact:star1}\\
   D\cap B_i\cap B'_i&=J,\qquad D\cap B_i\cap B_{ij}=J .
                              \label{eq:compact:star2}
\end{align}
In the last identity the path $0\to j\to i$ supplies the missing
flip at each pin assignment.  These identities give conditional
independence over $J$ of each displayed pair of fields, taking
$D\cap B_i$ as the first field on the second line.

The one-copy requirements are
\begin{equation}\label{eq:compact:star-input}
\begin{aligned}
 f_\alpha[x]&\in C_x\quad(x\in B^m),\\
 f_\alpha[x]&\in B'_i\quad(x_i=0),\\
 f_\alpha[x]&\in B_{ij}\quad(x_i=x_j,\ x_k=0
                                  \ \text{for } k\notin\{i,j\}).
\end{aligned}
\end{equation}
We also use just the swap requirement $i\leftrightarrow j$ if
$x_i=x_j$ with arbitrary other entries.  In the last three assertions
$x$ ranges over $E^m$.  Indeed after expanding into full Fourier cuts on
the finitely many shifted rows in the patch, the sum of
the labels on each mask is $x_i$. This uses no shifts
across blocks, and no shifts on the fresh comparison sites.  Equal sums give cancellation in a swap
and zero sum gives cancellation in a flip, without the use of any
pins, by \cref{lem:local-range,lem:star}.  The compensated assertion
uses the permanent pins only.  Thus these hypotheses hold for the
prescribed probes, including any fixed changes off the mask color
and its fresh comparisons.  The same memberships hold for
$g_\alpha[x]$ by \cref{compact:module} and the stable factor rule.

\begin{theorem}\label{compact:frame}
Pass to a subsequential law limit as the placement patch grows,
retaining any indicated countable lists of one-copy tests,
their conditional projections and the conditional kernels
$U_t^\Delta H_{\alpha\beta}$.  This can be done so that, conditionally
on $J$, the following description holds.
\begin{enumerate}[label=(\roman*)]
\item There is a finite or countable set of indices $j$, with
offsets $b_j\in G^m$, coefficients $c_{\alpha j}\in\C$, and a
compact abelian group
\[
                 K\le \operatorname{Hom}(E,\T^{\{j\}}).
\]
All these data are $J$-measurable.  Write
$\rho_j:K\to G$ for the homomorphism with
$a(\rho_j(L))=L(a)_j$ for $a\in E$.  For different indices $j$
the homomorphisms restricted in this formula to $a\in B$ are
distinct.
\item On $D$ there are conditionally independent Haar elements
$L_1,\ldots,L_m$ of $K$.  Each $L_i$ lies in $D\cap B_i$.
The addresses are
\[
                 T_j=b_j-(\rho_j(L_i))_{i=1}^m .
\]
There are functions $\theta_j$ in $C_0$, conditionally independent
as a \emph{tuple} of $D$ over $J$.  Their tuple is Haar on the closed
subgroup of $\T^{\{j\}}$ generated by $L(a)$, $L\in K$, $a\in B$.
In particular $\E[\theta_j\bar\theta_k\mid D]=\1_{j=k}$.
\item For each $t\in G^m$,
\begin{align}
      U_tg_\alpha&=\sum_{j:T_j=t} c_{\alpha j}\theta_j ,
                              \label{eq:compact:frame}\\
      U_t^\Delta H_{\alpha\beta}
             &=\sum_{j:T_j=t} c_{\alpha j}\bar c_{\beta j}
                                   \theta_j\otimes\bar\theta_j .
                              \label{eq:compact:frame-kernel}
\end{align}
The first series converges in conditional $L^2$ and in $L^2$,
the second in conditional Hilbert--Schmidt norm and in $L^2$
on the relative square.  On every index,
$\sum_\alpha w_\alpha |c_{\alpha j}|^2>0$.
\end{enumerate}
The joint law of the unshifted conditional kernels, including their
conditional traces of words of length at least two in the kernels and
their adjoints, is the original one.  The same is true for the law at
any common shift, with the one-copy probes shifted as well.
\end{theorem}

No requirement of independence between different addresses is used.
The individual maps $\rho_j$ are also allowed at this stage to have
proper image in $G$.

\section{Taking limits on the relative square}

We give details of the limit used in the proof.  The Hilbert spaces
of the one-copy fields can change with the placement.  It is important
to keep the conditional kernel identities on the limiting spaces.

Place the masks and retain the specified countable tests.  Close
the recorded one-copy list under a countable dense algebra of
bounded continuous functions of finite lists, the shifts $U_t$,
and projection of these tests onto $D,J$ and all the indicated
fields and finite intersections.  We may include other fields
with their projections in the same way.  The new coordinates needed
in the proof below are added to this list before taking its closure.
All fixed $L^p$ bounds used in passing identities to a limit will
be uniform in the growing patch for fixed $m$.  Use compactification
and a diagonal subsequence on the joint laws.  Coordinates uniformly
bounded in some positive moment are finite in the limit, and all
tests with a higher uniform moment bound retain their integrals.
For the field denoted by $D$ in the limit use the field generated
by the recorded $D$ coordinates, and likewise for the other fields.
Projection identities against the dense test algebra prove that the
recorded projections are the conditional projections on the limiting
space.  For instance the projection of a test onto $D$ is a recorded
$D$ coordinate, and subtracting it gives zero integral against every
bounded continuous function of finitely many recorded $D$ coordinates.
The same verification preserves commutation of the projections,
the finite intersection identities and the conditional independence
statements.  In particular the joint laws on finitely many relatively
independent copies over $D$ converge on all bounded cylinder tests.
For products of tests in separate coordinates this follows by taking
the conditional expectations over $D$, and these products suffice.

For precision, say that a sequence of prelimit functions represents
a function on the resulting one-copy or relative product space if
it can be approximated to arbitrary accuracy by the same bounded
continuous cylinder expressions in recorded coordinates, in
$\limsup L^2$ error before the limit and $L^2$ error after the
limit.  On relative powers we can use finite sums of separated
products.  Each limiting $L^2$ function has such a representing
sequence, by the diagonal choice of sufficiently slowly improving
approximations.  For a function of a recorded field, these can be
taken in the corresponding fields before the limit, by using
coordinates of that field.  Uniform truncation gives bounded
representatives for bounded functions.  Distinct representatives
of the same function differ by $o(1)$ in $L^2$.  Representation
respects bounded continuous operations and, by truncation, products
with sufficient uniform higher moments.  It respects integration in
one of the relative coordinates, by verification on separated tests
and the contraction estimate.

On a relative power define the limiting low field by the space
of functions admitting representatives in the corresponding prelimit
low fields.  This is the $L^2$ space of a field.  The indicated
subspace is closed by diagonal approximation, and its bounded
part is a unital self-adjoint algebra by bounded truncation and the
product observation.  Its bounded part is dense by the same
truncation argument.  On one copy this gives exactly $D$, by the
recorded projection identities.  On the square denote this field
by $\mathcal M$.  It contains the pullbacks of $D$ and is stable
under adjoint and conditional composition of square-integrable
kernels whenever the resulting kernel is square-integrable.
Indeed pullback and integration of bounded functions follow
from representation and \cref{lem:stable-powers}.  For compositions
truncate first on the common conditional norms and approximate
the kernels by bounded ones, using the conditional Hilbert--Schmidt
bound for products.  We only use this field property for kernels
which admit the indicated representations.

Write $H_{\alpha\beta,t}=U_t^\Delta H_{\alpha\beta}$ and
$H_t=U_t^\Delta H$.  These kernels have the required representations.
For each original unshifted kernel include bounded separated
approximations to it in $L^2(\Gamma)$ in the recorded coordinates.
The common shifts of these approximations have unchanged error.
This proves the assertion simultaneously for all the shifted
kernels and gives $H_{\alpha\beta,t},H_t\in L^2(\mathcal M)$.
In particular, for any $Z\in L^2(\mathcal M)$,
\begin{equation}\label{eq:compact:limit-pairing}
 \langle H_{\alpha\beta,t},Z\rangle
    =\langle (U_tg_\alpha)\otimes\overline{U_tg_\beta},Z\rangle .
\end{equation}
This follows by pairing the representatives and using
\eqref{eq:compact:support}.  The conditional block positivity of
the kernels passes to the limit by testing finite lists of functions
from the countable dense algebra against arbitrary nonnegative
recorded $D$ tests.  Density on almost every fiber follows by using
the countable coordinate algebra there as well.  Conditional traces
of words of length at least two are retained by the same
approximations.  For example the trace of a product is bounded by
the product of the conditional Hilbert--Schmidt norms, so one uses
Hölder and the approximants in each required finite $L^p$.  Such
approximants are available since the fixed kernels have all moments.
The analogous argument applies to conditional kernel actions
on fixed one-copy probes.  This proves the stated invariance of
the laws at a single common shift.

Finally \cref{compact:decay} gives almost surely
\begin{equation}\label{eq:compact:orthogonal}
                     H_tH_s=0,\qquad H_t U_sg_\alpha=0
                                       \quad(t\ne s).
\end{equation}
Indeed the limiting nonnegative traces and quadratic forms have
integral zero.  Trace zero of a product of two positive
Hilbert--Schmidt operators implies orthogonal ranges by expanding
in an eigenbasis of one of them.  The support of $H_t$ contains
all the $U_tg_\alpha$ by \eqref{eq:compact:support} at a single
shift.  To see that this latter passage involves no large-rank
approximation, first use the continuous spectral multipliers
$h_\eps(\lambda)=\lambda/(\lambda+\eps)$ on $\lambda\ge0$.
Their actions converge on the retained data by polynomial
approximation on bounded conditional norm levels.  The $L^2$
errors on the probes decrease to zero by the original single-shift
law and strong convergence to the support projection.

\section{A basis with specified field memberships}

For each placement before the limit put
\[
   F_{xy}=qP\sum_\alpha w_\alpha
                      (f_\alpha[x]\otimes\overline{f_\alpha[y]}).
\]
Here and below the weights can be chosen to bound also the
corresponding unprojected series in every finite $L^p$ for all
$m$.  By \cref{compact:decay}, expanding both Fourier sums shows
that $F_{xy}$ represents the limiting kernel
\begin{equation}\label{eq:compact:fourier-kernel}
                   A_{x-y}=q^{-1}\sum_t
                             \overline{\chi_{x-y}(t)}H_t .
\end{equation}
For fixed $m$ each term with unequal shifts vanishes in $L^2$.
Uniform bounds on the tails follow from the choice of weights.

The actual kernel $F_{00}$ is positive and belongs to
$C_0^{(1)}\vee C_0^{(2)}$ on the square.  Indeed
\eqref{eq:compact:star-input} gives this for the input to $P$,
and $P$ preserves this field by the stable factor rule.  The
field contains the common raw data and is stable under finite
placements and adjoints, by stability in each coordinate of the
generating fields.  More generally $F_{x0}$ belongs to
$C_x^{(1)}\vee C_0^{(2)}$ if $x\in B^m$.  It belongs to
$B_i^{(1)}\vee B_i^{(2)}$ for $x$ supported at $i$, and to
$B_{ij}^{(1)}\vee B_{ij}^{(2)}$ for $x$ supported at $i,j$ with
equal entries there.  The latter two statements use all of $E$.
Here the superscripts denote the first and second coordinates
of the joining.

The conditional law of $C_0$ given $D$ is its law given $J$.
Thus $F_{00}$ acts on $L^2(C_0\mid J)$ and can be diagonalized
there.  More precisely, on the $D$-fiber its nonzero range lies in
the $C_0$ space, and the latter kernel data depend only on $J$.
Use disjoint positive spectral bands bounded away from zero,
partitioning $(0,\infty)$ with boundaries chosen so that
$H$ has almost surely no eigenvalue there.  There are only
countably many forbidden positive boundaries by the integrable
Hilbert--Schmidt norm squared.  At a band with lower endpoint
$\delta>0$, use the corresponding band scaled by $1/q$ for
$F_{00}$.  Choose its orthonormal eigenvectors $e_j$, with
eigenvalues $\lambda_j$, by measurable conditional diagonalization.
For example the ordered positive eigenvalues are read from the
conditional kernel on a countable dense family by the variational
principle.  Use conditional Gram--Schmidt on the projections of
that family onto each eigenspace.  Record the ranks and eigenvalues
over $J$, the basis evaluations in $C_0$, and the columns
\begin{equation}\label{eq:compact:precolumns}
                        \lambda_j^{-1} F_{x0}e_j
                          \qquad(x\in E^m),
\end{equation}
padding by zeros beyond the rank.  For $x\in B^m$ the column
\eqref{eq:compact:precolumns} is $C_x$-measurable, since the
integration in the $C_0$ variable uses its law over $J$.
For a single entry at $i$ or equal entries at $i,j$ it belongs
respectively to $B_i$ or $B_{ij}$.  For these latter conclusions
approximate the kernel by separated terms from the corresponding
fields and use commutation of the projections onto those fields
with $P_D$.  The input $e_j$ itself lies in both fields, since
$C_0$ does.  Multiplication by $\lambda_j^{-1}$ on the band is a
bounded $J$-operation.

All these records have the uniform moment bounds needed for the
passage to the limit.  Indeed $F_{x0}$ has uniform bounds in
every finite $L^p$ for fixed $m$.  The rank on the band is at most
$(q/\delta)^2\|F_{00}\|_D^2$.  For a nonzero retained vector,
\[
    |e_j(\omega)|^2
        \le (q/\delta)^2
                 \int |F_{00}(\omega,\omega')|^2\,d\mu_D(\omega') ,
\]
with the analogous bound using $F_{x0}$ for its column.
The eigenvalues are bounded by $\|F_{00}\|_D$.

The limiting eigenvectors form a complete orthonormal basis for
the corresponding band of $A_0$.  We give the verification.  The
kernel equation and orthogonality pass to the limit by representation
and the moment bounds.  The limiting $A_0$ has no eigenvalue on
the band boundaries by \eqref{eq:compact:orthogonal} and the
choice of boundaries.  Expected ranks converge to the expected
rank of the band of $A_0$.  To see this, traces of powers of
$F_{00}$ of degree at least two converge in law and in mean to
the corresponding traces of $A_0$.  Indeed use
\eqref{eq:compact:fourier-kernel}, the uniform moment bounds,
and the trace estimate from the previous section.  The traces can
also be multiplied by bounded continuous functions of the conditional
Hilbert--Schmidt norm, since its square is the trace of the square.
On bounded norm levels approximate continuous cutoffs supported
away from zero by approximating the cutoff divided by the square
of the argument by polynomials.  Control the tails by the rank
bound and use the absence of boundary mass to recover the indicator.
This proves the rank assertion.  Equality of the expected ranks
exhausts the band almost surely.

On a limiting band put
\[
       P_t=\1_{\mathrm{band}}(H_t),\qquad
       Q_x=\sum_t\overline{\chi_x(t)}P_t .
\]
All are kernels in $\mathcal M$ by spectral calculus as in
\cref{compact:module}.  The bands can be exhausted with bounded
conditional norms first.  By \eqref{eq:compact:orthogonal},
$Q_0$ is the orthogonal projection onto the band of $A_0$ scaled
as above, $Q_x Q_y=Q_{x+y}$ and $Q_x^*=Q_{-x}$.  The limiting
columns \eqref{eq:compact:precolumns} are exactly $Q_xe_j$,
since $A_x=Q_x A_0$ on that band.  This follows by testing the
represented kernels against the recorded eigenvectors, using their
unit conditional norms.  In particular the stated column
memberships hold on the limiting space.  This construction has only
used actual projections before passing to the limit and kernels
admitting representations afterwards.

\section{The common diagonal basis}

Work over $J$, for now with a finite number of bands and restricting
to a fixed total rank $l>0$.  Write $e$ for the column of basis
evaluations and $e_x$ for the column of $Q_x e_j$, using the direct
sum over the bands.  In this basis
\[
             e_x=V_x e,\qquad
             V_x=\sum_t\overline{\chi_x(t)} E_t ,
\]
where $E_t$ are the transposes of the matrices of the corresponding
orthogonal projections $P_t$.  They are $D$-measurable, have sum
the identity and are mutually orthogonal.  Thus $x\mapsto V_x$
is a unitary representation of $E^m$.  Put
$V_i(a)=V_{x[i,a]}$ for the vector $x[i,a]$ with sole possible
nonzero entry $a$ at $i$.  By the conditional orthonormality of $e$,
\[
                  V_x=\E[e_x e^*\mid D].
\]
The memberships of the columns and commutation with $P_D$ give
\[
    V_i\in D\cap B_i,\qquad V_iV_j\in D\cap B_{ij}
                     \quad(i\ne j),
\]
where the product is pointwise in $a\in E$.  All $V_j$ for
$j\ne i$ belong to $D\cap B'_i$.  Therefore by
\eqref{eq:compact:star2} the homomorphisms $V_i$ are independent
over $J$, each being independent of all the others together.
Also $V_iV_j$ is independent of $V_i$ and of $V_j$ over $J$.

Write $S_i$ for the conditional support of $V_i$ over $J$.
Every matrix in $S_i$ commutes with every matrix in $S_j$ for
$i\ne j$, meaning commutation of all their evaluations.  This
follows by independence and continuity from the commuting
representation.  The same is true within each $S_i$.  Indeed
$S_iS_j$ is the support of $V_iV_j$ by independence, so for
$A,A'\in S_i$, $B'\in S_j$ the matrices $A(a)$ and
$A'(b)B'(b)$ commute for all $a,b$, again by independence.
Cancel $B'(b)$.  We may thus diagonalize simultaneously, separately
on each band and even on each eigenspace of $A_0$.  The latter is
possible because $Q_x$ commutes with $A_0$ and its eigenvalues in
the chosen basis are $J$-measurable.  These choices are measurable
over $J$.  One construction takes a countable dense set in each
conditional support by nested choices from a countable ball base,
splits into common eigenspaces of their evaluations and uses
Gram--Schmidt.  Only finitely many dimension drops are possible
in each band.

In the new basis $S_i$ is contained in the finite abelian group
$\operatorname{Hom}(E,\T^l)$.  The law of $V_j$ is invariant under
the subgroup generated by the quotients of elements of $S_i$
whenever $i\ne j$, by conditioning the law of $V_iV_j$ on two
possible values of $V_i$.  This gives by symmetry a common
subgroup $K$ for all these quotient groups, and each $V_i$ is
uniform on a coset $a_i K$.  Write $V_i=a_i L_i$ with independent
uniform $L_i\in K$.

Take $x\in B^m$ whose entries generate $B$.  The product of the
$L_i(x_i)$ is uniform on the subgroup $G_B\le\T^l$ generated by
$L(a)$ for $L\in K$, $a\in B$.  This is because the product map
has exactly that image, by the generating assumption.  The column
$e$ is independent of $D$ over $J$, and is independent of $e_x$
over $J$ by \eqref{eq:compact:star1}.  Given $e$, the column $e_x$
is thus uniform on the orbit
\[
                       \left(\prod_i a_i(x_i)\right)G_B e ,
\]
with coordinatewise multiplication.  Its law must be independent
of $e$.  Distinct orbits are disjoint, so $e$ lies in a single
orbit almost surely.  Moreover $e_x$ is $C_x$-measurable, hence
independent of $D$ over $J$.  Conditioning on $V_x$ now proves
that $e$ is uniform on its orbit.  All coordinates of a
representative have modulus one since $\E[ee^*\mid D]=1_l$,
where $1_l$ is the identity matrix.  Absorb the phases of a
representative into the basis.  This gives the desired column
$\theta$, uniform on $G_B$.  Its coordinate characters on $G_B$
are pairwise distinct, again by the identity covariance.

For a countable list of bands choose the diagonalization on each
band separately.  The independence and commutation argument
applies on every finite union with these same diagonalizations.
Equivalently use the conditional support on the countable product
of the finite diagonal groups and choose $a_i$ in it.  The common
closed subgroup generated by support quotients has each finite
projection equal to the corresponding common subgroup just found.
The uniform laws on its finite projections give Haar measure on
this group $K$.  The column likewise lies in a single orbit of
the closed group generated by $K(B)$, with Haar distribution,
as follows by the same finite projections and compactness.  A
representative can be chosen in its conditional support using the
nested ball construction.  This makes the phase choices compatible.
In particular every $\theta_j$ remains $C_0$-measurable.  All
claims are made on the events, known over $J$, that the corresponding
indices are present.

For each $j$ define $(b_j)_i\in G$ by
$a_i(a)_j=\overline{a((b_j)_i)}$.  The diagonal coordinate of
$V_x$ is then $\overline{\chi_x(T_j)}$ with $T_j$ as stated.
Fourier inversion identifies the $P_t$ as projections onto the
indicated address classes in each band.  Put
\[
                    c_{\alpha j}
                =q\,\E[g_\alpha[0]\bar\theta_j\mid D].
\]
This is $J$-measurable by the $C_0$ membership of both factors.
By \eqref{eq:compact:orthogonal} the $P_t$ component of
$U_tg_\alpha$ is the $P_t$ component of $qg_\alpha[0]$.
The support inclusion proved above now gives
\eqref{eq:compact:frame}, including the asserted convergence.

\section{Individual rank-one kernels}

We still have to prove \eqref{eq:compact:frame-kernel}.  We show
that on every band and every present index
\begin{equation}\label{eq:compact:rank-one}
                         \Delta_j=\theta_j\otimes\bar\theta_j
                                  \quad\text{belongs to }\mathcal M .
\end{equation}
We give the projection argument on the limiting square explicitly.
On the space generated by $D,C_0^{(1)},C_0^{(2)}$ the projection to
$C_0^{(1)}\vee C_0^{(2)}$ takes
\[
                   a(D)u(\omega)v(\omega')
              \quad\text{to}\quad
                   (P_J a)\,u(\omega)v(\omega')
\]
for $C_0$ functions $u,v$.  Indeed the two $C_0$ coordinates are
independent over $D$ with laws given by $J$.  If an $L^2$ function
of these three fields belongs to $\mathcal M$, its projection
also belongs to $\mathcal M$.  To prove this, approximate it by
finite sums of the displayed products with bounded entries and
use representatives in the corresponding fields before the limit.
The projection has exactly the same formula on those sums for
each placement, and conditional projections on one copy pass to
the limit.  On the other hand the given function has representatives
in the prelimit low fields.  Projecting these preserves those
fields, since the projection onto $C_0^{(1)}\vee C_0^{(2)}$ commutes
with $P$ by the stable factor rule.  By the contraction estimate,
taking increasingly accurate approximations gives representatives
for the projected function in the prelimit low fields, as required.

Take $x\in B^m$ generating $B$ as before.  On a band, the kernel
\[
            \chi_x(T_j)Q_x
              =\sum_{k\text{ in the band}}
                     \chi_x(T_j-T_k)\Delta_k
\]
is in $\mathcal M$.  It can be restricted to any $J$-event where
the band rank is bounded and $j$ occurs.  The displayed projection
replaces the coefficients by their conditional means over $J$.
These are $\1_{j=k}$, since two different coordinates are distinct
characters on the group generated by $K(B)$.  Exhausting the ranks
proves \eqref{eq:compact:rank-one}.

For $L=H_{\alpha\beta,t}$ integrate the pointwise product
$L\bar\Delta_j$ in its second argument.  The result is
$\bar\theta_j\,L\theta_j$ and belongs to the one-copy field $D$.
Since $|\theta_j|=1$, each $\theta_j$ is an eigenvector of $L$.
Pairing with $\Delta_j$ times an arbitrary bounded $D$ function
in \eqref{eq:compact:limit-pairing} gives the corresponding
eigenvalue
\[
                        \1_{T_j=t}\, c_{\alpha j}\bar c_{\beta j}.
\]
By block positivity and the positive weights, $L$ and $L^*$ have
ranges contained in the support of $H_t$.  The eigenvectors already
exhaust that support.  This proves \eqref{eq:compact:frame-kernel}
and positivity of the weighted squared coefficients on every
present index.  It completes the proof of \cref{compact:frame}.

\section{Recovery of the coefficient measure}

We need the joint distribution of single nonzero coefficient
vectors counted with multiplicity, with a common unit scalar
irrelevant.  It is convenient to record a vector $z$ by the
nonzero matrix $zz^*$.  Such matrices form a Borel space on
countably many coordinates.  Write $c_j=(c_{\alpha j})_\alpha$.
For a fixed address $t$ define the point measure
\[
             \Xi_t=\sum_{j:T_j=t}\delta_{c_jc_j^*}.
\]

\begin{corollary}\label{compact:trace}
The measure $\Xi_t$ is a function of the conditional kernels
at that shift, independent of the choice of common diagonalization.
Its law and its mean $\Lambda$ are the same for all $t,m$ and
all subsequential limits.  They restrict consistently to sublists
of probes by deleting any resulting zero vector.  In particular
for nonnegative measurable $\phi$, taken as zero on the zero vector,
\begin{equation}\label{eq:compact:mean}
                \E q^{-1}\sum_j \phi(c_jc_j^*)
                          =\int\phi(zz^*)\,d\Lambda(zz^*).
\end{equation}
Also $\int |z_\alpha|^2\,d\Lambda=\E |g_\alpha|^2$ and
$\int |z_\alpha|^{2k}\,d\Lambda\le\E |g_\alpha|^{2k}$ for
integers $k\ge1$.
\end{corollary}

\begin{proof}
On one fiber put $p(z)=\sum_\alpha w_\alpha |z_\alpha|^2$.
The measure $p^2\Xi_t$ is finite, with mass
$\operatorname{tr}(H_t^2)$, and on its support
$p\le\|H_t\|_D$.  The integrals of all coordinate polynomials
against it are conditional traces by \eqref{eq:compact:frame-kernel}.
For example multiplication by $z_\alpha\bar z_\beta$ inserts
$H_{\alpha\beta,t}$ after $H_t^2$ in the product.  On each bounded
norm level all coordinates are bounded by constants depending on
the weights and the level, so these polynomials determine the finite
measure on the corresponding countable product of compact disks.
This also gives measurability by uniform approximation on finite
coordinate projections.  Divide by $p^2$ away from zero.
The single-shift law proves the assertion, including consistency
by repeating the argument on the sublist.  In restricting to a
stable one-word factor one uses its intrinsic conditional kernels
as in \cref{compact:operators}.  The zero complement adds no traces.
Averaging over $t$ gives \eqref{eq:compact:mean}.  Finally
\[
        \sum_{j:T_j=t}|c_{\alpha j}|^2
                       =P_D|U_t g_\alpha|^2
\]
by conditional orthonormality.  Take powers, apply Jensen, and
use the single-shift law again.
\end{proof}

The same argument applies to fixed finite linear combinations of
the probes.  Their labels on this measure are the corresponding
linear combinations of the $z_\alpha$, modulo the common phase.
In particular all finite linear identities between probes hold on
the measure, by applying the second-moment identity to their
difference.  If indices are restricted to a fixed finite list of
old assignments, all nonzero coefficient vectors on that list
therefore obey the intrinsic linear constraints of the projected
probes.

% --- compact3 ---
\chapter[Bounds for address counts]{Bounds for the conditional address counts}
\label{compact:bounds}

\section{The absence of heavy directions}

Use the full-group posterior estimate \cref{compact:posterior}
on the appropriate reserve probes.  For each $c\in E$ of prime
order, we use probes $f$ with the compensated $c$ comparisons on
a fixed reserve and
\begin{equation}\label{eq:compact:foreign}
          J_G(f\otimes\bar f)=0\qquad
                    \text{over }D'=D_c^\circ .
\end{equation}
The reserve and even the realization of the switches for $c$ can
depend on the probe.  We keep the original $B$ fixed in the
construction of \cref{compact:frame}.  All approximating probes
are placed on its common list and satisfy its hypotheses.  We
allow a target probe in the closed linear span of the indicated
probes separately for each $c$.

\begin{lemma}\label{compact:no-heavy}
For any fixed finite list of target probes, write
$w_j'=\sum_\alpha |c_{\alpha j}|^2$ with the sum over that list.
Write $\widehat K$ additively and $\rho_j^*a=a\circ\rho_j$.
In the successive placement limits,
\[
          \E\max_{a\in E\setminus\{0\}}\ 
                  \sup_{z\in\widehat K}
               q^{-1}\sum_{j:\rho_j^*a=z} w_j'
                       \ \longrightarrow\ 0\qquad(m\to\infty).
\]
\end{lemma}

\begin{proof}
First take just one probe satisfying \eqref{eq:compact:foreign}
and put $g=Rf$.  That equation holds also for $g$ by
\cref{compact:posterior}.  For the prelimit placements, Parseval
over both shifts gives
\begin{align}
   \sum_{x,y\in E^m}\|P_{D'}(g[x]\bar g[y])\|_2^2
      &=q^{-2}\sum_{t,s\in G^m}
                    \|P_{D'}((U_tg)\overline{U_sg})\|_2^2 \notag\\
      &=\|J_M(g\otimes\bar g)\|_{L^2(\Omega^2_{D'})}^2 ,
                                            \label{eq:compact:JM}
\end{align}
where $J_M$ is diagonal averaging on the placed $G^m$.  On a spectral character of shifts on $I$ nonzero at a row
of a block using singletons in the patch, the probability of
triviality on the placed $G^m$ is at most $1/(m+1)$. Fix all
placements except that row. Its nonzero label can be put in
any one of the $m$ positions or omitted, with at most one
outcome giving zero total. As in \cref{compact:decay},
on any nontrivial character such a row occurs almost surely
on exhaustion, by the permutations of blocks of each size.
Thus the mean of the last expression tends to zero, first
increasing the patch and then $m$, by
\eqref{eq:compact:foreign}. We will also use this one-row
estimate for arbitrary subgroups and on unmarked vectors
of the one-copy space after subtracting their invariant parts.

Fix a position $i$.  Keep the terms with $x_i=y_i=c$ in
\eqref{eq:compact:JM}, writing $x',y'$ for the other entries.
Each function $h_{x'y'}=g[x]\bar g[y]$ belongs to the generated
comparison field of the star for $0\to i$ compensated by $-c$
on its reserve.  Use all its compensations
and the neutral pin changes at zero.  This follows from cancellation
on each factor and stability under $R$.  The intersection of this
field with $B'_i$ lies in $D'$.  Indeed composing the compensated
change with the inverse uncompensated change gives the pin change
at $0$ at every common assignment, and one uses the path and
intersection rules of \cref{lem:star,lem:bypass}.  Consequently
\begin{equation}\label{eq:compact:foreign-projection}
                 \|P_{D'}h_{x'y'}\|_2^2
                           \ \ge\ \|P_{B'_i}h_{x'y'}\|_2^2.
\end{equation}
These projections and their identities can be retained on the
countable lists of \cref{compact:frame}.

Project instead onto the smaller field generated by $J,\theta$
and all $L_k$, $k\ne i$.  It lies in $B'_i$ and the remaining
variable $L_i$ is Haar conditionally on it.  Write $c_j'$ for
the coefficient of our probe.  By \eqref{eq:compact:frame} the
resulting matrix of projected $h_{x'y'}$ is
\[
                    \sum_{z\in\widehat K} u_z u_z^* ,
 \qquad
 u_z(x')=q^{-1}\sum_{j:\rho_j^*c=z}c_j'\theta_j\,
         \overline{c((b_j)_i)\chi_{x'}(T_{j,-i})},
\]
where $T_{j,-i}$ omits position $i$.  Indeed these are the
Fourier coefficients in $L_i$ of $g[x]$.  The formula holds for
the complete series by $L^2$ convergence and hence $L^1$
convergence of the products, or directly by conditional Parseval.
At fixed $x'$ the coefficient vector in $z$ is square summable
almost surely.  Only the countable list of characters actually
occurring needs to be considered.

The squared Hilbert--Schmidt norm of this positive Gram sum is
at least $\sum_z(\sum_{x'} |u_z(x')|^2)^2$.  Conditional Jensen
over $J$ and orthonormality of $\theta$ given $D$ show that the
sum of the squared projected norms is at least
\[
                 |G|^{-2}\E\sum_z
                    \left(q^{-1}\sum_{j:\rho_j^*c=z}
                                            |c_j'|^2\right)^2 .
\]
There are $q/|G|$ possible $x'$, accounting for the factor.
By \eqref{eq:compact:JM} and \eqref{eq:compact:foreign-projection}
this bound tends to zero.

For finite linear combinations use Cauchy--Schwarz in the finite
list.  For $L^2$ approximation the expected normalized sum of
squared coefficients of the error equals the squared $L^2$ norm
of its $R$ projection by \cref{compact:trace}.  This bounds the
same expected sum on every adaptively chosen sublist.  Fix the
approximation first, take the placement limits and then let
the error tend to zero.  Finally every nonzero $a$ has a nonzero
multiple $c$ of prime order.  Every level set for $a$ is contained
in one for that $c$, which proves the lemma by summation over the
finite groups and the finite target list.
\end{proof}

In applying this lemma the original ordinary probes have their
specified repeated pins.  For the harmonic probes use the positive
powers and their finite-cutoff approximations on the same list.
We explain the order of approximation.  At a fixed cutoff, use an
infinite color of reserve rows disjoint from the mask, comparison
and old chart sites.  The spectral labels there generate the
required group with repeated occurrences, by the reserve property
of the harmonic construction.  Thus the sum of the Fourier cuts on
a sufficiently long finite reserve with enough occurrences to realize
the switches is arbitrarily close in $L^2$ to the cutoff probe.
This follows by orthogonality and the increasing union of the
success events.  Each such cut is a fixed probe to which
\eqref{eq:compact:foreign} applies.  The cutoff probes themselves
approximate the indicated harmonic inputs in $L^2$.  The
vanishing \eqref{eq:compact:mix} on the positive powers passes
to those approximations and reserve cuts by the closed subspace
argument of \cref{compact:operators}, including the fixed external
changes.  The initial $B$ memberships persist under the cutoffs
and the external shifts.  A fixed forcing has a fixed operator
bound, so the approximations can be made first and then transported.
Uniformity in the number of old words or in the lengths of the
reserves is unnecessary.

\section{A criterion for smaller width}

We give a form of the width argument used to bound all the
proper projections of the counts.  In this section $\mathcal L$
is the stable ordinary trajectory field, with a convention on
the fixed old sites detailed just below.  It contains the
retained raw entries and is contained in the ordinary generated low field in
degree $d$ and in the generated low fields for all ordinary
pins of sizes $1,\ldots,r-1$.  This is the trajectory hypothesis
for the ordinary and harmonic probes.  We use the same hypothesis
on marked restrictions with the remaining ordinary sites.
Write $B(a,b)$ for the generated comparison field on two finite
Boolean assignments of mask rows $I$, with common zero backgrounds
increased in $I$ off the record, inside $\mathcal L$. Write
$B_O(a,b)$ for this construction on the ordinary rows of $O$ off
the marks, increasing the zeros there. The fresh sites are drawn
from $O$ away from the finite record in either case. The
permanent pin bits are free. We identify a set of rows with
its indicator.  Write
$\mathcal Z$ for the stable field generated by the smaller
dictionaries, with all the permitted finite marks and translations.
The lower alignment result applies to its finitely marked variables.
In particular the projections onto $\mathcal Z$ commute with the
comparison fields.  We use width to mean the order of the
grade-$s$ label group.

\subsection{The trajectory used for the width argument}

For a fixed finite list of old words, keep their sites in $V$
as \emph{marks}.  In $\mathcal L$ take the active trajectories
of the probes at that list.  We can also take a single word
this way.  Include the retained raw records, active finite
operations and the genuine translations on the blocks.
All these operations use $O$, the active blocks and the indicated
marks.  We need no observations defined using arbitrary further
sites of $V$ in this field.  We take the probe list on the
original space before adjoining the samples of the response.
The additional forced settings of a fixed old chart, when used
together, just enlarge the fixed list.  In particular a response
kernel can be conditioned on the trajectory of the entire fixed
list.

Here are three compatibility rules for this convention.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In passing from a sublist to the list, keep the same
active sites for all fresh operations.  On the smaller trajectory
the finite comparisons and adjoints still act intrinsically,
since it contains the raw entries they use and is stable
under the corresponding settings.  The restriction rules of
\cref{compact:operators} apply.  In particular the projections
to the generated comparison fields on the larger trajectory
restrict to the smaller ones, also for increasing backgrounds
and intersections of commuting projections.  Shift averages
restrict by the same reasoning on each finite window.  The
conditional products on the smaller trajectory are its own
conditional products.  Thus the conditional kernels on a
sublist are unchanged by this enlargement, viewed by pullback,
and the one-copy projection $R$ on those probes is unchanged
by \eqref{eq:compact:support}.  The assertion also applies
when adding finitely many prescribed operations to a record,
with the corresponding trajectories retained and fresh
placements taken off the marks.  For unmarked tests a finite
set of additional sites can be avoided in fresh approximations
by exchangeability.  When a shift group itself is fixed we
keep its original rows in this restriction argument.
\item A marked lower witness of the smaller trajectory
keeps its defining relations on the same remaining sites
when that trajectory is retained in the larger one.  Indeed
the identities are on finite tables of the one-copy probe,
with the same operations, so they hold on pullback.  A further
common prescription of positive probability preserves these
identities.  In particular a variable obtained as a limit
of functions of such witnesses remains lower measurable.
We use the projection to $\mathcal Z$ in the width argument
\emph{within} the chosen trajectory.  For transfers of lower
membership it suffices to retain the witnesses themselves.
\item To apply lower alignment, adjoin further unrestricted
sites to the mixed system, off all the fixed old sites.
The trajectory of the list at the current setting on the new
sites still has its previous law by common exterior erasure.
Disjointly from any further finite marks one can now evaluate
it at a new word, retaining the old list in common.  For
an eligible test on the new sites take the complete contacts
to the fixed old sites as in \cref{cor:mixed-type}.  Then
all the required active evaluations with the new test are
identified on each probe simultaneously.  This uses the
mixed trajectory with the old sites kept as marked tables,
and the earlier common contacts are left fixed when varying
the new word.  A marked witness in the active trajectory
can be approximated in $L^2$ by finite tests there.  In
identifying a new eligible patch with ordinary sites one
uses approximations avoiding the latter sites.  Their errors
are unchanged by symmetry.  Consequently its finite upper
identities transfer by \cref{lem:mixed,cor:mixed-type},
or \cref{lem:mixed-harmonic} for the harmonic probes.
All extra prescriptions in this use are common to the new
chart.  The finite old words are unchanged, even if no
single setting on the old sites makes all of them eligible.
\end{enumerate}
The last rule uses the fact that none of the approximations
requires an unbounded collection of unrestricted sites with
arbitrary raw exteriors.  The active sites already have the
prescribed contacts to every new site.  When many marked
witnesses are needed, apply the rule to finite lists as in
\cref{lem:mixed-lower}.

\begin{lemma}\label{compact:block-gates}
Suppose $W$ is an unmarked vector on the blocks, with
any fixed exterior marks, and is also unmarked on the
remaining sites of $O$. Take a block $P$ of size $n$ and
the event $e_P$ of \cref{compact:blocks}. For $U,U'$ subsets
of its internal rows and $A$ any finite set of mask rows
outside $P$, on $W$ we have
\[
 P_{B(A\cup U,A\cup U')}W=P_{B(U,U')}W
                         =P_{\mathcal P_{P,U,U'}}W ,
\]
where $\mathcal P_{P,U,U'}$ uses the two assignments on
all the internal rows of $P$, with all other rows free.
Moreover the joint spectral law of the bits of these
projections on $\1_{e_P}W$, normalized by its squared norm
when $W\ne0$, is that of the $B_O(U,U')$ on $W$ after
identifying $P$ with $n$ sites of $O$ off the marks.
\end{lemma}

\begin{proof}
Keep $P$ fixed. The other rows are common prescriptions
on blocks outside the marks, using ones on $A$ and zeros
off $A$ at each finite stage. They can be removed exactly
on $W$ by \cref{lem:zero-extension}, including its version
for mixed common prescriptions. This proves the first
assertion. All projections commute with multiplication by
the event and with each other, so these equalities apply
also inside joint spectral tests on $\1_{e_P}W$.
The latter vector has squared norm $\Prob(e_P)\|W\|_2^2$.
For the finite list on $P$ apply \cref{comparison:block}
to the retained changes on $P$ and ordinary sites of $O$.
On the resulting ordinary sites the increasing common
zeros off $P$ can again be introduced by
\cref{lem:zero-extension}, since $W$ is unmarked there.
These arguments apply also to the products of any bits
and their complements, giving the stated joint law.
\end{proof}

Given $m$ masks $M_i$ and a positive integer $h$, put
\[
 \mathcal V_h(M)=
     \sum_{\ell\in [h]^m}
      \ \bigcap_{i,j:\ell_i=\ell_j} L^2(B(M_i,M_j))
                  \quad\text{inside }L^2(\mathcal L).
\]
The sum is closed, as all the relevant orthogonal projections
commute and their number is finite.

\begin{lemma}\label{compact:width}
Let $W$ be an all-moment variable of $\mathcal L$, unmarked off
a fixed finite set.  Suppose that for every fixed $m$,
\begin{equation}\label{eq:compact:small-range}
               \E_M\operatorname{dist}_2(W,\mathcal V_h(M))^2
                                    \ \longrightarrow\ 0
\end{equation}
on the growing mask patches of \cref{compact:decay}, with
the fixed marks outside the mask blocks. If $h<|E|$, then
$W\in L^2(\mathcal Z)$.
\end{lemma}

\begin{proof}
Subtract the projection onto $\mathcal Z$.  The hypotheses persist
by commutation, and we may suppose that the residual is nonzero.
Take a nonzero ordinary positive bias band by
\cref{lem:bypass,lem:bias-cutoff}.  Descend through the grades
above $s$ by \cref{lem:infinite-pins}, using the stated
memberships for the smaller pins.  Each step takes a nonzero
orthogonal projection, preserving all moments, in the stable
calculus, with finitely many additional marks in $O$. It preserves
orthogonality to $\mathcal Z$. It also preserves
\eqref{eq:compact:small-range} since each projection commutes
with the gates on the masks and no new block is marked.  A descent below $s$ is already a
contradiction.  Thus we have a nonzero descendant with a fixed
bounded grade-$s$ dictionary.

After each step we use $O$ off all accumulated marks for
the remaining ordinary comparisons.
Among these nonzero descendants, allowing further finite
comparison band projections on the ordinary pool, take
one with the least possible upper bound on its width.
Write $G_0$ for a grade-$s$ group in its dictionary and
$E_0$ for its dual. We can keep a finite list of such
groups, with the fixed maximum of their orders. Apply
\cref{compact:primary-gap}, with the minimum of the
positive thresholds for the finite list at each length.
The smaller band alternative would give another permitted
descendant of strictly smaller width. Thus every signed
link comparison on this vector has the stated gap.

In the normalized ordinary Gram write $X_R$ for the first
derivative on a row $R$, and $R_0\le E_0$ for the subgroup
of readings having a finite proper formula on the
grade-$s$ labels, as in \cref{compact:primary-gap}.
Use the exchangeable joint law with the bits of the
projections onto all $B_O(a,b)$. On this law
\[
       B_O(a,b)\text{ open}
              \quad\Longleftrightarrow\quad X(b-a)\in R_0,
                \qquad X(c)=\sum_R c_R X_R .
\]
Indeed for the free signed comparison this is
\eqref{eq:compact:link-gate}, including the conditional
expectation assertion by the gap. Prescribing the other
bits at each finite stage gives the very same spectral
value on our vector. All the mixed moments used to compare
the two operators are computed on disjoint placements in
the primary Gram and their common prescribed entries
cancel by \cref{lem:gram-domination}. In particular the
squared difference of the two values integrates to zero.
Consequently the prescribed comparison also has the
gap and the generated projection agrees with the free
one on the vector by \cref{lem:bypass}. Take the increasing
limit. All these identities apply jointly by commutation.

Write $L\le E_0/R_0$ for the subgroup generated by the
derivatives modulo $R_0$. Suppose $|L|>h$ with positive
probability. Take $m=h+1$
and a block $P$ of size $n$ scheduled to use singleton parts.
Keep $n$ fixed for now, large enough to be chosen below.
We apply \cref{compact:block-gates} to the current nonzero
descendant. Work on the joint spectral law on its restriction
to $e_P$, including the bits of the mask comparisons. The open
bits give an equivalence relation on the finite sets of masks
viewed as individual states, by the path rule. This uses the
increasing zero convention and the simultaneous intersection
rule. Couple the ordinary Gram and derivative labels to this
law by disintegrating over the bits inside $P$, which have
the ordinary law by \cref{compact:block-gates}. The countable
list of identifications in that lemma gives, for every
fixed outside mask $A$,
\[
 [A\cup U]=[A\cup U']\quad\Longrightarrow\quad
                   X(U)=X(U')\pmod {R_0}.
\]
The brackets denote the open equivalence class. The $X$
labels here are those at the chosen $n$ ordinary sites.
The implication holds simultaneously for all $A,U,U'$.

Every occurring derivative is repeated infinitely often,
as in \cref{compact:class-test}. Consequently on $|L|>h$
we may find $m$ pairwise disjoint sets of rows, each of
which has subset sums realizing all of $L$. Here disjointness
is required only as sets of row indices. The lists are finite
and can therefore be required to lie on the $n$ selected
sites with positive probability, for sufficiently large
fixed $n$. The probability of this event depends only
on the ordinary Gram and the choice of $n$.

Fix a coupled sample on the event and any mask assignments
outside $P$, writing $A_i$ for the outside parts. Choose
subsets $U_i$ of the corresponding disjoint lists in
succession. For each previously attained class the set
of $U$ with $[A_i\cup U]$ equal to that class has at
most one value of $X(U)\bmod R_0$. Thus at most $i-1$
values of this sum can yield a collision. Since $|L|\ge m$,
one can choose all $m$ subsets giving pairwise distinct
classes. Omit the remaining rows of the block. The
probability of this particular assignment is at least
$(m+1)^{-\binom nr}$ since $P$ uses the partition into
singletons. This gives a strictly positive lower bound on
the probability of $m$ distinct classes, uniform over
the outside assignments.

For this fixed $P$ the positive probability of $e_P$
is independent of the growing patch. As soon as it
contains $P$, the squared distance in
\eqref{eq:compact:small-range} is bounded below in mean
by the product of this fixed lower bound and the squared
norm of the descendant restricted to $e_P$. Indeed the
indicator of its occurrence commutes with the projections,
and the projection onto $\mathcal V_h$ is the union of
the conditions that equal colors give equal classes.
This contradicts \eqref{eq:compact:small-range}, proving
$|L|\le h$ almost surely. The uniform assertion of
\cref{compact:class-test} now applies with bound $h$
because of the gap on every short list. It gives width
at most $h$ with fixed bounds.  The dominated Gram
statement in its forced-vector form gives a smaller dictionary
for our nonzero descendant.  This contradicts its orthogonality
to $\mathcal Z$ and proves the lemma.
\end{proof}

\section{Proper projections of the energy}

We state the sampling conventions used in this argument.  They
also apply when the trajectory field is a proper factor of the
system.  Work on $\mathcal L$ throughout, projecting onto it first
in every response kernel.  By stable restriction this does not
change the conditional laws of the probes or their intrinsic
kernels.  A kernel $\mathcal K$ samples an actual response chart
jointly at all the old words $w$.  Use
\[
            k_{w,\psi}=\mathcal K[\psi(X_w)]
\]
for its conditional one-word tests. The original sampling
kernel intertwines fresh settings, including any previous
auxiliary offsets.  No new shift is imposed at an old word.
The resulting responses have
the required closed hereditary constraints and one-word law $\mu$.
When making a fixed old restriction, the intrinsic one-word
probe trajectory has its ordinary law on the sites off that
restriction. Fresh masks can always be chosen in those sites.
The response kernel tests projected to the common trajectory
need only be unmarked off the old list. Their projections
to the common trajectory may contain information unavailable
from a single probe. In particular we do not need a conditional
response kernel projected on a smaller list to agree with
the one on a larger list.  We use a nonnegative response statistic
$Y_0$, of all moments under $\mu$, such that for the target probe
$f_w$
\begin{equation}\label{eq:compact:detector}
           P_D |g_w|^2\le P_D |f_w|^2\le P_D k_{w,Y_0},
                            \qquad g_w=R f_w .
\end{equation}
We recall the sources of these properties.
\begin{itemize}
\item For an ordinary probe use the common chart sampling
of \cref{core:model}. In particular if
$f_w=\sum_i a_i \mathcal K_i[Y(X_w)]$ for a fixed finite
list of conditional chart kernels, write
$c=\sum_i |a_i|$. For $c>0$ first choose one kernel
with probability $|a_i|/c$, the same kernel for all
old words, and take $Y_0=c^2|Y|^2$. Conditional Jensen
gives \eqref{eq:compact:detector}. Fixed finite frequency
cuts of a probe are included in the combination by taking
the corresponding common translates of the kernels.
Only the individual response laws have to be extreme.
\item In the harmonic construction denote the genuine shift group
here by $G=A\oplus S$ with $A\ne0$, where the $A$ action on the
harmonic characters is artificial.  Let $M_w$ be the total mass of
the nonnegative measure giving the fixed positive-power harmonic
probe.  Denote by $\mathcal K_0$ the underlying Markov operator,
the power of the comparison followed by the original posterior
projection, applied to the original squared probe.  Thus
$M_w\le\mathcal K_0[|f^{\,0}_w|^2]$, where $f^{\,0}_w$ is the
original ordinary probe.  The posterior construction gives
\[
              |f_w|^2\le M_w^2
                     \le\mathcal K_0[|f^{\,0}_w|^4].
\]
The first bound is the triangle inequality on the absolutely
summable harmonic coefficients.  Use the joint kernel of the
harmonic construction with the same common sampling of
the individual kernels as above, taking $Y_0=c^4|Y|^4$
for the underlying fixed combination.  The projection to
the underlying system is the stable pullback there.  On the active blocks the $S$ shifts on this kernel
are implemented by the common physical lifts and the
artificial $A$ shifts leave the underlying test unchanged.
On the unrestricted old sites use only the old chart settings,
leaving the Haar character unchanged. This gives the
one-word probes of the mixed construction. No character
reading of an ineligible row is required. The mask shifts remain the
genuine harmonic shifts on the disjoint active color. In
particular there is the extra bound
\begin{equation}\label{eq:compact:envelope}
             U_t P_D |g_w|^2 \ \le\ U_{t_S} P_D k_{w,Y_0}
                     \qquad(t=(t_A,t_S)\in G^m).
\end{equation}
Indeed before projection the physical response kernel ignores
the Haar character. Its conditional projection to $\mathcal L$
is still invariant under the artificial $A$ action, since this
projection commutes with all the shifts. The same holds after
projecting to $D$. Thus \eqref{eq:compact:detector} gives the
bound with a common right side independent of $t_A$. A fixed
common lift for each $S$ value suffices.
\end{itemize}
The first inequality in \eqref{eq:compact:detector} follows from
$R$ being conditional expectation above $D$.  In each case a
single kernel is used on the entire chart.  Sampling it after the
common shifts therefore preserves the constraints, including those
on prescribed dummy letters.  The unrestricted shifts take place
on the fresh mask sites, not on the internal letters of the old
chart.

Here is the conditional consequence of lower alignment that we
will use.  On a fixed prototype, if $Z$ is a finitely marked
lower-measurable variable in the source, the response law given
$Z$ is $\mu$.  Indeed on arbitrarily large fresh charts off the
marks, record $Z$ with its lower witnesses and with the jointly
sampled response.  For finitely many witnesses use sites off
their marks as well.  The joint one-word law is preserved by
the intertwining and the ordinary one-word law on this list.
More explicitly, for a bounded measurable $a$ and bounded
response test $\psi$, the pairing $\E[a(Z)k_{w,\psi}]$
with the projected kernel is exactly
$\E[a(Z)\psi(X_w)]$ with the original sample.  In passing to
further charts use this latter joint law and the original
sampling kernel.  By the third compatibility rule we may use
the marked list in common and reevaluate its lower witnesses
at the new settings.  The response at the one fixed old word
has its full constraints on the new chart.  In this step no
fresh restriction property of a conditional expectation of
$\psi(X_w)$ to a smaller list is required.
Apply \cref{lem:alignment} to the lower witnesses.  An aligned
version of $Z$ has its original one-word joint law with the
response, and is constant over the chart.  The conditional
response laws are consequently attainable, taking all dimensions
on a common full-probability set.  Their barycenter is $\mu$, so
extremality gives the assertion.  This works for a countable list,
using finite lists and limits, and for $Y_0$ by truncation.  In
particular no claim of extremality of the harmonic input law is
required.

We make explicit the convention for earlier equalities of
letters, if those are among the hypotheses for lower alignment.
Use the stable trajectory of the probes themselves for the
lower witnesses, adjoining the requisite raw entries. Suppose
the probes obey the earlier equalities on the indicated proper
presets with arbitrary common exteriors. The same is true off
the marks of every finitely marked measurable function on this
trajectory. Indeed on a finite switch of those letters in the
unrestricted chart approximate the function by bounded cylinder
tests. By symmetry take all the new sites of the cylinder off
the switch, moving any finite raw observations there as well.
The two forcings agree on each probe of that cylinder by the
assumed equalities, and on the raw observations by disjointness.
Pass to the limit by boundedness of the fixed forcings on $L^2$,
first truncating the function if necessary. The same argument
uses finite lists of the harmonic probe evaluations and the
permitted active translates when on the harmonic trajectory.
The old assignments here do not translate the extra character.
In particular a projection of an accompanying response test
to the trajectory, when unmarked, has these same equalities
even if the test itself was not required to have them.
For the intrinsic lower witnesses this reasoning is used
after transport as in \cref{cor:mixed-type}. All contact
prescriptions to the fixed marks concern common exteriors.

\begin{lemma}\label{compact:proper}
For any proper subgroup $H<E$ put $T=H^\perp\le G$.  On the
unmarked prototype and on each intrinsic old word,
\[
                    Z_H^0=P_{D\cap I_T}|g_w|^2
                      \ \le\ C_0:=\int Y_0\,d\mu
                    \qquad\text{almost surely}.
\]
For an extra section $t$ uniform on $G^m$, independent of the
frame, put
\[
  Z_w=\sum_j |c_{wj}|^2\1_{\{T_j=t\}},\qquad
  Z_{w,H}=\frac{|H|^m}{q}\sum_j |c_{wj}|^2
                       \1_{\{T_j|_H=t|_H\}} .
\]
Then in the placement limits $\E(Z_{w,H}-C_0)_+\to0$ as
$m\to\infty$.  All fixed positive moments of $Z_w$ and $Z_{w,H}$
are bounded uniformly.
\end{lemma}

\begin{proof}
Work on one word and suppress $w$.  We claim $Z_H^0$ has smaller
width in the sense of \cref{compact:width}.  It is an all-moment
variable of $\mathcal L$, unmarked on the mask sites.  At a fixed
placement its Fourier cuts vanish off $H^m$ by the $T$ invariance.
For $v\in H^m$,
\begin{equation}\label{eq:compact:proper-cut}
     Z_H^0[v]
           =q\,P_{D\cap I_T}\big(g[v]\bar g[0]\big)+o_{L^2}(1)
\end{equation}
in mean square over the placements at fixed $m$.  Indeed expand
the Fourier sums on the right.  The terms with equal shifts give
the left side exactly by commutation.  The finitely many remaining
terms tend to zero by \eqref{eq:compact:decay3} and the additional
projection.  For $v_i=v_j$ both $g[v]$ and $g[0]$ are in the
uncompensated swap field $B(M_i,M_j)$ by
\eqref{eq:compact:star-input}.  Its projection commutes with
$P_D$ and all the genuine shifts, hence with $P_{I_T}$.  The main
term in \eqref{eq:compact:proper-cut} lies in the same field.
Summing over $v\in H^m$ proves \eqref{eq:compact:small-range} with
$h=|H|$.  The estimates hold with the deterministic schedule of
\cref{compact:decay}. The masks use only blocks off the fixed
marks.
The proper subgroup hypothesis now gives the claim.

Project \eqref{eq:compact:detector} further to $D\cap I_T$, and
then to the field generated by $Z_H^0$ itself.  The right side
becomes $C_0$ by the conditional consequence of lower alignment.
This gives the first assertion.

In the limiting frame $Z_w=U_tP_D|g_w|^2$.  Averaging over
translations of $t$ by $T^m$ at fixed $L$ gives $Z_{w,H}$.
For the original placements the corresponding masked averages
of $P_D|g_w|^2$ converge in mean square to $Z_H^0$, in the
successive limits.  Use the one-row estimate in the proof of
\eqref{eq:compact:JM} for the subgroup $T$ on one copy, subtracting
the full invariant projection.  This remains true after a common
shift, with $Z_H^0$ shifted as well.  Passing the conditional
expectations and their norms through the fixed-$m$ limit proves
the desired bound.  All the moment assertions follow by conditional
Jensen, the single-shift law and \eqref{eq:compact:detector}.
\end{proof}

\section{Concentration on the star}

For every block $P$ of the mask color and every nonempty
subset $A$ of its internal rows let
$\mathcal P_{P,A}=\mathcal P_{P,\varnothing,A}$ in
\cref{compact:block-gates}. Thus it uses a flip of the whole
subset with other rows of this block set to zero and all
other blocks free. On the trajectory put
\[
       J_*=D\cap\bigcap_{P,A}\mathcal P_{P,A}.
\]
This field is contained in every $J=J_M$ of the frame. For
each mask flip use the path adding its rows one block at a
time. The corresponding single-block comparison can be
specialized to all common prescriptions needed at the other
blocks. Use the simultaneous intersection rule and take
increasing backgrounds. It is important here to allow every
subset of a block, including subsets of several rows.

An unmarked square-integrable member of $J_*$ is lower
measurable. Indeed take a block of exactly $r$ sites.
The flip of its one row has no other same-block rows
prescribed. Transfer its low membership to every single
ordinary row on $O$ by \cref{comparison:block}, retaining
any fixed exterior marks off the masks. The ordinary pin
hypotheses on $\mathcal L$ and \cref{lem:infinite-pins}
now give lower membership. One may first use bounded members.

\begin{lemma}\label{compact:concentrate}
For an unmarked $u\in L^2(\mathcal L)$ the successive placement
limits satisfy
\[
              \E_M\|P_{J_M}u-P_{J_*}u\|_2^2\longrightarrow0 .
\]
Also, writing $I_{G,M}$ for averaging over the placed $G^m$ on
one copy,
\[
        \E_M\|P_{J_M}P_{I_{G,M}}u-P_{J_*}P_{I_G}u\|_2^2
                                              \longrightarrow0 .
\]
All these assertions are relative to the fixed exterior marks.
\end{lemma}

\begin{proof}
Take an unmarked $u\in L^2(\mathcal L)$. For a fixed
block $P$ in the patch let $A$ be any one part of its
scheduled partition. Fix the categories of all other parts.
Let $Q_j$ be the projection to $J_M$ for assignment $j$ of
$A$, including $j=0$ for omission. Call a category available
if it is zero or is used by no other part of $P$. There are
at most $\binom{|P|}r$ unavailable categories. For two
distinct available categories $j,k$ we have
\begin{equation}\label{eq:compact:two-choice}
            Q_jQ_k(1-P_{\mathcal P_{P,A}})u=0 .
\end{equation}
Choose a nonzero category among $j,k$. The two sets assigned
to this category are $M'$ and $M'\cup A$ for $M'$ outside
$P$. Both stars require the corresponding changes from
zero. By the path rule the range of $Q_jQ_k$ is in
$B(M',M'\cup A)$, also when $M'$ is empty. Its projection
agrees on $u$ with $P_{\mathcal P_{P,A}}$ by
\cref{compact:block-gates}. Commutation proves
\eqref{eq:compact:two-choice}.

Thus $Q_j(1-P_{\mathcal P_{P,A}})u$ for available $j$
are pairwise orthogonal. Their squared norms sum to at most
$\|u\|_2^2$ by pairing their sum with
$(1-P_{\mathcal P_{P,A}})u$. The unavailable categories
give the trivial bound, so
\[
         \E_M\|P_{J_M}(1-P_{\mathcal P_{P,A}})u\|_2^2
              \le\frac{1+\binom{|P|}r}{m+1}\|u\|_2^2 .
\]
For a finite list $\mathcal F$ of such scheduled pairs,
use $J_M\subset D$ and the union bound on the commuting
projections to get
\[
 \E_M\|P_{J_M}u\|_2^2\le
       \left\|P_D\prod_{(P,A)\in\mathcal F}
                    P_{\mathcal P_{P,A}} u\right\|_2^2
       +\sum_{(P,A)\in\mathcal F}
                    \frac{1+\binom{|P|}r}{m+1}\|u\|_2^2 .
\]
First take the successive placement limits and then exhaust
all scheduled pairs. In the joint spectral law of the bits
$\mathcal P_{P,A}$ on $u$, agreement with all scheduled
requirements implies agreement with every pair almost
surely. In fact for each fixed size and each subset in the
standard list, the bits form an exchangeable sequence over
all blocks of that size. If any bit is closed, a closed
bit occurs also in the infinite subsequence where that
subset is scheduled, almost surely by exchangeability.
This gives the implication by countability, also after
the intersection with $D$. Thus the bound in the limit
is $\|P_{J_*}u\|_2^2$. Inclusion in every star proves the
first assertion. The second follows by applying the first
to the unmarked $P_{I_G}u$ and the one-row estimate of
\eqref{eq:compact:JM} to the one-copy masked average.
\end{proof}

\section{Selecting conditional moments}

Suppose from now on that the projected target probe is nonzero.
This is guaranteed by $M_B(f\otimes\bar f)\ne0$.  Indeed the
corresponding projection $H_f$ on the enlarged square is nonzero
by \eqref{eq:compact:bypass} and the restriction to the free
subchart.  Then \eqref{eq:compact:support} gives $Rf\ne0$.

Choose a decreasing sequence of positive thresholds
$\epsilon_l\downarrow0$.  At a single word put
\[
              N_{w,l}(t)=\#\{j:T_j=t,\ |c_{wj}|^2\ge\epsilon_l\}.
\]
At $t=0$ this is the number of eigenvalues at least $\epsilon_l$
of the positive conditional kernel $H_{ww}$.  By
\cref{compact:trace} it is intrinsic, that is, computed on the
original one-word trajectory before placing any masks.  It has all
moments by $N_{w,l}\le Z_w/\epsilon_l$.  This identification holds
also on adjoining the additional probes of any finite old chart,
by the stable restriction observation and invariance of nonzero
conditional spectra on the restriction.  For a fixed $t$ the count
is the common $U_t$ translate of this intrinsic test.  To implement
this on the recorded spaces one may take thresholds outside the
countable set of positive eigenvalue atoms of the initial kernel.
Then continuous spectral approximation away from zero, as in
\cref{compact:frames}, gives the identities on the limiting
coordinates.  In particular no measurements of the moving
diagonalization are needed in the selection below.

For a single intrinsic test $u$ define its prediction
\[
                            p(u)=P_{J_*}P_{I_G}u .
\]
For each word include as tests all powers of $Z_w$ at $t=0$,
all powers of the counts at $t=0$, and the one-word response kernel
tests for a countable dense family of continuous functions on the
compact response space.  Also include the response moments, tail
tests and approximations to $Y_0$ by bounded continuous functions
in $L^1(\mu)$.  For the latter include the absolute errors in the
list, and use the kernel on these errors.  In the harmonic
case the envelope's first moment is already included. Indeed
$P_{J_M}P_{I_{G,M}}P_D k_{w,Y_0}$ equals
$P_{J_M}P_{I_{G,M}} k_{w,Y_0}$ by commutation and $J_M\subset D$.
We may include the masses of the small coefficients
\[
                 \sum_{j:T_j=0,\ |c_{wj}|^2<\epsilon_l}
                                            |c_{wj}|^2
\]
and their powers.  They too are intrinsic by subtraction from
$Z_w(0)$, and have all moments.  The corresponding predictions
decrease to zero almost surely by conditional monotone convergence.
All one-word tests other than the kernel tests are computed on the
intrinsic stable trajectory.  Their predictions commute with
restriction to it.  Kernel tests can be projected onto the common
trajectory first.  Their predictions equal the original means,
since $J_*\cap I_G$ is lower for the unmarked predictions and
the conditional consequence of lower alignment applies.  More
explicitly the prediction itself is a lower test, and pairing the
kernel with bounded functions of that prediction identifies it
with the constant mean.

The joint list of predictions has a common one-word law on all
old charts with their fixed exteriors.  We spell out the intrinsic
interpretation.  The operations giving one such prediction are
conditional projections on stable fields, strong limits of
averages on the spare colors, spectral operations on the
conditional kernels, and ordinary measurable operations and
limits.  They agree with these operations at a single prescribed
old setting by stable restriction.  A fixed finite ambiguity of
which sites are available for placements is harmless.  For an
unmarked function approximated by finite tests with further marks,
copies of those tests on any infinite spare color have the same
approximation error by exchangeability.  Thus one may use those
copies to obtain the same function.  On such functions increasing
zero pin backgrounds can equally be taken free.  The same argument
applies on adjoining finitely many fixed marks, for the remaining
placements.  This proves the stated compatibility on any finite
old list.  We keep the same intrinsic probes throughout this
operation, using the restricted color only for approximating them
or for subsequent comparisons.

Choose a support point of the joint one-word law of the predictions
where all scalar moments are finite, the stated small-coefficient
tails tend to zero, and at some threshold the predicted count is
positive.  Such points have positive probability as a set, since
$\E |Rf|^2>0$ and the zero-address coefficient law has this second
moment by \cref{compact:trace}.  We use a point in a full-measure
set where also all the countably many relations of conditional
moments used below hold.  For any fixed old chart dimension and
finite accuracy list, there is an actual restricted chart of this
dimension on which, with strictly positive probability, all the
predictions at all words have the prescribed accuracy.  Indeed
apply \cref{lem:alignment} to their lower witnesses, including
the predictions as recorded functions of these witnesses.  Impose
as closed hereditary constraints the closures of the actual joint
supports of the predictions on all such restrictions of larger
charts.  The aligned chart law reaches a neighborhood of the
constant support point with positive probability.  By the definition
of the closure there is an actual restriction with positive
probability in the desired open neighborhood.  In using finitely
marked witnesses, keep their marks off the active sites.  Finite
sublists suffice at this step by approximation at the common
one-word law and then a union bound on a fixed finite chart.
This use of support does not impose conditional independence as a
hereditary property.

Fix that actual restriction before increasing the masks.  Use
\cref{compact:concentrate} for the indicated tests on it.
In the fixed-$m$ limit each conditional mean given $J$ at a new
uniform independent section $t$ is the retained projection
$P_{J_M}P_{I_{G,M}}u$, by the conditional identities of
\cref{compact:frame}.  In particular the law at a single section
alone need not be the limiting law after conditioning on $J$.
The displayed projection can be made as close to the selected
prediction as desired in probability on this restriction, first
taking the placement limit and then $m$ large.  The predictions
themselves are in $J_M$, so their joint positive-probability event
can be retained in this operation.  Equivalently use smaller open
neighborhoods in the preceding selection and the mean-square
errors.  The probability need only be positive for the fixed
chart and accuracy list.  The errors of \cref{compact:no-heavy}
and the conditional expectations of $(Z_{w,H}-C_0)_+$ for proper
$H$ tend to zero in probability by \cref{compact:proper}.  These
conditions can therefore be imposed at the same time on every
word.  Choose an actual value of the $J$ data with all the
indicated properties, in the full-measure set where the
conditional chart law satisfies its closed constraints.  On any
fixed finite list the null exceptional sets of any additional
almost sure identities of the candidates can also be excluded.
Nothing is fixed in $t,L$ at this stage.

We collect the resulting statement.  In it the indices, weights,
groups and offsets are deterministic, and probabilities are now
on the Haar readings, the section and the remaining conditional
randomness of the chart.  Write
$(N)_k=N(N-1)\cdots(N-k+1)$.
\begin{proposition}\label{compact:selected}
On each fixed old dimension there are models as $m\to\infty$
with a common finite or countable set of candidates, weights
$w_j(w)=|c_{wj}|^2$, and the addresses of \cref{compact:frame}.
The readings are independent Haar, and $t$ is uniform on $G^m$
independent of the readings.  The following properties hold.
\begin{enumerate}[label=(\roman*)]
\item The conditional response chart satisfies its hereditary
constraints, each one-word law tends to $\mu$, and the tails of
$Y_0$ are uniformly integrable in the limit.  The bounded continuous
approximations to $Y_0$ have the prescribed limiting $L^1$ errors.
With $Z_w=\sum_{j:T_j=t} w_j(w)$ one has
\begin{equation}\label{eq:compact:detect}
                     \E[Y_0(X_w)\mid L,t]\ \ge\ Z_w .
\end{equation}
In the harmonic case the additional bound
\eqref{eq:compact:envelope} holds with bounded mean on the right
and with the same envelope when $t_A$ alone varies.
\item For every fixed $k,l$, the factorial moments of $N_{w,l}(t)$
tend to constants $\gamma_{l,k}$ independent of the word and the
dimension.  All these constants are finite and
$\gamma_{l,1}>0$ for at least one $l$.  The moments of $Z_w$ are
bounded, with the same limiting constants at each word.  The
expected successful weight with $w_j(w)<\epsilon_l$ tends to zero
in the successive limits $m\to\infty$, $l\to\infty$.
\item With $V_j=\{(a,\rho_j^*a):a\in E\}\le E\oplus\widehat K$,
\[
      \sup_{z\ne0} q^{-1}\sum_{j:z\in V_j} w_j(w)=o(1),\qquad
                 \E(Z_{w,H}-C_0)_+=o(1)\qquad (H<E).
\]
The bounds hold simultaneously on every fixed finite list of
words.  For sums of their weights replace $C_0$ by the same
multiple of $C_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply the preceding selection with tolerances decreasing to zero
and finite lists exhausting the indicated tests.  One may take
subsequences of the mask counts $m$.  The conditional inequality
\eqref{eq:compact:detect} follows from \eqref{eq:compact:detector}
by conditioning from $D$ to the smaller data, since $Z_w$ is a
function of these data.  The same proof gives the harmonic envelope
with the indicated coupling by retaining its shifted coordinates
for all $t_S$.  If the whole response is sampled, include its
conditional kernel on the old chart in the countable records for
\cref{compact:frame}, using bounded continuous tests.  It still
samples the required response chart by closedness.  Truncation
and the retained tail bounds transport the moment assertions and
inequalities.  The remaining claims follow directly from the
chosen profile and the two vanishing estimates.
\end{proof}

% --- compact4 ---
\chapter{Counts on graphs of homomorphisms}
\label{compact:count-chapter}

\section{Removal of large proper prescriptions}

We work with the selected models of \cref{compact:selected} on
a fixed finite chart, suppressing dependence on $m$.  Throughout
this chapter $q=|E|^m$.  Set
\[
 V=E\oplus\widehat K,\qquad B_j(a)=(a,\rho_j^*a),\qquad
 V_j=B_j(E),\qquad d_j(a)=(a((b_j)_i))_{i=1}^m .
\]
The homomorphisms $B_j$ are injective with pairwise distinct
images, even with the original pin group $B$ proper.  The event
$T_j=t$ is the event
\[
                \alpha B_j=d_j ,
        \qquad \alpha:V\longrightarrow\T^m,\qquad
        \alpha(a,z)_i=a(t_i)z(L_i).
\]
On every finite subgroup the law of $\alpha$ is the uniform
homomorphism law.  This follows either by duality or because a
nontrivial element has nontrivial evaluation on the compact
reading group, giving zero mean for its character.  Thus any
consistent prescription on a finite subgroup $S$ has probability
$|S|^{-m}$.  We call $j$ successful if the displayed equality
holds.  The pairs
\[
                   p_j=(B_j,d_j)\in
                     \operatorname{Hom}(E,V\oplus\T^m)
\]
are distinct points of an abelian group of exponent dividing the
exponent of $E$.  Every finite sublist generates a finite group.

Fix one positive threshold $\epsilon$ in the list of
\cref{compact:selected} and put $w_j=\sum_w w_j(w)$, summing
over the finite chart.  We can use any sublist of the candidates
with $w_j\ge\epsilon$.  In particular the union of the lists
$w_j(w)\ge\epsilon$ is allowed.  Such lists have size $O(q)$,
by the first moment assertion.  All constants for sums over
the chart can depend on its size.  For a single word the
first moment and each higher moment have bounds independent of
that size in the limit.

\begin{lemma}\label{compact:delete}
One can delete $o(q)$ candidates from the threshold list so
that the retained list satisfies
\begin{align}
       \sup_{z\ne0}q^{-1}\#\{j:z\in V_j\}&=o(1),
                                     \label{eq:compact:light}\\
       \sup_{S,d}\frac{|S|^m}{q}
          \#\{j:0\ne S<V_j,\ d_j B_j^{-1}|_S=d\}&=o(1).
                                     \label{eq:compact:proper-light}
\end{align}
The supremum in the second line runs over finite nonzero
subgroups and homomorphisms to $\T^m$.  The deletions leave all
fixed factorial moments of the success counts unchanged up to
$o(1)$.
\end{lemma}

\begin{proof}
The first bound already holds by \cref{compact:selected}.
For a prescribed $(S,d)$ in the second line let $A_{S,d}$ be its
list of candidates and set
\[
       W_{S,d}=\frac{|S|^m}{q}\sum_{j\in A_{S,d}}w_j,\qquad
       Y=\sum_{S,d} W_{S,d}\1_{\alpha|_S=d}.
\]
Each $j$ occurs in at most a fixed number $C_E$ of lists.  Moreover
\[
                     Y \le\sum_{H<E}\sum_w Z_{w,H}.
\]
Indeed pull $S$ back by $B_j$ to the proper subgroup $H$ of $E$.
The prescription is exactly the address equation restricted to
$H$, with weight $|H|^m/q$, and each $j,H$ can occur only once.
Consequently $\E(Y-C')_+\to0$ for some fixed $C'$ and every
fixed moment of $Y$ is bounded.

For any fixed $\delta>0$,
\begin{equation}\label{eq:compact:remove}
              \sum_{W_{S,d}\ge\delta} W_{S,d}|S|^{-m}=o(1).
\end{equation}
Otherwise take a subsequence with this sum at least $a>0$.
Fix $k$ and choose in order $k$ of these prescriptions with
subgroups in direct sum.  At each step the total mean weight
excluded by requiring a trivial intersection with the preceding
sum is at most
\[
           C_E |E|^k\sup_{z\ne0} q^{-1}
                                  \sum_{j:z\in V_j}w_j=o(1).
\]
The events on the chosen subgroups are independent.  Thus the
expectation of the sum of products of the successful weights on
these ordered choices is at least $(a/2)^k$ for large $m$.
The sum is bounded by $Y^k\1_{Y\ge k\delta}$.  Choose $k$ with
$k\delta>C'$ and use uniform integrability and the bound on
$(Y-C')_+$ to obtain a contradiction.

Take $\delta\downarrow0$ sufficiently slowly for
\eqref{eq:compact:remove} to persist.  Delete every candidate on
any of those large lists.  Its weight is at least $\epsilon$,
so the number deleted divided by $q$ is at most the sum in
\eqref{eq:compact:remove} divided by $\epsilon$.  Every remaining
quantity in \eqref{eq:compact:proper-light} is at most
$\delta/\epsilon$.  The expected number of successful deletions
is $o(1)$ and the original counts have uniformly bounded moments
of every order by the bounds on $\sum_w Z_w/\epsilon$.
This proves the last claim too.
\end{proof}

\section{Minimal dependencies and additive energy}

For a finite set $\mathcal P$ of points in an abelian group write
\[
             \mathsf E(\mathcal P)=
               \#\{(p_1,p_2,p_3,p_4)\in\mathcal P^4:
                                      p_1-p_2+p_3=p_4\}.
\]
The following calculation also works for the disjoint copies
of the graph problem used below.  It needs only distinct subgroups
$V_j$, maps $B_j$ isomorphic onto their images with common domain
$E$, prescriptions $d_j$, a uniform homomorphism on every finite
subgroup of the ambient group, and the bounds in
\cref{compact:delete} with $\#\mathcal P=O(q)$.

\begin{lemma}\label{compact:energy}
Let $N$ count successful points of a retained list $\mathcal P$.
For every fixed $k$,
\[
                      \E(N)_k=(\#\mathcal P/q)^k+D_k+o(1),
                             \qquad D_k\ge0 .
\]
If for some $k$ the excess $D_k$ stays bounded away from zero,
then $\mathsf E(\mathcal P)\gg q^3$.  The lower bound depends
only on the excess, $k,E$ and an upper bound on $\#\mathcal P/q$.
Conversely
\[
                          D_4\ge q^{-3}\mathsf E(\mathcal P)-o(1).
\]
If $\mathsf E(\mathcal P)=o(q^3)$, the same factorial moment
comparison with independent Poisson counts holds for any finite
partition of the list, with means given by the sizes divided by
$q$.  It holds with bounded mark functions in the mixed sums
over distinct successful candidates as well.
\end{lemma}

\begin{proof}
After any fixed number of successes with consistent prescriptions,
let $U$ be the sum of their domains.  The conditional probability
of another $j$ is zero in case of disagreement on $V_j\cap U$.
Otherwise it equals $|V_j\cap U|^m/q$.  The total of these
probabilities for $0\ne V_j\cap U<V_j$ is $o(1)$ by
\eqref{eq:compact:proper-light}.  Indeed $U$ has bounded order,
and on each possible intersection the required prescription is
already fixed.  Candidates contained in $U$ contribute $O(1)$
since their domains are distinct.  The remaining candidates have
unchanged probability $1/q$.  This proves a uniform continuation
bound at every fixed order.  It also proves that tuples with a
proper nonzero intersection at any step in \emph{any} ordering
contribute $o(1)$, by summing first in that ordering and using
the continuation bound before and after the step.

For the tuples with domains in direct sum the joint probability
is $q^{-k}$.  Their total contribution is
$(\#\mathcal P/q)^k+o(1)$ by \eqref{eq:compact:light}, since
only $o(q)$ choices at each step meet the preceding sum nontrivially.
This estimate includes the removal of repeated indices.
Use $D_k$ for the remaining nonnegative contribution.  If it is
bounded below, a positive contribution remains from tuples
containing a minimal nondirect subtuple of length $l\ge3$.
Here we can ignore all the negligible proper intersections just
discussed, use the finitely many possible index subsets and apply
the uniform continuation bound to the complementary positions.
Every $l-1$ of the subtuple domains form a direct sum, and the
last lies in the sum of the others.  Its projection to each of
these summands is injective by minimality and hence bijective by
the common order.  The graph relation, including consistency of
the prescriptions, is therefore
\begin{equation}\label{eq:compact:dependence}
                         p_l=\sum_{i<l} p_i A_i ,
                       \qquad A_i\in\operatorname{Aut}(E)
\end{equation}
with composition on the right.  The probability for such a
consistent tuple is $q^{1-l}$.  Hence for one fixed choice of
the automorphisms there are $\gg q^{l-1}$ such relations.

Fix $l-3$ of the inputs so as to leave $\gg q^2$ pairs from
$\mathcal P$ whose transformed sum lies in a translate of
$\mathcal P$.  Cauchy--Schwarz gives a lower bound $\gg q^3$
for the squared counting $\ell^2$ norm of the convolution of the
two transformed indicators.  This norm squared is the inner
product of their difference counts, bounded above by
$\mathsf E(\mathcal P)$ by Cauchy--Schwarz and the automorphisms.
This proves the direct assertion, with the indicated uniformity.

Conversely, for all but $o(q^3)$ ordered triples the three
domains have direct sum.  If $p_1-p_2+p_3=p_4$ for such a triple,
then $p_4$ is a different point from each of the first three,
by injectivity into the direct sum.  Success of the first three
forces success of $p_4$, and these four domains do not have
direct sum.  Their contribution gives the claimed lower bound
on $D_4$.  Finally, all the negligible estimates persist on
restricting to parts or including bounded weights.  On the direct
tuples the corresponding products of the marginal means are
unchanged up to $o(1)$, proving the last assertion.
\end{proof}

For completeness the moment assertion in the small-energy case
gives convergence to a Poisson random measure whenever the finite
mean measures of the marks converge on a compact metric space.
Indeed for any finite partition with null boundaries in the limiting
measure the vector of counts is tight and has the specified mixed
factorial moments in every subsequential limit, by the higher
moment bounds.  These determine the law.  The nonnegative factorial
series for $\E\prod_i(1+z_i)^{N_i}$, $z_i\ge0$, sums to
$\exp(\sum_i\lambda_i z_i)$, where $\lambda_i$ are the limiting
means.  This proves the independent Poisson law, and finite
partitions from a countable continuity base identify the random
measure.  Marks can be recorded before the readings are made.
If extra randomization of marks is used, this argument applies
conditionally on those marks, or by integrating independent mark
kernels whenever the resulting means converge.  Below we will
use the same calculation with a sequence of finite-intensity
restrictions.

\section{A common alternative on all words}

Write $\lambda_l=\gamma_{l,1}$.  If for some $l,k$,
$\gamma_{l,k}\ne\lambda_l^k$, \cref{compact:energy} implies a
strictly positive excess.  For this threshold and each fixed
chart, after the deletions of \cref{compact:delete}, the list
$\mathcal P_w$ of retained points with $w_j(w)\ge\epsilon_l$
satisfies
\begin{equation}\label{eq:compact:large-energy}
           \#\mathcal P_w\le C_1 q,\qquad
           \mathsf E(\mathcal P_w)\ge c_1 q^3
\end{equation}
at \emph{every} word for all sufficiently large $m$.
The constants $C_1,c_1>0$ are independent of the dimension of
the old chart.  In fact the limiting excess and the limiting
single-word first moment are the same at every word.  The
estimates tending to zero can be made as small as necessary
simultaneously for that finite chart.  This is the large-energy
alternative.

In the other alternative, for every $l$ all the limiting factorial
moments are $\lambda_l^k$.  Thus
$\mathsf E(\mathcal P_w)=o(q^3)$ on each such list by the converse
in \cref{compact:energy}.  This holds also after taking the
union at finitely many words and thresholds, applying the
deletions once at the smallest threshold.  To see this, the
fourth root of the energy is the additive norm of the indicator,
with the counting normalization, given by the Fourier $\ell^4$
norm on a finite group containing all the points.  Partition the
union among its constituent sets, use monotonicity of energy on
subsets and apply the triangle inequality.  Consequently the
joint success process on every such union has the Poisson
conclusion for marks, using the full candidate data.  The
deletions cost $o(1)$ in expected number of successes at any
fixed threshold and can be omitted in the limiting law.  This
is the Poisson alternative.  Neither alternative conditions on a
part of $L$ or $t$.

\section{The harmonic envelope}

In the harmonic case the Poisson alternative is impossible.
Take one word and a threshold with $\lambda_l>0$.
At the same $L,t_S$ use $b$ independent uniform sections
$t_A^{(1)},\ldots,t_A^{(b)}$ for the artificial coordinates, with
$b$ arbitrary and fixed.  To check the joint law of the counts
write $E=Q\oplus C$ dual to $A\oplus S$ and use
\[
       \widetilde V=Q^b\oplus C\oplus\widehat K .
\]
In copy $i$ replace $(x,y,\rho_j^*(x,y))$ by the vector with
$x$ in slot $i$ of $Q^b$, zero in the other such slots and the
same last two coordinates.  These are the graphs realizing the
joint success events by independent uniform readings on
$\widetilde V$.  The domains are distinct also between copies
because $Q\ne0$.  The bounds \eqref{eq:compact:light} and
\eqref{eq:compact:proper-light} persist with a factor at most
$b$, by pulling back each possible prescription in each copy.
The energy of each embedded set is unchanged and the union still
has energy $o(q^3)$ by the triangle inequality just used.
Thus the $b$ counts tend jointly to independent Poisson variables
with identical positive mean.

On the other hand each count multiplied by $\epsilon_l$ is at
most its corresponding $Z_w$, hence at most the \emph{same}
envelope in \eqref{eq:compact:envelope}.  This inequality holds
simultaneously for all artificial sections on the frame, and the
expectation of the envelope is bounded independently of $b$.
The expected maximum of $b$ independent Poisson variables of
the indicated mean tends to infinity.  Indeed for every fixed
integer $k$ the probability that the maximum is at least $k$
tends to one.  Apply this first at fixed $k,b$ to the limiting
law to contradict the uniform mean bound.  This proves the
assertion.

% --- compact5 ---
\chapter[Large energy]{Excluding large energy by matrix counts}
\label{compact:affine}

\section{Affine subspaces of retained points}

Suppose \eqref{eq:compact:large-energy} holds on arbitrarily
large charts, with the indicated fixed constants and threshold
$\epsilon=\epsilon_l$.  For each $w$, apply
\cref{affine:plus-inverse} with $N=q$ to the indicator of
$\mathcal P_w$.  The group can be taken to be the finite subgroup
generated by the list and has bounded exponent.  The first and
fourth norms have the required bounds and the fourth power of the
additive norm is $\mathsf E(\mathcal P_w)/q^3$.  We obtain a coset
$\mathcal D_w=p_w+S_w$ such that
\begin{equation}\label{eq:compact:plane}
                c_2 q\le |\mathcal P_w\cap\mathcal D_w|,
                     \qquad |\mathcal D_w|\le C_2 q
\end{equation}
for uniform positive constants.  Intersect the coset with the
affine constraint that the first component of $B_j$ be the identity
on $E$.  This preserves \eqref{eq:compact:plane}.  Thus writing a
point as $(B,d)$, every point of this coset has
$B(x)=(x,Rx)$, and the first component in its direction $S_w$
is zero.

For every proper nonzero subgroup $I_0<E$ the restriction image
of $S_w$ satisfies
\begin{equation}\label{eq:compact:surplus}
                   |\operatorname{res}_{I_0} S_w|\,/\,|I_0|^m\longrightarrow\infty ,
\end{equation}
where $|\operatorname{res}_{I_0} S_w|$ denotes the cardinality of
$\{P|_{I_0}:P\in S_w\}$.  Indeed a fixed restriction of a point
specifies the proper domain $B(I_0)$ and the prescription on it.
The number of retained points with that restriction is
$o(q/|I_0|^m)$ by \eqref{eq:compact:proper-light}.  This proves
\eqref{eq:compact:surplus}.  Also, for each $x\ne0$,
\begin{equation}\label{eq:compact:eval}
           \#\{B(x):(B,d)\in S_w\}\longrightarrow\infty .
\end{equation}
Each fixed value on the coset gives a common nonzero element
of the graph domains of the retained points, so this follows
from \eqref{eq:compact:light}.

It follows that $E$ is elementary abelian.  In fact, for a prime
$p$ dividing its order, if $pE\ne0$ then $pE$ and $E[p]$ are
both proper nonzero subgroups.  The size of the restriction
image on $pE$ is $|pS_w|$, and the kernel of restriction on
$E[p]$ contains $pS_w$.  The two image sizes have product at most
$|S_w|$, contradicting \eqref{eq:compact:surplus} since
$|pE||E[p]|=|E|$.  Write $E=\F_p^h$.  All the maps take values
in the $p$-torsion, so we may use vector spaces over $\F_p$
and identify $d$ with a map to $\F_p^m$ by a fixed choice of
primitive root.  The reading $\alpha$ is a uniform linear map
on the finite span of all required first coordinates.
Here $q=p^{mh}$.  In particular $\dim S_w=mh+O(1)$.

\section{The field of scalars}

The next choices will be made on arbitrarily large charts,
retaining bounded losses uniformly in the dimension of the chart.
For ordered slots $w,v$ and $T\in\operatorname{End}_{\F_p}(E)$
put
\[
            \delta(w,v,T)
              =\dim(S_v T)-\dim(S_v T\cap S_w),
\]
where the action on the right is precomposition.  Keep these
integers compactified by infinity, and also the bounded integers
$\dim S_w-mh$.  By \cref{lem:parameter} and a diagonal choice,
take canonical limits of these data on all fixed charts.
Take models in which the errors of
\cref{compact:selected,compact:delete} tend to zero uniformly
over the words on each successive chart.  The mask count in
each model can be taken as large as needed compared with the
chart dimension.  Apply parameter Ramsey on increasing charts
with finite quantizations of the integers, increasing the
cutoffs on them.  Restricting these models preserves their
response constraints and the estimates for their word lists.
For each fixed chart this gives a sequence on which every
indicated defect either stabilizes or tends to infinity.
In particular the limiting unary defects $\delta(w,w,T)$
are the same at every word.  This use of the one-word
canonical data will give a single bound for a dimension loss.

On a fixed such list, denote bounded defect by
$S_v T\subseteq^* S_w$.  A nonzero such $T$ is invertible.
Indeed for $0<l=\operatorname{rank} T<h$, the dimension of
$S_v T$ exceeds $ml$ by a quantity tending to infinity, by
\eqref{eq:compact:surplus} on $\operatorname{im}T$.  But the
subspace of $S_w$ vanishing on $\ker T$ has dimension smaller
than $ml$ by a quantity tending to infinity, using the same
estimate on $\ker T$.  This is impossible.  For an invertible
$T$ the bounded defect holds also in the reverse direction
using $T^{-1}$, since the dimensions differ by a bounded amount.

The endomorphisms with $S_w T\subseteq^*S_w$ form a common
finite division ring $\mathbb D$.  Indeed a bounded defect can
be written as inclusion after adding a bounded-dimensional space
to the right side.  This convention is closed under addition and
composition of the maps, and inverse closure was just proved.
By Wedderburn's little theorem $\mathbb D$ is a field.
The short class equation proof is included in the proof of
\cref{diffuse:field}.
In actual sufficiently far approximations to the fixed chart
replace each $S_w$ by
\[
                         S_w^0=\bigcap_{a\in\mathbb D^\times} S_w a
\]
and choose among the subcosets the one maximizing the density
of the retained points.  The codimension is bounded uniformly
over all fixed charts, by summing the finite unary defects.
In passing to actual charts we first ensure those defects have
their limiting values at every word of the fixed chart.
All the finite versus infinite defect comparisons are unchanged
by this replacement, as are
\eqref{eq:compact:surplus} and \eqref{eq:compact:eval}.  From
now on use $S_w,\mathcal D_w$ for the refined spaces.  The
inequalities \eqref{eq:compact:plane} hold with adjusted constants
still independent of the chart, and $S_w$ is a vector space
over $\mathbb D$.

Two slots are in the same class if $S_v T\subseteq^*S_w$ for
some nonzero $T$.  This is an equivalence relation by the
composition rule.  In each class identify the domains with
one reference copy of $E$, using such invertible maps and
precomposing the points of the cosets.  This does not affect any
success count.  In these coordinates all the directions in one
class have bounded defect relative to one another under the
identity.  Conjugation by the identifications carries their
endomorphism fields onto that of the reference.  Thus the
directions are linear over the same field in these coordinates,
and all the maps of bounded defect between slots in that class
are exactly the $\mathbb D$ scalars.  Between classes there are
no such nonzero maps.  We only need these identifications on
each fixed finite chart.  They need not have been chosen
consistently before the parameter limits.

\section{A uniform detection by count events}

Write $K_w$ for the number of successes in the entire refined
coset, and $K'_w$ for that number in the retained subset
$\mathcal P_w\cap\mathcal D_w$.  Use the unaltered domain
coordinates before the last identifications.  At each fixed
reading $L$, each point $(B,d)$ of the coset succeeds for
exactly one section $t$, namely $d-LR$ in additive notation.
This is an affine function of the point on the coset, so
all its nonempty fibers have the same cardinality.  With
$\rho_w=|\mathcal P_w\cap\mathcal D_w|/|\mathcal D_w|$
we get, for each bounded test $a$,
\begin{equation}\label{eq:compact:Palm}
              \E[K'_w a(K_w)\mid L]
                         =\rho_w\,\E[K_w a(K_w)\mid L].
\end{equation}
Here one sums over $t$ first.  The value of $a(K_w)$ is
constant on all the nonempty fibers for fixed $L$.
In particular $\rho_w$ is bounded below by some $\rho_0>0$
uniformly in the dimension of the old chart.

For every fixed positive integer $k$, the probabilities of
$K_w\ge k$ have a uniform positive lower bound $\delta_k$ for
all words in sufficiently accurate approximations.  Indeed count
the ordered successful $k$-tuples in the retained subset whose
domains are in direct sum.  Their expected number is at least
$c_2^k-o(1)$ by \eqref{eq:compact:light} and
\eqref{eq:compact:plane}, using the adjusted constants.
Their second moment is bounded by the $2k$-th moment of the
single-word threshold count, uniformly by
\cref{compact:selected}.  Cauchy--Schwarz proves the claim.

By \eqref{eq:compact:detect}, $Z_w\ge\epsilon K'_w$ and
\eqref{eq:compact:Palm},
\[
       \E[Y_0(X_w)\1_{\{K_w\ge k\}}]\ge
                      \epsilon\rho_0 k\,\Prob(K_w\ge k).
\]
Choose $k$ with $\epsilon\rho_0 k>C_0+2$.
Use the bounded continuous approximations in
\cref{compact:selected} with error smaller than
$\delta_k/4$, subtracting their mean under $\mu$.  We obtain
a fixed centered bounded continuous response test with correlation
bounded below by a positive constant at every word against the
indicator of $K_w\ge k$.  This uniformity uses the common bound
on the codimension of $S_w^0$.  The conditional distribution of
$t$ given $L$ was left unchanged up to the application of
\eqref{eq:compact:Palm}.

\section{Joint comparison with rectangular kernels}

It remains to realize the limiting joint law of these counts.
In the domain identifications above put
\[
                     W=\operatorname{Hom}_{\F_p}(E,\F_p^m).
\]
This is a $\mathbb D$-space by precomposition, of cardinality
$q$.  In each class take the $\mathbb D$-span $U$ of all its
refined cosets and, independently in the different classes,
a uniform $\mathbb D$-linear map $F:U\to W$.
Count the points $P\in\mathcal D_w$ with $F(P)=0$.
We claim that on each fixed chart, the mixed moments of
$K_w$ and of these comparison counts differ by $o(1)$.

Expand a mixed moment as a sum over tuples of points
$P_i=(B_i,d_i)\in\mathcal D_{w_i}$, with the specified repetitions
of slots.  Use a copy $E_i$ of $E$ for each occurrence and
sum the maps as maps on $\bigoplus_i E_i$, writing
$\mathbf B,\mathbf d,\mathbf P$ for the resulting maps.
Put $J_0=\ker\mathbf B$.  The original probability is zero
unless $\mathbf d|_{J_0}=0$, and otherwise is
\begin{equation}\label{eq:compact:original-prob}
                 p^{-m(\dim\bigoplus_i E_i-\dim J_0)} .
\end{equation}
All dimensions in the next argument are over $\F_p$ unless
indicated.

There are only finitely many possible $J_0$.  At a fixed one
give an upper bound for the number of tuples by imposing just
$\mathbf P|_{J_0}=0$.  In any chosen order let $I_i$ be the
projection to $E_i$ of $J_0\cap\bigoplus_{a\le i} E_a$.
The rank of restriction to $J_0$ from the sum of the direction
spaces is at least
\[
                  \sum_i \dim\{P|_{I_i}:P\in S_{w_i}\}.
\]
Indeed evaluate on lifts of bases of the successive $I_i$.
The resulting block matrix is triangular with the indicated
diagonal blocks.  If any $I_i$ is proper nonzero this rank is at
least $m\dim J_0+\omega(1)$ by \eqref{eq:compact:surplus} and
$\dim S_{w_i}=mh+O(1)$.  Here $\omega(1)$ denotes a quantity
tending to infinity.  The number of tuples times
\eqref{eq:compact:original-prob} therefore tends to zero.
We can omit subspaces with such an increment in any order.

In the remaining case let $I$ be the set of full increments for
one order, $I'$ its complement.  Projection from $J_0$ onto
$\bigoplus_{i\in I}E_i$ is an isomorphism by the triangular
description.  Write $J_0$ as its graph with entries
$T_{ji}:E_i\to E_j$ for $i\in I,j\in I'$.  Then
$\mathbf P|_{J_0}=0$ requires
\begin{equation}\label{eq:compact:pivots}
                        P_i=-\sum_{j\in I'} P_j T_{ji}
                                      \qquad(i\in I).
\end{equation}
There are $O(q^{|I'|})$ choices for the free points, canceling
the probability $q^{-|I'|}$ in
\eqref{eq:compact:original-prob}.  If some nonzero $T_{ji}$
fails the bounded defect condition, requiring the corresponding
$P_i$ to belong to its prescribed coset saves a factor tending
to zero.  Indeed fix the other free points.  The fraction of
the choices at $j$ giving membership in that coset is at most
$p^{-\delta(w_i,w_j,T_{ji})}$ in the current identifications.
Thus only within-class scalar coefficients remain.

For these coefficients imposing $\ker\mathbf B=J_0$ instead of
just the relations in \eqref{eq:compact:pivots} costs $o(1)$
in the contribution.  An extra relation would give a nontrivial
relation among the free $B_j$ on some fixed list of vectors of
the $E_j$.  Fix all but one with nonzero argument.  By
\eqref{eq:compact:eval} its evaluation has a range of size
tending to infinity and is uniform on this range for uniform
choices in the coset.  There are only finitely many possible
extra relations.  This upper bound ignores any restrictions from
the determined points, so it is valid with them as well.

For the proposed independent uniform maps, group the same tuples
by their $\mathbb D$-linear relation spaces within each class.
A relation space written in coordinate echelon form gives
precisely the coefficient matrices of the surviving
\eqref{eq:compact:pivots}, with the same weight $q^{-|I'|}$
per tuple.  To see the correspondence, a relation
$\sum_i P_i a_i=0$ with scalar coefficients means the entire
copy $\{(a_i x)_i:x\in E\}$ lies in the relation space of the
sum map.  A basis in coordinate echelon form gives a graph of
the stated kind with full copies on its pivot coordinates.
Conversely the scalar graph entries give those relations,
uniquely as a subspace.  Such graphs have only zero or full
increments in every order, as is also seen by changing echelon
order over $\mathbb D$.  On the free coordinates any additional
scalar relation is negligible by the preceding evaluation
argument.  These facts prove the claimed mixed moment comparison,
and give bounded mixed moments at each fixed order.

Both the actual and proposed counts take values in
$\{0\}\cup\{|\mathbb D|^a:a\ge0\}$.  In the original law the map
$P=(B,d)\mapsto\alpha B-d$ is $\mathbb D$-linear on the ambient
point space, since the scalar action is precomposition.  In the
comparison law the count is at most the size of the kernel of
the restriction of $F$ to $S_w$, a uniform rectangular map with
\[
                 |\dim_{\mathbb D} S_w-\dim_{\mathbb D} W|=O(1).
\]
This bound is uniform over all charts.  By
\cref{frame:count-tail,frame:rectangular-moments} the mixed
moment comparison identifies every subsequential joint law of
the principal counts with a limit of the proposed laws.

On every fixed chart pass jointly to a limit with the old
responses, keeping the detected bounded correlation.  The
one-word response law is $\mu$ and the constraints are closed.
The count law has just been identified as a limit of the
independent rectangular blocks of \cref{frame:rect-block}.
No change in the conditional law of the old chart given the
principal counts is required in this substitution.
\Cref{frame:incidence} contradicts the detected correlation on
arbitrarily large such charts.  This excludes the large-energy
alternative in both the ordinary and harmonic cases.

% --- compact6 ---
\chapter[The intensity of the coefficients]{Common labels for the coefficient measure}
\label{compact:particles}

We now address the ordinary case in the Poisson alternative.
We will attach a single array of labels to each nonzero coefficient
vector of an entire chart, simultaneously for its different old
words.  This will be a construction on the \emph{mean} measure
of \cref{compact:trace}, before the selection of the conditioning
data.  In particular it does not assume any stationarity for the
addresses after that selection.

\section{The intensity on old charts}

Write $\Lambda_V$ for the coefficient measure of
\cref{compact:trace} on the words of a finite old chart $V$.
Here $V$ denotes a set of unrestricted sites. The list
includes any pre-existing auxiliary letters and can include
the pin switches specified below. There is no new shift
action on $V$.  The input of \cref{compact:frame} is the list of the
corresponding ordinary probes.  It is useful to represent the
matrix $zz^*$ by a column $F$ with $FF^*=zz^*$, with a common
independent uniform unit scalar.  One can take the first nonzero
entry positive before this randomization.  The restriction of
the randomized vector to any sublist on which it is nonzero
has the corresponding randomized law.  We always discard the
joint zero of the retained observations.  The intensity can be
infinite near this zero.

The following consistency statements concern these measures prior
to any grouping of sites.
\begin{enumerate}[label=(\roman*)]
\item Deleting sites and prescribing any \emph{common} exterior
on the omitted entries gives the intrinsic smaller-chart measure.
This includes contacts of deleted sites with retained ones, common
auxiliary entries and all the other prescribed common letters.
\item All fixed finite linear identities on the probe tables hold
on the coefficient tables almost everywhere.  In particular the
joint primary and pin spans hold on every complete $\beta$ patch
with every allowed exterior.
\item The individual second moment is a fixed positive constant
$\gamma$ on every setting.  Every individual moment of order
$2k$, $k\ge1$, is bounded by the corresponding ordinary moment.
For any two probes from the common list,
\begin{equation}\label{eq:compact:fourth}
             \int |F_w|^2 |F_{w'}|^2\,d\Lambda_V
                 =\|P(f_w\otimes\overline{f_{w'}})\|_2^2 .
\end{equation}
\end{enumerate}
For (i), retain the joint trajectory of the restricted list,
with the common exterior and the required free sites for fresh
operations.  Its law is the ordinary one by singleton restriction.
The stable factor argument of \cref{compact:operators} identifies
the one-copy projections on it and hence the conditional product
laws on it.  Applying the argument on that square identifies the
kernels themselves there.  All their conditional traces of words
of length at least two are unchanged.  Thus \cref{compact:trace}
gives (i).  In particular we are using a property of a joint list
of probes in the ordinary chart system.  It would not follow from
constancy of individual response laws.  Statements (ii) and (iii)
follow from the same corollary and
\eqref{eq:compact:frame-kernel}, using the squared
Hilbert--Schmidt norm in \eqref{eq:compact:fourth}.

We will occasionally use a countable collection of sites.  At a
background assignment keep every deviation on a finite list of
sites, always including all the required finite overrides of
coordinates in that list.  The measures on the growing lists give
a consistent measure on this countable family of deviations away
from their joint zero.  Indeed restrict first to the event that one
of finitely many earlier amplitudes has absolute value at least
$1/l$.  This has finite measure by (iii), and the resulting laws
are projectively consistent by (i).  Exhaust by such events, using
their increasing unions.  The same construction works with random
backgrounds by first integrating these finite measures against
the background laws, or by conditioning on the backgrounds.
Finite-dimensional projections involve only finitely many
background coordinates.  If the internal settings on a fixed
finite patch are all included as overrides, the resulting table,
indexed by the absolute settings there, is independent of which
of them is called the actual setting.  More precisely its measure
for fixed common exterior is unchanged by the designation.  This
holds also in the presence of the countable deviations, by the
same finite-measure construction.  It permits integration over one
group of actual inputs at a time in the arguments below.

A complete $\beta$ patch means that the internal proper entries
of the tested hierarchy have the prescribed $\beta$ ancestors
and every internal $d$-entry is in the tested pair. The
other auxiliary letters and the common exterior entries can be
arbitrary as in the primary comparison. In particular a deviation
at which an internal $d$-letter is outside the pair is not
used for a test on that patch.  Fix a generating set of $E$ among the
actual individual charges of the permanent cut. It need not
be a cyclic basis. For each generator $a$ use the binary
entries of one permanent pin of that charge at the old
$s$-sets, denoted $\sigma_a$. These are common auxiliary
inputs which can also be included among the overrides.
The prescribed lower contacts of the switches are at the
$\beta$ ancestors. Thus every original raw setting of these
contacts has positive probability under uniform choice of
the auxiliary bits. Other permanent inputs can remain common
or be included separately in the list of old settings.

For a complete $\beta$ patch $S$ of $n$ sites write
$\mathcal P_S(k)$ for the span on the tested primary binary
cube of the monomials from the fixed grade-$s$ dictionary with
the indicated $G$-valued array $k$ on $\binom Ss$.
Throughout this ordinary application the presentation uses
$G$ itself, so $\pi$ in \eqref{eq:compact:joint-dictionary}
is the identity. All other
allowed coefficients are free within the dictionary bounds.
The cube may vary just a specified subset of its internal
$d$-entries, with the other internal $d$-letters held at
fixed values of the tested pair.  We use the
notation
\[
          k(a)_D=a(k_D)\qquad (D\in\tbinom Ss,\ a\in E)
\]
in additive phase coordinates $\Q/\Z$ in this and the next
chapter.  Write $\mathrm e(u)=\exp(2\pi\mathrm i u)$.
For an array $\delta$ on the $s$-sets let $\mathcal L_S(\delta)$
be the span on binary inputs $\tau$ of
\begin{equation}\label{eq:compact:pin-mon}
                 \mathrm e\Big(\sum_D(\delta_D+\eta_D)\tau_D\Big),
\end{equation}
where $\eta$ ranges over a fixed bounded proper-rank dictionary
in $s$ slots, with zero nuisance for $s=1$.  In this argument
the proper-rank formulas use all distinct tuples of slots,
with the stated bound on products on proper partitions.  They
are available by the symmetric dictionary convention.  The
array can be restricted to any subset with the same bound.
All denominators can be taken to divide one fixed integer $P$
after enlargement.  The log cardinality of a nuisance list is
$O(n^{s-1})$, by counting its proper factors.

Add disjoint rows in a separate color of the shift blocks
of \cref{compact:blocks}, one row on $r$ sites of each
block used. We call them private rows. For a row $i$ use
a genuine translation $u_i\in G$ at that row relative
to its current offset, and write $\tau_i$ for its binary
contacts with the $s$-sets of $S$. On the patch enlarged
by the private rows use the $\beta$ lower contacts and
the binary upper entries. Leave all other contacts common.
All unused shift offsets are at their current values.
Use any finite number of these additional blocks, enlarging
the record of marks to the full blocks.  The one-copy joint support implies the following
precise inclusion for almost every coefficient table.  On the
Fourier cut $x_i\in E$ of every private $u_i$, it lies in
\begin{equation}\label{eq:compact:sparse-span}
       \sum_{k}
          \mathcal P_S(k)\ \otimes\
          \bigotimes_{a}\mathcal L_S(k(a))\ \otimes\
          \bigotimes_i\mathcal L_S(k(x_i)),
\end{equation}
where the middle product ranges over the permanent generators
and the last over the private rows. This is the ordinary
joint support of \eqref{eq:compact:joint-dictionary} on
the eligible patch with these additional blocks. One makes
the available frequency cuts first and then restricts the
prescribed primary bits. One may sum over all the other
frequencies. On $S$ itself the derivative labels need
not be read by any action.
In each monomial the link with an $s$-set has leading coefficient
the entire derivative of its complementary row applied to $k$.
Every other term splits that $s$-set into proper blocks, by the
link formula of \cref{lem:width}.  Thus the nuisance bound
on a \emph{single} switch is independent of the number of private
rows.  This also explains why no inequality between $r$ and $s$
is needed.  The identities are linear and hence pass by (ii).
Within a finite collection of old settings only the patch $S$
and the indicated new rows need to be complete.  One applies
this argument separately at each required common exterior.

\section{Sparsity under additional shifts}

Let $F_w(u,\tau)$ denote a single entry with the extra input
lists present.  Norms below on these entries integrate the
intensity and average the indicated finite inputs.  The private
rows are outside every fixed old setting. Use the same unused
contacts on both sides. Among the added rows use the ordinary
active law, in particular independent fair upper bits, and
integrate these unused contacts as part of the norm. They
are not conditioned on a prescribed growing array. Unused
contacts to the fixed old sites can be assigned in common.

\begin{lemma}\label{compact:sparsity}
For a fixed finite old list and nonzero subgroup $T\le G$,
use the first $b$ private rows of a sequence having
infinitely many blocks of every size, off all fixed
marks. There is one such row per block.  Use uniform $u\in G^b$ and, independently,
the product of any fixed full-support law $\pi$ on the contact
cube for each $\tau_i$.  Then
\begin{equation}\label{eq:compact:sparse}
      \E_{t\in T^b}\int
                |F_w(u,\tau)|^2 |F_{w'}(u+t,\tau)|^2
                                       \longrightarrow0
                         \qquad(b\to\infty).
\end{equation}
Here the integral includes the indicated input averages.
Fixed finite linear combinations of old entries may be used for
either factor. The fixed old list can include fixed
operations on earlier private rows in disjoint blocks.
At $t=0$ the integral is exactly its value without these
new rows.  Finally, for uniform contacts the squared $L^2$
norm of the part of a single amplitude on the $u$ frequencies
trivial on $T^b$ tends to zero.
\end{lemma}

\begin{proof}
We justify the use of the shifts on private rows, which are in
a different color from the mask rows.  Use first the full ordinary
unmarked probe $f$ and the free pin base $D_{\rm fr}=D_B$
and free square $\Gamma_0=\Omega^2_{D_{\rm fr}}$.
Put $F^{(2)}=f\otimes\bar f$.
On each of the free and enlarged squares use its simultaneous
free bias operator $M_B$.  For any finite shift $a$ in the mask
color,
\begin{equation}\label{eq:compact:free-monotone}
   0\le\langle M_B F^{(2)},U_a^\Delta F^{(2)}\rangle_{\Gamma_0}
       \le \langle M_B F^{(2)},U_a^\Delta F^{(2)}\rangle_\Gamma .
\end{equation}
Indeed compute with the same finite simultaneous endpoint
placements on both systems.  The inner product at an endpoint
is the squared norm of the one-copy conditional expectation of
the product of one forced probe and the conjugate of the other
shifted probe, using their common raw indicators.  Explicitly,
a term $c\,\1_{z_0}\,f[z_1]\otimes\overline{f[z_1]}$ with
$c\ge0$ contributes
\[
              c\left\|P_{D_\bullet}
                   \big(\1_{z_0}f[z_1]\overline{U_a f}\big)
                                                    \right\|_2^2 .
\]
The indicator is common to the square and belongs to both
one-copy bases.  The free field $D_{\rm fr}$ is contained in $D$
by specialization of the backgrounds.  This gives the inequality
on each term, hence on the convex averages and their limits.

Average \eqref{eq:compact:free-monotone} over $T$ on increasing
mask windows.  The right side tends to zero by
\eqref{eq:compact:vanish}.  Since the free operator is positive
and commutes with the invariant averages, it kills the invariant
projection of $F^{(2)}$ on the free square.  It also kills its
projection to invariance on all shifted rows off the
fixed marks, by further commuting averaging.  Thus on $\Gamma_0$, for $P_0$ denoting
projection to the simultaneous free generated low field,
\begin{equation}\label{eq:compact:free-decay}
                  J_T^{\rm all} P_0 F^{(2)}=0 .
\end{equation}
Here we used bypass on the all-moment invariant projection.
The free square and $P_0 F^{(2)}$ have the
symmetries of \cref{compact:blocks}. Vanishing
\eqref{eq:compact:free-decay} holds also with invariance
along the indicated private rows. Indeed in the diagonal
$T$ spectral law, zero character on such a sequence
forces zero at any further fixed shifted row. If the row
is in a block of size $n$, take the infinite subsequence
of the private rows in other blocks of that size.
Their spectral readings together with that at the chosen
row are exchangeable by permutations of the blocks and
of sites within each block. The probability of an
exceptional nonzero value only at the inserted row is
zero by symmetry. Apply this to the countably many fixed
rows. This argument uses no symmetry interchanging
different sizes of blocks.

The last assertion of \cref{compact:decay} for the off-diagonal
kernel now applies on $\Gamma_0$ along the disjoint rows.  Its
proof only needs the average of the positive diagonal kernel to
tend to zero, which we just proved.  For each fixed list of
private shifts, the kernel on these old probes has the same norm
as on the free square by the disjoint-color restriction of
\cref{compact:operators}.  The ordinary iid contacts and genuine
shifts in this calculation give precisely the uniform-contact
self test in \eqref{eq:compact:sparse} by \eqref{eq:compact:fourth}.
To see the identification directly, record the private raw bits
and sum over their uniform values, using the common raw indicators
and equivariance of conditional expectation.  The simultaneous shift by $u$ on both probes is
measure preserving. It preserves these norms, so one may
average $u$ as well. This uses translations relative to
the offsets on the blocks and leaves all unused offsets
unchanged.  A fixed exceptional
old setting is allowed here by using its one-word trajectory off
its marks.  Equivalently in the self test delete all common
exterior sites first, keeping the free private rows.  The norms
have bounds independent of the names of those rows.

This proves the assertion even for fixed contact inputs
in the self test. More explicitly, at $w=w'$ erase the
unrestricted sites of $w$, retaining all the private
blocks. All the $\tau_i$ entries meet the erased sites
and are common, so the joint law on the two retained
settings off their joint zero is unchanged by varying
these entries, by the restriction argument for (i).
This use of (i) may include earlier operations on
private blocks. A common shift on such earlier rows
can be canceled, and prescribed contacts to the erased
sites are still common exterior. For a fixed earlier
forcing supported entirely among the retained blocks,
one may instead bound the averaged self test by that for
the unforced system times the reciprocal of its fixed
raw probability, using the indicator in the squared norm.
Such a cost is independent of the number of new rows.
Internal private contacts that were not varied retain their
active law, common to the two settings. Thus inserting a product law $\pi$
on the erased contacts has the same effect as using uniform
values. For two old
settings use Cauchy--Schwarz on the invariant projection of
their two squared moduli.  For a fixed linear combination bound
its squared modulus by a fixed multiple of the sum of squared
moduli.  At zero shift the whole fixed list has the new entries
in common. Cancel the common translations on the new
rows. A common prescription of their contacts to $S$
can be erased on the whole old list, including any
earlier rows. Indeed the joint trajectory needed for its
coefficient measure has no marks in the new blocks.
Replicate the new blocks on disjoint lists fixing the
other data. The normalized indicators of the common
prescription average to one in $L^2$, since each entry
meets a new block, and the pairings with bounded tests
of this trajectory are unchanged. Restriction to this
trajectory therefore gives the original law. Apply (i)
or its stable restriction proof to get the asserted
equality, including for linear combinations. These
arguments use the product of the intensity with the
additional shift inputs.  They require no invariance of
an individually selected coefficient vector.

For the last assertion the squared norm is the average of
$\langle F_w,U_t F_w\rangle$ on the input shifts.  The part
where $|F_w|\le\eta$ costs at most
$\|F_w\1_{|F_w|\le\eta}\|_2\|F_w\|_2$ by Cauchy--Schwarz.  The
marginal intensity away from zero is fixed, so this can be made
arbitrarily small uniformly in the number of rows.  On
$|F_w|>\eta$ the measure is at most $\gamma/\eta^2$, and another
Cauchy--Schwarz bound followed by \eqref{eq:compact:sparse}
makes the remaining average tend to zero.  This reasoning
also applies to an infinite intensity.
\end{proof}

\section{Choosing the contact law}

For a phase array on a finite set let its weight count the positions
where its phase is nonzero.  In particular the weight of a
difference is Hamming distance.  The following elementary fact
will be used with contacts that are common to two observations.
Its exact vanishing is convenient because no bounds on coefficients
in a linear span will be needed.

\begin{lemma}\label{compact:orthogonal-law}
Fix $P\ge2$, $s$ and $0<\zeta,\xi<1$ with $(P+1)\xi<\zeta$.
Suppose a list of arrays on $\binom Ss$, $|S|=n$, of order
dividing $P$ has cardinality at most
$\exp(Cn^{s-\zeta}\log(n+1))$, and each has weight at least
$n^{s-\xi}$.  For all sufficiently large $n$ there is a
full-support probability law $\pi$ on the binary cube such that
every monomial with an array from the list has mean zero under
$\pi$.
\end{lemma}

\begin{proof}
Randomly permute the positions and divide them into successive
disjoint groups of $P$, leaving fewer than $P$ positions.
Give each group an independent uniform nontrivial $P$-th root
of unity $z$.  For fixed choices, sample independent groups
of bits.  On a group with root $z$, take the number of ones
uniform modulo the order of $z$, sampling a uniform string
conditional on the residue.  This has full support and makes
the mean of $z$ to the power of the number of ones zero.  Use
fair bits on leftover positions.

For a fixed listed monomial, some nontrivial root occurs on at
least $n^{s-\xi}/P$ positions.  During the first
$\lfloor n^{s-\xi}/(2P^2)\rfloor$ groups, the conditional
probability that the next group consists entirely of those
positions and is assigned that root is at least $c_P n^{-P\xi}$,
since at least half of those positions remain before sampling
that group.  Such a group alone makes the mean zero.  The failure
probability is at most $\exp(-c'_P n^{s-(P+1)\xi})$.  The union
bound proves existence of a choice working for all listed
monomials.
\end{proof}

For clarity we specify the bounds used in the next steps.
Choose constants
\[
    0<\zeta_2<\zeta_1<\zeta_0<1,\qquad
    (P+1)\zeta_0<1,\quad
    (P+1)\zeta_{i+1}<\zeta_i .
\]
For a fixed nuisance bound and a constant $C$, a permitted error
at level $i$ is an array agreeing with a nuisance of that bound
except at at most $C n^{s-\zeta_i}$ positions.  The dictionary
of these errors has log cardinality
$O(n^{s-\zeta_i}\log(n+1))$.  Bounded integer combinations
of a fixed number of such arrays are still of that form with
increased bounds.  We will increase the bounds only finitely
often depending on the initial dictionary and groups.  Say that
two candidate arrays $k,k'$ agree to level $i$ if
$k(a)-k'(a)$ is a permitted error on every fixed generator.
Then it is a permitted error, with bounds depending only on
the preceding ones and $E$, on every $a\in E$.  All statements
with these errors can include the finitely many small $n$ by
enlarging $C$.

\section{Localizing the possible labels}

\begin{lemma}\label{compact:local-tag}
At a fixed complete patch $S$, on almost every coefficient table
there is a single array $k_S$ such that the following assertions
hold simultaneously over every finite list of old settings making
$S$ complete, including all the permanent switch inputs there.
\begin{enumerate}[label=(\roman*)]
\item Every curve in the permanent inputs $\sigma|_S$ lies in
the tensor product, over the generators $a$, of the spaces
\eqref{eq:compact:pin-mon} with $\delta=k_S(a)$, allowing
level $1$ errors for $\eta$.
\item Every primary test vector on $S$ lies in the sum of
$\mathcal P_S(k')$ over $k'$ agreeing with $k_S$ to level $1$.
\end{enumerate}
The bounds are fixed independently of the old settings, the
number of them and $n$.  The same conclusion holds for the
countable family of finite deviations.  The choice of $k_S$
may be made using the entire table of overrides, independently
of which internal inputs are designated as actual.
\end{lemma}

\begin{proof}
First take a finite list, retaining all entries of each curve
and test vector.  Add many private rows with their inputs.
For any prescribed fixed number of groups of rows, the original
table is approximated in squared integral by the sum of the
private Fourier cuts for which the labels on \emph{each} group
generate $E$.  Indeed take disjoint groups each of length tending
to infinity and uniform contact and shift inputs. Use
separate sequences with every block size repeated
infinitely often for these groups.  Failure on
a group implies triviality there on some nonzero cyclic shift
subgroup.  The last assertion of \cref{compact:sparsity} and
Fourier orthogonality prove the approximation by a finite union
bound.  Any unused rows in the individual estimates have common
assignments and can be erased.  In a generating group a bounded
number of rows suffices to generate $E$, by the fixed size of
the group $E$.

On such a cut consider the contact tensor spaces
$\bigotimes_i\mathcal L_S(k(x_i))$ on one generating group
of rows.  For two candidates $k,k'$ these spaces have trivial
intersection unless the candidates agree to level $0$ with
sufficiently enlarged fixed bounds.  In fact on each generating
row, if every difference of the allowed phases in the two
spaces has weight at least $n^{s-\zeta_0}$, then
\cref{compact:orthogonal-law} gives a full-support law making
the two spaces orthogonal.  The log cardinality of the nuisance
differences is $O(n^{s-1})$, so the lemma applies, using a
$\zeta<1$ with $(P+1)\zeta_0<\zeta$.  This makes the whole
tensor spaces disjoint.  Otherwise, if this separation fails
on every row, the differences on the generating labels agree
with bounded nuisance differences off the stated exceptional
sets.  Taking bounded integer combinations gives level $0$
agreement on the fixed generators.

At the fixed $n$ there are only finitely many pairs of candidates.
Use one generating group for every pair not agreeing to level $0$.
On that group express evaluation at any specified contact
assignment as a sum of two linear functionals, one killing the
first tensor space and one killing the second.  This is possible
because the spaces form a direct sum, by first defining the
functionals on that sum and then extending them.  Evaluate the
other groups in the usual way.  Expand all these decompositions
in \eqref{eq:compact:sparse-span} and use Fourier inversion at
the specified shift inputs on the retained cuts.  The approximating
table is now a finite sum of tables, each of which uses only
a pairwise level $0$ agreeing list of candidates.  For each
nonempty such list take one candidate $k$ as its center.  The
same operations are used throughout each table.  Every scalar
component $g$ of a summand is a fixed linear combination of
finitely many evaluations.  In particular, on adding any
number of further common private rows, the resulting scalar
as a function on those rows belongs, on each, to the span
\begin{equation}\label{eq:compact:localized}
        \sum_{a\in E} a(u_i)
             \operatorname{span}\left\{
              \mathrm e\big((k(a)+\eta)\cdot\tau_i\big):
                         \eta\text{ a level $0$ error}\right\},
\end{equation}
with a tensor product over the new rows.  Here $a(u_i)$ denotes
the multiplicative character, and the phase inside $\mathrm e$
is additive.  To check this, make the new Fourier cuts before
applying the fixed linear operations on the earlier rows.
The same members of each excluded pair are still killed,
regardless of the new settings.  This proves
\eqref{eq:compact:localized}, with fixed enlarged nuisance bounds,
and gives the analogous permanent switch and primary span
assertions at the center.  The number and norms of the linear
functionals need not be controlled in $n$.  They are fixed before
adding the new rows.

We next show that two summands with centers far apart cannot
both be nonzero at the same coefficient vector.  Take scalar
components $g,g'$ of summands with centers $k,k'$, allowing
different old settings or different components of the old tables.
Write $\delta=k-k'$ as an array of homomorphisms in additive
coordinates.  At a further private row, the product
$g(u,\tau)\overline{g'(u+t,\tau)}$ at total frequency $v=a-a'$
has contact phases of the form
\[
                      k(v)+\delta(a')+\eta ,
\]
with fixed enlarged level $0$ errors.  Its translation factor is
$\overline{a'(t_i)}$.  Let $B_0\le E$ be generated by those $b$
for which $\delta(b)$ agrees with a difference of two such errors
except at fewer than $n^{s-\zeta_1}$ positions.  If $B_0=E$,
bounded combinations show that $k,k'$ agree to level $1$.
Otherwise let $T=B_0^\perp\ne0$.  For $b\notin B_0$, every
difference of the indicated errors added to $\delta(b)$ has
weight at least $n^{s-\zeta_1}$.  Use
\cref{compact:orthogonal-law} on this list.  It gives one
full-support law $\pi$ on the contact inputs of that row for
this pair of centers.  Its existence uses
$(P+1)\zeta_1<\zeta_0$.

Use independent copies of $\pi$ on the new rows and uniform
shift inputs. The product components from different $v$ are
orthogonal by character orthogonality.  At equal $v$ the components
from different $a'$ cosets modulo $B_0$ are orthogonal by
the choice of $\pi$.  These statements tensorize over all the
new rows.  Translation by any $t\in T^b$ acts by a scalar of
modulus one on each of the resulting orthogonal pieces of the
product expansion, with $b$ now the number of new rows.  Hence
its squared norm in these inputs equals the squared norm at
$t=0$.  This uses only the finite spans, so holds before
integrating in the other data.  After integration the latter
norm does not depend on $b$ by common exterior erasure.  The
average translated norm tends to zero by
\cref{compact:sparsity}.  This proves $g\bar g'=0$ almost
everywhere unless the centers agree to level $1$.  Since all
components and operations at this stage are finite in number,
the conclusion is simultaneous for this expansion.

At almost every point of the approximation, all its nonzero
summands therefore have centers agreeing to level $1$ with
any one of those centers.  The pairwise level $0$ errors
within them can be absorbed by a final enlargement of the
level $1$ bounds.  The approximate table satisfies the two
assertions for a single center.  For a fixed finite list
this condition describes a finite union of closed linear
subspaces, including the zero table.  The squared distance of
the actual table to that union has integral bounded by the
squared approximation error.  The integral for the actual
table is independent of the number of localization rows, since
their evaluated settings are all common.  Let the approximation
error tend to zero.  This proves both assertions on the finite
list.  On the countable collection of deviations exhaust by
finite lists and use the finite number of possible centers.
The first qualifying center in a fixed enumeration is a
measurable choice and uses no designation of actual inputs.
\end{proof}

% --- compact7 ---
\chapter[One label on every patch]{One label array for all complete patches}
\label{compact:certify}

Here we pass from the separate approximate labels of
\cref{compact:local-tag} to a single label array on the whole
old chart.  In particular it will serve for old words that
differ on lower letters.

\begin{theorem}\label{compact:tag}
On each finite old chart $V$, the measure $\Lambda_V$ admits
a measurable randomized marking by a $G$-valued array $b$ on
$\binom Vs$.  Almost surely, on every complete $\beta$ patch
$S$ and each of its primary tests the coefficient table belongs
to $\mathcal P_S(b|_S)$, with fixed enlarged lower coefficients.
The assertion includes arbitrary common exteriors and the
allowed pre-existing auxiliary settings.  It is preserved by parameter restriction,
using transversal sums for the label.  When the resulting label
is zero, the resulting primary dictionary is strictly smaller.
\end{theorem}

The marking need not have consistent laws under grouping at this
point.  Only the stated deterministic support after grouping is
asserted.

\section{Certificates over a homogeneous background}

Write $\mathcal T_S(b)$ for the tensor product in the permanent
switch inputs of the pin spaces with twist $b(a)$, using the
nuisance bound of \cref{compact:local-tag}(i) but allowing
\emph{no} exceptional positions.  At a fixed point of the
coefficient measure consider the subspace $Z_S$ spanned by
curves in $\sigma|_S$ from any indicated family of deviations
making $S$ complete.  All such curves use a common list of
overrides.  The space is measurable by rank tests on finite
sublists, even for countably many deviations.  Call a possible
$b$ on $S$ certified if
\begin{equation}\label{eq:compact:cert}
                        Z_S\cap\mathcal T_S(b)\ne\{0\}.
\end{equation}
Write $\zeta_S$ for the finite set of certified arrays.  If the
family is enlarged, previously certified arrays remain certified.

By \cref{compact:local-tag} and \cref{compact:orthogonal-law}
any certified label agrees to level $2$ with the center for the
whole family of deviations.  Indeed the space $Z_S$ is contained
in the enlarged twisted tensor product there.  If on any generator
all allowed phase differences from its component of
$\mathcal T_S(b)$ had weight at least $n^{s-\zeta_2}$, the
contact law lemma with $(\zeta,\xi)=(\zeta_1,\zeta_2)$ would make
the two products orthogonal, contradicting
\eqref{eq:compact:cert}.  Enlarge the bounds once to cover the
finitely many small $n$.  In particular every primary vector
on this family has the conclusion of
\cref{compact:local-tag}(ii) with $b$ in place of $k_S$, at
level $2$.  Only the existence of a nonzero intersection is
needed.  The witnessing curve need not be the observation later
being tested.

We construct an exchangeable prototype on old charts.
In the rest of this chapter active sites are old sites where
we specify the complete $\beta$ background. They can all
come from the unrestricted old pool of \cref{core:model}.
This choice concerns the common backgrounds for the table
of overrides in \cref{compact:particles}. It uses no shifts
at these sites. Take countably many such active sites. Put
independent fair binary upper letters on the $d$-sets
using the tested pair, and independent uniform
auxiliary and permanent switch inputs. Take in addition an
infinite set $D_1$ of old sites. Give \emph{all} entries
of the old chart touching $D_1$ independent full-support
values, including the lower letters. In particular for
every ordinary cell of this chart meeting $D_1$,
also when it meets active sites, use full support independently
of the active background, with no lower prescription and with
the entire upper alphabet. This is the extra reservoir allowed
in \cref{core:model}. Equivalently take both infinite sets
in the unrestricted old pool, sampling these backgrounds
on the countable tables of overrides as above. Entries
internal to this enlarged old pool are the ones in this
prescription. Contacts to the disjoint blocks used for
the shifts in \cref{compact:particles} keep their original
law. Fixed external prescriptions such as
the required permanent pin presets are kept, with full support
on the entries allowed to vary.  Thus every finite assignment
on added sites and their contacts with a finite set of active
sites can be prescribed with positive probability.  Use the
countable family of finite deviations of \cref{compact:particles},
and for an active finite set $S$ define $Z_S$ using just the
deviations on $S\cup D_1$.  This includes overriding any of the
permanent inputs on $S$.  We use the background assignment to
choose the actual observation $F_*$, and normalize by
\[
                           \gamma^{-1}|F_*|^2\,d\Lambda
\]
with the background laws included.  We call this the anchored
law.  Its background marginal is unchanged, since the normalizing
second moment is constant.  The finite-valued structure
$(\zeta_S)_S$ on the active sites is exchangeable.  Indeed its
restriction to any active subset is calculated from that subset
and $D_1$ alone, by common exterior erasure.  Use finite deviations
first and then exhaust $D_1$.  Symmetry follows from the
permutation symmetry of the ordinary data and of the nuisance
dictionaries under relabeling the slots.

\begin{lemma}\label{compact:prototype}
The prototype has an exchangeable extension by labels $b$ on
the active $s$-sets such that $b|_S\in\zeta_S$ for every finite
$S$ almost surely.
\end{lemma}

\begin{proof}
On $n$ active sites use the single center $k$ of
\cref{compact:local-tag} for this whole set, independently of
which permanent inputs on it are designated as actual.  For any
fixed $l\ge s$ and any $l$-subset $I$, let $P_I$ be orthogonal
projection onto the complement of $\mathcal T_I(k|_I)$ on its
internal permanent inputs, acting as the identity on the other
permanent inputs.  Take the uniform measure on all these inputs.
For the full curve $F$ on the $n$ sites, at fixed other settings,
\begin{equation}\label{eq:compact:pack-s}
                      \E_{|I|=l}\|P_I F\|^2
                                 \le C_l n^{-\zeta_1}\|F\|^2 .
\end{equation}
In fact pack $l$-sets with disjoint families of $s$-sets.
A greedy packing has at least $c_l n^s$ members, since each
chosen set rules out $O_l(n^{l-s})$ possible $l$-sets.  The
corresponding projections commute.  Every generating monomial
in \cref{compact:local-tag}(i) is killed by all except
$O(n^{s-\zeta_1})$ of these projections, since the other members
contain no exception.  Its component on any simultaneous
eigenspace with more than this many nonzero projection bits
therefore vanishes.  This holds on the whole span, so the sum
of the squared errors on the packing satisfies the corresponding
bound.  Average over permutations of the packing to get
\eqref{eq:compact:pack-s}.  This argument uses no bound on
coefficients in an expansion of $F$.

At the actual values outside $I$, the curve in $\sigma|_I$
belongs to $Z_I$.  Integrate \eqref{eq:compact:pack-s} over
the other data, before anchoring.  If $e_I$ denotes the squared
local projection error on this curve, the expected value under
the anchored law of $e_I/|F_*|^2$, averaged over $I$, is at
most $C_l n^{-\zeta_1}$.  To see this, cancel the anchoring
weight where nonzero, obtaining at most the integral of the
squared error against the original measure divided by $\gamma$.
The latter integral uses exactly the uniform permanent inputs
in \eqref{eq:compact:pack-s}, by the override convention.  The
curve has nonzero value at the actual input almost surely under
the anchored law.  Among the finitely many labels not certified
by $Z_I$, the minimum of the corresponding error ratios is
strictly positive, or infinity if there are none.  Indeed zero
error of this nonzero curve would itself certify the label.
The law of this minimum is fixed for the given $l$, by singleton
restriction, since it uses only the local curve, $Z_I$ and the
actual settings there.  Consequently the probability of
$k|_I\notin\zeta_I$ for a uniform $I$ tends to zero.  The same
assertion for $l<s$ follows directly from the nonzero actual
value.

Restrict to a uniform finite subset and take a union bound on
all its subsets.  For each fixed size the probability of any
failure tends to zero.  Randomly order these subsets of sites
and take a diagonal limit.  All the $\zeta$ data and labels
are on finite alphabets on each support, with the prescribed
$\zeta$ marginal.  This gives the desired extension.
\end{proof}

\section[Sampling on overlapping sets]{Sampling an exchangeable extension on overlapping sets}

We record the exact conditional sampling fact needed here.

\begin{lemma}\label{compact:reservoir}
Suppose $(Z,b)$ is an exchangeable structure, with standard Borel
coordinates on finite supports, countably many coordinate types,
and $b$ supported in sizes at most $s$.  Fix an infinite countable
reservoir $R$ and a disjoint finite set $V$.  There is a way of
drawing $b$ over $Z$ on $R\cup V$ by independent auxiliary seeds,
one for each subset of $V$ of size at most $s$ including the empty
set.  Its restriction to $R\cup S$, $S\subseteq V$, uses only
the data on that set and the seeds indexed by subsets of $S$,
with the same kernels as for $S$ alone.
\end{lemma}

\begin{proof}
Write $Z_B,b_B$ for all coordinates whose support meets $V$ in
exactly $B$, including all their contacts with $R$, and put
$W_B=(Z_B,b_B)$.  For $B\ne\varnothing$ the conditional law of
$W_B$ given the $W_C$ with $C$ not containing $B$ equals its
law given the $W_C$ with $C\subsetneq B$.  To prove this, test
with a bounded function of $W_B$ and the proper fields centered
over those fields.  Approximate it in $L^1$ by a bounded
cylinder on $B$ and finitely many reservoir positions.  Against
a product of bounded cylinders from the conditioning fields,
move the active sites outside $B$ to unused reservoir sites,
fixing all reservoir positions mentioned.  Exchangeability
preserves the integral with the approximant.  Every conditioning
test now belongs to the proper fields.  Restore the centered
test and let the approximation error tend to zero.  This proves
the assertion by density.

We also need that the conditional law of $Z_B$ given the
proper $W$ fields is its conditional law given the proper $Z$
fields.  Let $h$ be a function of $Z_B$ and the proper $Z$
fields, bounded by one and centered over the proper $Z$ fields.
Test against a product of cylinder functions of the proper
$W$ fields, each bounded by one.  Approximate $h$ in $L^1$
within $\eps$ by a $Z$-only cylinder $h_0$ bounded by one.
For each position of $B$ take a disjoint list of $N$ unused
reservoir positions.  By exchangeability the tested integral
with $h_0$ is unchanged on replacing the position by a uniform
choice from its list, independently in all positions of $B$.

For each realization, apply Cauchy--Schwarz successively in this
product of lists.  Each other factor is independent of the choice
at at least one position in the sense of being constant in that
argument.  At that step it can be removed by the bound one.
Thus the absolute value of the average raised to $2^{|B|}$
is bounded by the average of the alternating-conjugate products
of $h_0$ on the corners made from two choices in each list.
Integrate and use Jensen.  Repetitions have probability at most
$|B|/N$.  Otherwise, by exchangeability, take the first choice
to be the original active positions and the second to be distinct
unused reservoir positions, fixing the finite reservoir list
of $h_0$.  Except at the first corner all factors now use only
proper $Z$ fields.  Restoring $h$ at the first corner costs at
most $\eps$ and makes the integral zero.  The original tested
integral is therefore bounded by
\[
                   \eps+(\eps+|B|/N)^{1/2^{|B|}} .
\]
This proves the second assertion upon taking limits and using
density.  The same reasoning is valid without any bound on the
sizes of supports of the $Z$ coordinates.

Now draw $b_\varnothing$ given $Z_\varnothing$.  In increasing
order of nonempty $B$, draw $b_B$ with its conditional law given
the proper $W$ fields and $Z_B$.  The first assertion gives the
product rule for the successive $W$ kernels.  The second allows
each $Z_B$ transition to use only previous $Z$ data, so these
transitions may be made first, supplying the given $Z$ law.
The remaining kernels are exactly the draws described, and
need no seed for $|B|>s$.  One can take the kernels by standard
Borel disintegration on $R\cup B$ itself.  Relabeling the finitely
many active positions uses the same kernels up to null sets.
Only countably many such identifications are needed.
\end{proof}

\section{Sampling on an arbitrary old chart}

For a finite old $V$ keep the full table of its words and add
an infinite reservoir $R$ with the complete $\beta$ lower
prescription on all entries touching $R$ in $V\cup R$.
Sample the remaining upper and auxiliary contacts there as in
the prototype.  Also add $D_1$ as before with independent
full-support entries touching it.  All these contacts are
common when varying the internal word of $V$.  Retain the
countable collection of finite deviations.  It has the original
$\Lambda_V$ marginal on the indicated table off the joint zero.

For $S\subset V\cup R$ finite, now define $Z_S$ using the
deviations on $V\cup S\cup D_1$, making $S$ complete.
This includes the original $\sigma|_S$ overrides.  Thus $Z_S$
and the resulting $\zeta_S$ do not depend on which word of $V$
is designated as actual.  Apply the kernels of
\cref{compact:reservoir} to $(\zeta,b)$ of
\cref{compact:prototype} with reservoir $R$, using the just
computed $\zeta$ data.  On exceptional arguments of any kernel
use arbitrary fixed choices.  Use one set of seeds for the whole
table.

We verify the applicability of these kernels.  Fix a word $w$
of $V$ and anchor by $|F_w|^2/\gamma$.  For any $T\subseteq V$
which is complete there, the joint $\zeta$ law on $R\cup T$
is absolutely continuous with respect to that in the prototype.
The same statement includes the observations at the given word
and at all internal overrides on $T$, with any one prescribed
internal background on $T$ understood as conditioning in the
prototype.  There is a point to check here because the current
spans allow deviations on $V$ even at sites outside $T$.

In fact for each finite $S\subset R\cup T$, the span obtained
allowing deviations on $V\cup S\cup D_1$ agrees almost surely
with that using just $S\cup D_1$ at the actual exterior.  Forget
$R\setminus S$ first in this comparison of two spans.  The
anchored law under consideration is then that on
$S\cup D_1\cup(V\setminus S)$ with the actual prescriptions,
by common exterior erasure.  Relative to the prototype on $S$,
the extra finite set $V\setminus S$ can be treated as additional
sites of $D_1$, with \emph{only finitely many} settings prescribed.
Indeed all entries involving a site of the remaining $D_1$ have
the independent full-support law.  All the other entries at issue
are on a finite set, and $S$ has the required lower background.
Such prescriptions give absolute continuity even after anchoring,
since the squared observation has the same positive normalizing
integral.

In the prototype with these additional sites, before prescription,
the two spans are nested and of the same dimension almost surely.
To see this, on the smaller infinite set exhaust finite sublists
of additional sites.  Under the anchored law the dimension from
each finite sublist has the same distribution on any other
sublist of that size by exchangeability.  The limiting dimension
therefore has the same law on any infinite sublist as on the full
list, by monotonicity and finite dimensionality.  Nestedness gives
equality, which persists under the finite prescriptions.  This
proves the claimed equality of spans.  In particular it did not
require exchanging an exceptional non-$\beta$ site with a site
whose lower contacts were all fixed to $\beta$.

Use the equality simultaneously for the countably many $S$.
Now erase $V\setminus T$ in the joint law on $R\cup T$, which
is possible since the remaining definitions use only the
deviations on $R\cup T\cup D_1$.  The resulting law is the
prototype with the finite internal prescription on $T$.
This proves the absolute continuity and its assertion with
observations.  By \cref{compact:reservoir} the sampled labels
on $R\cup T$ use only these data and their own seeds.  Therefore
the certification conclusions apply to all subsets of $R\cup T$.
Taking the finitely many possible anchors $w$ and patches $T$
proves simultaneous certification at every nonzero occurrence.
A zero primary test vector already belongs to every required
span.

It follows that on every complete patch $S$ the primary vector
is in the sum of $\mathcal P_S(k')$ for $k'$ agreeing with the
\emph{same} sampled $b|_S$ to level $2$.  This holds for every
finite chart.  We will also use the consistency just proved in
the following form.  On a complete $n$-site background, restrict
to any $l$ sites, giving the omitted upper and auxiliary entries
their independent common values as in the prototype.  The joint
measure of the table on the $l$ sites with its sampled labels is
the same as in the construction on those $l$ sites, away from
the joint zero.  Indeed the preceding comparison, keeping $R$
on both sides, gives the same $\zeta$ and observation law on
each anchor, with the same kernels on those data.  Divide by
the nonzero anchoring weight and use a partition according to
a first nonzero entry.  Likewise on an arbitrary $V$ one can
restrict to any complete patch with a prescribed common exterior,
using the corresponding internal prescription on that patch.
All these statements refer to the original mean intensity.

\section{Changing the coefficient modulus}

The errors of level $2$ describe circle-valued discrepancies.
Before substituting a discrepancy into a multilinear coefficient
one must use its actual cyclic value group.  We give the
finite-array version of this conversion.

\begin{lemma}\label{compact:divide}
Fix $h\mid P$, a slot number $s$, bounded proper product
complexity and constants $C,\xi>0$.  Let $c$ be a symmetric
$\Z/h$-valued array on distinct $s$-tuples of $n$ sites.
Suppose $(P/h)c$ modulo $P$ agrees, except on at most
$C n^{s-\xi}$ tuples, with a sum of the indicated bounded number
of products in $\Z/P$ on proper partitions of the slots.
The formulas are on all distinct tuples.  Then $c$ agrees,
except on at most $C' n^{s-\xi'}$ tuples, with a symmetric
expansion on proper partitions in $\Z/h$, with bounded
complexity.  A symmetric expansion here uses sums over the
distinct placements of symmetric factors, with identical factors
indistinguishable.  All new bounds and $\xi'>0$ depend only on
the fixed parameters.
\end{lemma}

\begin{proof}
Apply the power-saving assertion of \cref{frame:uniform-symmetric}
with slot number $s$ and arities at most $s-1$. Bounds on the
fraction of errors among distinct tuples are equivalent to the
displayed counting bounds here, with adjusted constants.
\end{proof}

\section{Exact primary support}

Apply \cref{compact:divide} to the difference $k'-b|_S$ in
each cyclic coordinate of $G$.  Each dual coordinate character is a
bounded integer combination of the generating charges on
the permanent switches. Thus its error before conversion
has the same form, with fixed enlarged constants. There is
a fixed bounded symmetric lower formula agreeing with the
$G$-valued difference except on $O(n^{s-\xi})$ sets, for some
fixed $\xi>0$.  Substitute the sum of $b|_S$ and that lower
formula for $k'$ in the grade-$s$ expansion.  By multilinearity
the correction terms split the corresponding $s$-block among
proper factors.  This substitution is exactly the coefficient
substitution of \cref{lem:width}, now in the natural cyclic
value groups.  It preserves the specified grade-$s$ label $b$
and increases the bounds on the smaller coefficients by fixed
amounts.  Each exceptional $s$-set meets at most $O(n^{d-s})$
$d$-sets as a subset.  Thus every generating primary monomial
has the required form for $b$ except for at most
$O(n^{d-\xi})$ positions.  The exceptional positions are allowed
to differ between monomials.

To remove the errors take a complete $n$-site old chart and retain
its entire upper table with the same sampled label $b$.  Use the
independent fair upper bits of the prototype. On each $l$-set
$I$ of sites, $l\ge d$ fixed, take orthogonal projection onto
the complement of the desired exact span
$\mathcal P_I(b|_I)$ on the internal bits, with the
enlarged coefficients just specified.  The other bits are left
unchanged.  For a packing with disjoint $d$-sets these projections
commute.  Each generator above is killed by all except
$O(n^{d-\xi})$ of them.  The proof of \eqref{eq:compact:pack-s},
now with a packing of at least $c_l n^d$ members, gives
\[
                \E_{|I|=l}\|P_I F\|^2\le
                              C_l n^{-\xi}\|F\|^2
\]
for the actual binary table.
Integrate over the auxiliary settings and over
the augmented mean measure.  The integrated
squared norm on the right before the error factor is $\gamma$.
By the consistency established above the integral on the left
is the corresponding local error in dimension $l$, independent
of $n$.  This use of consistency only needs the law away from the
joint zero on the tested cube because the error vanishes there.
Letting $n$ tend to infinity makes the error zero.  Every fixed
choice of internal auxiliary settings has positive
probability.  Hence the exact span holds for all such choices
and also when more bits are evaluated at fixed values in the pair.

For an arbitrary old chart restrict to a complete patch and its
prescribed common exterior.  The anchored comparison with the
prototype, including all the internal overrides, gives the same
conclusion there.  Use the finitely many patches and settings and
remove the anchoring weights as before.  By disintegration the
construction gives a measurable marking of $\Lambda_V$ itself.
For the version recorded by $zz^*$, disintegrate also over the
common unit scalar or just forget it, since the property is
unchanged by that scalar.

Finally, under a parameter restriction sum the label over each
family of $s$-transversals of the new blocks.  On a logical
complete patch all the physical proper entries inside its union
have the required ancestors.  Only the $d$-transversals vary when
an internal logical upper bit is changed.  For each partition
term, summing on a transversal factors into the sums on its
disjoint blocks by multilinearity.  In particular every occurrence
of a grade-$s$ label is replaced by the prescribed transversal sum,
and the bounds on the smaller coefficients are preserved in the
same convention.  All repeated-block entries are common in this test.
In the tested hierarchy their $d$-letters are the ancestor of
$\beta$ in the pair, so the whole physical patch is complete.  This proves the hereditary assertion.  If the new label
is zero, every term using the grade-$s$ block vanishes, leaving
the strictly smaller dictionary.  This completes the proof of
\cref{compact:tag}.

% --- compact8 ---
\chapter[Conclusion for compact kernels]{The Poisson limit and the compact exclusion}
\label{compact:conclusion}

\section{Marking before the choice of the conditioning data}

We return to the selected models in \cref{compact:selected},
in the ordinary case with the Poisson alternative of
\cref{compact:count-chapter}. The order of the choices in
this step matters. The law of the coefficients after choosing
the conditioning data need not itself be an exchangeable
intensity.

Fix the old dimension. For each accuracy list in the selection
we have an actual restriction of a finite physical chart on which
a joint event for the predictions has positive probability.
Use all the required old probes on the physical chart as the
list for \cref{compact:frame}, with the appropriate common
exterior. By \cref{compact:tag}, for $\Lambda$-almost every
nonzero coefficient vector of this list there exists a label
array giving the simultaneous support on all its complete
patches. Existence is a measurable property, as it is a finite
union of linear tests, unchanged by a common phase. By
\eqref{eq:compact:mean} at this physical chart, the expected
number of exceptions among the candidates, multiplied by $q^{-1}$,
is zero. Thus almost surely \emph{all} candidates with nonzero
column on that list admit labels. On passing to the actual
restriction of the chart one may aggregate these labels by
transversals. This uses just the deterministic support conclusion
of \cref{compact:tag}. Alternatively apply the argument immediately
on the restricted probe list, with the mean measure pushed
forward from the physical one. The mean measure restriction is
valid by \cref{compact:trace}.

The label and support conditions on the coefficient data involve
only the data retained at $J$. Exclude the corresponding null
set in choosing those data in \cref{compact:selected}. This is
done separately at each fixed chart and accuracy, after the
fixed-$m$ limit. A measurable first choice of admissible labels
for each candidate suffices. It can be made prior to all the
readings $L$ and the common section $t$. We never require a
uniform lower bound for the probability of the event used in
this selection.

Write $W$ for the word set of the fixed chart. Each nonzero point
now has its label $b_j$ on $s$-sets and its vector $v_j$ of
weights $v_j(w)=|c_{wj}|^2$. Here we use $b_j$ for this added
label only, keeping the address offset of \cref{compact:frame}
separate. For any parameter restriction on which all aggregated
labels of this point vanish, the restricted vector $v_j$ lies
in the lower linear spaces in \eqref{eq:frame:neutral-subspace}.
To specify these spaces, on each complete test require membership
of the weight table in the real part of the span of products
$u\bar v$ of monomials of the smaller dictionary given by
\cref{compact:tag}. Intersect these finitely many requirements
over all tests, including restrictions and arbitrary fixed
exteriors. They are linear subspaces. Every product still uses
a strictly smaller dictionary, since its phase is a difference
of two lower formulas with fixed bounds and neither has a term
using the removed grade-$s$ label. This also holds for $s=1$,
when the residual phases are constant on the tested bits.
If there are earlier equalities of letters on prescribed
proper settings, include all of them in the subspaces as well.
These equalities hold on the coefficient vectors themselves by
the linear identities of \cref{compact:particles}, hence also
on their squared moduli. Under restriction the equalities are
preserved by changing the corresponding physical transversals
one cell at a time. In specifying the subspaces one may impose
the requirements on all further restrictions using every
permitted offset of a pre-existing auxiliary alphabet.
Indeed the labels are common to the whole physical table,
independently of these choices. They
aggregate by transversal sums unchanged by the offsets, and
the primary tests and the earlier equalities permit all these
common settings. If the labels are zero after a restriction
then they are zero on each further one. Thus the resulting
subspaces are of the type to which lower alignment applies.
This verification does not require that the individual label
arrays be consistent random variables between different charts.

\section{Passage to a deterministic intensity}

At the fixed dimension and each selected model form the measure
\[
         \nu_m=q^{-1}\sum_{j:v_j\ne0}\delta_{(v_j,b_j)}
\]
and the random counting measure $N_m$ on exactly the successful
points. Suppress any candidates with zero vector at every word.
Each candidate succeeds with probability $1/q$ because $t$ is
uniform independently of $L$. Thus $\E N_m=\nu_m$.
The mark space is the product of
$[0,\infty)^W\setminus\{0\}$ and the finite label space.
For each word the following estimates hold in the indicated
successive limits, with bounds independent of the fixed dimension,
\begin{align*}
 \limsup_m\int (v(w)+v(w)^2)\,d\nu_m&<\infty,\\
 \lim_{l\to\infty}\limsup_m
       \int v(w)\1_{\{0<v(w)<\epsilon_l\}}\,d\nu_m&=0.
\end{align*}
Indeed the first line follows by $\int v(w)\,d\nu_m=\E Z_w$ and
$\int v(w)^2\,d\nu_m\le\E Z_w^2$, and the second is the
small-coefficient bound of \cref{compact:selected}.

Pass to a subsequence on which $\nu_m$ converges vaguely to
$\nu$. This is possible by the mass bounds on compact sets.
More explicitly, multiply the measures by $p(v)=\sum_w v(w)$
and use the compactification $[0,\infty]^W$ with the finite
labels. The finite measures have bounded mass, no limiting mass
at infinity by the second moment bounds and no limiting mass
at the joint zero by the small-coefficient bounds. Divide the
limit by $p(v)$ off zero. The resulting $\nu$ has the one-word
estimates above uniformly in the dimension. For example use lower
semicontinuity for the small-weight test with strict inequalities
on the locally compact mark space and exhaust by compactly
supported continuous minorants. The large-weight tails are bounded
by the second moments. Every label and lower subspace condition
on the finite word set is closed in the mark space, and therefore
holds $\nu$-almost everywhere.

The law of $N_m$ converges on this subsequence to that of a
Poisson random measure $N$ of intensity $\nu$. To see this take
any finite disjoint list of relatively compact continuity sets
for $\nu$. All their points lie in a union of the lists
$v_j(w)\ge\epsilon_l$ over the words $w$ at some fixed $l$.
Apply the Poisson alternative to this union with the partition
by the given sets, using the deterministic marks just chosen.
The negligible deletions of \cref{compact:delete} may be
restored since their probability of a success is $o(1)$.
The limiting means are the $\nu$-masses of the sets. The
mixed factorial moment argument of \cref{compact:energy} thus
gives independent Poisson counts. A countable relatively compact
continuity base and its finite refinements suffice to determine
the law. Tightness for the vague topology follows from the
uniform count bounds on compact sets, by using an increasing
compact exhaustion and Markov's inequality. This argument allows
atoms and multiplicities of identical marks.

Take the limit jointly with the old response chart. The limit
has all the closed response constraints and common response
marginal $\mu$. Also, jointly in the words,
\[
                   Z_w\ \longrightarrow\ \int v(w)\,dN
                              \quad\text{in distribution}.
\]
Indeed one can first multiply $v(w)$ by continuous compactly
supported cutoffs excluding both $p(v)$ near zero and $p(v)$
large. The expected error tends to zero uniformly in the
successive limits by the same two estimates for $p(v)\nu_m$
and their limiting versions. This proves the assertion,
including joint convergence with the responses. We use $Z_w$
also for the limiting integral.

\section{A detector independent of the dimension}

Take a threshold $\epsilon_l$ with $\lambda_l>0$. At this
threshold the number of successful points at any one word tends
in law to a Poisson variable of mean $\lambda_l$ by
\cref{compact:energy}. Choose an integer $k$ with
$k\epsilon_l\ge C_0+2$, where $C_0=\int Y_0\,d\mu$ is as in
\cref{compact:proper}. Before the limit $Z_w$ dominates the count
times $\epsilon_l$. Thus in the limit
\[
         \Prob(Z_w\ge C_0+2)
           \ \ge\ \Prob\{\operatorname{Poisson}(\lambda_l)\ge k\}
           \ =:\ \delta>0
\]
by the closed-set inequality. No continuity assumption at the
threshold is required on the selected intensity.

Let $h:[0,\infty)\to[0,1]$ be continuous, zero up to $C_0+1$
and one from $C_0+2$ onwards. By \eqref{eq:compact:detect},
before the limit
\[
             \E[Y_0(X_w)h(Z_w)]\ge(C_0+1)\E h(Z_w).
\]
Use a fixed bounded continuous approximation $a$ to $Y_0$
from \cref{compact:selected}, with limiting $L^1$ error less
than $\delta/4$. Passing to the limit for the bounded continuous
tests and subtracting the mean of $a$ under $\mu$ gives
\[
          \E[(a(X_w)-\textstyle\int a\,d\mu)h(Z_w)]\ge \delta/2
\]
at every word in every fixed dimension. Both tests and the
constant are independent of that dimension. All positive integer
moments of the limiting $Z_w$ are bounded uniformly in the
dimension by \cref{compact:selected} and lower semicontinuity.
In particular any further one-word limit has all moments if
these are required for lower alignment. The laws just
constructed thus contradict \cref{frame:poisson}. This excludes
the ordinary Poisson alternative.

\section{The resulting exclusion}

\begin{theorem}\label{compact:exclusion}
In the exchangeable comparison system of \cref{compact:operators}
take a nonzero $B\le E$ and an all-moment probe $f$ unmarked
on $O$ and the mask blocks off the fixed marks. Use the stable
one-word restrictions and the comparison, lower-width and
sampling hypotheses of
\cref{compact:operators,compact:frames,compact:bounds}.
In particular the probes on old charts have
\eqref{eq:compact:star-input}, the joint response sampling and
\eqref{eq:compact:detector}, with an extreme response law and
lower alignment. Suppose
\[
                 M_B J_T(f\otimes\bar f)=0
                              \qquad(0\ne T\le G)
\]
on the enlarged relative square, and use this vanishing on the
indicated list of probes. For each prime-order $c\in E$ assume
the reserve hypotheses of \cref{compact:no-heavy}, namely
approximation by probes with compensated $c$ comparisons and
\eqref{eq:compact:foreign}. In the two applications these are
obtained from \cref{compact:posterior} as follows.
\begin{enumerate}
\item For the ordinary pin cut use the absence of absolute
directional atoms, with full-group low compact exclusion on each
of the indicated $c$ pin systems. Use the joint primary support
with $\pi$ the identity, including the private rows in
additional blocks, and the ordinary restriction laws of
\cref{compact:particles}.
\item For the positive-power harmonic probes use the successful
finite reserve cuts of their cutoff approximations, with
full-group low compact exclusion and absence of directional
atoms over the stable lower fields on those cuts. The
separate supports of \cref{harmonic:support} suffice as
in \cref{compact:strict-gated}. Use
\eqref{eq:compact:envelope} with $A\ne0$.
\end{enumerate}
Then in either case $M_B(f\otimes\bar f)=0$.
\end{theorem}

\begin{proof}
Nonvanishing would give the selected models in
\cref{compact:selected}. Their limiting factorial moments give
the common alternative in \cref{compact:count-chapter}.
\Cref{compact:affine} rules out the large-energy alternative in
both cases. The harmonic envelope argument rules out the Poisson
alternative on the harmonic extension. For the ordinary cut the
coefficient marking of \cref{compact:particles,compact:certify}
and the preceding Poisson limit rule it out as well.
\end{proof}

\part{The diffuse case}
% --- diffuse1 ---
\chapter{Ordinary shifts in the diffuse case}\label{diffuse:ordinary}

We treat the case left over when neither a directional atom nor a compact
kernel has been found. We shall use finite arrays of orbit values. Our first
aim is an identity expressing a moment of these arrays as a sum over
subgroups of exactly half the logarithmic order of the ambient product.
There are two vanishing tests in its proof. One uses two ordinary shifts.
The other uses a relative square of the upper comparisons. The distinction
between them will matter when we change the arrays and condition the
identity on auxiliary data.

\section{Notation and hypotheses}\label{diffuse:inputs}

We use the following notation throughout the diffuse case. The ordinary
shift group at a row is the nontrivial finite abelian group $G$, with dual
$E$. We write characters additively, with values in $\R/\Z$, and
$e(z)=\exp(2\pi\mathrm i z)$. Let
\[
        J=\bigcup_{m\ge r,\,j\ge1}\binom{L_{m,j}}r
\]
be the available ordinary shift rows in the block system of
\cref{lem:block-realization}. The finite blocks $L_{m,j}$ have size $m$,
are pairwise disjoint and are disjoint from the active comparison
pool $O$ and the unrestricted pool $V$. We exhaust $J$ by finite
sets $J_n$ using whole blocks. A finite subgroup of
shifts with support in $J_n$ is viewed also as a subgroup on all of $J$.
The probability preserving translations are denoted $U_t$ for
$t\in G^{(J)}$. For a real test $u$ the array
\[
                  F(t)=U_t u,\qquad t\in G^{J_n},
\]
is called its trajectory. We use the same notation for a fixed finite list
of tests $u_w$ and trajectories $F_w$. Norms of functions on finite sets
always use probability measure unless stated otherwise. We use $\E$ for
expectation on the underlying probability space, including any independent
randomness introduced there, and subscripts to specify uniform averages.

Here are the inputs to the argument. We state them in some detail to
specify which parts of the comparison machinery are used.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
There is a complex test $f$ with positive second moment and
with the indicated permanent pin calibration. It has all finite
moments. Its relation to the recorded response is given in
\eqref{diffuse:conditional-output} below. For $u$ take one of
$\Re f,\Im f$ with positive second moment. The list above can consist of
any finitely many of the corresponding finite word changes, with the
ordinary system on the remaining blocks and sites. We use joint
stationarity under $U$, invariance under permuting the blocks
of any given size, and separately permutation invariance on
$O$. We can thus move the finite approximations to an unmarked
observation. Word changes on $V$ commute with the ordinary shifts. A fixed finite forcing has a
bounded density cost. All statements below on a list use the same ordinary
action and the same pins. These probes have bounded grade
at most $s=d-r$ on the remaining ordinary sites. For a finite
word list on the mixed system all comparisons draw their new
sites from $O$, also when the fixed comparison rows belong to
$J$. On an entire fresh block with all offsets there conditioned
to zero we have the identification with a corresponding active
patch of $O$ in \cref{lem:mixed,lem:temporary,cor:temporary}. In particular each individual
word trajectory has the unmarked ordinary law.
\item
For each $0\ne a\in G$, the directional $U^2$ fourth power of each
trajectory tends to zero in mean. Here the subgroup of shifts is
$\langle a\rangle^{J_n}$. The definition on arbitrary subgroups is given
below. We include the original test and the indicated word changes. The
condition for a complex test passes to its real and imaginary parts by
conjugation and the triangle inequality.
\item
The free comparisons on ordinary rows and reserve pins, and the generated
low factors, are as in
Lemmas~\ref{lem:bypass}, \ref{lem:local-range},
\ref{lem:star} and~\ref{lem:stable-powers}. In particular we have the
compensated single-copy ranges on all finite ordinary frequency cuts, and
the same comparisons can be used on either copy of a relative square with
common raw data. For each nonzero $b\in E$ of prime order, on the relative
square over $D_b$ the positive simultaneous low multiplier $M_b$ satisfies
\begin{equation}\label{diffuse:nocompact}
          M_b(f_w\otimes\overline{f_w})=0 .
\end{equation}
Here $f_w$ denotes the complex input before passing to the chosen real
component. The equation concerns the whole multiplier. No diagonal
ordinary averaging is inserted in it.
\end{enumerate}
We shall use the lowering and extremality hypotheses on the original
word laws when we transfer the resulting correlations. The proof up to
that point is a statement about the above arrays. In particular it allows
arbitrary dependence between the tests on a finite list.

\section{Pattern averages}

Let $H_i$ be a finite abelian group at each of a finite set of positions
$i\in I$, called slots. An array $V_i$ has arguments in $H_i^{J_n}$.
For $L\le\prod_i H_i$ set
\begin{equation}\label{diffuse:SL}
 S_L(V)=\E_{z\in L^{J_n}}\prod_{i\in I} V_i(z_i).
\end{equation}
Thus at each row the vector of arguments is chosen independently and
uniformly in $L$. We allow repeated tests in different slots. Individual
fixed translates can be put into the $V_i$ before applying this notation.
The subgroup $L$ may be zero.

We give a convergence fact to be used also for functions of a free
argument obtained by integrating the other arguments of an array.

\begin{lemma}\label{diffuse:linear-limit}
Suppose $V$ is a countable locally finite abelian group and $T$ is a
probability preserving action of an abelian group $A$. If $P_i:V\to A$
are homomorphisms and $h_i$ have all finite moments, then
\[
             \E_{y\in W}\prod_i T_{P_i(y)}h_i
\]
converges in every finite $L^p$ as the finite subgroups $W$ exhaust
$V$. In particular the limit is independent of the relative rates of
exhaustion in finitely many direct summands.
\end{lemma}

\begin{proof}
First prove convergence after integration, for bounded functions, by
induction on the number of distinct homomorphisms, merging equal ones.
One homomorphism is immediate by stationarity. Choose a slot $j$.
In $L^2$ take the closed linear span of the weak limits, along arbitrary
exhaustions, of
\[
       \E_{x\in W}\prod_{i\ne j} T_{P_i(x)-P_j(x)}g_i
\]
for bounded $g_i$. The part of $h_j$ orthogonal to this span contributes
zero in the limit by weak sequential compactness, using conjugates of
the other functions. The uniform bounds in the other slots reduce the
remaining assertion by $L^2$ approximation to $h_j$ equal to one such
weak limit. Fix its realizing sequence $W_k$. In testing it at any fixed
$y$ we can replace $x$ by $x+y$, an exact substitution for all sufficiently
large $k$. Thus the integrated product at $y$ is the limit of
\[
  \E_{x\in W_k}\E\prod_{i\ne j}
   \big(T_{P_i(y)}h_i\big)
   \big(T_{P_i(y)+P_i(x)-P_j(x)}g_i\big).
\]
This is a single action correlation with fewer homomorphisms in a limiting
system. Indeed sample $x$ and the original point independently and record
all translates of the pairs
$(h_i,T_{P_i(x)-P_j(x)}g_i)$ by the countable subgroup generated by the
images of the $P_i$. A weak limit on the product of the compact disks
bounding these variables is translation invariant and realizes the
displayed limits simultaneously at all $y$. Use the product of the two
entries of each pair as the new function. Induction proves the integrated
assertion. This argument applies to every exhaustion, and interlacing
gives the same limit on all of them.

For convergence in $L^2$, expand the squared difference for two finite
subgroups, using two independent variables. All three integrated terms
have the same limiting correlation on $V\oplus V$. This proves the
Cauchy property. Boundedness gives the other finite exponents, and fixed
truncations followed by H\"older prove the general case.
\end{proof}

For example, for original trajectories, any fixed subgroup pattern in
\eqref{diffuse:SL} has an $L^p$ limit by taking $V=L^{(J)}$. If the pattern
contains the common diagonal, the limit is $U$-invariant. If one forms an
array by shifting such an expression by a free common argument $t$, the
array agrees in integrated squared norm up to $o(1)$ with the trajectory
of the limiting function. This follows from stationarity. We shall also
use the lemma on finite products of independent copies of the averaging
variables, with no independence assumed among the underlying tests.

\section{Balanced subgroups}

For $C\le\prod_{i\in I}H_i$ and $S\subset I$ write $C_S$ for the elements
of $C$ supported on $S$, and $\pi_S$ for projection to $S$. Write
$C^\perp\le\prod_i\widehat H_i$ for the annihilator. An \emph{overlap}
in $C$ consists of two elements whose supports meet at exactly one slot
$i$, with identical nonzero entries at $i$. The two elements can coincide.

\begin{definition}
A subgroup $C$ is \emph{balanced} if there is no overlap in either $C$ or
$C^\perp$.
\end{definition}

\begin{lemma}\label{diffuse:balance}
At slot $i$ partition the others into $A,B$. Write
$V_i(A)=\pi_i C_{A\cup\{i\}}$. Balance is equivalent to
\begin{equation}\label{diffuse:split-increment}
                 H_i=V_i(A)\oplus V_i(B)
\end{equation}
for all such choices. If $C$ has no overlap then
$|C|^2\le\prod_i |H_i|$, with equality precisely for balanced $C$.
For balanced $C$,
\begin{equation}\label{diffuse:shorten}
         |\pi_S C|\;|C_S|=\prod_{i\in S}|H_i| .
\end{equation}
In particular if $C$ contains a balanced subgroup supported on $S$ and
balanced on those slots, that subgroup splits off as a direct factor of
$C$.
\end{lemma}

\begin{proof}
No overlap says exactly $V_i(A)\cap V_i(B)=0$. The annihilator of
$V_i(A)$ is $\pi_i(C^\perp)_{B\cup\{i\}}$, by annihilating an intersection
with a coordinate subgroup. Thus the dual condition says that the sum
is all of $H_i$. In an ordering of $I$, successively adjoining slots to a
support set multiplies the size of the supported subgroup by $|V_i(A)|$
when $A$ precedes $i$. Use also the reverse order and multiply. Equality
of the size bound implies equality at every step for every order.
For an order beginning with $S$ the product of the first $|S|$ increments
is $|C_S|$. The corresponding reverse increments have product
$|C|/|C_{I\setminus S}|=|\pi_S C|$. This proves
\eqref{diffuse:shorten}. For the last assertion, the supported subgroup
and projection are squeezed to have the same order as the given subgroup.
\end{proof}

\begin{lemma}\label{diffuse:balance-bound}
For balanced $C$ and complex arrays,
\[
                  |S_C(V)|\le\prod_i\|V_i\|_2 .
\]
\end{lemma}

\begin{proof}
For $K\le C^{J_n}$ the two opposite increment subgroups at each slot
intersect trivially, by \eqref{diffuse:split-increment} row by row.
Both are in $\pi_i K$, so $|K|^2\le\prod_i|\pi_i K|$. On distributions
of $X$ on $C^{J_n}$ maximize
\[
       s(X)=2\operatorname{Ent}(X)-\sum_i\operatorname{Ent}(\pi_i X)
\]
and among maximizers choose one of largest entropy. Take an independent
copy $Y$ and put $Z=X+Y$. The entropy chain rule gives
$2s(X)\le s(Z)+\E_Z s(X\mid Z)$, since
$\operatorname{Ent}(\pi_i X\mid Z)\le
  \operatorname{Ent}(\pi_i X\mid\pi_i Z)$.
Thus $Z$ is also a maximizer. Its entropy is at least that of $X$, by
concavity applied to the translates. Equality implies by strict concavity
that all translates by points of the support coincide. Hence $X$ is
uniform on a subgroup coset and $s(X)\le0$ by the subgroup bound.
The inequality follows for every distribution.

Apply it to the law proportional to $\prod_i |V_i(x_i)|$, when its sum
is nonzero. The logarithm of that sum equals the entropy plus the sum of
the expected log factors. For each marginal the log-sum inequality
bounds its half entropy plus its expected log factor by
$\tfrac12\log\sum_{x_i}|V_i(x_i)|^2$. This proves the counting norm
inequality. Normalizing gives the claim by the order of $C$.
\end{proof}

\section{Uniformity estimates}

For a function $v$ on a finite abelian group $A$, write
\[
 \|v\|_{U^k(A)}^{2^k}
 =\E_{x,h_1,\ldots,h_k\in A}
     \prod_{\eta\in\{0,1\}^k}
       \mathcal C^{|\eta|}v\Big(x+\sum_j\eta_j h_j\Big),
\]
where $\mathcal C$ is complex conjugation. We use the cube
Cauchy--Schwarz inequality, bounding the same average with different
functions at the vertices by the product of their $U^k$ norms. Recall
that one can write the vertex arguments as
$\sum_j x_{j,\eta_j}$ for independent uniform $x_{j,0},x_{j,1}$. Applying
Cauchy--Schwarz successively in the other variables to separate the two
halves for $j=1,\ldots,k$ gives the asserted product. This also gives
the triangle inequality by multilinear expansion. We will mainly use
$k=2,3$. For $k=2$ the fourth power is the sum of fourth powers of the
absolute Fourier coefficients, using normalized Fourier transform.

For $B\le A$ put
\[
      d_B(v)^4=\E_{t\in A}\|v(t+\cdot)\|_{U^2(B)}^4.
\]
It decreases on enlarging $B$. In fact on the larger cosets first fix
the two increments modulo $B$ and use the four-function cube inequality
on $B$, then H\"older over cosets. This proof also bounds a cube average
with arbitrary offsets of the two increments, each then averaged over
$B$, and uniform starting point. For $B\le B'$ of index $q$ we have
$d_B(v)^4\le q^3 d_{B'}(v)^4$ by expanding the Fourier coefficients on
each $B'$-coset. Each restricted coefficient is the sum of $q$ terms
with phases. In particular deleting finitely many rows from the ordinary
directional test costs a bounded factor. We use the notation
$d_{a,S}(v)$ for shifts by multiples of $a$ independently on rows of
$S$, and zero elsewhere.

We record the form of Cauchy--Schwarz used when a pattern has an overlap.
Partition the nontarget factors into two lists. Suppose we can insert
two independent shifts in the pattern, such that each list misses its
respective shift and the target gets the same homomorphic image of
both shifts. At fixed remaining arguments, for factors of modulus at
most one in the two lists, the average is bounded in modulus by
the $U^2$ norm of the target on the coset of this image. This follows by
averaging in the fibers and bounding the resulting convolution operator
by the largest Fourier coefficient. More generally, with $k$ lists
and independent shifts having the same image at the target, the bound
is the $U^k$ norm. To see it, apply Cauchy--Schwarz in all variables
except the one missed by the first list, dropping that list and
duplicating its missed variable. Do this successively for the other
lists, dropping all copies of each and duplicating its missed variable.
The $2^k$-th power is then bounded by the cube average above. Surjective
homomorphisms onto the common image give uniform arguments there.

In particular, an overlap gives the two shifts by taking arbitrary
multiples of the two witnesses, independently at each row of the chosen
patch. We use this estimate after truncating the nontarget factors.
Throughout, uniform bounds on every fixed integrated moment allow such
truncations at arbitrarily small cost by H\"older. A bounded weight
sampled before the shifts can be dropped after taking the bound. For an
original trajectory, stationarity turns the mean fourth power on the
coset of any fixed starting point into $\E d_B(F)^4$, even if the
starting point is zero.

\section{Two disjoint masks}\label{diffuse:two-mask}

For a finite Boolean mask $M\subset J$, $B[M]$ denotes the generated
low factor of its free upper comparison. For an ordinary frequency
list $x$ put $x(M)=\sum_{j\in M}x_j$. We write $P_{x(M)=c}$ for the
corresponding finite Fourier projection, and combine such subscripts
for simultaneous cuts. We shall need the following two consequences of
the pin and relative-square assumptions.

\begin{lemma}\label{diffuse:charged}
For each original real test $u_w$,
\[
                P_{x(M)=0}u_w\in L^2(B[M]).
\]
For disjoint $M,N$ and $0\ne c\in E$,
\begin{equation}\label{diffuse:annihilate}
       \E (P_{x(M)=x(N)=c}u_w)\,g\,h=0
 \quad\text{if}\quad
       g\in L^\infty(B[M]),\quad h\in L^\infty(B[N]).
\end{equation}
The statements allow additional finite frequency restrictions and fixed
ordinary translates on the indicated test.
\end{lemma}

\begin{proof}
Work first on a complete finite frequency cut on a set of ordinary rows
containing the masks and the supports of any extra restrictions. Write
$X$ for that list together with the positive prescribed pin values.
For a conjugate component use the negatives of the ordinary frequencies
in forming $X$ with these same positive pin values. Put $\mathcal A_X$
equal to the generated simultaneous low field of the free displacements
in $\ker X$ on this finite marked column. Displacements have entries
$0,1,-1$, and the endpoints on the changed entries are prescribed by
the signs. Unchanged entries remain free. By the compensated range
property, the cut $v$ of $f_w$, or of its conjugate in this convention,
is in $\mathcal A_X$. This proves the zero assertion by summation.

We detail the comparison of factors used for the nonzero assertion. For
$c\ne0$ use one fixed pin displacement of total charge $c$, leaving
enough reserve pins unused for every residue still to be attainable. Call
its field $D(c)$ and its low multiplier $M(c)$. If $XM=c$, then
\begin{equation}\label{diffuse:pin-intersection}
 \mathcal A_X\cap B[M]=\mathcal A_X\cap D(c)
       \ \subset\ \mathcal A_X\cap D_b
          \qquad (0\ne b\in\langle c\rangle).
\end{equation}
Here we use $D_b$ for the prescribed pin tests generating $\langle b\rangle$
with charges in that subgroup. The same conclusion holds for $-c$.
These statements also hold in the relative squares we use.

Indeed on the joint low support of the kernel comparisons the local Gram
vectors of the marked Boolean column have the form
\[
               v(n)=e(\eta\cdot n)\,V(Xn).
\]
The phases $\eta$ on the rows are low and $V(z)$ is a unit vector at
each residue. This is the repeated pin compensation of
Lemmas~\ref{lem:local-range} and~\ref{lem:star}. Here $Xn$ includes both the ordinary and the pin
entries, so this is precisely \eqref{comparison:free-form} with
no additional prescribed entries. The repeated pin hypothesis
allows application of that formula to an arbitrary finite list
of ordinary charges.

After removing the phases, low membership for the indicated ordinary
displacement is exactly the requirement that $V(z+c)$ be a fixed unit
low multiple of $V(z)$ for all $z$. The untouched pins ensure the full
range of $z$, also for the designated pin displacement. Iterating gives
the condition for every charge in $\langle c\rangle$. This proves
\eqref{diffuse:pin-intersection} on the simultaneous low subspaces and
then on the generated fields by Lemma~\ref{lem:bypass}. For comparison
lists at more than one auxiliary cut the same argument applies at each
cut.

Fix $b\in\langle c\rangle$ of nonzero prime order. On the relative
square over $D_b$ we still have
\begin{equation}\label{diffuse:cut-M}
                M_b(v\otimes\bar v)=0 .
\end{equation}
For clarity, diagonal covariance gives \eqref{diffuse:nocompact} on any
fixed translate. In the finite approximations to the quadratic form of
$M_b$ on $v_1\otimes\bar v_2$ the terms are inner products of
\[
           P_{D_b}(v_i[z_1]\overline{v_i[z_0]}),\qquad i=1,2 .
\]
Brackets here mean the common endpoint operations of the comparison.
This is the relative-square formula of Lemma~\ref{lem:stable-powers}.
Cauchy--Schwarz for their positive average bounds the form by the
geometric mean of the two corresponding unmixed forms. Therefore every
mixed tensor of two translates is killed by $M_b$, by positivity and
passage to the limit. Finite Fourier sums give \eqref{diffuse:cut-M}.
Conjugating interchanges the copies, which preserves the simultaneous
low condition.

Suppose $\E vgh\ne0$ in \eqref{diffuse:annihilate}. Set $A=B[M]$ and
consider the relative square over $A$. The vector $v\otimes\bar v$
pairs nontrivially with $\bar h\otimes h$ by
$\|P_A(vh)\|_2^2>0$. The former vector belongs to the joining's
$\mathcal A_X$, and the latter to its $B[N]$, by pullback. Project the
latter onto $\mathcal A_X$. It remains in $B[N]$ by commutation, hence
belongs to $D(c)$ by \eqref{diffuse:pin-intersection}. Thus
$v\otimes\bar v$ has nonzero projection onto this generated low field.
Since it has all finite moments, its quadratic form with $M(c)$ is
strictly positive by Lemma~\ref{lem:bypass}.

On the relative square over $D_b$ the form with $M(c)$ is zero. In fact
\eqref{diffuse:cut-M} gives orthogonality to the generated $D_b$ there,
and projection of the $D(c)$ field onto $\mathcal A_X$ lands in $D_b$.
Compare now the same finite endpoint approximations for $M(c)$ on the
two squares. Term by term the contributions are
\[
 \|P_A(v[z_1]\overline{v[z_0]})\|_2^2,\qquad
 \|P_{D_b}(v[z_1]\overline{v[z_0]})\|_2^2 .
\]
The function inside both projections belongs to $\mathcal A_X$ by
stability under the raw operations. Consequently the first quantity is
bounded by the second, by commutation and
\eqref{diffuse:pin-intersection}. Taking limits contradicts strict
positivity on the first square. This argument uses only inclusion in
$D_b$, also for composite $c$. Summing the complete cuts and combining
the two signed components proves the lemma.
\end{proof}

\section{Frequency support}

The following elementary observation will be used twice. A linear
functional on cylinder functions of sequences in a finite alphabet need
only have consistency on finite restrictions. No bound on total variation
is assumed. Its support is obtained by deleting every cylinder on which
all further cylinder values vanish. A cylinder function zero on the
support has functional value zero, by compactness and a common finite
refinement.

\begin{lemma}\label{diffuse:support}
Let the alphabet be $\prod_{i\in I}\widehat H_i$. Call the entries of a
sequence columns, indexed by $\N$. Suppose a cylinder functional satisfies
the following two tests.
\begin{enumerate}[label=\textup{(\alph*)}]
\item
A cylinder prescribing columns on two disjoint finite sets of indices is
null, with every refinement, if their two column sums overlap with the
same nonzero entry on the unique common slot.
\item
If $D\le\prod_i\widehat H_i$ and $D^\perp$ has an overlap, then inserting
the condition that $m$ additional columns are in $D$ gives values tending
to zero as $m\to\infty$ on each fixed cylinder, for some choices of the additional
indices beyond any prescribed finite initial segment.
\end{enumerate}
Then the support is contained in the finite union, over balanced $D$, of
the sequences all of whose columns belong to $D$. If all columns on the
support belong to $L^\perp$, the union may be restricted to
$D\subset L^\perp$.
\end{lemma}

\begin{proof}
At a support point let $D$ be generated by the column values occurring
infinitely often. It has no overlap. Indeed both elements of a witness
could be represented by sums of distinct such occurrences, on disjoint
index sets, reducing coefficients modulo the exponent, contrary to (a).

On a dense subset of the support, $D^\perp$ also has no overlap. To see
this, start in any nonempty relatively open part of the support. Choose
a subgroup $D$ of smallest order for which all columns after a fixed
prefix belong to $D$ on some nonempty relatively open subcylinder there.
Such choices include the entire group. On a dense subset of this
subcylinder the frequently occurring values generate $D$, by Baire's
theorem applied to the countably many closed eventual containment
conditions for smaller subgroups. If $D^\perp$ had an overlap then on any
cylinder refining this subcylinder we could insert every condition in
(b) on sufficiently late columns without changing the value, by the
support property. Thus all these values would vanish, a contradiction.

At a point with $D$ balanced, suppose a column $b$ lies outside $D$.
Reduce $b$ modulo $D$ in a fixed slot order, making successive entries
zero for as long as possible. At the first failure $i$ let $A$ precede
it and $B$ follow it. The remaining entry is nonzero modulo
$\pi_i D_{B\cup\{i\}}$. By \eqref{diffuse:split-increment} we can take
it in $\pi_i D_{A\cup\{i\}}$, still nonzero, keeping $A$ zero.
This representative $b+d$ overlaps an element of $D$ supported on
$A\cup\{i\}$ with the same $i$ entry. Use $b$ once, with the remaining
columns from disjoint repeated occurrences, to contradict (a). The
conclusion now follows by closedness and the finiteness of the
subgroup list. At the dense points the frequently generated subgroup
lies in $L^\perp$ under the last hypothesis.
\end{proof}

\begin{proposition}\label{diffuse:unweighted}
For any list of original trajectories, including arbitrary fixed individual
translates, and every $L\le G^I$,
\begin{equation}\label{diffuse:balance-identity}
 \E S_L(F)-
 \sum_{\substack{C\supset L\\C\ {\rm balanced}}}\E S_C(F)
                          \longrightarrow 0 .
\end{equation}
Here and below $\supset$ allows equality.
\end{proposition}

\begin{proof}
On ordinary joint frequency cylinders use the functional
\[
                 \bigotimes_{i\in I}a_i
               \longmapsto \E\prod_{i\in I} a_i(U)u_i .
\]
On any finite row set the multipliers are the finite Fourier projections
with the indicated symbols, so this defines a consistent functional.
Test (a) of Lemma~\ref{diffuse:support} follows from
Lemma~\ref{diffuse:charged}. Indeed put the nontarget cut inputs into
$B[M]$ or $B[N]$ according to the zero entry of their sums. Truncations
of their products are legitimate by the moment bounds. For (b), restricting
the new columns to $D$ inserts independent $D^\perp$ shifts there by
Fourier inversion. The two witnesses and the two-list bound give zero
in the limit by directional $U^2$. Here we can and do take the additional
indices from an exhaustion after the fixed prefix, which suffices in the
proof of Lemma~\ref{diffuse:support}. The cost of the prefix deletion is
bounded, and earlier cylinder cuts are fixed sums of translates.

Inserting the condition that the columns on $J_n$ lie in $L^\perp$
gives precisely $\E S_L(F)$. By the support conclusion we can insert
also the union of the balanced conditions on $J_n$ and expand by
inclusion-exclusion. A single condition $C^\perp$ gives $\E S_{L+C}(F)$.
If $L$ is not contained in $C$, this is a strict enlargement of a balanced
group and has an overlap by Lemma~\ref{diffuse:balance}. It is negligible
by the two-list estimate. The same holds for every intersection of two
or more distinct balanced conditions, since its annihilator contains a
strict enlargement. All remaining terms have coefficient one and give
the asserted sum.
\end{proof}

% --- diffuse2 ---
\chapter{Conditioning a moment identity}\label{diffuse:conditioning}

We next allow bounded weights depending on the trajectories. In later
applications the arrays themselves will be coordinates in randomly
chosen bases. An important point is that the identity will hold at
fixed arguments, even when the weight is sensitive to the choice of
origin.

\section{Random masks and transport of norms}

Fix an initial patch $J_l$ with $l\le n$. Assign its rows independently to
$M,N$ or neither with three fixed positive probabilities. For an array
on $H^{J_n}$ and $c\in\widehat H$ put
\[
 A_c^H=|H|P_{x(M)=x(N)=c},\qquad
 A^{H,M}_0=|H|^{1/2}P_{x(M)=0}.
\]
On arrays the Fourier cut acts on the argument. For a trajectory it is
the trajectory of the corresponding ordinary cut. In the first formula
we mean the operator of multiplication by $|H|$ times the projection.
The analogous one-mask notation will also be used with $N$.
All these operators have bounded norm depending only on the group.
In a splitting $H=\bigoplus_\alpha H_\alpha$ the two-mask zero operator
is the tensor product of the corresponding operators for the factors.
Fixed masks, including empty ones, are interpreted by the exact
projections, or equivalently by the character averages.

Limits involving these masks are taken first as $n\to\infty$ and then
as $l\to\infty$. When the inner limit need not exist, a claim of vanishing
means vanishing of the iterated upper limits of the absolute errors,
or of the indicated nonnegative errors. We use the same convention on
subsequences.

\begin{lemma}\label{diffuse:isometry}
Let $v$ be a random array on $H^{J_n}$, independent of the masks, with
tight squared norms. Suppose that for every nonzero $a\in H$ and every
fixed $0<\theta\le1$ we have
\begin{equation}\label{diffuse:thin}
 d_{a,R}(v)^4\longrightarrow 0\quad\hbox{in probability}
\end{equation}
when $R$ is an independent Bernoulli thinning of $J_l$ of retention
$\theta$. Then the maps $A_c^H$ and $A_0^{H,M}$ preserve the inner
products of any fixed finite list of such arrays up to errors tending
to zero in probability. The same is true after inserting or deleting a
fixed finite number of prescribed rows in the masks.
\end{lemma}

\begin{proof}
Write $T_v$ for translation of a finite array by the argument $v$.
Take an increment $aM+bN$ with $a,b\in H$, say $a\ne0$. Conditional on
two arrays $y,z$ before the mask choice, Fourier expansion gives
\begin{align*}
 \E_{M,N}|\langle T_{aM+bN}y,z\rangle|^2
 &\le \|z\|_2^2
   \left(\sum_{\xi,\eta}|\widehat y(\xi)|^2|\widehat y(\eta)|^2
         \rho^{w_a(\xi-\eta)}\right)^{1/2}.
\end{align*}
Here $w_a$ counts rows on $J_l$ whose character is nontrivial on $a$,
omitting prescribed rows, and $\rho<1$ depends only on the group and
the three probabilities. Indeed at each such row the characteristic
function of the random increment has modulus at most $\rho$ since
$0,a$ both have positive mass. Multiply these bounds and use
Cauchy--Schwarz in the two frequency indices, weakening $\rho^2$ to
$\rho$. The sum in parentheses is the expected collision sum of Fourier
masses restricted to the direction $a$ on a thinning of density $1-\rho$.
For a fixed thinning it is bounded by $d_{a,R}(y)^4$, by Parseval and
Jensen. In detail each restricted mass is the mean squared modulus of
the corresponding Fourier coefficient on cosets, and one sums their
squares. The possible deletion of prescribed rows is harmless by the
finite-index estimate. The collision sum is also bounded by $\|y\|_2^4$,
so its conditional expectation tends to zero in probability by first
localizing the norms. The case $a=0$ uses $b\ne0$. Expanding the
normalized inner products leaves just the zero increment term, up to
these vanishing errors. The same proof works for a single mask.
\end{proof}

For the original $F_w$, condition \eqref{diffuse:thin} holds in mean.
Fix a window of whole blocks for which the directional fourth
moment is small. A thinning contains all rows of some copy of
this window with probability tending to one, by disjoint
trials using the infinitely many copies of each block size.
The copy can be chosen from the thinning alone. Monotonicity
of $d_B$ and invariance under permutations of equal-size blocks
give the bound by the chosen fourth moment on success, using
stationarity also for the starting point on the larger window.
Use the uniform fourth moment bound on failure. The same
reasoning applies if a fixed number of rows have been omitted. We shall use also a version of
\eqref{diffuse:thin} for a finite list of arrays having uniformly bounded
integrated moments of every fixed order. For these arrays convergence
in probability implies convergence in mean by uniform integrability.

\section{A criterion for inserting weights}

We give a general criterion so that its use with finite bases can be
checked separately. Work on a space with the original sample and possible
extra randomness. For slots $i$ let $V_i$ be real random arrays on $H_i^{J_n}$,
for fixed finite abelian groups $H_i$. The arrays can vary with $n$.
We use these hypotheses.
\begin{enumerate}[label=\textup{(\alph*)}]
\item
The individual array laws are stationary under all argument translations.
All integrated orbit moments $\E\|V_i\|_p^p$ are uniformly bounded at
each fixed finite $p$. Condition \eqref{diffuse:thin} holds on each
array in every nonzero direction.
\item
The unweighted conclusion \eqref{diffuse:balance-identity} holds for
these arrays, with their groups in the slots, also for lists with
repetitions using the same sample and the same extra randomness. Fixed
individual translates are allowed and $L$ is arbitrary.
\end{enumerate}

Let $W$ be a uniformly bounded weight sampled with the arrays, before
the arguments in \eqref{diffuse:SL} are drawn. It can vary with $n$
and may be complex. Assume the following approximation property for
every choice of the three positive mask probabilities. Conditional on
the masks we can realize the prescribed joint law of the arrays and
$W$ by a coupling of the original sample with auxiliary uniforms
independent of it. The law of the original arrays and weight is
unchanged for every mask pair. The approximations below are measurable
in the indicated fields for each fixed choice of masks and uniforms.
\begin{enumerate}[label=\textup{(\alph*)},start=3]
\item\label{diffuse:criterion-W}
The weight is approximable in mean $L^1$ by uniformly bounded functions
in $B[M]\cap B[N]$.
\item\label{diffuse:criterion-zero}
At every slot, $P_{x(M)=0}V_i$ is approximable by an array in $B[M]$,
and likewise for $N$.
\item\label{diffuse:criterion-charge}
For $c\in\widehat H_i\setminus\{0\}$,
$P_{x(M)=x(N)=c}V_i$ is approximable by finite sums of translates of
original charged cuts
$P_{x(M)=x(N)=c'}u_w$ with $0\ne c'\in E$, times coefficients in
$B[M]\cap B[N]$. These coefficients can depend on the argument and
may be taken in $L^2$ at each fixed window.
\end{enumerate}
The array errors in the last two conditions tend to zero in integrated
$L^1$ at prescribed arguments, uniformly for choices of each argument
depending on the masks alone. In particular integrated $L^2$ errors
suffice. All these assertions use the iterated mask limits. One can take
successively more accurate approximations with further parameters
chosen after those limits. A common coupling is required for the slots
and the weight at a given mask pair. There is no condition relating the
couplings for different mask pairs.

\begin{proposition}\label{diffuse:weight}
Under the above hypotheses,
\begin{equation}\label{diffuse:weighted-identity}
  \E W\left(S_L(V)-
       \sum_{\substack{C\supset L\\C\ {\rm balanced}}} S_C(V)\right)
                 \longrightarrow0
\end{equation}
for every $L\le\prod_i H_i$, including $L=0$.
\end{proposition}

\begin{proof}
We give the proof in four steps.

\paragraph{Coarse columns.}
Fix an integer $k$. Independently label each row of $J_l$ uniformly from
$0,1,\ldots,k$. Let $\Delta_j$ be the mask of label $j$, leaving label
zero unused. Every two nonempty disjoint lists of the $k$ colors give
unions $M,N$ with the three positive probabilities required in the
hypotheses. Here the lists are nonempty even if a random mask happens to
be empty. Use the cuts prescribing frequencies on these $k$ masks, in
the corresponding group at each slot.

For each fixed such cylinder with two disjoint sums as in test (a)
of Lemma~\ref{diffuse:support}, the limiting expected product with $W$
is zero. This holds even with additional arguments sampled independently
of the original arrays and weight. Indeed choose the coupling for the
two unions witnessing the overlap. The target slot has equal nonzero
frequencies on the unions. Every other slot has zero on one of them.
Apply \ref{diffuse:criterion-zero} and the remaining finite frequency
projections, which are averages of translates with coefficients of
total absolute value at most one. First truncate the actual nontarget
slots at a large fixed bound with arbitrarily small cost by the moment
assumption and stationarity. Use bounded Lipschitz truncations on the
approximants. The resulting substitution errors against the other true
factors tend to zero by the integrated $L^1$ bound for bounded
differences and H\"older. Make the bounded replacement
\ref{diffuse:criterion-W} as well. Now use
\ref{diffuse:criterion-charge} on the target with all opposing tests
bounded. Each resulting term vanishes by
\eqref{diffuse:annihilate}, for fixed arguments, masks and uniforms.
An $L^2$ coefficient in both fields can be combined with one of the
bounded tests by truncation and Cauchy--Schwarz at the fixed window.
Removing the approximations gives the asserted vanishing. The same
proof applies to any refinement at fixed $k$.

\paragraph{Uniformity on colors.}
For $m$ specified colors out of $k\ge m$ consider the subgroup of the
$a$-shifts, $a\ne0$, with one independent multiple of $a$ on each of
those colors. The expected fourth $U^2$ power on cosets of this
subgroup tends to zero, first taking the two mask limits, then $m$
large, with the resulting bound independent of $k\ge m$. To see this,
sample the two increments by independent uniform vectors
$z,z'\in(\Z/q\Z)^m$, $q=\operatorname{ord}(a)$. Conditional on them,
the two coefficients at a row of $J_l$ have distribution
\[
     \frac{m}{k+1}\nu_{z,z'}+
              \left(1-\frac{m}{k+1}\right)\delta_{(0,0)},
\]
independently over rows, where $\nu_{z,z'}$ is the empirical law of
the $m$ pairs. Except on an event of probability tending to zero
as $m\to\infty$, this empirical law dominates half the uniform law
on $(\Z/q\Z)^2$. Hence on an independent thinning of positive density
$m/(2(k+1))$ the two increments can be taken fully uniform. Fix the
thinning and the remaining increments. The four-function cube estimate
with offsets bounds the average by the fourth $U^2$ power on the
thinned subgroup, using a uniform starting point. For fixed $m,k$ this
vanishes by \eqref{diffuse:thin}. The exceptional empirical law costs
at most its probability times the integrated fourth moment. This proves
the bound.

In particular the two-list estimate for an overlap applies on these
colors. After bounding by the target's coset uniformity norm and dropping
the bounded weight, we may average its fourth power at a uniform starting
point, by stationarity of the target conditional on the masks. This
step does not insert a translation into the weighted identity. Other
fixed frequency restrictions on the target cause no problem, by the
triangle inequality on cosets applied to the finite averages of
translates. These translate arguments may depend on the masks and the
chosen starting points may likewise depend on them.

\paragraph{Support.}
Take a subsequence on which the finitely many weighted full averages
in \eqref{diffuse:weighted-identity} converge. For a cylinder on a fixed
number of color indices insert the prescribed frequency projections
in $\E W S_L(V)$ and average also over the coloring. Pass to
subsequential limits in the order $n,l,k$ for this countable list of
bounded scalars, using diagonal extraction at each step. The resulting
functional on joint column cylinders is consistent, since summing over
all characters on any mask is the identity. Its value on $1$ is the
limiting weighted $L$ average. Each column on its support lies in
$L^\perp$ by translation of the $L$ arguments on that mask.
The first step proves test (a) of Lemma~\ref{diffuse:support}. For
test (b), inserting the condition on $m$ further indices amounts to
averaging over independent $D^\perp$ shifts there. Apply the two-list
bound of the second step, with the fixed cylinder cuts on the earlier
indices. The functional therefore has support in the stated union of
balanced conditions.

Apply inclusion-exclusion on the first $m$ colors for this union over
$C^\perp$ with $C$ balanced and $C\supset L$. The terms with distinct
intersecting conditions vanish as $m\to\infty$, since the sums of the
corresponding groups have overlaps. A remaining term is the weighted
expectation, in the indicated limits, of
\[
 A_{C,\Delta}=
 \E_{\substack{x\in L^{J_n}\\ z\in C^m}}
  \prod_i V_i\left(x_i+\sum_{j=1}^m\Delta_j z_{j,i}\right).
\]

\paragraph{Replacement of a surviving term.}
We claim
$\E|A_{C,\Delta}-S_C(V)|^2\to0$ in the same limits with $m\to\infty$
last. This estimate is unweighted. At fixed $k,l$, fixed colors and
fixed $z$ in each list, apply (b) to the two lists in the square of
$A_{C,\Delta}$. The two lists use the same real arrays.
Every surviving full balanced group $D$ contains $L\oplus L$. If it
does not contain $C\oplus C$, the strict enlargement
$D+(C\oplus C)$ of $D$ has an overlap. This enlargement is available
on the $m$ colors, since $D$ can be shifted everywhere and $C\oplus C$
on those colors. Its contribution tends to zero by the second step.
The only remaining group is $C\oplus C$, by the size bound, and its
contribution is $\E|S_C(V)|^2$. For the cross term with $S_C(V)$,
the same argument starts with $L\oplus C$ and adds $C$ on the first
list of colors. The only remaining full group is again $C\oplus C$.
Thus the difference has vanishing mean square. All uses of (b) were at
finitely many fixed translates before $n$ grew. This proves replacement
against the bounded weight and completes the proof on every
subsequence.
\end{proof}

\section{Orbit norm localization}\label{diffuse:localize}

Apply Proposition~\ref{diffuse:weight} first to the original trajectories.
Condition (b) is Proposition~\ref{diffuse:unweighted}, and the two
cut conditions hold exactly by Lemma~\ref{diffuse:charged}. These
statements include fixed individual translates. Put
\[
                 s_w=\lim_n\|F_w\|_2
                    =\big(\E[u_w^2\mid I_G]\big)^{1/2},
\]
where $I_G$ is the invariant field of the full ordinary action on the
pool. The limit holds in all finite $L^p$ and almost surely, by
averaging over increasing finite subgroups. By
Lemma~\ref{diffuse:isometry}, $\|A_0^G F_w\|_2$ approximates $s_w$ in
probability in the mask limits. The cut array is measurable in both
$B[M]$ and $B[N]$ by Lemma~\ref{diffuse:charged} and ordinary stability.
Consequently every bounded measurable function of a finite list of
$s_w$ is an allowable weight. Indeed first use bounded continuous
functions and then approximation in $L^1$ of their fixed law. This
argument does not require moment determinacy of the norms.

Choose $c_0>0$ sufficiently large that
$\E\1_{\{s\le c_0\}}s^2>0$ for the original test, and outside any atoms
of the norms on the countable lists used. Write
\begin{equation}\label{diffuse:normalization}
            F_w^\circ=c_0^{-1}\1_{\{s_w\le c_0\}}F_w .
\end{equation}
These are trajectories of fixed functions by invariance of $s_w$.
Their limiting orbit norms are at most one. The unweighted identity
with fixed translates follows by using the selection indicators as
weights on the original trajectories. For further use of the cut
conditions, the multiplying indicator is estimable from the two-mask
zero cut, so the same two conditions hold with approximations for
$F_w^\circ$. All assertions on the normalized trajectories below concern
the same underlying sample. We retain $u_w$ unchanged in the response.

There is a second way of inserting bounded weights, useful after this
normalization. In the moment identity for normalized arrays we may
include polynomials in their bounded limiting scores $S_D$ for balanced
patterns $D$ containing the common diagonal. Insert each score as a
disjoint list of slots with an independent $D$ average. Any balanced
group containing the resulting pattern must split off that supported
$D$, by Lemma~\ref{diffuse:balance}. This proves the polynomial identity
using Lemma~\ref{diffuse:linear-limit} for the convergence of the
scores. Their limits are bounded by one by
Lemma~\ref{diffuse:balance-bound}. Continuous approximation on compact
sets and then bounded measurable approximation in the limiting law
therefore allow all bounded functions of the limiting scores. Errors
of the weights pair with uniformly integrable products by H\"older.
The same argument applies whenever a refined list of slots has this
identity, with bounded limiting balanced scores. We will only use it
for scores for which the stated convergence has been verified.

% --- diffuse3 ---
\chapter{Separating direct summands}\label{diffuse:split}

Fix a direct decomposition
\[
                      G=\bigoplus_{\alpha=1}^m H_\alpha
\]
into nonzero groups. We call $\alpha$ a role. For now suppose $m\ge2$.
We use the normalized trajectories of
\eqref{diffuse:normalization}, denoting them by $F$ or $F_w$ for brevity
in the analysis of the splitting. We restore the original scale at
transfer. The goal is to expose functions of one role at a time
without assuming that summands have statistically independent
trajectories.

\section{Refined patterns}

A pattern may now have intact slots of group $G$ and vertices with
one slot of group $H_\alpha$ for each $\alpha$. We call the latter
slots legs. A vertex is evaluated by a function of all its legs,
and an intact slot by a function on $G^{J_n}$. The average is as in
\eqref{diffuse:SL}, multiplying one factor for each vertex and each
intact slot. In the refined pattern we test balance on all legs
separately, leaving intact slots whole. The full diagonal consists of
adding any $t\in G$ at all intact slots and the corresponding $t_\alpha$
at every leg of role $\alpha$. An individual translate at any leg is
allowed in the unweighted assertions.

Here is a construction of vertices for which the refined identity holds.
Take finitely many occurrences of the original normalized trajectories
as vertices, each with its $m$ legs. Pair legs of the same role at
distinct vertices, assigning the same independent uniform argument
to each pair. Leave exactly one leg of each role free, with the free
legs at distinct vertices. The product averaged over all pairs is a
function of the $m$ free arguments, which we use as a new vertex.
We call the construction a network.

\begin{lemma}\label{diffuse:network}
For any list of the constructed vertices and intact original slots,
\eqref{diffuse:balance-identity} holds with refined balance when $L$
contains the full diagonal. It includes fixed individual translates
on the free arguments and on intact slots.
\end{lemma}

\begin{proof}
Expand the patterns on the original vertices, with the independently
averaged pairs and the specified $L$ on the free arguments. Apply the
original identity, treating each original vertex as a whole slot.
Consider one network on $q$ vertices. The supported subgroup $K$ of
independent internal pair variables with free entries zero has
$|K|^2=|G|^{q-1}$. If $B$ is a contributing balanced subgroup on the
original vertices, it contains $K$. By \eqref{diffuse:shorten} its
projection onto the network has order at most $|G|^{(q+1)/2}$. It
contains the sum of $K$ and the projected diagonal. This sum is direct
by the free legs and attains the upper bound. Thus every internal
equality is forced on all of $B$. Removing all the independent pairs
leaves a unique subgroup $C$ on the free legs and the intact slots.

An overlap in $B$ at a network vertex cannot have a nonzero internal
entry there. Such an entry would force another common vertex. The common
entry therefore lies on the unique free leg there. An overlap at an
intact slot remains one at that slot. Conversely an overlap in $C$
lifts to one in $B$ by taking internal entries zero, since the free legs
are at distinct vertices. In the dual, the internal equalities become
independent anti-diagonals and $C$ is replaced by $C^\perp$, with the
same argument. Thus balance in $B$ is precisely refined balance in $C$.
Every such $C$ containing $L$ gives one summand, as desired.
\end{proof}

Once this refined identity is available, further operations pairing
individual legs of the same role split off by
Lemma~\ref{diffuse:balance}, since the paired diagonal is balanced.
In particular we may insert bounded functions of limiting closed
balanced scores of these refined arrays exactly as at the end of
Section~\ref{diffuse:localize}, whenever the scores converge, have
bounded limits, and all factors in the finite identities have the
integrated moment bounds used there.

\section{The product projection}

For a real array $F$ write $\rho_\alpha(F)=J_\alpha J_\alpha^*$,
where $J_\alpha$ is the operator from the other coordinates to role
$\alpha$ with kernel $F$. Thus its positive marginal operator
$\rho_\alpha(F)$ has kernel
\[
     (u,v)\longmapsto \E_z F(u,z)F(v,z)
\]
and trace $\|F\|_2^2$. For $a>0$ put
\begin{equation}\label{diffuse:regularize}
  \psi_a(x)=\frac{x}{x+a},\qquad
  A_a=\left(\bigotimes_\alpha\psi_a(\rho_\alpha(F))\right)F .
\end{equation}

\begin{lemma}\label{diffuse:regularized}
For fixed $a>0$ the arrays $A_a$ are asymptotic in integrated orbit
$L^p$, for every finite $p$, to trajectories of fixed functions.
They have the refined identity of Lemma~\ref{diffuse:network}, including
lists with distinct fixed $a$ and intact slots. Moreover,
\begin{equation}\label{diffuse:marginaldom}
                 \rho_\alpha(A_a)\ \le\ \rho_\alpha(F)
\end{equation}
in positive operator order.
\end{lemma}

\begin{proof}
Approximate $\psi_a(x)$ on $[0,4]$ by polynomials of the form $xp(x)$,
approximating $1/(x+a)$ uniformly. Each resulting product is a linear
combination of the networks above. Indeed each positive power of a
marginal is a chain of marginal kernels, with its last leg paired to
the corresponding coordinate of a central copy of $F$. The first
vertex of each chain has its own free leg. For a fixed network, the
expression at zero converges in every finite $L^p$ by
Lemma~\ref{diffuse:linear-limit}. At any other argument it is the
ordinary translate of that expression, by shifting the independent
pair variables. This gives the trajectory assertion for polynomials.

The operator approximation gives convergence in trajectory $L^2$ up
to a vanishing integrated error as the polynomials improve. We spell
out the pointwise bounds needed for higher moments. If $Q_\alpha$ is
one of these self-adjoint operators with
$Q_\alpha^2\le K\rho_\alpha(F)$, then the squared norm of its row
at $t_\alpha$ is bounded by $K\|F(t_\alpha,\cdot)\|_2^2$.
Consequently
\begin{equation}\label{diffuse:row-bound}
 \left|\left(\bigotimes_\alpha Q_\alpha\right) F(t)\right|
 \le K^{m/2}\|F\|_2\prod_\alpha\|F(t_\alpha,\cdot)\|_2 .
\end{equation}
For $\psi_a$ one can take $K=1/a$, and for its approximants a common
constant depending on $a$ on $\{\|F\|_2\le2\}$. The right side has
uniform integrated orbit moments at every fixed order by Jensen,
H\"older and stationarity of the input. The complement of the norm
event has probability tending to zero and is harmless for each fixed
polynomial, by the same bounds with polynomial growth in $\|F\|_2$.
Thus interpolation proves the asserted trajectory approximations.
In a pattern containing the full diagonal all individual vertices have
uniform arguments. H\"older therefore passes the refined identity through
the approximations. Finally the contractions on the other roles give
$\rho_\alpha(A_a)\le
 \psi_a(\rho_\alpha(F))\rho_\alpha(F)\psi_a(\rho_\alpha(F))$.
The latter is bounded by $\rho_\alpha(F)$.
\end{proof}

The constants in \eqref{diffuse:row-bound} need not stay bounded as
$a\downarrow0$. We will take that limit in $L^2$ only. Higher moment
bounds next enter for individual vectors of positive spectral spaces.

For precision about the limiting Hilbert spaces, on a sequence of windows
use an arbitrary nonprincipal ultrafilter. For a sequence of Hilbert
spaces, take bounded sequences of vectors modulo sequences of norm
tending to zero along the ultrafilter, with inner product the limit of
the inner products. We use the resulting Hilbert space, equivalently
its completion. Every element of the completion can be represented by
one bounded sequence, by taking a sufficiently slow diagonal through
a Cauchy sequence of representatives. For each sample on which the
orbit norms are bounded, let $\mathcal V_\alpha$ denote this space for
$L^2(H_\alpha^{J_n})$. The product vectors give a natural isometric
embedding of the Hilbert tensor product $\bigotimes_\alpha\mathcal
V_\alpha$ as a closed subspace of the corresponding space for the
whole group. Denote by $F_*$ the projection of $F$ onto this closed
subspace.

\begin{lemma}\label{diffuse:product}
In these Hilbert spaces $A_a\to F_*$ in norm as $a\downarrow0$.
There is an $L^2$ function $u_*$ on the original sample and a deterministic
sequence $a_n\downarrow0$ sufficiently slow that
\begin{equation}\label{diffuse:product-trajectory}
             \E\|A_{a_n}-U_\bullet u_*\|_2^2\longrightarrow0 .
\end{equation}
After taking almost sure subsequences of the norm comparisons,
$U_\bullet u_*$ represents $F_*$ for almost every sample and every
choice of the ultrafilter on that subsequence. One can make these
choices simultaneously for countably many tests and splittings.
\end{lemma}

\begin{proof}
The ultraproduct marginal $\rho_\alpha(F)$ is compact, since truncation
to the largest $k$ eigenvalues gives operator norm error at most
$\|F\|_2^2/(k+1)$ in each window. Write $\mathcal K_\alpha$ for its
closed support. Contracting $F$ by a vector in
$\mathcal K_\alpha^\perp$ gives zero even in the full space of the
remaining arguments, by the marginal norm formula. Thus $F_*$ belongs
to $\bigotimes_\alpha\mathcal K_\alpha$. For fixed $a$, the product
operator in \eqref{diffuse:regularize} is uniformly approximable in
operator norm by operators of fixed finite rank in each factor. Its
range lies in the closed product subspace and it kills the orthogonal
complement by self-adjointness. On
$\bigotimes_\alpha\mathcal K_\alpha$ it converges strongly to the
identity as $a\downarrow0$. This proves the first assertion.

Take a countable decreasing sequence of $a$ tending to zero and let
$u_a$ be the function of Lemma~\ref{diffuse:regularized}. The pairings
$\langle A_a,A_b\rangle$ at each window are nonnegative and increase
as either parameter decreases, by simultaneous diagonalization on each
role. Also $\|A_a-A_b\|_2^2\le\|A_b\|_2^2-\|A_a\|_2^2$ for $b\le a$.
Integration and the trajectory approximation show that $u_a$ is
Cauchy in $L^2$, with limit $u_*$. Taking $a_n$ sufficiently slow gives
\eqref{diffuse:product-trajectory}. Pass to a subsequence with almost
sure convergence of the squared trajectory errors for all the fixed
parameters and the diagonal choice. By conditional averaging, for
each fixed $a$ the squared orbit difference of $U_\bullet u_a$ and
$U_\bullet u_*$ tends almost surely to
$\E[|u_a-u_*|^2\mid I_G]$. Along a further sequence of $a$ these
last quantities tend almost surely to zero, by $L^2$ convergence.
The first assertion now identifies the represented vector. All choices
use countably many comparisons.
\end{proof}

Maximize $m$ among the direct decompositions of $G$ for which the
original normalized test has $\E\|F_*\|_2^2>0$, that is,
$\|u_*\|_{L^2}^2>0$. There are only finitely many decompositions, and
the trivial one is available with $F_*=F$. Fix a maximizing
decomposition. Every strict refinement has zero product projection
almost surely. This remains true for each of the finite word changes.
Indeed its trajectory on the active sites has the same intrinsic
law by \cref{lem:mixed,lem:temporary}. The normalization uses just that
trajectory and the same cutoff for every word.

\begin{lemma}\label{diffuse:irreducible}
In the support of $\rho_\alpha(F_*)$ every vector has vanishing
operator norm across any nontrivial direct decomposition of $H_\alpha$
into two factors. Here a vector is viewed as the kernel of an operator
on the corresponding two sets of arguments, and vanishing means that
these norms tend to zero in the Hilbert space limit.
\end{lemma}

\begin{proof}
The support in question is spanned densely by contractions of $F_*$
against products on all other roles. These are also contractions of
$F$ against those products, by testing against an arbitrary vector in
role $\alpha$. A nonvanishing operator norm on a further split is a
nonzero pairing against a product for that split, by taking one pair
of singular vectors in each window. It would contradict the zero
projection for the refined decomposition. The assertion is closed
under sums and norm limits since the operator norm is bounded by
the Hilbert norm.
\end{proof}

\section{Finite marginal bases}\label{diffuse:names}

Fix $\theta>0$. In a window use the subspace
\begin{equation}\label{diffuse:spaces}
  \mathcal Y_{w,\alpha,\theta}
       = \operatorname{ran}\1_{(\theta,\infty)}
                \big(\rho_\alpha(A_{w,a_n})\big)
\end{equation}
for the indicated word, role and threshold. On $\{\|F_w\|_2>2\}$
take the space zero. Its dimension is at most $4/\theta$.
Choose a uniform ordered orthonormal basis of every such real space,
independently for all triples conditional on the sample. We call this
a naming. Coordinates beyond its dimension are set to zero. These
choices are ordinary finite-dimensional random variables, realizable
by choosing measurable bases and rotating by independent Haar
orthogonal matrices. We denote the resulting arrays by $Y_{w,\alpha,
\theta,j}$, or just $Y_i$ when the labels are understood. This local
notation for a basis vector is separate from the recorded response
variable $Y$.

We specify the allowed thresholds and verify the convergence facts.
For fixed $a$ the ordered positive eigenvalues of $\rho_\alpha(A_{w,a})$,
padded by zeros, converge in probability coordinate by coordinate.
Indeed the traces of its powers of degree at least two are averages
of fixed networks of the trajectories of
Lemma~\ref{diffuse:regularized}, up to $o(1)$ in $L^1$.
Each factor is evaluated at a uniform argument. The traces therefore
converge by Lemma~\ref{diffuse:linear-limit}. With bounded traces of
the first power, the ordered eigenvalue lists form a compact set in
the topology of coordinatewise convergence, on which the powers of
degree at least two have continuous sums. These sums determine the
list by the moment problem on a compact interval applied to
$\sum_\lambda\lambda^2\delta_\lambda$ with multiplicities. This proves
the assertion, localizing to $\|F_w\|_2\le2$ at vanishing cost.
The same conclusion holds for $\rho_\alpha(A_{w,a_n})$ by
\eqref{diffuse:product-trajectory}, approximation by fixed $a$, and
the trace norm estimate
\begin{equation}\label{diffuse:trace}
 \|\rho_\alpha(P)-\rho_\alpha(Q)\|_{\rm tr}
               \le(\|P\|_2+\|Q\|_2)\|P-Q\|_2.
\end{equation}
In fact these are the eigenvalues of $\rho_\alpha(F_*)$ in the
almost sure subsequences of Lemma~\ref{diffuse:product}, since
compact marginal operators are uniformly approximable by their
finite leading parts. Choose a decreasing sequence $\theta\downarrow0$
avoiding atoms of positive eigenvalues in all these limit laws, for
all words, roles, fixed parameters and the diagonal choices. Use
thresholds from this sequence. In particular the dimensions in
\eqref{diffuse:spaces} converge in probability. Threshold projections
are continuous in operator norm under perturbation tending to zero
off the threshold, by continuous functional calculus on the separated
spectra. Thus on almost sure subsequences the represented spaces are
precisely the corresponding threshold spaces of $\rho_\alpha(F_*)$.

Here are uniform estimates on the bases, valid also with any fixed $a$
in place of $a_n$. By \eqref{diffuse:marginaldom}, every unit vector
$y$ of such a space satisfies
\[
             \theta|\langle y,z\rangle|^2
                    \le\langle \rho_\alpha(F_w)z,z\rangle .
\]
It is a contraction $J_\alpha b$ of the original normalized array with
$\|b\|_2\le\theta^{-1/2}$. Indeed the functional on $J_\alpha^* z$
specified by $\langle y,z\rangle$ has this norm bound, so use Hilbert
space duality. Consequently
\begin{equation}\label{diffuse:basis-bound}
 \|y\|_p\le\theta^{-1/2}\|F_w\|_p,\qquad
 d_{a,R}(y)\le\theta^{-1/2}d_{\widetilde a,R}(F_w)
                    \quad(p\ge2),
\end{equation}
where $\widetilde a$ is the extension of the role direction $a$ by
zero on the other roles. For the second bound use Minkowski for $U^2$
on each coset, then Cauchy--Schwarz in the complementary variable and
Jensen for the fourth power. This proves the thinning and moment
estimates. Every finite-window naming law is equivariant under all
ordinary shifts, with each basis transported by its role translation,
since the underlying marginal spaces transform this way and the
bases are conditionally uniform. In particular the integrated moments
at fixed arguments equal the integrated orbit moments. Finally,
Lemma~\ref{diffuse:irreducible} implies vanishing operator norm on
every nontrivial further split for every one of the named arrays in
\eqref{diffuse:spaces}. The assertion holds in probability, since
the preceding almost sure subsequence argument applies to every
subsequence.

\begin{proposition}\label{diffuse:named-unweighted}
On every fixed list of named arrays and intact original normalized
trajectories the unweighted identity
\eqref{diffuse:balance-identity} holds, using the group of each slot.
This includes repeated arrays, fixed individual translates and every
subgroup $L$.
\end{proposition}

\begin{proof}
First use a fixed $a$ in \eqref{diffuse:spaces} and suppose $L$ contains
the full diagonal. Integrate over the orthogonal bases for each triple
separately. At dimension $k$ an average of a product of specified
entries of the named vectors is a linear combination of products over
pairings of the kernel
\[
        K(x,x')=\sum_{j=1}^k Y_j(x)Y_j(x') .
\]
The coefficients depend only on the specified indices and $k$. To see
this, expose the columns of a Haar orthogonal matrix successively.
The next column is uniform on the sphere in the remaining subspace.
Its odd moments vanish and its even moments are scalar multiples of
sums over pairings of entries of the complementary projector, by
writing a standard Gaussian there as its length times an independent
uniform direction. Integrate the latest used column first, expand the
complementary projector and continue backwards. Pairing the resulting
indices in an arbitrary initial basis gives the stated kernels.
For dimension zero the conventions are immediate.

Dimensions and hence these coefficients are allowed weights in the
refined identity of Lemma~\ref{diffuse:regularized}. Indeed the traces
used to determine the limiting dimensions are closed averages obtained
by pairing legs of the same role, hence balanced on the separate legs.
They have bounded limits and the required convergence as just proved.
Insert bounded functions of them by the independent-list observation
following Lemma~\ref{diffuse:network}. At each finite window, replacing
a dimension by its limiting value costs $o(1)$ by the convergence in
probability and the moment bounds.

For clarity we verify the use of the kernel $K$, including at identical
arguments. Put $R=\rho_\alpha(A_{w,a})$. Approximate
$\1_{(\theta,\infty)}(R)$ by polynomials $R p(R)$ with
$|p|\le 2/\theta$ on $[0,4]$. Use continuous transitions shrinking
to $\theta$ for the function
$x\mapsto \1_{(\theta,\infty)}(x)/x$, extended by zero near zero.
The resulting trace norm error tends to zero in mean, taking $n$ large
first. Indeed uniform errors of $p$ against a fixed transition cost at
most that error times $\operatorname{tr}R$, and the contribution near
the threshold tends to zero by the eigenvalue convergence and choice
of $\theta$. The exceptional orbit norm event is harmless for each
fixed polynomial by the input moments. For a self-adjoint kernel
difference $Q$,
\[
                 |Q(x,x')|
          \le \big(|Q|(x,x)|Q|(x',x')\big)^{1/2},
\]
with $|Q|$ the operator absolute value. Thus uniform marginals of
$x,x'$ suffice for the integrated $L^1$ error bound by the mean trace
norm, even on the diagonal. Higher moment bounds follow by the same
inequality and the domination of the positive kernels in absolute
operator value by a constant times $\rho_\alpha(F_w)$ on the bounded
norm event. Its diagonal is $\|F_w(x,\cdot)\|_2^2$. On the complement
use polynomial growth for each fixed approximation.

A positive power of $R$ is a chain of vertices $A_{w,a}$ with all
internal legs paired, and two external legs at its ends. Replace the
kernels by the polynomial approximations on both sides of the
identity. The refined identity applies to the chains, with the intact
slots unchanged. Each internal pair splits off, leaving exactly all
balanced groups on the external legs and intact slots containing $L$.
Conversely each of those groups gives a balanced group by adding the
independent pair diagonals. The full diagonal hypothesis permits using
the refined identity throughout. On both sides every argument of an
individual leg is uniform in its own group, so the kernel error bounds
apply. Passing to the limit and summing the orthogonal averages gives
the assertion for fixed $a$. Fixed translates were allowed on the
external legs throughout.

Next replace fixed $a$ by $a_n$. The threshold projectors differ by
an amount tending to zero in probability in operator norm as $n$
grows and then $a$ decreases. This follows from
\eqref{diffuse:trace}, Lemma~\ref{diffuse:product}, and separation at
$\theta$ in the limit. Their ranks are bounded, so the same holds in
trace norm. The preceding diagonal kernel bounds, now uniform by
\eqref{diffuse:marginaldom}, pass the orthogonal averages through this
limit. This proves the assertion with the full diagonal.

For arbitrary $L$, adjoining the full diagonal to $L$ preserves the
unweighted expectation by joint equivariance of the arrays. On the
right-hand side any balanced group containing $L$ but missing some of
that diagonal gives a negligible term. Indeed adjoin the diagonal there
too by equivariance. This gives a strict enlargement of a balanced group,
so an overlap by Lemma~\ref{diffuse:balance}. Its term tends to zero
by the two-list estimate and \eqref{diffuse:basis-bound}. In this use
the full-window uniformity follows also from monotonicity and
\eqref{diffuse:thin}. This proves the result.
\end{proof}

For $m=1$ we dispense with all names and keep $F$ itself as the sole
role input. It has all the estimates needed above and no nontrivial
further split of positive operator norm, by maximality. In fact a
positive operator norm on a two-part split is exactly a nonzero
pairing with a product on those parts in the Hilbert space limit.
The unweighted assertion in this case is the one already proved for
the normalized trajectories.

% --- diffuse4 ---
\chapter{Transporting the exposed coordinates}\label{diffuse:transport}

We verify the remaining hypotheses of Proposition~\ref{diffuse:weight}
for the bases of Section~\ref{diffuse:names}. The data available at the
two-mask zero cut are the arrays $A_0^G(U_\bullet u_w)$ for all the
original inputs in the list. We may include bounded data in
$B[M]\cap B[N]$. For normalized arrays $F_w=F_w^\circ$, we can compute
$A_0^G F_w$ from these data with a vanishing error in every fixed
integrated orbit $L^p$, using the estimator for the norm event in
Section~\ref{diffuse:localize}. This follows by H\"older and the fixed
norm bound for the cut operator in $L^p$. The same holds for one mask,
with the corresponding data and single field.

\section{Marginal spaces through zero cuts}

We first describe the reconstruction without naming bases. Work with
one normalized $F$ and one role. Write $J$ temporarily for the kernel
operator of $F$ with this role on the left, $R=JJ^*$. Let $A,B$ be
the normalized zero cuts on the role and its complement, respectively,
so that the cut kernel is $AJB^*$. This formula uses the real zero
operators. Allow $A'$ to be $A$ or the normalized charged cut on the
left, using complexifications when necessary.

\begin{lemma}\label{diffuse:mask-operator}
In the mask limits,
\begin{equation}\label{diffuse:compressed-marginal}
       (A'JB^*)(AJB^*)^*=A'RA^*+o(1)
\end{equation}
in operator norm in probability. Given the zero-cut input, one can
recover, to errors tending to zero in operator norm in probability,
the orthogonal projection onto the image by $A$ of each fixed space
\eqref{diffuse:spaces}. Its dimension is recovered with probability
tending to one, and $A$ is an approximate isometry there. These
assertions hold for the one-mask and two-mask zero cuts, including the
fixed insertions and deletions of Lemma~\ref{diffuse:isometry}.
\end{lemma}

\begin{proof}
All singular vectors of $J$ of singular value at least $\delta>0$
are contractions of $F$ by vectors of norm at most $1/\delta$,
on either side. They obey the thinning bounds
\eqref{diffuse:basis-bound} with this constant, using the whole
complementary group when appropriate. Their numbers are tight.
Consequently $B$ is asymptotically isometric on the leading right
subspace by Lemma~\ref{diffuse:isometry}, and $A,A'$ likewise on the
leading left subspace. Truncating $J$ at singular value $\delta$ costs
at most $\delta$ in operator norm there and the cut operators have
fixed bounded norms. Letting $\delta\downarrow0$ proves
\eqref{diffuse:compressed-marginal}.

For fixed $a>0$ we claim the regularization \eqref{diffuse:regularize}
computed from the cut kernel agrees to $o(1)$ in Hilbert norm with
the cut of $A_a$. Indeed, put $R_0=(AJB^*)(AJB^*)^*$. Then
\[
                  \psi_a(R_0)AJ-A\psi_a(R)J=o(1)
\]
in Hilbert--Schmidt norm. On the leading part of $J$ this follows
from \eqref{diffuse:compressed-marginal} with $A'=A$ and the Gram
matrix estimate for the leading eigenvectors of $R$. For detail,
replace $R$ by its leading part in operator norm. The resulting
$ARA^*$ acts on the images of the leading eigenvectors by the
eigenvalue matrix times their image Gram matrix. The latter tends
to the identity. Polynomial approximation on bounded spectral
intervals gives the assertion there. The error on $J$ from an operator
norm perturbation is bounded by that error times $\|J\|_{\rm HS}$.
On the part of $J$ of operator norm at most $\delta$, use
$\|\psi_a(R)\|_{\rm HS}\le(\operatorname{tr} R/a)^{1/2}$
and the corresponding bound for $R_0$. The resulting tail error is
$O(\delta/\sqrt a)$ on bounded norm sets. This proves the claim by
telescoping over the finitely many roles. Replacing the exact cut by
the input estimator makes a vanishing difference for fixed $a$,
by \eqref{diffuse:trace} and continuous functional calculus.

We can therefore estimate the cut of $A_{a_n}$ by first using a
sufficiently small fixed $a$, since the uncut difference tends to zero
in the successive $n,a$ limits by Lemma~\ref{diffuse:product} and
the cut norms are bounded. In applying
\eqref{diffuse:compressed-marginal} to the kernel of $A_{a_n}$, we
check the complementary side separately. If the decomposition has
several complementary factors, the operator on the complement is
$Q=\bigotimes_{\beta\ne\alpha}\psi_{a_n}(\rho_\beta(F))$. The
complementary marginal is at most $QJ^*JQ$. Although $Q$ may not
commute with $J^*J$, the required isometry on the leading right vectors
can be verified by the following approximation.

For fixed $a$, truncate the operators $\psi_a(\rho_\beta(F))$ on
the individual complementary factors to their leading spectral
spaces of fixed positive threshold. The operator norm errors tend to
zero with that threshold by the formula for $\psi_a$. On the product
of the selected finite spaces the cut $B$ is asymptotically isometric
because it is a tensor product of the corresponding single-role
cuts, each isometric there by Lemma~\ref{diffuse:isometry}. This
proves the necessary estimate on the right for $A_a$, and hence for
$A_{a_n}$ by the preceding Hilbert norm approximation. Concretely
the error in the two quadratic operator expressions in
\eqref{diffuse:compressed-marginal} is bounded by a fixed constant
times the kernel difference times the sum of their Hilbert norms.
On the selected left role \eqref{diffuse:marginaldom} directly gives
the contraction bound and approximate isometry on all leading spaces.

The marginal of the estimated cut is thus within vanishing operator
norm of $A\rho_\alpha(A_{a_n})A^*$. On the bounded leading
subspaces the same Gram matrix argument identifies its threshold
projection with the projection onto the $A$ image, up to $o(1)$.
Indeed one may discard eigenvalues below a fixed small $\delta$ at
cost at most $\|A\|^2\delta$ in operator norm, identify the finite part
using the polar isometry of $A$ there, and then let $\delta$ decrease.
Separation at $\theta$ in the limiting distribution gives the
projection conclusion by functional calculus, first outside an
arbitrarily small neighborhood of the threshold. Two orthogonal
projections at distance less than one have the same rank. This proves
the claim, also for the negligible exceptional norm events. All
estimates may use cut data only, by taking the auxiliary fixed
parameters in the order just specified and then a sufficiently slow
diagonal. The operations producing the estimated spaces commute with
translations of the argument.
\end{proof}

\section{The coupling and the charged estimator}

Use the two-mask reconstructed spaces from
Lemma~\ref{diffuse:mask-operator}. In each choose a uniform ordered
orthonormal basis, denoted $Y_i^0$ in the indexing of
Section~\ref{diffuse:names}, from independent auxiliary rotations.
For fixed rotations these are functions of the two-mask data. Align
the true basis with this basis as follows. On the event of equal
dimensions and invertibility use the polar isometry of the map
obtained by applying $A$ to the true space and projecting onto the
reconstructed space. Pull back the chosen basis by this isometry.
Otherwise use a separate uniform choice of the true basis.
Zero entries are used beyond each dimension. The true naming,
conditional on the sample and masks, has exactly its prescribed law.
In integrated orbit $L^2$ we have
\begin{equation}\label{diffuse:transported-name}
                        Y_i^0=A Y_i+o(1)
\end{equation}
by the lemma and boundedness of these norms. For one-mask comparisons
alone use the corresponding single-mask coupling.

We call a bounded weight \emph{recoverable} if it admits the
approximation in \ref{diffuse:criterion-W} of
Proposition~\ref{diffuse:weight} in this coupling. For example functions
of the zero-cut data and the transported names, with errors tending to
zero in $L^1$, give such approximations. We use bounded continuous
tests before taking limits. Indicator tests separated in the limiting
law and bounded measurable functions of limiting data are available by
bounded approximation on that law.

\begin{proposition}\label{diffuse:named-weight}
For the lists in Proposition~\ref{diffuse:named-unweighted},
\eqref{diffuse:weighted-identity} holds with every recoverable weight,
for every $L$.
\end{proposition}

\begin{proof}
We check the two array approximation conditions for the above coupling.
For one of the role spaces let $\widehat P^M$ be its reconstructed
single-mask image projection using $M$ only. The array
\[
                    \widehat P^M(A_0^{H_\alpha,N})^*Y_i^0
\]
approximates $A_0^{H_\alpha,M}Y_i$. Indeed the latter vectors for the
basis are asymptotically orthonormal on their space, and their further
images by $A_0^{H_\alpha,N}$ are the two-mask images, again
asymptotically orthonormal. Testing the displayed array against the
first list thus gives the required basis coefficients, by
\eqref{diffuse:transported-name}. The projection error is negligible
by Lemma~\ref{diffuse:mask-operator}. Divide by $|H_\alpha|^{1/2}$
for condition \ref{diffuse:criterion-zero}, and interchange $M,N$
for the other assertion. The estimator is $B[M]$-measurable for
fixed rotations because both the reconstructed single space and
the named double space are.

For a nonzero role charge $c$, let $A'=A_c^{H_\alpha}$ and put
\[
           J_0=AJB^*,\quad J_c=A'JB^*,\quad R_0=J_0J_0^*.
\]
The second kernel is precisely the normalized parent cut for the
nonzero charge $\widetilde c$ extending $c$ by zero on the other roles.
For $\varepsilon>0$ use the estimator
\begin{equation}\label{diffuse:resolve-charge}
                  J_cJ_0^*(R_0+\varepsilon I)^{-1}Y_i^0 .
\end{equation}
It agrees with $A_c^{H_\alpha}Y_i$ in integrated orbit $L^2$ up to
errors tending to zero as $\varepsilon\downarrow0$ after the mask limits.
Indeed for fixed $\varepsilon$ it agrees up to $o(1)$ with
$A'R(R+\varepsilon I)^{-1}Y_i$, by
\eqref{diffuse:compressed-marginal} and
\eqref{diffuse:transported-name}. To see this explicitly, truncate
$R$ in operator norm to finitely many leading eigenvalues. The Gram
matrix of their eigenvectors together with $Y_i$ is preserved by $A$
up to $o(1)$ since all are bounded contractions of $F$. For the finite
part approximate the inverse by polynomials on bounded spectral
intervals and use that Gram matrix at each multiplication. The omitted
operator errors tend to zero at fixed $\varepsilon$. Finally
$Y_i=Jb$ with $\|b\|_2\le\theta^{-1/2}$, so that
\[
   \|\varepsilon(R+\varepsilon I)^{-1}Y_i\|_2
       \le \sqrt{\varepsilon/\theta}.
\]
All convergence for fixed $\varepsilon$ passes from probability to
integrated squared error by the moment bounds on $\|F\|_2$ and the
bound on the inverse.

Use the estimated norm indicator from the two-mask data for the
normalization of both kernels in \eqref{diffuse:resolve-charge}.
This changes the result by $o(1)$ for fixed $\varepsilon$. Then,
after division by $|H_\alpha|$, the estimator has precisely the
form of \ref{diffuse:criterion-charge}, since $J_c$ occurs only
linearly and its other coefficients are in both fields. For each
fixed window they have all finite moments by the bounded inverse
and finite sums. For the intact normalized slots the two conditions
follow directly from Section~\ref{diffuse:localize}.

These integrated orbit error estimates also apply at arbitrary
prescribed arguments. Indeed at each fixed mask pair the joint law of
the true and estimated spaces and their coupled bases is equivariant
under the ordinary translations. The constructions of the spaces
commute with translations, the polar isometries intertwine them, and
the conditional uniform rotations give equivariance in law even with
any measurable initial choice of basis. The formulas for the estimators
commute with translations as well. Thus the mean squared error at any
argument equals the integrated orbit error at those masks. This reasoning
uses the coupling before multiplication by the weight. The field
measurability is used subsequently with the rotations fixed. Together
with Proposition~\ref{diffuse:named-unweighted} and
\eqref{diffuse:basis-bound}, this verifies all hypotheses of
Proposition~\ref{diffuse:weight}.
\end{proof}

\section{Approximating product contractions}\label{diffuse:contractions}

For one threshold $\theta$ let $P_\alpha$ project to the named space
\eqref{diffuse:spaces} at role $\alpha$. Write
\[
 H_\theta=(\bigotimes_\alpha P_\alpha) F
      =\sum_{\mathbf j} T_{\mathbf j}\prod_\alpha Y_{\alpha,j_\alpha},
 \qquad
 T_{\mathbf j}=\left\langle F,\bigotimes_\alpha
                                    Y_{\alpha,j_\alpha}\right\rangle .
\]
This is a finite expansion with a bounded number of terms at each
fixed threshold. All indices can be padded as above.

\begin{lemma}\label{diffuse:injective}
In probability, up to a vanishing error at fixed $\theta$,
\[
 \sup_{\|v_\alpha\|_2\le1}
 \left|\left\langle F-H_\theta,\bigotimes_\alpha v_\alpha
              \right\rangle\right|\le m\sqrt{\theta}.
\]
All coefficients $T_{\mathbf j}$ are bounded and recoverable. The
tensors $H_\theta$ have a coefficient of magnitude bounded below by
a fixed positive constant on an event of probability bounded below,
for some fixed $\theta$, in a subsequential law of the original test.
\end{lemma}

\begin{proof}
Along the almost sure subsequences of Lemma~\ref{diffuse:product}
the projections represent the threshold projections of
$\rho_\alpha(F_*)$. Testing against products first replaces $F$ by
$F_*$. The error of dropping one projection from the pairing on
$F_*$ is at most $\sqrt{\theta}$, since the corresponding marginal
on the discarded space has norm at most $\theta$. Telescope over
the roles. This argument bounds the supremum, since one can take
maximizers in every window. The almost sure subsequence criterion
proves the assertion in probability.

For recovery compute the pairing using the cut input and the
transported basis vectors. The cut of the product is the product of the
cuts, with the stated normalizations. The proof of
Lemma~\ref{diffuse:isometry} for a cross inner product needed the
thinning estimate only on the first argument, and a tight norm on
the second. Here the first is $F$, and both original arguments were
chosen before the masks, as ensured by the naming law. Thus the
pairings converge to the true ones in the mask limits. The errors of
the reconstructed bases are harmless by the product norm formula.
This works with the one-mask variants and the fixed mask changes as
well. Each original coefficient has absolute value at most two by
the exceptional norm convention.

Finally the product projection is nonzero with positive probability.
The product of its increasing threshold projections converges to it
in norm, so some fixed threshold retains positive norm with positive
probability. For detail, its finite squared norm is the sum of squares
of the coefficients, which along the almost sure subsequences
represents exactly the squared norm of the projected $F_*$. One can
also read this sum as a contraction of two copies of $F$ and one
projector kernel per role, so it has a limiting law by the
fixed-parameter approximations in
Proposition~\ref{diffuse:named-unweighted} and
Lemma~\ref{diffuse:linear-limit}. The finite bound on the number of
coefficients gives the conclusion.
\end{proof}

For any selected unit vectors $v_\alpha$ on the other roles consider
\begin{equation}\label{diffuse:contraction}
             g_j(t_j)=\E_{t_{-j}} F(t)
                               \prod_{\alpha\ne j} v_\alpha(t_\alpha).
\end{equation}
Vectors of norm at most one are allowed as well. They can depend on
the sample and the names. In the Hilbert space limit this is in the
support of $\rho_j(F_*)$ by the same product testing. It has no
further split of nonvanishing operator norm. It also satisfies
\eqref{diffuse:basis-bound} with constant one. Its approximation
obtained by substituting $H_\theta$ has orbit $L^2$ error at most
$m\sqrt\theta+o(1)$ in probability by the lemma, and the errors
vanish in integrated squared norm as $\theta$ decreases by uniform
integrability. The approximants are linear combinations of named
vectors with coefficients
\[
            T_{\mathbf i}\prod_{\alpha\ne j}
                         \langle Y_{\alpha,i_\alpha},v_\alpha\rangle .
\]
Suppose each $v_\alpha$ can be transported in the sense of
\eqref{diffuse:transported-name}, allowing errors tending to zero
in probability in orbit norm. The coefficients are recoverable by
the isometry estimate on $Y_{\alpha,i_\alpha}$ and the bounded norm
of $v_\alpha$. The combinations themselves transport to the cuts,
first at a fixed threshold. Sending the threshold down gives the same
transport for $g_j$, since the normalized cut maps have bounded norm.
This reasoning requires no directional uniformity of the product
$\bigotimes_\alpha v_\alpha$.

We detail how limiting identities will be used for these and subsequent
approximations. By a limiting law we mean a subsequential joint law of
the countable lists of scalar data, including norms, inner products,
the bounded tests being considered and the indicated evaluations.
Continuous tests on finitely many entries suffice. Bounded measurable
tests in this law are obtained by approximation in the law, using
uniform moment estimates for the factors against which they are tested.
Equivalently one can take these laws along a fixed ultrafilter, and
approximate them on subsequences for countable lists. All the
estimates used for passing approximations are in mean or in probability
on the original realizations. In particular variable choices made by
fixed deterministic finite approximations can be realized at every
word before taking any joint limit.

\begin{lemma}\label{diffuse:closure}
Consider real one-role arrays formed by bounded finite linear
combinations with recoverable coefficients from lists satisfying
\eqref{diffuse:weighted-identity} jointly for every recoverable weight,
including the named and intact arrays. Suppose their orbit norms are
bounded in the limit by a fixed $K$ and their norm powers are uniformly
integrable for each such fixed construction. Then
\eqref{diffuse:weighted-identity} continues to hold jointly for the
enlarged lists. For a constructed array $v$ on $H^{J_n}$, both the
integrated orbit moment of order $2q$ and the integrated moment at
zero have upper limit at most
\[
     K^{2q}\,\#\{C\le H^{2q}: C\ {\rm balanced}\}.
\]
The same bounds apply whenever the identity has been proved by a
direct construction with the same norm bounds. Hence limits in
integrated orbit $L^2$ of such constructions for fixed $K$ retain
the identities if the approximations are jointly equivariant in law
under translation of this role.
\end{lemma}

\begin{proof}
Expand the combinations and absorb the coefficient products into
the weight. For the estimates use $2q$ repetitions of the same
one-role array with the diagonal pattern, or the zero pattern,
and apply Lemma~\ref{diffuse:balance-bound} to the right-hand side.
Here each repeated occurrence is one slot. For the final assertion
joint equivariance of the approximations gives the same mean squared
error at every prescribed argument as in orbit norm. Interpolation
with the uniform higher moment estimates therefore passes every
fixed pattern integral against bounded weights by H\"older. Fixed
finite constructions may have moment bounds depending on their
description before the window limit. The stated upper limits are
uniform after that limit, which is the order needed for this
argument.
\end{proof}

In particular \eqref{diffuse:contraction} has the identities when its
ingredients have the stated transport and equivariance. Indeed its
approximants have orbit norm at most $\|F\|_2$ by orthogonal projection,
so that Lemma~\ref{diffuse:closure} applies. Equivariance means that
when the sample and names are translated, each $v_\alpha$ translates
by its own role shift. The other role shifts then disappear in
\eqref{diffuse:contraction} by a change of variables. On the trivial
splitting use $F$ itself for $g_1$ and the original weight identity.

% --- diffuse5 ---
\chapter[Quadratic rays]{Quadratic rays and the third uniformity norm}\label{diffuse:weyl}

We need an inverse statement with an $L^2$ hypothesis. We prove it for
finite abelian groups of bounded exponent, as this will dispose of all
the roles that are not vector spaces. The later use of its inverse
objects requires their linear geometry as well as the individual
correlations.

\section{Weyl operators}

Let $V$ be finite abelian of order $D$, and give $L^2(V)$ probability
normalization. Our complex inner products are linear in the first
argument. For $w=(a,b)\in V\oplus\widehat V$ define
\[
          W_w h(x)=e(b(x))h(x+a).
\]
Products of these unitaries are the Weyls of the sums of their indices
times scalar phases. The commutator pairing is
$[w,w']=b'(a)-b(a')$, a nondegenerate alternating pairing. The trace
of every nonidentity Weyl is zero. Thus the Weyls form an orthogonal
basis of matrices with squared Hilbert--Schmidt norm $D$.

Use $\perp_{\rm s}$ for the annihilator under this pairing. A subgroup
$L$ equal to $L^{\perp_{\rm s}}$ is called Lagrangian. It has order
$D$. A simultaneous unit eigenvector for the Weyls of such an $L$,
up to scalar phase, is called a pure ray. In a binary vector space
with real functions we use the real version throughout. Then we require
also that $b(a)=0$ on $L$, making these Weyls real involutions, and
take real eigenvectors up to sign. In the other cases we work over
$\C$ even for real input functions. Put
\[
              \alpha(g)=\max_R |\langle g,R\rangle|,
\]
where $R$ ranges over unit representatives of the pure rays. A
positive-overlap ray can be oriented by its normalized projection
of $g$, so the pairing is real and positive.

An isotropic subgroup is contained in a Lagrangian, by adjoining
elements of its annihilator until equality holds. For the real binary
convention let $B$ be the projection of the prescribed subgroup onto
translation coordinates. The prescribed modulations restricted to $B$
are well-defined for each $a\in B$ and give an alternating bilinear form
there. Complete the subgroup by taking all modulation extensions of
those prescribed restrictions at each $a\in B$. This is totally
singular, isotropic and of size $D$, as required. The same construction
with a symmetric pairing applies for general prime fields.

Each consistent joint eigenspace of an isotropic subgroup $S$ has
dimension $D/|S|$. Indeed dividing each Weyl by its prescribed
eigenvalue gives an ordinary representation on $S$ and its average is
the projection, whose trace is $D/|S|$. By simultaneous diagonalization
the eigenvectors of a Lagrangian thus give an orthonormal basis. The
Lagrangian of a pure ray is unique since every other stabilizing Weyl
must commute with it. If $B$ is its projection to the translation
coordinates, its subgroup of pure modulations is exactly $B^\perp$.
Their eigenconditions force the vector to be supported on one coset
of $B$. Translations by $B$ give constant absolute value
$[V:B]^{1/2}$ there. The phase on this coset has a bicharacter for
its second multiplicative differences, by the translation eigenconditions.

\section{The inverse statement}

\begin{lemma}\label{diffuse:additive}
Let $\Gamma$ be a set of size $m\ge1$ in a finite abelian group of
exponent at most $e_0$. If it has at least $\rho m^3$ ordered
quadruples with first minus second plus third minus fourth zero,
then at least $c m$ of its points are in one coset of a subgroup
of size at most $C m$, with $c>0,C<\infty$ depending only on
$\rho,e_0$.
\end{lemma}

\begin{proof}
For $r(s)=|\{(x,y)\in\Gamma^2:x-y=s\}|$ let
$D_0=\{s:r(s)\ge\rho m/2\}$. It has size at most $2m/\rho$, and
joining two copies of $\Gamma$ at differences in $D_0$ gives a
bipartite graph of density at least $\beta=\rho/2$, by the bound on
$\sum_s r(s)^2$. Call a left pair bad if it has fewer than
$\gamma m$ common neighbors, $\gamma=\beta^2/32$. The random
neighborhood $X$ of a uniform right vertex has
$\E|X|^2\ge\beta^2m^2$ and the expected number of bad ordered pairs
in $X$ is at most $\gamma m^2$. Fix $X$ for which its squared size
minus sixteen times this number is at least $\beta^2m^2/2$.
Removing vertices with at least $|X|/4$ bad partners leaves
$B$ of size at least $3|X|/4$. Each pair in $B$ has at least $|X|/2$
choices of an intermediate left vertex good with both, hence at least
$(|X|/2)(\gamma m)^2$ walks of length four between them. The four
successive signed differences lie in $D_0,-D_0,D_0,-D_0$, sum to the
difference of the endpoints and determine the walk given the first
vertex. Taking one pair per difference gives $|B-B|\le K|B|$ for
a constant $K$ depending on $\rho$.

Translate $B$ to contain zero. Choose nonempty $X\subset B$ minimizing
$r=|X-B|/|X|\le K$. For every finite $C$,
$|X-B+C|\le r|X+C|$. Indeed add the elements of $C$ one at a time.
On adding $c$ let $X'$ consist of $x$ for which $x+c$ was already
covered. The increase on the left is at most
$|X-B|-|X'-B|\le r(|X|-|X'|)$. Iteration gives
$|X-kB|\le K^k|X|$. The inequality
$|U-W||X|\le|X-U||X-W|$ follows by fixing one representation of
each difference and pairing with every $x\in X$. Thus
$|2B-2B|\le K^4 |B|$. Take a maximal disjoint family of translates
$t-B$ with $t\in 2B-B$, giving a set $T$ of at most $K^4$ indices.
It follows that $B+(B-B)\subset T+(B-B)$. Iteration gives
$\langle B\rangle\subset\langle T\rangle+(B-B)$, whence
$|\langle B\rangle|\le e_0^{K^4} K|B|$. Undo the translation.
\end{proof}

\begin{proposition}\label{diffuse:inverse}
For groups $V$ of exponent at most $e_0$,
$\|g\|_2\le B$ and $\|g\|_{U^3(V)}\ge\delta>0$ imply
$\alpha(g)\ge c(B,e_0,\delta)>0$, including the real binary
convention. Conversely $\alpha(g)\le\|g\|_{U^3(V)}\le\|g\|_2$.
\end{proposition}

\begin{proof}
Let $r(w)=|\langle g,W_wg\rangle|^2$. Parseval on the first
differences and the Fourier fourth-power formula give
\[
   \sum_w r(w)=D\|g\|_2^4,\qquad
   \sum_w r(w)^2=D\|g\|_{U^3(V)}^8 .
\]
Since $r\le\|g\|_2^4$, this gives the upper bound for $U^3$.
It also gives a threshold depending only on $B,\delta$ for which
the set $\Gamma$ of indices with $r$ above it has size comparable
to $D$. Choose unit phases $z_w$ so that
$S=\sum_{w\in\Gamma} z_w W_w$ has
$|\langle Sg,g\rangle|\ge c_1 D$. Thus
\[
     c_2 D^4 \le \operatorname{tr}\big((S^*S)^2\big)
        \le D\,|\{(w_1,w_2,w_3,w_4)\in\Gamma^4:
                         w_1-w_2+w_3-w_4=0\}|,
\]
by the trace rule. Lemma~\ref{diffuse:additive} supplies a coset
$z+H$ of size comparable to $D$ with a positive proportion in
$\Gamma$. All constants in this proof depend only on the displayed
parameters.

Put $g'=W_z g$. The average of
$|\langle g,W_hg'\rangle|^2$ over $h\in H$ is bounded below. The
positive operator obtained by averaging the rank-one matrices
$(W_hg')(W_hg')^*$ commutes with the Weyls in $H$, has trace at most
$B^2$ and has an eigenvalue bounded below. The corresponding nonzero
eigenspace has bounded dimension. For
$H_0=H\cap H^{\perp_{\rm s}}$, the restrictions of Weyls for distinct
cosets of $H_0$ in $H$ are orthogonal in the trace inner product on
that space. Indeed the cross term is multiplied by a nontrivial scalar
under some conjugation by a Weyl in $H$. Hence $[H:H_0]$ is bounded.
In the binary real case pass further to the kernel of $b(a)$ on $H_0$,
a linear condition there. Keep a coset of this resulting subgroup
with the lower bound on the average, absorbing its representative
into $g'$. Enlarge to a Lagrangian as above. This enlarges the size by
only a bounded factor and retains a positive lower bound. In a
simultaneous orthonormal eigenbasis the new average equals
\[
            \sum_R|\langle g,R\rangle|^2|\langle g',R\rangle|^2,
\]
since distinct eigenvalue lists have a nontrivial character as their
ratio. This gives the lower bound for $\alpha(g)$.

Finally fix a pure ray on a coset $x+B_0$. Multiplying by the coset
indicator is contractive in $U^3$ by its character expansion with
absolute coefficient sum one. On that coset the ray's phase does not
change the $U^3$ norm on multiplication, by its second differences.
The $U^3$ norm of a function extended by zero from the coset is
$[V:B_0]^{-1/2}$ times its norm there by counting the starting point
and three increments. The mean on the coset is bounded by that norm,
by the cube inequality. These facts give
$|\langle g,R\rangle|\le\|g\|_{U^3}$.
\end{proof}

\section{Consequences for a single role}\label{diffuse:non-elementary}

Consider a sequence of real arrays $g$ on $V=H^{J_n}$, with bounded
fourth norms, vanishing $d_{a,J_n}$ for all $a\ne0$ and vanishing
operator norm on every nontrivial direct split of $H$. These are
the conclusions for \eqref{diffuse:contraction} on the corresponding
bounded pieces and subsequences. We record the following consequences.

\begin{lemma}\label{diffuse:elementary}
Unless $H$ is elementary abelian of one prime, $\|g\|_{U^3}\to0$.
For $H=\F_p^h$, every pure ray of overlap bounded below has support of
bounded codimension. Let $L$ be a symmetric extension of its phase polar
to $V$ with the real binary polar alternating. For every $a\ne0$ in
$H$, the restriction of $L$ to
$a\F_p^{J_n}\times a\F_p^{J_n}$ has rank tending to infinity. For
each decomposition $H=H'\oplus H''$ with both parts nonzero the mixed
block of $L$ between their row spaces likewise has rank tending to
infinity.
\end{lemma}

\begin{proof}
Positive $U^3$ along a subsequence gives unit pure rays with overlap
bounded below. For support $x+B$ the overlap is at most
$\|g\|_4[V:B]^{-1/4}$ by H\"older, so the index is bounded. If $H$
has more than one Sylow factor, $B$ splits over them and the
bicharacter of the phase vanishes across distinct factors. Thus the
unit ray factors as a product, contradicting the small operator norm.
If $u\in H$ has order $p^\nu$, $\nu\ge2$, put $a=p^{\nu-1}u$ and
\[
               A=p^{\nu-1}(B\cap\langle u\rangle^{J_n}).
\]
Its index in $\langle a\rangle^{J_n}$ is at most $[V:B]$.
The bicharacter is trivial on $A\times A$ since $2\nu-2\ge\nu$.
On each coset of $A$ the ray is zero or a bounded multiple of a
character. Its pairing with $g$ is therefore bounded by a constant
times $d_A(g)$ by the Fourier maximum bound on each coset. This tends
to zero by the finite-index estimate, a contradiction.

In the elementary case the polar on the support direction extends
to a symmetric form on $V$, alternating in the real binary case,
by completion in a basis. Such forms are polars of quadratic functions
over $\F_p$, using half the diagonal evaluation for odd $p$, and the
upper triangular off-diagonal terms at $p=2$. Adding a linear function
and a constant gives the prescribed phase on the affine support up
to a scalar phase. If the indicated directional rank stayed bounded,
intersect the kernel of the restricted form with $B$ in that direction.
This gives a bounded-index subgroup on which the preceding coset
argument applies. If the mixed rank across a split stayed bounded,
the pure vector would have bounded matrix rank across that split.
Indeed the coset indicator is a sum of boundedly many characters and
the mixed quadratic term depends on boundedly many linear coordinates
on each side. The other factors are separate. A unit vector of matrix
rank at most $k$ has pairing bounded by $\sqrt k$ times the operator
norm of $g$, by singular value decomposition. This proves all assertions.
\end{proof}

For random arrays the lemma applies in probability when the fourth norms
are tight and all vanishing hypotheses hold in probability, by restricting
to bounded norms and taking deterministic sequences of any putative
failures. We use this convention also for the finite geometric arguments
below.

\section{Stabilizer subspaces at a prime}\label{diffuse:stabilizer}

From now on in discussions of a prime let $V=\F_p^N$,
$e_p(x)=\exp(2\pi\mathrm i x/p)$, and identify the dual with linear
forms over $\F_p$ using this character. At odd $p$ we can multiply
$W_{a,b}$ by $e_p(b(a)/2)$ so that the product multiplier is exactly
$e_p([w,w']/2)$ with the pairing now over $\F_p$. This convention does
not change eigenspaces. The pure rays are precisely
\begin{equation}\label{diffuse:pure}
         p^{c/2}\1_{x+B} e_p(Q)
\end{equation}
up to scalar phase, where $B$ has codimension $c$ and $Q$ is a
quadratic polynomial of degree at most two on the support. At
$p=2$ use real signs. One direction was proved in
Lemma~\ref{diffuse:elementary}. Conversely the derivative equations
on $B$ give the required stabilizing translations with modulations,
and adjoining $B^\perp$ as modulations makes a Lagrangian.

By a stabilizer code we mean a joint eigenspace of a specified
isotropic Weyl subspace $S$ of dimension $N-k$, totally singular at
$p=2$. We use $k$ for its number of free coordinates. Its orthogonal
projection is denoted $P_S$, the prescribed eigenvalues being understood.
For a pure ray $R$ with Lagrangian $L$,
\begin{equation}\label{diffuse:pure-projection}
  \|P_S R\|_2^2=
   \begin{cases}
     0 &\text{if the prescriptions disagree on }S\cap L,\\
     p^{-\dim S+\dim(S\cap L)}&\text{otherwise}.
   \end{cases}
\end{equation}
Indeed only the Weyls of $L$ have nonzero expectation on $R$, by
conjugating the others by a noncommuting stabilizer. Apply the
projection average. If the projection is nonzero it is a multiple of
a pure ray of stabilizer $S+(L\cap S^{\perp_{\rm s}})$, which has
dimension $N$ by the pairing of $S$ with $L$. Thus a ray outside the
code projects to zero or to a multiple of modulus at most $p^{-1/2}$
of a pure ray in it. A code with $k$ bounded has boundedly many pure
rays. Their Lagrangians are extensions of $S$ inside the
$2k$-dimensional quotient $S^{\perp_{\rm s}}/S$, and each has only
$p^k$ possible eigenvalue extensions.

The distance of two Lagrangians is $N-\dim(L\cap L')$. It satisfies
the triangle inequality. Any bounded finite number of pure rays at
bounded mutual distances lie in a common stabilizer code with bounded
$k$. Intersect their stabilizers and impose agreement of the
eigenvalues, costing at most one dimension for each ratio of
prescriptions. Conversely all rays of such a code are at bounded
distances. Between two codes with bounded $k$ and diverging distance
of reference Lagrangians, no pure ray has projections on both of norms
bounded below. This follows uniformly over rays from
\eqref{diffuse:pure-projection} and the triangle inequality.

We shall use the following elementary unitary operations, called
Clifford changes. They are invertible linear changes and translations
of the arguments, multiplication by quadratic phases and a unitary
Fourier transform on a single scalar coordinate, with signs allowed.
In the real binary convention all these operations are real. They
carry the Weyls to Weyls up to scalars, as is checked by conjugation.
They carry stabilizer codes to stabilizer codes. Every such code can
be taken by these operations to the functions of $k$ coordinates
tensored with the constant one on the other coordinates. Indeed take
the vertical stabilizer (pure modulations) by a linear change to
coordinate modulations, translate their forced coordinates to zero
and exchange those coordinates by Fourier. Before that exchange all
other stabilizers can be chosen trivial on these coordinates, by
commutation and subtraction of vertical elements. On the remaining
coordinates the translation projection is injective. Its modulations
prescribe symmetric rows, alternating at $p=2$, extendible to the
full space. Removing the corresponding quadratic and then a linear
phase makes the remaining equations translation invariance. A basis
change gives the claimed normal form. The pure rays in a code in
this form are precisely the pure rays on the $k$ coordinates tensored
with one. This follows from \eqref{diffuse:pure} or from the
symplectic quotient. In particular the maximum pure overlap of a code
vector can be computed inside the code by
\eqref{diffuse:pure-projection}.

We will also use a more concrete enlargement when a code with bounded
$k$ contains a ray of bounded support codimension. It is contained in a
space of the form
\begin{equation}\label{diffuse:chirp-code}
                  e_p(Q(x)) L^2(V/P),
               \qquad \operatorname{codim}P=O(1).
\end{equation}
Indeed the translation projection $P$ of its stabilizer has bounded
codimension by comparison with that ray. Take a linear section on
$P$ of the projection. As above, remove a quadratic and a linear
phase to convert the eigenconditions of the section to invariance
under $P$. The enlarged space is itself a stabilizer code. Two
quadratics on the full space with polar difference of bounded rank
differ by a function of boundedly many linear forms, since on the
radical their difference has linear restriction up to a constant.
It follows that two bounded-support-codimension rays are at bounded
distance exactly when the polars of extensions of their phases
differ by bounded rank. In one direction enlarge their common code
as above, and in the other include the two support conditions and the
linear forms for the difference in a common quotient. Changing an
extension affects rank by at most twice the support codimension.

% --- diffuse6 ---
\chapter{Averages over orthogonal graphs}\label{diffuse:graph}

In this chapter $p$ is prime, $V=\F_p^N$, and we use the real convention
at $p=2$. The maximum pure overlap $\alpha$ was defined in
Chapter~\ref{diffuse:weyl}. We will use a family of contractions of
tensor powers that can approximate a maximizing pure direction without
choosing one ray from a tie.

\section{Graphs and standard subspaces}

Put
\[
 \mathcal O_t=\{O\in {\rm GL}_t(\F_p):O^\top O=I,\ O\mathbf1=\mathbf1\},
\]
\[
 \Pi_t=|\mathcal O_t|^{-1}\sum_{O\in\mathcal O_t} U_O,
 \qquad a_t(g)=\|\Pi_t g^{\otimes t}\|_2 ,
\]
where $\mathbf1$ is the all-ones vector and $(U_Ov)(x)=v(Ox)$
acts on $t$ vector arguments. Set $a_0=1$. The operator $\Pi_t$ is an
orthogonal projection. The graph $(x,Ox)$ on $2t$ scalar slots has
dimension $t$, contains $\mathbf1$ and is isotropic for the signed
pairing with $t$ plus and $t$ minus signs. Call any subspace with these
three properties standard. Its signed orthogonal complement is itself.
If $C$ is standard, write
\[
  S_C(g;\pm)=\E_{x\in C^N}
       \prod_{i=1}^t g(x_i)\prod_{i=t+1}^{2t}\overline{g(x_i)} .
\]
The coordinate groups may be $H=\F_p^h$ on a set of ordinary rows, by
reading the $h$ scalar coordinates of a row together. In that formulation
the lifted subgroup on the $H$ slots is balanced. Indeed an overlap
on the vector slots would give a nonzero signed inner product between
two scalar columns by selecting component entries nonzero at the common
slot. The same argument works for the dual, obtained by changing signs.
Thus Lemma~\ref{diffuse:balance-bound} applies. The signed average with
any list of input functions is unchanged by a common Clifford change.
For linear and affine changes this uses $\mathbf1\in C$. Quadratic
phases cancel by isotropy, and a scalar coordinate Fourier exchange
imposes exactly $C$ again by signed orthogonality with the same
normalization. The associated punctured average is equivariant, as
seen by pairing with an arbitrary last input.

The average of $S_C(g;\pm)$ over graph subspaces is $a_t(g)^2$.
For every unit pure ray $R$, $R^{\otimes t}$ is fixed by $\Pi_t$.
The support constraints are preserved by the pointed linear
substitution and the quadratic phases by the orthogonal condition.
In particular
\begin{equation}\label{diffuse:graph-lower}
                \alpha(g)^t\le a_t(g)\le\|g\|_2^t .
\end{equation}

\begin{lemma}\label{diffuse:standard-count}
The number $N_t$ of standard subspaces is
\[
       N_t=\begin{cases}
           \displaystyle\prod_{j=1}^{t-1}(1+2^j)&p=2,\\[3pt]
           \displaystyle\prod_{j=0}^{t-2}(1+p^j)&p\ \mathrm{odd}.
            \end{cases}
\]
The graph subspaces have proportion bounded below by a positive
constant depending only on $p$. For any fixed allowable $r$-space
independent of $\mathbf1$, the proportion of standard subspaces
containing it is $N_{t-r}/N_t$.
\end{lemma}

\begin{proof}
Take the quotient of $\mathbf1^\perp$ by $\mathbf1$ for the signed
form. In the binary case this is symplectic of dimension $2t-2$.
Counting Lagrangians with a marked nonzero vector and reducing by it
gives the successive factors $1+2^j$. At odd $p$ the form is split,
since the diagonal is a maximal isotropic space. In a split dimension
$2j$ the number of nonzero isotropic vectors is
$(p^j-1)(1+p^{j-1})$ by counting $x\cdot y=0$. Each isotropic line
reduces the dimension by two and leaves a split quotient, giving the
other formula by the same counting. To recall the elementary form
facts, over $\F_p$ for odd $p$ a nondegenerate form in dimension at
least three has a nonzero isotropic vector. Diagonalize and solve on
three coordinates with the third fixed nonzero, using that two
translated scaled square sets of size $(p+1)/2$ intersect. Split off a
hyperbolic pair at an isotropic vector and repeat. The final binary
form is split precisely when the negative of its determinant is a
square. Thus a form in dimension $2j$ is split exactly when its
determinant times $(-1)^j$ is a square. This also proves the assertion
about reduction by an isotropic line. Reduction by the given $r$-space
in the initial quotient proves the last count.

For the graph fraction it suffices to lower bound $|\mathcal O_t|$.
At odd $p$ a nondegenerate symmetric form in dimension $j$ has at
least $c_p p^{j(j-1)/2}$ isometries. Its orbit has size at most
$p^{j(j+1)/2}$ among symmetric matrices, whereas
$|{\rm GL}_j(\F_p)|\ge c_p p^{j^2}$ by the ordered basis count. If
$\mathbf1$ is nonisotropic, use its orthogonal complement. If it is
isotropic, take an isotropic partner $v$ with $v\cdot\mathbf1=1$
and put $W=\langle v,\mathbf1\rangle^\perp$. Besides the isometries
on $W$, use the $p^{t-2}$ maps fixing $\mathbf1$ and sending
\[
  v\mapsto v+w-\tfrac12(w\cdot w)\mathbf1,\qquad
  x\mapsto x-(w\cdot x)\mathbf1\quad (x\in W),\qquad w\in W .
\]
They preserve the form and have distinct images of $v$. This gives
$|\mathcal O_t|\ge c_p p^{(t-1)(t-2)/2}$.

At $p=2$ all isometries fix the characteristic vector $\mathbf1$.
For odd $t$ its complement is nondegenerate alternating. For even $t$
take $v\cdot\mathbf1=1$ and $W$ as above. Now $W$ is nondegenerate
alternating and we have the additional maps
\[
            v\mapsto v+w+a\mathbf1,\qquad
            x\mapsto x+(w\cdot x)\mathbf1 ,
               \qquad w\in W,\quad a\in\F_2 .
\]
The alternating isometry group in dimension $j$ has size at least
$c\,2^{j(j+1)/2}$, using the same orbit bound with alternating
matrices. Thus $|\mathcal O_t|\ge c\,2^{t(t-1)/2}$. In both cases
the formulas for $N_t$ are bounded above by a constant times the
same powers, since $\prod_{j\ge1}(1+p^{-j})<\infty$.
\end{proof}

\section{The fixed-dimensional limit}

\begin{lemma}\label{diffuse:fixed-graph}
For a fixed $V$ and every $g\in L^2(V)$,
\[
                     \lim_{t\to\infty}a_t(g)^{1/t}=\alpha(g).
\]
\end{lemma}

\begin{proof}
We show that the sum of the standard scores dominates the graph sum.
For a standard $C$ let $R,S$ be its subspaces supported respectively
on the first and last $t$ slots. Both are isotropic for the ordinary
dot product, perpendicular to $\mathbf1$. The projections of $C$ are
$R^\perp,S^\perp$ by signed self-duality, so $\dim R=\dim S$ by
counting the fibers. The relation between these two spaces modulo
$R,S$ is the graph of an isometry
\[
       R^\perp/R\ \longrightarrow\ S^\perp/S
\]
sending the class of $\mathbf1$ to that of $\mathbf1$. Conversely every
such pair and isometry gives exactly one standard subspace. Group the
possible $R$ by isomorphism type of their pointed quotients and identify
those of one type with a common model. On each $R^\perp$ sum the
tensor $g^{\otimes t}$ along the fibers to that quotient in each scalar
coordinate, using counting coordinates and dividing each original
factor by $\sqrt{|V|}$. This defines a vector $v_R$ on the model
quotient to the power $N$. The score for a relation is the counting
inner product of $v_R$ with a permutation of $v_S$ by the corresponding
model isometry. Indeed the total factor is $|V|^{-t}=|C|^{-N}$.
Summing over all such isometries and $R,S$ gives the group order
times the squared norm of the invariant projection of $\sum_R v_R$.
This is nonnegative. The zero-kernel type gives the graph sum, proving
the domination.

For the full sum there is an elementary formula. Take a uniform pure
ray $P$ on $V$ and any fixed pure ray $P_0$. Then
\begin{equation}\label{diffuse:ray-moment}
     \frac{1}{N_t}\sum_{C\ {\rm standard}} S_C(g;\pm)
          =\frac{\E_P|\langle g,P\rangle|^{2t}}
                       {\E_P|\langle P_0,P\rangle|^{2t}} .
\end{equation}
For verification fix the $2t$ arguments and let the span of their
coordinate columns and $\mathbf1$ have dimension $\ell+1$. Their
affine span has dimension $\ell$. On the right, averaging the phases
on any affine support containing the points gives zero unless the
column span is isotropic. This follows by averaging separately over
linear and quadratic coefficients in affine coordinates of the support,
including off-diagonal coefficients at $p=2$, where a square equals
the coordinate. In the isotropic case the left side counts
$N_{t-\ell}$ codes. Put $\nu=0$ for $p=2$ and $\nu=1$ otherwise.
On a support of dimension $j$ there are $p^{j(j+1+2\nu)/2}$ phases
modulo constants. Thus up to a common scalar the weight on the right is
\begin{align*}
 &\sum_{j=\ell}^N \genfrac{[}{]}{0pt}{}{N-\ell}{j-\ell}_p\,
              p^{j(j+1+2\nu)/2+(N-j)t}  \\
 &\hspace{10mm}=
      p^{\ell(\ell+1+2\nu)/2+(N-\ell)t}
        \prod_{j=\ell+1}^N(1+p^{j+\nu-t}).
\end{align*}
Here $\smash{\genfrac{[}{]}{0pt}{}{n}{j}_p}$ counts the $j$-subspaces in dimension $n$.
The equality follows by expanding
$\prod_{i=0}^{n-1}(1+zp^i)
=\sum_j \genfrac{[}{]}{0pt}{}{n}{j}_p p^{j(j-1)/2}z^j$,
itself immediate by induction counting subspaces in a hyperplane
or meeting it in codimension one. The ratio of the displayed weight
to its value at $\ell=0$ is $N_{t-\ell}/N_t$. This proves
proportionality. At $g=P_0$ every score is one, by Clifford invariance
and the normal form of a pure ray. This proves
\eqref{diffuse:ray-moment}.

By Lemma~\ref{diffuse:standard-count} and domination, $a_t(g)^2$
is at most a fixed multiple of \eqref{diffuse:ray-moment}. For fixed
$V$ there are finitely many rays, so taking $2t$-th roots and using
\eqref{diffuse:graph-lower} proves the result.
\end{proof}

\section{The order of limits}

The following assertion uses $t$ tending to infinity \emph{after} the
ambient dimensions. This is the form needed for the random arrays.

\begin{proposition}\label{diffuse:graph-limit}
Take the Hilbert space limit along an ultrafilter of the spaces
$L^2(V)$ at a fixed prime. Define $\alpha(g)$ and $a_t(g)$ by the
limits of the finite quantities for any bounded representatives.
Then
\begin{equation}\label{diffuse:graph-asymptotic}
                    \lim_{t\to\infty}a_t(g)^{1/t}=\alpha(g).
\end{equation}
\end{proposition}

\begin{proof}
At fixed $t$ the quantities are uniformly continuous on bounded
balls, so the limits are well-defined. The pure sequences, meaning unit vectors
represented by pure rays with arbitrary allowed scalar phases, split
into classes by bounded Lagrangian distance along the ultrafilter.
Different classes span orthogonal closed spaces by
\eqref{diffuse:pure-projection}. The orthogonal complement of their
joint span has $\alpha=0$ by taking finite maximizers, so has $U^3$
norm zero by Proposition~\ref{diffuse:inverse}.

For a graph code draw its bipartite graph from the nonzero entries of
$O$. Every connected component is square, since its rows and columns
are independent. It defines its own pointed orthogonal map. A row or
column of weight one is isolated with its partner, by orthogonality.
The graph score factors over these connected components. We record two
vanishing facts.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
A component larger than a pair gives zero in the limit if any input
has vanishing $U^3$, with only $L^2$ bounds on the other factors.
Indeed take that input on the first side, replacing $O$ by its inverse
if necessary, and normalize nonzero inputs to unit norm when their
norms stay bounded below. The graph score is an overlap of a product
vector, transported by the coordinate permutation induced by $O$,
with an output product vector. The one-coordinate density matrix at
an output $j$ is obtained by tracing the rank-one matrix of the
transported vector over all other output coordinates. Its squared
Hilbert--Schmidt norm is
\begin{equation}\label{diffuse:marginal-purity}
   |V|^{-1}\sum_{a,b}
     \prod_{i:O_{ji}\ne0}
         |\langle g_i,W_{O_{ji}a,O_{ji}b}g_i\rangle|^2.
\end{equation}
This follows by expanding in the orthogonal Weyl basis. Conjugating
the one-coordinate Weyl back to the input gives precisely the indicated
tensor product since $O^{-1}=O^\top$. Choose $j$ incident with the
null input and at least one more. The expression tends to zero by
Cauchy--Schwarz on those two factors, the fourth-power identity in
Proposition~\ref{diffuse:inverse} and the unit bounds on the others.
The squared product overlap is at most the largest eigenvalue of the
density matrix, hence tends to zero.
\item
On pure sequences a component with slots from two different classes
gives zero. For each edge $j,i$, the obstruction map from the
transported input Lagrangian into the quotient by the output
Lagrangian has rank at least the distance of the two Lagrangians
at $i,j$. Indeed restrict the map to slot $i$ and project to slot
$j$, where it is multiplication on both Weyl coordinates by the
nonzero scalar $O_{ji}$ followed by passage to the quotient.
The squared product overlap is at most $p$ to the negative of this
rank by \eqref{diffuse:pure-projection}. In a connected component
of two or more classes some edge has diverging distance. The
conclusion extends by multilinear continuity to the closed class
spaces.
\end{enumerate}

A vector in the orthogonal residual can contribute only on disjoint
pairs, by (i). These are permutation matrices, so the fraction is at
most $t!/|\mathcal O_t|$, whose $2t$-th root tends to zero. For a
finite sum within a single class, use a common bounded-dimensional
stabilizer code and its Clifford normal form. In this form the
remaining finite vector can be taken to have a fixed dimension and
converges along the ultrafilter. The graph averages are unchanged by
the common Clifford transformation and adjoining constant coordinates.
The same holds for $\alpha$ by \eqref{diffuse:pure-projection}.
Thus Lemma~\ref{diffuse:fixed-graph} gives
\eqref{diffuse:graph-asymptotic} for this sum.

Next let $g=\sum_{i=1}^l g_i$ be a sum of such finite vectors of
different classes. By (ii) the only surviving assignments of slots
to classes are unions of components. Each class therefore has the
same number $t_i$ on each side, and the graph decomposes into
independent pointed orthogonal maps on the classes. Conversely every
such decomposition is counted. Consequently, with the empty factor
interpreted as one,
\[
 |\mathcal O_t|a_t(g)^2
   =\sum_{t_1+\dots+t_l=t}
      \binom{t}{t_1,\ldots,t_l}^{\!2}
          \prod_i|\mathcal O_{t_i}|\,a_{t_i}(g_i)^2 .
\]
The ratio $\prod_i|\mathcal O_{t_i}|/|\mathcal O_t|$ is at most
$C_{p,l}p^{-\sum_{i<j}t_it_j}$ by
Lemma~\ref{diffuse:standard-count} and its proof. Put
$u=t-\max_i t_i$. Then $\sum_{i<j}t_it_j\ge ut/l$, and at each $u$
there are at most $l(tl)^{2u}$ assignments. Bound the largest
factor $a_{t-u}(g_i)$ by
$(\max_i\alpha(g_i)+\eps)^{t-u}$ for large $t$, and all remaining
$a$ factors by the corresponding powers of a fixed constant. Summing
the geometric upper bound in $u$ and taking $2t$-th roots gives an
upper limit at most $\max_i\alpha(g_i)+\eps$. The largest pure
overlap of the sum is $\max_i\alpha(g_i)$ by orthogonality against
other classes, giving the result.

Finally the upper exponential rate is subadditive. Indeed the
invariance of $\Pi_t$ under the embedded group on any chosen $j$
positions and on their complement gives
\[
        a_t(g+h)\le\sum_{j=0}^t \binom tj a_j(g)a_{t-j}(h).
\]
Project the two groups of tensor factors separately before applying
$\Pi_t$ to see this. Bound each sequence by a fixed constant times
the corresponding power of a number greater than its upper
exponential rate. This proves subadditivity of
$\limsup_t a_t^{1/t}$. That rate is bounded by the Hilbert norm by
\eqref{diffuse:graph-lower}. Approximation by finitely many finite
class sums together with the orthogonal residual, and the
$1$-Lipschitz property of $\alpha$, prove the upper bound for every
$g$. The lower bound follows from \eqref{diffuse:graph-lower}.
\end{proof}

% --- diffuse7 ---
\chapter{Extracting a pure direction}\label{diffuse:extraction}

We construct a real probe from a real array $g$ on the elementary
role $H=\F_p^h$. We keep the full prime space $V=H^{J_n}$ for the
Weyl and Clifford operations. We first work in a finite window with
$\alpha(g)\ge\delta>0$ and $\|g\|_2\le B$. These bounds will later
be imposed on an event. The key approximation will use only punctured
graph averages with a rigidity property.

\section{A projection estimate}

For $t\ge1$ define
\[
     \xi_t=\frac{\Pi_t g^{\otimes t}}{a_t(g)},\qquad
     w_t=\frac{1}{a_{t-1}(g)}
       \big(\langle g|^{\otimes(t-1)}\otimes I\big)\xi_t .
\]
The last notation denotes contraction against $t-1$ copies of $g$.
The vectors $w_t$ are real since $g$ is real. The embedded invariance
on the first $t-1$ coordinates permits replacing the contracting
tensor, including its normalization, by $\xi_{t-1}$. Thus
\begin{equation}\label{diffuse:ratio}
              \|w_t\|_2\le1,\qquad
              \langle w_t,g\rangle=\frac{a_t(g)}{a_{t-1}(g)}.
\end{equation}
Equivalently $w_t$ is the average over graphs of their punctured
products of $2t-1$ copies of $g$, divided by $a_t(g)a_{t-1}(g)$.
The puncture at the root means the conditional average over the graph
given that coordinate. The coordinate is uniform before conditioning.
For complex inputs the conjugation signs in this interpretation
are those of the graph score with the root paired against the output.

Let $\mathcal P$ be the convex hull, over the reals, of the unit pure
vectors with all allowed scalar phases. It contains zero. We use
complex Hilbert spaces as real spaces when taking convex hulls at
odd primes.

\begin{lemma}\label{diffuse:occupancy}
Uniformly in the dimension and in $g$ as above,
$\operatorname{dist}(w_t,\mathcal P)\to0$ as $t\to\infty$. Hence
$\overline w_T=T^{-1}\sum_{t=1}^T w_t$ has distance tending to zero
from $\mathcal P$ and
\[
               \langle\overline w_T,g\rangle
                         =\alpha(g)+o(1)
\]
uniformly.
\end{lemma}

\begin{proof}
Fix any unit vector $v$. Apply in each of the $t$ tensor coordinates
the two orthogonal projections onto $v$ and its complement. The
squared norms of the $2^t$ projected pieces of the unit vector $\xi_t$
give a probability distribution. Let $Z$ be the number of coordinates
in which the projection onto $v$ occurs. Permutation symmetry and the
invariance under the embedded group on any $j$ coordinates give
\[
    \E\frac{(Z)_j}{(t)_j}
       =\|(\langle v|^{\otimes j}\otimes I)\xi_t\|_2^2
       \le a_j(v)^2,\qquad j\le t ,
\]
where $(z)_j$ is the falling factorial. The inequality follows by
projecting $v^{\otimes j}$ to the embedded invariant space before
contracting. Also $|\langle w_t,v\rangle|^2\le\E Z/t$ by the unit
contraction on the other coordinates. Sampling with replacement
instead changes the probability of $j$ successes by at most
$\binom j2/t$. Jensen gives
\begin{equation}\label{diffuse:w-bound}
   |\langle w_t,v\rangle|^2
      \le \left(a_j(v)^2+\binom j2/t\right)^{1/j}.
\end{equation}
If the distance assertion failed, choose a sequence of failures with
$t\to\infty$ and separating unit vectors $v$ such that
$\Re\langle w_t,v\rangle\ge\alpha(v)+\eps$ for a fixed $\eps>0$,
since the support function of $\mathcal P$ is $\alpha$. Pass to the
Hilbert space limit along this sequence. For each fixed $j$ the
bound \eqref{diffuse:w-bound} applies, and sending $j$ to infinity
now contradicts Proposition~\ref{diffuse:graph-limit}. This also
works on bounded dimensions. The upper bound for the mean pairing
follows. Its lower bound is exact by \eqref{diffuse:ratio} and the
arithmetic-geometric mean inequality, since
$a_T(g)^{1/T}\ge\alpha(g)$.
\end{proof}

\section{Rigid punctures}

For a standard subspace $C$ on $2t$ scalar slots puncture the designated
root. Write $K$ for its shortening, meaning the subspace of child
tuples obtained with root zero. The child signs are $\epsilon_i$.
The puncture is \emph{rigid} if every relation
\begin{equation}\label{diffuse:rigidity}
                 \sum_i \lambda_i k_i k'_i=0
                         \qquad(k,k'\in K)
\end{equation}
has $(\lambda_i)$ proportional to $(\epsilon_i)$. We shall keep only
graph subspaces for which the puncture is rigid and the original
subspace has no nonzero word of weight at most four. The weight of a
word is the number of its nonzero coordinates.

\begin{lemma}\label{diffuse:rigid-count}
For every $A>0$ there is a constant $s_0\ge4$ such that, except for
a proportion at most $p^{-At}$ of graph subspaces for all large $t$,
a nonrigid puncture implies the presence of a nonzero word of weight
at most $s_0$.
\end{lemma}

\begin{proof}
Put $b=t-1$, $N'=2b+1$. Under the uniform law on standard subspaces,
$K$ is uniform among the maximal isotropic $b$-spaces in the orthogonal
complement of $\mathbf1$ for the signed form on the $N'$ children.
Indeed recover the original subspace by adjoining the full
$\mathbf1$ including the root. That complement is split at odd $p$
and symplectic at $p=2$. To bound an exceptional probability we can
use the unrestricted count of isotropic $b$-spaces in the odd
dimension $2b+1$, at cost at most $C_p p^b$. The unrestricted count
is $\prod_{j=1}^b(1+p^j)$. For $p=2$ this is the symplectic count
on the complement of the characteristic vector. At odd $p$ the
space splits into $b$ hyperbolic pairs and a nonsingular line. The
number of zero-norm vectors, including zero, is $p^{2b}$ by counting
solutions of $x\cdot y+az^2=0$, $a\ne0$. The usual count with a
marked isotropic nonzero vector and passage to its quotient gives
the product. The cost now follows by Lemma~\ref{diffuse:standard-count}.
The additional conditioning to a graph costs only a constant.

Given a nontrivial relation, subtract the signed relation times the
most frequent value of $\lambda_i/\epsilon_i$. The resulting nonempty
support $I$ has size $s\le(1-1/p)N'$. The projection of $K$ onto $I$
is totally isotropic for a nondegenerate diagonal form there, hence has
dimension at most $\lfloor s/2\rfloor$. Therefore the part $R$ of $K$
supported on the complement has dimension exactly
$r=b-\lfloor s/2\rfloor=\lfloor (N'-s)/2\rfloor$, by the complementary
isotropy bound. For each fixed $I$ there are at most
$C_p p^{r(r+1)/2}$ choices of $R$ by the preceding counts, including
the even-dimensional count of Lemma~\ref{diffuse:standard-count}
before the reduction by $\mathbf1$. In even binary dimension $2r$
the characteristic vector is isotropic and in every isotropic
$r$-space, and the quotient of its complement by it gives the
symplectic count in dimension $2r-2$. A fixed $R$ has at most
$\prod_{j=1}^{b-r}(1+p^j)$ extensions to an unrestricted isotropic
$b$-space, by the quotient count. The proportion for this $I$ is
therefore at most
\[
                        C_p p^{b-r(b-r)}.
\]
Since $r\ge N'/(2p)-1$, a union bound over the at most $2^{N'}$
possible $I$ makes the proportion for $s\ge s_0$ at most $p^{-At}$
by choosing $s_0$ sufficiently large. For $s<s_0$, the projection
of $C$ onto the complementary child positions lies in $R^\perp$
there. Its kernel has dimension at least
$t-(N'-s-r)=\lceil s/2\rceil>0$. This gives a word supported on
$I$ together with the root, of weight at most $s_0$.
\end{proof}

The denominator in $w_t$ can be exponentially small. We need a bound
on the contribution of the small words stronger than their raw
probability estimate.

\begin{lemma}\label{diffuse:erase-small}
On the event $\alpha(g)\ge\delta$, $\|g\|_2\le B$ there are approximants
to $w_t$ using just the retained punctures, with the same denominator
and with a scalar gate depending only on $\alpha(g)$, the bound event,
and the $a_j(g)$. For random $g$ the mean squared orbit error tends to
zero, first in the limit of the windows and then as $t\to\infty$.
The orbit norms of the approximants are at most $1+o(1)$ uniformly.
The scalar comparisons in the extra gate can be taken at continuity
points of the limiting laws.
\end{lemma}

\begin{proof}
Use $B\ge1$ and take $A$ so large that
$p^{-At}(B/\delta)^{2t-1}\to0$. Every individual punctured product
has norm at most $B^{2t-1}$ by pairing with a final unit test and
Lemma~\ref{diffuse:balance-bound}. The denominator is at least
$\delta^{2t-1}$. By Lemma~\ref{diffuse:rigid-count} we may thus
discard the exceptional nonrigid graphs without a small word.
Discard all graphs with a nonzero word of weight at most $s_0$ as
well, with the following estimate.

For each fixed $r$ only polynomially many $r$-spaces $V'$ are spanned
by such words, as one can take a basis of them. They are independent
of $\mathbf1$ for large $t$, since their union of supports has size
at most $rs_0$. Each has graph containment probability at most
$C_{p,r}p^{-rt}$ by Lemma~\ref{diffuse:standard-count}. On the poset
of nonzero spaces spanned by such words choose coefficients
$c(V')$ recursively so the sum over the nonzero spaces contained in
any one of them is one. Thus the indicator of containing a small word
is the sum of $c(V')\1_{\{V'\subset C\}}$. In every fixed dimension
the coefficients are bounded by a constant depending only on $p$ and
the dimension, since the lower ideal has bounded size. Truncate to
dimensions less than a large fixed $R$. The error is bounded by a
polynomial in $t$ times the indicator of containing $R$ independent
small words, hence negligible after the normalization by choosing
$R$ with $p^{-R}(B/\delta)^2<1$.

For $1\le r<R$, fix $V'$ and include also the root in the marked
positions of its support. Let $u,v$ be the numbers of marked positions
on the two sides. Conditional on containing $V'$, the graph law is
invariant under left and right multiplication by the pointed
orthogonal groups on the untouched positions of each side. These
multiplications fix the conditions defining the event. Thus against
any final unit root test the conditional expected punctured score
has absolute value at most
\[
              B^{u+v-1} a_{t-u}(g)a_{t-v}(g).
\]
Indeed average independently on the two untouched tensor lists before
applying the unitary permutation given by the graph. In addition to
the activation, require all the finitely many ratios
\[
           \frac{a_{t-u}(g)a_{t-v}(g)}
                       {a_t(g)a_{t-1}(g)}
\]
for these bounded $u,v$ to be at most $p^{t/3}$, or continuity
thresholds between this and $2p^{t/3}$. On this event the normalized
contribution is bounded by a polynomial in $t$ times $p^{-2t/3}$,
including the containment probabilities and the finite sum over
dimensions. The estimate is uniform in the root test. This proves
the norm and error assertions where the gate holds.

On failure put the approximant zero. To check the probability cost,
take the joint limiting distribution of the bounded profiles
$(\alpha(g),\|g\|_2,(a_j(g))_{j\ge1})$ on the activation.
Every point of its support is realized as a coordinatewise limit on
a deterministic sequence of windows and samples by selecting in
successively smaller finite-coordinate neighborhoods. Proposition~%
\ref{diffuse:graph-limit} therefore gives $a_j^{1/j}\to\alpha$
at every such profile. Since $\alpha\ge\delta$, the displayed ratios
are $p^{o(t)}$ pointwise for the finitely many $u,v$. Dominated
convergence gives the desired vanishing probability in the indicated
order. Use \eqref{diffuse:ratio} on the discarded event.
\end{proof}

\section{Finite sets of near maximizers}

For $p^{-1/2}<\tau<1$ let $\mathcal P_\tau(g)$ consist of all pure
rays with overlap at least $\tau\alpha(g)$, oriented by $g$. We use
this set only with $\alpha(g)$ bounded below.

\begin{lemma}\label{diffuse:near-max}
For $\alpha(g)\ge\delta$, $\|g\|_2\le B$ and $\tau$ in a compact
subinterval of $(p^{-1/2},1)$ the number of rays in
$\mathcal P_\tau(g)$ is bounded independently of dimension.
For such $g$ any vector $w$ at distance $o(1)$ from $\mathcal P$
with $\Re\langle w,g\rangle=\alpha(g)+o(1)$ is within $o(1)$ of
the convex hull of the oriented list $\mathcal P_\tau(g)$.
\end{lemma}

\begin{proof}
For $\gamma>0$ greedily subtract from $g$ its projection on a pure ray
of overlap greater than $\gamma$ with the current remainder. This gives
\begin{equation}\label{diffuse:greedy}
       g=\sum_{i=1}^u c_i R_i+e_0,\quad
       u\le B^2/\gamma^2,\quad |c_i|\le B,\quad
       \|e_0\|_2\le B,\quad\alpha(e_0)\le\gamma ,
\end{equation}
by the decrease of squared norm. Along any sequence take a subsequence
with the length fixed and with all distances among selected
Lagrangians bounded or divergent. For each bounded-distance class use
a common bounded-dimensional stabilizer code as in
Section~\ref{diffuse:stabilizer}. Let $g_j$ be the sum of the selected
terms of a class and $\alpha_*$ the largest overlap of one $g_j$
with a pure ray in its code. Different codes have reference
Lagrangians at diverging distance. By
\eqref{diffuse:pure-projection} every pure ray projects to norm $o(1)$
on all but at most one code, uniformly over rays. On that code the
projection is a multiple of a pure ray. Thus
\[
              |\alpha(g)-\alpha_*|\le\gamma+o(1).
\]
Outside all the codes the overlap is at most
$p^{-1/2}\alpha_*+\gamma+o(1)$.
Taking $\gamma$ sufficiently small in terms of the indicated bounds,
all candidates lie in the union of these codes. Each code has only
boundedly many rays. Thus a sequence with unbounded cardinalities
would have a bounded-cardinality subsequence, proving the claim.

For the second part take a nearby convex combination of pure unit
vectors. The weighted total deficit of their real pairings from
$\alpha(g)$ is $o(1)$. The weight outside the candidates is at most
this deficit divided by $(1-\tau)\delta$. On the remaining terms
orient each ray by $g$. The squared change in its phase times the
absolute overlap is twice the loss in real pairing from its best
orientation. Cauchy--Schwarz then bounds the total change by $o(1)$.
Renormalizing the remaining weights proves the assertion.
\end{proof}

\section{One probe for a random input}\label{diffuse:one-probe}

Consider now the random arrays $g=g_n$ and an event $E_n$ where
$\|g\|_2\le B$ and $\alpha(g)\ge\delta$. Set every construction to zero
off $E_n$. Use the Hilbert space limit of
$L^2(\text{sample and names}\times V)$ with normalized counting
measure on $V$. The norms here integrate over the sample as well as
the orbit. Within it take a weak subsequential limit $W$ of the
Ces\`aro averages of the retained approximants of
Lemma~\ref{diffuse:erase-small} multiplied by $\1_{E_n}$, as the number
of terms tends to infinity after taking the window limit. The initial
finitely many terms can be set to zero. The same weak limit is obtained
with the unmodified averages $\1_{E_n}\overline w_T$ along that
subsequence, by the error estimate. The weak limit belongs to the
norm closure of the convex hull of every tail, by Hilbert space
separation. Thus $W$ is approximable in integrated orbit $L^2$ by
deterministic finite convex combinations of the retained expressions.

We spell out what this implies for the pointwise description in the
limit. In the Hilbert space just used the vectors whose integrated
squared distances from $\1_{E_n}\mathcal P$ tend to zero form a
closed convex set, since distance to those pointwise sets is
$1$-Lipschitz in the integrated norm. Lemma~\ref{diffuse:occupancy}
places $W$ in this set. Moreover its integrated real pairing with $g$
is the limiting mean of $\1_{E_n}\alpha(g)$. Project a representative
of $W$ to this convex set at each sample, meaning the zero point off
$E_n$ and the finite-dimensional closed convex hull of pure unit
vectors on $E_n$. This changes the representative by a vanishing
integrated error. The deficits are now nonnegative and tend to zero
in mean. Lemma~\ref{diffuse:near-max} gives the description
\begin{equation}\label{diffuse:W-max}
 \begin{split}
   \|W\|_{2,\mathrm{orbit}}&\le1,\qquad
      \langle W,g\rangle_{\mathrm{orbit}}
                           =\1_E\alpha(g),\\
   W&\in \1_E\,\operatorname{conv}\mathcal P_\tau(g)
 \end{split}
\end{equation}
in the limit, with the last inclusion understood as vanishing
integrated squared distance to the pointwise convex hull. Here $E$
denotes the limiting event. Real representatives suffice even at odd
primes since the approximants are real and the ray set is invariant
under conjugation for real $g$.

We will evaluate $W$ at prescribed arguments by the equivariant finite
approximations just constructed. More precisely, a slow diagonal choice
of finite convex combinations represents $W$ in integrated orbit norm.
We may project to the unit ball in orbit norm at the end, at vanishing
cost. The approximants of the lemma already have orbit norm at most
$1+o(1)$ for tails. When the input and event are equivariant under
ordinary translations, all the finite combinations are equivariant,
since the standard subspaces contain $\mathbf1$ and the coefficients
are invariant under these translations. Thus in a jointly equivariant
construction the errors in integrated squared norm at any argument
are the same as those in orbit norm. We use the finite combinations
themselves, or equivalent equivariant representatives, for these
evaluations. Formula \eqref{diffuse:W-max} is an orbit description
and does not on its own imply an approximation at zero.

The choices of deterministic combinations have been made for one
input and its one-word law. They can be used unchanged for all
fixed word changes on an active pool with this law. The statements
of approximation in mean also pass under any fixed bounded density
cost. This allows a countable choice of constructions in successive
stages using a common slow diagonal.

% --- diffuse8 ---
\chapter{Inserting the pure probes}\label{diffuse:insert}

Two verifications are required for the construction of
Section~\ref{diffuse:one-probe}. Its scalar tests and finite
approximations must pass through the normalized zero cuts. Also its
punctured products must obey the moment identity with the root at any
prescribed pattern, including zero. The rigidity condition of the last
chapter is used in the second verification.

\section{Transversality at a mask}

Let $g$ be a role contraction as in \eqref{diffuse:contraction}, or
the normalized input on the trivial splitting, with $H=\F_p^h$.
Work on the bounded norm sets used in the extraction. We use the
thinning estimate there inherited from
\eqref{diffuse:basis-bound}. The double-zero operator $A_0^H$ is the
normalized projection onto the common fixed vectors of the
translation subspace
\[
       M_*=\{aM+bN:a,b\in H\}\subset H^{J_n},
\]
viewed as pure translation Weyl labels. With probability tending to one
its dimension is $2h$. On this event the normalizing constant is
$|M_*|^{1/2}$. A single-mask operator uses dimension $h$ instead. In
this section write $A$ for either operator on the high probability
event.

\begin{lemma}\label{diffuse:transverse}
Consider a fixed finite list of pure rays of overlap bounded below
with $g$, and any bounded-dimensional stabilizer codes containing
them, chosen before the masks. Then, for every such stabilizer $S$,
\begin{equation}\label{diffuse:transverse-condition}
                 M_*\cap S^{\perp_{\rm s}}=0
\end{equation}
with probability tending to one. The same holds for a fixed finite
list of codes in a bounded Lagrangian distance class of one of these
rays, and for such lists attached to rays selected in a fixed greedy
subtraction \eqref{diffuse:greedy}. All these choices must precede
the masks. Fixed insertions and
deletions of rows from the masks are allowed.
\end{lemma}

\begin{proof}
At each nonzero $a\in H$ the largest Fourier mass of $g$ projected to
the frequencies on $a\F_p^{J_l}$ tends to zero in probability. Its
square is at most the collision sum, bounded by $d_{a,J_l}(g)^4$
as in Lemma~\ref{diffuse:isometry}. Equivalently the projected mass
at a point is the sum of $|\widehat g|^2$ over its fiber. A pure
ray has flat Fourier mass on an affine subspace since Fourier exchange
is Clifford. Its projection onto these coordinates is again flat.
If the projected dimension stayed bounded, its overlap with $g$ would
tend to zero by Cauchy--Schwarz on that bounded set of projected
frequencies. Thus a positive overlap requires growing projected
dimension in every direction. After a bounded multiple of such a ray
is subtracted, the vanishing maximum projected mass persists, by the
triangle inequality for the square roots of masses. This gives the
claim about the greedy list.

For a pure Lagrangian $L$, the annihilator of its modulation coordinates
among translations is exactly its pure translation subspace. These are
the translations acting by scalars on the ray, hence the annihilator
of the differences of the Fourier support. Thus the rank of the
modulation equations on $a\F_p^{J_l}$ is the projected dimension
just obtained. Passing to $S$ costs at most a bounded number of
dimensions, also in any bounded-distance code. For $aM+bN$ with
$a\ne0$, the equations of membership in $S^{\perp_{\rm s}}$,
as linear equations in the two masks, have growing rank just on the
$M$ columns. Choose a growing independent list of such columns.
At each of these rows the mask law has a fixed positive probability
of sampling a fair bit for $M$ with $N=0$, using the mixture of the
atoms $(0,0),(1,0)$. Conditional on the selected rows and all remaining
values, at most one assignment of their independent fair bits can
satisfy the equations. The number selected tends to infinity in
probability, so the probability of satisfaction tends to zero.
For $a=0,b\ne0$ use the other columns. There are only finitely many
choices. The same argument handles the deletion of prescribed rows
from the rank test and fixed right-hand sides. It also shows the
masks have the stated dimension.
\end{proof}

\begin{lemma}\label{diffuse:clifford-cut}
Under \eqref{diffuse:transverse-condition}, the restriction of $A$ to
the code of $S$ is an isometry onto the code of
\[
             S'=(S\cap M_*^{\perp_{\rm s}})+M_* ,
\]
with inherited eigenvalues and trivial eigenvalues on $M_*$.
On that code $A$ agrees with a Clifford change up to a unit scalar.
In particular it bijects the pure rays in the two codes and preserves
their Lagrangian distances.
\end{lemma}

\begin{proof}
Every nonzero translation in $M_*$ carries the original code to an
orthogonal eigenspace, by \eqref{diffuse:transverse-condition}.
Expanding $A^*A$ gives the isometry. The displayed stabilizers and
eigenvalues follow directly and dimensions agree, since the pairing
of $S$ onto $M_*^*$ is surjective.

For the Clifford assertion project one independent direction at a
time. The unused directions remain transverse, since a pairing that
vanishes on the shortened stabilizer would make the original
direction pair on $S$ as a linear combination of the previously
used ones. For one translation $m$ take $s\in S$ paired with $m$
by a nonzero value. The two Weyl labels span a hyperbolic plane,
totally singular on the two axes in the binary convention.
A Clifford change takes $m$ to a coordinate translation, and $s$
to a modulation on that coordinate. Explicitly one can instead put
$s$ first into pure modulation form by a linear change, a shear
removing its modulation part on a nonzero translation row, and a
Fourier exchange if needed. Choose this as the first modulation.
The translation part of $m$ then pairs nontrivially with it, so by
a linear change preserving that modulation direction it is a multiple
of the first coordinate vector. A quadratic shear fixing modulations
removes the modulation part of $m$ (in the binary case its first entry
is zero by singularity). This gives the claimed form. Any eigenvalue
on the translation after this change can be set to one by an additional
modulation. The original code now has first coordinate fixed at a
point. On such functions $\sqrt p$ times projection to translation
invariance in that coordinate agrees with a one-coordinate Fourier
exchange followed by a modulation, up to a unit scalar. This proves
the assertion by composition.
\end{proof}

\section{Transport of the maximizing construction}

\begin{proposition}\label{diffuse:cut-graph}
For each fixed $t$, the closed graph scores of $g$ agree up to $o(1)$
in probability with those of $Ag$ in the mask limits. Each punctured
graph output of $Ag$ agrees with the $A$ image of its output on $g$
up to $o(1)$ in orbit norm in probability. Also
$\alpha(Ag)-\alpha(g)\to0$ in probability. On a separated activation
with $\alpha(g)$ bounded below, the list $\mathcal P_\tau(g)$ is
transported to precisely the list for $Ag$ up to vanishing orientation
errors, taking $\tau$ at a continuity point of the limiting relative
overlaps. Bounded-distance geometry on this finite list is preserved
and divergent distances still diverge.
\end{proposition}

\begin{proof}
We first prove the statements about the rays. On the high probability
transversality events the formula for $S'$ moves any of the individual
Lagrangians by distance at most $\dim M_*$. Thus diverging distances
are preserved. Repeat the greedy decomposition of
Lemma~\ref{diffuse:near-max} with fixed $\gamma$ small enough that
the errors there are harmless even after multiplication by
$|M_*|^{1/2}$. Work along subsequences with separated bounded and
divergent distances. Lemmas~\ref{diffuse:transverse}
and~\ref{diffuse:clifford-cut} transport the boundedly many common
codes of the classes by isometries bijecting their pure lists. Moreover
\[
            \alpha(Ae_0)\le |M_*|^{1/2}\alpha(e_0)
\]
by applying the adjoint to a pure ray and using
\eqref{diffuse:pure-projection} for the translation projection.
Thus the same localization proof applies to $Ag$. The overlaps of
$Ag$ with the transported candidates agree up to $o(1)$ with the
original overlaps. Indeed the cross-inner-product estimate of
Lemma~\ref{diffuse:isometry} uses only the thinning bound on $g$,
and applies to the bounded number of code rays. This proves the
assertions on the indicated activation, including orientations by
the positive lower bound. One may first select $\tau$ in a compact
subinterval of $(p^{-1/2},1)$, where the number of candidates is
bounded. The limiting laws of their relative overlaps have only
countably many atoms. The claim about $\alpha$ off activations follows
also from $\alpha(Ag)\le |M_*|^{1/2}\alpha(g)$ by taking an arbitrarily
small positive activation threshold.

For the graph assertions, decompose into connected components as in
Proposition~\ref{diffuse:graph-limit}. The pair components use just
norms, or the array itself at a root, so their assertion follows from
Lemma~\ref{diffuse:isometry}. On a larger connected component, take
the Hilbert space limit along a deterministic sequence of inputs
satisfying the bounds and the projected mass conclusions above.
Decompose $g$ into its projection onto the closed span of pure
sequences and a residual of vanishing $\alpha$. Approximate the
projection in norm by a finite sum of pure sequences in the classes
with nonzero projection. Each such class contains a pure sequence
of positive overlap with $g$. Its finite list is covered by
Lemma~\ref{diffuse:transverse}. The residual stays $U^3$-null after
the cut by the adjoint bound just proved and
Proposition~\ref{diffuse:inverse}. The two vanishing facts of
Proposition~\ref{diffuse:graph-limit} show that only the terms from
one class at a time can contribute, before or after the cut. For a
punctured component the same statements hold in output norm. Indeed
pair with any unit root test, decompose it into its pure span and
null remainder in the Hilbert space limit, and approximate the former
by a finite sum. If a norm failed to vanish the sequence of normalized
outputs would furnish such a test.

For one class the participating pure vectors lie in a single bounded
code. The punctured output lies there as well. In the ancillary normal
form every input is constant on the ancillary coordinates, so the
conditional product at the root is also constant there. The common
Clifford equivariance then proves the statement in any coordinates.
Lemma~\ref{diffuse:clifford-cut} now gives the required equality on
this term, since scalar phases act equivariantly for the pointed
graph with equal numbers of signs. Letting the finite approximation
error tend to zero is legitimate by the multilinear norm bound and
the fixed norm of $A$.

For clarity about the random statements, the preceding argument
can be applied by contradiction along any sequence of the mask
limits on which a failure has probability bounded below. Choose
original realizations with the norm bounds and vanishing projected
masses and with conditional failure probability bounded below, using
the high probability hypotheses. Pass to the Hilbert space limit on
this sequence. For any fixed small tolerance use a fixed finite pure
approximation there. All transversality and norm preservation assertions
for its finite lists hold with conditional probability tending to one
along this limit, by the pivot estimate and the collision estimate of
Lemma~\ref{diffuse:isometry}. For the latter choose the realizations
also with the conditional thinned collision quantities tending to zero,
as permitted by that proof. Thus one could choose masks on those
events still witnessing failure, contradicting the deterministic
norm estimates. For the finite-list threshold assertions first exclude
arbitrarily small neighborhoods of the chosen continuity values.
This proves convergence in probability. Coupling different slots uses
only finitely many of these estimates simultaneously.
\end{proof}

\section{Gluing a retained puncture}\label{diffuse:gluing}

Let $C_0$ be a retained graph with a designated root. For the scalar
child positions write $K$ for its shortening and $P$ for its projection
onto the children. Then
\[
       P=K+\langle\mathbf1\rangle=K^{\perp_\epsilon},
\]
where $\perp_\epsilon$ uses the signed form on those positions. The
first equality follows from the all-ones word and the second by
isotropy and dimension. The root is a linear function $\pi$ of the
children on $P$, with kernel $K$. Use the same letters for the version
tensored with $H$, meaning that each scalar component separately
lies in the indicated space.

\begin{lemma}\label{diffuse:lift}
In an arbitrary global subgroup on root slots and untouched slots,
replace each of several roots by a block from such a local graph.
The local graphs and role groups may differ between blocks. Take the
inverse image of the global subgroup under the maps $\pi$ on their
respective $P$ and the identity on untouched slots. The inverse image
is balanced if and only if the original subgroup is balanced.
\end{lemma}

\begin{proof}
Suppose two lifted elements have no common nonzero child in a block.
Their two roots cannot both be nonzero, by signed orthogonality of
their respective scalar components including the root. In a block
with a unique common child having equal nonzero value $v$, the two
root values are nonzero scalar multiples of $v$. In fact signed
orthogonality applied to all pairs of scalar components says that
their tensor product is a nonzero signed multiple of $v\otimes v$.
Thus an overlap in the lift gives one on the original slots, if
necessary multiplying one entire global element by an integer giving
the desired ratio modulo $p$. Multiplication creates no other common
support.

Conversely, for an overlap at a root, there exist two scalar words
of the local graph with root one sharing only one child. Use the
side containing the root as coordinate basis. Take one word given
there by the root unit vector, and choose a nonzero entry on the
opposite side. Take the other word supported at that entry in the
opposite basis, scaling to give root one. This works since the inverse
matrix is the transpose. Multiply the two local words by the common
root vector and rescale one whole lifted element as needed to obtain
equality at that child. At the other blocks use zero lifts whenever
the root vanishes. An overlap at an untouched slot needs no scaling.
For the dual, a child frequency tuple annihilating $K$ induces a
functional on the root. Its negative together with the child tuple
lies in $C_0^\perp$, and the induced root functional is the one used
in the global annihilator. This describes the dual as the same inverse
image construction using the signed dual local graphs with the root
sign adjusted. These differ by nonzero coordinate scalings, so the
same argument proves the dual assertion.
\end{proof}

For a sequence of bilinear forms on the scalar row space
$S_n=\F_p^{J_n}$, write $[L]$ for its class modulo sequences of bounded
rank along the chosen ultrafilter. These form a vector space since
rank is subadditive. For a symmetric polar on $H\otimes S_n$ write
$L(a,b)$ for the class of its restriction to
$a\otimes S_n$ and $b\otimes S_n$. A different extension off a
bounded-codimension support gives the same class. We will use the
elementary estimate
\begin{equation}\label{diffuse:quadratic-cancel}
          \left|\E_x e_p(Q(x))\right|
                  \le p^{-\operatorname{rank}(L)/2}
\end{equation}
for the polar $L$ of a quadratic, by squaring and averaging its
first differences. Restricting to an affine subspace of codimension
$c$ lowers the polar rank by at most $2c$.

\begin{lemma}\label{diffuse:rigid-force}
Let $g$ in a block be a single role contraction on $H$ with the
bounds of Section~\ref{diffuse:non-elementary}. Take a balanced
subgroup $B$ on the child and external slots containing the local
$K$ as a supported subgroup. Apply a signed copy of $g$ at every
child slot, with the signs of $C_0$, and arrays with bounded orbit
moments of every order at the other slots. If the projection of $B$
onto the block is not contained in $P$, the score tends to zero.
\end{lemma}

\begin{proof}
First each child $j$ admits three shifts in $K$ for the three-list
$U^3$ estimate. The scalar root and $j$ are independent coordinate
functionals on $C_0$, since the ordinary dual has no word of weight
at most four. Complete them to a coordinate basis $J'$ of $C_0$.
Its complement $I'$ is another such basis by
\eqref{diffuse:shorten}. In the $I'$ expansion of the root and $j$,
the pairs of coefficients contain two disjoint independent pairs.
Indeed after removing any one independent pair, failure of the
others to span would express a nonzero combination of the root and
$j$ using at most the two removed coordinates, a dual word of weight
at most four. Split $I'$ into two lists each containing an independent
pair. The third list is $J'$ less the root and $j$, with all external
slots. Each list can be killed by a scalar shift in $K$ with $j$ entry
one. For the first two vary the omitted independent pair, and for
the last use the $J'$ basis. Multiplication by arbitrary role values
gives shifts over $H$ at $j$, supported in the block. Hence a
$U^3$-null input at $j$ gives zero in the limit against bounded other
factors by the three-list estimate. Truncation of the other factors is
permitted by their orbit moment bounds and
Lemma~\ref{diffuse:balance-bound}, which needs only the target's
$L^2$ bound.

In the Hilbert space limit decompose $g$ into its pure span projection
and its $U^3$-null residual. Approximate the former by finite pure
sums from classes with a nonzero projection. Each such class contains
a ray with positive limiting overlap with $g$, so the support
codimensions are bounded and the polars have
$L(a,a)\ne0$ for every $a\ne0$, by
Lemma~\ref{diffuse:elementary} and the bounded-distance property.
The finite sums have bounded orbit moments at every fixed order.
Replace the slots one at a time, testing the null residual against
the already replaced finite sums and the remaining original factors.
The preceding three-list argument applies at each replacement.
Approximation errors are bounded by Lemma~\ref{diffuse:balance-bound}.
This proves that a nonvanishing score requires a nonvanishing term
with one pure ray assigned to each child, keeping its conjugation
sign. For real $g$ we may use $g$ or its conjugate according to
the local signs before this expansion.

Write $L_i$ for the unsigned polar classes of those rays. Average
first on the supported $K$. A nonzero limit requires the mean
square of this inner average to stay positive along the ultrafilter,
by Cauchy--Schwarz against the external product, whose second moment
is bounded by H\"older and the uniform slot marginals of $B$.
The square is an average of two copies of the pure product at $v$
and $v+k$, conjugating one copy, for uniform $v$ in the projection
of $B$ and an independent shift $k\in K$ at each row. The support
conditions are affine of bounded total codimension or incompatible.
Thus by \eqref{diffuse:quadratic-cancel} the polar on the full
parameter space has bounded rank. Its mixed part between $k$ and
$v$ gives
\begin{equation}\label{diffuse:polar-rigid}
              \sum_i\epsilon_i k_i L_i(a,v_i)=0
\end{equation}
for each scalar $k\in K$, every $a\in H$ and every single-row
$v$ in the projection of $B$. Indeed restrict the first set of
parameters along the vector tuple $(k_i a)_i$ with arbitrary scalar
row coefficients and the second along $v$ with independent scalar
row coefficients.

Set $v_i=k'_i b$ for another scalar $k'\in K$ and $b\in H$.
Applying arbitrary linear functionals on the finite span of the
classes in \eqref{diffuse:polar-rigid}, rigidity
\eqref{diffuse:rigidity} forces $L_i(a,b)$ to be independent of $i$.
For the common polar $L$, \eqref{diffuse:polar-rigid} therefore says
$L(a,\sum_i\epsilon_i k_i v_i)=0$ for every $a$. Since
$L(x,x)\ne0$ for nonzero $x$, the sum is zero. This means that the
projection of $B$ lies in $P$, a contradiction.
\end{proof}

\begin{proposition}\label{diffuse:insert-probe}
Suppose the current joint list has the weighted identities
\eqref{diffuse:weighted-identity} for all subgroups and recoverable
weights. Let $g$ be an equivariant and transportable role contraction
on that list with $\alpha(g)\ge\delta$ on a recoverable,
translation-invariant activation, and with the orbit bounds of the
construction. The probe $W$ of Section~\ref{diffuse:one-probe} can
be adjoined to the list. It has the same weighted identities, is
equivariant and transportable, and has uniformly bounded integrated
moments of every fixed order in the limit, including at the actual
origin. The statements hold simultaneously for any fixed finite
number of such constructions.
\end{proposition}

\begin{proof}
For a retained puncture, expand each occurrence of its product
at a root into its block of children. An average over any root
pattern now averages over the inverse image of that pattern on the
children and untouched slots. The current moment identity therefore
sums the scores of balanced subgroups on this larger list. Every such
subgroup contains each supported $K$, and by
Lemma~\ref{diffuse:rigid-force} we may omit the terms which do not
project into $P$ in any block. The lemma applies in integrated limits
by first localizing the finitely many orbit moments used for
truncations. Equivalently take deterministic sequences of configurations
with bounded norms and the vanishing hypotheses from any asserted
failure in probability, then use uniform integrability for the
scores. All the original contractions have these properties by
Section~\ref{diffuse:contractions}. A surviving subgroup is the entire
inverse image of its root projection, because it contains every
supported kernel. By Lemma~\ref{diffuse:lift} these are exactly the
lifts of balanced root subgroups containing the specified pattern,
with zero terms allowed. Each has coefficient one. This proves the
weighted identity for every such list of punctures.

By Proposition~\ref{diffuse:cut-graph} the denominator and gate
comparisons of Lemma~\ref{diffuse:erase-small} are recoverable,
using fixed $t$ first and continuity choices. The denominator is
bounded away from zero at each fixed $t$ on the activation. Thus
the finite combinations there have the weighted identity by
multilinearity, absorbing coefficients into the weight. Their
transport follows from the same proposition. For transport using
approximate input arrays, each punctured product is continuous in
orbit norm on bounded balls by the multilinear balanced bound after
pairing with a final vector. The constructions at fixed parameters
have all required integrated moments by H\"older and stationarity.
Their limiting moment bounds are uniform by
Lemma~\ref{diffuse:closure} and the orbit bounds in
Lemma~\ref{diffuse:erase-small}. Use the deterministic convex
approximations of Section~\ref{diffuse:one-probe} and the closure lemma
to obtain the assertions for $W$. For transport of the limit one first
computes any fixed accurate approximation from the cut and then uses
the bounded norm of $A$ on the original approximation error.
The conditional naming law is unchanged in the coupling, so this
last error is the ordinary integrated error times at most a fixed
constant. This proves all claims.
\end{proof}

% --- diffuse9 ---
\chapter{A product test and its Gaussian factors}\label{diffuse:product-test}

\section{Successive choices on the roles}

We now construct one product that detects the normalized original
trajectory $F=F^\circ$. All choices of positive-probability events
in this section are made for one word. They are then used with the
same rules on each forced word. All finite approximation identities
are joint on any fixed list.

Suppose first $m\ge2$. By Lemma~\ref{diffuse:injective} choose a
threshold and a specified entry of the real coefficient tensor with
absolute value bounded below by $\delta_0>0$ on an event of positive
limiting probability. Fix a continuity threshold and call the basis
vectors of this entry $Y_1,\ldots,Y_m$. The event is recoverable
and invariant under all role translations, with the bases transported.
The initial pairing is
$|\langle F,\bigotimes_i Y_i\rangle|\ge\delta_0$. For $m=1$ begin
on a positive event with $\|F\|_2\ge\delta_0$ instead. We always
include the normalization event in \eqref{diffuse:normalization}, and
may require $\|F\|_2\le2$ at finite windows at vanishing cost.

At step $j$ use
\begin{equation}\label{diffuse:gj}
 g_j(t_j)=\E_{t_{-j}} F(t)
               \prod_{i<j} W_i(t_i)\prod_{i>j} Y_i(t_i) .
\end{equation}
For $m=1$ use $g_1=F$. The norm of $g_j$ is bounded below on the
current event by the absolute value of the preceding product pairing
at steps with a preceding basis vector. Its norm is at most $\|F\|_2$.
All these statements about positive lower bounds may be read in
the limiting law, with slightly smaller continuity cutoffs in the
approximations. By Section~\ref{diffuse:contractions}, $g_j$ has
the weighted identities, directional uniformity, absence of further
splitting and the transport estimates there. Its norm is recoverable
by Lemma~\ref{diffuse:isometry}.

If the current event has a positive part on which the limiting
$U^3$ norm of $g_j$ is zero, we may restrict to that part and put
\[
                       W_j=g_j/\|g_j\|_2 .
\]
Call this a Gaussian role. By Lemma~\ref{diffuse:elementary} this
is the only branch needed for a nonelementary group. For an
elementary group the predicate is equivalent in the limiting law
to $\alpha(g_j)=0$ by Proposition~\ref{diffuse:inverse}, so it is
recoverable by Proposition~\ref{diffuse:cut-graph}. Use decreasing
continuity thresholds to implement it. Alternatively, on a positive
part with $U^3$ norm nonzero, the group is elementary abelian and we
can take a positive threshold $\delta_j$ for $\alpha(g_j)$. On this
part use $W_j$ from Section~\ref{diffuse:one-probe}, with the
conclusions of Proposition~\ref{diffuse:insert-probe}. Call this a
structured role.

Each new vector has orbit norm at most one, and pairing with $g_j$
positive and bounded below in the limit. The estimates for the
normalization in the Gaussian branch use just the lower bound on
the denominator and Lemma~\ref{diffuse:closure}. After the finitely
many steps we have an activation $\mathcal E$ of positive probability
and $\delta>0$ with
\begin{equation}\label{diffuse:activation}
       \1_{\mathcal E}\langle F,\bigotimes_i W_i\rangle
                      \ge\delta\1_{\mathcal E}
\end{equation}
in the limiting law. We may set the probes zero off $\mathcal E$.
Their lists, together with the intact normalized trajectories,
satisfy \eqref{diffuse:weighted-identity} for every subgroup and
recoverable weight. At each step the choices are invariant under
all ordinary translations with the corresponding bases and probes
transported, and the probes are equivariant under the shifts of their
own roles. In \eqref{diffuse:gj} the shifts on all other roles disappear
by change of variables. The convex combinations for the structured
branch have deterministic coefficients common to the words. Their
orbit norm limits and all estimates are meant as in
Section~\ref{diffuse:one-probe}, with equivariant finite realizations.

\section{Which balanced patterns contribute}\label{diffuse:survival}

The following facts hold for the Gaussian arrays and also for the
individual bounded-codimension pure terms of
\eqref{diffuse:W-max} on bounded pieces. In the latter case the
minimum overlap of the candidates implies both high-rank conditions
of Lemma~\ref{diffuse:elementary} through their inputs $g_j$.
Their operator norms tend to zero across every nontrivial split of
their own group. Indeed after extending the phase, the mixed
bicharacter of rank $r'$ gives an operator of norm $p^{-r'/2}$
by character orthogonality. The coset indicator is a bounded sum of
characters and the amplitude is bounded on these pieces.

\begin{lemma}\label{diffuse:components}
Consider a score for a balanced $C\le\prod_{i\in I} H_i$ on inputs
with vanishing operator norms on every nontrivial direct split at
their respective slots and with bounded orbit moments. For a nonzero
limiting score the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each increment $V_i(A)$ of Lemma~\ref{diffuse:balance} is
zero or $H_i$.
\item The slots can be partitioned into two coordinate bases of $C$.
In the graph map $O$ from the first to the second basis every block
is zero or an isomorphism, and the pattern of nonzero blocks in
$O^{-1}$ is the transpose of the pattern for $O$.
\item The components of the bipartite graph give independent summands
on isomorphic groups with equally many slots on each side. A component
containing an input with vanishing $U^3$ must be a single pair.
\end{enumerate}
\end{lemma}

\begin{proof}
In \eqref{diffuse:split-increment} suppose both summands $U=V_i(A)$
and $W=V_i(B)$ are nonzero. Shift the score independently by the
two supported subgroups in the definition. At fixed initial
arguments, after truncating all other factors and averaging in
the kernels of the projections to $U,W$, the remaining expression
pairs the translated $i$-th kernel against two bounded factors,
one over $U^{J_n}$ and one over $W^{J_n}$. Translation does not
change its operator norm. The truncation costs arbitrarily little
by the moment hypotheses and uniform slot marginals. This proves (i).

The size increments of successive projections to prefixes are likewise
zero or full, since the image at the next slot of the subgroup zero
on the preceding slots is one of the $V_i(A)$. Keep the full
increments. Projection to the kept list $J'$ is a bijection onto its
whole coordinate product by induction over the order. Its complement
$I'$ is another basis by \eqref{diffuse:shorten} and the size of
$C$. For $i\in J'$, $j\in I'$ the image of $O_{ji}$ is
$\pi_j C_{I'\cup\{i\}}$ and its kernel is
$\pi_i C_{(I'\setminus\{j\})\cup\{i\}}$. Thus every nonzero block
is an isomorphism. The criterion for exchanging $i$ for $j$ in
the first basis is precisely $O_{ji}\ne0$. This exchange is
equivalent to the complementary exchange, proving the assertion for
the inverse.

The map decomposes over the graph components, and on each it is a
bijection between products of isomorphic groups. A row or column
of degree one is isolated with its partner by the inverse pattern.
For instance if the row $j$ only uses $i$, then the inverse row $i$
uses only $j$, so the forward column $i$ uses only $j$. In a larger
component take a specified slot on the input side, interchanging
bases if necessary. Its expansion in the opposite basis has at least
two nonzero isomorphisms. Split the opposite basis into two lists
each omitting one such term, and use the remaining input slots as
the third list. Each list can be killed by a shift giving an arbitrary
prescribed entry at the target, by varying the omitted coordinate
or the target input itself. The three-list bound, truncating the other
factors, gives zero for a $U^3$-null target. This proves (iii).
\end{proof}

\section{Gaussian readings}

For one Gaussian role take the list over all forced words being used,
and write
\[
            Q_{ww'}=\langle W_w,W_{w'}\rangle
\]
for its empirical Gram matrix. Its entries are recoverable. On this
role they are inner products of normalized contractions on recoverable
events, so use the cross estimate of Lemma~\ref{diffuse:isometry}.
Zero rows off activation are allowed.

\begin{proposition}\label{diffuse:wick}
At one independent uniform argument on this role the empirical law
of the vector of readings approaches the centered Gaussian law of
Gram matrix $Q$, weakly in probability. More precisely the difference
of their integrals against every fixed bounded continuous function
tends to zero in probability.
\end{proposition}

\begin{proof}
For a monomial in the readings take its empirical mean, using the
diagonal pattern. In the weighted identity every contributing group
splits into pairs by Lemma~\ref{diffuse:components}. Each pair must
be the identity pairing by containment of the diagonal. Thus the
conditional moment formula against any recoverable weight is the
Wick polynomial in $Q$, the sum over pairings of the products of the
corresponding entries. For the second moment of the empirical mean
use two copies with independent diagonals. No pair can bridge the
lists, so this gives the square of that Wick polynomial. For the
cross term use the polynomial itself as a weight, which is bounded
on the norm pieces. We obtain convergence in mean square of the
empirical monomial to the polynomial. The vanishing estimates used
here pass to integrated limits by the fixed moment bounds in
Lemma~\ref{diffuse:closure}.

The Gaussian distribution, including the degenerate case, is determined
by its moments, for instance by finiteness of exponential moments of
all linear forms. The matrices range over a compact bounded set.
The countable monomial comparisons, tightness by second moments and
uniform integrability of each monomial by higher moments give the
claimed convergence. More explicitly along any subsequence take a
further one with almost sure convergence of the errors in all the
monomials. Every samplewise convergent subsequence of the matrices
then forces weak convergence of the empirical laws to the Gaussian
law of the limiting matrix.
\end{proof}

Use a separate independent uniform argument for every Gaussian role,
and the actual zero argument on every structured role. Conditional
on any retained data sampled before these arguments and including
the Gaussian Gram matrices, the limiting Gaussian lists are independent
of one another and of all the structured readings. Indeed conditional
on the full original sample and names, the Gaussian arguments are
independent and Proposition~\ref{diffuse:wick} permits replacing the
conditional integrals of bounded continuous tests by the corresponding
Gaussian integrals. This does not presume that a distribution of
structured readings is determined by its moments.

\section{The actual response correlation}\label{diffuse:graph-score}

Let $D_0$ be the direct sum in $G$ of the Gaussian roles, with zero
on all other roles. Use $t$ uniform in $D_0^{J_n}$, independent
of the sample and names. For each word let
\begin{equation}\label{diffuse:J}
       J(F;W_1,\ldots,W_m)=
       \sum_{\substack{\phi\in\operatorname{Aut}(G)\\
                       \phi|_{D_0}={\rm id}}}
          \E_{x\in G^{J_n}} F(x)\prod_i W_i(\phi_i(x)),
\end{equation}
where the fixed splitting identifies $\phi_i$ with the $i$-th
component map, applied row by row. In limiting laws these scores are
bounded and recoverable. To see this, apply the normalized zero cut
to $F$ and to the product on the right. On the product it is exactly
the product of the cuts of the individual roles pulled back by $\phi$,
because $\phi$ is an isomorphism and the same masks are used in all
roles. The product errors in orbit norm tend to zero by the product
norm formula. The cross-inner-product estimate of
Lemma~\ref{diffuse:isometry} requires the thinning property only for
$F$. This proves recovery, also under the fixed mask changes.

In the weighted identity take one intact normalized slot $F$ and one
slot $W_i$ for each role, with pattern
\[
             L=\{(t,(t_i)_i):t\in D_0\}.
\]
Any contributing balanced subgroup has order $|G|$ and projects onto
$G$ on the intact slot, since its dual has no singleton. Projection onto
the remaining slots together is injective, since it has no singleton.
Thus the group is the graph of an isomorphism $\phi$ fixing $D_0$
pointwise. Conversely each such graph is balanced. Two elements
with the same nonzero entry at the intact slot agree everywhere,
and two sharing a child also have a nonzero intact entry. The
annihilator is again the graph of an isomorphism up to sign. It
follows that, conditional on any retained recoverable data including
$J$, in the joint limiting law
\begin{equation}\label{diffuse:cond-score}
    \E\!\left[F(t)\prod_i W_i(t_i)
                \,\middle|\,\text{retained data}\right]=J .
\end{equation}
Here and below such conditioning means that bounded continuous tests
of the data are recoverable, using a countable determining list and
then bounded approximation. The response evaluated at this shift is
part of the joint law. No conditional distribution of the response
has been deduced just from the moment identities.

Multiplying by $\1_{\mathcal E}$ and averaging allows us to insert a
full independent translation on every role on the left of
\eqref{diffuse:cond-score}, since the activation and the whole
construction before retaining finer data are equivariant under all
translations. Thus by \eqref{diffuse:activation},
\[
           \E\1_{\mathcal E}J
                =\E\1_{\mathcal E}\langle F,\bigotimes_i W_i\rangle
                \ge\delta\Prob(\mathcal E).
\]
Consequently the one-word event
\begin{equation}\label{diffuse:success}
                 \mathcal B=\mathcal E\cap\{J>\delta'\}
\end{equation}
has positive probability for some positive continuity value $\delta'$.
In particular one must keep the sum in \eqref{diffuse:J} when the
structured roles use their actual origin. The event is invariant under
$D_0$ translations since every $\phi$ in the sum fixes $D_0$. We shall
allow further restrictions of this event of positive probability,
depending only on the recovered one-word structural data.

% --- diffuse10 ---
\chapter{The field of a polar}\label{diffuse:geometry}

For a fixed finite list of structured readings write $h_b$ for their
real probe arrays. The subscript $b$ here indexes inputs, possibly at
different words or roles. Their underlying groups are elementary
abelian. At each prime fix preliminary identifications of all equal
dimensions with the same prime space. By
\eqref{diffuse:W-max} the arrays are approximable in orbit $L^2$ by
finite sums of pure rays of positive overlap with the relevant
contractions $g$. We explain the finite-dimensional descriptions
needed to compare the point law at zero. We repeatedly restrict
calculations to pieces on which the number of rays, their support
codimensions and the dimensions of the finite descriptions are bounded.
The constants here may depend on the entire finite list. Bounds needed
uniformly in the size of the list will be imposed on one-word
descriptions separately.

\section{Components and their adjoints}

At a fixed prime take the vector space of sequences of row bilinear
forms modulo bounded rank as in \eqref{diffuse:polar-rigid}. A
component of the list is specified by a physical prime group $H$
and the class of the extended polar
\[
                  B:H\times H\longrightarrow\mathcal W ,
\]
where $\mathcal W$ is this vector space of classes. Take the sum of
all terms in the component separately for every $h_b$, with zero
entries where needed, and discard a component zero in the limit.
Such components are distinguished before any signs for conjugating
moment slots are applied. In the fixed coordinates of $H$, equality
of polar classes is equivalent to bounded Lagrangian distance by
Section~\ref{diffuse:stabilizer}. Distinct components of the same
physical dimension are asymptotically orthogonal. By
Lemma~\ref{diffuse:elementary},
\begin{equation}\label{diffuse:high}
 \begin{gathered}
 B(y,x)=B(x,y)^\top,\qquad B(x,x)\ne0\quad (x\ne0),\\
 B(H',H'')\ne0\quad
       \text{for every nontrivial }H=H'\oplus H''.
 \end{gathered}
\end{equation}
The transpose here acts on the row forms.

\begin{lemma}\label{diffuse:field}
The algebra of prime-linear $A:H\to H$ for which there exists an
adjoint $A^*$ satisfying $B(Ax,y)=B(x,A^*y)$ is a finite field $K$.
The adjoint is a field involution, possibly trivial.
\end{lemma}

\begin{proof}
Uniqueness follows from \eqref{diffuse:high}. Transposition shows that
the adjoint is an involutory anti-automorphism of this finite algebra.
Also $A^*A=0$ implies $A=0$ by taking $B(Ax,Ax)$. A nonzero singular
$A$ would give a nonzero singular self-adjoint $T=A^*A$. It cannot be
nilpotent, since a last nonzero power would be self-adjoint with square
zero. The finite sequence of powers contains an idempotent power,
by taking a sufficiently large multiple of an eventual period. This
is a self-adjoint idempotent different from zero and the identity.
Its image and kernel give a forbidden split in \eqref{diffuse:high}.
Every nonzero element is therefore invertible, with inverse in the
algebra by finiteness.

For completeness a finite division ring is commutative. Let the
center have size $q_0$ and the dimension over it be $d$. For a
noncentral element the dimension $j$ of its centralizer divides $d$
by viewing the division ring as a vector space over that centralizer.
The class equation of the multiplicative group expresses $q_0^d-1$
as $q_0-1$ plus terms $(q_0^d-1)/(q_0^j-1)$ with $j$ proper divisors
of $d$. If $d>1$ the cyclotomic factor $\Phi_d(q_0)$ divides the
left side and every such term, so divides $q_0-1$. But its expression
as a product over primitive $d$-th roots $\zeta$ gives
$\Phi_d(q_0)>q_0-1$ since $|q_0-\zeta|>q_0-1$. This proves the claim.
\end{proof}

Write $\sigma$ for the involution and $K_0$ for its fixed field.
Put $q=|K|$ and $q_0=|K_0|$. For nontrivial $\sigma$ we have
$q=q_0^2$. Two components are equivalent if they have the same prime
and there are prime-linear isomorphisms $P:H_i\to H_j$ and
$D:H_j\to H_i$ such that
\begin{equation}\label{diffuse:equivalence}
                       B_j(Px,y)=B_i(x,Dy).
\end{equation}
Equivalently
$B_j(Px,Py)=B_i(x,cy)$ with $c\in K_{0,i}^\times$. In fact
$c=DP$ is self-adjoint by transposition. Inversion and composition
give an equivalence relation. Two choices of $P$ differ on the source
by a nonzero element of $K_i$, directly by
\eqref{diffuse:equivalence}. Transport by $P$ identifies the adjoint
fields and involutions, using the centrality of $c$.

Call each equivalence class a group of components. For one group
choose a representative written on $H_0=K^\ell$ and isomorphisms
$P_i:H_0\to H_i$ with
\begin{equation}\label{diffuse:oriented}
          B_i(P_i x,P_i y)=B(x,c_i y),\qquad c_i\in K_0^\times .
\end{equation}
In the Hermitian case $\sigma\ne1$ take all $c_i=1$, by surjectivity
of the norm $K^\times\to K_0^\times$. In the symmetric case
$\sigma=1$ at $p=2$ also take all $c_i=1$ by surjectivity of squaring.
In the odd symmetric case we retain the scalars $c_i$, called charges.
These are the three cases below. Each $P_i$ is applied identically
at every row.

\section{Lifting the common form}

Write $V=H_0^{J_n}=K^N$, $N=\ell|J_n|$. The adjoint and matching
identities for the polar classes can be made exact on the finite
spaces at the cost of bounded-rank changes. Indeed there are only
finitely many equations of prime bilinear forms on the scalar row
space. Intersect the left and right kernels of their bounded-rank
errors and extend the restrictions by zero on a common complement.
The rank changes are bounded and all equations are homogeneous.
For the resulting prime polar $T$ on $V$, trace duality gives a
unique form $\mathcal L$ with
\[
          {\rm Tr}_{K/\F_p}(a\,\mathcal L(x,y))=T(x,ay)
                     \qquad(a\in K).
\]
The adjoint relation makes it $\sigma$-linear in its first argument
and linear in the second, and symmetry gives
$\mathcal L(y,x)=\sigma(\mathcal L(x,y))$. In the binary symmetric
case it is alternating, since $T(ax,ax)=0$ for every $a$ and every
scalar is a square.

Use $\psi_K(z)=e_p({\rm Tr}_{K/\F_p} z)$ and the analogous character
on $K_0$. Write
\[
 \chi_c(Q(x))=
 \begin{cases}
    \psi_K(c Q(x)) &\text{in the symmetric cases},\\
    \psi_{K_0}(Q(x)) &\text{in the Hermitian case}.
 \end{cases}
\]
In symmetric type take $Q$ a homogeneous $K$-quadratic of polar
$\mathcal L$, using half the diagonal evaluation at odd $p$.
In Hermitian type take $Q(x)=\mathcal L(x,x)=x^*Mx$ where $M$ is
Hermitian and $*$ denotes conjugate transpose. In that case the
polar over $K_0$ is $\operatorname{Tr}_{K/K_0}\mathcal L(x,y)$. Thus the
prime polars are exactly those of the matched forms.

After pulling each component to $V$ by $P_i$ and dividing by
$\chi_{c_i}(Q)$, the whole tuple depends on a quotient by boundedly
many $K$-linear labels. For each term impose its bounded support
conditions and the linear labels of the bounded-rank polar difference,
then include a remaining linear character. Prime-linear labels can be
included by taking $K$-linear ones and applying trace. Use the union
of all these finite lists. This proves the assertion for the actual
finite pure expansions. All statements modulo bounded rank here and
below can be implemented by taking the laws of the finitely many
ranks in the one-point compactification of the nonnegative integers,
separating finite limiting ranks from divergence on bounded pieces.

\section{The common stabilizer}

On the coordinates of component $i$ define
\begin{equation}\label{diffuse:K-Weyl}
 \mathcal W_i(a,b)h(x)=
          \psi_K\big(c_i(b^*x+u b^*a)\big)h(x+a),\quad a,b\in V ,
\end{equation}
where $u=1/2$ in odd symmetric type, $u+\sigma(u)=1$ in Hermitian
type, and $u=0$ in binary symmetric type. For labels
$w=(a,b),z=(a',b')$ put
\[
                  [w,z]=a^*b'-b^*a'.
\]
The scalar commutators are $\psi_K(c_i[w,z])$. In odd symmetric
and Hermitian types the product multiplier is
$\psi_K(c_i u[w,z])$, by invariance of trace under $\sigma$.
In binary symmetric type retain also the quadratic form $b^\top a$,
whose polar is the indicated pairing.

For odd symmetric and Hermitian types let $S_0$ consist of labels $w$
such that $\mathcal W_i(\lambda w)$ fixes the entire component tuple
for every $i$ and every $\lambda\in K$. For binary symmetric type
require that the action be by a common sign depending on $\lambda,w$
and the frame, the same for every component and every input. All
zero entries are allowed, and each component has a nonzero entry.
These prescriptions define a $K$-linear isotropic space. Indeed
commutation tested at every scalar multiple forces $[w,z]=0$ by
trace duality, also for $w=z$ in the Hermitian case. The product
formula gives addition, with common signs for the binary cocycle.
In binary symmetric type the squares of all scalar multiples force
$b^\top a=0$ by trace duality and the squaring map. We call the
latter condition total singularity for a space of labels.

We have $\dim_K S_0=N-k$ with $k$ bounded on each bounded
description. The quotient representation of the preceding section
has a bounded-codimension subspace of common invariant translations
before restoring the common phase. Multiplication by the phase
conjugates these translations to a common Weyl shear. Explicitly
for polar matrix $M$ the label change is $(a,b)\mapsto(a,b-Ma)$.
In the homogeneous odd and Hermitian cases this holds with no
additional scalar, since the term at $a$ in the quadratic difference
is exactly the Weyl correction, using $u+\sigma(u)=1$.
In binary symmetric type the additional sign is common. This proves
the dimension assertion. The joint eigenspace in component $i$
has dimension $q^k$ over the scalar field of its functions (real
when working with real binary signs), by the same averaging and trace
formula as in Chapter~\ref{diffuse:weyl}. The quotient
\[
                          S_0^\perp/S_0
\]
with the induced pairing, and quadratic form in binary symmetric
type, is the logical label space. Here the perpendicular is for
the displayed $K$-pairing. Its dimension is $2k$ over $K$.

\section{Normalized logical frames}\label{diffuse:frames}

We give the normalizations explicitly because arbitrary scalar phases
on a frame would lose information about the value at zero. For odd
symmetric type put
\[
 \varepsilon_q=q^{-1/2}\sum_{x\in K}\psi_K(x^2),\qquad
             \omega_c=(\varepsilon_q\kappa(c))^{-1},
\]
where $\kappa$ is the quadratic character on $K^\times$. Then
$\varepsilon_q^2=\kappa(-1)$. Indeed the Gauss sum scales by
$\kappa(c)$ on replacing $x^2$ by $cx^2$, by counting squares,
and its squared modulus is $q$ by the change to $x-y,x+y$.
Use $\omega_1=-1$ in Hermitian type and $\omega_1=1$ in binary
symmetric type. The Hermitian choice comes from
$\sum_{x\in K}\psi_{K_0}(a x^*x)=-q_0$ for $a\in K_0^\times$,
by the $q_0+1$ preimages of each nonzero norm.

A logical maximal isotropic space $L$ lifts to a physical maximal
isotropic space containing $S_0$. In binary symmetric type we
require total singularity as well. In odd symmetric and Hermitian
types, take the common $+1$ eigenline of its Weyls, separately for
each charge. Its normalized representatives have the form
\begin{equation}\label{diffuse:reference}
       R_{c,0}(x)=\tau q^{s/2}\omega_c^s
                       \1_U(x)\chi_c(Q'(x)).
\end{equation}
Here $U$ is linear of $K$-codimension $s$, the quadratic on $U$
has the same homogeneous type, and $\tau$ is a common sign allowed
in odd symmetric type and fixed to $+1$ in Hermitian type. To see
the formula, the vertical stabilizers give the support and the
translation stabilizers prescribe a symmetric or Hermitian graph
modulo its annihilator. The derivative identity used for the
common shear gives its eigenline with these homogeneous phases.
At binary symmetric type take a compatible list of signs on the
maximal space. Use a common sign $\tau$, an affine $K$-support and
the trace of a $K$-quadratic there in \eqref{diffuse:reference}.
All required prime-linear characters are available by trace duality,
also by the square coefficients of a homogeneous quadratic in
characteristic two. The vertical equations have affine $K$-supports
because all scalar multiples are included.

The allowed physical changes are common linear substitutions on $V$,
multiplication by $\chi_c$ of a homogeneous form, and Fourier exchange
on one $K$ coordinate using $\omega_c$ times the unitary transform
with character $\psi_K(c x^* y)$. Allow a common sign except in
Hermitian type, and in binary symmetric type allow ordinary Weyls as
well. They implement the corresponding linear, shear and exchange
maps on the labels. For example the Fourier change gives
$(a,b)\mapsto(b,-a)$ on that coordinate in the homogeneous cases,
directly from \eqref{diffuse:K-Weyl}. The conjugations are exact
there, and have common sign corrections in binary symmetric type.
On Hermitian isotropic axes the choice of $u$ is immaterial since
$b^*a$ then belongs to $K_0$.

These changes preserve \eqref{diffuse:reference}. For a
one-coordinate Fourier exchange, a coordinate fixed by the support
equations becomes free, giving a normalizing ratio $\omega_c^2$,
a common sign in odd symmetric type and one in Hermitian type.
A free coordinate with zero quadratic coefficient becomes fixed by
a linear equation and gains the prescribed factor. A free coordinate
with nonzero quadratic coefficient gives the one-dimensional Gauss
unit $\varepsilon_q\kappa(ca)$, $a\ne0$, or $-1$ for a nonzero
Hermitian coefficient. Completing the square leaves a homogeneous
phase and the permitted common sign or the Hermitian unit one after
normalization. The binary symmetric case follows by summing the
affine signs in the free variable.

For detail on the available basis changes, any isotropic space can be
sent to coordinate translations by the indicated operations on labels.
Its vertical part annihilates its translation projection. Choose a
linear section over the latter. The prescribed modulation rows of the
section restricted to the projection have the required symmetry by
isotropy, alternating in binary symmetric type by total singularity.
Complete those rows to a full matrix of that symmetry by filling the
complementary square. A shear then leaves only a translation space
and an annihilating vertical space. A linear change and coordinate
exchanges suffice. In particular every such space extends to a
maximal one, and the logical quotient has the same hyperbolic form
on $2k$ coordinates. Every ordered basis of this quotient with the
specified standard pairing and singular axes in the binary case is
available. In the coordinate model first send its vertical space to
the vertical and order that basis by a linear change. Its dual
basis vectors have the prescribed translation coordinates and a
graph removable by a shear fixing the vertical. In binary symmetric
type the remaining sign characters on the axes are adjusted by a
Weyl using trace duality.

Take such a logical basis and use \eqref{diffuse:reference} for
the logical vertical. Its logical translates, with one for each
$d\in K^k$, give an orthonormal basis $R_{c,d}$ in each physical
code. Use counting-orthonormal coordinates for this finite basis,
with the same choice of translation sign throughout. In the
homogeneous cases any lifts of the logical generators to
$S_0^\perp$ give the same action in the code, since $S_0$ acts
trivially. In binary symmetric type include the choice of an additive
sign character on every lifted singular axis, correcting its additive
Weyl action. This accounts for all choices of lifts and compatible
eigencharacters. Changes between such logical frames are the
simultaneous finite Clifford changes just described, with the charge
of each slot. Indeed this follows in the coordinate model, and an
intertwiner commuting with all logical Weyls is scalar since these
span the matrix algebra. The scalar is fixed by the normalization
of the reference, up to the permitted common signs. In particular
there are only finitely many frame changes at bounded $k$. Actual
coefficients in the frames are retained, including their complex
phases.

For clarity we also describe the dependence on the identifications
in \eqref{diffuse:oriented}. Replacing $P_i$ by $P_i$ times
$r\in K^\times$ replaces $c_i$ by $c_i\sigma(r)r$ whenever that
charge is allowed. The logical index changes by the inverse scalar,
as is seen from \eqref{diffuse:K-Weyl} and
$\chi_c(Q'(rx))=\chi_{c\sigma(r)r}(Q'(x))$. In odd symmetric type
the normalizer is unchanged by the square. In binary symmetric type
$r=1$ and in Hermitian type $r$ has norm one. Changing the
representative identifies the fields by an isomorphism respecting
the involutions and may multiply all the odd charges by a common
$a\ne0$ up to these separate squares. Use
$(x,b)\mapsto(x,a^{-1}b)$ on the physical and logical labels, dividing
the form by $a$. The normalizer in \eqref{diffuse:reference} changes
by the common sign $\kappa(a)^s$. Common matrix identifications amount
to linear substitutions. These transformations give precisely the
reidentifications of the component description, by the uniqueness
up to $K^\times$ in \eqref{diffuse:equivalence}.

\section{The recorded geometry}\label{diffuse:record-geometry}

We record the following data, with zero entries at unused input
positions. Keep the list of components, their groups, physical
identifications, adjoint fields, involutions, charge choices, logical
dimensions, and the coefficient tuples in the normalized logical
frames. Take these data up to the permutations and simultaneous
frame and identification changes just described. In the binary
symmetric case include also the parity of the physical
\emph{$K$-codimension} of the support for every logical pure ray
of the binary $K$ model, that is, every joint eigenray of a maximal
totally singular logical $K$-space. This is a finite table on each
bounded description. It uses $K$-dimensions even when the extension
degree over $\F_2$ is even. Include the corresponding one-word
descriptions separately. We do not keep the exact finite ranks of
errors in the polar relations. We keep the distinctions modulo
bounded rank used to obtain the geometry.

Here are precise conventions for taking these data in limits.
Use the near-maximizing list of the contraction for each active
input, with $\tau$ as in Proposition~\ref{diffuse:cut-graph}.
Project $h_b$ onto the spans of the rays of its own list in each
of its components and add these projections. Denote the resulting
array by $h_b^\flat$. This changes the input by a vanishing orbit
$L^2$ error. Indeed \eqref{diffuse:W-max} supplies an approximation
on these lists and the spans in distinct classes are asymptotically
orthogonal. On any one bounded-distance class the positive Gram
eigenvalues of a fixed bounded list of rays are bounded away from
zero on bounded descriptions. The rays lie in a common code of
bounded free dimension, in which the only choices of rays up to
phase are from a finite list. Rephasing does not change Gram
eigenvalues. In particular these projections are stable under
the small errors in the list comparisons. They may be implemented
first with a small positive Gram eigenvalue cutoff and then by
decreasing that cutoff. The total orbit norms are bounded by the
number of candidates times the original norm. The projections
commute with translations, since rays, inner products and the
bounded-distance tests do so. Thus the error between $h_b$ and
$h_b^\flat$ tends to zero in probability also at every prescribed
point, by equivariance in law. This is the pointwise approximation
we use before choosing any homogeneous frames.

In constructing the geometry one can first work in any common code
of bounded free dimension obtained by the quotient argument after
\eqref{diffuse:oriented}, including all the candidate rays in the
given group. In this code all further stabilizer decisions are
finite-dimensional. In fact the stabilizers of a nonzero tuple
must commute with that of the code and hence are tested in its
logical quotient. Take the maximal $S_0$ for the \emph{limiting}
coefficient tuple there. A coefficient tending to zero is handled
as zero in this construction. To implement it before the limit,
test the finitely many equations to a positive tolerance and then
let that tolerance decrease, or equivalently pass to convergence
of the finite coefficient tables and use sufficiently slow
tolerances. For a system of equations true in the limit, projection
to the corresponding exact eigenspace changes the finite tuple by
$o(1)$ in orbit norm, by the finite-dimensional normal forms.
These choices are intrinsic. Enlarging the preliminary code just
embeds the computation into a common larger code with the same
stabilizer conditions on the tuple. Two descriptions obtained from
the same bounded list also have such a common enlargement, by
intersecting the finitely many defining spaces and equalizing their
eigenvalues, or by the common quotient construction. Dimension,
rank and coefficient decisions can be localized to bounded data and
separated positive gaps and then exhausted. All these operations are
measurable. At each fixed description the frame orbits are finite,
and the real or complex coefficients have their usual topology.

\begin{proposition}\label{diffuse:recover-geometry}
The recorded geometry is recoverable by the double-zero construction
of Chapter~\ref{diffuse:transport}, also with fixed row insertions
and deletions as in Lemma~\ref{diffuse:isometry}. Bounded continuous
tests of this geometry and the previously retained data are
permissible weights in the joint identities. The geometry is
invariant under the Gaussian translations of
Section~\ref{diffuse:graph-score}.
\end{proposition}

\begin{proof}
Use \cref{diffuse:cut-graph} to transport the candidates and
their components. The changes of prime Lagrangians
by bounded distance change the polar entries by bounded rank on
bounded pieces. Indeed both old and new support codimensions are
bounded there, by the distance estimate to the vertical space.
Consequently the adjoint and matching tests, which only distinguish
finite from divergent limiting ranks, are unchanged. More explicitly
one may take a large fixed cutoff for these ranks and then let it
grow. Under any fixed additive rank perturbation the discrepancy
tends to zero in this order, because the limiting mass of finite
ranks above an increasing cutoff vanishes. All tests are finite
on bounded component lists. The projected input vectors above are
transported as well, by the code isometry, stability of their Gram
projections and the vanishing orbit errors.

On the $K$ coordinates the space of translations of the two masks is
\[
                     M_*=H_0 M+H_0 N ,
\]
the same at every orientation $P_i$. Its $K$-dimension is $2\ell$
with high probability. It is transverse to the common stabilizer,
$M_*\cap S_0^\perp=0$, by Lemma~\ref{diffuse:transverse} applied to
the preliminary code. Indeed the prime form of the perpendicular
condition is equivalent on a $K$-linear space by trace duality,
and the preliminary code contains a candidate with positive overlap.
All subsequent bounded logical models are included by the same
argument. As in Lemma~\ref{diffuse:clifford-cut}, the normalized
projection is an isometry onto the corresponding code of
\[
                       S'=(S_0\cap M_*^\perp)+M_* .
\]
The induced logical identification is $K$-linear. For a representative
in $S_0^\perp$ subtract an element of $S_0$ to kill its pairing with
$M_*$, possible by transversality, and take the resulting class modulo
$S'$. This preserves the pairing, and also the binary singular form,
since the correction lies in $S_0$. It is well-defined because the
choice of correction differs by an element of $S_0\cap M_*^\perp$.
Its kernel is zero by transversality, so dimensions give a bijection.
Corrected representatives act through the projection by the same
Weyls, up to the permitted common binary sign. In particular additional
stabilizers of a transported tuple would correspond to additional
ones before transport by this quotient identification.

It remains to check the normalization of the logical reference.
For a support of codimension $s$ let its direction intersect $M_*$
in dimension $a$, and let $b$ be the rank of its quadratic polar
restricted to that intersection, using Hermitian matrix rank in
Hermitian type. Summing on a nonempty fiber gives zero or a sum of
absolute value $q^{a-b/2}$. This follows by summing first over the
radical and then using orthogonality of the nonsingular polar.
Consequently by isometry the new support codimension is
\[
                        s'=s-2\ell+2a-b .
\]
In odd symmetric type the sum at zero is nonzero and contributes
the Gauss unit $\omega_c^{-b}$ times a common determinant sign, by
diagonalization. Its ratio after multiplication by $\omega_c^s$ to
the new $\omega_c^{s'}$ is a common sign because the remaining power
is even. In Hermitian type the unit is $(-1)^b$ by the norm sum,
so the normalization is exact. In binary symmetric type $b$ is
even and the parity of $s$ is unchanged. This applies to every
logical pure in the parity table. Thus the transported coefficients
and tables agree up to the stated frame choices.

The estimates give recoverability of bounded tests by first taking
fixed descriptions and tolerances, then decreasing approximation
errors. On each such description use bounded continuous coefficient
tests, with the finite decisions separated in the limiting law.
This is precisely the approximation convention of
Proposition~\ref{diffuse:named-weight}. Finally, translating the
Gaussian roles leaves all the structured arrays unchanged in their
own arguments when the names are transported, by
\eqref{diffuse:gj}. The claimed invariance follows.
\end{proof}

% --- diffuse11 ---
\chapter{A synthetic quadratic experiment}\label{diffuse:synthetic}

Fix the list and its recorded geometry from
Chapter~\ref{diffuse:geometry}. For each group of components,
independently choose a uniform homogeneous quadratic $Q$ on $K^N$
of the indicated type. In symmetric type take all polynomial
coefficients uniform independently in $K$. In characteristic two
the square terms give every prime-linear character after applying
trace. In Hermitian type choose the diagonal entries of a Hermitian
matrix uniformly in $K_0$ and the strict upper entries uniformly in
$K$, independently, and take $Q(x)=x^*Mx$. In binary symmetric type
include also an independent fair global sign for the group.

For component $i$ use Fourier coefficients in the convention
\[
         h(P_i x)=\sum_{\lambda\in K^N}
             \widehat h_i(\lambda)\psi_K(c_i\lambda^*x).
\]
Multiply these coefficients by $\chi_{c_i}(Q(\lambda))$, with the
additional sign if present, and take the inverse transform. Write
$T_i$ for this unitary operation, shared over the inputs in the
component. The operations in a group are simultaneous normalized
Clifford changes as in Section~\ref{diffuse:frames}. Indeed they
are a Fourier change, a shear and the inverse Fourier change. The
two scalar normalizers cancel. Within each group the logical
tables are preserved under the induced frame transport. In the binary symmetric
case a one-coordinate exchange changes the support codimension of
every pure by one modulo two, and there are two exchanges on the
same set of coordinates, so the parity table is preserved.

For an input $h_b$ let $\widetilde h_b$ be the sum of the transformed
component vectors of $h_b^\flat$. We use the same component
orientations on all occurrences of each input. All finite
experiments below are performed in the original window before the
limit, using bounded descriptions and then exhaustion. We prove the
following moment comparison. Reading the law from it will require
a further argument.

\begin{proposition}\label{diffuse:synthetic-moments}
Let $L$ be any subgroup of a list of structured slots, with the
corresponding elementary groups at the slots. Write
$v^{[+1]}=v$ and $v^{[-1]}=\bar v$. For arbitrary signs $\epsilon_j$
and any bounded test $Z$ of the retained recoverable data, in the
window limit
\begin{equation}\label{diffuse:synthetic-equality}
 \E Z\, S_L\big((h_{b_j}^{[\epsilon_j]})_j\big)
     -\E Z\,\E_T S_L\big((\widetilde h_{b_j}^{[\epsilon_j]})_j\big)
                       \longrightarrow0 .
\end{equation}
This includes products of pattern averages on disjoint variables
and the evaluations at zero. It holds on each bounded piece of the
recorded geometry. On such pieces all fixed moments of the
synthetic readings at prescribed arguments are bounded uniformly.
\end{proposition}

\begin{proof}
By Proposition~\ref{diffuse:insert-probe} the first expectation is,
up to $o(1)$, the sum of the expectations of the balanced scores
whose groups contain $L$. The $h_b$ are real and the signs just
specify how to expand the arrays. On this right-hand side of the
weighted identity we may replace $h_b$ by $h_b^\flat$ using the
balanced $L^2$ bound. This step uses only orbit approximation. We
compute on finite pure expansions of bounded coefficients and bounded
support codimensions. This is permissible on bounded pieces by
the Gram projections of Section~\ref{diffuse:record-geometry}. The
following two calculations are for an assigned pure term at each
slot. Write $i$ for the component attached to a slot, allowing
repetitions, and use slot subscripts for the corresponding data.

\paragraph{The surviving balanced groups.}
By Lemma~\ref{diffuse:components} every contributing group is a
graph $O$ between complementary coordinate bases with all nonzero
blocks isomorphisms and matching inverse pattern. A nonvanishing
score requires the signed sum of the high polars on this graph to
vanish. Indeed the support conditions cut only bounded codimension
and \eqref{diffuse:quadratic-cancel} applies otherwise. Pair an
input variation on one basis coordinate $i$ with an output
variation on another $j$. On each nonzero edge we get
\[
 \epsilon_j B_j(O_{ji}x,y)
          =-\epsilon_i B_i(x,(O^{-1})_{ij}y).
\]
Thus the edge stays in one group of components, by
\eqref{diffuse:equivalence}. In the chosen coordinates each edge
map is scalar multiplication by an element of $K$, by the
definition of the adjoint field. Indeed with $T=P_j^{-1} O_{ji}P_i$ and
$U=P_i^{-1}(O^{-1})_{ij}P_j$ the equation gives the adjoint
$y\mapsto-\epsilon_i\epsilon_j^{-1} c_i U(c_j^{-1}y)$ for $T$.
Thus $T$ and this adjoint both belong to $K$, and then so does
$U$. The adjoint is therefore $-\epsilon_i c_i/(\epsilon_j c_j)$
times the inverse block. Writing the scalar matrix again as $O$ gives
\begin{equation}\label{diffuse:isotropic-graph}
    O^*\operatorname{diag}(\epsilon_jc_j)_{\rm out}O
                   =-\operatorname{diag}(\epsilon_ic_i)_{\rm in}.
\end{equation}

Consequently the possible groups split over the groups of components.
In each group take a $K$-subspace $U$ of half the dimension
which is isotropic for $\operatorname{diag}(\epsilon_i c_i)$, using $*$ in
the first variable. Put the $\ell$ scalar components of the
row letters separately in $U$ and return via $P_i$. Every such
direct sum is balanced. Indeed if two words overlapped in just one
slot we could select, separately in each word, a scalar component
nonzero there. This would contradict isotropy. The prime annihilator
is described by the same subspace with the corresponding invertible
dual identifications and scalings, by nondegeneracy of trace and
half dimension. It has the same property. Each subspace gives a
single group whatever choice of complementary bases was used to
describe it. The scalar subspace can be recovered by selecting
one scalar component of the row letters. Therefore the sum from the
weighted identity may be taken over exactly these direct sums
containing $L$, allowing individual scores to vanish.

\paragraph{The polynomial average in the experiment.}
Expand the synthetic signed Fourier products. In each group of
components, averaging $Q$ forces the $K$-span of the coordinate
columns of the frequency list to be totally isotropic for the form
in \eqref{diffuse:isotropic-graph}. In symmetric type this follows
by testing each product coefficient, including each square. In
Hermitian type the off-diagonal coefficient tests the full $K$
entry by trace and the diagonal tests the $K_0$ entry. The
independent binary sign removes odd numbers of occurrences in that
group. The average over $L$ additionally requires that the physical
signed frequencies annihilate $L$ row by row. Expand the isotropy
condition by inclusion-exclusion over the finitely many isotropic
subspaces. Each half-dimensional one occurs with coefficient one.

For any of the subspaces of dimension $b'$ there are two disjoint
$b'$-element coordinate bases. After choosing the first basis,
projection onto its complement is injective. Indeed a vector of the
subspace supported on the first basis must pair to zero with arbitrary
values there, hence
is zero since the diagonal weights are nonzero. Thus a second basis
can be chosen in the complement. Apply Cauchy--Schwarz on the two
bases. Each basis parametrizes the subspace bijectively, so the sum
of absolute Fourier products is bounded by the product of the
$L^2$ norms on those two bases and the supremum Fourier norms at the
remaining slots. Any additional restriction can only decrease this
bound. Pure inputs here have supremum Fourier norms tending to zero.
In fact in every nonzero direction on the physical role, the Fourier
support projects to a space of growing dimension on the row variables.
A translation acting as a scalar on the pure vector must lie in
its support direction and in the restricted polar radical there,
so this follows from \eqref{diffuse:high} and the bounded support
codimension. The Fourier law is flat on its affine support. Hence a
strictly smaller than half-dimensional choice in any group gives
a vanishing term. This estimate also bounds every fixed synthetic
even moment of an arbitrary bounded-norm input at any point. The
argument uses the same isotropic sum and takes absolute values, so
a fixed point adds only scalar phases.

For a half-dimensional choice either the constraint from $L$ is
automatic or it imposes a nonzero prime-linear equation row by row
on the first sets of basis variables. Indeed the map from that basis
to all slots is rowwise, and prime groups of different characteristics
in $L$ split over their Sylow factors. In the second case retain this
constraint in the first factor of Cauchy--Schwarz. Its squared
Fourier masses are independent unit masses in the basis slots,
flat on affine frequency supports. Fix all but one of the terms
with a nonzero direction in the equation. The probability of
meeting the prescribed values on every row is $o(1)$ by the
growing projected dimension just proved. This term too vanishes.

In the remaining case the annihilator of the allowed frequency
subgroup, using the signed physical characters
$\psi_K(\epsilon_i c_i\lambda_i^*x_i)$, is exactly the primal
subgroup from the first calculation. This follows from
self-duality for the weighted form and trace nondegeneracy. The
automatic constraint is exactly containment of $L$ in that subgroup.
Fourier inversion therefore gives its score, with the same
multiplicity one. This proves \eqref{diffuse:synthetic-equality} on
the expansions. Orbit norm approximation on the synthetic side
costs arbitrarily little by the synthetic even-moment estimate
just proved applied to the error and by H\"older. The calculations
pass to integrated limits by these bounds and the original integrated
moment bounds. Independent pattern variables are included by taking
a direct product of the subgroups in \eqref{diffuse:SL}.
\end{proof}

\section{No new identifications in the experiment}\label{diffuse:no-new}

We will recognize the component groups using comparisons of stabilizers.
The following fact ensures that doing this after the random operations
does not permit new identifications.

\begin{lemma}\label{diffuse:affine-rank}
Let $T$ be an affine map from a finite prime space to a space of
matrices over that prime. Suppose the linear part sends a spanning
list to matrices of rank at most $r_0$. If $T$ has rank at most $r$
on a set of density at least $\delta>0$, then the rank of $T(0)$ is
bounded in terms of $r,r_0,\delta$.
\end{lemma}

\begin{proof}
Let $A$ be the set and let $H$ be generated by $A-A$. Every element
of $H$ is a sum of at most $2/\delta+1$ members of $A-A$. Indeed on
a shortest path of partial sums to the element, the translates of
$A$ by every second partial sum are disjoint, since a difference
in $A-A$ would shorten the path. Thus the linear part has bounded
rank on all of $H$, by subadditivity of rank, with each difference
costing at most $2r$. Since $|H|\ge |A|$, a complement can be chosen
from at most $\log_p(1/\delta)$ vectors of the spanning list.
The linear part therefore has bounded rank everywhere. Use any
element of $A$ to bound $T(0)$.
\end{proof}

Choose physical prime Lagrangians $L_i$ from component codes, and
write $S_i$ for the induced map on prime Weyl labels under $T_i$.
In translation and modulation coordinates it has the form
\[
                   S_i=\begin{pmatrix}I&M_i\\0&I\end{pmatrix},
\]
since the shear is in Fourier coordinates. The $M_i$ depend
prime-linearly on the chosen form coefficients. A basis coefficient
in one form changes each $M_i$ by a matrix of bounded prime rank,
by the one- or two-coordinate support over $K$ and the bounded field
degree. Sign corrections to Weyls have no effect on these label maps.

For any fixed invertible block-diagonal map $D$ between prime label
spaces of equal dimensions, compare $S_i L_i$ and $D S_j L_j$.
Their intersection codimension in either is
\[
       \operatorname{rank}
          \left(\pi_{L_i}\, S_i^{-1} D S_j\big|_{L_j}\right),
\]
where $\pi_{L_i}$ is the quotient map. This expression inside the rank
is affine in the random form coefficients with bounded-rank linear
generators. Indeed the product of the two off-diagonal parts through
$D$ is zero. Thus if the original codimension tends to infinity, so
does the new one in probability by Lemma~\ref{diffuse:affine-rank}.
The same is true with either $L_i,L_j$ replaced by spaces at bounded
dimension difference from them through common subspaces. We use this
simultaneously for finitely many block-diagonal maps, including
comparisons between two scalar multiples in one proposed field
orientation. In particular the distinct prime components stay
separated. In the correct orientations the common $K$ operations
already preserve every required identification by their simultaneous
action on the logical spaces.

% --- diffuse12 ---
\chapter{Recognizing the logical frames}\label{diffuse:recognize}

The readings of the quadratic experiment can grow too fast for a
direct appeal to moment determinacy. We give polynomial tests which
distinguish finite geometric states first. We must perform these tests
on the observed tuple, since its decomposition into individual
components was obtained in orbit norm.

\section{Conventions for the comparison}

We work with the original structured tuple and with its synthetic
counterpart of Chapter~\ref{diffuse:synthetic}. In either case
continue to write $h_b$ for the arrays under test. Choose a
representative of the recorded geometry on each of the bounded
descriptions. In a group of components let $g_{i,b}$ be the logical
coefficient vector of the $i$-th component of input $b$, so in
representative coordinates its physical expression is
\[
              h_{i,b}(P_i x)=\sum_{d\in K^k}
                          g_{i,b}(d) R_{c_i,d}(x).
\]
There are zero entries for inputs not using this component.
The index $i$ distinguishes all components, including ones with the
same charge in different physical orientations. The approximating
sum over $i$ for an original $h_b$ is in orbit $L^2$, with the
interpretation of Section~\ref{diffuse:record-geometry}. For the
synthetic tuple we may take the images of exactly these representatives
under the simultaneous operations, by
Section~\ref{diffuse:no-new}. For each input, the representations in
either tuple use the entire list of its components.

We use limiting coefficients in the descriptions. This means first
taking the joint laws of the finite approximations and all the data
being tested, and working along convergent subsequences. For any
fixed list of numerical operations on the tables, restrict to pieces
with bounded dimensions, bounded coefficients, and positive lower
bounds on all nonzero gaps and denominators needed. For conditions
in the limiting tables use tolerances tending to zero sufficiently
slowly in the finite approximations. For example a vector represented
to $o(1)$ in orbit norm in a frame can be replaced for the geometric
calculation by its limiting coefficient vector in that frame. All
the polynomial tests below are made on the observed arrays, with
scalar coefficients from the retained data. Such coefficients on
bounded pieces are allowed by \eqref{diffuse:synthetic-equality},
using bounded approximation in the limiting law. The comparisons
are taken against tests of those data before disintegration. Countably
many bounded pieces, rational choices of combinations, normalized
finite tables of transformations and polynomial tests suffice.
Equivalently one can couple the convergent scalar tables to converge
almost surely and check each asserted geometric approximation on
these realizations, keeping the original laws for the moment
comparisons. The analytic estimates for the tests are given in
Chapter~\ref{diffuse:point}.

\section{Isolating components by Weyl coefficients}

Use the prime-coordinate Weyls $W_z$ of
Section~\ref{diffuse:stabilizer}, with the half correction at odd
primes. For a physical prime space $V$ of size $D$ write
\[
             \int_z = D^{-1}\sum_{z\in V\oplus V^*}.
\]
Its total mass is $D$. The Weyl orthogonality identity is
\begin{equation}\label{diffuse:weyl-parseval}
       \int_z|\langle X,W_zY\rangle|^2=\|X\|_2^2\|Y\|_2^2 .
\end{equation}
It follows by expanding a rank-one operator in the Weyl basis.

Work separately at each physical prime dimension per row, with
the different inputs there treated as one tuple by the initial
identifications. In component $i$ let $\mathcal S_i$ be its
projective prime stabilizer, namely the Weyl labels acting by the
same scalar on all its nonzero entries. It contains the common
code stabilizer in these prime coordinates. Its dimension is
$\log_p D-O(1)$ on bounded descriptions. Take a generic scalar
combination $G=\sum_b t_b h_b$, real for binary signs and complex
allowed otherwise. It can be chosen with rational real and imaginary
parts so that on every component its combination $G_i$ is nonzero
and has precisely $\mathcal S_i$ as projective stabilizer. Indeed a
Weyl stabilizing a nonzero vector of a component must commute with its
code stabilizer. On the logical space there are only finitely many
such actions up to prime scalar phases. Avoid the finitely many zero
and eigenspace conditions on the coefficients that do not hold
identically for the tuple. The conditions can be tested from the
geometry because the logical Weyls and their actions are present
there. The same choices work for the transformed tuple.

Let
\[
          r(u)=\langle G,W_uG\rangle,\qquad
          \rho_i=\|G_i\|_2^2,\qquad \rho=\max_i\rho_i.
\]
For one component the coefficient vanishes off
$\mathcal S_i^{\perp_{\rm s}}$ by conjugation. On this space it is
one of a finite list of logical coefficients up to prime phases.
Its modulus is $\rho_i$ exactly on $\mathcal S_i$, by equality in
Cauchy--Schwarz. On that space its value is $\rho_i$ times the
conjugate of the Weyl eigenvalue, since the inner product is linear
in the first argument. For distinct components the cross coefficients
tend uniformly to zero. A Weyl preserves a pure Lagrangian, so this
follows from \eqref{diffuse:pure-projection} on the bounded pure
expansions. The sets $\mathcal S_i^{\perp_{\rm s}}$ of different
components intersect in $o(D)$ elements, by divergence of the
Lagrangian distances and the bounded dimension differences. These
statements also hold after the synthetic operations by
Section~\ref{diffuse:no-new}. Orbit $L^2$ errors of size $o(1)$
change the Weyl coefficients by $o(1)$ in supremum norm and in
$L^2(\int_u)$, by Cauchy--Schwarz and
\eqref{diffuse:weyl-parseval}.

Take a nonnegative real polynomial $p_0$ with value one at $\rho^2$,
vanishing on the smaller squared moduli of the single-component
coefficient lists, and vanishing to order at least two at zero.
One may square an interpolating polynomial. Write
\begin{equation}\label{diffuse:peak}
      p(u)=p_0(|r(u)|^2),\qquad
      p_z(u)=p(u)p(u+z),\qquad m_z=\int_u p_z(u).
\end{equation}
In these formulas $p(\cdot)$ denotes the polynomial weight, distinct
from the prime. In both $L^1(\int_u)$ and $L^2(\int_u)$,
\begin{equation}\label{diffuse:peak-approx}
                    p(u)=\sum_{\rho_i=\rho}\1_{\mathcal S_i}(u)+o(1).
\end{equation}
Indeed on the union of the stabilizer perpendiculars, of bounded
mass, this follows from the single-component values outside the
negligible intersections. Off the union use $\sup|r|=o(1)$ there,
\eqref{diffuse:weyl-parseval}, and the order of vanishing at zero.
For a uniform anchor $z$ in $\mathcal S_i$ at the top level, except
on a set of relative measure tending to zero,
\begin{equation}\label{diffuse:anchor}
          p_z(u)=\1_{\mathcal S_i}(u)+o(1),\qquad
          m_z=|\mathcal S_i|/D+o(1).
\end{equation}
The first error is in both norms as above. In replacing the two
factors of $p_z$ by \eqref{diffuse:peak-approx}, the boundedness
and the translation invariance of the measure give uniform errors.
Distinct spaces have translates meeting in $o(D)$ elements and
almost every such $z$ avoids the other spaces. This proves
\eqref{diffuse:anchor}.

The masses $|\mathcal S_i|/D$ are from a bounded list of powers
$p^{-j}$. Choose a nonnegative polynomial $c$ taking the reciprocal
on that list. For an anchor of component $i$ the expression
\begin{equation}\label{diffuse:anchor-vector}
          h_{b,z}=c(m_z)\rho^{-1}
                \int_u p_z(u) r(u) W_u h_b
\end{equation}
agrees with the component $h_{i,b}$ in orbit $L^2$ up to $o(1)$.
Indeed the operator approximates the projection for the prescribed
eigenvalues on $\mathcal S_i$, by \eqref{diffuse:anchor} and the
coefficient formula. That projection fixes this component and
annihilates the others up to $o(1)$, by
\eqref{diffuse:pure-projection}. Remove the whole top level by the
deterministic substitution
\[
           h_b\ \longmapsto\
          h_b-\rho^{-1}\int_u c(m_u)p(u)r(u)W_u h_b.
\]
The same argument shows that the result approximates the sum of the
remaining components in orbit norm. Repeat for each remaining level
using its residual $G,r,p$. Subsequent references to an anchor or
its polynomial use its own level.

For a level of size $l$ take $l$ anchors, with individual weights
$c(m_z)p(z)\int_z$. Multiply their product by
\begin{equation}\label{diffuse:distinct-anchors}
                  \frac{1}{l!}\prod_{a<b}
                         \big(1-p(z_a-z_b)\big)^2 .
\end{equation}
The resulting nonnegative weights agree in total variation up to
$o(1)$ with a uniform ordering of the components and independent
uniform anchors in their spaces. The single anchor weights have
mass one per component by \eqref{diffuse:peak-approx} and
\eqref{diffuse:anchor}. Two anchors from the same component have
uniform difference in its space. Two from distinct components have
difference uniform on a sum space of size $\omega(D)$, since the
intersection has size $o(D)$. Thus the difference test distinguishes
these cases, with vanishing error by the bounded weights and
\eqref{diffuse:peak-approx}. All estimates are on fixed bounded
data with the stated separations. This supplies polynomial selectors
for uniformly ordered components with their vectors and stabilizer
indicators.

\section{Matching a proposed field and logical basis}

Try all assignments of the ordered components to the places of the
description, with their specified physical dimensions, norm levels,
maps $P_i$, fields and charges. On a proposed group identify
$V=K^N$ and write $D=q^N$. For $w=(a,b)$ in $V\oplus V$ write
\[
 D_i w=\big(P_i a,\ x\mapsto
         {\rm Tr}_{K/\F_p}(c_i b^* P_i^{-1}x)\big).
\]
Then $\mathcal W_i(w)$ on the physical input is $W_{D_i w}$ times
$\psi_K(c_i(u-\delta_p)b^*a)$, where $\delta_p=1/2$ at odd primes
and $0$ at the binary prime, with $u$ as in \eqref{diffuse:K-Weyl}.
Use the polynomial
\begin{equation}\label{diffuse:dg}
          d(w)= E_0(w)\prod_{i,\ \lambda\in K^\times}
                            p_{z_i}\big(D_i(\lambda w)\big).
\end{equation}
Here $E_0$ tests the scalar actions for these Weyls. For a given
$i,\lambda$ read the eigenvalue as the corrected
$\overline{r(D_i(\lambda w))}/\rho_i$, with $r$ from the appropriate
residual level. Require all eigenvalues to be $+1$ except in binary
symmetric type, where they must agree over $i$ for each $\lambda$.
One can additionally require them to be signs there. Use squared
polynomial interpolation on the finite list of possible eigenvalues.
All these polynomials are bounded on bounded inputs with the
prescribed gaps.

For a correct assignment the weight $d$ agrees with $\1_{S_0}$ up
to $o(1)$ in $L^1(\int_w)$ and $L^2(\int_w)$. This follows from
\eqref{diffuse:anchor}, since the prime maps $D_i(\lambda\,\cdot)$
are bijections. The eigenvalues used in the test have the stated
values up to $o(1)$ on their respective stabilizers outside sets
of $o(D)$ elements. For a general assignment the mass tends to zero
unless the projective spaces in the product have common intersection
of prime dimension at least $\log_p D-O(1)$ in these coordinates.
In particular all pairs then have this property. By
Section~\ref{diffuse:no-new} the necessary pair comparisons for the
synthetic tuple may also be checked before the synthetic operations,
since the identifications of Weyl labels are block diagonal. All
assertions about diverging comparisons for that tuple hold in
probability, which suffices for the bounded-piece calculations.

To evaluate the comparisons, write $T_i$ for the pulled-back prime
polar before the experiment and represent it by
\[
              T_i(y,x)={\rm Tr}_{K/\F_p}(c_i y^* M_i x)
\]
with $M_i$ prime-linear. The sign convention for its Weyl graph is
$b=-M_i a$. Indeed each projective space is at bounded distance
from this graph by the bounded support and code dimensions, as in
Section~\ref{diffuse:stabilizer}. Comparing at $\lambda=1$ gives
bounded rank of all the differences $M_i-M_j$. Comparing the
different $\lambda$ shows that the common operator commutes with
each scalar multiplication by $\lambda$ modulo bounded rank.
In the trace pairing this gives exactly the adjoint action of
$\sigma(\lambda)$ against $\lambda$. Since the $c_i$ are fixed by
$\sigma$, the common graph also gives
\eqref{diffuse:oriented} modulo bounded rank. Thus all the alleged
members belong to the same actual group and the proposed field
is contained in its actual adjoint field with matching involution.
The number of groups has been specified, so no splitting is
possible. The multiset of field sizes is specified as well, hence
all those field inclusions are equalities.

Test the mass $\int_w d(w)$ against $q^{-k}$ by a nonnegative
polynomial with value one there and zero at zero and the other
possible masses. On the surviving high identifications the list is
finite. The relation to actual identifications is given by the
changes at the end of Section~\ref{diffuse:frames}, and the maximal
$S_0$ is defined from those identifications and the tuple. In
particular the logical dimension is preserved by them. It is
harmless to use all powers $q^{-j}$ up to the largest logical
dimension in the bounded description.

The transform
\begin{equation}\label{diffuse:logical-label-gate}
                 B(w)=q^k\int_z d(z)\psi_K([w,z])
\end{equation}
agrees with $\1_{S_0^\perp}$ to $o(1)$ in supremum norm and in
$L^2(\int_w)$ on a correct group, by the two estimates for $d$,
the Fourier isometry and trace duality on $K$-linear spaces.
Thus $q^{-k}|B(w)|^2\int_w$ selects a uniform lift of a uniform
logical label up to $o(1)$ in total variation. Choose $2k$ such
labels and require their entire $K$-pairing matrix to be the
canonical one, testing also the diagonals in Hermitian type and
singularity of each label in binary symmetric type. These tests use
finite character sums. Divide by their positive success probability
in the $2k$-dimensional quotient. This selects a uniform basis of
the indicated kind with uniform lifts. In binary symmetric type also
choose independent additive sign characters, uniform on every axis.
The logical Weyls of any label are now implemented by finite products
of the physical Weyls and the finite scalar corrections of
Section~\ref{diffuse:frames}. This includes the corrected additive
action on each binary singular axis.

For each component the table
\[
              \langle h_{i,b},
                   \mathcal W^{\rm log}_{i,v} h_{i,b'}\rangle
                       \qquad(v\in K^{2k},\ b,b'\text{ inputs})
\]
determines all its logical outer products by the Weyl matrix basis.
Use \eqref{diffuse:anchor-vector} in place of the component and test
for the table of the representative by squared polynomial
interpolation. The possible tables come from the finite changes of
identification and of logical frame. Following a match, the actual
coefficient vectors in the chosen frame differ from the prescribed
$g_{i,b}$ by just one common phase $\theta_i$ on each component,
up to the limiting errors. These phases are from finite lists too,
by the normalizations in Section~\ref{diffuse:frames}, and are
signs for binary symmetric type. For any $b$ with $g_{i,b}\ne0$,
expand the matrix
\[
                   e_d g_{i,b}^*/\|g_{i,b}\|^2
\]
in the logical Weyls and apply it to the approximating component.
Here $*$ on a complex matrix denotes the usual matrix adjoint.
The output is a polynomial implementation of
\begin{equation}\label{diffuse:nominal-pre}
                      Y_{i,d}=\theta_i R_{c_i,d}
\end{equation}
in orbit norm, with error tending to zero. We display the vector in
aligned physical coordinates. Putting the arguments into these
coordinates uses just the indicated rowwise maps $P_i$.

\section{Residual phases and the coarse descriptions}

In odd symmetric type use the sublattice of integer lists
\begin{equation}\label{diffuse:phase-lattice}
             \sum_i z_i=0\pmod{2},\qquad
                        \prod_i\omega_{c_i}^{z_i}=1 .
\end{equation}
For a nonzero member put $m=\sum_i |z_i|$ and repeat each charge
$|z_i|$ times with sign $\epsilon_i=\operatorname{sgn}z_i$.
There is a totally isotropic code of dimension $m/2$ in the
diagonal form with entries $\epsilon_i c_i$ on these slots. Indeed
the determinant test for splitting is
\[
            \kappa\left((-1)^{m/2}
                      \prod_{i}(\epsilon_i c_i)^{|z_i|}\right)
                   =\prod_i\omega_{c_i}^{z_i}=1
\]
where zero multiplicities are omitted. This follows from
$\varepsilon_q^2=\kappa(-1)$. For the determinant test itself,
diagonalize the form and split off hyperbolic pairs. Any nonsingular
form in three variables has a nonzero zero, since each of two
scaled square sets has size $(q+1)/2$ and their sum is the whole
field. An isotropic vector can be paired to form a hyperbolic
plane by adjusting a vector pairing to one with it. The last
two-dimensional diagonal plane splits exactly when its negative
determinant is a square. These observations prove the test.

On the code average the signed product of $Y_{i,0}$, placing each
scalar coordinate column of the arguments independently and uniformly
in the code. This is a balanced pattern as in the proof of
Proposition~\ref{diffuse:synthetic-moments}. Its value is
$\prod_i\theta_i^{z_i}$. Indeed the common linear support in
\eqref{diffuse:reference} of codimension $s$ has simultaneous
probability $q^{-sm/2}$, cancelling the magnitudes. The homogeneous
phases cancel by isotropy and the normalizers cancel by
\eqref{diffuse:phase-lattice}. Require this scalar to equal one
for generators of the lattice, again by squared polynomial
interpolation. The use of orbit approximations in this step is
justified by the balanced $L^2$ inequality.

The annihilator of \eqref{diffuse:phase-lattice} on the torus is
generated by the common sign and the vector $(\omega_{c_i})_i$.
Indeed it is the dual of the finite image of the two displayed
homomorphisms, and characters there extend to the finite product
group, for example by adjoining generators one at a time and taking
roots. The square of the latter vector is a common sign, so there
is at most one bit $\iota$ left after absorbing an allowed frame
sign. If the vector is itself a common sign we use no bit.

In Hermitian type require the analogous tests for the lattice of
even total sum. Every nonsingular even-dimensional Hermitian form
splits, by surjectivity of the norm for a diagonal plane. Such a
form can be diagonalized by taking successive orthogonal complements
of vectors of nonzero norm, which exist by trace nondegeneracy.
The normalizer $(-1)^s$ cancels on even lists. Thus the phases
agree up to a single common sign $(-1)^\iota$ relative to the
specified positive frame convention. In binary symmetric type
compare the products on two equal aligned arguments for all pairs
of components. These averages are $\theta_i\theta_j$ since the
reference vector is the same real unit. Require them all to be one,
then absorb the common sign.

The outputs after these tests are therefore implementations of
\begin{equation}\label{diffuse:nominal}
     Y_{i,d}=
     \begin{cases}
        \omega_{c_i}^{\iota} R_{c_i,d}&\text{odd symmetric},\\
        (-1)^\iota R_{1,d}&\text{Hermitian},\\
        R_{1,d}&\text{binary symmetric}.
     \end{cases}
\end{equation}
When no bit is required take $\iota=0$. We refer to the tuple of
group data modulo the residual phase, and omitting the absolute
binary support parities, as the \emph{coarse description}. In
binary symmetric type we retain the relative parity coloring of
the logical maximal spaces, which is determined up to interchange
by the logical form as shown below. The tests use one representative
of each coarse description. They never discard a match based on an
untested bit. The actual recorded geometry includes the full data.

After division by the positive proportion of successful assignments
and matches, the sampling weights just constructed select uniform
names among all matches to those coarse representatives. To justify
the uniformity, the initial permutations within each norm level have
identical probabilities, and a successful match necessarily preserves
the norm of each generic combination, even if a residual phase is
changed. The choices of logical bases in a group and their lifts have
identical probabilities. Reidentifying the physical spaces changes
these choices by simultaneous linear substitutions, field
identifications and the label similitude described in
Section~\ref{diffuse:frames}. These are bijections of the basis lists
and lifts, including the sign choices on the binary axes. In
particular the number of lifts per match is constant, and arbitrary
choices of common frame signs have constant multiplicity where they
are available. Composition with an automorphism of the coarse
description thus permutes the matches with their probabilities.
Equivalently one can enumerate all the assignments in a sum of
equal weights and use the indicated logical sampling at each
assignment. The success proportion depends only on the finite
description. There is at least one successful match by construction,
and on bounded pieces the normalizing constants are bounded.

In particular identical coarse groups have exchangeable names, and
their internal symmetries act independently. In odd symmetric type
a change of identification alters $\omega$ by at most a common sign
and a relabeling, since field automorphisms preserve the quadratic
character. Thus a symmetry acts on a residual bit either trivially or
by flipping it independently of the other data. The same holds for
the Hermitian sign. In binary symmetric type the absolute parity
colorings are either preserved or interchanged by every symmetry.
When neither value of a bit or parity can be interchanged by an
internal symmetry, the numbers of each value among identical coarse
groups are prescribed by the full recorded geometry. Otherwise the
uniform naming includes the corresponding independent interchanges.
In both cases the same naming rules apply before and after the
synthetic operations.

% --- diffuse13 ---
\chapter{Polynomial tests at the original point}\label{diffuse:point}

We verify that the polynomial operations just described can be used
in the moment comparison at zero, including all normalizations. The
argument uses the identity for arbitrary subgroups. In particular it
does not require a free common translation in a test.

\section{Eliminating the label sums}\label{diffuse:eliminate}

Consider any fixed product of nominal readings, with arguments zero
or prescribed by a fixed prime-linear pattern row by row. The arguments
may also be at independent uniform points. Integrate the product with
the naming weights of Chapter~\ref{diffuse:recognize}. Every use of a
component, table or weight in this prescription means its polynomial
implementation. We shall also apply one extra signed stabilizer
average to each nominal output before evaluation. In the aligned
coordinates of component $i$ this is
\begin{equation}\label{diffuse:extra}
            q^k\int_w d(w)\,e_i(w)\mathcal W_i(w).
\end{equation}
Here $e_i=1$ in the homogeneous cases (odd symmetric and Hermitian),
and in binary symmetric type it is the polynomial estimate for the
conjugate eigenvalue on $S_0$ from \eqref{diffuse:dg}. The ideal
average fixes the ideal outputs. Each occurrence of the average
can use its own summation variables.

\begin{lemma}\label{diffuse:point-polynomial}
The integrations just specified expand into finite linear combinations
of the homogeneous averages in
\eqref{diffuse:synthetic-equality}, with coefficients independent of
the window size on a fixed description. The same holds for finitely
many copies, conjugations, and fixed powers of the readings with or
without \eqref{diffuse:extra}. One may additionally integrate a
reading of the vector before \eqref{diffuse:extra} at $x+a$ against
$q^k d(w)\int_w$, with $w=(a,b)$, and test its absolute even powers
there.
\end{lemma}

\begin{proof}
Expand all finite character conditions by Fourier inversion on the
fields concerned. Each label sum is $\int_{a,b}=\E_a\sum_b$. The
modulation variable $b$ appears only in additive characters of forms
linear in that variable. Their other arguments are linear combinations
of translation and evaluation variables, including possible zero
arguments. This follows from the Weyl formula, the pairing in
\eqref{diffuse:logical-label-gate}, the pairing and singularity
conditions on the logical list, and the fact that all identifications
of labels used in these sums act separately on the translation and
modulation coordinates. Conjugations over the quadratic extension
are prime-linear. A sum over $b$ therefore gives $D$ times the
indicator of a homogeneous prime-linear equation in the other
variables, with the corresponding $D$ for this integration.

These equations have full row rank. We detail the pivots to account
for the unnormalized sums, including when all free evaluations are
zero. Each ordinary integration has an occurrence of a correlation
$r$ or its conjugate with its own average over a physical point $x$.
For an anchor $z$ use one from $p(z)$. For $p_z(w)$ used as a weight
in a $w$ integration take one from its unshifted factor $p(w)$.
For \eqref{diffuse:dg} use the unshifted factor in one specified
$i,\lambda$ with $\lambda\ne0$. The same choice applies to
\eqref{diffuse:extra}. For a deterministic level removal use its
$p(w)$ factor. All terms have the indicated occurrences because
$p_0$ has no constant term. In the equation for that integration's
modulation variable the coefficient of this $x$ is invertible.
Indeed it is the physical trace pairing with invertible changes
of variables. The $x$ is private to the scalar correlation, except
that in expanding residual inputs at this point it can enter
the equations of the deeper integrations. Eliminate those first.
The chosen occurrences in a factor $p(w)$ do not involve the
anchor $z$ and do not enter any enclosing evaluation argument.
Consequently each ordinary equation can be eliminated by its own
private point, from the inside out.

For a logical generator $w$ use the translation variable of the
private $z$ integration in one copy of
\eqref{diffuse:logical-label-gate} from $|B(w)|^2$. After the
ordinary eliminations its coefficient is invertible in the $b_w$
equation by the trace pairing. No other logical generator equation
contains this private translation. Additional tests of the pairing
matrix and quadratic conditions involve only the logical list.
This proves the rank assertion. Arguments $x+a$ in the last part of
the lemma leave exactly the same pivots. Thus each factor $D$ is
cancelled by the probability $D^{-1}$ of its equation. All remaining
averages are normalized averages of the original inputs at
homogeneous rowwise linear patterns. Their image groups are the
subgroups permitted in \eqref{diffuse:synthetic-equality}.
\end{proof}

Consequently all fixed absolute moments of the polynomial outputs
under the nonnegative sampling weights are bounded in integrated
expectation on bounded descriptions. For even powers use
Lemma~\ref{diffuse:point-polynomial} and H\"older with the original
point bounds and the synthetic bounds in
Proposition~\ref{diffuse:synthetic-moments}. For an arbitrary
prescribed evaluation point the same pivots eliminate the equations
with affine right sides. H\"older at the resulting prescribed points
still gives the moment bounds before averaging. We use equality of
moments between the two experiments only at zero and on homogeneous
patterns.
It also proves the bounds for powers of integrals by using separate
variables for the copies. The estimates apply to the anchor
approximations before any logical tests, and to the positive
integration against $d$ alone in the last part of the lemma.

For use with convergence in probability, the total sampling masses
are bounded on bounded orbit norms with the prescribed gaps, uniformly
in window size. In fact \eqref{diffuse:weyl-parseval} and
$\sup|r|\le\|G\|_2^2$ bound $\int p$ and $\sup p$, hence all
$m_z$, all the level subtraction operators and anchor operators
by induction. A single factor with invertible argument bounds
$\int d$, and all other factors are bounded. The integral of
$|B|^2$ is controlled by Plancherel. Matrix coefficients and
the phase-comparison averages are bounded by the orbit norms,
using the balanced inequality for the latter. The same reasoning
gives polynomial bounds in the orbit norms when needed outside
a fixed bound. Our probes have bounded orbit norms, and we may
use bounded pieces on the synthetic side throughout. In particular
errors of vanishing sampling mass cost $o(1)$ in every fixed
integrated polynomial comparison by the higher moment bounds.

\section{Passage to the ideal outputs}

Work on good matches as in Chapter~\ref{diffuse:recognize}, using
total variation agreement of the weights with uniform naming up to
vanishing errors. This agreement concerns the masses, before any
unbounded readings. In one matched group let $L_0$ be the physical
vertical space of labels $(0,b)$ and set
\begin{equation}\label{diffuse:rJ}
       r=\dim_K(S_0\cap L_0),\qquad
       J=\text{image of }S_0^\perp\cap L_0
                                      \text{ in }S_0^\perp/S_0 .
\end{equation}
The integer $r$ here is unrelated to a Weyl coefficient. The
translation projection of $S_0$ has codimension $r+k$, and the
common physical support of the code has measure $q^{-r}$. The last
assertion follows from the vertical constraints, which cut out a
linear or affine space of that measure. The diagonal of the signed
stabilizer projector is constant and positive there, by retaining
just the vertical terms.

The ranks $r$ are tight on the good outcomes, with every fixed
exponential moment bounded there. Indeed in each group there is a
component of norm bounded below on the bounded piece in question.
Its approximation by \eqref{diffuse:anchor-vector} has at least a
fixed positive $L^2$ norm restricted to the code support if the
orbit error is sufficiently small. Its $L^b$ norm for $b>2$ is
then at least a constant times
$q^{r(1/2-1/b)}$ by H\"older. The anchor approximations have all the
integrated orbit moment bounds just established. One can apply this
argument simultaneously to all groups on the portion of the
uniform naming measure and the polynomial measure that they share,
with discrepancies of vanishing mass. On the complement we need
no moment assertion for the ideal readings at finite windows.
The good portion carries full limiting probability and the
estimates there imply tightness and the same moment bounds in
the limiting law.

Let $h'$ be a nominal vector before \eqref{diffuse:extra}, and
evaluate the signed average at any prescribed $x$. With the exact
stabilizer kernel the pointwise error caused by an orbit $L^2$
error in $h'$ is bounded by the latter times $q^{(r+k)/2}$.
Indeed the positions $x+a$ are uniform on a translate of a
subspace of index $q^{r+k}$. On bounded $r$ we can also replace
the approximate kernel by the true one. For detail put
\[
                 \mu(w)=q^k d(w),\qquad
                 \nu(w)=q^k\1_{S_0}(w)
\]
as densities relative to $\int_w$. The integral of $|\mu-\nu|$
tends to zero on good matches. For the excess $(\mu-\nu)_+$
use Cauchy--Schwarz with this discrepancy and the bounded integrated
second moment of $h'(x+a)$ against $\mu$, from
Lemma~\ref{diffuse:point-polynomial}. For the excess
$(\nu-\mu)_+$ use the analogous bound against $\nu$ from the
index estimate. The bounded correcting eigenvalue in the binary
case converges in measure on the common part of the two densities,
so its error is handled by the same estimates. These arguments
give convergence in probability under the sampling measure for
each nominal output, first with $r$ bounded and then by tightness.
They work also with uniform evaluation points and for any fixed
finite list of evaluations.

Every ideal output has amplitude at most $q^{(r+k)/2}$ by the
projection diagonal. Hence the good-portion bounds and the integrated
polynomial estimates allow passage to all fixed moments of the
readings and their products of pattern averages. This argument
explains the purpose of \eqref{diffuse:extra}. Orbit approximation
alone after a homogeneous frame choice would not justify such a
passage at a prescribed point.

Finally the actual input values $h_b(0)$ are represented in
probability by the sums of the ideal outputs
\eqref{diffuse:nominal} with their specified coarse coefficients.
For the initial approximation by $h_b^\flat$ use the equivariance
before the homogeneous choices as in
Section~\ref{diffuse:record-geometry}. Inside the preliminary finite
code an $o(1)$ coefficient change costs $o(1)$ at zero on bounded
rank events, by the same amplitude bound. Here the preliminary code
can be taken inside the final code's bounded-dimensional enlargement,
with stabilizer contained in $S_0$, so its vertical rank is at most
$r$ and its free dimension is bounded. The corresponding assertion
in the synthetic experiment follows by transporting this entire code.
Thus the identification of the input at the original point needs
no equivariance of the names obtained after choosing a logical
frame.

\section{State tests}

The subspace $J$ in \eqref{diffuse:rJ} is maximal isotropic of
dimension $k$, totally singular in binary symmetric type, since
$\dim_K(S_0^\perp\cap L_0)=k+r$. For any permitted logical maximal
space $L$ put
\[
          j(L)=\dim_K(J\cap L),\qquad s_L=r+j(L).
\]
The physical lift of $L$ has intersection dimension $s_L$ with
the vertical, so the physical support of its reference ray has
codimension $s_L$. Use $Z_0$ for the standard logical vertical and
write $s=s_{Z_0}$.

Fix a component of the group. In aligned arguments write $Y_c(x)$
for the row of \eqref{diffuse:nominal} over $d$, with its charge $c$.
Its length on the active support is $q^{(r+k)/2}$, and it vanishes
off this support of measure $q^{-r}$. This is the diagonal of the
orthogonal projector in the probability-normalized function space.
The row is a left eigenvector for all logical Weyls of $J$ at an
active point, since each such label has a vertical lift. For any
$v\notin J$ a scalar multiple of a label in $J$ has nontrivial
commutator with $v$, by trace duality. This gives the polynomial
tests
\begin{align}
        M&=q^{-2k}\E_x\|Y_c(x)\|^4=q^r,\notag\\
        M_v&=q^{-2k}\E_x
          |Y_c(x)\mathcal W_{c,v}^{\rm log}Y_c(x)^*|^2
                        =q^r\1_{\{v\in J\}} . \label{diffuse:state-M}
\end{align}
Here $\mathcal W_{c,v}^{\rm log}$ is the fixed logical matrix at
charge $c$ in the named coordinates. Thus no choice of physical
lift is needed in this polynomial. In the homogeneous cases the
vertical eigenvalues at zero are all $+1$, and the row there has
nonzero zeroth entry by linearity of the reference support.
Its entire value is therefore determined by $J$ and its zeroth
entry, because the commuting logical matrices have a single
common $+1$ line.

In odd symmetric type take the reference vector for each $L$ in
the specified logical transformations of
Section~\ref{diffuse:frames}, coherently over the charges. Its
value at zero, a linear combination of the nominal row readings, is
\begin{equation}\label{diffuse:odd-Z}
              Z_{L,c}=q^{s_L/2}\tau_L\omega_c^{s_L+\iota},
              \qquad \tau_L\in\{1,-1\}
\end{equation}
with $\tau_L$ common over the charges, by
\eqref{diffuse:reference}. Put $\tau=\tau_{Z_0}$. When a bit
is present, another polynomial test is
\begin{equation}\label{diffuse:odd-Q}
                  Q_L=(-1)^{r+\iota}q^r(-q)^{j(L)} .
\end{equation}
Use the square of \eqref{diffuse:odd-Z} if $\kappa(-1)=-1$.
If $\kappa(-1)=1$ and the bit is nontrivial, two charge types of
opposite quadratic character occur, since otherwise $\omega$
is a common sign. Use \eqref{diffuse:odd-Z} at one type times its
conjugate at the other. In Hermitian type the corresponding
reference reading is
\begin{equation}\label{diffuse:hermitian-Z}
                Z_L=(-1)^\iota(-q_0)^{r+j(L)} .
\end{equation}

In binary symmetric type let $\pi$ denote the support codimension
parity of the physical logical reference. Then
$\pi=r+j(Z_0)\pmod2$. On its active event the row at zero is, up
to sign, one of the $q^k$ real eigenvectors of the commuting
logical Weyls of $J$, taken with the prescribed length. The
joint eigenlines form an orthogonal basis, by a logical frame
change putting $J$ in vertical coordinates and allowing the
binary sign choices. Outside the active event the row is zero.
The state $(r,J)$ is defined in both cases. We shall derive the
active probability at zero, without assuming it to be the orbit
fraction.

By the preceding sections all joint polynomial moments of the
displayed tests over the named groups agree between the actual and
synthetic experiments in the limit. We may include products with
point readings at zero, in particular one or two entries in each
binary group. This holds conditionally on the retained data of
Proposition~\ref{diffuse:synthetic-moments}. Indeed we have compared
the integrals against arbitrary bounded tests of those data, with
coefficients localized as above, and there are only countably many
moments on each piece. The input values at zero are recovered from
the same named outputs. We next calculate the synthetic laws and
prove that the indicated moments determine the required joint
distributions.

% --- diffuse14 ---
\chapter[The reference laws]{The reference laws of the named groups}\label{diffuse:reference-laws}

We calculate the limiting synthetic variables. The calculation is for
a fixed named group. Choose the names before the random operations
and transport them. This has the required law after the operations,
since conjugation bijects the sets of matched bases with their
lifts, and preserves the normalization conventions. The comparison
of identifications in Section~\ref{diffuse:no-new} holds with
probability tending to one on the bounded descriptions. Under a
reidentification the random form in the Fourier multiplier remains
uniform. Indeed the coordinate substitutions and field isomorphisms
are bijective, and any common charge change is compensated by
rescaling the form and changing the dual labels. In binary symmetric
type the extra common sign stays fair. Thus the ensuing calculation
is conditional on the prechosen names, with independent operations
for different groups.

\section{Ranks of random forms}

For the three types use the parameter
\[
 e=\begin{cases}
   -1 &\text{binary symmetric},\\
    1 &\text{odd symmetric},\\
    0 &\text{Hermitian}.
 \end{cases}
\]
The corresponding matrices of polars or Hermitian forms are
alternating, symmetric, and Hermitian, respectively. We count
Hermitian matrices over the fixed field and express all counts
as powers of $q$. In dimension $l$ there are $q^{l(l+e)/2}$
matrices. Let $a_l$ be the probability of nonsingularity under
the uniform law. In the alternating case $a_l=0$ at odd $l$,
and at positive even $l$,
\[
                     a_l=(1-q^{1-l})a_{l-2}.
\]
Expose the first row and, if nonzero, split off a symplectic pair.
After completing the first vector and its partner to a basis, the
remaining form is uniform, since clearing the pair adds a fixed
alternating correction conditional on the cross entries.

In the other cases put $Q=q^{(1+e)/2}$. For $t\ge1$,
\begin{equation}\label{diffuse:rec}
             a_{t+1}=(1-Q^{-1})a_t
                         + Q^{-1}(1-q^{-t})a_{t-1}.
\end{equation}
For a nonsingular leading block the Schur complement is uniform
on the $Q$ possible scalars. A block of corank one succeeds exactly
if the additional vector pairs nontrivially with its radical, of
probability $1-q^{-1}$. Larger corank cannot succeed. The probability
of corank one in size $t$ is
\[
          \frac{q^t-1}{q-1}\,
             q^{-t+(1-e)/2}a_{t-1},
\]
by choosing its radical line and then the quotient form. This gives
\eqref{diffuse:rec}. Successive differences are summable since their
absolute values satisfy a recursion bounded by $Q^{-1}$ times the
previous absolute difference plus $Q^{-1}q^{-t}$. The limit is
positive since the new term is at least $1-Q^{-1}q^{-t}$ times the
lesser of the previous two, and $a_0,a_1$ are positive. The
alternating probabilities on even sizes also have a positive limit.

For odd symmetric type let $d_l$ be the mean quadratic character
of the determinant given nonsingularity. The Schur complement in
the first case of the recurrence is conditionally uniform on
nonzero elements, so its contribution vanishes. In the second
case the remaining determinant after taking the quotient form
is a negative square, by the two coordinates of the radical and
the added vector. The quotient form is uniform nonsingular and
basis determinants cost only squares. Consequently
\[
           |d_{t+1}|\le
                 q^{-1}(1-q^{-t})\,\frac{a_{t-1}}{a_{t+1}}
                                                     |d_{t-1}|.
\]
The factor tends to $1/q$, proving asymptotic fairness.

Put $\Delta_s=\prod_{j=1}^s(1-q^{-j})$, including $\Delta_0=1$.
Choosing the radical of dimension $s$ in dimension $l$ and then
the quotient gives the corank probability
\[
       q^{-s(s+e)/2}
              \frac{\Delta_l}{\Delta_s\Delta_{l-s}}a_{l-s},
                  \qquad 0\le s\le l.
\]
Here the number of possible radicals is
$q^{s(l-s)}\Delta_l/(\Delta_s\Delta_{l-s})$, by counting ordered
independent lists and dividing by the number of bases. Thus as
$l\to\infty$ the limiting probability is
\begin{equation}\label{diffuse:radical-law}
                       C_e\,q^{-s(s+e)/2}/\Delta_s ,
\end{equation}
on the given parity of $s\equiv l\pmod2$ in alternating type and
on all nonnegative integers otherwise. The positive constant
$C_e$ is the corresponding limit of $a_{l-s}$, with field
dependence implicit. The same order of upper bound holds uniformly
at finite sizes, giving bounded exponential moments of every fixed
order.

We will also use the following elementary observation about quotient
forms. On a fixed number of independent dual labels a uniform
nonsingular inverse form in growing dimension restricts in the
limit to a uniform form of the same type, even conditional on
either odd determinant character. To see this use invariance under
basis changes to place the labels as a uniform independent list
in any fixed nonsingular model. One may first use independent
uniform vectors, rejecting linear dependencies with probability
tending to zero. For a nontrivial additive character of the
permitted entries the exponent is a prime quadratic with polar
rank tending to infinity. A nonzero cross coefficient gives an
invertible cross block by nonsingularity and trace duality. With
only diagonal coefficients the same conclusion follows from one
diagonal block, using the odd characteristic or, for a Hermitian
diagonal, the polar $\operatorname{Tr}_{K/K_0}\mathcal L$ followed
by the fixed-field trace. An alternating form only has cross
coefficients. Quadratic differencing now gives a vanishing average
of every nontrivial character, which proves the assertion. The proof
is uniform over the original nonsingular model.

\section{The synthetic row}

For a finite label space $D_0=K^k$ define a field $X_c(d)$,
$d\in D_0$, simultaneously for the charges, by the following rule.
Choose $s$ by \eqref{diffuse:radical-law}, with the prescribed
parity $\pi$ in binary symmetric type. Conditional on $s$ take
a uniform linear map $\gamma:D_0\to K^s$ and an independent uniform
homogeneous form $Q$ of the indicated type on $D_0$. In the
Hermitian case the form is the diagonal of a uniform Hermitian
matrix. Use independent extra parameters $a\in K^s$ uniform and
$b\in\F_2$ fair in binary symmetric type, and $\tau$ a fair sign
in odd symmetric type. Set
\begin{equation}\label{diffuse:X-field}
 X_c(d)=
 \begin{cases}
 q^{s/2}\1_{\{\gamma(d)=a\}}(-1)^b\psi_K(Q(d))
                                  &\text{binary symmetric},\\
 q^{s/2}\tau\omega_c^s\1_{\{\gamma(d)=0\}}\psi_K(cQ(d))
                                  &\text{odd symmetric},\\
 q^{s/2}(-1)^s\1_{\{\gamma(d)=0\}}\psi_{K_0}(Q(d))
                                  &\text{Hermitian}.
 \end{cases}
\end{equation}
In binary symmetric type the square coefficients in $Q$ supply
all linear signs on taking trace. The only charge in the first
and third lines is $1$. The other line may be used with all
$c\in K^\times$.

\begin{proposition}\label{diffuse:synthetic-row}
For the named group, the limiting row of the synthetic frame at
zero before the residual factors in \eqref{diffuse:nominal} has
law \eqref{diffuse:X-field}. These fields are independent for
the different groups conditional on the initial names. The
nominal readings also include the indicated residual factors.
\end{proposition}

\begin{proof}
Use the unitary Fourier transform with negative exponent and the
charge-scaled pairing. The physical reference vector of
\eqref{diffuse:reference} transforms to a vector supported on a
linear space $U\le K^N$ of dimension $l$ in the homogeneous
cases, and on an affine translate of such a space in binary
symmetric type. Here $l\to\infty$. Indeed every component has
a candidate ray with growing Fourier support dimension by
\eqref{diffuse:high} and the argument in the proof of
Proposition~\ref{diffuse:synthetic-moments}. The reference has
bounded Lagrangian distance from such a ray on bounded pieces,
so this dimension changes by only a bounded amount. The
reference transforms have common support across the charges, and
on it their homogeneous expression is
\begin{equation}\label{diffuse:fourier-reference}
                   q^{(N-l)/2}\tau'\omega_c^{-l}
                                      \chi_c(Q'(x)).
\end{equation}
This follows because $\omega_c^N$ times the transform preserves
the normalizations of Section~\ref{diffuse:frames}. The sign
$\tau'$ is common and is $+1$ for Hermitian type. In the binary
case use the corresponding affine expression with common signs.

For clarity, use a complement to $U$ and affine coordinates based
at the reference support. The transformed translates with logical
label $d$ have supports shifted in the complement by $v(d)$,
and on $U$ acquire linear characters with labels $h(d)$ and
a phase of the prescribed type in $d$. In the homogeneous cases
these are $K$-linear maps $v,h$ with the usual conjugate-dual
coordinates for the characters. The constant correction is a
homogeneous form under the appropriate character. This follows by
applying a translation Weyl whose two label coordinates depend
linearly on $d$, and expanding the quadratic at the shifted position.
In Hermitian type the scalar $b^*a$ for these Weyls lies in the
fixed field by isotropy, so the correction with $u+\sigma(u)=1$
is a Hermitian diagonal under the fixed-field character. In the
binary case the corresponding assertions hold for differences
from $d=0$, with affine quadratic corrections under trace. In
all cases the map $d\mapsto(v(d),h(d))$ is injective. If both
labels vanish the physical reference eigenray is preserved, which
for a logical translation occurs only at zero.

The synthetic form adds an independent uniform block on $U$ and
an independent uniform mixed block between $U$ and its complement.
With probability tending to one over the choice of the mixed
block the new linear labels $h'(d)$ are injective. On $\ker v$
they were already injective, while
for each $d$ with $v(d)\ne0$ the added mixed contribution is
a uniform label on $U$. The reference on $U$ has a uniform
matrix of the indicated type after adding its old quadratic,
still independent of the mixed block. In the binary case the
affine choice of origin changes only linear and constant signs
in this assertion. Given the polar, the free square coefficients
provide a uniform independent linear character on $U$.

Let $s$ be the corank of this matrix. Its radical is uniform among
$s$-spaces. Evaluating the fixed independent character labels
on a uniform ordered basis of this radical gives a uniform
$K$-linear map $\gamma$ in the limit, by using independent
uniform vectors before rejecting dependencies, and using
conjugate-dual coordinates if necessary. In binary symmetric
type the linear signs on the radical give the independent offset
$a$. Summing over the radical in Fourier inversion therefore
imposes precisely the conditions in \eqref{diffuse:X-field}.
In the homogeneous cases, on the subspace of surviving $d$ the
corresponding labels on the nonsingular quotient are independent
on a basis, since $h'$ was injective. Completing the square on
that quotient gives a form of the designated type on these
labels. Its restriction is asymptotically uniform by the
inverse-form observation above, even conditional on the odd
determinant type. Scalar factors in the completion are fixed
nonzero scalars in the appropriate field and have no effect on
uniformity. This calculation uses the same form for all charges,
since the quadratic and character in the inverse transform are
both scaled by $c$.

In the binary case take any solution for the offset when it exists,
and use the kernel of $\gamma$ as the direction of the surviving
affine space. Summing the nonsingular quadratic signs with added
linear labels gives a sign function of those labels. Its polar is
the inverse alternating form, as follows by shifting to remove each
linear label with the nonsingular polar. The uniform residual
linear character on the quotient makes its linear part on the
surviving direction uniform, by nondegeneracy and independence
of the labels on a basis. The extra fair common sign makes its
constant fair independently. The restriction of a uniform
homogeneous binary quadratic with free square coefficients,
together with a uniform constant, has just this law on any affine
subspace. This follows by completing a basis of its direction.
The corresponding extension statement for the homogeneous cases
uses a basis of the linear subspace. Fixed additions of phases
of the indicated kinds thus leave the laws unchanged.

The magnitude in Fourier inversion is
$q^{-N/2}q^{(N-l)/2}q^s q^{(l-s)/2}=q^{s/2}$.
In odd symmetric type the Gauss unit including
\eqref{diffuse:fourier-reference} is
$\tau'\omega_c^{-l}\omega_c^{-(l-s)}$ times the determinant
character. Since $\omega_c^2$ is a common sign and the determinant
character is asymptotically fair, this gives $\tau\omega_c^s$
as required. In Hermitian type the factor is exactly $(-1)^s$.
In binary symmetric type $s\equiv l\pmod 2$ since the polar is
alternating. Also $l$ has the parity of the physical support
codimension of the initial reference. Indeed Fourier support
dimension equals that codimension plus the rank over $K$ of
the restricted polar of the phase on the support direction,
by the same radical sum. This proves
\eqref{diffuse:X-field}, with convergence in all fixed moments
by the corank estimates.
\end{proof}

\section{Joint distribution of the geometric states}

In this calculation the physical reference support codimension
after the experiment equals the corank $s$. Varying the physical
point in Fourier inversion adds arbitrary characters on $U$,
so the annihilation equations on the radical cut out precisely
codimension $s$ in the physical point. The direction of the
logical support when nonempty is $\ker\gamma$. It has codimension
$d_0=\operatorname{rank}\gamma=j(Z_0)$ in $K^k$, since the
logical vertical elements of $J$ give just the equations for this
support. Thus $r=s-d_0$. The direction of the logical support
and its restricted polar specify $J$ uniquely. The vertical part
of $J$ is the annihilator of this direction and the translations
of $J$ are exactly this direction, with their modulations modulo
that annihilator given by the derivative of the phase. This uses
left eigenvectors for the rows and hence a fixed choice of sign
on the graph. In the binary case these statements hold also
if zero is inactive. One can vary the physical point to make
the logical support nonempty without changing its direction
or the restricted polar, since varying the point adds linear
terms and shifts the affine equations only.

For a specified $J$, the probability of its prescribed kernel for
$\gamma$ at fixed $s$ is
\[
              q^{-sk}\prod_{a=0}^{d_0-1}(q^s-q^a)
\]
when $s\ge d_0$, counting the injective maps from the quotient.
The probability of its restricted polar is
$q^{-(k-d_0)(k-d_0+e)/2}$ independently. In the last assertion all
possibilities for $J$ occur, since every such form gives a graph
on the chosen direction, with vertical part its annihilator.
Combining with \eqref{diffuse:radical-law} gives, for each state,
\begin{equation}\label{diffuse:state-law}
       \Prob(r,J)=C_e q^{-k(k+e)/2}L_k(r),\qquad
       L_k(r)=\frac{q^{-r(r+e)/2-kr}}{\Delta_r}.
\end{equation}
In binary symmetric type this is restricted to
$r+j(Z_0)\equiv\pi\pmod2$. In odd symmetric type $\tau$ is
independently fair. In binary symmetric type, conditional on the
state, zero is active with probability $q^{d_0-s}=q^{-r}$ by
the independent offset. Given activity the eigenline of the row
is uniform among the $q^k$ possible lines, since the affine
coset is then uniform and the linear signs on its direction are
uniform. The common sign is independently fair. All these
assertions hold before adding the prescribed nominal factors and
mixing over the names as in Chapter~\ref{diffuse:recognize}.

% --- diffuse15 ---
\chapter[Determining the readings]{Determining the joint law at zero}\label{diffuse:determination}

We work conditionally on the retained data, on a piece with fixed
finite descriptions, and with the uniform naming of
Chapter~\ref{diffuse:recognize}. The states of a named group are
$(r,J)$ in binary symmetric type, $(r,J,\tau,\iota)$ in odd
symmetric type with the bit omitted when unnecessary, and
$(r,J,\iota)$ in Hermitian type. The available polynomial moments
were established in Chapter~\ref{diffuse:point}. The reference
law is given by Chapter~\ref{diffuse:reference-laws}, including
the prescribed orbit of bit and parity assignments under uniform
naming. All group parameters such as $q,k,e$ below are those of
the group being discussed.

\section{A discrete interpolation bound}

\begin{lemma}\label{diffuse:theta}
Let $q>1$, $b$ a nonnegative integer and
\[
           |a_r|\le C q^{-r(r-1)/2-br}/\Delta_r,\qquad r\ge0 .
\]
If $\sum_{r\ge0}a_r z^r$ vanishes at $z=q^t$ for all integers
$t\ge b$, it is a scalar multiple of
\[
                     \Theta_b(z)=\prod_{t\ge b}(1-zq^{-t}).
\]
The coefficients of the latter are
$(-1)^r q^{-r(r-1)/2-br}/\Delta_r$. A further factor
$q^{-\delta r}$, $\delta>0$, in the bound implies the series is zero.
\end{lemma}

\begin{proof}
The product converges locally uniformly and has precisely the listed
simple zeros. The coefficients follow from
$\Theta_b(z)=(1-zq^{-b})\Theta_b(z/q)$. On the circles
$|z|=q^{b+j+1/2}$, $j\ge0$, factor out $|z|q^{-t}$ for
$b\le t\le b+j$. Their product is $q^{(j+1)^2/2}$, and the remaining
moduli are bounded below in product by
$\prod_{a\ge0}(1-q^{-a-1/2})^2>0$. The given series is bounded above
by a constant times $q^{(j+1)^2/2}$ on those circles by completing
the square in $r$. The entire quotient is bounded by the maximum
modulus principle, hence constant. The improved bound excludes a
nonzero constant by the coefficients.
\end{proof}

In both the actual and reference laws the masses of prescribed
joint states have the product bound
\begin{equation}\label{diffuse:joint-tail}
                             C\prod_i L_{k_i}(r_i),
\end{equation}
using group indices $i$. Indeed the moments of every product of
the tests $M_i$ in \eqref{diffuse:state-M} with integer powers
agree with the reference. There the product bound follows from
\eqref{diffuse:state-law}, with finitely many assignments. Apply
Markov's inequality to powers $t_i=r_i+k_i$. The one-group sum
$\sum_{j\ge0}L_k(j)q^{tj}$ is bounded by a constant times
$q^{(t-k-e/2)^2/2}$ by completing the square. Dividing by the
target powers gives \eqref{diffuse:joint-tail}. This argument
works with different $q$ in different groups.

\section{Which signed state measures can be invisible?}

The tests \eqref{diffuse:state-M} include, by multiplication over
a basis,
\begin{equation}\label{diffuse:test-P}
             q^{tr}\1_{\{P\subset J\}},\qquad t\ge\dim_K P,
\end{equation}
for each isotropic space $P$, required totally singular in binary
symmetric type. In this section consider a signed or complex
measure on the states of one group, bounded on each state by
$C L_k(r)$, which annihilates the polynomial state tests. These
mean the products of \eqref{diffuse:test-P} and the appropriate
additional tests in Chapter~\ref{diffuse:point}, using only
\eqref{diffuse:odd-Z} at $Z_0$ and its conjugate for the sign
$\tau$, and \eqref{diffuse:odd-Q} at arbitrary $L$. Allow both
bit values or both binary parities in this one-group calculation.

\paragraph{Binary symmetric type.}
Use \eqref{diffuse:test-P} with $P$ maximal. At each fixed $J$,
Lemma~\ref{diffuse:theta} with $b=k$ gives possible mass
$C_J(-1)^r L_k(r)$. If $k\ge1$ take $P$ of dimension $k-1$ and
$t=k-1$. There are exactly two totally singular extensions to
maximal spaces, by the hyperbolic plane $P^\perp/P$. Since
$\Theta_k(q^{k-1})\ne0$, the two corresponding constants sum to
zero.

The adjacency graph of maximal spaces meeting in codimension one
is connected. If $J\ne Z_0$, take $z\in Z_0\setminus J$ and
$P=J\cap z^\perp$. Then $P+Kz$ increases the intersection with
$Z_0$ by one. This argument works in all three types. In binary
symmetric type every edge changes the dimension of the intersection
by one. Indeed the image of $Z_0\cap P^\perp$ in $P^\perp/P$ is
a singular line, by dimensions, and picks one of the two extensions.
This proves also the asserted parity coloring, unique up to
interchange. Thus the possible measure is a multiple of
\begin{equation}\label{diffuse:D-binary}
                 D_k(r,J)=(-1)^{r+j(Z_0)} L_k(r).
\end{equation}

\paragraph{Odd symmetric type.}
With $P$ maximal the bound on the sum of masses over $\tau,\iota$
has an extra $q^{-r}$ relative to the critical bound at $b=k$.
Thus this sum vanishes at each $r,J$. After multiplying by
$Z_{Z_0,c}$ from \eqref{diffuse:odd-Z} or its conjugate, the
improvement is still $q^{-r/2}$, so the corresponding sums vanish
pointwise too. These give all the $\tau$-odd parts separately at
each bit. Indeed when $\kappa(-1)=-1$ the phases $\omega_c$ and
$\overline{\omega_c}$ are opposite imaginary units. Otherwise if
a bit is present take two charges of opposite quadratic characters.
In both cases the two equations distinguish the two bit values,
after dividing out the fixed factors. Without a bit the vanishing
already proves that the whole measure is zero.

With a bit, only a $\tau$-uniform bit-antisymmetric difference
remains. Use \eqref{diffuse:test-P} with $P$ maximal multiplied by
\eqref{diffuse:odd-Q}. The series with coefficients the bit
difference times $(-1)^r$ has zeros $q^t$ for $t\ge k+1$ and the
critical bound with $b=k+1$. Thus the bit difference is $C_J L_k(r)$.
For $P$ of dimension $k-1$ take $t=k-1$ in \eqref{diffuse:test-P}
and multiply again by \eqref{diffuse:odd-Q}, varying $L$ among the
$q+1$ maximal extensions of $P$. All lines in the symplectic plane
are permitted. Since $\Theta_{k+1}(q^k)\ne0$, the equations have
coefficient $-q$ on the distinguished extension $J=L$ and one on
each other extension, after dividing by the common factor.
Subtracting equations makes all these constants equal. By
connectedness the only possible measure is a multiple of
\begin{equation}\label{diffuse:D-odd}
                   D_k(r,J,\tau,\iota)=(-1)^\iota L_k(r).
\end{equation}

\paragraph{Hermitian type.}
With $P$ maximal, the sums of masses over the bit vanish pointwise
by the strict $q^{-r/2}$ improvement at $b=k$. Multiplication by
\eqref{diffuse:hermitian-Z} yields coefficients equal to the
bit difference times $(-1)^r q^{r/2}$ up to a fixed nonzero factor.
The bound is critical at $b=k$, so the bit difference is
$C_J L_k(r)$. For $\dim P=k-1$ use $t=k-1$ and multiply by
\eqref{diffuse:hermitian-Z} at each maximal extension $L$ of $P$.
The skew-Hermitian plane has $q_0+1$ isotropic lines, since the
nonvertical slopes in the standard form are precisely in $K_0$.
Now $\Theta_k(q^{k-1})\ne0$ gives the equations with coefficient
$-q_0$ on the distinguished extension and one on each other.
As before the constants all agree, so the only possible direction
is
\begin{equation}\label{diffuse:D-hermitian}
                    D_k(r,J,\iota)=(-1)^\iota L_k(r).
\end{equation}
All three calculations include $k=0$, with just one $J$ and no
adjacency argument needed.

\section{Eliminating the residual directions}

The state tests on one group have linear span dense in the
weighted $\ell^1$ space with mass $L_k(r)$ per state, at least
on the subspace of functions having integral zero against the
indicated $D_k$. In the odd case without a bit there is no such
restriction. Indeed every continuous functional on this space
annihilating the tests is represented by a measure satisfying the
bound just analyzed, so the claim follows by Hahn--Banach.
By \eqref{diffuse:joint-tail} this approximation is valid against
products of the other state tests or bounded functions from the
same subspaces, one group at a time.

We prove the following slightly more general conclusion for later
use. Let a signed measure on all the group states have the bound
\eqref{diffuse:joint-tail}, the naming symmetries and prescribed
counts of Chapter~\ref{diffuse:recognize}, and annihilate products
of the indicated state tests. Then it is zero. First, if a symmetry
of a group interchanges its bit or binary parity, we may use
arbitrary bounded tests there. In the binary and Hermitian cases
average a test with its image under that symmetry. The intersection
space is relabeled bijectively, the rank $r$ is unchanged, and
the color is interchanged. The resulting function has zero
$D_k$ integral and gives the same answer by symmetry. In the odd
case the part odd in $\tau$ already has zero integral against
\eqref{diffuse:D-odd}. For the part independent of $\tau$ the
same averaging applies, since the relabeling of $J$ and the change
of the bit use only the logical and coarse identifications. These
symmetries may be used independently.

The remaining copies of each identical coarse group have
exchangeable names with prescribed counts of the two colors.
Use a bounded positive function $A$ bounded away from zero on its
states. Multiply $A$ by positive constants on the two colors so
that its $D_k$ integral is zero, possible because the positive
and negative parts of $D_k$ both have positive finite mass.
The product of this modified function over all identical copies
differs from the product of the original function by a fixed
nonzero scalar, by the prescribed counts. Hence the measure
annihilates the latter product as well, also in the presence of
the allowed functions of all other groups. Polarizing about a
positive constant gives every product on these copies. Explicitly
take $A=1+\sum_j t_j A_j$ with real bounded $A_j$ and sufficiently
small parameters. The coefficient of the product of as many
different parameters as copies gives the symmetrized product,
and exchangeability removes the symmetrization. Complex functions
follow by linearity. Doing this for all sets of identical copies
proves the signed assertion. Applied to the difference of the
actual and reference laws, it proves equality of their joint
state distributions.

\section{The binary row at zero}

For the homogeneous types the states determine all nominal readings
at zero by Chapter~\ref{diffuse:point}. There is an additional
step in binary symmetric type. Write $Y$ for its row at zero,
including the sign in the nominal convention. For any subset of
binary groups the measures weighted by the product of $\|Y\|^2$
over that subset still satisfy \eqref{diffuse:joint-tail}.
Indeed in the reference law the conditional expectations of these
products given all the states are products of the constants $q^k$
by \eqref{diffuse:state-law} and the active probability.
The Markov argument proving \eqref{diffuse:joint-tail} applies
with these extra polynomial factors by the moment comparison.
Thus the mass of activity in one group is bounded by $Cq^{-r}$
times the product bound, even with factors $1+\|Y'\|^2$ for the
other binary groups, using the fixed active length.

At any nonempty list of binary groups take at each one a coordinate
or matrix entry of
\begin{equation}\label{diffuse:row-tests}
                      Y,\qquad R=Y^\top Y-I .
\end{equation}
Their product integrates to zero against arbitrary products of the
state polynomials. This holds for the reference by uniform signs
and eigenlines conditionally independently over the groups, and
hence for the actual law. We show that the same assertion holds
against arbitrary bounded state functions.

First replace the state polynomials on the groups carrying a test
\eqref{diffuse:row-tests}, one group at a time. Keep the other
factors fixed, allowing bounded functions in place of previously
replaced polynomials. At a group carrying $Y$ the resulting signed
coefficients on $r,J$ have the bound $C L_k(r)q^{-r/2}$ by the
activity bound and fixed length. Thus they vanish pointwise by
\eqref{diffuse:test-P} with $P$ maximal and
Lemma~\ref{diffuse:theta}. At a group carrying $R$ the bound is
critical. Applying the binary calculation to every matrix entry
gives possible coefficients $D_k(r,J)A$ for a single matrix $A$
independent of $J$. For each fixed $J$, $R$ is diagonal in the
joint eigenbasis of the commuting logical Weyls of $J$, even on
inactivity. Thus $A$ is diagonal in every one of these bases.
Taking the two coordinate maximal spaces shows that $A$ commutes
with all translations and modulations and is therefore scalar.
But at $r=0$ the support is full and $\|Y\|^2=q^k$ at every point,
so $\operatorname{tr}R=0$. Since $D_k(0,J)\ne0$, this forces
$A=0$. This proves the replacement for every group carrying the
additional tests.

Fix their state values. The resulting measure on the other groups
retains the product bound and all symmetries of the remaining
names. The leftover counts are prescribed, since the states of
the fixed binary groups specify their parities. The signed
assertion of the preceding section now proves the desired vanishing
against every bounded state function.

Given the states, a binary row is in a finite set consisting of
zero and the two signs of its prescribed length times each of
the $q^k$ orthonormal eigenvectors. The constants and linear and
quadratic tests span all functions on this set. Indeed the
projection on each eigenvector and its square distinguish its
signed pair, and the remaining value is distinguished by the
constant. The vanishing of the products of
\eqref{diffuse:row-tests} thus proves that the conditional law is
the reference product. In particular the active probability at
zero is $q^{-r}$ and, given activity, the eigenline and sign have
the independent uniform laws.

\section{Conclusion of the comparison}

\begin{theorem}\label{diffuse:identified}
Conditional on the retained recoverable data, the joint structured
readings at zero have the law obtained from any representative of
the full recorded geometry by independent fields
\eqref{diffuse:X-field} on the groups. In that representative use
its actual coefficient tuples with those fields. The Gaussian
readings taken at independent uniform role origins as in
Chapter~\ref{diffuse:product-test} have their stated Gram matrices
and are independent of these fields in the conditional model.
One may retain the original responses by conditional distribution
over the recovered data and summed readings.
\end{theorem}

\begin{proof}
The result just proved identifies the joint law of the nominal
readings, and thus of the inputs by their representations in
Chapter~\ref{diffuse:point}. For a full representative the residual
factors can be placed back in its coefficient tuples. Indeed the
finite synthetic expression is unchanged when the frame and its
coefficients are changed together, and common identifications
transport the uniform form law by the coordinate and charge
changes described above. Averaging the names and undoing their
auxiliary choices gives precisely the synthetic law calculated
from any full representative. The Gaussian assertion follows from
Proposition~\ref{diffuse:wick}. In transporting bases and probes,
the other structured readings and their geometry are unchanged
under these Gaussian translations. Conversely the Gaussian Gram
matrices are among the retained data. Extending by any other
original variables uses disintegration over the resulting joint
law of the data and readings. This step asserts no independence
between those other variables and the readings.
\end{proof}

% --- diffuse16 ---
\chapter[Physical transfer]{Recovering the data on the original system}\label{diffuse:physical}

The choices of bases were auxiliary randomness. For the lowering
argument we have to recover the distribution of the data over
the original sample, including when the available ordinary rows
omit all sites of a fixed old word change. This chapter gives
the required convergence on that system.

\section{A common linear restriction}

Use $F_w$ for normalized trajectories as in
\eqref{diffuse:normalization}. In a fixed finite list of words
retain the following named data, before choosing the Gaussian
origins.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Keep the norm and activation data used in the choices in
Chapter~\ref{diffuse:product-test}, including the success events
\eqref{diffuse:success}.
\item Keep the Gaussian Gram matrices and all the one-word scores
\eqref{diffuse:J}.
\item Keep the recorded geometry of
Section~\ref{diffuse:record-geometry} jointly on all the words
and separately at each word.
\end{enumerate}
These data do not include the auxiliary matching choices in
Chapter~\ref{diffuse:recognize}. Write $\Psi_n$ for a bounded test
of the retained data on a window. Use a countable determining
family, first continuous on fixed bounded descriptions and with
cutoffs at continuity values. All finite implementations use
the approximations in the earlier chapters. The conditional
mean over the independent choices of the bases will be denoted
\[
                 Q_n=\E_{\rm bases}\Psi_n .
\]
In particular include the conditional probability of the success
event, with the possible further one-word restrictions specified
below. The estimates are valid along the common limiting
subsequence used for the named data.

Let $b$ be the exponent of $G$. For $l\ge1$ choose independently
a random $|J_n|$ by $l$ matrix $A$ of independent uniform entries
in $\Z/b\Z$. Write $v^*(z)=v(Az)$ for pullback of an array
on a group of exponent dividing $b$, with the same matrix on all
roles and words. In this chapter the superscript $*$ on arrays
indicates this restriction only. We take $n\to\infty$ first and
$l\to\infty$ afterwards. There is no translation of the origin
in this restriction.

\begin{lemma}\label{diffuse:linear-sample}
For arrays independent of $A$ with uniformly bounded integrated
moments at every fixed argument, a fixed subgroup pattern average
of their pullbacks differs from the large-window average by a
quantity tending to zero in integrated squared norm. The same
holds for the difference between a punctured average of the
pullbacks and the pullback of the punctured average, in integrated
orbit $L^2$ on the small space, provided the root projection is
onto. Here a puncture means averaging on the subgroup conditional
on a given root value.
\end{lemma}

\begin{proof}
For a subgroup $C$ the $l$ columns of a small pattern sample are
independent uniform elements of $C$. They generate $C$ except
with probability tending to zero, by a union bound on its finitely
many proper subgroups. Conditional on generation, applying the
random matrix gives independent uniform elements of $C$ on the
large rows, since each row map is a surjective homomorphism.
The same observation holds for any fixed product or fiber product
of subgroups. Expand the squared error. For the square of the
small average use $C\times C$, and for its cross term with the
original average use generation in $C$ alone. On generation the
required product distributions are exact. On failure the integrated
bounds at every argument give a uniform bound for the product
expectation by H\"older, since the arguments are chosen independently
of the arrays.

For a puncture, the small square uses the group of two samples
with common root. In the cross term use one small sample, and,
conditional on its image root, an independent full sample on
that fiber. On generation the small sample has uniform large
image jointly with that root. For the square of the pulled-back
output use generation of the root group. This proves the second
assertion with the same bound on the exceptional terms.
\end{proof}

For instance, bounded errors in integrated orbit norm before
restriction remain small in that norm after restriction in the
iterated limits, whenever there are the stated point bounds.
Indeed apply the single-group case to their squared magnitudes.
The lemma applies also to tensors with several free legs, using
their product as the root.

\section{Restricting the marginal spaces}

We check in detail that the bases can be chosen consistently
for this comparison. For $m=1$ this part is unnecessary. First
fix $a>0$. The array $A_a(F)$ of \eqref{diffuse:regularize}
can be computed on the smaller space using $F^*$, up to
integrated orbit $L^2$ error tending to zero relative to the
pullback of the original array. Indeed use the polynomial networks
of Lemma~\ref{diffuse:regularized} and
Lemma~\ref{diffuse:linear-sample}. The original norm and the
restricted norm agree up to vanishing error, so the polynomial
operator approximation on a fixed bounded interval is valid on
both sides outside a negligible event, with the same estimates
on the tail by the fixed moment bounds. The pullback of the
polynomial approximation error on the original side remains
small by \eqref{diffuse:row-bound} and the point bounds for $F$.
The regularization computed on the small space therefore suffices
at fixed $a$. By Lemma~\ref{diffuse:product}, taking $a$ small
after the window limits makes $A_a(F)$ close to $A_{a_n}(F)$
in integrated $L^2$. The latter comparison after pullback uses
equivariance before conditioning on any data. At each argument
the integrated squared error is the same as its integrated orbit
mean since both regularizations commute with all role translations.

Let $\rho_\alpha$ now denote the marginal on role $\alpha$ of
$A_{a_n}(F)$. On the norm pieces the trace outside its leading
$R$ eigenvectors is small in probability for large fixed $R$.
For fixed $a$ this follows immediately by restricting on this
role to the eigenvalues $>\eta$ of $\rho_\alpha(F)$. The resulting
rank is at most $4/\eta$ on $\|F\|_2\le2$ and the omitted squared
norm is at most $4(\eta/a)^2$. Use the minimizing property of the
leading marginal eigenspace and then the approximation by a fixed
$a$. Equivalently, the marginal trace below a sufficiently small
fixed positive cutoff is arbitrarily small in probability, since
the additional cost on the leading $R$ entries is at most $R$
times the cutoff.

For such a cutoff $\eta'>0$ truncate $A_{a_n}(F)$ on every
role to the corresponding leading marginal spaces. The tensor
error is small in integrated orbit norm by the trace estimates
and the moment bounds on $\|F\|_2$. The same is true after
restriction, by equivariance of the spectral projections. Each
orthonormal vector of any retained basis satisfies the pointwise
bound
\[
               |v(x)|\le (\eta')^{-1/2}\|F(x,\cdot)\|_2
\]
by \eqref{diffuse:marginaldom} and the contraction argument of
Section~\ref{diffuse:names}. Thus pullback of these bases is
approximately orthonormal by Lemma~\ref{diffuse:linear-sample}.
In their polar orthonormalizations the pulled-back truncated
tensor has the original coefficients up to $o(1)$, since the ranks
are bounded. Its marginal matrices are therefore the same up
to vanishing operator errors under the corresponding isometries.
The omitted tensor errors change these marginals by arbitrarily
small amounts by \eqref{diffuse:trace}. It follows that at each
fixed continuity threshold $\theta$ of \eqref{diffuse:spaces}
the projection computed on the small space from the regularized
$F^*$ approaches the projection on the pullback of the original
space. Here first use an arbitrarily small neighborhood of
$\theta$ of small limiting spectral probability and then choose
the preceding errors sufficiently small for continuity of the
spectral projection outside this neighborhood. This proof uses
only $L^2$ approximation as $a$ decreases.

On equality of dimensions and invertibility of the projected
pullback, its polar isometry couples the two conditional uniform
bases. Use arbitrary independent choices on failure. As in
Chapter~\ref{diffuse:transport}, do this independently for the
separate words, roles and thresholds. Both conditional laws are
correct, and the small basis vectors are within errors tending
to zero in orbit norm of the literal pullbacks. Thus the
corresponding coefficient tests also agree, by
Lemma~\ref{diffuse:linear-sample} and continuity of the tensor
pairing.

\section{Restricting the products and geometric data}

The contractions \eqref{diffuse:gj} commute with restriction up
to the same errors. With exact pullbacks use the punctured
version of Lemma~\ref{diffuse:linear-sample}. When the preceding
inputs are approximated use the product norm bound by telescoping
over the legs. The resulting estimate also works for the graph
scores \eqref{diffuse:J}, using that each $\phi$ is an isomorphism
and commutes with the common row matrix. Norms, Gaussian
normalizations on their events and Gaussian Gram matrices are
covered by the same lemma. Each fixed retained puncture defining
a structured probe commutes in this sense by the punctured
comparison, with input errors controlled by the balanced $L^2$
bound after pairing at the root. The fixed regularizations and
scalar coefficients can first be used on bounded norm pieces,
where the regularizations are continuous. Use the fixed
deterministic convex approximants from
Section~\ref{diffuse:one-probe} and then improve them. The
integrated $L^2$ errors of the original approximants remain small
after restriction by equivariance under the translation of the
corresponding role, or by their uniform point estimates at each
fixed approximation. This uses the same approximants as on the
large space, with no new maximizing choice on the restricted
sample. The estimates apply successively at the finitely many
steps, taking the errors of earlier steps sufficiently small
for later fixed approximations.

We give the remaining geometric comparison explicitly. Consider
a contraction $g$ on $H^{J_n}$ for an elementary role
$H=\F_p^h$. Working on bounded norm pieces, use
\eqref{diffuse:greedy} at a fixed small $\gamma>0$. The selected
rays have bounded support codimensions on pieces where the initial
fourth norm is bounded. In fact, if the current residual has
fourth norm $B$ and the selected ray has codimension $c$,
then $\gamma\le Bp^{-c/4}$ by H\"older. Its fourth norm is thus
bounded, and induction through the bounded number of steps proves
the assertion. Each ray has bounded amplitude on these pieces.
The choice of a bound on the initial fourth norm costs arbitrarily
little probability. For the terminal residual $e_0$ the inverse
statement of Proposition~\ref{diffuse:inverse} makes its $U^3$
norm arbitrarily small by choosing $\gamma$ small, using its
bounded second norm. Moreover
\begin{equation}\label{diffuse:restriction-U3}
                \E_A\|e_0^*\|_{U^3}^8
                      \ \text{has integrated upper bound}\
                \E\|e_0\|_{U^3}^8+o(1)
\end{equation}
in the sense that one integrates both sides over the bounded
pieces. Indeed use four independent small vectors, the starting
point and the three differences. Their joint columns generate
$H^4$ with probability tending to one. On failure the original
$g$ has bounded integrated eighth moments at every point,
and the finitely many selected rays have bounded amplitudes
there. This is the zero-translation version of the comparison.
Since $\alpha(v)\le\|v\|_{U^3}$ as proved in
Chapter~\ref{diffuse:weyl}, the restricted residual has arbitrarily
small pure overlap with arbitrarily high probability.

Group the selected rays into bounded-distance classes as in
Lemma~\ref{diffuse:near-max}, passing to limits of the finitely
many integer distances with infinity adjoined. On bounded pieces
each class lies in a common code of the form
\[
                         e_p(Q)\,L^2(V/P)
\]
of \eqref{diffuse:chirp-code} with bounded quotient dimension.
Under $I_H\otimes A$ the quotient map is onto with probability
tending to one. Indeed any nonzero prime-linear functional on
the quotient pulls back nontrivially except with probability
at most $p^{-l}$, by a nonzero coefficient in one of the $h$
coordinates. Use a union bound on the finite dual. Pullback thus
isometrically bijects the pure lists in these codes, since removal
of the common phase reduces them to pullbacks of quotient rays.
The divergent polar differences between distinct classes stay
divergent in probability. For a row form $T$ of divergent rank
the expectation of
$p^{-\operatorname{rank}(A^\top T A)}$ tends to zero. Indeed
this is the mean character of the restricted bilinear pairing
at two independent uniform small prime vectors. Except on linear
dependence, of probability tending to zero, their images are
independent and uniform. Apply this argument to a divergent
block of the polar differences, of which there are only $h^2$.
Bounded restrictions or extensions at the support equations
change rank by at most a bounded amount. These arguments can be
applied on any fixed range of the finite limiting ranks and
distances, and then the range can be increased.

The inner products of $g^*$ with each of the boundedly many
pulled-back code rays agree in probability with their original
inner products. Use Lemma~\ref{diffuse:linear-sample} with the
bounded amplitudes on these codes. Thus the localization proof
of Lemma~\ref{diffuse:near-max} applies on both sides. In detail,
first choose the residual overlap bound small relative to a
positive lower bound on the maximum and to the gap of $\tau$
above $p^{-1/2}$. Choose $\gamma$ sufficiently small to ensure
this bound also for the restricted residual with arbitrarily
high probability by \eqref{diffuse:restriction-U3}. Outside
the indicated codes the projection loss excludes all candidates
on either side. Inside, the individual overlaps agree up to
vanishing errors. If both maxima are small, the same argument
with arbitrarily small positive activation thresholds suffices
for comparison of the maxima themselves. It follows that the
threshold lists, with their orientations, agree under pullback
up to vanishing errors at all continuity cutoffs, also if the
restricted $g^*$ has a further vanishing orbit norm perturbation.
The maxima are Lipschitz in that norm.

For the joint geometry use the same matrix on every role. The
tests modulo bounded rank for the adjoint and group identifications
are preserved by the bilinear calculation, on the finite list
of blocks and combinations used there. In each correctly identified
group the simultaneous restriction commutes with the $P_i$ and
is $K$-linear. After dividing by the common homogeneous phase in
Chapter~\ref{diffuse:geometry}, all the vectors in the preliminary
code come from a bounded-dimensional $K$-linear quotient. Its
prime-linear functionals remain independent upon restriction by
the same surjectivity argument. In coordinates on this quotient
the arrays before and after restriction are therefore the same,
with extra constant coordinates and with a common phase
multiplication in their respective full spaces. The latter is
an allowed shear. The extra constant coordinates add exactly
their translation summand to the common stabilizer, as a
nonzero constant is preserved projectively only by translations.
Their reference has support codimension zero and unit value.
Consequently the normalized logical frame tuples, including the
binary parity data, are preserved. The actual coefficients are
preserved by the inner product comparisons and the stability of
the Gram projections of Section~\ref{diffuse:record-geometry}.
This proves the required comparison for the joint geometry.
All tests involving finite versus divergent ranks here can be
made at large fixed cutoffs, followed by increasing those cutoffs,
since bounded ranks within a finite range and divergent ranks
have the asserted respective behaviors in the limiting comparisons.

\section{Strong limits of the conditional averages}

\begin{proposition}\label{diffuse:intrinsic}
For the above retained data on a fixed finite list, the conditional
averages $Q_n$ converge strongly in $L^2$ along the chosen subsequence.
Their limits are unmarked on the remaining ordinary pool and are
measurable in the lower field of Lemma~\ref{lem:infinite-pins}.
For a one-word test the limit after any fixed old forcing is the
corresponding forcing of the unmarked limit.
\end{proposition}

\begin{proof}
We first make explicit the approximation implied by the preceding
comparisons. For any prescribed accuracy the conditional average
$Q_n$ can be approximated in $L^2$, in the upper limit in $n$,
by
\begin{equation}\label{diffuse:finite-sample}
       \E_A \varphi\left((U_{Az} u_w^\circ)_{w,z\in G^l},
                              (u'_w)_w\right)
\end{equation}
for a fixed $l$ and a bounded continuous $\varphi$. Here the first
list runs over the words $w$ and over $z\in G^l$ separately,
$u_w^\circ$ has trajectory \eqref{diffuse:normalization}, and the
optional extra entries $u'_w$ are the invariant norm data. We can
use the norm selection as part of the original observation, since
it is a function of the whole trajectory.

Indeed use fixed approximations at all construction steps before
taking the small restriction, and couple the uniform bases as
above. The restricted test needs only the array entries in
\eqref{diffuse:finite-sample}, the fixed parameters and its own
conditional uniform bases, since all the orbit operations are
now finite. The bounded test errors tend to zero in the comparisons
by continuity on the localized descriptions. Integration over the
coupled bases and $A$ gives the assertion by Jensen. More explicitly,
one first approximates the limiting test by a bounded function
continuous in the finite real entries on fixed bounded pieces,
using the discrete descriptions there. Choose the spectral,
activation and relative-overlap cutoffs off atoms, and use a
positive tolerance for limiting equality tests on coefficient
tables, letting it decrease through continuity values. Work with
large fixed cutoffs on finite limiting ranks. The membership
decisions involving pure rays now have positive gaps on sets
of arbitrarily large probability by the finite-list result at
a slightly smaller activation and relative threshold. The same
is true of the other real decisions by the choices of cutoffs.
Thus the restricted computation has arbitrarily small probability
of reaching the boundaries of the correct decisions, allowing
arbitrarily small changes of the tests there. The approximation
errors above may all be made smaller than the chosen gaps in
probability. For the resulting fixed $l$ there are only finitely
many rays and geometric tables. Away from the real decision
boundaries the Haar-integrated test is continuous, by polar
alignment of spectral spaces, continuity of the nonzero overlap
orientations and the continuous finite operations. One may smooth
each real cutoff inside its ambiguity range, using the corresponding
finite branches with continuous weights. Equivalently, restrict
the data to compact sets with the prescribed positive gaps and
extend the bounded continuous tests there. Truncating the finite
input list to a compact set costs arbitrarily little by the point
moment bounds. These observations give
\eqref{diffuse:finite-sample} with a bounded continuous test. In
this use the parameters, regularizations and dimensions are fixed
for the desired accuracy, before $n$ increases.

For fixed $l$ every expression \eqref{diffuse:finite-sample}
has a strong $L^2$ limit independent of the exhaustion of the
ordinary rows. Approximate the test on compact boxes by finite
sums of products of bounded continuous coordinate tests, keeping
a uniform bound on the approximation by clamping the coordinates
to the boxes. The error away from the boxes is small by the
marginal bounds. The columns of $A$ are independent uniform
variables over the window in the group $(\Z/b\Z)^{(J)}$, and
$A\mapsto Az$ is a homomorphism into $G^{(J)}$ for each fixed $z$.
Lemma~\ref{diffuse:linear-limit} applies, with zero homomorphism
for the extra entries. The limits are fixed by permutations of equal-size residual
blocks and by permutations on $O$, since the inputs are
unmarked there and the automorphisms only change the
exhaustions. The arbitrarily
accurate approximations therefore give the claimed strong limit
$Q$ with that invariance. They show also that $Q$ is measurable
in the original trajectories of the finite list.

Now apply the double-zero comparisons of
Chapters~\ref{diffuse:transport}, \ref{diffuse:insert},
\ref{diffuse:product-test} and~\ref{diffuse:geometry}. In the
coupling used there the true bases are conditionally independent
uniform bases given the sample and masks. Thus integrating the
recovering tests over their auxiliary randomness gives
approximations to $Q_n$ from the zero-cut data, in mean $L^1$
and hence $L^2$ by boundedness. These approximations lie in
$B[M]\cap B[N]$. They hold also when the prescribed ordinary pin
is inserted in or deleted from $M$, omitting it from $N$. The
strong limit then gives the same mean squared recovery for $Q$
in the iterated mask limits. We explain the resulting membership at a single
ordinary pin $A$ taken to be an entire block $L_{r,j}$ of
size $r$, using $\mathcal P_A$ as in \cref{lem:infinite-pins}
with fresh comparisons in $O$. Take the same random configuration
on the other rows, writing $M$ for the mask without $A$.
We have vanishing mean squared distances of $Q$ to $B[M]$
and to $B[M\cup\{A\}]$. By commutation the squared distance
to the intersection is bounded by the sum. This intersection
lies in the low field comparing $A$ with the common prescription
zero on the rows of $M$. Indeed on the finite column join
the all-zero assignment to the one with $M\cup\{A\}$ on,
then turn $M$ off using its free comparison at $A$ on.
Use the ratio rule and \cref{lem:star}(i), specializing common
entries in each of the two free changes. Thus $Q$ lies in the
increasing common zero field for $A$, by the vanishing distances.
All other shift rows belong to other blocks and can be
replicated off $A$. The vector $Q$ is unmarked on these
blocks, so \cref{lem:zero-extension} puts $Q$ in the free
field $\mathcal P_A$.

Now condition the offset at $A$ to be zero. The joint law
of $Q$, the relevant raw inputs and every finite raw evaluation
of $Q$ identifies with that on $O$ with $A$ any chosen $r$-set
there. Indeed the approximations of $Q$ above can avoid the
entire block by permutation invariance of the limit. Convergence
survives the fixed positive probability conditioning, and the
trajectory identification in \cref{lem:mixed,lem:temporary,cor:temporary}
applies
to the approximants. On the identified side the same limits
give $Q$ since no operation in the approximants used $A$.
By \cref{comparison:block} this proves membership in
$\mathcal P_A$ for every $A\in\binom Or$.

For shorter pins in $O$, including the empty pin, every trajectory of
the list belongs to the free pin field by the grade bound, as
observed after \cref{lem:infinite-pins}. Hence so does $Q$.
Apply that lemma on the trajectory of the whole list, including
the active raw data. We obtain lower measurability there, and
on unrestricted charts by \cref{cor:mixed-type}, keeping the
fixed word sites as marks with the common active contact
prescriptions when needed. The commutations used above also
hold on this trajectory by \cref{lem:stable-powers}.

If earlier equalities $R_\alpha$ are required, take the witnesses
on this very trajectory of the probes and raw inputs. On the
unrestricted sites each probe respects the earlier switches at
the indicated proper presets, with arbitrary common exterior
and earlier dummies. Indeed this holds before the pin
combinations and survives the block construction, since all
these operations use sites off the switch. A marked witness
on the active trajectory, evaluated also on the mixed system,
inherits the same equality off its marks. Approximate it by
bounded tests of finite records. Take their extra sites off
the switch, which is possible by permutation invariance of
the witness there. The raw coordinates in such a test are
unchanged, and so are all the probe coordinates by their
equalities. The fixed forcings act boundedly on $L^2$, so
the assertion passes to the witness. This argument uses the
actual unrestricted settings of the switch, even if their
proper presets differ from the active background. The marks
of the witness remain in the common exterior. A finite list
can impose the active contact prescriptions of
\cref{cor:mixed-type} to the union of its transported marks
once, on the entire chart to be used for alignment. Earlier
dummy offsets are allowed throughout. Under parameter
restriction one performs the corresponding physical switches
one transversal cell at a time.

For a one-word test the same finite rules are used on the
unmarked input and on its version at a fixed exterior. The
norm data are limits on the active sites and finite old
forcing outside them commutes with all their shifts. Such
forcing has bounded density cost and therefore acts boundedly
on $L^2$. It carries the one-word test, integrated over its
independent bases, to the test of the forced input and
carries its strong limit to the corresponding strong limit.
Using a subcollection of blocks containing infinitely many of
each size gives the same conclusion. Indeed the unmarked limit
is fixed by permutations of blocks of each size, so the norm
error of each finite-window rule is unchanged on replacing its
blocks by copies of the same respective sizes. This applies first to the finite norm averages
and then to the one-word tests using those norms.
\end{proof}

\section{One simultaneous choice}

We specify the lowering inputs at this step, using
\cref{lem:mixed-lower}. Write $\mathcal Z$ for
the lower field generated as in \cref{lem:mixed-lower}, using
the witnesses just described and allowing the fixed exterior
marks. Use all their indicated placements and finite translates.
We use the following two consequences of lower alignment and extremality.
First, take the fixed finite family $\Lambda$ of sampled
responses of the original calibrated input. For each old
word $w$ and $z\in\Lambda$, the response $X_{w,z}$ has
conditional law $\mu$ on $\mathcal Z$, on the joint system
with the old marks. For each fixed $z$ its whole word list
satisfies the closed hereditary response constraints. The
variable $Y_{w,z}$ is a fixed centered observation of $X_{w,z}$
with all moments. For fixed complex coefficients $c_z$ and
the source field $\mathcal H$ before sampling these outputs,
\begin{equation}\label{diffuse:conditional-output}
             f_w=\E\left[\left.\sum_{z\in\Lambda} c_zY_{w,z}
                                                   \right|\mathcal H\right].
\end{equation}
This includes literal finite linear combinations of translates.
For sampled outputs the first assertion uses the lower field
in the source and \cref{lem:mixed-lower}, with the sampling
kernels applied before testing the response law.
Second, a bounded unmarked $\mathcal Z$-measurable observable
with positive probability of exceeding a threshold can exceed
any strictly smaller threshold simultaneously on all words of
parameter charts of arbitrarily large finite sizes, with positive
probability on some actual physical subchart.

We recall how the support interpretation of the second implication
works. Approximate the observable in $L^2$ by bounded continuous
tests of finite lists of lower generators, and put each chart
beyond their finitely many marks. The one-word law of the
observable and these generators is retained under fresh finite
forcing. In the raw system, for a bounded test of their joint
values, pairing it with a centered function of the fresh raw
letters is unchanged on moving those letters among infinitely
many disjoint copies. Averaging those centered functions
tends to zero in $L^2$ by independence. This proves the required
independence from the fresh letters, and the raw forcing isometry
gives the assertion. Passing through successively larger finite
lists retains the approximation errors in the one-word laws.
Keep, as additional hereditary constraints on the observable,
the closure of the union of its actual joint supports on all
physical parameter subcharts of the given dimensions. Lower
alignment of the countable generator list makes the observable
common at every word by the approximation errors, with its
one-word law. On the positive event in question this gives a
point of the closed support with all coordinates strictly above
the smaller threshold. The open condition therefore holds on
an actual physical subchart with positive probability. This use
of lower alignment does not require that the auxiliary basis
choices be preserved under parameter maps.

Restrict the success event \eqref{diffuse:success} further by
requiring that the one-word number of components and the logical
dimensions $k$ of all its groups be at most a fixed $k_0$.
Choose $k_0$ large enough to retain positive probability. These
features are finite almost surely on activation and are included
in the retained data, so the event, still denoted by $\mathcal B$,
has an intrinsic conditional probability
\[
                  q_{\mathcal B}
                    =\lim_n\E_{\rm bases}\1_{\mathcal B_n}
\]
which is unmarked and lower by Proposition~\ref{diffuse:intrinsic}.
Its mean is positive. For a desired chart size choose an actual
finite ambient old patch and a parameter subchart with positive
probability that every forced $q_{\mathcal B,w}$ there exceeds
a fixed positive threshold. Use the joint computation on the
active pool disjoint from the ambient patch, and restrict to that
subchart. The forced probabilities here are exactly those of
Proposition~\ref{diffuse:intrinsic}, including for words in
grouped positions by viewing them as words of the ambient patch.

Let $\mathcal D$ denote the retained data for this finite list.
Their joint conditional law over the original sample is a
$\mathcal Z$-measurable kernel. In detail, for a countable
determining family of tests the integrals of the kernel are just
the strong limits of $Q_n$. For every bounded original test $H$,
the identity
\[
                     \E H\Psi(\mathcal D)=\E H Q
\]
follows from its finite-window version by strong convergence,
retaining $H$ in the joint limiting law. One may use a countable
family of original variables containing the observations, the
$Q$'s and the conditional probabilities, and then disintegrate
on the resulting standard Borel space. This proves the kernel
assertion there and suffices for all the tests. It follows
from the first lowering input that each $X_{w,z}$ has conditional
law $\mu$ given $\mathcal D$. Also, conditional on the original
sample the success events of the different words have joint
probability
\[
                              \prod_w q_{\mathcal B,w}.
\]
Indeed at each finite window they use independent choices of
bases given the sample, and the finite product of their bounded
conditional probabilities converges strongly. The last display
has positive integral by the physical subchart choice.

These statements about the responses apply equally at the Gaussian
origins of Chapter~\ref{diffuse:product-test}. At each finite window
a translation by $t\in D_0^{J_n}$ preserves the source
law and transports the conditionally uniform bases.
Sample the response lists by their conditional law at that
translated source, independently of the bases given that
point. Thus the original joint law with the translated
source is obtained even if the shifts do not act on the
sampled responses. The retained
data are invariant under that translation, to vanishing errors
for their approximations. The Gaussian Gram matrices use full
orbit inner products, the structured readings and geometry are
unchanged under translations on the Gaussian roles, and the
scores use $\phi|_{D_0}={\rm id}$. Thus the joint limiting law of
the response list with $\mathcal D$ is the same before and after
the independent Gaussian origins. In particular all hereditary
constraints are retained there. Also \eqref{diffuse:conditional-output}
holds at the translated source against any bounded test of
the initial source, bases and shift. Test in particular against
bounded continuous functions of the retained data, the readings
and the point evaluations at this shift. By uniform integrability
the resulting identity passes to the limiting joint law.
Truncation and the point moment bounds allow the products in
\eqref{diffuse:cond-score} as well.

Choose a value of $\mathcal D$ on simultaneous success at which
the conditional law of Theorem~\ref{diffuse:identified}, the
conditional means \eqref{diffuse:cond-score}, the conditional
identities just proved and the asserted response marginals and
constraints all hold. These are almost
sure assertions for the finite list, so such a choice exists.
This step uses no estimate uniform in the chart size on the
probability of simultaneous success.

\section{A bounded number of factors at one word}

We describe exactly what is obtained on the resulting arbitrarily
large charts. Denote the Gaussian readings at a word by $Z_{w,i}$.
These are a fixed number of independent standard real normal
coordinates at each word, in a joint Gaussian list over all
words. The whole Gaussian family is independent of the collection
of fields \eqref{diffuse:X-field}. Choose a full representative
in Theorem~\ref{diffuse:identified}. The structured probe of a
role at a word is a sum of the readings of its component vectors
in these fields.

Although a joint logical dimension may grow with the chart size,
each component of a fixed word within its joint code lies in
a subcode of dimension at most $q^{k_0}$ over the function scalar
field. Indeed its one-word group has the same adjoint field and
compatible identifications by Chapter~\ref{diffuse:geometry}.
Projective maximality in the binary case and the common fixing
conditions in the homogeneous cases make the joint stabilizer
a subspace of the one-word stabilizer, with compatible
eigenvalues. Inside the logical coordinates of the joint code,
complete the latter stabilizer to a maximal $K$-isotropic space,
totally singular in binary symmetric type. The simultaneous
eigenlines there give an orthonormal basis of this subcode.
Each is a pure $K$ ray, meaning a unit vector with affine
$K$-support and constant modulus there, whose phase is an allowed
form of the type in Section~\ref{diffuse:frames}, a prime-linear
character and a scalar. This is exactly the Weyl description by
the support and translation equations in that section, allowing
arbitrary compatible eigenvalues via Weyl displacement. To see
the latter assertion, the ratio to any fixed compatible
prescription is an additive character of the label subspace,
and the commutator pairing realizes every such character by trace
duality. Coefficient vectors here are normalized in counting
norm, as in the logical bases.

The sum of the absolute expansion coefficients of one component
in this basis is at most $q^{k_0/2}$ times its norm. The latter
is at most one by asymptotic orthogonality between the distinct
components of an input and the norm bound for its probe.
There are at most $k_0$ components per word and the group sizes
per role are fixed. Thus expanding the product of all probes
has total absolute coefficient sum bounded by a constant independent
of the chart size. In the usual inner product notation each
individual structured reading can be taken to be
\begin{equation}\label{diffuse:pure-reading}
                      V=\sum_d\overline{a(d)}X_c(d)
\end{equation}
with a counting-unit pure $K$ vector $a$. Complex conjugation
preserves that family.

On simultaneous success the normalization in
\eqref{diffuse:normalization} is active. Undoing it in
\eqref{diffuse:cond-score} gives a correlation at least
$c_0\delta'$ against $u_w$ evaluated at the Gaussian origin.
By \eqref{diffuse:conditional-output}, for $\ell=\Re$ or
$\Im$ chosen at the outset we may replace this $u_w$ in the
correlation by
\[
                     \sum_{z\in\Lambda} \ell(c_zY_{w,z}).
\]
The individual real observations are centered under $\mu$. The
product expansion and the triangle inequality therefore give,
at each word, some $z$ and one pure reading
\eqref{diffuse:pure-reading} per structured role whose product,
times the designated Gaussian coordinates, has correlation of
absolute value at least a fixed positive constant with this
centered test of $X_{w,z}$. The choices may depend on the word.

By Lemma~\ref{lem:parameter} applied to the finite colors $z$,
restrict to arbitrarily large charts with the same $z$ throughout,
and take a subsequence on which it is fixed. Retain $X_{w,z}$ as
the response. It has the original extreme marginal and satisfies
the required closed hereditary constraints. We have proved the
following reduction.
\begin{proposition}\label{diffuse:detected}
Under the diffuse and lowering hypotheses, on arbitrarily large
charts there is a coupling of legal responses of marginal $\mu$
with a joint Gaussian family and independent fields
\eqref{diffuse:X-field}, the whole collection of fields independent
of the Gaussian family. At each word use a fixed number of designated
orthonormal Gaussian coordinates and a fixed number of readings
\eqref{diffuse:pure-reading}, with at least one factor in total.
Several readings can use the same field. The product has correlation
of absolute value bounded below uniformly against a fixed centered
$L^2(\mu)$ test of the response. There are finitely many possible
field types and charges, and the field dimensions and pure vectors
may depend on the whole chart.
\end{proposition}

% --- diffuse17 ---
\chapter[Aligning the product tests]{Aligning the product tests}\label{diffuse:align}

We show that the couplings of Proposition~\ref{diffuse:detected}
are impossible. The alignment theorem for finite-field observations
will be used with genuine fields \eqref{diffuse:X-field}. We first
put the arbitrary pure coefficient vectors into the required
coordinates. This step allows their support sizes and the logical
dimensions to grow without a uniform bound.

\section{Changes of coordinates and a moment formula}

On every fixed finite label space $D$ the law
\eqref{diffuse:X-field} is the limit as $l\to\infty$ of
\begin{equation}\label{diffuse:field-sum}
  X_{c,l}(d)=\omega_c^l q^{-l/2}
             \sum_{t\in K^l}\chi_c(Q(t))\psi_K(c d^*t),
\end{equation}
where $D$ is linearly embedded in the character coordinates,
$Q$ is uniform of the appropriate type, and in binary symmetric
type use the indicated parity of $l$ and multiply by an additional
independent fair common sign. Indeed the radical and quotient
calculation of Proposition~\ref{diffuse:synthetic-row} applies
with the full summation space in place of $U$ and a fixed
independent list of labels. In odd symmetric type the prefactor
$\omega_c^l$ times the nonsingular Gauss unit is
$\omega_c^s$ times the fair limiting sign. The other two
prefactors give the same normalizations as in that proposition.
The uniform corank bounds give convergence of all fixed moments.

By the explicit law the fields are invariant under invertible
linear changes of labels and simultaneous multiplication by
$\chi_c$ of any permitted fixed homogeneous form. In binary
symmetric type allow also affine translations and linear signs.
There is a further change, simultaneous Fourier exchange on any
coordinate with the $c$-scaled pairing and factor $\omega_c^{-1}$,
which preserves the law with parity switched in the binary case.
Indeed place the coordinate first in \eqref{diffuse:field-sum},
and the other labels on the remaining coordinates. Fourier
exchange with positive exponent forces the first summation
coordinate to be the negative of the new argument. The remaining
sum has dimension $l-1$ and the prefactor becomes
$\omega_c^{l-1}q^{-(l-1)/2}$. The mixed block supplies the
exchanged coordinate with a uniform label, independent of the
remaining uniform form. This follows in Hermitian type by tracing
the pair of conjugate cross terms. With probability tending to
one this new label is independent of the unchanged finite
labels in the linear algebra sense. The first diagonal coefficient
adds an allowed phase, absorbed by the phase invariance, and
the same operation works on all charges. Taking the limit proves
the assertion. Inverses and products of these operations are
therefore available.

Apply each operation by the same unitaries to the coefficient
vectors of \eqref{diffuse:pure-reading}. The readings do not
change. The Weyl spaces of the pure coefficients, in the
individual charge conventions, undergo one common linear change
of label pairs as in Section~\ref{diffuse:frames}. Scalar
normalizers in the Fourier exchanges do not affect these label
pairs. In particular we may send any one maximal space to the
vertical and may make arbitrary choices of coordinate exchanges.
We can insert additional unused labels, extending the field by
its given law and the coefficient vectors by zero, before any
such operations. This preserves purity since the added directions
just give a common vertical annihilator.

For a list of labels $d_i$ with signs $\epsilon_i=\pm1$, the
moment of $\prod_i X_{c_i}(d_i)^{[\epsilon_i]}$ is the number
of $K$-subspaces $C$ of half the list dimension, isotropic
for $\operatorname{diag}(\epsilon_i c_i)$ with the indicated
involution, which contain every scalar coordinate column of the
$d_i$. To verify this expand \eqref{diffuse:field-sum} and
average over $Q$. As in Proposition~\ref{diffuse:synthetic-moments}
the scalar columns of the summation variables must span an
isotropic space. Inclusion-exclusion over the fixed finite list
of such spaces leaves in the limit just the half-dimensional
terms, each with coefficient one. On these terms the linear
character average is exactly the column condition by trace
duality and self-duality. The prefactors cancel in odd symmetric
type because a split diagonal form obeys the determinant test of
\eqref{diffuse:phase-lattice}, and in the other types by even
length or unit prefactor. This proves the formula.

In particular, for any fixed number of factors, every mixed
moment of readings \eqref{diffuse:pure-reading} with unit
coefficient vectors is bounded uniformly in the dimension.
For each $C$ use two complementary coordinate bases as in
Proposition~\ref{diffuse:synthetic-moments}. Summing the
absolute product of the coefficients over the label condition
is bounded by one by Cauchy--Schwarz, because the basis labels
parametrize the whole sum independently on either side. Apply
this also to all even powers of the absolute values. Together
with the Gaussian bounds these estimates permit truncation of
each product in Proposition~\ref{diffuse:detected}. In particular
replace the fixed centered $L^2$ test by a centered bounded
continuous test, by density in $L^2(\mu)$ and the uniform
second moment bound for the entire product. We retain a fixed
positive lower bound on absolute correlations.

\section{Separating limiting classes}

Within one field let $\Lambda_i$ be the maximal $K$-space of the
pure coefficient vector at slot $i$, in the charge convention
of that slot. It is isotropic and totally singular when required.
Define a distance by
\begin{equation}\label{diffuse:distance}
               d(i,j)=\dim_K D-\dim_K(\Lambda_i\cap\Lambda_j)
\end{equation}
within this field and infinity between different actual fields.
On a sequence of fixed finite lists take limits with all distances
eventually fixed or tending to infinity. The finite-distance
classes in the limit are equivalence classes by the dimension
triangle inequality.

\begin{lemma}\label{diffuse:class-separation}
On such a fixed list every limiting law of the readings has a
realization by independent fields \eqref{diffuse:X-field} on
the finite-distance classes, with pure coefficient vectors
giving exactly the finite distances. This realization uses
finite label dimensions on the fixed list.
\end{lemma}

\begin{proof}
In each finite-distance class take a representative and use a
joint change of coordinates of its field putting that coefficient
space vertical. This is a separate representation for each
class even when two of them came from the same field. Retain
the original joint law across these different representations
until independence is proved. The transformed representative
coefficient is a point vector up to phase, at a possibly nonzero
label. Every other coefficient of that class is supported on an
affine space of dimension its distance to the representative,
by the vertical intersection formula. Thus their supports use
only boundedly many labels on this fixed list. Take their
$K$-spans, passing to subsequences with fixed relations and
fixed field types and parities in these coordinates. Include
every label in those spans and all charges, extending charge
lists by the conditional field law if necessary before applying
the changes. Distances are preserved on the spans since the
annihilator of a span is a common vertical subspace and
quotienting by it gives precisely the restricted Weyl spaces.
The coefficient vectors can be taken convergent, and their
limits are pure, as the physical patterns on these finite
spaces are from finite lists up to phase. It remains to prove
independence of the displayed representative fields.

\paragraph{Mixed moments.}
Every entry in a representative field is, in the original field,
a reading whose coefficient has that representative's maximal
space, independently of the output label or charge. Expand
an arbitrary signed product by the moment formula. Within a
single original field, write a term in complementary bases as
a graph $O$ satisfying \eqref{diffuse:isotropic-graph}. It is
an overlap of products of unit coefficient vectors on these
two bases. On the input side use $a_i^{[\epsilon_i]}$ of charge
$\epsilon_i c_i$ and on the output side $a_j^{[-\epsilon_j]}$
of charge $-\epsilon_jc_j$. With the output product in the
first argument of the inner product this gives the required
coefficients. Conjugation with charge negation preserves the
aligned Weyl spaces. The substitution $O$ is an isometry for
the two charge pairings. It therefore sends both translation
and modulation columns by $O$, by conjugation of Weyls up to
phases. If $O_{ji}\ne0$, the image of the input space supported
on $i$ projects on $j$ to $O_{ji}\Lambda_i=\Lambda_i$.
Consequently the codimension of the intersection of the full
image space with the product of the output spaces is at least
$d(i,j)$. The modulus of the overlap is at most $q^{-d(i,j)/2}$,
by the projector calculation \eqref{diffuse:pure-projection}
with $K$-space cardinalities, since each signed Weyl projector
retains only the intersecting subspace. All terms joining
distinct limiting classes therefore vanish. The remaining
subspaces are exactly direct sums of within-class choices,
each with coefficient one. Original fields were already
independent, so the full mixed moments factor over the limiting
classes.

\paragraph{From moments to the law.}
We justify determinacy for this comparison. The single-class
marginals are already known. Compare any joint limit to their
independent product. Replace monomials by bounded functions
one class at a time, testing against bounded functions already
replaced and a monomial on the remaining factors. At each
replacement the mixed integrals of all monomials in the
current variables agree against the other tests by the
preceding stage. All absolute moments are finite.

In binary symmetric type one can replace one coordinate at
a time within a class. Its nonzero levels are $\pm q^{s/2}$
on a fixed parity $s=2j+\pi$. Against any fixed remaining
test, the mass of each level in either integral is at most
$C q^{-a s^2/2+O(s)}$ for any fixed $a<1$, by H\"older on
that test and the marginal bound \eqref{diffuse:radical-law}.
Use even powers to distinguish the sum of the two signed
level masses and odd powers for their difference. The
corresponding series in $j$ for the discrepancies, with the
extra factor $q^{s/2}$ for the odd test, have zeros at
$(q^2)^t$ for $t\ge1$. Their coefficients are at most
$C q^{-2a j^2+O(j)}$. Taking $a>1/2$ and applying
Lemma~\ref{diffuse:theta} with base $q^2$ gives zero in both
cases. The mass at zero follows from the constant test.
In this replacement the test against a coordinate may involve
other coordinates of the same field on both sides of the
comparison, so their prescribed joint marginal is respected.

In odd symmetric and Hermitian type use an entire finite
label span and its complete charge list. Write $h$ for the
other test. Its modulus is bounded by a polynomial with positive
coefficients in even absolute powers from the other groups,
say $H$, by boundedness of earlier replacements. For a
$t$-dimensional subspace $U$ of the current labels, let $D_U$
denote $\gamma|_U=0$. The product of squared magnitudes on a
basis is $q^{st}\1_{D_U}$ and $q^s$ itself is a polynomial
test at zero. Applying Markov at the level $s=j$ with
$q^{js}$ times the basis product gives
\[
              \E |h|\1_{\{s=j\}\cap D_U}
                    \le C_h q^{-j(j+e)/2-jt}.
\]
Indeed the same expectation with $H q^{js+st}\1_{D_U}$ in
place of the integrand is known by the factored moments,
and in the reference $\Prob(D_U\mid s)=q^{-st}$. Complete
the square in the sum over $s$ using \eqref{diffuse:radical-law}
and divide by $q^{j^2+jt}$.

On $D_U$ every additive character of the restricted form,
with an optional sign power in odd type, is given up to a
known nonzero level-dependent scalar by a monomial supported
on $D_U$. To see this diagonalize the dual coefficient form
of the character by a basis change, using trace duality on
the symmetric or Hermitian entries. In the odd case take one
evaluation with the needed charge for each nonzero diagonal
term. In the Hermitian case scale its label using norm
surjectivity. Fill unused basis positions by squared magnitudes.
Use one more zero-label entry if necessary for the odd sign.
The degree is at most $2t+1$ in odd symmetric type and $2t$
in Hermitian type. For such a monomial $M$ the differences
of the integrals of $h M$ at level $j$ are therefore bounded
by $C q^{-j^2/2}$. The series of these differences has zeros
$q^a$ for every integer $a\ge0$, by multiplication by the
polynomial $q^{as}$. Lemma~\ref{diffuse:theta} at $b=0$ gives
zero. Divide by the known scalar at each level and apply
finite Fourier inversion. Inclusion-exclusion over larger
subspaces imposes the exact kernel of $\gamma$ since the
same character on $U$ can be tested on any larger subspace.
This determines all readings of that class. Thus the
replacement by arbitrary bounded functions is justified also
in these types.

Iterating gives the claimed independence. This proves the lemma.
\end{proof}

\section{Uniform principal lists}

We describe the limiting extractions, using the canonical chart
convention of Chapter~\ref{frame:geometry}. Use the field types,
charges and the distances \eqref{diffuse:distance} in the first
canonical extraction of the couplings. Retain the joint
response and readings, the Gaussian coordinates, and the
augmentation in Lemma~\ref{frame:gaussian} when Gaussian
roles are present. The list of pure readings at a word is
the additional observable in that lemma, and the entire
array of these readings can also be retained among the
variables independent of the Gaussian family. The uniform
moment estimates proved above give the necessary tightness
and preserve the correlations, which are common across words
in the limiting one-word laws and still have positive absolute
value.

If there are Gaussian roles, apply Lemma~\ref{frame:gaussian}.
Conditioning on the common Gaussian sequence gives almost
surely the marginal $\mu$ at each word and leaves the law
of the array of pure readings unchanged. The conditional
correlation with the product of the pure readings alone is
the same function of that sequence at every word and in every
dimension. Its integral against the product of the designated
Gaussian coordinates is the retained nonzero correlation. Thus
one may fix a common sequence with conditional correlation
bounded away from zero and with all the indicated marginal
and support properties. If there are no pure readings this
is already impossible since the response test is centered.
If there are no Gaussian roles simply use the first canonical
law without this step.

For each finite chart Lemma~\ref{diffuse:class-separation}
realizes the remaining readings by independent fields on its
finite-distance classes, with precisely the canonical finite
distances. Retain the legal responses by conditional distribution
over the readings. At this stage one need not choose the
realizations coherently across dimensions. All field types
apart from binary parity on changing coordinates are already
fixed within each class.

For each class in one such realization pass by a common Fourier
change to dual coordinates, writing its field there and the
transformed pure coefficients in the respective charge pairings.
Take the $K$-space of translation and modulation labels in these
coordinates and order the paired coordinate axes with the
second members in reverse order to the first. In other words
the partner of position $a$ is position $2\dim D+1-a$.
The echelon pivot set $P$ of a maximal space has one member
of every pair. If both paired positions were leading positions
of vectors in the space, their pairing would be nonzero by
the order and triangularity. The dimension then gives the
assertion. This works also for the skew-Hermitian form.
The Hamming distance of pivot sets is at most twice the
distance of the spaces. Indeed every pivot of their intersection
is a pivot of both, since the set of possible leading positions
of nonzero vectors in a space is exactly its pivot set.

Canonicalize these Hamming distances, using infinity across
different classes. Within each finite-distance class they stay
finite on each fixed pattern by the preceding inequality. We
claim one bound works for all finite Hamming distances on all
the charts in the resulting limit. First merge slots of the
same word in one class by designating one representative
among them. The distances within a word have a fixed bound
by the canonical one-word data. Two different resulting roles
never share a class, even at different words. This is the
first assertion of Lemma~\ref{frame:roles}, whose argument
uses only the canonical class relation. For each resulting
role the exponential of the negative Hamming distance times
any $t>0$ is positive semidefinite on a class, being a product
of positive semidefinite two-symbol kernels. Apply
Lemma~\ref{frame:diameter} to this role. Restoring the
within-word costs by the triangle inequality gives the
claimed bound. Since the finite values are integers, on
every fixed chart all these bounds and prescribed finite
distances are realized on an actual restricted chart of the
approximating sequence, with its fields. Thus we may proceed
with arbitrarily large finite charts having this common bound.

In each class use coordinate Fourier exchanges to send the
pivot axes of one representative to the horizontal axes.
These exchanges are common to the class with the appropriate
charge convention, and change the binary parity commonly
there. In all other slots of the class at least $\dim D-B$
of their original pivot columns now project to horizontal
columns of full rank on that subset, for one fixed $B$ by
the Hamming bound. Consequently the support codimension of
every transformed coefficient in the dual coordinates is
at most $B$.

At a slot $i$ write the dual coefficient, in probability
normalization on its dual space, as
\[
                   g_i(t)=\chi_{c_i}(Q_i(t))\,b_i(t).
\]
Here $Q_i$ extends its homogeneous quadratic part on the
support direction to the whole space and $b_i$ is a scalar
times a character on the affine support, zero off it. Such
extension follows by completing a basis of the direction,
also for a Hermitian form. The remaining linear part is a
character. Thus $b_i$ has Fourier expansion supported on at
most $q^B$ labels with bounded coefficients, by expanding the
support indicator along its annihilator. For two slots in the
class the rank over $K$ of the difference polar of $Q_i,Q_j$
is at most $d(i,j)+2B$. In fact the full graph of either
extended polar differs in distance from its actual Weyl
space by at most its support codimension, since the graph
over the support direction specifies the modulations modulo
the annihilator. The difference form therefore depends on
a bounded number of linear labels for each fixed pattern.
In binary symmetric type include one more label if necessary
for the square part on the radical, which is the square
of one linear form there. There is no restriction here
on how the distance bound of a pattern grows with its size.

Now in the frame of slot $i$, multiply the dual field on
every charge by $\overline{\chi_c(Q_i)}$ and return by
inverse Fourier exchange on all coordinates. This uses
allowed operations, so each frame has the prescribed law,
with the same binary parity throughout the class. With
the same unitaries on coefficient vectors, the reading at
$i$ is a linear combination of at most $q^B$ principal
evaluations in its own frame, since only $b_i$ remains
before the inverse transform. The conversion of probability
to counting norm is the usual unitary Fourier normalization,
so the coefficients have bounded absolute values. Between
two frames the transition is convolution, with multiplier
$\chi_c$ of the appropriate signed difference $Q_i-Q_j$.
These multipliers have the exact multiplicative cocycle
identity and take values in a fixed finite group. Their
support labels, representing the above linear functionals
in dual coordinates, generate subspaces of bounded dimension
for each fixed pattern. Restriction of dual variables to
these subspaces determines the multipliers. Composing with
the dual of a linear map preserves their identities and, if
a multiplier becomes one on a quotient, the convolution
kernel pushes to the unit mass there by Fourier inversion.
These are exactly the transition properties of
Chapter~\ref{frame:classes}.

Include the required auxiliary binary labels by extending
one field per class and using the same multipliers on the
larger spaces. One can do this consistently on all finite
extensions since the transitions involve only the displayed
support labels, and field restriction to any finite span
has its specified marginal. Take a last canonical extraction
recording the principal and support lists, their relations,
the multipliers, coefficients and the joint field evaluations
on the indicated spans, including the auxiliary labels.
The evaluations have uniform moment bounds from
\eqref{diffuse:X-field}, and the support lengths are bounded
on each fixed chart by the finite canonical distances there.
All distinct classes are independent on every finite
realization used at this step. Passing to the limits therefore
has all hypotheses of Theorem~\ref{frame:pinning}. The
principal statistics recover the correlations retained above,
with bounded coefficients and a bounded number of factors.
The uniform moment bounds allow truncation of the products.
The theorem makes the response independent of these principal
evaluations at every word. This contradicts the positive
absolute correlation with the centered response test.

\begin{theorem}\label{diffuse:conclusion}
Under the hypotheses of Section~\ref{diffuse:inputs} and the
lowering and response hypotheses of
Chapter~\ref{diffuse:physical}, the diffuse alternative is
impossible. Equivalently, a nonzero prescribed pin cut in
that setting cannot simultaneously have vanishing directional
$U^2$ in every nonzero ordinary direction and satisfy
\eqref{diffuse:nocompact} for every nonzero prime-order charge.
\end{theorem}

\begin{proof}
Proposition~\ref{diffuse:detected} gives precisely the couplings
just excluded.
\end{proof}

\part{The harmonic extension}
% --- harmonic1 ---
\chapter[Visible spectral atoms]{A positive measure of visible spectral atoms}
\label{harmonic:atoms}

\section{The original action and its posteriors}

We use the block system of \cref{lem:block-realization,lem:temporary,compact:blocks}
at a fixed grade $s$ and width $|G|$, with $r=d-s$. Write $E=\widehat G$.
Character evaluations inside $e(\cdot)$ are additive
in $\T=\R/\Z$. The ordinary shift rows are
\[
           \mathscr I=J=\bigcup_{m\ge r,\,j\ge1}\binom{L_{m,j}}r .
\]
All fresh comparisons use the unshifted active pool $O$.
An infinite subpool of shifts includes infinitely many
blocks of each size. Any fixed finite list of marked
blocks can thus be copied into it, preserving all
incidences within the list. Windows in exhaustions
may always be taken to consist of all internal rows
of finitely many whole blocks. By exchangeability of
block copies we mean invariance under permutations
of the blocks of each size. The genuine shifts by
$G$ on these rows are denoted by $U$, with finite support
understood. For $B\le G$ let $I_B$ be the invariant field
for all shifts by $B$, and let $I_{B,W}$ use just a finite
row window $W$. The normalized finite frequency projection
at $\lambda\in\widehat B^W$ is
\[
            P^{B,W}_\lambda=
              \E_{t\in B^W} e(-\lambda(t)) U_t .
\]
We write $P_{\mathcal D}$ for conditional projection on
a field $\mathcal D$.

Take the original all-moment input $f_0$ with permanent
pin list $N$ and charges $\sigma_j$ as in
\cref{comparison:charges}. All free pin fields $D_K$ use
the actual individual pin bits, including every displacement
of charge in $K\le E$ and leaving unchanged entries free.
Write $M_K$ for the product of the positive comparison
operators of \cref{lem:bias-cutoff} on this finite list.
Its range generates $D_K$. The assumptions on $f_0$ are
the ordinary primary and pin supports
\eqref{eq:compact:joint-dictionary} and their link
consequences \eqref{comparison:primary} on every full
frequency cut. We use the former support on ordinary
sites and blocks together, with cuts on the available
shift rows only. The probe is unmarked on $O$ and on
the blocks, keeping fixed earlier marks separate. We use the mixed
system for old settings as in \cref{lem:mixed-harmonic}.
The argument on the ordinary action will initially only
need these permutation symmetries and its physical
shifts and settings.

When the induction prescribes earlier equalities
$R_\alpha$, we keep them at the corresponding proper
presets on unrestricted sites off the marks, including
arbitrary common exteriors and all earlier dummy
settings. In particular $f_0$ has these equalities.
The pin combinations and block shifts in its
construction use entries off any such switch. The same
is true at every fixed translate, off the extra marks
of the translate.

Let $0\ne A\le G$ be maximal by inclusion among the
subgroups on which $f_0$ has an absolute spectral atom.
Set
\[
     C=A^\perp\le E,\qquad Q=E/C=\widehat A,\qquad
     S=G/A=\widehat C,\qquad F=A\oplus S .
\]
We allow $S=0$. The conditional spectral measure $\nu$ is
the positive random measure on $Q^{\mathscr I}$ defined by
\[
                     \nu([\lambda])
                     =P_{I_A}|P^{A,W}_\lambda f_0|^2
                          \qquad(\lambda\in Q^W).
\]
The cylinder values are consistent since different
frequencies on a fixed list are orthogonal over $I_A$.
Its mass is $P_{I_A}|f_0|^2$. The atom hypothesis means
\[
                   \E\sum_l \nu(\{l\})^2>0.
\]
Here and throughout, a sum over full labels in a finite
measure uses its countable set of atoms. These admit
measurable enumeration, for example by ordering the
finite sets above each positive rational threshold in
a fixed Borel order. For every larger subgroup the
analogous sum vanishes. By the finite fourth-moment
identity in \cref{affine:fourth} the expected sum is
also the limit of the sums of fourth powers of the
finite cut norms in $L^4$.

Write
\begin{equation}\label{harmonic:gi}
          g=P_{D_C}\nu=P_{D_C\cap I_A}\nu,\qquad
          g_i=M_C^i g,\quad i=1,2,\ldots .
\end{equation}
Projections, translations and Markov operators on measures
act on the cylinder masses. Consistency and positivity
hold simultaneously on all cylinders. All displayed
measures have total mass in every finite $L^p$.
They inherit every earlier equality of $f_0$ as a
measure identity on the row labels of $J$. Indeed
the frequency cuts and invariant averages commute
with the old raw operations, and so do the free
comparison operators and their field projections
by stability and inclusion of the raw inputs. This
argument also works for readings at additional fixed
eligible rows in the exterior, by keeping these
rows as marks and using their finite block versions.
All subsequent operations on the atom masses,
including multiplication by a common character of
the labels, then preserve these equalities. The raw
changes on the unrestricted sites leave that extra
character unchanged.
On the $I_A$ factor the shifts descend to $S$.
Use $I_u$ for the invariants of a cyclic subgroup
generated by $u\in S$ there. For $b\in Q$ the notation
$C+\langle b\rangle$ means the preimage in $E$.

\begin{lemma}\label{harmonic:diffuse}
For each $0\ne u\in S$, $0\ne b\in Q$, and $0\ne a\in A$,
the coordinatewise evaluation at $a$ of either
\[
                    P_{I_u}g,\qquad
                    P_{D_{C+\langle b\rangle}}g
\]
is diffuse almost surely. Each statement with its own
indices applies independently. It holds for every $g_i$
as well, and for the individual measures translated by
fixed finite shifts or physical changes. One may also use the increasing zero background on
the larger pin field. In this assertion the initial
$D_C$ in \eqref{harmonic:gi} remains free. One can test
diffuseness on any prescribed infinite subpool of
shift blocks off fixed marks.
\end{lemma}

\begin{proof}
For $g$ this is \cref{lem:posterior-diffuse}, with the
original pin and invariant projections in
\eqref{harmonic:gi}. In applying it the extra subgroup
in either projection is nonzero, and the projection to
one nontrivial character of $Q$ is exactly evaluation at
$a$. The expected sum of squared masses on the finite
projected cylinders decreases on refinement to the
expected sum of squared atom masses, by continuity from
above of the product measure on decreasing coincidences.
All operations defining either posterior commute with
$M_C$ by \cref{lem:bypass,comparison:compression}.
The $L^2$ contraction on each projected cylinder proves
the assertion for every $g_i$. For the increasing background first use all ordinary
rows as possible zero rows, and apply the corresponding
part of \cref{lem:posterior-diffuse}. The initial free
$D_C$ commutes with the enlarged projection, so merely
further projects the diffuse measure. For unmarked
measures use exchangeability of block copies to
move finite windows into the indicated subpool. Taking just a subset of
the possible zero rows gives a smaller field, which
preserves diffuseness by Jensen. Fixed shifts and physical changes
commute with the free projections, and finite forcings
use finitely many such changes and input indicators.
The assertion at each old setting uses the same ordinary
law there.
\end{proof}

\section{Covering the atoms}

We record a fact also useful on subsequent lifts. It only
requires the free compensated fields and the absence of
atoms for strict supergroups of $A$.

\begin{lemma}\label{harmonic:cover}
Almost surely every atom of $\nu$ is an atom of $g$.
The implication remains valid for any finite abelian
group and subgroup with the above strict-supergroup
diffuseness, provided the all-moment input has its
full cuts on each fixed window $W$ in the corresponding
free fields $\mathcal A_Y$ of \cref{lem:star}(iv).
In particular it applies if the input is an $L^2$ limit
of such probes on the same rows with the same pin charges.
\end{lemma}

\begin{proof}
Fix $W$. Write $f_Y=P^{G,W}_Y f_0$ for $Y\in E^W$,
and $\nu_Y$ for its conditional $A$-spectral measure.
All these measures belong to their respective
$\mathcal A_Y$. Indeed the fields contain the full cuts
by hypothesis and are stable under the shifts and
frequency cuts. The invariant projection also preserves
measurability in each such field.

If the entries of $Y-Y'$ generate $C$, then
\begin{equation}\label{harmonic:free-intersection}
                    \mathcal A_Y\cap\mathcal A_{Y'}
                               \subset D_C .
\end{equation}
To check it, use the simultaneous low description in
\eqref{comparison:free-form} for the first list, and
apply a single-row change compensated according to
the second list. The pins outside this compensation
realize every starting residue. Thus addition of the
corresponding entry of $Y-Y'$ on the residue argument
has a constant low ratio. Composition gives this for
each element of $C$, hence all free pin displacements
in $D_C$ at every ordinary state. Use
\cref{lem:bypass} to pass to the generated fields.
This calculation also covers $C=0$ and $Y=Y'$.

Over the intersection in \eqref{harmonic:free-intersection}
the two measures are conditionally independent. Every
common atom is therefore in the list of atoms of the
first measure projected onto that intersection, almost
surely. In fact the expected product mass of the diagonal
outside this known list, conditional on the intersection,
is zero by the product of the two projected measures.
Since the list is $D_C$-measurable, every $\nu$-atom on
it is an atom of $g$ almost surely. This follows by
conditional expectation at each entry, using decreasing
cylinders. These statements hold simultaneously for
every such pair and window.

On an $I_A$ fiber use the spectral projections $R_l$ at
full $A$ labels. One can work in the Hilbert space of
the conditional Gram of the countable shifts of $f_0$
and all its cuts. The $A$-shifts are unitary there by
conditional invariance, simultaneously outside a null
set. Decreasing cylinder projections give
\[
             \|R_l f_0\|^2=\nu(\{l\}),\qquad
             \|R_l f_Y\|^2=\nu_Y(\{l\}).
\]
At an uncovered $\nu$-atom $l$ choose $Y_0$ with
$R_l f_{Y_0}\ne0$. Every $Y$ with $R_l f_Y\ne0$
restricts to $l$ on $A$ in $W$, and the entries of
$Y-Y_0$ generate a proper subgroup of $C$ by the
preceding argument. This is impossible for $C=0$.
Otherwise all such $Y$ lie in the union of the sections
\[
      Y|_{A+\langle u\rangle}=Y_0|_{A+\langle u\rangle},
                              \qquad u\in G\setminus A ,
\]
since a proper subgroup of $C$ has a nontrivial
annihilator in $S$. Apply inclusion-exclusion to this
union in $R_l f_0=\sum_Y R_l f_Y$. Each intersection
of a nonempty list of sections contributes
$R_l P^{B,W}_{Y_0|_B} f_0$ for a strict supergroup
$B$ of $A$. The triangle inequality to the fourth
power, summation over uncovered atoms and orthogonality
give
\[
 \sum_{l\ \mathrm{uncovered}}\nu(\{l\})^2
 \le c_G\sum_{B>A}\sum_{\chi\in\widehat B^W}
               \left(P_{I_A}|P^{B,W}_\chi f_0|^2\right)^2 .
\]
Indeed one can sum over all frequencies on the right
before using orthogonality, even when the selection of
uncovered atoms uses the entire sample. The expectation
of the right hand side tends to zero by Jensen and the
fourth-moment identity for the strict supergroups.
Finally membership of each full cut in the designated
field is closed in $L^2$. This proves the last assertion.
\end{proof}

\section{Compression at a prescribed label}

For Boolean masks $H_1,\ldots,H_m$ supported on a
finite window $W$, let $H$ denote the list. Thus
$l(H)_j=\sum_R H_j(R)l_R$. Over $S$ use the action
on the $A$-invariants. For $y\in Q^m$ we have, for
$\lambda\in Q^W$ with $\lambda(H)=y$,
\begin{equation}\label{harmonic:compression}
         \sum_{u\in S^m}U_{Hu} g_i([\lambda])
                         \ \in\ L^2(C^C_y).
\end{equation}
This holds also for $g$, and for fixed translates of
the measures. Here the star uses the indicated masks,
with the remaining ordinary record prescribed as in
\cref{lem:star}. One may use just their supports, or
an increasing common zero background. On a single mask
one may even leave the other ordinary bits free.

Indeed expand the two factors of the squared cut at
full frequencies $X,X'$ on $W$. Both restrict to
$\lambda$ on $A$, and $v=X-X'\in C^W$ is the frequency
of the product on $S$. The sum in
\eqref{harmonic:compression} kills all terms except
$vH=0$. Thus on every mask the two full charges agree
in $E$. Apply \cref{lem:star}(iii) after the invariant
and $D_C$ projections. The power of $M_C$ preserves
the memberships by commutation. For the free single
mask, the equal charges give the same compensated
displacement with low ratio for all common ordinary
entries by \cref{lem:local-range}. At any simultaneous
low spectral point the extra $D_C$ comparisons allow
the compensation to be changed by $C$, using spare
pins as in \eqref{comparison:star-form}. Equivalently
apply the star with the remaining ordinary bits outside
the record. This proves the assertion. The proof uses
only the indicated finite masks, so it gives a
measure-valued identity on restricting a translated
measure to $l(H)=y$ by using all refinements of $W$.

\section{A fixed positive part}

The next step is needed because the generated field $D_C$
can a priori contain vectors outside the low spectral
space of the pin list. We first work at a fixed frequency
$v$ on $W$ for the action of $S$.

\begin{lemma}\label{harmonic:two-descriptions}
At a joint comparison spectral point for the $v$-part
of $g([\lambda])$, the local unit Gram vectors at fresh
$s$-cells have the form
\begin{equation}\label{harmonic:two}
     z(t,n)= e(\xi\cdot t+\zeta\cdot n)
                   H(Xt+\sigma(n),vt),
          \qquad X\in E^W,\quad X\bmod C=\lambda .
\end{equation}
The same $X$ works on all cells, and each coordinate of
$\xi,\zeta$ has bounded proper type. Here $t$ and $n$
are all the ordinary bits on $W$ and pin bits on $N$
at the cell. Suppose a second description with
$\lambda'\ne\lambda$ and the same $v$ holds, with
$\lambda'=\lambda$ on $W_0\subset W$. Suppose further
that the values of $v$ on $W_0$ occurring at least
$4|C|+2$ times generate $C$. Then the spectral point
is low for all free pin displacements of the charge
of some element of $E$ outside $C$.
\end{lemma}

\begin{proof}
The finite cut expansion used for
\eqref{harmonic:compression}, before averaging over
the masks, gives a sum over $X$ with $X'=X-v$.
Apply \cref{lem:local-range}, observing that the finite
choice of $X$ can be added to the nuisance list in
\cref{comparison:separation}, with the same choice on
all cells. The two arguments of the local function
are equivalently $(Xt+\sigma(n),vt)$. Every scalar
coordinate of the Gram vectors satisfies the indicated
range constraints, giving \eqref{harmonic:two} with
vector-valued $H$.

In the two descriptions denote the other data by
primes. At any fixed $t$ the dependence on the pin
assignment lies in both $V_\zeta$ and $V_{\zeta'}$
of \cref{compact:pin-classes}. It is nonzero since
the Gram vectors are unit vectors. Thus the difference
of pin phases comes from a character of $E$. Absorb
it in the second function and the second ordinary
phases, so that the two pin phases now agree. The
adjustment to an ordinary phase has bounded proper
type, since the character evaluated at any charge
is a sum of its evaluations on the generating pins.
The latter are differences of proper phases.

Choose a row off $W_0$ where $\lambda$ and $\lambda'$
differ. Take a Boolean list $c$ using this row and
adding rows of $W_0$ so $vc=0$. Leave unused enough
rows of $W_0$ to realize every element of $C$ by
Boolean sums. This is possible by the stated
multiplicity, also for $C=0$ with no additions.
Then $b=(X-X')c$ lies outside $C$, where here $X'$
denotes the charge list in the second description.
For any $w\in C$ choose an ordinary state $t$ off
$c$ with $vt=w$. Compare the identities for $t$ and
$t+c$, altering the pin sum by $-X'c$ in the latter.
The common pin phases cancel within each identity.
The second function has unchanged arguments, so
\[
             H(z+b,w)=e((\xi'-\xi)\cdot c)\,H(z,w)
                              \qquad(z\in E).
\]
All initial and terminal pin sums are available.
This identity holds at every $w$ with the same
proper phase. Restoring the original phases gives
the required free ratios, using \cref{lem:bias-cutoff}.
If the choice of $b$ initially depends on the local
array law at the spectral point, select a value with
positive probability. The event of the corresponding
bounded ratios on the entire array is invariant under
permutations of fresh sites and hence has probability
one by dissociation.
\end{proof}

\begin{proposition}\label{harmonic:positive}
For every integer $i\ge1$,
\[
                         \E\sum_l g_i(\{l\})^2>0 .
\]
\end{proposition}

\begin{proof}
By \cref{harmonic:cover} the corresponding quantity
for $g$ is positive. First remove the projections onto
all the $D_{C+\langle b\rangle}$ for $0\ne b\in Q$,
by applying the product of their commuting complementary
projections. On a sufficiently large fixed prefix the
loss in the sum of squared norms of $g([\lambda])$ is
arbitrarily small, by \cref{harmonic:diffuse}.

Also require that the $S$ frequency $v$ on a fixed
window $W_0$ has the multiplicity property of
\cref{harmonic:two-descriptions}. For $C\ne0$ use
more than $|C|(4|C|+2)$ disjoint lists of rows, each
required to generate $C$ by its $v$ values. Failure on
a list $V$ is included in the union, over $0\ne u\in S$,
of the zero-frequency projections $P_{I_{\langle u\rangle,V}}$.
Their contribution to the sum of squared norms can
be made arbitrarily small. Indeed first coarsen the
positive cylinders to a fixed finite prefix, then
enlarge $V$ on the unmarked sample, with the prefix
inside $V$. The finite projections converge strongly
to the invariant projections, whose squared cylinder
norms can be made arbitrarily small by
\cref{harmonic:diffuse}. Copy the entire list with
its prefix a fixed number of times by exchangeability
of block copies.
The multiplicity property follows since, if the
frequent values generated only a proper subgroup,
every list would need one of the bounded number of
rare occurrences. For $C=0$ omit this requirement.

Take $W_0$ large enough for all the requirements and
write $P_0$ for the combined good projection. All
projections commute, preserve all finite moments, and
\[
                 \sum_{\lambda_0\in Q^{W_0}}
                      \|P_0 g([\lambda_0])\|_2^2>0 .
\]
These vectors belong to $D_C$. By \cref{lem:bypass}
there is some $\delta>0$ such that the sum remains
positive with the additional spectral projection
$P=\1_{[\delta,1]}(M_C)$.

For any $W\supset W_0$, the refined terms
$PP_0 g([\lambda])$ in each one of these coarse
cylinders have pairwise disjoint joint spectral
supports. Indeed include all the $S$ frequency cuts,
comparison operators and generated field projections
in the joint spectral calculus. At a common point
of two different refinements,
\cref{harmonic:two-descriptions} would give a low pin
displacement outside $C$. The point is already in
the simultaneous low space of the $C$ displacements
by $P$. Hence it belongs to a larger low pin space
by \cref{lem:star}(i), and in particular to a larger
generated field, excluded by $P_0$. All the local
representations in this argument may be taken from
one representation of the common symbol. The forced
linear identities for both vectors hold there by
positivity on their spectral supports.

Consequently
\[
 \sum_{\lambda\in Q^W}\|M_C^i g([\lambda])\|_2^2
       \ge \delta^{2i}
            \sum_{\lambda_0\in Q^{W_0}}
                       \|PP_0g([\lambda_0])\|_2^2 .
\]
Pass to the decreasing cylinder coincidence limit.
\end{proof}

% --- core-germs ---
\chapter[Harmonic coordinates at unrestricted settings]{Extending the label readings to unrestricted sites}
\label{core:germs}

A character measured on the shift blocks has, in the first
instance, no coordinates at the rows of an old chart.  We
construct consistent readings at the rows needed for a test.
One issue is that two different words can give different
eligible patches.  A second is that the whole output of a
conditional sampling operation must be kept while the word
varies.  We will use two actions of the same group of
characters, one on a Haar variable and one on the compact
part of a physical trajectory.

\section{Restriction of the measures}

Use the mixed system of \cref{core:link}.  Write $f$ for
the ordinary probe, also denoted by $f_0$ in the harmonic
chapters. Take $A\ne0$ maximal as in \cref{harmonic:atoms},
put $S=G/A$, $C=A^\perp\le E=\widehat G$, $Q=E/C=\widehat A$.
Use all shift rows $J$ for the moment. With the free pin
field $D_C$ and the positive Markov operator $M_C$ of
that chapter put
\[
   K_i=M_C^iP_{D_C\cap I_A},\qquad
   \nu([l])=P_{I_A}|P^{A,W}_l f|^2,\qquad
   g_i([l])=K_i|P^{A,W}_l f|^2,\qquad i\ge0 .
\]
Thus $g_0=g$.  Here $W\subset J$ is finite, $l\in Q^W$ and
$I_A$ denotes the invariants of the $A$ shifts on $J$.
We use \cref{harmonic:diffuse,harmonic:cover} for these
physical measures.  In particular for every $b\notin C$
and $0\ne a\in A$, the coordinatewise evaluation at $a$ of
\begin{equation}\label{eq:germdiffuse}
                    P_{D_{C+\langle b\rangle}}g_i
\end{equation}
is diffuse almost surely.  This input uses the ordinary
case of \cref{lem:posterior-diffuse}.  There is no use here
of its extension to a harmonic probe.

A transcript includes the measure $g_i$ at a specified
setting.  We allow any finite physical changes and any
finite shifts on $J$.  We also allow temporary blocks from
\cref{lem:temporary}, in $O$ or $V$, with shifts on their
internal rows read as additional observations.  In this
case work on the event that the active prescriptions hold
on the union of the added sites at that setting.  A group
of sites already subject to a common lower prescription
can be taken as one large block.  A single added row,
of size $r$, only requires the internal proper-level
prescription.  Fixed other words are retained as marks
when required.  A reading of this transcript at a row
$R\notin J$ uses a choice of such temporary blocks that
includes $R$ as an internal row and allows all the indicated
extra translations.  We also include readings with additional
unused blocks.  A transcript and a reading thus use only a
finite prescription and a measurable function of the indicated
source records.  All the choices are countable, and we can
restrict throughout to a common set of full measure.

Here is the precise relation between the old and enlarged
measures used in this definition.  Work in the block system
with a fixed finite list of extra blocks.  Denote the full
index set by $J^+$ and the index set omitting those blocks
by $J^-$.  Use these signs on the invariant fields, operators
and measures, with the \emph{same} physical probe.  Then
\begin{equation}\label{eq:germ-projection}
              \pi_*\nu^+=\nu^-,\qquad
              \pi_*g_i^+=g_i^- ,
          \qquad \pi:Q^{J^+}\longrightarrow Q^{J^-}.
\end{equation}
Indeed take a cylinder on $J^-$.  Project its squared cut
onto the invariants of increasing lists of blocks in $J^-$.
The infimum of the squared norms is the same as for lists
in $J^+$, by permutations fixing the cylinder blocks.
The nested invariant projections therefore agree on this
vector.  The other projections and powers are the same and
commute with these.  This proves \eqref{eq:germ-projection}.
Moreover the law of each minus measure, on reindexing the
blocks, equals the law of the full measure.  For finite
windows this follows from exchangeability and finite
averages, followed by the strong limits.

In particular every atom on the smaller set of rows lifts
to a unique atom with the same mass.  For a precise check,
projection of a positive measure can only increase the sum
of squared atomic masses, by the coincidence formula with
two draws.  The expectations are equal by the preceding
law identity.  As the omitted set of rows is finite, each
fiber is finite, and equality says that distinct atoms do
not coalesce.  All these pointwise assertions can now be
translated by a fixed physical shift on any of the blocks,
since each operation used to define the measures commutes
with that shift.  They also hold after any of the finite
raw changes.

Next restrict to zero initial offsets on the extra blocks.
The minus projections are intrinsic there.  Indeed $I_A^-$
uses shifts preserving the event, and all fresh comparisons
and their projections restrict, since the offset event is
fixed by their raw changes and can be included as an input
indicator.  Now apply \cref{lem:temporary,cor:temporary}.
In the description on $O,V$ the minus measure is computed
from $f^{[\xi]}$ at the indicated setting with the shifts
on $J$ and the fresh comparisons in $O$.  Here $\xi$ is
the list of extra translations.  The plus measure, giving
its readings, is computed before the zero-offset restriction.
For example it can be computed by retaining the whole finite
table of extra translations and taking the remaining limits
off that table.  The identifications of the measures include
the actual weights of their atoms.  The same conclusions
hold for any infinite subcollection of blocks containing
infinitely many of each size, for restriction to the rows
of that subcollection.  For this last assertion use the
same infima and laws and the coincidence argument.  A
positive-mass fiber of a general coordinate restriction
contributes its entire mass squared to the new coincidence,
so equality still implies concentration at a single point
of that fiber.

\section{Relations seen away from the marks}

\begin{lemma}\label{lem:germ-reading}
Take atoms of any finite list of transcripts and a common
row $R$ with a reading of each of them.  Every character
relation among the labels on the shift rows avoiding any
fixed finite set of blocks holds on the whole of $J$ and
at $R$.  In particular the reading of the same atom in two
different choices of eligible blocks agrees.  The assertion
on $J$ holds without any additional row.

This assertion also holds for the two coordinates on a
relative square over the full pin field, including the
increasing zero convention, whenever the generated pin and
star projections restrict to the indicated one-coordinate
projections.
\end{lemma}

\begin{proof}
Take a Boolean mask $M$ using finitely many rows of $J$
and possibly $R$.  For each transcript consider the
restriction of its reading to the label sum $y$ on $M$.
Add all translates by a common time $u\in S$ on the mask,
using any fixed lifts with lift zero at zero.  This positive
sum dominates the original restriction.  Its cylinder masses
belong to the compensated field $C^C_y$ of \cref{lem:star}
for the single assignment $M$, with ordinary record just
the rows of the mask.  Indeed on an enlarged system refine
a cylinder to include the mask.  Take full frequency cuts
on those rows in both slots of the squared cut.  Invariance
over $A$ matches the restrictions to $A$ and their common
sum is $y$.  The sum over time matches the entire charges
in $E$ on $M$.  Now apply \cref{lem:star}(iii), the free
projection $P_{D_C}$ and the commuting powers of $M_C$.
This is the one-mask case of \eqref{harmonic:compression}.
Pass to the zero-offset event and transfer.  These
comparisons use the actual bits from the mask to fresh
$s$-sets in $O$, even for $R\subset V$.  Thus the fields
for the same $M,y$ are common to all choices of blocks.
Extend by zero off the eligibility event.  This uses only
a raw indicator.  Finite physical changes commute with
the fields and can be applied to each transcript separately.

For $y\ne z$, the intersection of the two fields is
contained in the pin field for $C+\langle y-z\rangle$
with zero on $M$, by \cref{lem:star}(ii).  Over this
latter field the detecting measures on rows away from
the marks have diffuse images under every nonzero
$a\in A$.  To verify this, return for each transcript
separately to its enlarged system.  Dominate by the
sum of translates of the unrestricted measure there,
forgetting the condition on the mask label.  On a
cylinder avoiding the mask blocks the projection with
these extra zeros is the free projection by
\cref{lem:zero-extension}, before applying the finite
translations.  Apply \eqref{eq:germdiffuse} and then
the translations.  The same conclusion holds on deleting
any finite set of blocks, by exchangeability before the
translations.  It persists on restriction to initial
offset zero, since the projected identities hold almost
surely, and the projection uses only the comparisons
commuting with this restriction.  Transfer these same
comparisons on the fresh pool to each mixed transcript.
Any further conditional projection preserves diffuseness
by positivity and the squared cylinder criterion.  On the
relative square the corresponding one-coordinate projections
are unchanged by \cref{lem:stable-powers}.  This gives the
same conclusion in that case.

Suppose a relation on the rows avoiding some finite set fails
on another row.  We explain the minimality argument, allowing
arbitrary repetitions in the list.  For a finite list of
labels let $L$ be the subgroup of $Q^j$ generated by its
column tuples outside all finite sets of blocks.  Precisely,
intersect the subgroups generated on deletion of each finite
set.  Since the subgroup lattice is finite, this intersection
is attained, and one can further delete any finite set.
Each member of $L$ is realized as a sum on a Boolean mask
off any prescribed finite set of blocks.  Indeed the column types which
can be removed by some finite deletion can all be removed at
once.  Every remaining type has arbitrarily many disjoint
occurrences, so any needed multiplicities can be used.
For each fixed $L$ and each sublist the same description
gives the projected subgroup.

We claim first that a proper $L$ whose projections deleting
any one coordinate are full has no nonzero singleton in $L$,
or even in the subgroup generated by $L$ and the tuple at the
common row being tested.  A nonzero character vanishing on $L$
has every coefficient nonzero, by the full projections.
To test the claim for a new column $c$, it is enough to rule
out $c\notin L$. Subtract an element of $L$ matching all but
one coordinate, leaving a nonzero singleton.  This uses the new
column just once.  A singleton already in $L$ needs no new
column.  In both cases take a mask giving this singleton, of
value $b\ne0$ in slot $i$.  We may fix all finite choices on
an event of positive probability, including the finite deletion
outside which the relation holds, the mask and the character.
There are only countably many choices.  The argument includes
$j=1$, for which the other list is empty.

The measures detecting the atoms of the other slots are in
$C^C_0$ after the positive time sums.  The detecting measure
of slot $i$ is in $C^C_b$.  These fields are conditionally
independent over their intersection, by commutation of
conditional projections.  On the rows avoiding the fixed
marks the countably many other atoms give at most countably
many possible images of label $i$ under its nonzero
coefficient.  The conditional mean of its detecting measure
has diffuse such image by the preceding paragraph.  By
conditional independence the event is null.  Measurable
enumeration can be used here, first keeping only masses at
least $1/k$ and then increasing $k$.

It follows that a minimal sublist with proper projected
subgroup has that same subgroup containing every tested
column.  On this sublist deletion of any coordinate is an
isomorphism, by the no-singleton assertion.  Thus one label
is the sum of homomorphisms of the others, both off the
marks and at the tested column.  Substitute it out of any
putative failed relation and induct on the list length.
If there is no proper projected subgroup, no nonzero
character relation holds off the marks.  This proves the
claim.  For uniqueness apply it to two labels with the same
projection.  Existence at an atom follows since the new
coordinate has only finitely many values.  For a larger
patch the same conclusion follows by its one-row
restrictions.
\end{proof}

\section{A single group of characters}

On the mixed system let $\Lambda$ be the countable subgroup of
$Q^J$ generated by all the atoms of the transcripts, including
their images under endomorphisms of $Q$.  We may enlarge the
group by the finitely supported sequences on $J$.  Conditionally
on the system take a Haar character $\eta$ of $\Lambda$ with
values on the unit circle.  This is a measurable kernel.
Indeed atoms can be listed measurably, by refining finite
cylinders and using decreasing mass thresholds, and the
integrals of all products of character evaluations are the
indicators of the corresponding additive relations.  These
determine the law on a countable product of finite groups.
Restriction to a subgroup gives Haar measure by the same
moments.

For each temporary row $R$ in $O$ or $V$, we need an action of $A$ on
$\eta$.  For each cyclic generator $a$ of a direct decomposition
of $A$, of order $m$, prescribe a homomorphism $l_{R,a}$ on
the subgroup generated by atoms of transcripts eligible at
$R$ and their endomorphism images.  Its value on $T\lambda$ is
$(T\lambda_R)(a)\in \frac1m\Z/\Z$.  By
\cref{lem:germ-reading} this is well defined.  Moreover it
vanishes on the intersection of this subgroup with $m\Lambda$.
To see this, apply the character $a$ to a representation
of an element in the intersection.  It vanishes on the
original rows, so vanishes at $R$.  We can also prescribe
zero on finitely supported sequences when extending the
functional.  In checking a relation with such sequences,
delete their finitely many blocks and use the same lemma.  The prescription
therefore extends to $\Lambda/m\Lambda$, with values of order
dividing $m$.  For example extend a character of a subgroup
successively over single new generators by taking the required
roots on the circle.  Its values on the group of exponent $m$
automatically have order dividing $m$.  Choose an extension
with Haar law on the coset of extensions, independently for
the different rows and generators conditionally on the base.
These are again measurable kernels. On each finite list the
permissible restrictions are determined by the countably many
group relations and prescribed values, by compactness, and
are given the uniform law.  Extend linearly in $a$.  For
$R\in J$ use the actual evaluation $l_{R,a}(\lambda)=\lambda_R(a)$.

All the original raw permutations and physical shifts transport
this enlarged system, leaving the character and readings on
the same labels unchanged.  Indeed the family of transcripts
runs over all finite changes.  The family of eligible readings
for any fixed $R$ is the same family after such a change, with
the transcripts reindexed.  Eligibility is at the resulting
setting.  The time and raw versions on the original group
are counted separately before taking this union.  Site
permutations just relabel the construction.  Forcings are
implemented by their original input indicators.  In addition
to these actions use at each $R$ the commuting transformations
\[
          \eta(\lambda)\ \longmapsto\
                 \eta(\lambda)e(l_{R,a}(\lambda)),\qquad a\in A.
\]
These preserve the probabilities and leave the readings fixed.
All spaces used here have dense finitely marked subspaces.
For clarity, for the character and reading data one can use
as generators the sums over atoms of a specified transcript
above a rational threshold, restricted to a cylinder, of
each character or reading evaluation.  These sums and their
finite-coordinate variants are finitely marked.  Refining
cylinders separates each member of the finite list, and
the threshold can be decreased to zero.  Include the same
data on endomorphism images and finitely supported generators
if used.  This generates the extension, without requiring an
ordering of all atoms equivariant under site permutations.

All the groups and the prescriptions for the extra readings
depend only on $I_A$.  In fact the measures are $A$-invariant
on $J$, including after all the commuting raw changes,
translations and extra readings.  For the last assertion one
can apply this invariance in the enlarged system and then
restrict to initial offset zero on the extra blocks.  We
always sample the extension choices using their invariant
data alone.

\section{A compact output}

We need a physical output with an $A$ action also on the
unrestricted sites.  The physical action on $J$ has an
intrinsic compact part.  We describe the factor we will use
and prove the assertions about this part directly.

Given a label $\lambda\in Q^J$ measurable for $I_A$, let
$R_\lambda$ be the limit of the frequency projections on
increasing finite windows using its restrictions there.
On a window use the sum of the fixed projections multiplied
by the invariant indicators selecting the restriction.
These orthogonal projections decrease, so the limit is the
projection onto vectors with character $\lambda$ over $I_A$,
that is, $U_a v=e(\lambda(a))v$ for all $a\in A^{(J)}$.
An eigenvector in this sense has invariant absolute value.
In particular
\begin{equation}\label{eq:germ-energy}
                   |R_\lambda f|^2=\nu(\{\lambda\})
                       \quad\text{almost surely}.
\end{equation}
Indeed use conditional second moments of the finite cuts,
which converge in $L^1$, and then the decreasing cylinders.
One may include an invariant indicator of the event on
which the label is selected.  List the atoms of $\nu$ over
$I_A$ without repetitions and set
\begin{equation}\label{eq:germ-compact}
                      f^c=\sum_\lambda R_\lambda f ,
\end{equation}
using these indicators.  The sum converges in $L^2$ by
orthogonality.  For any $I_A$-measurable choice of
$\lambda$ one has $R_\lambda(f-f^c)=0$, by
\eqref{eq:germ-energy} on the complement of the atom
list and by disjoint selection on the list.

Let $\mathcal K$ be generated by $I_A$ and the eigenvectors
in \eqref{eq:germ-compact} for $f$ and its finite physical
changes and $G$ translates on $J$.  Include also these
eigenvectors for the temporary translates restricted to
their prescribed events, and all their finite versions.
One can equivalently use the entire families of their
atomic components with arbitrary invariant label selections.
The resulting field is stable for the original shifts and
raw permutations.  It is countably generated modulo null
sets.  It has the property
\begin{equation}\label{eq:germ-factor}
                           P_{\mathcal K}f=f^c .
\end{equation}
Indeed products of the eigenvectors and their conjugates,
truncated by their invariant absolute values, are again
eigenvectors for sums of the labels.  Their products with
bounded invariant functions span a dense subspace of
$L^2(\mathcal K)$.  The orthogonality just proved gives
\eqref{eq:germ-factor}, also for all the indicated versions.
In particular $f^c$ has all finite moments.  Equivalently
this is the projection to the span of the eigenvectors
with invariant labels, on each of the probes being used.
This description commutes with the physical actions and
raw indicator selections, as also follows from stability.
Consequently all the primary linear constraints on $f$
are retained by $f^c$.  The field $\mathcal K$ may contain
arbitrary invariant observations.  We use only the indicated
probe trajectories when unmarked approximation or a
restriction is needed.

By \cref{harmonic:cover} and \eqref{eq:germ-projection},
each eigenvalue on the indicated lists belongs to $\Lambda$.
For a temporary translate apply the covering statement on
the enlarged system and restrict afterwards.  No covering
claim for the spectrum of an arbitrary physical test is
needed.  Conditional on $I_A$ a character $\chi$ of
$\Lambda$ can now multiply all these eigenvectors by
$\chi(\lambda)$.  This preserves their joint conditional law.
For a product of bounded truncations the conditional mean
vanishes except at total label zero, by invariance under the
countable $A$ shifts.  At total label zero the multiplier
is one.  These moment identities determine the conditional
law by bounded truncation, and apply to any measurable
choice of character from the invariant data.  Thus on the
compact output record, enlarged by its own choices of
extensions $l_{R,a}$, we may implement the transformations
\begin{equation}\label{eq:germ-output}
           R_\lambda f\ \longmapsto\
                          e(l_{R,a}(\lambda)) R_\lambda f
\end{equation}
on all the lists, fixing the invariant data and the
extension choices.  We can take the records themselves as
the probability space for this assertion.  The transformations
respect all their almost sure identities by the law
calculation.  They commute with the original physical
changes by reindexing, and on $J$ agree with the original
$A$ shifts.  We denote them by $U^c$.

We verify a useful feature of these transformations.  On a
finite eligible patch, the $U^c$-translates of the compact
probe have the joint primary and frequency support obtained
by cutting the ordinary dictionary just at the restrictions
of its derivatives to $A$.  To see this, work with a
temporary block containing the patch.  In the enlarged
system the compact part of the ordinary probe for $J^+$
is equal to its compact part for $J^-$.  The former terms
are eigenvectors on the smaller group, and the norms of
the two projections are equal by \eqref{eq:germ-energy}
and the equality of total atomic masses.  The eigenvectors
for the larger group on the list may be selected measurably
over $I_A^+$, and then are eigenvectors over $I_A^-$ upon
restriction.  The uniqueness of the lifted labels shows
that each component on the smaller group is the corresponding
component on the larger group.  Explicitly one may project
the larger expansion to each label on the smaller group,
using the $I_A^-$-measurable indicators of equality of the
restricted labels.  The same calculation works after
any fixed change of the probe.  On restricting to offset
zero the smaller compact expansion gives
\eqref{eq:germ-compact} in the original description.
The readings in \eqref{eq:germ-output} are exactly the
larger labels there, by covering and
\cref{lem:germ-reading}.  The action on the finite table
therefore agrees with the actual larger $A$ action on that
compact expansion.  In the enlarged system projection to
the compact part preserves every primary and frequency
identity since it commutes with the raw operations and
shifts.  Now use \cref{lem:block-realization}.  This proves
the support assertion, including simultaneous tests on the
available rows in $J$ and the temporary block.  Common
translations on other rows can be made afterwards by
commutation and preservation of measure.

Finally disintegrate the output charts of
\cref{lem:block-realization} over $\mathcal K$, taking the
new extension choices conditionally independently over
$I_A$.  By \eqref{eq:link-mean} and \eqref{eq:germ-factor} the signed
conditional mean of the $Y$ coordinates is $f^c$, at all
old settings simultaneously.  For a fixed extra translation
of the compact output on the unrestricted sites we can
use this kernel at the translated state.  The whole old
chart is then sampled once for this choice, since all its
settings commute with the translation.  Different choices
of the translation can use separate samples.  Each sample
still has the original marginal law.  This supplies a
whole output at any fixed value of a new auxiliary alphabet,
without imposing a relation between its samples at different
values of that alphabet.

\section{The two actions and the sampling inequality}

\begin{lemma}[The mixed harmonic model]\label{lem:mixed-harmonic}
On the extended source set
\[
                 h_i=\sum_{\lambda}
                         \eta(\lambda)g_i(\{\lambda\}).
\]
The series converges absolutely almost surely.  The harmonic
trajectory on the shift blocks has the genuine group
$A\oplus S$.  Its $A$ action is by character multiplication
on $\eta$ and its $S$ action is by any lifts of the original
physical shifts.  On the entire extension one can use
$A\times G$ acting in these two ways.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The trajectory, including its finite translates, has
the restriction and temporary block properties of
\cref{lem:mixed,lem:temporary,cor:temporary}.  For the
temporary shifts one uses the additional observations for
time and the prescribed readings for character multiplication.
On the mixed system there are genuine $A$ actions by the
character multiplications on all rows of $V$, also off the
eligibility events.
\item The kernel $K_i$ on the physical system, ignoring the
new Haar character and the choices of extensions in the
source, samples a whole physical state.  It intertwines the
raw settings.  Alternatively we can keep just its compact
output as above, with the extension choices of that output
sampled from their invariant data.  Denote the latter
kernel by $K_i^c$.  It intertwines the additional $A$ action
on the source with $U^c$ on the output, also on $V$.
\item At every finite window of genuine rows and rows in a
complete eligible patch, let $B$ be any subgroup of the
finite product of $A$ shifts on these rows and $\rho$ a
character of $B$.  With $P_\rho$ denoting the corresponding
projections one has
\begin{equation}\label{eq:mixed-major}
        |P_\rho^{\rm harm} h_i|
                      \le K_i^c\bigl(|P_\rho^c f^c|^2\bigr).
\end{equation}
This holds at all fixed common settings, and with fixed
prior harmonic translates by using the corresponding
kernel at the translated source.  In particular it holds
on the subgroups given by lists of transversal masks.
\end{enumerate}
\end{lemma}

\begin{proof}
The series is dominated by $K_i|f|^2$.  Every mass and
label in it is invariant for the original $A$ action on
$J$, which also leaves $\eta$ on the same labels fixed.
Thus time acts through $S$.  In the harmonic trajectory
we can retain the offset records modulo $A$.  The
conditional law of its observations at zero offsets
modulo $A$ on a finite block list is the law at actual
offset zero.  Indeed the $A$ shifts on that list permute
the offsets in this fiber transitively and fix these
observations.  On the larger source the original
zero-offset convention is always available.

To verify (i), start with any finite list of settings
and probes.  In comparing the two descriptions of
\cref{lem:temporary}, first compare the physical records
and the measures, retaining the restrictions of the
measures to the remaining rows.  These are exactly the
minus measures by \eqref{eq:germ-projection}.  Each atom
of a projected measure lifts uniquely and retains its
weight.  By \cref{lem:germ-reading} all additive relations
among the atoms on the list agree in the two systems,
including after taking endomorphisms.  Hence the joint
law of the Haar evaluations agrees, even after conditioning
on the physical records, by the character moment test.
The multipliers for translations on the added blocks
are the correct ones by the readings at the added rows.
This proves the claim with all the required joint settings.
For a list with earlier fixed readings, prescribe all
contacts to the new patch at the complete lower background
and binary upper alphabet.  The earlier reading and the
new patch can then be used together for each transcript.
Only the new patch moves in this identification.  The
earlier unrestricted sites stay as marked tables, with
the shifted probes kept at their own earlier settings.
Thus different old words need not have a common raw
assignment realizing their eligibility events.
The unshifted statement on adjoining ordinary active sites
is proved the same way.  For claims at a single old word
the common exterior can be erased by \cref{lem:mixed}.
Countably many tests and approximations give (i).

For (ii), the physical kernel is Markov by
\cref{lem:bias-cutoff,lem:bypass} and commutes with the raw
changes.  It factors on the output side through
$P_{I_A}$.  Given $I_A$, the conditional law of the
compact output with its extension choices is invariant
under \eqref{eq:germ-output}, by the moment calculation
there.  The kernel to this output is therefore unchanged
on applying any of the extra $A$ transformations in the
output.  It also ignores the multiplications on the source.
This proves the intertwining, including simultaneous old
settings.  In particular a single sample of the compact
output with all its $U^c$ changes provides the joint
table on the enlarged alphabet.  All kernels preserve
the specified laws on integration.

For (iii) first work on the enlarged system, before any
conditioning on offsets.  Write $\lambda|_B$ for the
specified character of the window subgroup read from
the full label.  Set
\[
             b_\rho=\sum_{\lambda:\lambda|_B=\rho}
                                      \nu^+(\{\lambda\}).
\]
This is $I_A^+$-measurable.  When the Fourier cut on
the compact output is expanded in the full labels,
its squared modulus has conditional expectation
$b_\rho$ already over $I_A^-$.  In fact on each fiber
distinct contributing labels have distinct restrictions
to the remaining rows, so every cross term has zero
conditional mean there.  Use finite truncations and
$L^2$ convergence for this assertion.  Thus
\[
  K_i^- \bigl(|P_\rho^c f^c|^2\bigr)
                 =M_C^iP_{D_C} b_\rho=K_i^+ b_\rho
\]
where the left side uses the larger action on the
compact probe.  This computation works even when $B$
mixes old and newly adjoined rows.

The measure $g_i^+$ is obtained by applying $K_i^+$
to $\nu^+$.  The integral of the diffuse part of a
positive measure under a probability kernel is diffuse.
Indeed for almost every starting point the kernel is
concentrated on states for which this part gives zero
to every singleton.  Integrating over those states proves
the assertion for every singleton at once.  It follows
that
\[
      \sum_{\lambda:\lambda|_B=\rho} g_i^+(\{\lambda\})
                              \le K_i^+ b_\rho .
\]
The left side dominates the absolute value of the
corresponding Haar sum after the harmonic cut.  This
gives the required inequality.  The left side and the
expression via $K_i^-$ on the right restrict at initial
offset zero, using the unique readings and the already
proved interpretation of the compact action.  Restriction
therefore gives \eqref{eq:mixed-major} on the original
system.  Additional physical settings and the commuting
common translations preserve the assertion by (ii) and
nonsingularity.  If an earlier harmonic translate acts
on the input, use the pullback of the kernel at that
translate, which has the same integrated marginal by
measure preservation.
\end{proof}

In (i) the observations transferred include physical
trajectories, measures, their Haar evaluations, and the
readings at eligible rows.  No relabeling assertion is
needed for choices of extensions at ineligible rows.
To check a primary identity for a translated generator
on an unrestricted chart, first prove it at the indicated
active prescription without any extra common $A$
translation.  Then apply the common translation on the
enlarged system.  It preserves measure and commutes with
the actions in the test.  This proves the primary identities
of all the generators in the stable closure, also when
the same common assignments have to serve several earlier
marks.  The same argument works for preservation of the
previous equalities on arbitrary lower backgrounds.  In
more detail, in an approximation of a marked physical
trajectory one can avoid all new chart sites in the
observations, except when actually performing the
prescribed test.  Every retained version of $f$ has
the old equalities by \eqref{eq:link-mean}.  The measures
then agree as measures on the same labels, so each
contribution has the old equalities since the Haar
evaluation is unchanged.  For the compact output one
can use \eqref{eq:germ-factor} and commutation with
the physical settings.  A common further translation
preserves these equalities as well.

% --- harmonic2 ---
\chapter[Harmonic cutoffs]{The harmonic lift and its spectral cutoffs}
\label{harmonic:lift}

\section{A countable family of marks}

With $\mathscr I,A,S,F,Q,C$ as in
\cref{harmonic:atoms}, use the Haar extension of
\cref{lem:mixed-harmonic} and write
\begin{equation}\label{harmonic:h}
     z_i(l)=g_i(\{l\}),\qquad
     h_i=\sum_l\eta(l)z_i(l),\qquad i\ge1 .
\end{equation}
The conditional law of $\eta$ is Haar on the dual of
the countable group of labels containing the atoms in
all the prescribed translates, with the additional
generators in \cref{core:germs}. We need only positive
powers in \eqref{harmonic:h}. For $a\in A^{(\mathscr I)}$
the new shift multiplies the summand by $e(l(a))$.
Shifts in $S^{(\mathscr I)}$ translate the masses on
the original system, keeping the character unchanged.
Use $U^*$ for the resulting genuine $F$ action on the
ordinary trajectory. Thus for fixed $i$
\[
        \|h_i\|_2^2=\E\sum_l z_i(l)^2>0,\qquad
        |h_i|\le g_i(\mathrm{total})
\]
by \cref{harmonic:positive}. Each $h_i$ has all moments.

For the genuine $F$ action use the factor of the
original $I_A$ data with the Haar extension. In
particular the physical offsets $t_R$ on $J$ are
recorded there modulo $A$. For any fixed finite union
of blocks, conditioning all its physical offsets to
zero on the original system gives the same law of
these data as conditioning all the offsets there to
belong to $A$. Indeed the original $A$ shifts on those
blocks permute the assignments in the latter event
transitively and preserve the data, keeping the Haar
character unchanged. The latter event belongs to the
factor and its indicator belongs to every generated
comparison field since the raw changes preserve it.
This is the zero-offset convention when working
intrinsically on that factor. It works also on
retained relative powers with common physical
offsets, by diagonal translation and
\cref{lem:stable-powers}.

Use the space of nonzero sequences $z=(z_i)_{i\ge1}$
of nonnegative real numbers, with the measure
\[
                  \mathfrak m=\E\sum_{l:\,z(l)\ne0}
                                            \delta_{z(l)} .
\]
This is $\sigma$-finite by the first moments of the
masses. A finite or countable list of translates uses
their union of atoms, putting zeros in any one coordinate
with no atom there. A function of $z$ at a single word
is extended by zero on its all-zero mark.

Let $K$ be the compact countable set containing the spectrum
of $M_C$ obtained by multiplying the finitely many spectral
sets of \cref{lem:bias-cutoff}. For a real polynomial
$P(t)=\sum_{i\ge1}c_i t^i$ put
\[
              z_P=\sum_i c_i z_i,\qquad
              H_P=\sum_i c_i h_i .
\]
By the diagonal identity for signed measures,
\begin{align}
 \|H_P\|_2^2
       &=\int |z_P|^2\,d\mathfrak m
         =\lim_{W\uparrow\mathscr I}\sum_{\lambda\in Q^W}
                        \|P(M_C)g([\lambda])\|_2^2 \notag\\
       &\le \|P\|_{\infty,K}^2\,
                                      \E g(\mathrm{total})^2 .
                                           \label{harmonic:haar-norm}
\end{align}
Indeed the limit is the mass of the diagonal of the
signed product measure, dominated for a fixed polynomial
by the square of a finite linear combination of total
masses with nonnegative coefficients. The inequality
uses the spectral theorem on each cylinder and positivity
of $g$. This defines $z_P$ in $L^2(\mathfrak m)$ and
$H_P$ in $L^2$ for every uniform limit on $K$ of these
polynomials. We use the real functions
\begin{equation}\label{harmonic:threshold}
             P(t)=t^i\1_{\{t\ge\delta\}},\quad
             i\ge1,\quad 0<\delta<1,\quad\delta\notin K .
\end{equation}
Indeed $P(t)/t$ with value zero at zero is continuous
on $K$. Use uniform polynomial approximation and multiply
by $t$. There is no claim of absolute summability of
$z_P(l)$. We have the orthogonal series
\[
                       H_P=\sum_l\eta(l)z_P(z(l))
                                         \quad\text{in }L^2 ,
\]
where the argument of the mark function will often
be suppressed. Take simultaneous measurable versions
for the countably many cutoffs in use. The same
functions of the marks work after each fixed shift
or setting, by equivariance and the bounded norm
of any fixed forcing on $L^2$. As $\delta\downarrow0$
through gaps, $H_P\to h_i$ in $L^2$ and $z_P\to z_i$
in $L^2(\mathfrak m)$.

\begin{lemma}\label{harmonic:moments}
For each cutoff \eqref{harmonic:threshold} and every
$2\le q<\infty$,
\[
               \int |z_P|^q\,d\mathfrak m<\infty,
                         \qquad H_P\in L^q .
\]
\end{lemma}

\begin{proof}
The polynomial approximation on the contour in
\cref{lem:bias-cutoff} applies to $M_C$ itself. It only
uses compact countable spectral support, $L^2$
self-adjointness and contraction in each $L^p$. Thus
$P(M_C)$ preserves the space of all-moment vectors.
It is continuous on this Fr\'echet space by the closed
graph theorem, since its graph is closed by $L^2$
continuity. In particular for each $q$ there are a
finite $q'$ and $L$ such that
\[
                         \|P(M_C)v\|_q\le L\|v\|_{q'}
\]
there.

On a finite window write $b_\lambda=P(M_C)g([\lambda])$.
For uniform $a\in A^W$ put
\[
                         Z_W(a)=\sum_{\lambda\in Q^W}
                                          e(\lambda(a))b_\lambda .
\]
By Parseval and positivity before applying the cutoff,
\begin{equation}\label{harmonic:moment-bound}
        \E\sum_\lambda |b_\lambda|^q
       \le \E \E_a |Z_W(a)|^q
       \le L^q\|g(\mathrm{total})\|_{q'}^q .
\end{equation}
To pass to the first conclusion enumerate all atoms
with nonzero mark, ignoring repetitions. At any listed
random label $l$ the coordinate $b_{l|_W}$, selected
after computing the whole vector, tends in probability
to $z_P(z(l))$. For polynomials this is decreasing
cylinder convergence for the finite signed measure.
For an approximating polynomial the mean square error
is bounded by the sum over all cylinders, bounded as
in \eqref{harmonic:haar-norm}. The same bound holds
at the limiting selected label. This proves the
convergence in probability. Take an almost surely
convergent subsequence simultaneously on the countable
list. Every fixed finite initial list has distinct
prefixes eventually, so Fatou in
\eqref{harmonic:moment-bound} and monotone convergence
give the first conclusion.

The laws of $Z_W(a)$ converge to that of $H_P$. For
polynomials one can first keep a finite list of atoms.
The Haar evaluations on this list have the limit law
of the evaluations at uniform $a$, since every group
relation is eventually decided on the prefix. More
explicitly, for each fixed realized list the integrals
of the character monomials are the indicators of the
corresponding relations, and the evaluations take values
in a fixed finite group. Integrate the conditional
convergence. The discarded part has limiting squared
$L^2$ norm equal to its diagonal sum by finite Parseval
and the signed measure identity, which discards the
diffuse part and can be made arbitrarily small by
increasing the list. Uniform polynomial approximation
gives the same conclusion for $P$ by the uniform
diagonal bound and Parseval. Lower semicontinuity in
\eqref{harmonic:moment-bound} proves the result for
$H_P$.
\end{proof}

\section{The frequency on the new trajectory}

\begin{lemma}\label{harmonic:generate}
The joint $U^*$-spectral measure of each $h_i$ and
each $H_P$ is carried by arrays $x$ in
$(Q\oplus C)^{\mathscr I}$ whose values generate
$Q\oplus C$ on every prescribed infinite ordinary
subpool. This holds simultaneously on a countable
family of such subpools. For every fixed multiplicity
and every desired $L^2$ accuracy one can retain finitely
many cuts on a fixed finite reserve of rows so that
each retained cut provides a repeated generating list
of the indicated multiplicity and their sum approximates
the given vector to that accuracy.
\end{lemma}

\begin{proof}
It suffices on each subpool to show that the invariant
projection along any nonzero $(a,u)\in A\oplus S$
annihilates $h_i$. The claim then passes to $H_P$ by
closed linearity. For $u=0$ the invariant projection
retains only those terms whose labels vanish at $a$
on the subpool. Their expected mass is zero, by
\cref{harmonic:diffuse} using any additional nonzero
pin direction and the fixed zero sequence. If $u\ne0$,
average the autocorrelation of $h_i$ under the cyclic
shifts on increasing windows of the subpool. Haar
integration pairs equal labels at the two endpoints.
Dropping the unit factors and keeping coincidence
only on a fixed subwindow $W$ bounds its modulus by
\[
             \sum_{\lambda\in Q^W}
               \|P_{I_{\langle u\rangle,V}}g_i([\lambda])\|_2^2
\]
on an averaging window $V$. For these $A$-invariant
data the uniform shift on the cyclic subgroup of
$(a,u)$ projects to the uniform shift on
$\langle u\rangle$. Let $V$ exhaust the subpool.
For a cylinder supported there the invariant projection
has the same value as on the entire ordinary family,
by moving every finite trial window fixing its sites
and using the infimum of the squared norms of the
nested projections. Now exhaust $W$ and use
\cref{harmonic:diffuse}.

Use the spectral theorem for the commuting shifts.
A proper subgroup of the dual is annihilated by a
nonzero element, proving generation. Partition the
reserve pool into infinitely many copies of each block
size and designate one row per block. In the spectral
law every value occurring on any row occurs on infinitely
many designated rows in the reserve, almost surely.
Indeed compare the given row with those in the other
copies of its block size. In an exchangeable sequence
a prescribed entry almost surely does not have a value
occurring just finitely often, by symmetry and counting.
Use countability of the rows. Consequently a finite
window exhausting the designated rows eventually has
every occurring value with the required multiplicity.
Take the corresponding orthogonal sum of finite cuts.
All subsequent tests avoid the blocks of the reserve.
\end{proof}

\section{Two diagonal limits}

We specify how the two types of finite support are
obtained on the same vector. Write
\[
                      b_{P,W}(\lambda)=P(M_C)g([\lambda]) .
\]
There is a Gram identity for $H_P$ under any fixed finite
list of operations. On a prefix $W$, use the vector
of all $b_{P,W}(\lambda)$, with the sum of the Hilbert
inner products over $\lambda$. On each coordinate use
ordinary fixed raw operations, use physical time shifts
for $S$, and for an artificial $A$-shift $a$ multiply by
$e(\lambda(a))$, taking $W$ to contain its support.
Use also any fixed finite linear combinations of these
operations. Then the Gram converges to that of the
corresponding operations on $H_P$.

For polynomials, expand at the finitely many endpoints.
Summing on $\lambda$ keeps equality of prefixes. Since
all transformations act on a common list of labels and
the Haar character is unchanged except for the indicated
multipliers, the limit is the Haar pairing. The endpoint
masses dominate each signed expression by integrable
products. For \eqref{harmonic:threshold} approximate by
polynomials. The squared error summed on the prefixes
is bounded by the squared uniform error times
$\E g(\mathrm{total})^2$, up to the fixed operator
norms of this list of transformations. This proves the
identity by Cauchy--Schwarz. Moreover for tests without
the artificial shifts one may exhaust only the rows on
sites outside any fixed finite set. The same limit
holds since distinct atoms at these fixed endpoints
have distinct restrictions there by
\cref{lem:germ-reading}. Here for the uniform error
bound the sum runs over the restricted prefix and
uses the very same positive mass bound.

Use first the unrestricted prefixes to test a finite
patch of actual primary bits and pin bits simultaneously.
For this step take the patch to be a whole shift block
$L$. Apply a full $U^*$-frequency projection on the patch.
Write this frequency as $x=(\lambda,v)$ with $\lambda$
in $Q$ and $v$ in $C$ on its $r$-rows. Artificial
Fourier projection keeps the appropriate prefix entries.
Time projection cuts the difference of the two original
frequencies to $v$. Since the physical projections,
$P(M_C)$ and all the settings commute, the forced vector
has the span
\begin{equation}\label{harmonic:candidates}
 \begin{gathered}
 e\left(
    \sum_D t_D(\beta^1_D-\beta^2_D)
       +\sum_B\left\{\xi_B\cdot n_B+
                          \sigma(n_B)(k^1_B-k^2_B)\right\}
   \right),\\
  X^1\bmod C=X^2\bmod C=\lambda,\qquad X^1-X^2=v .
 \end{gathered}
\end{equation}
Here $D$ and $B$ run over the $d$-sets and $s$-sets of
the patch. The two dictionary presentations and their
entire first derivatives $X^j$ are those of the two
probes in \eqref{eq:compact:joint-dictionary}, with
$k^j$ denoting the projected $G$-valued slot arrays.
The entries of $\xi$ have bounded proper formulas.
Indeed on each larger prefix the original cuts retain
the two prescribed restrictions and the genuine
frequency difference on the patch. Thus any annihilator
of the indicated span gives zero in the prefix Gram,
hence also for $H_P$. These bounds are independent of
the size of the patch or the prefix.

On a finite patch of $O$ we use just the artificial
$A$-frequency $\lambda$ at its rows, via the readings
in \cref{lem:mixed-harmonic}. The support there is
the sum over $v$ in \eqref{harmonic:candidates}. Indeed
first sum the genuine cuts on a whole shift block $L$
of the corresponding size over $v$. The resulting
vector is the artificial frequency cut on that block.
Condition all its offsets to zero, a fixed event of
positive probability. The law of its evaluations
transfers to the patch of $O$ by \cref{lem:mixed-harmonic}
and the block identification. For the polynomial
approximation of $H_P$ the identification uses the
unique label readings at the test and the common Haar
character. For the limit use \eqref{harmonic:haar-norm}
and boundedness in $L^2$ of the fixed operations
including the conditioning. For patches with fewer
than $r$ sites take a larger patch first and keep the
extra inputs fixed. No time action on $O$ is used.

Use next the prefixes on the shifted rows with the
entire finite pin test on $O$. Each
$b_{P,W}(\lambda)$ is marked on the prefix and on the
fixed exterior marks. It lies on the $\delta$ positive
band of all free pin comparisons of $D_C$. The unit
vector formula at zero in \eqref{comparison:star-form},
or equivalently the local range form of that formula,
holds with bounded proper coefficients uniformly in
$W$ by \cref{lem:bias-cutoff}. The bounds in its proof
use only finitely many sums and roots on the fixed
pin list, with each individual comparison bounded below
by $\delta$. Thus the forced pin vector of $H_P$ lies
in the span
\begin{equation}\label{harmonic:target}
      \sum_{\zeta}\bigotimes_B
       \left(e(\zeta_B\cdot n_B)
                       L^2(\sigma(n_B)\bmod C)\right)
\end{equation}
on each patch, summing over these bounded proper arrays.
The notation $L^2$ in this expression means all
functions of the indicated finite variable. As before
test the annihilators by the Gram identity. The test
patch is fixed before the prefix limit. We have not
asserted that an increasing sequence of prefix limits
commutes with the increasing comparison rectangles.

% --- harmonic3 ---
\chapter[The new primary support]{A simultaneous primary and pin representation}
\label{harmonic:joint}

The two spans \eqref{harmonic:candidates} and
\eqref{harmonic:target} have been obtained in different
ways. We combine them before using any further products.
We use two kinds of support. On the unshifted sites $O$
we need a reduced primary dictionary, also keeping the
artificial $A$ frequencies. On shift rows we need the
actual link identities, with their pin charges, evaluated
on fresh cells of $O$. These statements are proved
separately.

\section{A joint Gram representation}

Fix $H_P$ as in \eqref{harmonic:threshold}. If it vanishes
the claimed linear supports are automatic, so for the
Gram calculation normalize its norm to one. We will use
a common exchangeable probability law of
\[
                 \beta,\qquad \lambda,\qquad
                                     (\rho_B)_{|B|=s},
\]
where $\beta$ is a primary array, $\lambda$ is the actual
spectral label for the artificial $A$ shifts on $O$, and $\rho_B$ is a positive
trace-one matrix on all assignments of the pins at $B$.
The joint forced Gram on any finite patch, with any
finite $\lambda$-cylinder cut, has the trace-normalized
representation
\begin{equation}\label{harmonic:latent}
     \E\,\1_{\{\lambda\ \mathrm{in\ cut}\}}
       \left(\bigotimes_D p(\beta_D)\right)
                   \otimes\left(\bigotimes_B\rho_B\right).
\end{equation}
Here $p(u)$ is the rank-one projection on the line of
$(1,e(u))$ and the tensors use the indicated cells.
In particular the $\beta$ marginal has the bounded
primary dictionary in \eqref{harmonic:candidates} after
forgetting the other data.

Here is a verification with no constraint on the relative
sizes of $r$ and $s$. Measure the primary entries and
the pin columns separately by strictly positive spanning
measurements as in \cref{comparison:local-matrices}.
Retain the $\lambda$ labels by their exact frequency projections.
All finite laws are positive and consistent by the
commuting finite shifts and the partial trace rule. The
primary record alone recovers $\beta$ by
\cref{lem:gram-domination}, with any finite number of
its outcomes omitted. Indeed the primary candidate
logarithm on $n$ sites is $O(n^s)=o(n^d)$. For any
finite outcome event on pin columns and $\lambda$, the
primary Gram with this event is positive and dominated
by the original Gram. This follows by summing positive
matrices over the remaining alternatives, using the
partial trace on pin columns. Thus the same proof
by domination in \cref{lem:gram-domination} gives the
primary phase mixture for this event with its joint
submeasure on the recovered $\beta$. In particular
this argument applies to a positive measurement effect
as well as to a projection.

Denote the pin outcomes by $Z_B$. Given $\beta,\lambda$
and the other pin outcomes, the conditional law of
$Z_B$ has the form $\operatorname{tr}(\rho_B M_z)$
on each outcome $z$ of its measurement. Indeed first
condition on the full primary record, $\lambda$ and the
other pin outcomes using finite conditioning and
martingale convergence of the positive trace-one
matrices. Then condition down to the smaller field.
The resulting matrices are equivariant, and $\rho_B$
is still measurable with any finite list of other pin
outcomes omitted. In an approximation by finitely many
coordinates of $\beta,\lambda,Z$, move all the sites outside
$B$ to fresh positions fixing $B$. This avoids all
the omitted pin addresses, since each other one uses
a site outside $B$, and the approximation error is
unchanged by exchangeability. No omission of $\beta$
or $\lambda$ coordinates is required. Now replace indicators
of any finite list of pin outcomes successively by
the conditional traces, keeping arbitrary bounded tests
of $\beta,\lambda$. The earlier replacements are measurable
off the current outcome. The primary mixture just proved
and spanning of the pin measurements give
\eqref{harmonic:latent}. We do not need diagonal entries
of $\rho_B$ to be prescribed after conditioning.

Put $W_B=\operatorname{ran}\rho_B$. By
\eqref{harmonic:target} and \cref{comparison:separation},
almost surely for some simultaneous bounded proper array
$\zeta$,
\begin{equation}\label{harmonic:target-local}
            W_B\subset e(\zeta_B\cdot n)
                               L^2(\sigma(n)\bmod C)
                                    \qquad\text{for every }B .
\end{equation}
The proof of separation uses only the exchangeable
positive product representation, which holds here.
By positivity in \eqref{harmonic:latent}, the tensor of
the primary lines and all the $W_B$ on each finite
patch lies almost surely in \eqref{harmonic:candidates}
with the exact $\lambda$ on that patch and $v$ free
in $C$. Indeed cut to this $\lambda$ and test the orthogonal complement of the span.
We can impose all these conditions simultaneously.

\section{Determining the primary support}

We prove the existence of simultaneous presentations
\begin{equation}\label{harmonic:exact}
\begin{gathered}
       \beta=\beta^1-\beta^2,\qquad
       X^1\bmod C=X^2\bmod C=\lambda,\qquad
                        v=X^1-X^2,\\
       c(k^1_B-k^2_B)\text{ has bounded proper type as an
                            array in }B,\quad c\in C .
\end{gathered}
\end{equation}
The $C$-valued array $v$ here is part of a presentation.
We will apply the symmetry and substitution conventions
of \cref{lem:width}.

Work on $n$ sites with fixed realized data satisfying the
preceding assertions, including one choice of $\zeta$.
To avoid ambiguity write $p$ for a bit assignment on $N$
in the rest of this section. For every $B$ choose a
nonzero $w_B\in W_B$.
At each primary cell take a random linear functional
annihilating a uniformly chosen wrong candidate line,
if one is present, while keeping a nonzero value on the
actual line. All functionals at distinct cells of either
kind will be independent. By the candidate count and the
union bound in \cref{comparison:separation}, with
probability tending to one every surviving term agrees
with $\beta$ at all but $o(n^d)$ primary cells. Throughout,
vanishing relative tolerances in the union bounds can be
chosen deterministically and sufficiently slowly.

At a pin column use the spaces
\[
                     V_\xi=e(\xi\cdot p)L^2(\sigma(p)).
\]
By \cref{compact:pin-classes} any candidate space is
equal to $V_{\zeta_B}$ or has zero intersection with it.
Call the former case compatible. The basis of $V_{\zeta_B}$
given by
\[
                       e(\zeta_B\cdot p+\sigma(p)(y)),
                                                    \qquad y\in G ,
\]
is a basis of lines in the sense that each displayed
function spans one of the lines and the functions form
a linear basis. Every compatible candidate phase line
is one of these, since the difference of nuisance phases
is a pulled back character. By
\eqref{harmonic:target-local} the vector $w_B$ belongs
to the span of the basis elements with $y\in A$.
Choose on $V_{\zeta_B}$ a functional extracting a
nonzero coefficient of $w_B$ in that basis. It
annihilates all the elements with $y\notin A$. Extend
it to annihilate one uniformly random incompatible
candidate space if there are any, using the zero
intersection. Each incompatible space is killed with
probability bounded below by a fixed positive constant.

There are $\exp(O(n^{s-1}))$ entire nuisance lists
$\xi$. With probability tending to one every surviving
list is compatible except at $o(n^s)$ columns.
For a compatible column of a surviving term write
$\xi_B-\zeta_B=\sigma^*a_B$, $a_B\in G$. Survival
implies $k^1_B-k^2_B+a_B\in A$. Thus for every $c\in C$
we have
\begin{equation}\label{harmonic:c-low}
        c(k^1_B-k^2_B)=-c(a_B)
                      =-(\xi_B-\zeta_B)\cdot d_c ,
\end{equation}
where $d_c$ is a fixed Boolean list representing $c$
on $N$. In particular for each $c$ the right hand side
is a bounded proper array on all columns. So far the
equality is required outside the $o(n^s)$ exceptions.

At least one term survives all tests, since their
tensor is nonzero on the tensor of the actual primary
vectors and $w_B$, which belongs to the candidate sum.
Choose such a term. On a uniform fixed-size subpatch
both sorts of errors are absent with probability
tending to one. The original data have unchanged law
on this subpatch. We obtain exact presentations there
almost surely, with the last assertion of
\eqref{harmonic:exact} supplied by
\eqref{harmonic:c-low}. Compactness
of the finite label products and the witness convention
in \cref{lem:width} give the simultaneous
\eqref{harmonic:exact} on the full law. In particular
we may use the law conventions required for subgroup
substitution in that lemma.

\section{The quotient and the shift rows}

\begin{proposition}\label{harmonic:support}
Each $H_P$ has the following properties for $F=A\oplus S$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On the active sites $O$ with an artificial frequency
cut $\lambda$, the primary span has the presentation
\eqref{eq:compact:width-form} with a group mapping onto
$F$ by $\pi$. Its entire first derivative is
$\pi^*x$ for $x_R=(\lambda_R,v_R)$, $v_R\in C$.
This assertion also holds with any further cuts on
shift rows. All bounds are fixed for the chosen cutoff.
\item On every finite list of shift rows with the
actual $U^*$ frequencies $x$, the support on the links
to fresh $s$-sets of $O$ is \eqref{comparison:primary}
with group $F$, charges $x$ on these rows and
\[
                           (\sigma_j\bmod C,0)\in Q\oplus C
\]
on the old pins. The proper bounds per coordinate are
independent of the list. In a successful reserve cut
one may therefore treat the reserve as additional pins
of the specified charges. These assertions include
the fixed positive bounds on compensated comparisons
for each fixed list. The induced free and compensated
field memberships pass to $h_i$ and its reserve cuts
by $L^2$ limits.
\end{enumerate}
\end{proposition}

\begin{proof}
First take the difference presentation on $G^2$ in
\eqref{harmonic:exact}. Apply \cref{lem:width}(iii)
to the characters $(c,-c)$, $c\in C$. This replaces
the largest label group by
\[
         L=\{(k_1,k_2):k_1-k_2\in A\},\qquad
         \pi:L\longrightarrow F,\quad
         \pi(k_1,k_2)=(k_1-k_2,k_2+A).
\]
The map is onto. For $(u_1,u_2)\in L$ the entire
first derivative evaluates as
\[
       X^1_R(u_1)-X^2_R(u_2)
            =\lambda_R(u_1-u_2)+v_R(u_2+A).
\]
Thus it is $\pi^*x_R$. If the original
presentations themselves use larger groups mapping to
$G$, take the inverse image of $L$ in their product
and compose the quotient map with $\pi$. The calculation
of derivatives is unchanged.

Return from \eqref{harmonic:latent} to the deterministic
primary spans by testing their orthogonal complements.
This proves (i). Further genuine frequency projections
on shift rows preserve these identities, by commutation
with the finite settings and the artificial $A$ shifts
on $O$.

For (ii) fix a list $V$ of shift rows, and fix the
cut $x=(\lambda,v)$ there. At a fresh $s$-set use column
bits $t$ on $V$ and $n$ on $N$. We verify the link
span on the diagonal approximations in
\cref{harmonic:lift}. At a prefix $W\supset V$ retain
one coordinate $b_{P,W}(l)$ with $l|_V=\lambda$ and
take its time frequency cut $v$ on $V$. In its joint
comparison spectrum each local Gram vector has the
form
\begin{equation}\label{harmonic:shift-column}
          e(\xi\cdot t+\zeta\cdot n)\,
               H(Xt+\sigma(n),vt),
                 \qquad X\bmod C=\lambda .
\end{equation}
Here $X$ on $V$ is fixed throughout the array. Indeed
expand on the two full original cuts on $V$ including
the time difference, as in \cref{harmonic:two-descriptions}.
There are only finitely many choices of $X$ for this list.
Use \cref{lem:local-range} with these additional finite
choices in the separation argument. The original probes
and their cuts outside $V$ have the same fixed bounds
on all the individual nuisance terms. Both the invariant
projection and $P(M_C)$ commute with all the settings
being used. The bounds per coordinate in
\eqref{harmonic:shift-column} are consequently independent
of $V,W$. Here $H$ is vector valued and has unit norm
at every attainable pair of arguments.

At the same spectral point all free pin displacements
of charge in $C$ are on the $\delta$ band. For $c\in C$
use a displacement of charge $c$ leaving spare pins.
By \cref{lem:bias-cutoff} it gives a ratio of bounded
proper type, independent of the other pin bits and $t$.
The spare pins realize every initial residue. Thus
after removing the corresponding contribution of $\zeta$,
\[
         H(z+c,w)=e(\theta_c)H(z,w)
                   \qquad(z\in E,\ w\in v\{0,1\}^V),
\]
where $\theta_c$ has bounded proper type with a bound
independent of $V,W$. Composition and the unit norms
show that $c\mapsto\theta_c$ is a character of $C$ at
each cell. Extend it to a character of $E$ represented
by $a\in G$ at that cell, with the array $a$ of
bounded proper type in the coordinates of $G$.
Here are details on the array choice. The characters
as elements of $\widehat C$ form a symmetric array,
with each cyclic coordinate proper in a common
denominator. Joint witnesses in
\eqref{harmonic:shift-column} can be chosen with
exchangeable law by the witness convention of
\cref{lem:width}. By \cref{frame:uniform-symmetric}
the coordinates have bounded symmetric proper formulas
in their actual denominators. Lift their integer
expressions and use fixed lifts of cyclic generators of
$\widehat C$ under $G\to\widehat C$, exactly as in
\cref{lem:width}(iii). For one slot the proper arrays
are zero and one takes $a=0$.

Remove $e(z(a))$ from $H(z,w)$ and add its contribution
to the two nuisance lists. Each new entry still has a
fixed proper bound. The remaining function of the first
argument now factors through $E/C$. Hence the local
range in \eqref{harmonic:shift-column} has the form
\[
       e(\xi'\cdot t+\zeta'\cdot n)\,
                      H'(\lambda t+\sigma(n)\bmod C,vt).
\]
Expanding each $H'$ in characters on $Q\oplus C$ and
using positivity of the Gram gives the required
deterministic link span on this prefix coordinate.
Use any fixed linear annihilator on the fresh columns,
sum its squared norm over all retained prefix coordinates
and use the Gram limit in \cref{harmonic:lift}.
The bounds are uniform in the prefix, so the annihilator
also vanishes on the actual cut of $H_P$.
\Cref{lem:local-range,lem:star} now give the claims
on comparisons. For $h_i$ use \eqref{harmonic:haar-norm}
and closedness of the individual fields. These field
memberships require no uniform cutoff bound as
$\delta$ decreases.
\end{proof}

\section{The individual marks}

For later use, let $\mathcal D_P(l)$ denote the span
on primary bits alone of these new bounded
presentations with
\begin{equation}\label{harmonic:tag}
        x_R=(l_R,v_R)\quad\text{for all rows of the test},
                  \qquad v_R\in C .
\end{equation}
One can take the whole bounded dictionary with these
requirements. It is hereditary under transversal sums,
with $l$ summed on the corresponding row transversals,
by \eqref{eq:compact:whole-derivative}. For the zero
tag this span on stationary charts has width at most
$|S|<|F|$. Indeed the derivative annihilates the preimage
of $A\oplus0$ under $\pi$, so
\cref{compact:stationary-width} applies.

\begin{corollary}\label{harmonic:individual}
Fix any old chart. At each label occurring among the
positive marks of any of its words, put zero in a
word where it is absent. The resulting vector of
individual signed marks $z_P$ lies in
$\mathcal D_P(l)$ on every complete eligible test,
where $l$ is the reading of the label there. This
includes parameter restrictions using the summed
tags. All statements concern a common countable
family of charts and cutoffs.
\end{corollary}

\begin{proof}
First work on active sites. Project $H_P$ to the
artificial $A$-frequency $l$ on the tested rows.
By \cref{harmonic:support} its forced primary values
have the indicated span. In a fixed test take any
annihilator of that span and integrate the squared
modulus of its evaluation over the Haar character.
The orthogonal series in \cref{harmonic:lift} gives
the sum of the individual squared discrepancies at
all labels having this restriction. Hence each
vanishes, including the terms absent at some of the
settings.

For a complete eligible patch in the mixed model use
\cref{lem:mixed-harmonic}. The old atoms have the
unique readings there, and common physical settings
and shifts use a single label group at the endpoints.
A common artificial translation multiplies the entire
contribution of a fixed label by one unit scalar.
The same proof therefore applies. For labels absent
throughout the patch the vector is zero. The reading
of a row for such a label can be completed arbitrarily
when no chart word requires that reading, using the
homomorphisms of \cref{core:germs} if desired.
The aggregation rule after \eqref{harmonic:tag} gives
the conclusion for restrictions. The individual
errors are nonnegative and the list of tests is
countable, so the assertion is simultaneous.
\end{proof}

\part{Affine structure}
% --- affine1 ---
\chapter[Conditioning on row labels]{Conditional laws from finite lists of row labels}
\label{affine:adaptive-chapter}

This chapter gives a criterion for conditioning an extreme law on the
results of many ordinary-row tests.  The labels indexing a test can
themselves depend on the sample.  A bound on the length of one list
will suffice.  Different lists can have arbitrarily large bounds.
The conclusion gives the conditional marginal of the response at
each fixed old setting, with the same conditioning at every setting.

There are three kinds of sites.  The rows with shifts live in disjoint
finite blocks.  The fresh comparison operations take place in a
separate infinite pool, where they can test bits involving the
shifted rows as well.  To test extremality we use charts on a third
set of sites on which the lower letters can vary freely.  A whole
eligible patch in one of those charts can be treated as a single
extra block at zero offset.  Patches of different sizes need not
give compatible readings of a label at a shared row.

\section{The active sites and the response}

Fix the exterior data of the comparison construction.  Put \(r=d-s\),
where \(1\le s<d\).  Use the chosen top contrast, denoted by bits
zero and one, including the top ancestor of \(\beta\).  We refer
to the prescription of the \(\beta\)-ancestors at all lower levels
as the complete lower background.  Use an infinite pool \(O\) and
additional disjoint blocks \(L_{n,j}\) of size \(n\), infinitely many
for each \(n\ge r\).  Put
\[
      \mathcal L_{\rm sites}=\bigcup_{n,j}L_{n,j},\qquad
      O^+=O\cup\mathcal L_{\rm sites},\qquad
      I=\bigcup_{n,j}\binom{L_{n,j}}r .
\]
These are the active sites \(O^+\) with complete lower background
and independent fair binary upper inputs.  Locally we denote the
shifted row index by \(I\), reserving the letter \(J\) for a field.
There are shifts only on \(I\), with independent uniform offsets
\(t_R\) there, separate from the primary inputs.  One may retain
these offsets modulo a fixed subgroup, using zero in the quotient
as the conditioning below, provided it gives the same restricted
law as zero on the original whole blocks.  A Boolean
assignment for the shifted rows is an element of \(\{0,1\}^I\)
of finite support.  The symmetries used on \(O^+\) are permutations
of \(O\), permutations of like blocks and permutations within each
block.  Marks and finite exclusions meeting a block may always be
enlarged to include the whole block.  Additional colors of blocks
with infinitely many copies of each allowed size are harmless.

Here are the hypotheses on the comparison system and its extensions.
They specify in particular which finite settings are used as actual
changes of variables.

\begin{enumerate}[label=(\roman*)]
\item On the active system use an exchangeable stable trajectory
factor \(\mathcal L\) containing the raw inputs.  It is contained
in the generated low field for the ordinary \(d\)-comparison and
the generated low fields for the free single pins on every
\(a\)-set of \(O\), \(1\leq a<r\).  All these comparisons use fresh placements
in \(O\), keeping the permanent marks fixed.  We use the comparison
calculus of Lemmas~\ref{lem:bypass}, \ref{lem:local-range} and
\ref{lem:zero-extension}, the spectral cutoff and Gram statements of
Lemmas~\ref{lem:bias-cutoff} and~\ref{lem:gram-domination}, and the
dictionary descent of Lemmas~\ref{lem:infinite-pins} and~\ref{lem:width}.

For \(a,b\) Boolean let \(B(a,b)\) denote the generated low field
for this comparison, with increasing zero background on \(I\)
off the finite record and free permanent pin entries.  The comparison
between assignments on \(I\) changes the actual upper bits on a
row in \(I\) united with an \(s\)-set of fresh sites of \(O\).  We work inside \(\mathcal L\).
The projections commute with one another and with the finite
changes on this system.  We have the path rule
\[
 B(a,b)\cap B(b,c)\subset B(a,c).
\]
For a larger common background outside a finite record use the
consistency of Lemma~\ref{lem:zero-extension} on tests marked in
the record.  Write \(B(a,a)=\mathcal L\).

\item For testing fresh settings allow an additional countable site
set \(V\).  Inside \(V\) use independent full-support raw inputs,
including all the lower letters, with the two upper bits equiprobable
conditional on this pair.  Entries touching \(O^+\) retain the complete
lower prescription and independent binary upper inputs.  Keep the
auxiliary changes, with all the allowed offsets, and the permanent
prescriptions.  When the exterior already includes a fixed old
chart, keep its finite sites \(V_0\subset V\) marked throughout.
Fresh sites of \(V\) then exclude \(V_0\).  The old chart settings
can be retained together as probes.  In adjoining active sites
the complete and binary prescriptions apply also to their contacts
with \(V_0\), without any condition internal to \(V_0\).
We use the mixed trajectory system with actual
finite changes of the available inputs.  Write \(R_u\) for the
pullback by a finite setting, including the auxiliary shifts, and
\(v[u]=R_u v\).  These operators are bounded on each \(L^q\),
\(1\le q<\infty\).  In particular an arbitrary lower assignment
inside \(V\) is an available setting.

If earlier equalities \(R_\alpha\) at prescribed proper settings
are required for lower alignment, use the trajectory of the
probes and raw inputs.  Require each probe observation to obey
these equalities off its marks and those of its specified changes,
including arbitrary common exterior and previous auxiliary settings.

We use singleton restriction with common exterior on these
trajectories.  In a trajectory with finitely many retained marks,
a finite patch of \(V\) at the complete lower background with
binary upper inputs, also at its contacts with the marks, can
equally be taken in \(O\).  In this identification we use no new
shifts on \(O\).  Alternatively one may take any fixed finite
collection of disjoint patches of sizes at least \(r\) with these
prescriptions on their union, and adjoin them as whole extra
blocks, conditioned to have all offsets zero.  In the latter
identification the finite translated probes on the added blocks
are kept as additional observations on this event, together with
all the relevant raw changes and fresh comparisons.  These
observations for all such finite lists can be retained on the
mixed trajectory.  After adjoining a further disjoint eligible
block at zero offset, observations making no translations there
are still the original observations.  The identification is used at the specified
event, without any assertion of a measure-preserving shift on
\(V\).  Both identifications keep the entire joint law of the
settings on the retained marks and on the other active sites,
first for finite lists and then by exhaustion.  In the harmonic
application we use the restricted trajectories specified in
Chapter~\ref{affine:orientation}.  All earlier auxiliary settings
in a fresh unrestricted word are common to every entry of a
binary test and commute with the raw operations in that test.

Use the same comparison calculus on this enlargement, with fresh
placements in \(O\).  This includes stable restriction to those
trajectories.  The projections on the resulting factors are the
intrinsic ones by Lemma~\ref{lem:bypass}.  We may keep finitely many
old settings together in the trajectories.

\item The compact response \(X\) has extreme attainable one-word law
\(\mu\) for its closed hereditary constraints.  Allow sampling it
by a probability-preserving kernel \(K\) on the source of the
comparison fields.  The kernel samples a whole output state once
for the entire chart.  Write \(X_w\) for the response in that state
with a fixed exterior setting \(w\), and \(X_{w,u}\) for its value
with an additional fresh setting \(u\) on \(V\).  We allow common
exterior prescriptions at finitely many contacts of that chart
with other fixed sites, using the inputs in (ii).  These arrays
obey the original constraints on all fresh charts at fixed \(w\)
and each entry has law \(\mu\).  Any required constraints on the
old chart itself hold jointly in the output state.
For a bounded test \(\psi\) the function \(k_{w,\psi}=K[\psi(X_w)]\)
is unmarked off the fixed old sites, and
\begin{equation}\label{affine:kernel}
             K[\psi(X_{w,u})]=R_u k_{w,\psi}.
\end{equation}
The identity is used on the mixed system.  Its joint marginal
on the original trajectories and \(X_w\) is the original one.
If the sampling kernel lives on a larger source, average it over
the retained trajectory, once for the entire output state.
This preserves \eqref{affine:kernel} by stability of the factor
under the changes and their adjoints.  The sampling probabilities
need not themselves be included among the generating probes.
\end{enumerate}

A vector marked on a finite set is invariant under permutations
fixing those marks and respecting the site design.  Finitely
marked functions are dense, by the trajectory construction.
Fresh means off any indicated fixed finite marks.  A finitely
marked vector has the same one-word law at every fresh setting,
also for finite tuples.  Indeed the dummy shifts preserve measure.
For the raw entries, conditioning on the prescribed values does
not change a test of that vector.  Average the input indicator over
many disjoint copies of the fresh patch.  Its pairing with the test
stays the same by symmetry, and the average converges in \(L^2\)
to the constant expectation.  The same proof works for prescribed
mixed entries involving the fixed marks if each entry uses at least
one fresh site.  Conditioning a finite collection of fresh whole
blocks to have zero offsets also preserves a finitely marked law.
Indeed, the offsets on disjoint copies are independent, and one
averages over copies made up of blocks of the specified sizes.
This last statement concerns unmarked tests off the fixed sites,
not the law of a test marked on the conditioned blocks.  This applies to laws of errors as well as values.

Under the convention for \(R_\alpha\) every finitely marked
function of the retained mixed trajectory obeys the earlier
equalities off its marks.  Indeed approximate a bounded function
in \(L^2\) by bounded cylinder functions.  Move the extra names of
the cylinder off the sites of the prescribed switch, by permutation
symmetry fixing the marks of the function.  Each raw observation
of the new cylinder is unchanged by the switch.  Its probe
observations agree by hypothesis.  Both fixed pullbacks are
bounded on \(L^2\), so equality passes to the limit.  Truncation
gives the assertion for measurable functions.  This also proves
the earlier equalities on every parameter restriction.  Change the
physical transversals of a tested cell one at a time.  Each has
the required proper settings, and all auxiliary offsets stay
common.  In particular these identities hold for the lower
witnesses used below, even when obtained by projecting an
arbitrary test of the sampled response.

\section{Histories on the active system}

We use a finite sequence of fields called a \emph{history}.  Fix a
prime \(p\).  Start at
\[
                       J=\bigcap_{a,b} B(a,b).
\]
At one step choose a space \(L\leq\F_p^I\) of bounded finite dimension,
measurable on the preceding field as an unordered space, equivariant
off finitely many marks.  Also choose a deterministic finite set of
excluded sites \(T\).  Take cumulative spaces and excluded sets,
by adding the previous spaces and taking unions of the exclusions.
Write \(I_T=I\cap\binom Tr\), \(\lambda(a)=\sum_{D\in I}a_D\lambda_D\) and
\[
 R(a,b)=\{a|_{I_T}=b|_{I_T}=0,\ \lambda(a)=\lambda(b)
                       \text{ for all }\lambda\in L\}.
\]
The next field consists of the functions \(u\) satisfying
\begin{equation}\label{affine:history}
           \1_{R(a,b)}u\ \text{is }B(a,b)\text{-measurable}
                       \qquad\text{for all }a,b.
\end{equation}
More precisely the condition defines measurability in that field.
The event \(R(a,b)\) is itself in \(B(a,b)\) since it is known on the
preceding field and refines the previous relation.  Thus we are
intersecting fields obtained by using \(B(a,b)\) on the indicated
event and the full field elsewhere.  The new field contains the
preceding field.  Let \(\mathcal A_t\) be the join of all fields
at depth \(t\), starting with \(\mathcal A_0=J\), and put
\(\mathcal A_\infty=\bigvee_{t\geq0}\mathcal A_t\).

\begin{theorem}\label{affine:adaptive}
Under hypotheses \textup{(i)--(iii)}, conditionally on
\(\mathcal A_\infty\) each sampled \(X_w\) has law \(\mu\).

Here is a criterion for membership in this field.  Consider a bounded
finite list of items in \(\mathcal L\), equivariant off finitely many
marks.  Each item consists of \(h\) scalar labels in \(\F_p^I\),
written as a matrix \(\lambda\), and additional data in a standard
Borel space.  Use the unordered counting measure with multiplicities.
Suppose for every \(a,b\) vanishing on \(I_T\), where \(T\) includes
the marks, the sublist with \(\lambda(a)=\lambda(b)\), including
the corresponding additional data, is \(B(a,b)\)-measurable.
Then the whole list belongs to \(\mathcal A_{h+1}\).
\end{theorem}

\section{Transferring the histories}

In the mixed system let \(\mathcal L_*\) be the intersection of the
ordinary generated low field at \(d\) and the low fields at the free
single pins on all \(a\)-sets in \(O\), \(1\le a<r\), using fresh
placements in \(O\).  This is stable under the indicated
permutations and available finite changes.  It contains all
the raw inputs.  For any list \(c\) of distinct \(r\)-rows, also
denote its indicator by \(c\).  Its \emph{gate} is the projection
onto the generated low comparison field for \(0,c\), with
increasing zero background on \emph{all} ordinary \(r\)-rows
in \(O^+\cup V\), including rows between different blocks.
Use the same convention for comparisons of two lists.  For a finite
family \(\mathcal C\) of lists denote the intersection of their gate
fields by \(\mathcal B_{\mathcal C}\) and the product projection by
\(P_{\mathcal C}\).  Include the empty product.  The gates commute
with all the finite changes.  These facts use fresh placements in
\(O\) avoiding any finitely many sites.  The consistency on
enlarging the zero background is still Lemma~\ref{lem:zero-extension},
using disjoint copies of the extra sites in their respective colors.

Fix finite marks \(T\subset O^+\cup V\), always including \(V_0\)
if used.  For \(S\subset V\setminus T\)
finite let \(E_T(S)\) be the raw event that all entries on \(T\cup S\)
meeting \(S\) have complete lower prescription and binary upper
inputs.  We do not test entries internal to \(T\).  Use a family
\(L=(L_S)\), one space of scalar labels on \(\binom Sr\) for
each finite \(S\subset V\setminus T\) of size at least \(r\).
Require a common finite dimension bound.  There is no compatibility
condition between \(L_S\) and \(L_{S'}\).  For a family \(\mathcal C\)
of lists on \(S\) put
\[
 A(T,L,S,\mathcal C)=
 E_T(S)\cap\{\lambda(c)=0\text{ for all }
                         \lambda\in L_S,\ c\in\mathcal C\}.
\]
For a smaller \(S\) use the trivial space.
Suppose this event belongs to \(\mathcal B_{\mathcal C}\) for each
\(S,\mathcal C\).  Let \(F(T,L)\) be the field in \(\mathcal L_*\)
defined by
\begin{equation}\label{affine:guard}
 \1_{A(T,L,S,\mathcal C)}u\in\mathcal B_{\mathcal C}
                   \quad\text{for all }S,\mathcal C ,
\end{equation}
where membership of functions in a field denotes measurability.
For \(t=0\) take the join \(\mathcal D_0\) of these fields with
\(L=0\).  At step \(t\ge1\) take the join \(\mathcal D_t\)
using all \(T,L\) as above with \(L\) a family of bounded dimension,
\(\mathcal D_{t-1}\)-measurable, and equivariant off \(T\).

At each level the fields in the join are directed.  Enlarge \(T\)
by union and add the spaces at each remaining \(S\).  The new
event is the intersection of the old events and the new raw
prescription.  This proves both its gate measurability and inclusion
of the old fields.  The \(\mathcal D_t\) increase by allowing all
previous choices again.  Each is stable under the indicated
permutations, raw changes and auxiliary shifts.  Indeed, transport \(L\)
under a change and add the entire support of the change to \(T\).
For \(S\) outside these sites the event in \eqref{affine:guard}
is then the pullback of the old one intersected with the new raw
prescription.  The gate commutes with the change and the transported
family is still known on the preceding field, by induction.  The
raw indicators belong to all these joins, so this argument also
gives stability under the adjoints of forcings.  In particular
\(P_{\mathcal D_t}\) commutes with the gates and the spectral
cutoffs of the fresh comparisons.  We will approximate functions
in \(\mathcal D_t\) by conditional expectations onto a single
\(F(T,L)\) at that level.  For finitely marked tests the approximants
are finitely marked, since their fields are equivariant off \(T\).

\begin{lemma}\label{affine:transport-history}
The copy of \(\mathcal A_t\) on the active trajectories in the
mixed system is contained in \(\mathcal D_t\).
\end{lemma}

\begin{proof}
We prove the stronger assertion for a finitely marked function
of a single history field.  Include the exclusions and covariance
marks of the history in its finite marks.  One may take any
collection of whole blocks in these marks, condition their offsets
to be zero, and transfer them to disjoint subsets of
\(V\setminus V_0\) of the respective sizes.  Keep the other marks,
using a relabeling of the remaining blocks of each size onto the
original infinite stock.  Denote the resulting mark set, including
\(V_0\), by \(T\subset O^+\cup V\), and put
\(T_V=(T\cap V)\setminus V_0\).  Write \(V_0=\varnothing\) if there
is no old chart.  Take the transferred test on \(E_{V_0}(T_V)\)
and extend by zero off this event.  This is the function that is
to lie in \(\mathcal D_t\).  The case without a transferred block
gives the conclusion on the original trajectory.

Here are the compatibilities used in the induction.  A test on the
active trajectory invariant off a fixed finite set can be approximated
by cylinders omitting any further fixed finite collection of blocks.
Move the extra blocks of an approximant away by symmetry.  Thus
on adjoining a fresh whole block as in (ii), the unmarked test
calculated off that block agrees with its version on the enlarged
trajectory.  This equality also holds with the offsets of the
new block set to zero.  One can use the same approximants, since
conditioning a fixed finite list of blocks to have zero offsets
is a bounded pullback, or use disjoint averaging before conditioning.
For a test already transferred on \(T_V\), omit the new block as
well as retaining all the earlier marked blocks in making this
identification.

For low projections the finite-background comparisons restrict by
stable restriction as in (ii), using fresh operations in \(O\)
off the finite conditioning.  The offset indicators of the added
blocks are unchanged by these operations.  On a finitely marked
test, the increasing zero background on \(I\) gives the projection
at the finite shifted rows on its mark set including the endpoints,
by Lemma~\ref{lem:zero-extension}.  Thus a membership in \(B(0,c)\)
on this record transfers into the mixed gate for \(c\) on the
eligible patch, with extension by zero.  The further common zeros
on unshifted rows, including those crossing between blocks, only
enlarge the generated comparison field.  The raw event specifying
the patch belongs to the gate.  Every test so transferred also
belongs to \(\mathcal L_*\) by the free comparisons in (i).

For \(t=0\) we have membership in \(B(0,c)\) for every \(c\).
On \(E_T(S)\cap E_{V_0}(T_V)\) adjoin \(S\) as one whole block
with all offsets zero, for \(|S|\ge r\).  Every list of \(r\)-rows
of \(S\) is then a shifted list.  Apply the preceding observations
for each \(c\in\mathcal C\).  This gives \eqref{affine:guard}
with the zero spaces.

For \(t>0\) let \(L_0\) denote the last cumulative space of the
history.  At each finite \(S\subset V\setminus T\) with \(|S|\ge r\)
adjoin \(S\) as one whole block on the same event.  Take \(L_S\)
to be the restriction of \(L_0\) to the internal rows of that
block under the transfer.  Give it value zero off the event.
This family is bounded in dimension and equivariant off \(T\).
Indeed the restriction to a block is invariant under any
permutation of the unused blocks with the retained sites fixed,
and the whole construction is equivariant under permutations
within the chosen block.  The family is \(\mathcal D_{t-1}\)-measurable.
To see this, apply the induction hypothesis to the finite-valued
restriction of \(L_0\) to that block, as a test of the preceding
history with that whole block added to its marks.  The event used
for the extension differs from the eligibility of the transferred
blocks only by further raw conditions, which are in
\(\mathcal D_{t-1}\).

For each \(c\in\mathcal C\) the simultaneous event of vanishing on
\(\mathcal C\) is known on the preceding history and implies the
relation for \(0,c\).  The exclusions are avoided since the new
block is fresh.  Applying \eqref{affine:history} to the indicator
of this event and to its product with the test gives membership
in \(B(0,c)\).  Transfer to the mixed gates as above.  Off
\(E_{V_0}(T_V)\) the transferred test is zero and the labels are
zero.  Hence \(A(T,L,S,\mathcal C)\) belongs to
\(\mathcal B_{\mathcal C}\) and the transferred test satisfies
\eqref{affine:guard}.  This proves the induction.  Finally,
finitely marked functions are dense in a single history field
by projecting finitely marked approximants onto it.  Taking the
join proves the assertion.
\end{proof}

\section{A change of sites in a projected Gram}

We next state precisely a transfer used for the probes in
\(\mathcal D_t\).  For a finite set \(S\) of fresh sites use
\(\mathcal C\) of lists of its \(r\)-sets, with the corresponding
gate product \(P_{\mathcal C}\).  On \(S\) we can form the Gram
matrix of a test evaluated at all binary settings of its internal
\(d\)-sets, keeping all other inputs common.

\begin{lemma}\label{affine:change-sites}
Let \(v\) be finitely marked on \(T\).  For \(S\subset V\) take the
Gram of \(P_{\mathcal C}v\) on \(S\) conditional on \(E_T(S)\).
It is the same as on a fresh copy of \(S\) in \(O\) using the gate
product on the copied lists.  This holds also on prescribing
specified binary values on any upper contacts between \(T\) and \(S\).
\end{lemma}

\begin{proof}
Approximate \(v\) within \(\epsilon\) in \(L^2\) by a trajectory
cylinder \(v_0\) on \(T\cup D\), with \(D\) finite.  We may take
\(D\) off both copies of \(S\), moving it by symmetry.  On the
\(V\) side we can strengthen the raw prescription to \(E_{T\cup D}(S)\)
without changing the Gram of \(P_{\mathcal C}v\).  Indeed this
projected test is marked on \(T\cup S\).  The additional prescriptions
all involve a site of \(D\), and disjoint averaging over copies of
\(D\) applies even after the internal settings on \(S\).

Under these prescriptions the error on replacing \(P_{\mathcal C}v\)
by \(P_{\mathcal C}v_0\) at each binary setting has \(L^2\)-norm
at most \(\epsilon\).  The projection commutes with the raw settings
and the conditioning indicators, so it is enough to use the
unprojected error on this event.  The latter has its original
norm by disjoint averaging over \(S\) off \(T\cup D\).  This also
bounds the error on the \(O\) side.  In particular the bound
does not deteriorate with the size of \(D\).

For the cylinder use the finite zero background on the ordinary
rows of \(T\cup D\cup S\), by consistency.  This works for the
product as well, since the same marks suffice at every step.
Use the restricted trajectory of the cylinder with \(S\) and the
active sites, retaining the raw inputs and the changes in the
fresh comparisons.  The finite prescription is internal to
\(T\cup D\cup S\).  The comparison operations and their adjoints
use fresh placements avoiding it, so the restrictions of the
comparisons and of the generated low projections are intrinsic
on this trajectory at the prescription.  By (ii) these data have
identical laws with \(S\) on either side.  The cylinder itself
requires deviations only on \(T\cup D\), and the new upper contacts
in the comparisons have binary inputs in both models.  This
identifies the two Grams for \(v_0\).  Let \(\epsilon\) tend to
zero.
\end{proof}

\section{Simultaneous comparisons on the transversals}

For an actual parameter chart the physical transversals of a
logical \(r\)-set are all the rows obtained by taking one site
in each of its blocks.  Work on a complete logical patch, meaning
that the lower inputs there are the \(\beta\)-ancestors and the
upper choices run over the tested pair.  Keep all other settings
common in the test.  All \(d\)-sets contained in the physical
union of these blocks have binary upper inputs.  Indeed the
ones using a repeated block are set to the upper ancestor of
\(\beta\).  Write \(\mathcal C\) for the family of lists of
transversals of every logical \(r\)-set of that patch.

\begin{lemma}\label{affine:all-angles}
For each \(t\), every finitely marked variable in \(\mathcal D_t\) is
measurable with respect to a countable list of finitely marked
all-moment variables \(g\) in \(\mathcal D_t\) with the following
property.  Each \(g\) has a fixed bounded dictionary of grade at
most \(s\).  Use any actual chart inside \(V\) off its finite marks,
prescribing the contacts of the chart with these marks at the
complete lower background and setting their upper bits to zero.
On every complete logical patch of the chart the vector
\[
                        \big((P_{\mathcal C}g)[u]\big)_u
\]
of upper evaluations belongs almost surely to the span for this
dictionary with the entire first derivative at grade \(s\) zero.
The same gate product is used for all entries of the vector.
\end{lemma}

\begin{proof}
It is enough to find, from any bounded nonzero finitely marked
\(v\in\mathcal D_t\), a \(g\) as stated with
\(\langle v,g\rangle=\|g\|_2^2>0\).  Indeed the field generated by
the probes is equivariant.  Subtracting from a bounded finitely
marked test its projection onto this field would give a residual of
the indicated kind orthogonal to every probe.  Use bounded transforms
and countable generation for the assertion about arbitrary variables.

Perform the construction on the active sites \(O\).  Take a nonzero
ordinary positive \(d\)-bias band of \(v\), using
Lemmas~\ref{lem:bypass} and~\ref{lem:bias-cutoff}.  This gives a
bounded dictionary and keeps all moments.  Apply the ordinary
single-pin descent through the grades \(g'>s\), using membership
in the free pin fields for \(d-g'<r\).  As in
Lemma~\ref{lem:infinite-pins}, all that is required at each of
these grades is a nonzero further projection, with finitely many
new marks, whose dictionary has the smaller grade.  The projections
preserve all moments and commute with the preceding projections
and with the stable field projection.  We retain a nonzero vector
\(v_0\in\mathcal D_t\) with the desired pairing.  Let \(T\) now
include all its marks.  On \(O\setminus T\) we have the exchangeable
Gram of \(v_0\) with bounded dictionary of grade at most \(s\).
Use Lemma~\ref{frame:uniform-symmetric} on its exchangeable phase
law to take symmetric formulas, and group them in the form
\eqref{eq:compact:width-form}.  The bounds are fixed for this
descendant.

\subsection*{The common background of the marked tests}

We give the details at the last grade.  Write \(G_0\) for the finite
group of the current dictionary and \(E_0=\widehat G_0\).  Treat any
finite menu of such groups using a common direct product.  On
\(O\setminus T\) use the joint Gram law of the phase \(\theta\)
and the bits of the commuting generated comparison projections.
Call a bit open if it is one.  Include the spectral bands at
finite backgrounds for these comparisons.  Also include the mixed
raw bits, grouped as
\[
 z_D=(x_{C\cup D}: C\subseteq T,\ |C|=d-|D|),
          \qquad D\subset O\setminus T,\quad 1\le |D|<d.
\]
Here \(x\) denotes the raw upper input.  Use the actual projection
of multiplication by the indicator of each such raw value.

To recall the use of Lemma~\ref{lem:gram-domination}, project
\(v_0\) onto any finite cylinder of the bits and raw values.  Its
Gram measure is dominated by the original one and has mass the
squared norm of the projection.  All these projections commute
with one another and with the internal upper forcings.  Thus the
measures add on splitting a cylinder, by orthogonality.  This gives
a joint law, normalizing by \(\|v_0\|_2^2\).  Include the bands at
a countable separating family of admissible thresholds.  Adjoin
witnesses of the bounded dictionary by compact selection and
permutation averaging.  We have a jointly exchangeable law, each
comparison bit indexed by its finite record off \(T\).  For a
comparison \(a,b\) on such a record, the link on fresh \(s\)-sets
\(D\) has the formula
\begin{equation}\label{affine:derivative}
  \sum_A (b_A-a_A)\theta_{A\cup D}
    = X(b-a)(k_D)+e_{a,b}(D),\qquad
       X(c)=\sum_A c_A X_A\in E_0 .
\end{equation}
Here \(X_A\) is the entire first derivative and \(k\) is the
grade-\(s\) label.  The derivative uses only the witness on the
subsets of \(A\).  The nuisance has bounded proper rank for bounded
list length and vanishes for \(s=1\), by Lemma~\ref{lem:width}.

We use the following form of the Aldous--Hoover representation
for the joint law.  Each coordinate with finite site support
\(D\) can be drawn from independent uniform random variables
on the subsets of \(D\), including the empty set, by rules
equivariant under relabeling.  To see this, split the sites into
an infinite reservoir and infinitely many further sites.  Collect
at \(B\) all the data meeting the further sites in exactly \(B\),
including all contacts with the reservoir.  By the first
conditional independence in the proof of \cref{compact:reservoir},
the data at \(B\) can be drawn given those at its proper subsets,
independently of all other data on sets not containing \(B\).
Draw first the reservoir data at the empty set and proceed in
order of increasing cardinality.  The construction gives the
correct law on every finite set.  Use common kernels for each
cardinality, transporting by relabeling.  If an ordering is
needed to implement a kernel, use the order of independent
continuous marks drawn separately at the singletons.  Conditional
on these marks the output law is unchanged, since the finitely
many ways of ordering any one set give versions of the same
conditional law.  Finally forget the contacts with the reservoir.

The \(z_D\) have independent fair coordinates, by disjoint
averaging with the weight \(|v_0|^2\).  We can take \(z_D\)
from the independent randomization on \(D\) alone, independently
of the other seeds.  Here are details of this convention.  The
conditional law of \(z_D\) over all proper latent faces is its
unconditional law.  Indeed pair any bounded centered test of
\(z_D\) against a product of bounded tests of these proper faces.
Average over independent replacements of the vertices of \(D\)
in disjoint lists.  Successive Cauchy--Schwarz in these choices
removes all the proper-face tests and bounds the \(2^{|D|}\)-th
power by the expected box product of centered tests, using
bounds one for the tests.  Distinct choices in each pair give
zero by independence of the \(z\)'s.  Collisions have vanishing
probability.  By density this proves the conditional assertion.
Thus at each face, in increasing order of size, one can first
draw \(z_D\) independently and then sample the original seed on
\(D\) conditionally using the other independent randomization
there.  This version still uses only seeds on subsets of the
index of each coordinate.

Write \(\sigma^0\) for the law obtained by setting \(z_D=0\)
on every \(s\)-set, with these independent seeds.  On a finite
record it is just the ordinary Gram law conditional on the
corresponding finite zero prescriptions.  In particular it retains
every almost sure local dictionary identity.  A cylinder \(\Pi\)
of the comparison bits and bands supported on a finite record
\(M\subset O\setminus T\) has positive \(\sigma^0\)-probability
precisely when
\begin{equation}\label{affine:descendant}
       h=\left(\prod_{D\in\binom Ms}\1_{\{z_D=0\}}\right)
                                  Q_\Pi v_0
\end{equation}
is nonzero, where \(Q_\Pi\) is the cylinder projection.  This is
again an all-moment descendant retaining the pairing.  We always
enlarge \(M\) when introducing additional marks.

We compare the spectral test on \(h\) with the array
\(X(b-a)(k_D)\) under \(\sigma^0\) conditional on \(\Pi\).
Take endpoints supported inside \(M\) and the zero background
on all the other ordinary rows of \(T\cup M_0\) where
\(M_0\subseteq M\) includes the endpoints.  On a fresh pool the
actual comparison at an \(s\)-set \(D\) sets \(z_D=0\).
Any further fixed mixed entries have the form of coordinates
of \(z_{D\cup L}\) with \(\varnothing\ne L\subseteq M_0\),
\(|L|<r\).  These are independent of the seeds internal to \(M\)
and those internal to the fresh pool.  The other background
entries are internal to \(O\setminus T\), so their common
values cancel in the phase difference.  Consequently the
leading array in the actual comparison has exactly the stated
conditional law.  Indeed \(X(b-a)\) uses only internal seeds of
\(M\), and \(k_D\) uses only seeds internal to \(D\).  In particular
the additional zeros on \(s\)-sets meeting both \(M\) and the
pool in the definition of \(\sigma^0\) are immaterial.  This argument
makes no independence assumption on the nuisance in
\eqref{affine:derivative}.

More explicitly, take the original Gram law weighted by the
cylinder and the finite zeros in \eqref{affine:descendant}.  In
the fresh pool prescribe the mixed coordinates just described
at every \(s\)-set.  The restricted laws for the links are
consistent in the pool, by the independent seed description.
The resulting full link represents the comparison Gram since
at each comparison input the actual ratio is the phase difference
in \eqref{affine:derivative}.  The law is exchangeable on the
fresh sites, and the nuisance still has its deterministic bound.
In particular we may use both of the following conclusions.
\begin{itemize}
\item A positive lower spectral band on \(h\) bounds the proper
rank of this full link, by the comparison cutoff.  Equivalently
one first gets the deterministic span on each finite comparison
cube and then applies the phase recovery of
Lemma~\ref{lem:gram-domination} on the exchangeable link.  Subtracting
the nuisance gives a uniform proper rank bound for the leading
array under the indicated conditional \(\sigma^0\).
\item If \(h\) lies below an upper spectral threshold \(\delta\),
the conditional \(\sigma^0\)-probability that this leading array
has rank at most \(R\) is at most \(\delta/b(R)\), for a positive
\(b(R)\) also depending on the fixed list length and dictionary.
Indeed in the actual comparison the full link on this event
has rank at most the sum of the two bounds.  The finite-pool
bias tests are nonnegative, with a common positive lower bound
on that class, by the signed finite test after
Lemma~\ref{lem:rectangle-bias} and Lemma~\ref{lem:bias-cutoff}.
Their integrals
on the normalized comparison Gram tend to at most \(\delta\).
The bound is independent of the size of the additional zero
background.
\end{itemize}
The conclusions hold also for \(s=1\), with rank bounded meaning
that the leading array is zero.

\subsection*{Uniformity and all lengths}

On the closed bit for a generated comparison there is no
positive spectral bias of that comparison at the finite record
containing \(T\) and the endpoints.  The second conclusion above
therefore implies
\begin{equation}\label{affine:zero-open}
           X(b-a)=0\quad\Longrightarrow\quad
                         B_*(a,b)\text{ is open}
\end{equation}
almost surely in \(\sigma^0\), where \(B_*\) denotes the mixed
comparison field with increasing zero background.  On the other
hand, for a nonzero descendant \eqref{affine:descendant} with an
open bit, the generated low projection at the finite record
\(T\cup M\) acts as the identity, by consistency.  Thus there is a
nonzero further positive spectral band there by the bypass lemma.
This distinguishes the open bit from a spectral cutoff.

There is a nonzero descendant on which all open lists \(c\) of
length at most \(b_0=|E_0|\) on the remaining sites have a common
proper rank bound for \(X(c)(k_D)\) off the list.  To see this
seek a uniform positive spectral cutoff on the open gates of
these lists, using for each the finite record of the current
marks and that list.  If no descendant admits one, choose a
violating list and restrict to the open bit below an arbitrarily
small positive threshold there, keeping positive \(\sigma^0\)-mass.
Enlarge \(M\) to include the list.  By the preceding paragraph
we can cut further to a nonzero positive band there, still below
the indicated threshold.  Use admissible thresholds throughout.
Repeat \(b_0+1\) times, choosing each list off all earlier marks.
On the final conditional law each earlier lower band gives a
fixed rank bound on its leading array off the final marks.  If
any later \(X(c)\) equals an earlier value, its leading array has
the corresponding earlier bound.  At each later step, choose
the upper threshold smaller than \(1/(2(b_0+1))\) times the
minimum of the positive \(b(R)\)'s for these bounds.  The second
conclusion above, applied on the final descendant with the
background used in that cut, bounds the probability of such
a repetition at that step by \(1/(2(b_0+1))\), using the largest
earlier rank bound among the choices of \(R\).  These events
cannot cover the final law, contradicting repetition in the
finite group.  The uniform cutoff thus obtained gives the claimed
bound by the first conclusion above, simultaneously for the
countably many lists.  The choices of the positive bounds here
use the lower band and the fixed nuisance complexity only.

Work on the resulting conditional law on the remaining sites.
Let \(R_0\le E_0\) be generated by the \(X(c)\) for open lists
of length at most \(b_0\).  Every \(x\in R_0\) has \(x(k_D)\)
of bounded lower rank by a bounded expression in these generators.
Missing sets meeting a chosen list cost a bounded correction
for \(s\ge2\).  For \(s=1\) the array vanishes off finitely
many sites and hence everywhere by exchangeability, on the
invariant event of membership of that fixed \(x\) in \(R_0\).
Apply the subgroup substitution of Lemma~\ref{lem:width} to replace
the grade-\(s\) group by \(R_0^\perp\).  This keeps the phase, and
the new derivatives are the restrictions of the old ones.

In fact \(X(c)\in R_0\) for \emph{every} open list on the remaining
sites.  Delete zero-sum subsequences in \(E_0\) until a sublist
\(c'\) of length at most \(b_0\) remains with \(X(c')=X(c)\).
A sequence of length at least \(b_0\) has a nonempty zero-sum
subsequence by the partial sums argument.  By
\eqref{affine:zero-open} the comparison \(B_*(c,c')\) is open,
so \(B_*(0,c')\) is open by the path rule for commuting
projections.  This proves the assertion without any uniform rank
assumption on long lists.

Use the final descendant \eqref{affine:descendant} as \(g\), with
marks \(T\cup M\).  On a fresh patch in \(O\) its projected Gram
after \(P_{\mathcal C}\), with the mixed zeros on contacts of
\(r\) marks and \(s\) fresh sites, is given up to normalization
by the final \(\sigma^0\) law restricted to these open gates.
Indeed the phase on the patch and the gate bits use internal
seeds of the patch, with the earlier cylinder on \(M\).  The
additional mixed zero entries with some but fewer than \(r\)
sites of \(T\) have higher fresh arity and cross \(M\), so do
not affect these data.  When all the \(r\) marks are in \(M\)
the common values cancel by purity of the original Gram.
This is the same calculation as for the comparison above.
Summing the new derivatives on each transversal list gives
zero.  Under grouping these sums are the first derivatives on
the logical rows, by the disjoint block expansion of
Lemma~\ref{lem:width}.  Hence this projected Gram is supported
on the claimed span.

Apply Lemma~\ref{affine:change-sites} to the physical union of
the blocks of the complete patch in \(V\).  The same Gram span
holds there at the stated eligible prescriptions.  Vanishing
of the squared norm of each linear relation gives the actual
span almost surely.  Prescribe the other mixed upper zeros and
arbitrary further common settings by nonsingularity, keeping
the prescribed lower contacts with the marks.  The auxiliary
changes are common in the upper test and commute with the
raw operations.  This proves the lemma.
\end{proof}
\section{Conditional support on a history}

We record a finite cancellation which allows the labels to depend
on the entire patch.  On a physical chart, possibly already grouped,
suppose each word \(u\) carries a family \(L(u)=(L_S(u))\) as above,
with dimension bound \(b\).  Use any family of finite physical sets
\(S\) that includes all physical unions of complete patches of
restrictions at that word.  For a prescribed \(n\), on any sufficiently
large chart there is an \(n\)-restriction with the following property.
At each word \(i\) of the restriction, write \(u\) for the corresponding
word of the larger chart.  For each complete logical patch \(C\)
at \(i\), there is a complete physical set \(S\) at \(u\) containing
the entire physical union of \(C\) such that
\begin{equation}\label{affine:annihilate}
  \sum_{R\text{ transversal to }D} \lambda_R=0
        \qquad\left(D\in\binom Cr,\quad\lambda\in L_S(u)\right).
\end{equation}
Here a transversal uses the final physical blocks of the restriction.
The set \(S\) may depend on both \(i\) and \(C\).  It can be taken
as the physical union of a complete patch on an intermediate chart.

To prove this, color the \(n\)-restrictions by their success bits
for each \(i,C\).  By Lemma~\ref{lem:parameter} find a large
\(M\)-chart on which all these colors agree.  Fix one \(i,C\) with
\(|C|\ge r\).  In the \(M\)-chart take many consecutive copies of
each position in \(C\), one copy of every other position, and form
one common word by cloning \(i\), including the corresponding
ancestors at repeated supports.  Unused positions may be given
arbitrary common exterior.  The physical union \(S\) of all the
copies for \(C\) is complete at this word.  This uses that the
upper ancestor of the distinguished leaf is one of the two bits.
Choose a basis of \(L_S(u)\), padding to length \(b\) with zeros.
On each \(r\)-tuple of copies of distinct positions in \(C\) sum
the physical label columns on its transversals, giving an entry
of \(\F_p^b\).

Choose nonempty subfamilies of the copies so that every sum of
these entries over an \(r\)-tuple of distinct positions is zero.
For precision, make the successive numbers of copies large
in terms of \(b,r\) and all preceding numbers.  In each position
choose a nonempty subfamily summing to zero simultaneously for
every choice of \(r-1\) individual copies from distinct earlier
positions.  A repeated partial sum in the product of the
corresponding finite groups gives such a subfamily.  This imposes
no requirement on positions with fewer than \(r-1\) predecessors
in \(C\).  Summing the resulting zeros over the selected earlier
copies proves the assertion by using the last position of each
\(r\)-tuple.  A single \(M\) works for all \(i,C\).

Use the chosen subfamilies for the \(n\)-restriction and set all
entries involving omitted copies to their values in the common
word.  Its input \(i\) still yields exactly \(u\).  Hence the
space \(L_S(u)\) has not changed.  The sums are precisely
\eqref{affine:annihilate} by partitioning the physical transversals.
This proves success for the specified \(i,C\) at one restriction.
Homogeneity proves success simultaneously for every \(i,C\) at
every restriction in the \(M\)-chart.  Thus the argument makes
no identification of labels read from two different patches.

In the next lemma a chart is an actual parameter restriction on a
finite set of \(V\), with common exteriors as in (iii).  We may ask
that it avoid any given finite marks and prescribe all contacts with
those marks at the complete lower background and zero upper bits.
For a retained word \(u\), an admissible family \(\mathcal C\)
consists of any Boolean lists on a complete logical patch at \(u\),
expanded to physical rows by the disjoint unions of their transversals.
Include the empty family.  The admissible families on a restriction
come from admissible families on the original chart, by composition.
Their number is bounded in terms of the logical chart size alone.

\begin{lemma}\label{affine:support}
Let \(Y\) be a bounded finite vector in \(\mathcal D_t\) and \(Z\)
a finite vector of nonnegative integrable variables there, all finitely
marked.  For every finite point \((y,z)\) of their joint support,
given \(N\), \(\epsilon>0\) and finite marks, there are an actual
\(N\)-chart as above and a positive probability event in
\(\mathcal D_t\) on which, at every retained word \(u\),
\begin{equation}\label{affine:conditional-target}
 |Y[u]-y|\leq\epsilon,\quad
 |Z[u]-z|\leq\epsilon,\quad
         (P_{\mathcal C} Z)[u]\leq z+\epsilon
                 \quad\text{for all admissible }\mathcal C.
\end{equation}
The last inequality is coordinatewise.
\end{lemma}

\begin{proof}
We explain the support use of the alignment lemma.  If some recorded
coordinates are measurable functions of countably many lower
witnesses on the one-word space, keep both the coordinates and
witnesses with their common joint marginal.  Use compactifying
coordinates for unbounded scalars.  For each finite sublist, charts of
arbitrary size off the union of the marks have this marginal.  Impose
also, for the coordinates to be approximated, the closures of the
unions of the supports of actual restrictions from larger charts.
These are hereditary constraints by composition.  Any prescribed
finite exclusions and contact prescriptions can be used here.
Finite sublists are jointly attainable, hence compactness gives the
countable version.  The alignment of Lemma~\ref{lem:alignment} makes
the witnesses constant across words with their original joint
one-word law.  The recorded measurable functions of them are therefore
constant as well.  Thus every neighborhood of a support value of
the recorded coordinates is reached simultaneously at every word
of some actual restriction with positive probability.  When invoking
the same argument on a sequence of laws use the closures of the
supports of restrictions of those laws.  At finite one-word values
compactification preserves all closed span constraints used here.

For a variable \(h\) of \(\mathcal D_0\) marked on \(T\),
\[
                   P_{\mathcal C}h=h\quad\text{on } E_T(S)
\]
for each \(S,\mathcal C\) in \eqref{affine:guard}.  To prove this for
bounded \(h\), approximate by \(h'\in F(T',0)\) marked on some
\(T'\supset T\), with the extra sites off \(S\) by permutation.
The squared error for the displayed equality conditional on \(E_T(S)\)
is unchanged on prescribing \(E_{T'}(S)\), since \(h,P_{\mathcal C}h\)
are marked on \(T\cup S\).  On this latter event the equality holds
for \(h'\).  The norm of \(1-P_{\mathcal C}\) there is at most one
since the event belongs to the gate fields.  The conditional squared
error for \(h\) is therefore at most \(\|h-h'\|_2^2\), using the
disjoint averaging observation for \(S\) off \(T'\).  Let the error
decrease to zero.  Truncation handles integrable \(h\).

After the finite settings of a retained word, the displayed equality
holds for each admissible \(\mathcal C\), by the contact prescriptions
and completeness.  In particular in Lemma~\ref{affine:all-angles}
at depth zero the probes themselves satisfy the indicated spans.
The span with vanishing derivative at grade \(s\) is hereditary by
the transversal identity and is lower for alignment.  We make
explicit the infinite-law step in this assertion.  In the proof of
Lemma~\ref{lem:alignment}, pass to a stationary witness of an extreme
attainable marginal with these closed span requirements.
On its active pool with complete background and binary bits apply
Corollary~\ref{compact:stationary-width} with the whole grade group
as \(U\).  Indeed the dictionary is symmetric, so after permutation
symmetrization the unmarked Gram has a phase law supported on it
by Lemma~\ref{lem:gram-domination}.  Adjoin witnesses equivariantly
and apply Lemma~\ref{lem:width}(iv).  The resulting group is
trivial, giving a bounded dictionary of grade strictly below \(s\).
Positivity gives its forced span.  On any fixed finite set the
symmetrization gives positive weight to the original order.
Thus the deterministic span holds in that order too, and at any
complete patch with arbitrary common exterior by singleton
restriction.  The lower induction therefore applies to the witness
of the extreme marginal.  In this use we do not infer a uniform
dictionary reduction from a single finite patch in isolation.
Thus every finitely marked variable at depth zero is lower measurable
in the support argument.  Applying that argument gives the base
case of \eqref{affine:conditional-target}.  All retained values
are in \(\mathcal D_0\) by stability.

Assume the result up to \(t-1\), and put \(D=\mathcal D_{t-1}\).
Choose a countable list \(g_j\) from Lemma~\ref{affine:all-angles}
generating \(Y,Z\) in the sense of measurability.  For \(j\leq l\)
take approximants \(u_{j,l}\) of \(g_j\) in \(L^2\) and approximants
\(Y_l,Z_l\) of \(Y,Z\) in \(L^2,L^1\), respectively, all from a
common \(F(T_l,L_l)\) of depth \(t\).  Here we can include all
current marks in \(T_l\), use conditional expectations and take
a directed enlargement.  Choose errors summable in \(l\) for
each \(j\), using squared errors in \(L^2\).  Record over \(D\)
the conditional law \(\rho\) of \((Y,Z,(g_j)_{j\geq1})\) and
the errors
\[
 \delta_{j,l}=\E[\,|g_j-u_{j,l}|^2\mid D\,],\qquad
 \delta_l=\E[\,|Y-Y_l|^2+\|Z-Z_l\|_1\mid D\,].
\]
Each error and every finite-coordinate test of \(\rho\) is finitely
marked.  Almost surely the indicated errors tend to zero, each
\(g_j\) has all moments under \(\rho\), \(Z\) is integrable there,
and \(Y,Z\) retain their prescribed measurability in the \(g_j\)
under \(\rho\).  These assertions follow by integration, taking the
countable intersection over \(j\) and the integer moment orders.

Fix an open box about the target with positive probability and
contained in the desired tolerance, leaving room for errors.
Choose a value of the \(D\)-record where this box has positive
\(\rho\)-probability, with the preceding almost sure properties.
Require every finite sublist of the nonnegative errors and of a
countable determining family of bounded continuous cylinder tests
of \(\rho\) on the compactified space to be at a support point.
We keep the notation \(\rho,\delta\) for the chosen values.  This
choice avoids any need to select charts measurably as the record
varies.

For each fixed \(n\) we will obtain a law on \(n\)-charts with
one-word law \(\rho\), all \(g_j\) in their derivative-zero spans
and approximation by actual charts.  Fix \(l\) first.  Choose
\(n'\) large enough for \eqref{affine:annihilate} for the dimension
bound of \(L_l\) and target \(n\).  Apply the induction hypothesis
to the preceding record at size \(n'\) with the marks \(T_l\).
Use the first \(l\) tests, \(\delta_l\), and
\(\delta_{j,l}\) for \(j\le l\), with tolerances tending to zero.
This gives a positive \(D\)-event \(E'\) and a chart.  On \(E'\)
the \(D\)-conditional laws at every word approximate \(\rho\)
on the indicated tests, by commutation of \(P_D\) with settings.
The conditional errors against the approximants are at most the
specified \(\delta_{j,l},\delta_l\) plus \(o(1)\).  The same upper
bounds hold after applying any admissible product projection to
those errors, since it commutes with \(P_D\) and the settings.

All the labels of \(L_l\) at every word are \(D\)-known,
including the labels for every physical union of a complete
patch.  Apply \eqref{affine:annihilate} on \(E'\) and restrict it
to a positive \(D\)-subevent with a fixed choice of \(n\)-restriction
and fixed choices of the enlarged patches in that assertion.
These are finite choices.  For every retained word \(u\) and every
admissible family on it, take the enlarged physical set \(S\)
for its complete patch.  The event \(A(T_l,L_l,S,\mathcal C)\)
of \eqref{affine:guard} holds at that setting throughout \(E'\).
Indeed each list is a disjoint union of transversal lists with
zero sums for the labels read on this \(S\), and the contacts
with the marks have been prescribed.  The gate for the fixed
lists is independent of the choice of \(S\).
It follows that for \(v=u_{j,l},Y_l,Z_l\)
\begin{equation}\label{affine:projected-approx}
                   (P_{\mathcal C}v)[u]=v[u]\quad\text{on }E'.
\end{equation}
The event in \eqref{affine:guard} belongs to the intersection
of the gate fields, and the test restricted to this event belongs
there too, which proves the identity before pulling it back.
We do not assume \(E'\) itself belongs to the gate fields.

In particular, writing \(P=P_{\mathcal C}\), on \(E'\) we have
\begin{equation}\label{affine:projection-error}
 \E[\,|g_j[u]-(P g_j)[u]|^2\mid D\,]
  \le 2\big(\delta_{j,l}[u]+(P\delta_{j,l})[u]\big)
  \le 4\delta_{j,l}+o(1).
\end{equation}
The first inequality uses \eqref{affine:projected-approx}, Jensen
for \(P\), and commutation with \(P_D\).  In the final bound we
mean the numerical values of the record.  Similarly
\[
 \E[\,\|(P Z)[u]-Z_l[u]\|_1\mid D\,]
           \le (P\delta_l)[u]\le\delta_l+o(1)
                        \qquad\text{on }E'.
\]
These estimates explain why the induction included products of
gate projections of the nonnegative errors.

Take the actual joint law on \(E'\) and let \(l\) tend to infinity
at fixed \(n\).  A subsequential limit has each one-word law
\(\rho\) by the marginal tests, so all its entries are finite almost
surely.  On every complete patch the same \(P\) serves all the
words of its upper test.  Thus \eqref{affine:projection-error}
and Lemma~\ref{affine:all-angles} give the closed derivative-zero
spans for the vectors \(g_j\), also after every further parameter
restriction.  In detail, each logical transversal list on a further
restriction is the disjoint union of the transversal lists for its
preimage rows on the current chart.  The preimage patch is complete
since repeated supports use the ancestors of \(\beta\).  Thus these
expanded lists have already been tested among the admissible
families.  Offsets in the auxiliary entries stay common across each
upper test.  The earlier equalities, if required, pass directly
from \(g_j\) on the physical charts by closedness.  The errors of
\(Y_l,Z_l\) conditional on \(E'\) also tend to zero.

Use the support argument on the resulting laws at all sizes, with
the derivative-zero spans as lower witnesses.  In the aligned law
\(Y,Z\) are constant across the words by measurability in those
witnesses.  Consequently there are a fixed \(n\) and an
\(N\)-restriction for which all \(Y,Z\) lie in the chosen open
box with positive probability, say \(b\), in the limiting
\(n\)-law.  Return to a sufficiently late actual \(n\)-chart
in that sequence.  Conditionally on \(E'\) the joint neighborhood
now has probability at least \(b/2\).  By the preceding estimates
and Markov's inequality we can ensure all the needed
\(Y_l,Z_l\) approximations and projected \(Z\) approximations at
the retained words, with probability of failure less than \(b/2\)
conditional on \(E'\).  There are only boundedly many tests at
this fixed logical size.  The intersection has positive probability
and belongs to \(\mathcal D_t\), by stability and commutation.
The triangle inequalities give \eqref{affine:conditional-target}.
\end{proof}

\begin{proof}[Conditional laws in Theorem~\ref{affine:adaptive}]
Take a countable determining family of continuous tests \(\psi\).
Apply Lemma~\ref{affine:support} to finite lists of
\(P_{\mathcal D_t}k_{w,\psi}\) at an almost sure joint value.
By \eqref{affine:kernel} and stable commutation their retained
values are the conditional expectations of the output tests given
\(\mathcal D_t\).  On the resulting event these expectations all
approximate the prescribed values.  Condition the whole chart on
that event.  Diagonal compactness, first at each fixed chart size
and then for the countable family, gives attainability of almost
every conditional marginal of \(X_w\) given \(\mathcal D_t\).
The closed output constraints are retained throughout.  These
marginals have barycenter \(\mu\), so extremality gives \(\mu\)
itself almost surely.  Use Lemma~\ref{affine:transport-history}
and increasing martingale convergence to obtain the claim for
\(\mathcal A_\infty\).  The countably many assertions for the
different \(w\)'s hold on the same source.  We also have this
conditional-law conclusion for finitely marked lower witnesses
in a joint chart, by aligning them and disintegrating over their
common values as in the support argument above.
\end{proof}
\section{Reading an entire vector list}

\begin{proof}[Lists in
Theorem~\ref{affine:adaptive}]
Write \(b_0\) for the list length bound.  Begin with the history
excluding \(T\) and using the deterministic coordinate labels on
\(I_T\) as its first space.  At an intermediate stage let \(F\)
be the history field and \(L\) its cumulative space.  Both are
equivariant off \(T\).  Take the conditional expected counting
measure \(\pi\) over \(F\) of the matrices in the list.  Denote by
\(W(\lambda)\leq\F_p^I\) the scalar row span of a matrix.

We claim that almost surely, under the product of \(b_0+1\) copies
of \(\pi\), the images of \(W(\lambda_j)\) modulo \(L\) cannot
all be nonzero and in direct sum.  The assertion for a zero measure
is vacuous.  Take finite prefixes \(V\subset I\) increasing to \(I\),
including \(I_T\).  Let \(F^V\) impose the last
\eqref{affine:history} only on pairs supported on \(V\).  Then
\(F^V\) decreases to \(F\).  On the event \(L|_V=l\), the field
\(F^V\) is the restriction of
\[
       C_l=\bigcap_{\substack{a,b\text{ supported on }V\setminus I_T\\
                              l(a)=l(b)}} B(a,b)
\]
where equality means equality on every label of \(l\).  Indeed the
event is in \(F\), and by \eqref{affine:history} it belongs to every
field on the right.  Restriction to the event and extension by zero
give the claimed description.

Suppose the claim fails.  Jointly with \(L\), under the resulting
finite measure obtained by integrating the product measure, the
draws are exchangeable off \(T\).  Order a basis of \(L\) uniformly
if necessary.  Every joint column value occurring on a row outside
\(I_T\) occurs infinitely often.  This follows by comparing that
row with the corresponding rows in infinitely many fresh
blocks of its own size.  The resulting column sequence is
exchangeable by the block permutations.  In the exchangeable sequence on those rows a
value of a finite alphabet cannot occur only finitely many times
with a specified occurrence.  Apply this to each row.  On a positive
part choose a fixed initial prefix \(V_0\) containing at least
\(p-1\) copies of each element of a basis chosen from the joint
column values off \(I_T\), witnessing the full joint span.  Fix there
the matrix prefixes, the rank of \(L\) and the dimensions \(d_j>0\)
of the individual quotient spans.  All these dimensions and their
sum are already witnessed on \(V_0\).  The coordinate labels on
\(I_T\) make the quotient assertion exactly the off-\(I_T\) one.

For each \(j\) take the event that some item has its specified
\(V_0\)-prefix and quotient dimension \(d_j\), with the specified
rank of \(L\).  The events have simultaneously positive conditional
probabilities over \(F\) on a positive part by the product-measure
assumption.  By reverse martingale convergence the same is true over
\(F^V\) for large \(V\), on the corresponding initial \(L\)-event.
Choose there complete \(V\)-prefixes extending the given ones with
the indicated conditional probabilities positive for the extended
events.  There are only finitely many choices of \(l=L|_V\) and
matrix prefixes at this stage, so we may fix these choices on a
positive part.  The joint span on \(V\) has exactly the rank witnessed
on \(V_0\).  Indeed the individual extensions have no greater
dimensions modulo \(l\), and the rank of \(L\) was already attained.
It follows that the Boolean assignments on \(V\setminus I_T\)
realize the full joint charge space.  Each coefficient of a chosen
basis can be realized by using up to \(p-1\) copies of its column.

Write \(x_j\) for the chosen matrix prefixes.  The event of occurrence
of \(x_j\), now without the rank requirement, belongs to
\(C_{l+W(x_j)}\) on \(L|_V=l\), by the sublist hypothesis.  These
events are mutually conditionally independent over \(F^V\) there.
To see this, for disjoint complementary classes of indices take
the fields \(C_{l+\sum W(x_j)}\) with the two sums over the two
classes.  Their intersection is \(C_l\).  Between two assignments
of equal \(l\)-charge interpolate one with the first class of
charges of the first assignment and the second class of the second.
The charge belongs to the joint space by directness modulo \(l\),
and the Boolean surjectivity just proved realizes it.  The path rule
gives the assertion about the intersection.  The projections commute
and still commute on \(L|_V=l\).  This gives the conditional
independence by separating off one index at a time.  Hence all
\(b_0+1\) distinct prefixes occur simultaneously with positive
probability, contradicting the list bound.

We now construct an \(F\)-known bounded enlargement \(L'\) of \(L\)
meeting every nonzero quotient item in positive dimension almost
surely.  Work at a fixed conditional measure \(\pi\) satisfying the
claim.  In the quotient take successive draws restricted to nonzero
items disjoint from the accumulated span, adjoining the whole new
span each time.  The procedure stops almost surely within \(b_0\)
steps by the claim and absolute continuity of the successive draws
with respect to the product measure.  Thus some space of dimension
at most \(b_0h\) meets almost every nonzero quotient item.  Let \(m\)
be the smallest dimension of such a space.

For an equivariant choice construct a random finite tree.  At its root
the quotient space is zero.  At each node with positive mass of
nonzero items disjoint from the current space, draw one such item
with normalized restricted measure.  Form a child for each line of
its quotient span, adjoining that line to the node space.  Stop at
zero remaining mass or depth \(b_0h\).  All choices use only finite
linear algebra and conditional sampling.  The sum of all the lifted
item spans drawn in the tree and \(L\) has bounded dimension in
terms of \(b_0,h,\dim L\).  For any fixed minimizing space it contains
that space in the quotient almost surely.  Indeed follow a branch
inside the minimizing space.  Before dimension \(m\) a disjoint
item is available with positive mass, and almost surely that item
meets the minimizing space.  One child therefore continues the
branch inside it.  At depth \(m\) it equals that space.

Take \(L'\) to be the conditional almost sure intersection of the
tree sums, namely all labels belonging to the sum with probability
one.  This space is measurable and equivariant.  For example,
intersect countably many independent tree sums.  Since the first
is finite, testing its members against the other independent sums
shows that the intersection is almost surely the stated space.
Its conditional law is a point mass.  In particular \(L'\) contains
a minimizing space modulo \(L\), with no choice of a measurable
minimizer required.

Append \(L'\) to the history.  By conditioning the counting measure
on \(F\), each actual item of nonzero quotient dimension loses at
least one dimension almost surely.  After \(h\) such steps every
actual item has its scalar span inside the final space.  Whenever
the final relation holds, all items are therefore in the readable
sublist.  The relation event itself is comparison-measurable, so
\eqref{affine:history} gives membership of the entire list in the
last history field, including its additional data.
\end{proof}

\section{Zero charges of random masks}

The test of the preceding theorem can be supplied just by reading
items at zero charge.  Here and below data attached to an item are
tested on finite cylinders of its labels and of the extra data,
using a countable determining family.  All assertions about a sublist
apply to the counting measure, without a measurable ordering.

\begin{lemma}\label{affine:zero-reading}
Use the list of Theorem~\ref{affine:adaptive}.  For some fixed \(m\geq1\)
let \(H=(H_1,\ldots,H_m)\) be independent fair Boolean masks on a
finite window growing to exhaust the ordinary rows.  Put
\[
            J_H^\circ=\bigcap_{j=1}^m B(0,H_j).
\]
Suppose the counts of any fixed cylinder tests on the sublist with
\(\lambda(H_j)=0\) for all \(j\) are approximable by
\(J_H^\circ\)-measurable readings with mean squared error tending to
zero, averaged over \(H\).  Then the sublist hypothesis of the
theorem holds.  It suffices to use masks supported on an exhausting
subwindow with the same approximation property.
\end{lemma}

\begin{proof}
Fix \(a,b\) vanishing on \(I_T\) and a desired cylinder test of
items satisfying \(\lambda(a)=\lambda(b)\).  Let \(V\) contain all
the shifted rows of a finite collection of whole blocks covering
the supports, block marks and fixed cylinder record.  Take \(V\)
to consist of exactly these rows, enlarging the collection to
accommodate further finite prefixes below.  On \(V\)
insert \(a\) in the first mask and zero in all the others, and in a
second experiment insert \(b\) instead with the same exterior
masks.  The errors still tend to zero since these insertions have
fixed positive probability.  For an item set
\[
       K(\lambda)=\operatorname{span}_{\F_p}
                      \{\lambda_D:D\notin I_T\}\leq\F_p^h .
\]
Multiply its contribution by \(|K(\lambda)|^m\).  This can be read
by using large fixed prefixes first.  The prefix spans stabilize on
every item almost surely, and the bounded list length gives an
arbitrarily small uniform error on all its sublists.  The prefix
can be included in \(V\) before letting the mask size grow.

With the stated equality of charges imposed, the two true readings
agree.  Their approximations have vanishing distance to the
intersection of the two prediction fields since the projections
commute.  By the path rule this intersection lies in the comparison
between \(a\) and \(b\) with the common first-mask exterior pattern.
On the other hand, given the actual list, every joint column value
outside \(I_T\) occurring in an item recurs infinitely often by the
same exchangeability argument as above.  The exterior charges hence
converge to uniform on \(K(\lambda)^m\).  Indeed every nontrivial
character averages to zero in the limit by independent fair bits
at infinitely many nonannihilated columns.  Both endpoint charges
lie in \(K(\lambda)\).  Therefore averaging the weighted true
readings over the exterior masks converges in \(L^2\) to the desired
test count \(c\), by bounded convergence.

Finally pair against \(c-P_{B(a,b)}c\).  This fixed test is finitely
marked on the record.  By Lemma~\ref{lem:zero-extension} the
centered vector is orthogonal to all the comparison fields just
obtained with the various additional common exterior patterns.
In this use one can prescribe an arbitrary fixed pattern on the
additional rows instead of zero.  Indeed the copy argument of that
lemma uses only disjointness of the additional row lists and a fixed
positive probability of each common assignment.  For any given
finite exterior mask first take finitely many further common zeros
and apply that argument to the combined pattern, then take the
increasing limit.  Taking the limits,
and then removing the arbitrarily small prefix error, gives
\(\langle c-P_{B(a,b)}c,c\rangle=0\).  This proves the desired
measurability.  Requiring both endpoints to vanish on \(I_T\) was
used for membership of the common charge in \(K(\lambda)\).
\end{proof}

A countable collection of such lists, with no common bound on \(h\)
or the list lengths, is thus allowed in the same conditioning.  If
a further randomization is made using just this field and independent
randomness, the conditional one-word conclusion is unchanged.  More
generally it suffices that every bounded test of a random environment
have conditional mean on the source in \(\mathcal A_\infty\), with
the output sampled independently of the extra randomness given the
source.  This follows by integrating the two conditional means and
using Theorem~\ref{affine:adaptive}.  This last formulation requires
the means of joint tests of the environment.

% --- affine2 ---
\chapter[Affine correlations]{Large affine correlations in positive tables}
\label{affine:tables}

We give a selection result for the portion of a positive table carried by
large affine subgroups.  There are two scales in the problem.  At a given
finite scale we shall change some entries of a mask in order to make
comparisons.  Across scales we need actual limiting random variables,
so that we can prescribe a common event on a whole chart before making
the comparisons.  We start with the second question.

\section{Finite estimates}

All the groups in this chapter are abelian of exponent dividing a fixed
integer $e$. A plane in such a group is a coset of a subgroup. For a
nonempty plane $P$ write $\Delta P$ for its direction subgroup.
On a finite group $D$ use counting measure divided by a normalizing
number $N>0$. In the application $N$ is the order of the time group,
which is just one factor of $D$. Define
\[
 u_P=(N/|P|)^{1/2}\1_P,\quad
 \alpha(f)=\max_P |\langle f,u_P\rangle|,\quad
 \widehat f(\chi)=N^{-1}\sum_{x\in D} f(x)\overline{\chi(x)} .
\]
Characters in this chapter have values on the unit circle. Define an
additive norm by
\[
 \|f\|_{+}^4
 =\frac{N}{|D|}\sum_{\chi\in\widehat D}|\widehat f(\chi)|^4
 =N^{-3}\sum_{x+y=z+w} f(x)f(y)\overline{f(z)f(w)}.
\]
Parseval and H\"older give
\begin{equation}
 \label{affine:plus}
 \|f\|_{+}^4\le \|f\|_1^2\|f\|_2^2,\qquad
 |\langle f,u_P\rangle|\le (N/|P|)^{1/4}\|f\|_{+}.
\end{equation}
Indeed the Fourier transform of $u_P$ has constant modulus
$(|P|/N)^{1/2}$ on the annihilator of $\Delta P$ and vanishes elsewhere.

\begin{lemma}[Inverse estimate]
\label{affine:plus-inverse}
For $\delta>0$ and $C<\infty$ there exists $c>0$, depending only on
$\delta,C,e$, with the following property. If $\|f\|_1,\|f\|_4\le C$
and $\|f\|_{+}\ge\delta$, then there is a plane $P$ such that
\[
 cN\le |P|\le c^{-1}N,\qquad |\langle f,u_P\rangle|\ge c .
\]
Complex values of $f$ are allowed.
\end{lemma}

\begin{proof}
First we prove the weaker conclusion
$\|\1_P f\|_2^2\ge c$ with these size bounds. We may take absolute
values, since the norm on the left in the hypothesis on $\|f\|_{+}$
can only increase. Cut the entries down to those in an interval
$[\eta,R]$, with $\eta$ sufficiently small and $R$ sufficiently large.
The squared $L^2$ mass below $\eta$ is at most $C\eta$, and that above
$R$ is at most $C^4/R^2$. Thus by \eqref{affine:plus} the retained
additive norm is at least $\delta/2$. Its support $V$ has size $O(N)$
and contains $\gg N^3$ ordered additive quadruples, with constants
depending only on the parameters in the lemma.

Here are details of the small-doubling argument. Join two vertices
$x,y\in V$ if $x-y$ has at least $\tau N$ representations as a difference
in $V$. Counting the quadruples by differences shows that for sufficiently
small fixed $\tau$ this graph has $\gg N^2$ ordered edges. Its edge
differences occupy a set of size $O(N)$. A uniformly chosen vertex has
a neighborhood of size at least $c_1N$ with probability at least $c_1>0$.
The expected number of ordered pairs in its neighborhood having fewer
than $\eta' N$ common neighbors is at most $\eta' N |V|$. For sufficiently
small $\eta'>0$ we can therefore take a neighborhood $U$ of size at
least $c_1N$ with at most $|U|^2/16$ such pairs. Discard the members
of $U$ in more than $|U|/4$ bad pairs as first member. The remaining
set $V'$ has size $\gg N$. Each pair in $V'$ has $\gg N^3$ walks of
length four between its endpoints, by first choosing a middle vertex
in $U$ good for both endpoints. With fixed initial vertex the successive
differences determine the walk. They also determine the endpoint
difference independently of the initial vertex. Using one representative
pair per difference yields $|V'-V'|=O(N)$.

Choose a nonempty $Z\subset V'$ minimizing
$K=|Z-V'|/|Z|=O(1)$. For any finite $W$,
\[
 |Z+W-V'|\le K|Z+W|.
\]
To see this add the translates $Z+w$ successively. If $Z_w+w$ is
the part of the new translate covered before, the increase on the
left is at most $|Z-V'|-|Z_w-V'|\le K(|Z|-|Z_w|)$.
Iteration gives $|jV'|=O_j(N)$ for each fixed positive integer $j$,
by applying the inequality to $W=-(j-1)V'$. Negatives can be replaced
by $e-1$ copies of an element. For $D_0=V'-V'$ we obtain
$|2D_0+V'|=O_e(N)$. A maximal disjoint family of translates $x+V'$,
$x\in 2D_0$, has a bounded set of centers $B$ and
$2D_0\subset B+D_0$. Consequently $\langle D_0\rangle\subset
\langle B\rangle+D_0$ and $|\langle B\rangle|\le e^{|B|}$. The coset of
$\langle D_0\rangle$ containing $V'$ gives the weaker conclusion.

Suppose now, along a sequence of counterexamples, that the maximum
absolute correlation tends to zero on planes with $|P|/N$ in any
fixed compact subinterval of $(0,\infty)$. Choose the plane just
constructed. Every Fourier coefficient of $\1_P f$ is $o(1)$ uniformly,
since a character on $P$ is constant on each of at most $e$ cosets
of a subgroup of relative index at most $e$. Hence
$\|\1_P f\|_{+}=o(1)$ by Parseval. Erase $f$ on $P$. The same vanishing
correlations hold for the remainder, since intersections with $P$ are
empty or planes, and intersections of measure $o(1)$ contribute $o(1)$
by H\"older. The $L^1$ and $L^4$ bounds are preserved, and the limiting
lower bound for the additive norm is unchanged. Repetition removes a
fixed amount of squared $L^2$ norm at each of any fixed number of
steps. This contradicts the initial $L^2$ bound.
\end{proof}

\begin{lemma}[Number of near maximizers]
\label{affine:near-number}
Let $1/\sqrt2<\theta<1$. For nonnegative $f$ with
$\alpha(f)\ge\delta>0$ and $\|f\|_1,\|f\|_4\le C$, the list
\[
              \mathcal L_\theta(f)
         =\{P:\langle f,u_P\rangle>\theta\alpha(f)\}
\]
has bounded cardinality in terms of $\delta,\theta,C,e$. Every listed
plane has $|P|/N$ bounded above and away from zero in the same parameters.
\end{lemma}

\begin{proof}
The size bounds follow from the $L^1$ and $L^4$ bounds, using the
smaller of $C(N/|P|)^{1/2}$ and $C(|P|/N)^{1/4}$ as an upper bound
on the score. For directions $L,M$ put
\[
     d(L,M)=\log_2([L:L\cap M][M:L\cap M]).
\]
This is a metric, by $[L:L\cap K]\le
[L:L\cap M][M:M\cap K]$ and the corresponding bound starting
from $K$. Two unit indicators have inner product zero for disjoint
planes, and otherwise $2^{-d(L,M)/2}$.

Suppose there are arbitrarily long lists. For a sufficiently large
fixed $R$ there is a bound on the size of any sublist with all
distances at least $R$, by comparing the correlation of the sum of
its indicators with $f$ to the norm of the sum. The same argument
bounds the size of any disjoint sublist. Finite Ramsey therefore gives
arbitrarily long sublists with pairwise intersections nonempty and
all distances bounded by $R$. Translating the first plane to a subgroup,
the other planes project modulo this subgroup to subgroups of bounded
order. Among arbitrarily many subgroups of bounded order one can
select arbitrarily many with a common pairwise intersection. Indeed
take a maximal subfamily with trivial pairwise intersection. If
its size stays bounded, a nonzero element of its union occurs
arbitrarily often, and one passes to the quotient by the subgroup
it generates and uses induction on the order bound.

Let $B$ be the inverse image of the common intersection. The
intersections $P_i\cap B$ in the selected family are nonempty, of
bounded relative index in $B$ and in $P_i$, and $P_i\cap P_j\subset B$
for distinct members. Apply the same selection to the annihilators
of the directions of $P_i\cap B$ in $\widehat B$, and fix the affine
values on their common intersection by pigeonholing. These common
equations specify an affine space $R_0$ inside $B$. Within $R_0$
the sets $P_i\cap B$ are pairwise independent for uniform probability,
by counting their annihilators modulo the common part. It follows
that the vectors
\[
      u_{P_i}-\rho_i u_{R_0},\qquad
      \rho_i=\langle u_{P_i},u_{R_0}\rangle
\]
are mutually orthogonal. Apart from at most one member equal to
$R_0$, we have $\rho_i\le1/\sqrt2$. Each remaining vector has
norm at most one and correlation at least
$(\theta-1/\sqrt2)\delta$ with $f$, contradicting Bessel's inequality.
The argument also applies to a finite list in a group of bounded
exponent generated by countably many elements, by restricting to the
finite subgroup generated by the planes in the argument and using
the original supremum to bound the score of $R_0$.
\end{proof}

\section{A Fourier estimate for locally finite actions}

Let $T$ be a finite abelian group, $I$ countable, and
$\mathcal T=T^{(I)}$ its direct sum. Write
$\mathcal T_n\uparrow\mathcal T$ for an increasing exhaustion by
finite subgroups. Suppose $U$ is an action of $\mathcal T$ preserving
a probability measure. Set $\mathcal I$ equal to its invariant field.
For $h$ in all finite $L^q$ and $\xi\in\widehat{\mathcal T_n}$ put
\[
  h_{n,\xi}=\E_{s\in\mathcal T_n}\overline{\xi(s)}\,U_s h,
  \qquad
  \nu([\xi])=\E[|h_{n,\xi}|^2\mid\mathcal I] .
\]
Here $[\xi]$ is the cylinder of extensions of $\xi$ in
$\widehat{\mathcal T}$. Orthogonality over $\mathcal I$ makes these
masses consistent and determines a random measure $\nu$ on the
compact character group.

\begin{lemma}
\label{affine:fourth}
We have
\[
       \sum_\xi |h_{n,\xi}|^4
            \longrightarrow \sum_{\xi\in\widehat{\mathcal T}}\nu(\{\xi\})^2
                 \quad\text{in }L^1 .
\]
If $c_j$ are the eigencomponents of the first $k$ atoms $\xi_j$ of
$\nu$ in order of decreasing mass, then
\begin{equation}
 \label{affine:sup}
 \lim_{k\to\infty}\limsup_n
 \E\max_\xi \left|h_{n,\xi}-
       \sum_{j\le k:\,\xi_j|_{\mathcal T_n}=\xi} c_j\right|^2=0 .
\end{equation}
The atoms are selected on $\mathcal I$ and missing entries have
zero amplitude.
\end{lemma}

\begin{proof}
First consider expectations in the fourth moment identity. For a finite
subgroup $V$ let $P_V$ denote conditional expectation onto its invariants.
Fourier expansion gives
\[
  \E\sum_{\xi}|h_{n,\xi}|^4
  =\E_{t\in\mathcal T_n}\|P_{\mathcal T_n}(h\overline{U_t h})\|_2^2 .
\]
Replacing the subgroup of the projection on the right by
$\mathcal T_l$, $l\le n$, increases this expression. The resulting
average is symmetric in the two subgroup arguments, by expanding
the parallelogram and changing variables. Thus its limit as $n$
increases is
\[
  \E_{t\in\mathcal T_l}\|\E[h\overline{U_t h}\mid\mathcal I]\|_2^2
   =\E\sum_{\xi\in\widehat{\mathcal T_l}}\nu([\xi])^2 .
\]
On the other hand the expression at $n$ is bounded below by the
analogous sum at $n$ by Jensen. The decreasing cylinder sums converge
to the sum of squares of the atoms, by the diagonal in the product
measure. This proves the expectation identity.

Use any measurable ordering of equal masses, for instance a fixed
Borel linear order on the compact space restricted to each finite
tie. For each selected atom the finite projections at its restrictions
give decreasing orthogonal projection ranges, since the selection
depends only on $\mathcal I$. The $L^2$ limit $c_j$ satisfies
$U_s c_j=\xi_j(s)c_j$ and
$|c_j|^2=\nu(\{\xi_j\})$ almost surely. Indeed its modulus is
invariant and the conditional square norms converge to this mass.
The same projection calculation removes the selected atoms from
the conditional spectral measure of $h-\sum_{j\le k}c_j$.
This residual still has all finite moments at fixed $k$. Applying
the expectation identity to it proves \eqref{affine:sup} by bounding
the squared maximum by the square root of the fourth sum.
For the first $k$ atoms the fourth sum converges in $L^1$ by eventual
separation of their restrictions and domination. The norm in $L^4$
of the remaining Fourier list, with counting measure on the list,
has arbitrarily small limit superior as $k$ increases. H\"older applied
to the difference of fourth powers now proves $L^1$ convergence
for $h$.
\end{proof}

\section{Intrinsic directions}

Let $P_0$ be another finite abelian group and let
$\Lambda=P_0^I$. Suppose that $g$ is a random finite positive measure
on $\Lambda$ with total mass in every finite $L^q$, and write $g_s=U_sg$.
Use increasing finite coordinate restrictions $\pi_n$ exhausting $I$.
Consider the following two tables with normalizer $N_n=|\mathcal T_n|$,
\[
 F_n(s,x)=g_s(\pi_n^{-1}x),\qquad
 f_n(s,l)=g_s(\{l\}),\qquad s\in\mathcal T_n .
\]
The label group in the second table is the countable group $L\le\Lambda$
generated by all atoms of all $g_s$, $s\in\mathcal T$. We may enlarge
$L$ by the corresponding groups of countably many other probes. It is
unchanged by time translations. Every finite collection of its elements
generates a finite group.

\begin{lemma}[Exact relations]
\label{affine:exact-relations}
For a fixed $k\ge1$ let $a_k(n,J)$ be
\[
 N_n^{1-2k}
 \sum_{\substack{s_i\in\mathcal T_n\\
                  s_1+\cdots+s_k=s_{k+1}+\cdots+s_{2k}}}
 \int \1_{\{l_1+\cdots+l_k=l_{k+1}+\cdots+l_{2k}\ \text{on }J\}}
                      \prod_{i=1}^{2k} g_{s_i}(dl_i).
\]
Then $\E[a_k(n,J_n)-a_k(n,I)]\to0$ for any increasing exhaustion
$J_n$ of the label coordinates. With $J=I$ the integral uses only
atoms.
\end{lemma}

\begin{proof}
The quantity decreases as $J$ increases. Its expectation decreases
also as the time subgroup increases. For finite $J$, Fourier inversion
expresses it as the mean over characters $\chi$ on $P_0^J$ of
$\sum_\xi \E |h_{n,\xi}|^{2k}$ with
$h=\int\chi(\pi_J l)g(dl)$. For a larger subgroup the Fourier
components above one $\xi$ are the Fourier coefficients on the
quotient of the translates of $h_{n,\xi}$ modulated by an extension
of $\xi$. Their $2k$th power sum is at most the $k$th power of their
square sum. Parseval followed by Jensen bounds this by the average
of $|U_s h_{n,\xi}|^{2k}$ over quotient representatives. Integration
proves monotonicity. The two increasing exhaustions therefore give
the same infimum as first taking $J=I$ and then increasing $n$.
For the last assertion condition on all but one label in turn,
since the last label is specified by the other labels.
\end{proof}

On a finite time window use only finite nonempty planes, even in
the countable label group.  For a plane $P$ write
$a_n(P)=\langle f_n,u_P\rangle$ when
working in the full countable label group. Use the same notation
with a superscript $\pi$ for $F_n$. The time index and vertical
order of a plane in a finite time window are
\[
 d_P=[\mathcal T_n:\operatorname{pr}_1\Delta P],\qquad
 w_P=|\Delta P\cap(\{0\}\oplus L)| ,
\]
with the label group replaced by $\pi_n\Lambda$ for the projected
table. In particular $|P|/N_n=w_P/d_P$. We shall call a coset
in $\mathcal T\oplus L$ with finite time index and finite vertical
order an intrinsic plane. Its restriction at $n$ means its
intersection with $\mathcal T_n\oplus L$. Eventually this is a
nonempty plane with the same $d_P,w_P$.

\begin{theorem}[Stabilization of the full lists]
\label{affine:intrinsic}
The maxima $\alpha(F_n)$ and $\alpha(f_n)$ converge in probability
and every finite $L^q$ to a common random $\alpha_\infty$.
For almost every $\theta\in(1/\sqrt2,1)$ there is on
$\{\alpha_\infty>0\}$ a finite list of intrinsic planes such that
with probability tending to one there the two near-maximal lists
are exactly its restrictions and their label projections, respectively.
All the individual scores converge in probability on these matchings.
The time indices and vertical orders agree exactly with their
intrinsic values with probability tending to one.

The lists are intrinsic under time translations and relabeling of
the coordinates. In particular the unordered list of directions
is time invariant. One may merge each parallel class into its
affine hull, repeating until all directions are distinct. The
same matching conclusion applies to the resulting planes and
their time indices and vertical orders.
\end{theorem}

\begin{proof}
The proof has three parts.

\smallskip
\noindent\emph{Localization in time.}
At a sample of the original space take a Haar character $\eta$ of
$L$. This is a measurable probability kernel. Enumerate the atoms
above each reciprocal integer mass in Borel order and then their
finite sums and differences. On any finite list the character
values are uniform subject to the group relations, by extension
of characters. These consistent prescriptions suffice on the
countable list, independently of its enumeration. Transport $\eta$
unchanged by time translations. On the resulting probability
space put
\[
             h=\sum_l \eta(l)g(\{l\}).
\]
Use \cref{affine:fourth} for this $h$. Denote the time eigencharacters
by $\xi_j(\eta)$ and their amplitudes at the sample by $c_j(\eta)$.
The original sample is suppressed. From every subsequence we may
pass to a further one along which almost surely on the original
space
\begin{equation}
 \label{affine:sample-bound}
 \lim_{k\to\infty}\limsup_n
 \int \max_\xi
 \left|h_{n,\xi}-
    \sum_{j\le k:\,\xi_j|_{\mathcal T_n}=\xi} c_j(\eta)\right|^2\,d\eta=0 .
\end{equation}
Indeed apply the $L^1$ fourth moment conclusion to each residual
after $k$ terms, integrate first in $\eta$, and take almost sure
subsequential convergence for every $k$. The limits of those
fourth sums decrease to zero. Also
$\int\sum_j|c_j(\eta)|^2\,d\eta<\infty$ almost surely. Along a
further subsequence the errors of \cref{affine:exact-relations}
tend to zero almost surely for every $k$. Assume also the almost
sure convergence of $\E_{s\in\mathcal T_n}g_s(\Lambda)^j$ for each
positive integer $j$, by reverse martingale convergence.

Fix a sample with these properties. A score bounded away from zero
in either table forces bounded $d_P,w_P$. In fact the size bounds
of \cref{affine:near-number} apply to any such score, and
\[
  a_n(P)(|P|/N_n)^{1/2}
    \le d_P^{-1/2}
        \big(\E_{s\in\mathcal T_n} g_s(\Lambda)^2\big)^{1/2}.
\]
For the countable group the supremum at a positive maximum is
attained. At fixed $n$ take a maximizing sequence
of constant size, and a subsequence converging on
each point. A nonempty pointwise limit of these cosets is a coset,
since it is closed under $x-y+z$. The mass on the cosets converges
to that of the limit by summability. Thus the limit is nonempty
and cannot have lost any cardinality, as normalization would
otherwise improve the supremum.

Take any sequence of planes $P_n$ of the unprojected table with
scores bounded below by a positive constant. Pass to a subsequence
with $d_{P_n}=d$, $w_{P_n}=w$ fixed and with $\Delta_n=\Delta P_n$
and its time projection converging on each point to subgroups
$D$ and $V$ respectively. The index of $V$ in $\mathcal T$ is at
most $d$ by testing finite lists of representatives. We claim that
$\operatorname{pr}_1 D$ has finite index in $V$.

The score is the $\eta$-integral of the time scalar product of
$U_s h$ with
\[
       (d/w)^{1/2}\sum_{l:(s,l)\in P_n}\eta(l).
\]
If $\eta$ is nontrivial on the vertical group the latter vanishes.
Otherwise its time Fourier coefficients have modulus $\sqrt{w/d}$
at exactly the $d$ characters $\xi$ satisfying
\begin{equation}
 \label{affine:compatible}
           \eta(l)=\xi(t)\qquad ((t,l)\in\Delta_n),
\end{equation}
and vanish elsewhere. This follows by summing on the time
projection, using character extension. Thus \eqref{affine:sample-bound}
lets us keep just a fixed sufficiently long list of the $c_j$ with
arbitrarily small limiting error.

If the claimed index were infinite, take $b$ elements $t_i$ of $V$
in different cosets of $\operatorname{pr}_1 D$. For large $n$ choose
lifts $(t_i,l_{ni})\in\Delta_n$. Every difference $l_{ni}-l_{nj}$
for $i\ne j$ leaves every finite subset of $L$, by the pointwise
convergence to $D$. For each one of the fixed eigencharacters
$\xi_j(\eta)$, extended arbitrarily on its absence,
\[
 \int\left|b^{-1}\sum_{i=1}^b
             \eta(l_{ni})\overline{\xi_j(\eta)(t_i)}\right|^2d\eta
             \longrightarrow b^{-1}.
\]
Indeed every cross term is a Fourier coefficient of a fixed
bounded function at an escaping character and tends to zero by
Bessel's inequality. The integrand equals one on compatibility
\eqref{affine:compatible}. Letting $b$ grow shows that the
contribution of $c_j$ tends to zero by Cauchy--Schwarz. This
contradicts the positive lower bound, proving the claim. The
vertical order of $D$ is at most $w$.

\smallskip
\noindent\emph{Exact stabilization before label projection.}
For each $\eta$ let $R_D(\eta)$ consist of the time characters $\xi$
with $\eta(l)=\xi(t)$ for all $(t,l)\in D$. There are at most
$[\mathcal T:\operatorname{pr}_1D]$ such characters. Define
\[
     b_D(s,l)=\int \overline{\eta(l)}
       \sum_{j:\,\xi_j(\eta)\in R_D(\eta)}
                     \xi_j(\eta)(s)c_j(\eta)\,d\eta .
\]
Only present eigencharacters are summed. This function is constant
on $D$-cosets. As a function on $(\mathcal T\oplus L)/D$ it is
square summable. Indeed for a fixed $s$ use Parseval in $\eta$
and the uniform bound on the number of summands, and then use
finitely many $s$ representing the time quotient.

For the sequence above we have
\begin{equation}
 \label{affine:bD}
              a_n(P_n)=\langle b_D,u_{P_n}\rangle_n+o(1),
\end{equation}
where the right side restricts the time and uses our usual
normalization. The same conclusion holds for any sequence with
bounded time indices and vertical orders whose directions eventually
contain each fixed element of $D$. To see this use first the finite
list in \eqref{affine:sample-bound}. At every $\eta$ a fixed
$\xi_j(\eta)$ outside $R_D(\eta)$ eventually fails
\eqref{affine:compatible}, so its contribution tends to zero by
domination. The retained part on $R_D$ gives the displayed scalar
product by Fourier inversion. Truncating the sum defining $b_D$
costs arbitrarily little uniformly in $n$, by its square summability
estimate applied to the amplitude tails. In particular the score
of each fixed intrinsic plane has a limit computed by this formula
with its own direction. For restrictions of fixed cosets of $D$
the formula shows that $b_D$ is nonnegative.

Suppose further that the scores of $P_n$ exceed
$\theta_0\alpha(f_n)$ for some $\theta_0>1/\sqrt2$. Put
$D_n=D\cap(\mathcal T_n\oplus L)$. Averaging $u_{P_n}$ over $D_n$
divides its norm by the square root of
$h_n=[D_n:D_n\cap\Delta_n]$. Thus $h_n$ is bounded by
\eqref{affine:bD}, since the normalized $L^2$ norms of the
restricted $b_D$ are bounded. The plane $P_n+D_n$ still has
bounded time index and vertical order. By constancy of $b_D$
on $D_n$-cosets its score is $\sqrt{h_n}\,a_n(P_n)+o(1)$.
Consequently $h_n=1$ eventually.

The images of $P_n$ in $(\mathcal T\oplus L)/D$ now have bounded
cardinality. Pass to constant cardinality and a pointwise limit.
Square summability and the positive scores imply that this limit
is nonempty. It is a coset, and its cardinality divides the fixed
cardinality, by eventual inclusion of its finite direction in
the direction of each image. If there were any loss, the lift
of this limiting coset would improve the limiting score by a
factor at least $\sqrt2$, since the contribution of the escaping
cosets tends to zero in \eqref{affine:bD}. This is impossible.
Thus eventually $P_n$ is exactly the restriction of a fixed
intrinsic plane.

It follows that the maxima converge to the supremum of the limiting
scores of all fixed intrinsic planes. Each such plane gives a lower
bound, and any positive subsequential upper limit is attained by
the preceding argument for maximizers. At a positive limit there
are only finitely many intrinsic planes of score above any fixed
factor $\theta_0>1/\sqrt2$ of this supremum. Indeed one can test any
finite list on sufficiently large windows and apply
\cref{affine:near-number} with a slightly smaller factor. Distinct
planes are distinguished on some fixed finite set. Sequential
stabilization therefore gives exact matching of the full lists
at every factor above $1/\sqrt2$ avoiding the countably many
limiting score ratios.

\smallskip
\noindent\emph{Passing to finite label prefixes.}
For a cell $z=(s,x)$ of $F_n$ keep just the largest mass of an
actual atom above $x$, of weight $b_z$, and denote a chosen lift
by $L(z)=(s,l)$. Use weight zero if there is no atom. The sum
of the squares of the individual masses in the cell is at most
$b_z F_n(z)$. Hence $N_n^{-1}\sum_z(F_n(z)-b_z)^2\to0$ by
\cref{affine:exact-relations} for $k=1$. Also
$\alpha(F_n)\ge\alpha(f_n)$ by projecting planes.

Take projected planes $P_n$ with
$a_n^\pi(P_n)>\theta_0\alpha(F_n)$ and scores bounded below,
where $\theta_0>1/\sqrt2$. On each $P_n$ use the probability
$\lambda$ proportional to the $b_z$. Its density relative to
uniform probability is bounded in $L^2$ by the score and size
bounds. Its mass on a coset of a proper subgroup of $\Delta P_n$
is at most $(\sqrt2\theta_0)^{-1}+o(1)$, by testing the normalized
indicator of that coset. The nontrivial Fourier coefficients
after translating to $\Delta P_n$ therefore have modulus at
most some $\rho<1$, by the exponent bound. Fix $k$ so large that
the $k$-fold and $2k$-fold convolution densities lie between
$1/2$ and $2$ on the corresponding cosets. This is possible by
Fourier inversion, bounding the sum of nonconstant $k$th powers
in absolute value by $\rho^{k-2}$ times the square sum.

For two independent sums of $k$ such samples the probability
of agreeing after projection while disagreeing in the sum of
lifts is $o(1/N_n)$. Indeed divide the false-relation bound of
\cref{affine:exact-relations} by the $2k$th power of the total
$b$-weight on $P_n$, which is $\gg N_n^{2k}$. Since each sum
has probability comparable to $1/N_n$, the conditional law of
the lifted sum given the projected sum has mean collision probability
tending to one. Choose the modal value $B_k(x)$ at each sum $x$.
Use also $B_{2k}$. For independent uniform $x,y$ in the coset
of $k$-fold sums,
\[
              B_k(x)+B_k(y)=B_{2k}(x+y)
\]
with probability tending to one, using the density lower bounds.

After translating the domain to $\Delta P_n$ this implies agreement
of $B_k$ with an affine map outside a proportion $o(1)$. In detail,
compare the identities at $(x+d,y)$ and $(x,y+d)$. For each fixed
$d$ the two independent $d$-differences of $B_k$ agree with probability
$1-o(1)$, uniformly in $d$. Each difference is therefore a fixed
value $R(d)$ except on $o(1)$ of the inputs. Intersecting the three
good sets for $d,d'$ and $d+d'$ gives additivity of $R$. Subtract
$R$ and average over $d$ to obtain constancy outside a set of
proportion $o(1)$. Also $(\operatorname{id},\pi_n)R(d)=d$,
since the chosen lifts have the stated projections.

For $k$ independent $\lambda$-samples, their lifted sum consequently
agrees with the corresponding affine expression with probability
$1-o(1)$, using now the upper density bound. Conditioning on the last
$k-1$ samples proves that $L(z)-R(z-z_0)$ is constant with
$\lambda$-probability $1-o(1)$ for any fixed $z_0\in P_n$.
The resulting graph over $P_n$ is a genuine plane in the countable
label group of equal size and score at least $a_n^\pi(P_n)-o(1)$.
Applying this to maximizers proves convergence of both maxima to
the same value.

Each projected plane above the desired factor therefore lifts
to a member of the finite intrinsic list for a slightly smaller
factor. Projection on labels is eventually injective on the
vertical subgroup of each such plane. Distinct members remain
distinct eventually, by testing a single time at which their
finite fibers differ. Their projected scores converge to the
same limits as their unprojected scores whenever those limits
exceed the smaller factor times the maximum. Indeed any strict
increase in the limit would permit the lifting argument again,
and the resulting intrinsic plane must be the same one. This
proves the projected assertion away from the threshold ties.

We clarify the measurability and the subsequence statements.
The intrinsic score of any plane is computed using its direction
and the fixed eigencomponents, independently of the exhaustion
or good subsequence. At a fixed sample the argument applies to
every sequence of finite planes, so all the comparisons defining
the supremum on the countable ambient group hold simultaneously.
A measurable version of the positive limiting maximum is obtained
along any one good subsequence. For the lists, enumerate
$\mathcal T\oplus L$ measurably and code a coset by its indicator
on that enumeration. Along a good subsequence all lists at strict
thresholds in the indicated countable-label construction converge
as finite unordered sets of codes with the product metric, with
the correct eventual multiplicity, and with their scores. One
can first do this at a countable dense set of thresholds avoiding
ties almost surely. To justify the latter choice without a
measurability assumption on the set of intrinsic cosets, the
ordered finite score lists above any smaller fixed factor have
only finitely many possible limit values at each positive sample,
by sequential stabilization and the list bound. The set of
these limit values can be read by countably many subsequential
tests on the ordered finite scores. Fubini gives the claimed
choice of thresholds. The measurable limits agree on all good
subsequences by the intrinsic score formula. This proves convergence
in probability and the exact matching assertion by the subsequence
criterion. The uniform moment bounds on the total mass give
convergence of the maxima in every finite $L^q$.

Time translation shifts the plane itself and preserves its
direction, by using time windows eventually containing the shift.
The same intrinsic formula is covariant under spatial relabeling.
Finally parallel equality or inequality is eventually seen on
the finite restrictions by testing fixed finite fibers, and a
parallel hull adds only the subgroup generated by a finite list
of offset differences. These use fixed time representatives on
each sample and enlarge the vertical group by at most a finite
factor. The operation commutes eventually with restriction and
projection. Each nontrivial round decreases the length of the
list. This proves the last assertion.
\end{proof}

\section{Changing a table by Boolean masks}

We need the full list at each charge of a mask, including its
actual affine offsets. This will also give a common identification
of the different lists. In this section $V$ is a finite set of
row indices. Write $W\subset V$ for a set on which the masks have
full sampling freedom. Both $V$ and $W$ grow to exhaust $I$. The
time group is $T^V$ of order $N$ and the label group is $P_0^V$,
where $T$ and $P_0$ are fixed. For a plane $P$ put
$\sigma(P)=|P|/N$.

Take an independent random matrix $H$ of $m$ Boolean columns with
rows indexed by $V$ and $m$ fixed. Its rows are independent.
On $W$ the probabilities of the zero row and each coordinate
unit row are bounded below by positive constants. Outside $W$
arbitrary independent row laws are allowed. The columns induce
maps on the corresponding powers of any abelian group. Except
with probability tending to zero, every unit row occurs and
$H$ has a left inverse over the integers. For $y\in P_0^m$
the compressed table is
\begin{equation}
 \label{affine:compression}
          F_{H,y}(s\bmod HT^m,l)
      =\sum_{u\in T^m} F(s+Hu,l),\qquad H^{\mathsf t}l=y .
\end{equation}
Use $N/|T|^m$ as normalizer. The label set is a torsor, identified
with a group by any choice of origin. Write $P_{H,y}$ for the image
of the slice of $P$ under the same operations, and put
\[
                \kappa=|T|^m/|P_0|^m.
\]

\begin{theorem}[List transport]
\label{affine:transport}
Let $F=F_n$ of \cref{affine:intrinsic} at $V$. Assume $T\ne0$.
For every $0\ne u\in T$ the conditional measure
$\E[g\mid\mathcal I_u]$ is diffuse, where $\mathcal I_u$ denotes
invariance under $\langle u\rangle^{(I)}$. Also assume that every
nontrivial character image of $\E[g\mid\mathcal I]$ is diffuse,
where the character is applied coordinatewise on the labels.
Then
\[
                  \alpha(F_{H,y})=\sqrt\kappa\,\alpha(F)+o_{\Prob}(1)
\]
and for almost every $\theta\in(1/\sqrt2,1)$, with probability
tending to one on $\{\alpha_\infty>0\}$,
\[
          \mathcal L_\theta(F_{H,y})
                =\{P_{H,y}:P\in\mathcal L_\theta(F)\}.
\]
The correspondence holds simultaneously for all $y$, is bijective
and multiplies size ratios $\sigma$ by $\kappa$. It preserves
parallelism and is compatible with parallel hull merging.
For every direction on the list, including after merging,
the charge map is onto and projection on the time quotient is
injective on the zero-charge slice. These latter conclusions hold
also for a fixed joint family of independent mask lists.
\end{theorem}

\begin{proof}
We give the deterministic estimates used in the proof. Put
$G(s)=\sum_l F(s,l)$. Along a subsequence we can suppose on a given
sample that $\E_sG(s)^4$ stays bounded and that
\begin{align}
 \max_x \E_s\sum_{l:\,\chi(l)|_W=x} F(s,l)&\longrightarrow0
                    &&(1\ne\chi\in\widehat{P_0}),\label{affine:thin-label}\\
 \E_s\max_l \E_{v\in\langle u\rangle^W} F(s+v,l)&\longrightarrow0
                    &&(0\ne u\in T).\label{affine:thin-time}
\end{align}
Indeed for the first assertion dominate by the version retaining
only a fixed label prefix inside $W$, use the mean ergodic theorem
at the finitely many cylinders and then increase the prefix. The
largest cylinder mass of a diffuse finite measure tends to zero.
For the second, after the same fixed-prefix domination, taking
expectations removes the outer translate. The inner averages
converge to the corresponding invariant projections. Both bounds
therefore vanish in $L^1$, permitting almost sure subsequential use.

Consider sequences of planes of size ratios bounded above and
away from zero. Call a sequence regular here if the time index
stays bounded and
\begin{enumerate}[label=(\roman*)]
\item for each nontrivial $\chi$, the image of its label direction
under $l\mapsto\chi(l)|_W$ has order tending to infinity,
\item for each nonzero $u\in T$, the subgroup
$\{v\in\langle u\rangle^W:(v,0)\in\Delta P\}$ has index in
$\langle u\rangle^W$ tending to infinity.
\end{enumerate}
On a subsequence on which each tested index or order is bounded
or diverges, failure of any requirement implies vanishing score
against $F$. The time-index assertion follows from the second
moment of $G$, and (i) from \eqref{affine:thin-label}. For (ii),
on any fixed coset of $\langle u\rangle^W$ in the time group only
a bounded number of labels can occur if the indicated index is
bounded. This uses the bounded time index and hence bounded
vertical order already established. Now apply
\eqref{affine:thin-time}. Every sequence of planes at bounded
direction distance from a regular sequence is regular, since
intersection of directions changes these orders and indices by
at most bounded factors.

For every $\varepsilon>0$, after further subsequence selection,
there is an approximation
\begin{equation}
 \label{affine:plane-approx}
               F=\sum_{i=1}^{b} c_i u_{P_i}+r,\qquad
               \limsup\|r\|_+\le\varepsilon ,
\end{equation}
with $b$ fixed, the $c_i$ bounded and all $P_i$ regular.
Here is a finite energy argument. At any step take the orthogonal
projection of $F$ onto the space of functions constant on the
atoms of the already chosen planes within their union and zero
outside. This projection has $L^1,L^4$ norms bounded by those of
$F$. Along a subsequence discard in the projection the atoms of
vanishing measure, at cost $o(1)$ in $L^2$. On the others its
coefficients are bounded. Inclusion-exclusion expresses it, up
to this same negligible error, by a bounded sum of unit indicators
of intersections of positive limiting measure. These intersections
are regular by the bounded direction distance observation.
If the additive norm of the residual has limit superior greater
than $\varepsilon$, \cref{affine:plus-inverse} gives on a subsequence
another plane of comparable size with absolute residual correlation
bounded below by a constant depending only on the moment bounds,
$\varepsilon,e$. This plane must be regular after passage to a
subsequence. Otherwise its correlation with $F$ vanishes and its
direction distances from the preceding regular planes diverge,
so its correlation with the projection vanishes also. Adjoining
the plane increases the squared norm of the projection by at
least the square of the fixed lower bound, since the new space
contains the unit indicator. Thus finitely many steps suffice.
The final negligible $L^2$ errors have bounded $L^1$ norm and
so are negligible in additive norm by \eqref{affine:plus}.

We record three compression estimates.
First, for a regular sequence of directions the map to label
charges is onto with probability tending to one. If not, some
nontrivial character $(\chi_j)$ of $P_0^m$ annihilates the image.
Take $j$ with $\chi_j\ne1$. The coordinate evaluations of
$\chi_j(l)$ on $W$ generate a character group of order tending
to infinity by (i) and finite duality. Hence one can select an
ordered list of lengths tending to infinity where each character
is outside the group generated by its predecessors. Indeed the
order increases by a factor at most $e$ at each step. Reveal at
those rows whether the mask row is zero or the $j$th coordinate
unit, and in all other cases reveal it completely. With probability
tending to one a growing sublist of independent two-choice rows
remains. For a sum of these row contributions to have a prescribed
value, expose them in reverse order. At each step at most one
choice works modulo the earlier subgroup and its probability is
bounded away from one. This proves the assertion by a finite union
bound. The identical argument using the images of coordinate
increments $u$ modulo the pure time subgroup in (ii) excludes
any nonzero $(Hv,0)\in\Delta P$ with $v\in T^m$. Thus the specified
time projection is injective and
\begin{equation}
 \label{affine:indicator-scale}
      \sigma(P_{H,y})=\kappa\sigma(P),\qquad
      (u_P)_{H,y}=\sqrt\kappa\,u_{P_{H,y}} .
\end{equation}

Second, for every signed residual,
\begin{equation}
          \|r_{H,y}\|_+\le |T|^m\|r\|_+ .
          \label{affine:compressed-plus}
\end{equation}
Indeed the Fourier coefficient at a time character annihilating
$HT^m$ and a label character modulo the image of $H$ is, up to
a unit phase, $\kappa$ times the sum of the $|P_0|^m$ corresponding
original coefficients multiplied by charge characters of $y$.
This follows by expanding the indicator of $H^{\mathsf t}l=y$.
Apply H\"older to each sum, observing that the normalizing factor
in the Fourier fourth sum increases by $|P_0|^m$.
The fourth moment bound on the time marginal of $F_{H,y}$ is
also uniform for fixed $m$, by comparison with the sum of the
$|T|^m$ translates of $G$.

Third, split the finite list of \eqref{affine:plane-approx} into
classes of bounded direction distance, passing to a subsequence
where every other distance diverges. For a class let $B$ be its
affine hull and $K$ the intersection of its direction subgroups.
They have size comparable to $N$ and regular directions. In fact
$K$ has bounded index in each direction and the hull adds only
a bounded number of bounded-order generators to the sum of the
directions. All the preceding charge and injectivity conclusions
thus hold simultaneously on these hulls and cores. There is a
natural affine isomorphism
\begin{equation}
          B/K\ \longrightarrow\ B_{H,y}/K_{H,0}.
          \label{affine:quotient-iso}
\end{equation}
Every $K$-coset meets the prescribed charge slice, and injectivity
in the direction of $B$ proves the assertion. Relative sizes
and inner products of unit indicators are therefore preserved
for all planes between the core and the hull. Directions at
diverging distance in distinct classes remain so, since the
charge restriction and quotient change their distance by a
bounded amount at fixed $m$. For instance intersecting both
directions with the kernel of the charge map costs bounded index
in each, and lifting from the quotient adds at most the size of
its kernel as an index factor.

We now justify that these finite quotients suffice at every
strict near-maximum. Fix $\delta>0$ and $\theta_0>1/\sqrt2$.
In either table consider a plane $R$ of score at least $\delta$
and at least $\theta_0$ times the applicable maximum.
Choose the approximation error in \eqref{affine:plane-approx}
sufficiently small in terms of $\delta,\theta_0,m$ and the
moment bounds. All such $R$ have size ratios bounded above and
away from zero independently of the approximation. By
\eqref{affine:plus} and \eqref{affine:compressed-plus} their
correlation with the residual is small. Hence $R$ has bounded
direction distance from an approximating plane, and meets one
in that class, using \eqref{affine:indicator-scale} in the
compressed table. Contributions from other classes are $o(1)$.
These assertions are uniform over $R$ for the fixed approximation,
since its length and coefficients are bounded.

In the appropriate table, use $B,K$ for the corresponding hull
and core. Intersect $R$ first with $B$, writing
$t=|R\cap B|/|R|$. For the approximation restricted to the class,
the score on $R$ is $\sqrt t$ times the score on $R\cap B$.
The errors on the two tests are bounded by a constant times
$\varepsilon$ plus $o(1)$, with the constant independent of
the approximation. Indeed on the second test the factor $\sqrt t$
multiplies the bound involving $t^{-1/4}$ in \eqref{affine:plus}.
Other classes have negligible contribution also on the intersection
since its direction stays at bounded distance within the chosen
class. If $t<1$ we have $t\le1/2$, contrary to the near-maximum
assumption for small enough error. Thus $R\subset B$. Similarly
the approximation on $B$ is constant on $K$-cosets. Passing from
$R$ to $R+K$ would give the same contradiction unless
$K\subset\Delta R$.

By \eqref{affine:quotient-iso} every such plane has a counterpart
in the other table. Their scores are in the ratio $\sqrt\kappa$
up to $O(\varepsilon)+o(1)$ additive error with the same uniformity.
This follows by testing \eqref{affine:plane-approx} in both tables,
using \eqref{affine:indicator-scale} and the preserved inner
products. Either maximum bounded away from zero can now be compared
to the other, first by mapping its maximizer across, then in the
reverse direction. Letting $\varepsilon$ decrease proves the
maximum assertion, including when one limiting maximum is zero.
For a fixed factor $\theta>\theta_0$ off the intrinsic score ties,
\cref{affine:intrinsic} gives a positive gap in the original table
around that threshold on every sample of positive limiting maximum.
One can use a slightly smaller factor still above $1/\sqrt2$ to
see this for the entire neighboring list. The two-way comparison
then gives the exact correspondence of the lists. Within each
finite diagram the correspondence preserves parallelism, hulls
and size ratios as claimed, by \eqref{affine:quotient-iso}.
This also holds after any further parallel merging since these
operations take place inside each diagram. All estimates use only
a fixed number of classes and masks at each fixed error.
The deterministic subsequence arguments apply along a further
subsequence of every sequence at almost every initial sample,
with conditional success probability tending to one over the
masks. Bounded convergence gives the stated probability assertions.
\end{proof}

% --- affine3 ---
\chapter[Choosing a time axis]{Choosing a time axis and a positive list}
\label{affine:orientation}

We apply the preceding two chapters to the case of positive affine
energy in the harmonic construction.  We shall use the Fourier
transform between two axes just once, to choose the larger of the
two groups as the frequency group.  Subsequently we work with a
single positive table.

\section{The harmonic input}

Here are the hypotheses used in this branch.  To distinguish the
original groups from the ordered pair chosen later, denote them
temporarily by \(A_0\le G\), \(S_0=G/A_0\), both nonzero.  Put
\[
 Q_0=\widehat A_0,\quad C_0=\widehat S_0,\quad
 F=A_0\oplus S_0,\quad \widehat F=Q_0\oplus C_0 .
\]
Use powers of groups over the shifted \(r\)-rows \(I\), direct sums
for the shifts and products for their characters.  Write
\(\mathcal I_B\) for the invariant field of the shifts by a subgroup
\(B\) on all rows of \(I\).  On the original system use
\[
  g^0=M_{C_0}^{\,i}P_{D_{C_0}\cap\mathcal I_{A_0}}\nu^0,
                \qquad i\ge1 ,
\]
where \(\nu^0\) is the conditional \(A_0\)-spectral measure of the
original probe \(f_0\).  In this formula \(M_{C_0}\) and \(D_{C_0}\)
use the original free ordinary background.  This is a positive random measure on
\(Q_0^I\) with total mass in every finite \(L^q\).  On the extension
by a Haar character of the countable group of labels, use
\begin{equation}\label{affine:harmonic}
               h=\sum_l\eta(l)g^0(\{l\}).
\end{equation}
The genuine harmonic action is denoted by \(U\).  An \(A_0\)-shift
multiplies the character at \(l\) by the evaluation of \(l\), and
an \(S_0\)-shift translates the masses with the character unchanged.
As in Chapter~\ref{affine:tables} the group can include all the
labels of countably many other translates and settings.  Use
\(O^+\) for the active sites of Chapter~\ref{affine:adaptive-chapter},
\(\mathcal V\) for its additional set \(V\), and \(V\) below for
a finite window in \(I\).  In the table calculations ordinary
rows are the shifted rows in the block interiors, excluding
any blocks subsequently used as permanent reserves.  Take
exhaustions by whole blocks.  All fresh comparison operations use
the separate pool \(O\), and all windows of shifts use \(I\).
The geometry uses only permutations within blocks, permutations
of identical blocks and permutations of \(O\).  Old parameter
restrictions themselves will be taken inside \(\mathcal V\).

For each orientation \((A,S)=(A_0,S_0)\) or \((S_0,A_0)\) put
\(Q=\widehat A,\ C=\widehat S\).  Use the following conclusions of
the harmonic and comparison constructions.
\begin{enumerate}[label=(\alph*)]
\item The original \(g^0\) projected onto the invariants of any
nonzero cyclic time subgroup in \(S_0\) is diffuse.  So is every
nontrivial coordinatewise character image of
\(P_{\mathcal I_{S_0}}g^0\).  These time projections are on
\(A_0\)-invariant data.
\item On a disjoint finite reserve of rows the sum of successful full
frequency cuts of \(h\) approximates \(h\) arbitrarily well in
\(L^2\).  For an individual successful cut \(f\) keep its permanent
pins and the shifted rows on all remaining blocks.  Put
\[
  \nu_A([\lambda])=P_{\mathcal I_A}|P^{A,V}_\lambda f|^2,\qquad
  g=P_{D_C}\nu_A=P_{D_C\cap\mathcal I_A}\nu_A ,
                    \qquad \lambda\in Q^V ,
\]
where \(V\) is a finite row window and \(P^{A,V}_\lambda\) is the
finite frequency projection.  The pin fields \(D_C\) impose the
comparisons with charges in \(C\), including the neutral comparisons,
and \(D=D_{\widehat F}\) is the common full pin field.  For this
new pin list all \(D_L\) use the increasing zero background on
ordinary rows of \(I\), called \(D_L^\circ\) in
Lemma~\ref{lem:star}.  Write \(D_L^{\rm free}\) when no ordinary
background is imposed.  The full finite frequency cuts of \(f\)
belong to the free fields \(\mathcal A_Y\) of that lemma.
We have the pin compensation and stable comparison properties of
Lemmas~\ref{lem:star}, \ref{lem:local-range} and
\ref{lem:zero-extension} for these cuts and the finite masks below.
\item For each \(0\ne u\in S\) and each \(0\ne b\in Q\) all
nontrivial coordinatewise character images of
\begin{equation}\label{affine:diffuseness}
             P_{\mathcal I_{\langle u\rangle}}g,\qquad
             P_{D_{C+\langle b\rangle}}g
\end{equation}
are diffuse.  Equivalently one can use vanishing expected sums of
squared cylinder masses on exhausting prefixes.  The larger pin
field in \eqref{affine:diffuseness} uses the same increasing zero
convention.  Here we need the marked assertion of
Lemma~\ref{lem:posterior-diffuse} on the cylinders, with common
zeros on the marked rows.  A claim only for the free background
on the cylinders would not suffice.
\item The ordinary trajectory and exterior hypotheses of
Chapter~\ref{affine:adaptive-chapter} hold on the harmonic system,
with one-word sampling as detailed below.  The unmarked probe
\(f_0\) is a fixed finite linear combination of conditional
means of \(Y\)-tests of original responses sampled by the
given kernels at allowed common settings.  These are the
kernels of the block construction, sampling entire charts with
law \(\mu\) at each word.  Each intertwines the raw choices on
\(\mathcal V\) as in \eqref{affine:kernel}.  Here \(Y\) is one
response coordinate in all finite \(L^q(\mu)\).  We use the strict product conclusion
of Lemma~\ref{lem:strict-product}, in the separate-support form of
Lemma~\ref{compact:strict-gated}, on the harmonic approximation to
\(f\) with the permanent pins.  The same ordinary and marked
comparison hypotheses hold with each old finite setting fixed and
an infinite fresh family disjoint from its sites.
\end{enumerate}

The energy to be excluded is
\begin{equation}\label{affine:positive}
 \limsup_{V\uparrow I}\E\|F^0_V\|_+^4>0,\qquad
 F^0_V(s,\lambda)=U_s g^0([\lambda]),
       \quad (s,\lambda)\in S_0^V\times Q_0^V ,
\end{equation}
with normalizer \(|S_0^V|\).  Here and below a single increasing
exhaustion suffices.

\begin{theorem}\label{affine:exclude}
Under \textup{(a)--(d)} the positive energy
\eqref{affine:positive} is impossible.
\end{theorem}

The proof occupies this and the next chapters.  We start with the
sampling, so that all transfers to the old response use the same
kernel.

\section{One kernel for the entire chart}

Let \(R_0=M_{C_0}^{\,i}P_{D_{C_0}\cap\mathcal I_{A_0}}\) on the
original system.  It is a probability-preserving Markov kernel by
the comparison construction and
\(g^0(\mathrm{total})=R_0|f_0|^2\).  To sample from the harmonic
state first use a uniform translation on the reserve, then \(R_0\)
ignoring \(\eta\), and then a common choice of a term of \(f_0\)
with probabilities proportional to the absolute coefficients.
Finally sample the original response by the kernel of that term.
Write \(K\) for this sampling, using the same choices on the entire
chart.  In particular the choice among the finitely many original
responses is independent of the state.  It preserves the response constraints and law.  At each
old setting \(w\), with \(f_w\) the corresponding copy of \(f\),
\begin{equation}\label{affine:jensen}
           |f_w|^2\le C_0' K[|Y(X_w)|^4],\qquad
           |f_w|^4\le (C_0')^2 K[|Y(X_w)|^8].
\end{equation}
Indeed the absolute value of a normalized frequency cut is bounded
by the average of the absolute translates, and
\(|h|\le R_0|f_0|^2\).  Apply Jensen to the common choices.  One
can take \(C_0'\) equal to the fourth power of the sum of the
absolute coefficients.

The kernel requirement is \eqref{affine:kernel}, including fresh
settings on \(\mathcal V\) with any fixed \(w\) already in the
response test.  It holds by the assumption on the last kernels
and commutation of all preceding factors with finite raw changes
and multiplication by input indicators.  The old physical
settings on \(\mathcal V\) act on the source leaving the Haar
character unchanged.  Earlier auxiliary entries are kept as
actual settings, with their allowed offsets.  We never shift a
new block offset on \(\mathcal V\) to obtain an old word.  In
particular the proof does not require a group action on the
sampled response compatible with shifts on \(I\).  Each sampled
chart obeys the original constraints even if the joint tuple of
the different candidate responses does not have an extreme law.

We specify the restricted mixed system used in
Chapter~\ref{affine:adaptive-chapter}.  Retain the raw inputs,
the physical offsets modulo \(A_0\), and the transcripts and
Haar evaluations on all atoms of the
measures used in \eqref{affine:harmonic} at the available changes,
including raw changes, physical shifts in \(I\), and the extra
observations of the transferred finite blocks.  Include their
ordinary label restrictions and, on adjoining eligible whole
blocks in \(\mathcal V\) at zero offset, their readings on these
blocks.  These readings are intrinsic by Lemma~\ref{lem:germ-reading}.
The restriction of a Haar character to the subgroup generated
by any countable sublist has Haar law conditionally on the
original system.  For a fixed list of settings on the marks the
underlying trajectory on adding the blocks has the required
conditional law by Lemma~\ref{lem:mixed}, using the complete
contacts of Chapter~\ref{affine:adaptive-chapter}.  The additive
relations of its labels agree before and after the adjunction
by Lemma~\ref{lem:germ-reading}.  Hence the Haar evaluations
also have the required joint law.  This holds with further
binary changes at the added sites.  The translated harmonic
probes on the transferred blocks are available as readings on
this event.  In particular one can compare a cylinder with finite
marks to its version on the enlarged pool with those same
observations on the marks.  No simultaneous extension of a
character evaluation at an ineligible row is required.  This gives
the restriction property in hypothesis \textup{(ii)} of
Chapter~\ref{affine:adaptive-chapter}, as in the finite distribution
argument of Lemma~\ref{lem:mixed-harmonic}.

Inside this mixed system the active factor \(\mathcal L\)
of that chapter need use only the stable trajectory of
\(h\), with raw inputs and quotient offsets.  Indeed the
frequency cuts, invariant averages and comparison projections
defining \(f,\nu_A,g\) preserve it by stability and
Lemma~\ref{lem:bypass}.  Thus the generated low hypotheses
in \textup{(i)} there are only needed for this active factor.
The additional observations on the mixed system serve for
the transfers.

All these records are invariant under the original physical
\(A_0\) shifts, which fix the Haar character.  Consequently,
for any finite list of blocks, conditioning the offsets to be
zero modulo \(A_0\) gives exactly their law at original offset
zero.  The shifts on this list permute the offsets of that
fiber transitively.  The quotient offset event belongs to
every comparison field.  In particular the conditioned
transfers of Chapter~\ref{affine:adaptive-chapter} work on
this restricted system.  We can average \(K\) over the retained
trajectory, as in that chapter.  The inequalities
\eqref{affine:jensen} persist since their left sides are
retained.

For earlier equalities \(R_\alpha\), the physical probes
at every fixed translate inherit the identities of \(Y\)
off the marks of the translate by \eqref{eq:link-mean} and
commutation with the prescribed changes.  The cylinder
masses of the transcripts inherit them by commutation of
the spectral cuts, invariant averages and comparison
operators.  This includes the extra readings on eligible
blocks off the switch, by the corresponding finite block
calculation.  Thus the lists of atoms and their masses
agree under either forcing, and so do the Haar evaluations
since the switch leaves the character fixed.  For instance
one may take sums over each rational mass threshold and
finite cylinder, as in Chapter~\ref{core:germs}.  These
generators obey precisely the earlier equalities required
in Chapter~\ref{affine:adaptive-chapter}.

We shall need the uniform bound
\begin{equation}\label{affine:public-bound}
 P_D g(\mathrm{total})=P_{D\cap\mathcal I_A}|f|^2
                        \le C_0'\mu(|Y|^4)\quad\text{a.s.}
\end{equation}
In fact \(B=P_{D\cap\mathcal I_A}|f|^2\) is lower measurable.
Here \(P_{\mathcal I_A}|f|^2\) is unmarked off the permanent sites, so
\(B=P_{D^{\rm free}_{\widehat F}\cap\mathcal I_A}|f|^2\)
by Lemma~\ref{lem:zero-extension}.  Apply the last assertion of
Lemma~\ref{compact:strict-gated} first to the same reserve
projection of a bounded spectral cutoff in the harmonic construction.
All pin charges in \(\widehat F\) are used in both slots and the
difference of the derivatives annihilates \(A\).  The group order
after substitution and elimination is at most
\[
           \frac{|F|^2}{|\widehat F||A|}=\frac{|F|}{|A|}<|F|.
\]
Stable lower measurability passes to the \(L^1\) limit of the
projected squares since the cutoff inputs converge in \(L^2\).
Consequently the sampled response conditionally on \(B\) has
law \(\mu\) by lower alignment and extremality, as at the end
of the conditional-law proof in Theorem~\ref{affine:adaptive}.
Conditioning \eqref{affine:jensen} on \(B\) proves
\eqref{affine:public-bound}.  No bound for the conditional fourth
moment on the whole of \(D\) is required.

\section{Actual atoms and the projected measure}

\begin{lemma}\label{affine:cover}
For each orientation and each successful reserve input \(f\), almost
surely
\[
                   \nu_A(\{l\})>0\quad\Longrightarrow\quad
                   g(\{l\})>0
                   \qquad\text{for all }l\in Q^I .
\]
\end{lemma}

\begin{proof}
First, \(f\) has diffuse conditional spectrum for the shifts of every
strict supergroup of \(A\) in \(F\).  We verify this for \(h\).
For \(A_0+\langle u\rangle,\ 0\ne u\in S_0\), project the conditional
spectrum to the \(A_0\) frequencies.  It is the further invariant
projection of the \(A_0\)-spectrum.  The latter has masses
\(g^0(\{l\})^2\) by \eqref{affine:harmonic}.  Indeed these are the
squared moduli of eigencomponents with \(A_0\)-invariant labels,
and the absolutely convergent sum exhausts \(h\) in \(L^2\).
Hence the further projection is diffuse by (a).  For
\(S_0+\langle a\rangle,\ 0\ne a\in A_0\), project to
\(\langle a\rangle\).  In the corresponding expansion of
\eqref{affine:harmonic}, terms on one projected label can add, but
their squared sum in modulus is bounded by the product of
\(g^0(\mathrm{total})\) and the mass on that projected label.
After averaging over \(S_0\) we have diffuseness again by (a).
In both arguments a factor \(g^0(\mathrm{total})\) is harmless.
Truncate it at a constant and then remove the integrable decreasing
tail.  Further invariant projection and taking a measure with a
diffuse image preserve diffuseness in the indicated directions.
Deleting finitely many whole reserve blocks before using this
conclusion is valid by exchangeability of the finite fourth sums
in Lemma~\ref{affine:fourth}.  Indeed we may copy every exhaustion
to the remaining blocks by relabeling the infinite stock of each
size.  The finite tests and their expected values are unchanged.  The fixed reserve cut is a finite
linear combination of commuting shifts.  By the same fourth sums
or the linearity of the diffuse spectral subspace this proves the
assertion for \(f\).

Apply Lemma~\ref{harmonic:cover} to \(A\le F\) with the free
fields \(\mathcal A_Y\) in (b).  Every \(\nu_A\)-atom is an
atom of \(P_{D_C^{\rm free}}\nu_A\).  Since
\(D_C^{\rm free}\subset D_C\), the latter measure's countable
list of atoms is \(D_C\)-measurable.  On this list the conditional
mass \(P_{D_C}\nu_A\) is positive wherever the original mass is
positive, almost surely.  This follows by conditional expectation
on each entry using decreasing cylinders.  This proves the lemma.
\end{proof}

\section{Orientation by Fourier duality}

Choose \((A,S)\) so that \(|A|\ge |S|\), keeping the original
orientation in a tie.  On a window \(V\) write \(A_V=A^V\), and use
the analogous notation for other groups.

\begin{lemma}\label{affine:choose}
If \eqref{affine:positive} holds, a successful reserve and a single
cut \(f\) can be chosen so that for the chosen orientation,
\[
        F_V(s,\lambda)= U_s g([\lambda]),\qquad
        (s,\lambda)\in S_V\times Q_V ,
\]
has \(\Prob(\alpha_\infty>0)>0\) in Theorem~\ref{affine:intrinsic}.
\end{lemma}

\begin{proof}
Use the unit-circle convention for the characters in this Fourier
calculation, as in Chapter~\ref{affine:tables}.  Consider first the
complex table
\[
       L_V(s,\lambda)=\E_{a\in (A_0)_V}
                          \overline{\lambda(a)}U_{a,s}h .
\]
Its entries have absolute values at most \(F^0_V(s,\lambda)\).
Averaging \(\|L_V\|_+^4\) over \(\eta\) keeps precisely the terms
with the additive relation on the full labels of the four atoms,
by character orthogonality.  By Lemma~\ref{affine:exact-relations}
the expectation of this fourth power thus differs from
\(\E\|F^0_V\|_+^4\) by \(o(1)\).  The row totals of \(F^0_V\) have
uniformly bounded moments of every fixed order after averaging the
time and the sample.  In particular the fourth powers here are
uniformly integrable by \eqref{affine:plus}.

By Lemma~\ref{affine:plus-inverse}, on events of probability bounded
below along a subsequence there is a plane \(P\) with normalized
size bounded above and away from zero and
\(|\langle L_V,u_P\rangle|\ge c>0\).  We may impose a uniform bound
on the mean square of the row totals.  If the time index is \(d_P\),
the normalized mass of \(F^0_V\) on \(P\) is at most that square
mean to the power \(1/2\) times \(d_P^{-1/2}\), by Cauchy--Schwarz.
It is bounded below by \(c\sqrt{\sigma(P)}\).  Hence both \(d_P\)
and \(w_P=d_P\sigma(P)\) are bounded by fixed constants.

Make the approximating reserve projection from (b) with error
sufficiently small in \(L^2\), and take all windows on the ordinary
blocks disjoint from this reserve.  We may copy the exhaustion
by the relabeling just described.  The preceding events for \(h\)
have the same probabilities there by exchangeability.  The expected
squared table norm of the error is exactly its original squared
\(L^2\) norm, by Parseval and stationarity.  Since \(u_P\) is a
unit vector, the overlap persists, say above \(c/2\), on events of
probability bounded below.  The approximation is a fixed finite
sum of successful cuts.  By the triangle inequality and a further
subsequence a single one of them, \(f\), has such overlaps with
a fixed positive lower bound.

If we reverse the axes, use the unitary transformation
\[
   L'_V(a,v)=|(S_0)_V|^{-1}
          \sum_{s,\lambda}\lambda(a)\overline{v(s)}L_V(s,\lambda).
\]
Here \(L_V\) now uses \(f\) in place of \(h\).  The output is
\(\E_s\overline{v(s)}U_{a,s} f\), with the output norm normalized
by \(|(A_0)_V|\).  A normalized indicator of a plane with direction
\(L\) maps to the normalized indicator of its annihilator
\[
       L^\circ=\{(a,v):\lambda(a)=v(s)
                              \ \text{for all }(s,\lambda)\in L\}
\]
times a unit character.  This follows by coset orthogonality.
The time index and vertical order on the output are \(w_P,d_P\),
respectively, by duality.  Thus in either orientation the absolute
values of the signed table for \(f\) have a positive normalized overlap
with a plane of bounded time index and vertical order, on events of
probability bounded below.

It remains to pass to the positive table \(F_V\).  Let \(c_j\)
be the eigencomponents of the first \(k\) atoms \(l_j\) of
\(\nu_A\).  By \eqref{affine:sup} the expected maximum absolute
error of the finite coefficients after retaining those components
has arbitrarily small limit superior as \(k\) increases.  At fixed
\(k\), Lemma~\ref{affine:cover} and dominated convergence give
\[
         \E\sum_{j\le k} (|c_j|-M g(\{l_j\}))_+\longrightarrow0
                                        \qquad (M\to\infty).
\]
Apply these two estimates at the translated sample at time \(s\).
At every cell the signed coefficient is bounded in modulus by
\(M F_V(s,\lambda)+b_s\), where \(\E\E_s b_s\) is arbitrarily
small for \(k,M\) and then \(V\) sufficiently large.  The contribution
of \(b_s\) to any of the normalized plane tests is at most
\(\sqrt{d_Pw_P}\E_s b_s\).  Thus \(F_V\) has a fixed positive
normalized overlap with probability bounded below along the
subsequence.  Use Theorem~\ref{affine:intrinsic} to conclude.
\end{proof}

\section{Observations on masks}

Keep this \(f\), orientation and posterior \(g\).  We use independent
fair Boolean masks \(H=(H_1,\ldots,H_m)\) on \(V\) or on an exhausting
subwindow \(W\subset V\), extended by zero.  Take \(m\ge2\) large
enough that some \(y\in Q^m\) generates \(Q\) by its entries.
We also use joint lists of independently sampled masks.  The window
goes to infinity at fixed \(m\).  The masks are external random
choices, and all fields depending on them are considered at their
given values.  Write
\[
  J_H=D\cap\bigcap_{j=1}^m B(0,H_j).
\]

We recall the mask form of Lemma~\ref{lem:star}.  With \(y\in Q^m\)
the entire compressed table of \eqref{affine:compression} belongs
to the star \(C_y\subset D_C\) for those masks.  The star imposes
the individual comparisons \(0\leftrightarrow H_j\) compensated
on the pins by the \(Q\)-charge \(y_j\), as well as swaps
\(H_j\leftrightarrow H_k\) when \(y_j=y_k\).  To check the use of
the lemma, expand both slots of
\(P_{D_C\cap\mathcal I_A}|P_\lambda^{A,V} f|^2\) in full frequencies
\(Y,Y'\).  They have the same \(A\)-frequency \(\lambda\).  Summation
over \(HS^m\) in \eqref{affine:compression} requires
\(H^{\mathsf t}(Y-Y')=0\).  On any indicated change the two full
increments after \(Q\)-compensation therefore agree and belong to
\(C\).  Cancel this common residue by a further pin compensation
in \(C\).  Both slots obey the resulting neutral comparison, so
their product does as well.  Apply the commuting projections.
For the changes from zero to \(H_j\), remove the extra compensation
by the \(C\)-pin comparisons at ordinary state zero, leaving all
unchanged pins free.  This is Lemma~\ref{lem:star}(iii) first on
each finite record containing \(V\) and then with the increasing
zero convention.  The swaps follow by part~(ii) of that lemma.
On swaps of overlapping masks the common entries
of value one are kept fixed at both endpoints.  Thus only actual
Boolean entries and the permitted common backgrounds are involved.
No sums of overlapping masks are used as Boolean assignments.

The compensation rules give the intersections
\begin{align}
  D\cap C_y &=J_H,\label{affine:star-intersections}\\
  C_y\cap C_z &=J_H
       &&\text{if the entries of }y-z\text{ generate }Q,\notag\\
  C_y\cap C_z &\subset D_{C+\langle b\rangle}
       &&\text{if one entry of }y-z\text{ is }b.\notag
\end{align}
Indeed imposing both versions of an individual comparison gives a
pin change at ordinary state zero by the difference of the
compensations.  Arbitrary
starting residues are available by the redundant pins.  The \(C\)
charges are already imposed, and the resulting pin translations
compose on the generated subgroup.  Conversely all pin changes
together with the single uncompensated comparisons imply the
compensated comparisons and swaps by paths.  In particular, for
one position \(j\), intersecting the single-mask conditions in
\(D_C\) for every possible compensation there gives a subfield
of \(D\cap B(0,H_j)\).  This last assertion makes no condition on
the other mask positions.

We say a finite reading is predicted on a field if it agrees with a
variable in that field with probability \(1-o(1)\).  The size of its
finite range can depend arbitrarily on \(V\).  Two agreeing predictions
in commuting fields give a prediction on their intersection.  Indeed
the two readings are conditionally independent there and their
conditional agreement probability is bounded by the largest
conditional mass of either one.  Use a conditional mode.  The same
argument works for a fixed finite number of fields.  All equations
for the true readings below can therefore be used on the intersection
up to errors \(o(1)\) for the whole finite readings.

Choose \(\theta\in(1/\sqrt2,1)\) good for
Theorems~\ref{affine:intrinsic} and~\ref{affine:transport} for the
countably many fixed mask lengths.  Choose \(\delta>0\) with
\(\Prob(\alpha_\infty>\delta)>0\) and
\(\Prob(\alpha_\infty=\delta)=0\).  On this event keep the
near-maximal list and merge parallel planes as in the intrinsic
theorem.  On a positive subevent we can bound its length and the
size ratios above and away from zero, using only the length and
size ratios of the original near-maximal list.  Fix these bounds,
and use the empty list when the conditions fail.  This rule is
intrinsic, symmetric in the list and invariant under time translation
except for the translation of the planes themselves.  The activation
event is denoted by \(\Xi\).  In finite windows use the same rule
with the actual maximum and lists.  By stabilization those decisions
agree with the intrinsic decisions with probability tending to one.
For all retained planes we have fixed bounds
\begin{equation}\label{affine:mass-floor}
       0<c_1\le\sigma(P)\le c_2,\qquad
       \E_s\sum_{\lambda:(s,\lambda)\in P}U_s g([\lambda])\ge c_3>0.
\end{equation}
Indeed a merge costs at most the exponent to the power of the list
length in size ratio and only increases captured mass.

At every \(y\) the compressed table determines the corresponding
projected list with probability tending to one, using the scaling
\(\sqrt\kappa\) for the maximum and \(\kappa\) for size ratios in
Theorem~\ref{affine:transport}.  The projected directions are distinct
and independent of \(y\).  They, the list length, size ratios and
the activation bit are predicted on \(J_H\), by
\eqref{affine:star-intersections} using two charges whose difference
generates.  The strong scalar limit \(\1_\Xi\) belongs to \(J\) of
Chapter~\ref{affine:adaptive-chapter}.  Indeed apply
Lemma~\ref{affine:zero-reading} with one item, zero labels and that
bit as extra data, using no marks.  Its entire value is then in
every \(B(a,b)\).  In particular \(\Xi\) is lower measurable.
We will refine it later by the same argument for other strong
scalar limits.

The time indices and vertical orders need no upper cutoff in the
activation.  They are tight with all moments, uniformly in the
window.  For every retained plane in the actual list, Cauchy--Schwarz
on its permitted times gives
\begin{equation}\label{affine:vertical-moments}
 c_3^2 d_P\le \E_s (U_s g(\mathrm{total}))^2,\qquad
                w_P=\sigma(P)d_P .
\end{equation}
Use the moments of the total mass and Jensen.  In particular limits
in probability of any fixed products of these quantities may be
used in \(L^1\).  This applies also at every fixed old setting by
bounded pullback.

\section{Reduction to one prime field}

We first note an implication of \eqref{affine:mass-floor} that we
shall use repeatedly.  A sublist selected equivariantly under time
translations, nonempty with probability bounded below, captures
positive expected mass at time zero.  Indeed its union captures
at least \(c_3\) averaged over the window times on the nonempty
event.  Integrate and use time translation of the list to identify
this integral with the expected capture at zero.  The same assertion
holds under selection with vanishing errors in probability, provided
there are equivariant versions with those errors.  All error events
at time zero cost \(o(1)\) by the second moment of the total mass.

For any fixed \(0\ne b\in Q\), on the other hand, a list of bounded
length predicted by \(D_{C+\langle b\rangle}\) cannot capture positive
expected mass of a nontrivial character image of \(g\) at time zero.
Condition on the field and bound the capture by the list length times
the largest projected cylinder mass.  Its expectation tends to zero
by \eqref{affine:diffuseness}.  The same holds with independent mask
randomness, and also for sufficiently accurate approximations to such
a list since the total mass has bounded second moment.

\begin{lemma}\label{affine:elementary}
Both \(A\) and \(S\) are elementary abelian over the same prime field.
\end{lemma}

\begin{proof}
Suppose an integer \(k\) kills \(0\ne b\in Q\) but \(kQ\ne0\).
Restrict to an equivariant nonempty sublist of positive probability
on which \(d_P,w_P\) are bounded, possible by
\eqref{affine:vertical-moments}.  For the prediction use all the
original retained planes, with a cap on the number of possible
labels as below.  A section of \(H^{\mathsf t}:Q_V\to Q^m\) is
available with probability tending to one, since each unit row
occurs.  Choose such an ambient homomorphic section \(\iota\),
and identify each label slice with the kernel by subtracting
\(\iota(y)\).  The affine offsets of a projected plane at charges
\(y\) and \(y+b e_1\) differ modulo the common direction by an
element killed by \(k\).  In fact any two representatives in
the original plane have difference in the direction, and their
\(k\)-fold difference is then in its zero-charge part.  The
section terms have equal \(k\)-multiples as well.

Consequently the entire list of projected directions and \(k\)-fold
offsets modulo them is the same at these two charges, with probability
tending to one.  By \eqref{affine:star-intersections} this list is
predicted by \(D_{C+\langle b\rangle}\), simultaneously over the fixed
finite set of charges.  For \((0,\lambda)\) on a plane, use the
projected reading at its charge.  At time zero it gives \(k\lambda\)
up to restoring the known \(k\iota(y)\) and up to the vertical subgroup
of the projected direction.  This subgroup has size at most
\(|S|^m w_P\), since only \(|S|^m\) original times can project to
one time.  Keep only readings under that size cap with the fixed
bound on \(w_P\).  Thus a bounded predicted list captures all these
\(k\lambda\) on the selected piece.  Composing with a character
nontrivial on \(kQ\) contradicts the two observations above.
Taking \(k=p\) for a prime dividing \(|Q|\) proves that \(Q\), and
hence \(A\), is elementary of exponent \(p\).

For a retained plane with time direction \(V_P\le S_V\), its label
modulo the vertical subgroup is an affine homomorphism on the allowed
times.  Since \(pQ=0\), it is constant on cosets of \(pV_P\).  The
index of \(pV_P\) in \(pS_V\) is at most \(d_P\).  If \(0\ne u\in pS\),
every coset of the \(\langle u\rangle\)-shifts therefore meets the
plane in at most \(d_P w_P\) different labels.  On the piece with
bounded indices and vertical orders, the captured mass averaged over
each such time coset is bounded by a constant times its largest
averaged label mass.  The mean of the latter goes to zero by
\eqref{affine:thin-time}, with the whole window as subwindow, using
\eqref{affine:diffuseness}.  The bound is uniform over planes on the
piece.  This contradicts \eqref{affine:mass-floor}.  Thus \(pS=0\)
as required.
\end{proof}

Henceforth the groups are vector spaces over \(\F_p\), and a label
and a shift are paired by an element of \(\F_p\), using the fixed
character \(x\mapsto\exp(2\pi i x/p)\).  In particular we have
\[
                   a=\dim A\ \ge\ c=\dim S>0.
\]

\section{Fixed old settings}

Here is the convention for transferring the preceding results to
old charts.  It applies to subsequent one-word refinements too.
Take all old patches inside \(\mathcal V\) with the active set
\(O^+\) disjoint.  Use the original active comparison fields,
with zero backgrounds on the shifted rows \(I\).  Their projections
restrict to the original active ones by stable restriction.
They commute on the mixed system with every old setting, using
the raw changes on \(\mathcal V\) as above.  An unmarked
scalar limit in probability of equivariant finite-window
statistics has the same limit on moving the windows to fresh
blocks of the same sizes.  Each finite copy extends to a
design-preserving permutation and the limit is invariant.  The probability of
an error relative to that limit is therefore unchanged.  Apply the
fixed old setting afterwards.  Its pullback has bounded density, so
convergence in probability persists, and any fixed finite number of
settings work simultaneously.  Finite changes on the fresh family
commute with those on the old patch.  Thus every one-word calculation
by restriction to translates of \(g\) gives the transported value.  In
particular the moment, mass and diffuseness estimates on the fresh
windows used above persist with a fixed old word.  For diffuseness
use the finite estimates before copying and pulling back.  One
always retains the original \(g\) and its defining global projections.

A joint calculation with many old words can now be performed on one
fresh family with all these words fixed as exterior settings.  At
every charge their compressed observations are in the same star by
the comparison hypotheses and commutation.  Predictions of entire
lists use any fixed ordering of the \emph{projected} directions,
which are distinct and predicted by \(J_H\).  One must match these
orderings when changing masks.  The next chapter proves the matching
and constructs the joint linear data on which the counts will depend.

% --- affine4 ---
\chapter[The joint slope space]{Recovering the joint space of slope relations}
\label{affine:slopes}

We continue the proof of Theorem~\ref{affine:exclude}.  Fix any finite
collection of old words, possibly just one.  At each take the
retained planes from Chapter~\ref{affine:orientation}.  There are
boundedly many, and we refer to an occurrence of one of them as a
slot.  Lists may be empty.  All estimates in this chapter are for a
fixed number of old words and masks, with the finite window growing.

\section{The missing coefficients}

Write \(n=|V|\).  The annihilator of the direction of a plane in
slot \(i\) is denoted by \(R_i\), with coordinates
\(z\longmapsto (V_i z,T_i z)=(v,t)\in C^n\oplus A^n\).  Put
\[
              \phi_i(z)=\langle v,s\rangle-\langle t,\lambda\rangle
                    \quad ((s,\lambda)\text{ in the plane}).
\]
Thus \(\phi_i\) is a linear form on \(R_i\).  We shall count
\[
             N_i=|\ker T_i|=d_{P_i},\qquad
             \dim R_i=an-e_i,\qquad
             p^{e_i}=\sigma(P_i).
\]
Here \(P_i\) denotes the plane.  In particular \(|e_i|\) is uniformly
bounded on retained slots and \(N_i\) has all the moment bounds of
\eqref{affine:vertical-moments}.  The codimension of \(T_i R_i\) is
\(\log_p w_{P_i}\).

Take \(m\) masks \(H\) as in Chapter~\ref{affine:orientation}.  Write
\(HA^m\) for their multiples in \(A^n\), and similarly for other
groups.  At charge \(y\) the annihilator of the projected direction
is
\[
 R_i^H=\{z\in R_i:H^{\mathsf t}V_i z=0\},\qquad
 \bar R_i=\{(v,t\bmod HA^m):z\in R_i^H\},
\]
where the annihilator itself is the second space.  This follows by
duality for a slice and a quotient.  Specifically a test on the
direction of the slice extends to a test vanishing on the original
direction after adding a charge functional.  Since the charge map
is onto, the map \(R_i^H\to\bar R_i\) is injective, with probability
tending to one by Theorem~\ref{affine:transport}.  Also the map
\(H^{\mathsf t}V_i:R_i\to C^m\) is onto with that probability.
A failure would give a nonzero pure-time vector in
\(\Delta P_i\) in the mask span, contrary to the injectivity of
time projection in the zero-charge slice.  These statements hold
simultaneously on any fixed joint list of masks.

Choose a scalar linear section of \(\F_p^n/\operatorname{im}H\)
and tensor it with \(A\).  Write
\(t=t_0+\sum_j H_j a_j\) in the corresponding decomposition,
\(a_j\in A\).  The projected direction list is predicted on \(J_H\).
Use a fixed sorting of \emph{these} directions within each word.
Put \(B=(\bigoplus_i\bar R_i)^*\).  Read the projected affine
intercepts at charge \(y\) by evaluating
\(\langle v,s\rangle-\langle t_0,\lambda\rangle\) on the slice.
Their joint value \(X_y\in B\) is predicted on \(C_y\).  We use \(X_y\)
only for these intercepts in the present chapter.  The notation is
independent of the old response coordinates.  By the preceding
identifications,
\begin{equation}\label{affine:slope-equation}
   X_y=X_0+\sum_{j=1}^m A_j(y_j),\qquad
      A_j\in\operatorname{Hom}(Q,B),\qquad
      A_j(b)(\bar z)=\sum_i \langle b,a_{ij}(z_i)\rangle .
\end{equation}
Here \(a_{ij}\) is coefficient \(j\) in slot \(i\), and \(z_i\)
is the unique lift of \(\bar z_i\).  All the readings in
\eqref{affine:slope-equation} can be made simultaneously, with
arbitrary defaults for the exceptional mismatches.  A statement
of prediction below is for the whole finite object, including its
values on the entire indicated domain.

\begin{lemma}\label{affine:slope-haar}
The joint law of the \(A_j\) conditionally on \(J_H\) is, up to
\(o(1)\) in mean total variation, a product of uniform measures
on cosets of a single \(J_H\)-known subspace
\(\mathscr W_H\le\operatorname{Hom}(Q,B)\).
The cosets may depend on \(j\).  The joint zero-charge intercept
\(X_0\) is conditionally independent of the slopes over \(J_H\)
up to the same kind of error.
\end{lemma}

\begin{proof}
Set
\[
 D_j=D\cap\bigcap_{k\ne j}B(0,H_k).
\]
The map \(A_j\) is predicted on \(D_j\).  Indeed for \(k\ne j\)
compute \(A_j(b)\) as
\(X_{y+b e_j}-X_y\) with \(y\) supported on \(k\).
Vary \(y_k\) through \(Q\).  Intersecting the resulting single-mask
conditions at \(k\) gives \(D\cap B(0,H_k)\) by the compensation
rule following \eqref{affine:star-intersections}.  Use this for
every \(k\ne j\).  The \(D_j\)-predictions are conditionally
independent over \(J_H\).  Indeed all the other fields are contained
in \(B(0,H_j)\), which intersects \(D_j\) in \(J_H\).  Use commuting
projections and successively separate off one factor.  The prediction
for \(X_0\) in \(C_0\) is independent over \(J_H\) of all these
predictions by \(C_0\cap D=J_H\).

For \(j\ne k\) the sum \(A_j+A_k\) is predicted also on
\(D\cap B(H_j,H_k)\).  Use \(X_y-X_0\) with \(y_j=y_k=b\) and
zero elsewhere, and the equal-charge swap comparison.  That field
intersects \(D_j\) and \(D_k\) in \(J_H\), by the path rule.
Thus each of the two slopes is conditionally independent of their
sum over \(J_H\) up to a vanishing error in mean total variation.
These statements use the fact that the probability of any difference
between predicted and true variables bounds the average conditional
total variation error for the whole list.

We give the dimension-free estimate that finishes the proof.
Suppose \(U,V\) are independent with laws \(\mu_1,\mu_2\) on
a finite additive group, \(\nu\) is their sum law, and the joint
laws of \(U,U+V\) and \(V,U+V\) are within \(\eps\) of the
respective independent products in total variation \(d\).
Writing \(\tau_x\) for translation,
\[
       \E_{x\sim\mu_1} d(\tau_x\mu_2,\nu)\le\eps,\qquad
       \E_{y\sim\mu_2} d(\tau_y\mu_1,\nu)\le\eps .
\]
Each \(\mu_i\) is within \(\eps\) of a translate of \(\nu\).
Applying these bounds and the triangle inequality to two copies
of the first estimate gives
\[
       \E_{x,x'\sim\nu}d(\tau_{x-x'}\nu,\nu)\le 6\eps
\]
for independent \(x,x'\).  Take \(x_0\) and a set \(L\) of
\(\nu\)-mass at least \(1-\sqrt{6\eps}\) on which
\(d(\tau_{x-x_0}\nu,\nu)\le\sqrt{6\eps}\).
For small \(\eps\), \(L-L\) is a subgroup.  Every translation
of distance less than \(1-2\sqrt{6\eps}\) belongs to \(L-L\)
by intersecting the two large sets, and any sum of two elements
of \(L-L\) has distance at most \(4\sqrt{6\eps}\).
Averaging over this subgroup changes \(\nu\) by at most
\(2\sqrt{6\eps}\), and the average is almost supported on one
coset.  Hence both \(\mu_i\) are within \(O(\sqrt\eps)\) of
uniform laws on cosets of that subgroup.  Distinct uniform
subgroup cosets have total variation distance at least \(1/2\).
Apply the estimate on the conditional fibers to all pairs and
choose nearest cosets measurably in the finite groups.  The common
subspace conclusion follows since \(m\) is fixed.
\end{proof}

\section{Lifting the directions and the relations}

The uncompressed directions can be predicted on \(D\).
Indeed the missing coefficients in the lifts \(R_i^H\) are read
on \(D\) from all the \(A_j\) in \eqref{affine:slope-equation}.
Use two independent mask lists \(H,H'\).  From either projected
direction list make the double projection, imposing both conditions
on \(v\) and projecting \(t\) modulo both spans.  The lists agree
and the directions are still distinct by Theorem~\ref{affine:transport}
on the joint list.  Thus the matching between the two lists is
unique.  The joint map
\((H^{\mathsf t},H'^{\mathsf t})V_i\) is onto, so
\(R_i^H+R_i^{H'}=R_i\).  This recovers the uncompressed lists with
probability tending to one.  A conditional mode given \(D\) removes
the independent masks.  The same matches identify the original
directions on \(D\) with the \(J_H\)-sorted list for a further mask
experiment, with probability \(1-o(1)\).  We never condition on the
full names when using the slope law.

The annihilator of \(\mathscr W_H\), under the evaluation pairing,
is a \(J_H\)-known subspace of \(\bigoplus_i\bar R_i\otimes Q\).
Lift it to \(P_H\le U_H\) using the just recovered maps, where
\[
               U_H=\bigoplus_i R_i^H\otimes Q,\qquad
               U=\bigoplus_i R_i\otimes Q .
\]
Sections used to present the missing coefficients change the slope
maps by functions of the projected directions.  They translate the
cosets and leave the annihilator unchanged.

\begin{lemma}\label{affine:global-relation}
There is a \(D\)-predicted subspace \(P\le U\), chosen before the
masks, such that
\[
                         P_H=P\cap U_H
\]
with probability tending to one.  It works for every fixed sufficient
mask length and for masks on any exhausting subwindow.  The choice
is unique up to probability \(o(1)\) of disagreement.
\end{lemma}

\begin{proof}
If \(H\) is part of a joint list \(L\), then
\begin{equation}\label{affine:additional-mask}
                 P_L=P_H\cap U_L
\end{equation}
with probability tending to one.  Use compatible sections of the
two quotients, taking the complement for \(H\) to contain the other
columns in \(L\).  To further project the \(H\)-list, the additional
conditions on \(v\) are visible.  The extra quotient on \(t\)
is injective on this restricted list by the joint transport, and
matching uses just the projected directions.  Thus for a fixed
\(j\in H\) the coefficient map at \(L\) is a restriction of the
one at \(H\) by a \(J_H\)-known map in the projected coordinates.
On the other hand its prediction on \(D\) with all comparisons in
\(L\) except \(j\) imposed has the same conditional law given
\(J_H\) as given \(J_L\), by commutation and intersection.
The uniform cosets given by Lemma~\ref{affine:slope-haar} must
therefore agree under this restriction, up to vanishing probability
of any discrepancy.  Take annihilators.  This proves
\eqref{affine:additional-mask}.

For any fixed number of independent lists \(H_l\), with probability
tending to one,
\begin{equation}\label{affine:span-compatibility}
             \Big(\sum_l P_{H_l}\Big)\cap U_{H_i}=P_{H_i}
                        \qquad\text{for each }i.
\end{equation}
To see this, choose a witness to a failure before taking an extra
independent mask list \(M\).  It is a sum of one element from each
\(P_{H_l}\) lying in \(U_{H_i}\setminus P_{H_i}\).  There is a
uniformly positive probability that all these elements lie in
\(U_M\).  Indeed after choosing bases of \(Q\) this requires each
Boolean mask to annihilate only a bounded number of columns of
\(v\)-values.  Group the rows in the mask window by their joint
type.  On a type having fewer than \(p-1\) occurrences prescribe
all bits zero.  On the other types keep \(p-1\) bits in reserve
and prescribe their sum to cancel the others.  Only boundedly many
fair bits are prescribed.  On this event
\eqref{affine:additional-mask} for the pairs \(H_l,M\) puts all
the summands in \(P_M\), whence the sum is in \(P_{H_i}\), a
contradiction outside a set of probability \(o(1)\).  This proves
\eqref{affine:span-compatibility}.

The codimension of each \(U_H\) in \(U\) is bounded by a fixed \(k_0\)
depending on the list lengths and the number of planes.  Use \(N+1\)
independent mask lists of the same law.  On
\eqref{affine:span-compatibility} the sum of the \(P_{H_l}\) grows
by at most \(k_0\) dimensions after the first subspace.  At most
\(k_0+1\) summands can be essential to it.  By symmetry the last
list adds to the previous sum with probability at most
\((k_0+1)/(N+1)+o(1)\).  Otherwise the previous sum has exactly
the desired restriction to this last independent test list.  All
the lifted subspaces can be replaced by \(D\)-predictions with
independent mask randomness at fixed \(N\).  Thus on \(D\) choose
a space minimizing the probability of failure on an independent
test list.  Sending \(N\) to infinity proves the assertion.  If
two choices disagree, a witness to the difference survives an
independent mask test with uniformly positive probability as above.
This proves uniqueness.

The argument works for any finite mixture of mask lengths and
of full-window and subwindow mask laws.  In a joint transport use
their smallest common exhausting subwindow, assigning the remaining
rows their actual independent distributions.  The zero and unit
row probabilities stay positive on the subwindow.  Uniqueness for
the original law now gives the assertion for each such additional
law without changing \(P\).
\end{proof}

\section{Compatibility as the windows grow}

The intrinsic plane has a countable annihilator, with
\(v\in C^I\) and \(t\in A^{(I)}\).  Indeed a finite-support \(t\)
annihilating its vertical label group specifies a character on the
allowed time direction.  It has extensions to the whole time space,
and these differ by the annihilator of the time direction, a finite
group.  This gives all the pairs \((v,t)\).  It also shows that,
eventually, the actual finite annihilator at \(V\) is obtained by
requiring \(t\) supported on \(V\) and restricting \(v\) to \(V\).
In fact \(V\) eventually separates the vertical label group and
surjects on the quotient by the time direction, and then the lifts
are unique given \(v|_V,t\).  Once an affine point occurs with time
supported on \(V\), \(\phi_i\) is the actual restriction of its
intrinsic form.  These statements use the list agreement from
Theorem~\ref{affine:intrinsic}, hence hold with probability tending
to one at the working windows.  The intrinsic direction list is
\(D\)-measurable.  For example restrict the tests \(t\) to a fixed
finite prefix and \(v\) to another fixed prefix, and let \(V\)
increase in the \(D\)-predictions.  This recovers each finite
restriction of the unordered list, jointly on increasing prefixes,
and distinct directions are eventually distinguished.  Equivalently
one may take a subsequence with summable failure probabilities and
use the unique nested matches.

\begin{lemma}\label{affine:intrinsic-slope}
The relation spaces in Lemma~\ref{affine:global-relation} are, with
probability tending to one, the restrictions to the entire finite
windows of a single intrinsic relation space \(P_\infty\) on the
direct sum of the countable spaces \(R_i\otimes Q\).
The resulting subspace is \(D\)-measurable, equivariant under
design-preserving permutations and invariant under time shifts.  Its restriction
on a sublist of words agrees with the construction for that sublist.
\end{lemma}

\begin{proof}
Take \(W\subset V\) both exhausting the rows and masks supported
on \(W\).  Use the same \(J_H\) for the two calculations.  Given
the nested identification of the actual \(R_i\), the projected
spaces at \(W\) are obtained by requiring the projected \(t\)
supported on \(W\) modulo \(HA^m\), and restricting \(v\) to \(W\).
This is again an injective identification on that subspace, since
\(H\) is supported on \(W\) and the unprojected lifts were unique.
All projected matching is computed using the two projected lists
alone.  Choose compatible scalar sections.  The entire slope maps
at \(W\) are now the corresponding restrictions of the maps at
\(V\), with probability tending to one.  Since both conditional
laws use \(J_H\), their Haar cosets agree under restriction, up to
vanishing probability of error, by the uniform gap.  Consequently
the compressed relation spaces agree under restriction.

Lemma~\ref{affine:global-relation} applies also to this subwindow
sampling when using the larger window \(V\).  If the uncompressed
relation at \(V\) restricted incorrectly to \(W\), a witnessing
tuple could be chosen before sampling \(H\).  With uniformly
positive probability it would survive the mask conditions on
\(v\), contradicting the preceding agreement.  Hence the probability
of incorrect restriction tends to zero along every such nested
sequence.  Choose an exhaustion subsequence with summable failure
probabilities between successive members.  Almost surely from some
member on the relations are compatible, and so give a subspace
on the countable union.  Comparing any intermediate window with
arbitrarily late members proves agreement on the whole intermediate
window with probability tending to one.  Comparing two exhaustions
through larger unions gives uniqueness and independence of the
exhaustion.  This construction is on \(D\), and uniqueness gives
permutation covariance.  Time translations preserve the actual
directions and the slope maps, which are independent of the affine
offsets.  They preserve \(J_H\) and \(D\), hence also the conditional
slope laws up to the same vanishing errors.  Uniqueness gives the
time invariance.  The same restriction of the conditional slope
law to a sublist gives the assertion on sublists.  In particular
the relation on one slot is the corresponding component restriction
of the joint law, using the projected match to name that slot.
\end{proof}

There is a further compatibility for a \emph{single} old word.
For any finite-window list of slopes computed from that word, its
conditional law on \(J_H\) is the transported conditional law of
the unmarked prototype, with the windows copied to the fresh set.
Indeed the unmarked tests of that list, before the old forcing, are
marked on the whole blocks of the finite window.
By Lemma~\ref{lem:zero-extension}
the background outside this record can be computed using just
the fresh family, and then conditional projection commutes with the
old forcing.  One can take the true list in this assertion, sorting
its projected directions by a fixed rule, with a default on failure.
Conditional laws for predictions agree with these up to \(o(1)\) in
mean total variation, preserved by the bounded pullback.  It follows
that the one-word relation spaces also agree in probability by the
gap and uniqueness arguments above.  Thus the same scalar transfer
as in Chapter~\ref{affine:orientation} applies to unmarked limits
of equivariant one-word statistics of these spaces.  Joint relations
between different words are always computed on the common fresh
family.

Use the notation
\[
 \mathscr K=U/P,\qquad
 \gamma_i:R_i\longrightarrow A\otimes\mathscr K
            =\operatorname{Hom}(Q,\mathscr K),\qquad
 \gamma_i(z)b=[z\otimes b].
\]
At the intrinsic level use \(P_\infty\) and the corresponding union
in this formula.  The finite quotients embed in that quotient on
the matching event.  In particular all the \(\gamma\)-relations on
the masked subspaces are predicted on \(J_H\) in projected coordinates.
The following more explicit reading rule will be useful.  If a finite
tuple of projected vectors is given, write their missing \(t\)
coefficients as \(a_{ij}\).  Conditionally on \(J_H\) the joint
variation of the coefficients for each \(j\) is the annihilator
of the relations
\begin{equation}\label{affine:gamma-test}
                \sum_i \gamma_i(z_i)b_i=0,\qquad b_i\in Q.
\end{equation}
Indeed this is evaluation of \(\mathscr W_H\), by its annihilator
description.  Thus every scalar combination
\(\sum_i \langle b_i,a_{ij}\rangle\) subject to
\eqref{affine:gamma-test} has a \(J_H\)-known value up to the stated
error.  This holds simultaneously for all such tests by the
whole-map conclusion of Lemma~\ref{affine:slope-haar}.  In particular
one can check \emph{exact} equalities on \(t\) in addition to their
projected versions whenever the corresponding equalities on
\(\gamma\) are imposed.  Only the restricted relations enter this
conditional law.  The uncompressed quotient is not conditioned on
when using it.

\section{The part of the vertical space with zero variation}

\begin{lemma}\label{affine:public}
There is a fixed bound \(b_0\), independent of the old chart,
such that almost surely on every retained intrinsic slot
\[
                        \dim\ker(T_i,\gamma_i)\le b_0 .
\]
\end{lemma}

\begin{proof}
Write \(W_i=\ker(T_i,\gamma_i)\).  In the projected list at \(H\)
we can first require projected \(t=0\) and \(\gamma_i(z)=0\).
The latter determines every missing \(t\)-coefficient from the
cosets in Lemma~\ref{affine:slope-haar}.  Requiring all these
coefficients zero reads \(W_i\cap R_i^H\) on \(J_H\) with probability
tending to one.  On this subspace the readings \(X_0\) and \(X_y\)
coincide, for any charge \(y\).  Taking \(y\) generating \(Q\) and
using \eqref{affine:star-intersections} gives a prediction on \(J_H\)
of their restriction there, including all the affine values.

The full \(W_i\) are predicted on \(D\).  So too are the \(\phi_i\)
on them.  Take two independent samples over \(D\) together with an
independent mask list.  If the full restrictions disagree, a single
witness can be chosen before the masks, on the event of matched
directions and spaces.  It survives the conditions \(H^{\mathsf t}v=0\)
with uniformly positive probability.  But both samples give the
same projected reading with probability tending to one, since it
is predicted on \(J_H\subset D\).  The disagreement probability
therefore goes to zero.  Take a conditional mode on \(D\).

The corresponding affine equations involve only time, and
\(V_i\) is injective on \(W_i\).  They allow a fraction
\(p^{-\dim W_i}\) of the times.  Use the \(D\)-predictions of
these loci.  On the event of correct prediction the plane is
contained in its locus and captures mass at least \(c_3\).
Conditionally on \(D\) the expected mass available in each predicted
locus is at most
\[
                        C_0'\mu(|Y|^4)p^{-\dim W_i}
\]
with the predicted dimension, by \eqref{affine:public-bound} and
time stability.  Choose \(b_0\) so that this expression is below
\(c_3/2\) for dimensions above \(b_0\).  Integrating over the
\(D\)-event where a predicted dimension exceeds \(b_0\) gives a
probability \(o(1)\) for that event, since the errors tend to zero.
Use a \(D\)-ordering at this step, or choose the first violating
slot on \(D\).  The intrinsic restrictions exhaust the finite
vertical kernel and their relation spaces agree with probability
tending to one.  This gives the asserted almost sure bound.
\end{proof}

\section{Two families of large-rank maps}

Let \(U_0=\F_p^{(I)}\) and \(U_0^*=\F_p^I\).  We take sections
\(L_i:A\otimes U_0\to R_i\) of \(T_i\) on its image, extended by
zero on a finite-dimensional complement.  For \(x\in A,\ u\in S\)
and \(b\in Q\) define the two maps
\begin{align}
 M_i(x,u):U_0&\longrightarrow U_0^*,
   & h&\longmapsto u\cdot V_i L_i(x\otimes h),\label{affine:M}\\
 D_i(x,b):U_0&\longrightarrow\mathscr K,
   & h&\longmapsto \gamma_i(L_i(x\otimes h))b.\label{affine:D}
\end{align}
Here \(u\cdot v\) pairs \(u\) with every entry of \(v\).  We use
\(M_i\) also as a bilinear form by evaluation on a second row vector.
The notation \(D_i(x,b)\) is for a map, distinct from the earlier
comparison fields.  Changing sections changes these maps by finite
rank.  Use brackets for the quotient by maps of finite rank.
For a finite window take sections on the finite spaces.  One may
use the intrinsic section after its complement is supported in the
window, since \(R_i\) at that window is exactly the restriction by
\(t\) support with \(v\) projected.  For an arbitrary choice of
finite sections the discrepancies in rank are tight by the bounds
on the kernels and cokernels.

\begin{lemma}\label{affine:no-zero}
Almost surely, on every retained slot,
\[
     [M_i(x,u)]\ne0\quad (x\ne0,\ u\ne0),\qquad
     [D_i(x,b)]\ne0\quad (x\ne0,\ b\ne0).
\]
\end{lemma}

\begin{proof}
A bounded rank for \(M_i(x,u)\), on a positive part with the
vertical order bounded, forces only boundedly many values of
\(x\cdot\lambda\) on a coset of \(u\)-shifts meeting the plane.
In fact on \(h\) with \(x\otimes h\in T_i R_i\), the evaluations
of \(x\cdot\lambda\) are given by the time term in the equation
of \(L_i(x\otimes h)\) minus its affine intercept.  Varying time
in that coset changes this functional in a space of dimension
at most the rank in question.  The omitted \(h\)'s cost at most
the codimension of \(T_i R_i\).  The projected-label version of
\eqref{affine:thin-time}, using \eqref{affine:diffuseness}, now
contradicts \eqref{affine:mass-floor}.  Here and below intrinsic
finite rank would give the indicated uniformly bounded rank in
the finite windows on a positive part, using the compatible
sections just described.

Suppose \(D_i(x,b)\) has bounded rank on a positive part, with
bounded kernel and cokernel dimensions of \(T_i\).  These
restrictions select a sublist invariant under time translations,
using intrinsic directions and relations.  Equivalently use the
rank of \(z\mapsto\gamma_i(z)b\) on \(T_i^{-1}(x\otimes U_0)\),
which differs in the bound by at most the kernel dimension.
This removes any choice of sections.  By the time-zero mass
observation in Chapter~\ref{affine:orientation}, this sublist
captures positive expected mass at time zero.

On the projected space restrict \(t\bmod HA^m\) to the \(x\)-row
subspace modulo \(HA^m\), a \(J_H\)-readable condition.  On its
lift the rank of \(z\mapsto\gamma_i(z)b\) is bounded by the
preceding bound plus \(ma\).  The compressed rank itself is
predicted on \(J_H\) by \eqref{affine:gamma-test}.  Therefore on
this compressed bounded-rank condition each difference
\(X_{y+b e_j}-X_y\) on the indicated subspace belongs to a
\(J_H\)-known list of bounded size, except for probability \(o(1)\).
Indeed the dimension of the variation of that difference is
exactly the rank just calculated by duality.  We apply this
argument for every projected slot and charge, with fixed bounds.
Only the compressed condition is used to obtain the list.

The two intercept readings are conditionally independent over
\(C_y\cap C_{y+b e_j}\), a subfield of \(D_{C+\langle b\rangle}\)
containing \(J_H\).  If independent variables have difference in
a list of length \(B'\), the probability of this event on which
the first variable has individual mass below \(\eps\) is at most
\(B'\eps\), by fixing the second variable.  Apply this in the
conditional fibers.  Thus bounded lists on
\(D_{C+\langle b\rangle}\) predict the first intercepts outside
an arbitrarily small exceptional probability.

At time zero these intercepts specify the \(x\)-projection of the
label on a subspace of bounded codimension in the scalar row test
space.  Indeed restricting \(H^{\mathsf t}v=0\) costs at most
\(mc\) additional dimensions in \(T_i R_i\).  The scalar section
of the quotient tensored with \(A\) allows us to read the
\(x\)-projection there, and the missing evaluations are the
prescribed charges.  The subspace and its codimension are computed
from the projected data.  Enumerate all extensions when the
codimension is under the fixed bound.  Over the finitely many
charges and slots this gives a bounded predicted list of projected
labels covering the selected captures at zero outside arbitrarily
small error.  The error costs arbitrarily little expected mass by
uniform integrability.  This contradicts \eqref{affine:diffuseness}
on \(D_{C+\langle b\rangle}\).  Thus both assertions hold.
\end{proof}

\begin{remark}\label{affine:rank-reading}
For later use, all fixed rank decisions modulo finite rank in
\eqref{affine:M}--\eqref{affine:D}, including sums, transposes of the
\(M\)'s and changes of the finite coefficient spaces, are predicted
in projected coordinates on \(J_H\).  To verify this, compatible
finite sections give ranks tending to the intrinsic ranks.  Every
finite nonzero minor in the first family eventually appears, and
in the second family the finite quotient embeds in the intrinsic
one.  On the masked list restrict \(v\) by the \(mc\) conditions
and project \(t\) along at most \(ma\) coordinates.  Take sections
using the projected coordinates.  In lifted coordinates the
resulting maps differ from compatible sections by ranks bounded
in terms of \(m\) and the kernel and cokernel dimensions, hence
tight at fixed \(m\).  For the \(\gamma\) maps the quotient on
the restricted spaces embeds in the common quotient by
Lemma~\ref{affine:global-relation}.  Consequently a threshold
increasing sufficiently slowly distinguishes the finite ranks
from the divergent ranks simultaneously for any fixed finite
list of rank decisions.  For example choose successive thresholds
\(l\) when every diverging rank exceeds \(2l\) outside a set of
probability tending to zero, and use tightness on the finite-rank
events.  A diagonal choice works for countably many fixed tests and
mask lengths.  This argument gives the rank \emph{decisions} on
\(J_H\).  Later uses of exact finite residual ranks will be separately
justified.
\end{remark}

% --- affine5 ---
\chapter[Counting by Boolean masks]{Counting vertical tuples by Boolean masks}
\label{affine:incidence-chapter}

This chapter gives the counting identity used to recover the law
of the \(N_i\).  It is important here to average actual Boolean
masks, also in odd characteristic.  They give a correction term when
some linear combinations of the output labels have small support.
We keep this term exactly.

\section{The incidence identity}

Use \(k\) slots from the joint calculation of
Chapter~\ref{affine:slopes}, allowing repetitions.  For a tuple
\(z=(z_i)\) with \(z_i\in R_i\), assemble \(v_i=V_i z_i\) and
\(t_i=T_i z_i\) into matrices \(v,t\) with \(n\) rows and respectively
\(ck,ak\) scalar columns.  Set
\[
    B(z)=\operatorname{rowspan}v\le C^k,\quad
    P(z)=\operatorname{rowspan}t\le A^k,
\]
\[
    \Gamma(z)=
       \left\{(b_i)\in Q^k:\sum_i\gamma_i(z_i)b_i=0\right\}^{\perp}
       \le A^k .
\]
For a matrix \(v\) of \(n\) rows define
\[
    U(v)=\operatorname{span}_{\F_p}
             \{d\in\{0,1\}^n:d^{\mathsf t}v=0\},\qquad
    d(v)=\operatorname{codim}U(v).
\]
For a subspace \(L\le\F_p^n\) use \(U(L),d(L)\) with any spanning
matrix of columns.  Write \(t\subset U(v)\) if every scalar column
of \(t\) belongs to \(U(v)\).

We specify the scope of the test \(W(z)\) in the identity.  It is
defined before sampling the masks, is uniformly bounded at fixed
\(k\), and satisfies the following two conditions.
\begin{enumerate}[label=(\roman*)]
\item On the list with \(H^{\mathsf t}v=0\) and
\(t\in\operatorname{im}H\otimes A^k\), its values can be predicted
from \(J_H\) in projected coordinates, possibly also using the
joint zero-charge intercept \(X_0\) of Lemma~\ref{affine:slope-haar}.
Here and below an assertion using such a list includes the list
selection and the matching of the names.  One can use symmetric
sums over all orderings, making the same sum over the projected
orderings and matching them by transport.  No ordering by
unrevealed original data is used as a conditioning variable.
\item With the preexisting data fixed, \(W\) is a bounded combination
of a fixed finite number of Boolean tests of affine linear equations
in \(z\), with arbitrary vector targets, and scalar polynomial
tests and phases of degree at most two.  A bounded coefficient
independent of \(z\) is allowed if the reading in (i) holds.
All complexity bounds here can depend on \(k\).
\end{enumerate}
For example \(\gamma\)-relations are allowed, as are exact
\(t\)-relations when the matching \(\gamma\)-relations are imposed,
by \eqref{affine:gamma-test}.  A condition on the missing coefficients
alone with unobserved variation is not licensed by (i).

\begin{theorem}\label{affine:incidence}
For the preceding tests, using \(m\) independent fair Boolean
masks at each fixed sufficiently large \(m\) in (i), we have
\begin{align}
 \E\sum_{z:t=0}W(z)
   =\E\sum_{P\le A^k}p^{-n\dim P}
       \sum_{P(z)=\Gamma(z)=P}
         p^{d(v)\dim P}\1_{\{t\subset U(v)\}}W(z)+o(1).
                    \label{affine:incidence-formula}
\end{align}
The error tends to zero as the ordinary windows grow.  The same
identity holds for a sum over a bounded number of choices of extra
fixed columns \(f\), adjoining \(f\) to \(v\) in \(U(v),d(v)\).
In this case the list, including the values of the extra columns
themselves, and the test in (i) are read on imposing also
\(H^{\mathsf t}f=0\).  The extra columns may depend on the original
sample and choice of markers, independently of \(z\) and before
sampling \(H\).
\end{theorem}

We give the proof in several steps.  At every fixed \(k\) the
products \(\prod_i N_i\) are uniformly integrable.  This will allow
truncations of the actual lists in the proof, without conditioning
the slope law on any hidden vertical dimension.

\section{Binary spans}

\begin{lemma}\label{affine:binary}
Let \(L\le\F_p^n\) have dimension \(b'\le b\) and
\(\mu(L)=\Prob(d\perp L)\) for a uniform \(d\in\{0,1\}^n\).
Then
\begin{equation}\label{affine:binary-basic}
      \mu(L)\ge c_{p,b}>0,\qquad b'\le d(L)\le(p-1)b'.
\end{equation}
Write \(L_{\rm low}\) for the span of the vectors of \(L\) of
Hamming weight at most \(4p^{b+1}\).  Then
\begin{equation}\label{affine:binary-correction}
 U(L)=U(L_{\rm low})\cap L^\perp,\qquad
 d(L)\le b'+(p-2)\dim L_{\rm low}.
\end{equation}
\end{lemma}

\begin{proof}
Write the rows of a basis matrix of \(L\) as types in \(\F_p^{b'}\).
The probability bound is the reserve-bits argument in the proof
of Lemma~\ref{affine:global-relation}.  Choose \(d(L)\) coordinate
vectors independent modulo \(U(L)\).  The corresponding types have
no nonempty zero-sum sublist, since its indicator would belong to
\(U(L)\).  Such a list has length at most \((p-1)b'\).  Indeed in
the group algebra of \(\F_p^{b'}\) over \(\F_p\) the augmentation
ideal is generated by the \(b'\) commuting elements \(1-[e_j]\)
for a basis \(e_j\), each of \(p\)th power zero.  A product of
more than \((p-1)b'\) factors \(1-[g_i]\) therefore vanishes,
whereas its coefficient at zero for a zero-sum-free list is one.
The lower dimension bound is immediate.

Here is a completion observation.  Suppose \(L_0\le L\) is supported
in \(J\subset[n]\).  Write \(b_1=b'-\dim L_0\).  Suppose that outside
\(J\) a complementary basis matrix has \(4p\) copies of each member
of a basis of row types in \(\F_p^{b_1}\).  Then
\begin{equation}\label{affine:completion}
            U(L)=U(L_0)\cap L^\perp,\qquad
            d(L)=d(L_0)+b_1 .
\end{equation}
Indeed outside \(J\) the binary zero sums span the kernel of the
transpose of the complementary matrix.  A linear functional
annihilating the binary zero sums has equal coefficients on equal
row types, by completing either occurrence with the same unused
basis types.  Each coefficient on any other row is then determined
by the coefficients on the basis types, by completing with up to
\(p-1\) copies of each.  Thus the functional belongs to the
complementary column span there.  On \(J\) any binary solution for
\(L_0\) can be extended outside \(J\) by such completions.  The
kernel and image of restriction to \(J\) now give
\eqref{affine:completion}.

In the full basis matrix take the span of all row types occurring
at least \(4p\) times.  Let \(J\) consist of the positions outside
this span and let \(L_0\) correspond to the column combinations
annihilating this span.  Then \(|J|\le(4p-1)p^{b'}\), hence
\(L_0\le L_{\rm low}\), and the complementary types meet the
hypothesis of \eqref{affine:completion}.  Apply it and use monotonicity
of \(U\) under reverse inclusion.  The dimension bound follows from
\eqref{affine:binary-basic} applied to \(L_0\).
\end{proof}

In particular if no nonzero column combination of \(v\) has bounded
weight, the multiplier in \eqref{affine:incidence-formula} reduces to
\begin{equation}\label{affine:dense-multiplier}
          p^{\dim B(z)\dim P}\1_{\{t^{\mathsf t}v=0\}}.
\end{equation}
Every pair of scalar columns is tested here.  The same reduction
is exact in characteristic two.  If only \(b_*\) dimensions of
sparse combinations are possible, the upper loss in the multiplier
is at most \(p^{(p-2)b_*\dim P}\) for nonnegative tests.

\section{Replacing the slopes}

For a given \(v\) put
\[
                 \pi_m(v)=\Prob_H(H^{\mathsf t}v=0)^{-1}.
\]
It is bounded at fixed \(m,k\) by \eqref{affine:binary-basic}.
Insert \(\pi_m(v)\1_{\{H^{\mathsf t}v=0\}}\) in the left side of
\eqref{affine:incidence-formula} by independent averaging over
\(H\).  The projected vertical list consists of the images of
\[
                 H^{\mathsf t}v=0,\qquad t=H\alpha
                      \quad\text{for some }\alpha\in(A^k)^m.
\]
With probability tending to one \(H\) has full column rank and the
projection from each \(R_i^H\) is injective.  The list has size at
most \(p^{mak}\prod_i N_i\).  On it the matrix \(v\) and the
relations defining \(\Gamma(z)\) are predicted on \(J_H\).
The rows of \(\alpha\) are the missing coefficients in
\eqref{affine:slope-equation}, using the zero lift of projected
\(t=0\).  Conditionally on \(J_H\), by Lemma~\ref{affine:slope-haar}
and \eqref{affine:gamma-test}, their law on each projected tuple
is, up to the stated error, that of independent uniform points
of prescribed cosets of \(\Gamma(z)\).  This is a consequence of
the whole-map estimate and is valid also with the zero-charge
intercepts.  The conditional probability of \(\alpha=0\) is therefore
\(p^{-m\dim\Gamma(z)}\) if all those cosets contain zero and zero
otherwise.  The former condition is equivalent on the true tuple
to \(P(z)\le\Gamma(z)\), since the rows of \(H\alpha\) span the
same space as those of \(\alpha\).

Consequently the left side of \eqref{affine:incidence-formula} is
\begin{equation}\label{affine:after-slopes}
 \E_H\E \sum_{\substack{z:H^{\mathsf t}v=0\\
                   t\in\operatorname{im}H\otimes A^k}}
   \pi_m(v)\,p^{-m\dim\Gamma(z)}
          \1_{\{P(z)\le\Gamma(z)\}}W(z)+o(1).
\end{equation}
For precision cap the predicted lists at a fixed size before using
the conditional law and the reading in (i).  The entire bounded
list can then be replaced with vanishing error in the integral.
The true list bound above and uniform integrability remove the cap
at fixed \(m\).  This also justifies the insertion of extra columns
\(f\) in \(v\), with the bounded sum over their choices, since their
availability on \(H^{\mathsf t}f=0\) is exactly the extra reading
hypothesis.  From now on the data in \eqref{affine:after-slopes}
can be held fixed while averaging the masks.

\section{A uniform ratio for fair bits}

\begin{lemma}\label{affine:mask-ratio}
Let \(\alpha\) be an \(m\)-by-\(l\) matrix over \(\F_p\) of rank \(l\),
let \(v\) be an arbitrary \(n\)-by-\(b\) matrix and let \(t\) be any
attainable value of \(H\alpha\).  The ratio
\[
       D_\alpha(v,t)=
          \frac{\Prob(H^{\mathsf t}v=0\mid H\alpha=t)}
               {\Prob(H^{\mathsf t}v=0)}
\]
is bounded by a constant depending only on \(p,b,l\).  If each
type in \(\F_p^l\) occurs at least \(c_*m\) times among the rows
of \(\alpha\), where \(c_*>0\) is fixed, then uniformly in
\(n,v,t\),
\begin{equation}\label{affine:ratio-estimate}
       D_\alpha(v,t)=p^{l d(v)}\1_{\{t\subset U(v)\}}+o_{m\to\infty}(1).
\end{equation}
\end{lemma}

\begin{proof}
First prove \eqref{affine:ratio-estimate}.  We may assume \(l>0\).
Set \(L=\operatorname{col}v\) and choose a large constant \(R\)
depending on \(p,b,l,c_*\).  Starting from zero greedily enlarge
\(L_0\le L\) by independent vectors with at most \(Rm\) nonzero
coordinates outside the support so far.  At termination the support
\(J\) of \(L_0\) has at most \(bRm\) positions.  All nonzero
combinations of \(b_1\) complementary basis columns \(v_1\) have
weight greater than \(Rm\) outside \(J\).  Thus for large \(m\)
the repeated-basis hypothesis of \eqref{affine:completion} holds
there.  Otherwise a nonzero combination would be supported just on
types occurring fewer than \(4p\) times, whose number of positions
is bounded in terms of \(p,b\).

Consider the \(J\)-rows of \(H\) first.  Under the constraints
\(H^{\mathsf t}L_0=0\) their columns are independent, with law \(\nu\)
uniform on the binary points of \(\F_p^J\) annihilating \(L_0\).
Write \(U_1\) for the span of these points in \(\F_p^J\).
For Fourier expectations on \(\F_p^J\) we have, with uniform
\(\eps>0,\ \rho<1,\ C<\infty\),
\begin{equation}\label{affine:binary-fourier}
   |\widehat\nu(x)|\le
       \min(1-\eps,C\rho^{\operatorname{dist}(x,L_0)})
                     \qquad (x\notin U_1^\perp),
\end{equation}
where distance is Hamming distance.  The second bound follows by
expanding the indicator of the constraints, using the ordinary
Bernoulli multiplier at nonzero scalar frequencies and
\eqref{affine:binary-basic}.  For the first choose a binary zero sum
on which \(x\) is nonzero.  Split it into minimal nonempty zero sums.
By the group-algebra proof above each has length at most
\((p-1)b+1\), and one has nonzero \(x\)-value.  The all-zero and
all-one choices on that sublist yield distinct phases and both
leave the remaining bits with zero sum to be imposed.  This has
probability bounded below by \eqref{affine:binary-basic}.  Conditioning
on the remaining bits gives the uniform gap.

The sum over nonzero characters of \(U_1\) of the absolute Fourier
coefficients raised to the power \(\lfloor c_*m\rfloor\) tends
to zero uniformly for \(|J|\le bRm\).  Use representatives in
\(\F_p^J\).  At bounded distance from \(L_0\) there are only
polynomially many in \(m\), so the first bound suffices.
At distances \(j\) larger than a fixed constant use \(\rho^{j/2}\)
and sum with the bound \(p^b\binom{|J|}j(p-1)^j\) by the binomial
theorem.  Fourier inversion on \(U_1^l\) now gives the uniform
law of \(H_J\alpha\) there up to relative \(o(1)\).  Indeed keep
just the factors from rows of \(\alpha\) equal to each of the
basis types in bounding the sum of nonconstant coefficients.
Without the constraints the same proof works on \((\F_p^J)^l\).
Bayes' formula gives for the sparse constraints the ratio
\[
      p^{l d(L_0)}\1_{\{\operatorname{col}(t|_J)\subset U_1\}}
                   (1+o(1)).
\]

Next condition on any compatible \(H_J\).  Off \(J\) the rows
given \(H\alpha=t\) are independent binary rows \(\delta\) on the
respective fibers \(\delta\alpha=t(x)\).  On such a fiber a scalar
character of \(\delta\) has modulus of its expectation uniformly
bounded below one unless its coefficient vector belongs to
\(\operatorname{col}\alpha\).  To see this, if two identical row
types of \(\alpha\) have distinct coefficients, interchange two
bits on them.  Otherwise the coefficients are a function of the
types.  If this function is not linear it fails additivity on
some pair, giving the choice of two bits versus one bit of their
sum type.  Use separate occurrences for repetitions.  In either
case keep a fixed number of spare copies of each basis type to
complete the required fiber sum after exposing the other positions.
The two indicated choices have the same sum and distinct phases.
Conditioning on the exposed positions shows that each choice has
probability bounded below by a fixed positive constant.  This
proves the uniform gap.

Expand \(H^{\mathsf t}v_1=0\) by Fourier inversion with frequency
matrices \(D'\) of size \(m\)-by-\(b_1\).  A frequency with a
column outside \(\operatorname{col}\alpha\) has expectation of
modulus at most \((1-\eps')^{Rm}\) for a fixed \(\eps'>0\).
Indeed choose a functional vanishing on \(\operatorname{col}\alpha\)
which does not annihilate \(D'\).  The corresponding nonzero
combination of \(v_1\) has more than \(Rm\) nonzero entries outside
\(J\), and at each such row the preceding gap applies.  Take \(R\)
large enough that the sum of the absolute errors over all
\(p^{mb_1}\) frequencies is \(o(1)\).  For \(D'=\alpha D''\)
the phase is fixed by \(t\) on all rows including \(J\), so these
terms sum to
\[
                  p^{lb_1}\1_{\{t^{\mathsf t}v_1=0\}} .
\]
Without conditioning on \(t\) the same argument with independent
binary rows leaves just the constant term, up to \(o(1)\).
Both expressions carry the same normalization \(p^{-mb_1}\) in
the probabilities.  The estimates are uniform in the compatible
\(H_J\).  Combine the sparse and remaining constraints using
\eqref{affine:completion} to obtain \eqref{affine:ratio-estimate}.

For arbitrary \(\alpha\), first consider \(l=1\) and a column of
ones repeated down the rows.  For large \(m\) the same proof
applies.  Only the one basis type is required in the sparse
argument, and the swap witness suffices off \(J\), with \(p-1\)
spare bits to complete any sum.  For bounded \(m\) use
\eqref{affine:binary-basic}.  By Bayes this says that the sum of
any number of independent binary columns conditioned individually
to annihilate \(L\) has density bounded by a constant relative to
the ordinary sum.  Group the columns of \(H\) by equal row types
of \(\alpha\), at most \(p^l\) groups.  These sums are independent
under either law.  Push the product density bound forward by the
linear map forming \(H\alpha\) and apply Bayes once more.
\end{proof}

\section{Evaluation on independent rows}

\begin{lemma}\label{affine:row-uniform}
Suppose the rows of \(t\in\F_p^{n\times l}\) are independent with
laws tending to uniform on \(\F_p^l\), uniformly in the row.
For a fixed number of the tests in \textup{(ii)} on \(t\), the
expectation differs by \(o(1)\) from that for uniform \(t\),
uniformly in \(n\) and all coefficients.  This also holds with an
extra factor
\[
              p^{l d(v)}\1_{\{t\subset U(v)\}}
\]
for any affine linear function \(v\) of \(t\) with \(n\) rows and
a bounded number of columns.
\end{lemma}

\begin{proof}
For \(l=0\) the result is immediate.  For boundedly many scalar linear forms use Fourier inversion.  Each
nonconstant character has at least one row with a nontrivial scalar
frequency, giving a multiplier \(o(1)\).  For a vector linear equation
of divergent rank its probability tends to zero under both laws.
In fact for a linear map on the row product of rank \(R\), expose
the rows in any order.  At each step at which the rank on the
unexposed rows drops, the exposed row has a pivot modulo the
images of the remaining rows.  There are at least \(R/l\) such
steps.  At each, a nontrivial affine restriction has probability
at most some
fixed \(\alpha_0<1\).  The resulting bound is exponential in \(R\).
It also shows that the output of such an affine map has weight
tending to infinity in probability.  Use \(R\) independent scalar
output coordinates, for which the number of patterns of any bounded
weight is polynomial in \(R\).  A consistent equation of bounded
rank reduces to boundedly many scalar tests.

After expansion of scalar tests consider a quadratic phase.  If its
polar rank \(R\) tends to infinity, choose a nonsingular minor of
size \(R\).  Write each input row law as a mixture with a uniform
component of weight \(1-o(1)\).  Use these choices independently
and expose all the nonuniform rows.  The expected number of row
and column indices lost from the chosen minor is \(o(R)\), hence
the remaining polar rank is at least \(R/2\) with probability
tending to one.  A quadratic phase with polar rank \(R'\) on a
uniform vector space has mean of modulus at most \(p^{-R'/2}\).
Indeed square the mean in modulus, difference once, and use character
orthogonality off the radical.  For bounded polar rank write the
quadratic as a quadratic of boundedly many linear forms plus a
linear function and a constant.  This follows by taking a complement
to the radical and restricting the quadratic to it, leaving an
additive remainder up to a constant, also in characteristic two.

To include the extra factor, along a subsequence classify every
scalar column combination of \(v\) as having bounded or divergent
affine rank.  A divergent-rank combination has weight above the
threshold of Lemma~\ref{affine:binary} with probability tending to
one.  A bounded-rank combination takes boundedly many possible values.
Separate these values by affine equations.  The resulting boundedly
many cases specify \(L_{\rm low}\) in \eqref{affine:binary-correction}
for \(L=\operatorname{col}v\).  Put \(E_0=U(L_{\rm low})^\perp\).
Then \(t\subset U(v)\) means \(t^{\mathsf t}v=0\) and
\(t^{\mathsf t}E_0=0\), covered by the quadratic and linear tests.
Also \(d(v)=\dim(\operatorname{col}v+E_0)\), decided by linear
membership of each column combination in \(E_0\).  All factors
are uniformly bounded by \eqref{affine:binary-basic}.  Every
sequence has a subsequence with the stated rank alternatives,
so this proves uniformity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{affine:incidence}]
In \eqref{affine:after-slopes} choose extended sections of the
\(T_i\) and sum over the kernel choices to write \(z=z(t,b')\),
imposing \(t_i\in T_i R_i\) by vector equations.  At full column
rank of \(H\) reindex by \(\alpha\) with \(t=H\alpha\).  Group
the \(\alpha\)'s by their row span \(P\le A^k\), say of dimension
\(l\), and use a basis of \(P\) to regard \(\alpha\) as an
\(m\)-by-\(l\) matrix of rank \(l\).  This change of coordinates
preserves the column space of \(t\).  The tests of
\(P\le\Gamma(z)\) and \(P=\Gamma(z)\) use the original \(k\)
slots and are finite Boolean combinations of vector equations,
by the definition of \(\Gamma\).

We may now drop the full rank condition on \(H\), keeping \(P\)
as the span of the rows of \(\alpha\).  At fixed \(m\) the cost is
\(o(1)\) by the moment bounds and \eqref{affine:binary-basic}.
Conditioning first on \(t=H\alpha\) replaces
\(\pi_m(v)\1_{\{H^{\mathsf t}v=0\}}\) by \(D_\alpha(v,t)\),
since for fixed data and a fixed kernel choice \(v\) is affine
in \(t\).  There are at most \(p^{ml}\) choices of \(\alpha\),
and \((1+o(1))p^{ml}\) as \(m\) increases.  All but a proportion
\(o(1)\) have at least \(m/(2p^l)\) copies of every row type,
by sampling independent uniform rows in \(P\).  Lemma~\ref{affine:mask-ratio}
discards the other choices with vanishing cost.  It also discards
all strict containments \(P<\Gamma(z)\), whose weight is at most
\(p^{-m(l+1)}\).  For equality the factor is \(p^{-ml}\).
Apply \eqref{affine:ratio-estimate} to each frequent choice.
The rows of \(H\alpha\) then have independent laws uniformly close
to uniform by the repeated basis types and scalar Fourier inversion.
Thus Lemma~\ref{affine:row-uniform} replaces this matrix by uniform
rows in \(P\).  The normalization is \(p^{-nl}\), and these rows
span \(P\) with probability tending to one as \(n\) increases.

These deterministic errors are uniform times \(\prod_i N_i\) and
the fixed bounds on the tests and marker choices.  We used the
window limit first at fixed \(m\), then let \(m\) increase.
Since the two sides of \eqref{affine:incidence-formula} contain
no masks, the conclusion follows as stated.  The same proof handles
the additional columns, which are constants in the affine evaluation
of \(v\).
\end{proof}

% --- affine5b ---
\chapter[Linear relations at infinite rank]{Linear relations at infinite rank}
\label{affine:classification}

We classify the relations that can occur among the maps
\eqref{affine:M} and \eqref{affine:D}.  The key comparison uses
arbitrarily high moments of the vertical counts, taking the limit
in the ordinary window at each fixed order first.  The quadratic
term in the logarithm of these moments detects all cancellations
between a bilinear form and a transposed one.

\section{Invariant row spaces}

In this chapter write \(M_i,D_i\) for the classes of the maps
in \eqref{affine:M}, \eqref{affine:D} modulo finite rank, except
when representatives are expressly indicated.  These classes will
be called their symbols.  Write \(\mathscr H\) for the span of
the finitely many components of the \(D_i\) in their common
quotient space of maps.  Thus \(D_i:A\to A\otimes\mathscr H\),
by pairing the output \(A\) with \(Q\).  The coefficient matrices
of \(D_i\) in a basis of \(\mathscr H\) act irreducibly on \(A\).
In fact for each nonzero \(x\) their values on \(x\) span \(A\),
by Lemma~\ref{affine:no-zero}.

Use the equivalence classes of slots for which a nonzero
intertwiner exists, meaning
\[
                  D_i L=(L\otimes 1)D_j.
\]
Every nonzero intertwiner is invertible since its kernel and image
are invariant.  In a class \(\mathcal C\), use fixed intertwiners
to identify the copies of \(A\), acting also on \(t\) and the
\(A\) component of \(\gamma\).  The endomorphism ring of the common
symbol is a finite division ring and hence a field by Wedderburn's
little theorem, as proved in \cref{diffuse:field}.
Write it as \(\mathbb K_{\mathcal C}\), of degree
\(d_{\mathcal C}\) over \(\F_p\).  In these coordinates each
intertwiner in the class is a field scalar.  All identifications
use only finitely many choices in the original finite spaces.  In
particular the classes, scalar actions and choices by a fixed rule
on any projected ordering are available from the rank decisions of
Remark~\ref{affine:rank-reading}.

\begin{lemma}\label{affine:pivots}
In \eqref{affine:incidence-formula} only the subspaces \(P\le A^k\)
with
\begin{equation}\label{affine:invariant}
               \left(\bigoplus_i D_i\right)P\subset P\otimes\mathscr H
\end{equation}
contribute in the limit.  Such a subspace splits across the classes.
In a class of \(k'\) slots it is given by \(h\) unrestricted pivot
entries in \(A\), the other entries being linear combinations of
them over the class field.  In particular the number of possibilities
with \(h\) pivots there is at most
\begin{equation}\label{affine:pivot-count}
                 2^{k'}p^{d_{\mathcal C}h(k'-h)} .
\end{equation}
\end{lemma}

\begin{proof}
For each \(P\) the normalization \(p^{-n\dim P}\) in the incidence
identity corresponds to taking independent uniform rows in \(P\),
with at most \(\prod_i N_i\) choices of lifts.  If
\eqref{affine:invariant} fails, some functional annihilating \(P\)
has nonzero composition with the displayed map on \(P\).  Its
evaluation on the \(\gamma\)'s of a section of the uniform input
has rank tending to infinity.  Even with any fixed vertical choices
the probability that it vanishes goes to zero.  This excludes
\(\Gamma(z)\le P\) except for a vanishing fraction.  The argument
is pointwise on the intrinsic configurations with the actual finite
kernels fixed.  Agreements with the window restrictions hold in
probability, and the crude normalized bound by \(\prod_i N_i\)
times a constant at fixed \(k\) is uniformly integrable.  Thus the
conclusion holds in the integral.  This argument also applies with
the bounded marker lists of Theorem~\ref{affine:incidence}.

To describe an invariant \(P\), enlarge a list of coordinates on
which \(P\) projects fully, examining one new coordinate at a time.
The kernel of projection to the chosen coordinates has image either
zero or all of \(A\) in the new one by irreducibility.  In the
second case add a pivot.  In the first, the new coordinate is a
linear function of the previous pivots, with each component an
intertwiner.  This proves the description and the count.
\end{proof}

\section{Spaces of bilinear forms}

The symbol \(M_i(x,u)\) is a scalar bilinear form on the row
space \(U_0\) modulo finite rank, with a well-defined transpose.
In one class write \(\mathbb K=\mathbb K_{\mathcal C}\),
\(d_*=[\mathbb K:\F_p]\).  For a nonempty subfamily \(I'\) of
that class form the space
\[
 \mathcal B_{I'}=
   \operatorname{span}_{\F_p}\{x\mapsto M_i(\alpha x,u):
        i\in I',\ \alpha\in\mathbb K^\times,\ u\in S\}.
\]
Write \(\mathcal B_i^0=\{x\mapsto M_i(x,u):u\in S\}\), which omits
the scalar multiples of the input.  For two such spaces
\(\mathcal B,\mathcal B'\), possibly from different classes,
define \(\mathcal T(\mathcal B,\mathcal B')\) to be the space of
bilinear maps \(H(x,y)\) with values in row-form symbols for which
\[
 H(\cdot,y)\in\mathcal B\quad\text{for all }y,\qquad
 H(x,\cdot)^{\mathsf t}\in\mathcal B'\quad\text{for all }x.
\]
The transpose acts on the row form.  Write
\(\ell(\mathcal B,\mathcal B')=\dim_{\F_p}\mathcal T(\mathcal B,\mathcal B')\)
and \(\ell(\mathcal B)=\ell(\mathcal B,\mathcal B)\).
For spaces including the input scalars the two fields act by
precomposition in the corresponding variables.  Thus a nonzero
dimension is at least the maximum of the two field degrees.

Define a space \(Z_{I'}\) on the finite list of slots
\((i,\alpha)\) for \(i\in I'\), \(\alpha\in\mathbb K^\times\).
Use repetitions of the actual \(R_i\).  Impose
\begin{equation}\label{affine:common-lift}
          T_i z_{i,\alpha}=\alpha t,\qquad
          \gamma_i(z_{i,\alpha})=\alpha g
\end{equation}
for a common \(t\) and a common \(g\in A\otimes\mathscr K\), and
also impose the equations
\begin{equation}\label{affine:common-relations}
    \sum_{i,\alpha}u_{i,\alpha}\cdot V_i z_{i,\alpha}=0
       \quad\text{if}\quad
    \sum_{i,\alpha} M_i(\alpha\,\cdot,u_{i,\alpha})=0
                      \quad\text{as symbols}.
\end{equation}
Use \(Z_{I',n}\) for the finite-window construction.

\begin{lemma}\label{affine:common-dimension}
The image of \(Z_{I'}\) in the common \(t\) has finite codimension
and its kernel is finite.  The integer
\[
                 u_{I'}=an-\dim Z_{I',n}
\]
is eventually constant on intrinsic restrictions.  It is predicted
on \(J_H\) in projected names, as is the restriction of \(Z_{I',n}\)
with all \(v\)'s annihilating \(H\).  On a piece with \(u_{I'}\)
bounded, the projection of \(Z_{I',n}\) to any one slot has
uniformly bounded codimension there.
\end{lemma}

\begin{proof}
Use intrinsic sections over the common \(t\), restricting first to
the finite-codimension subspace on which all \(\alpha t\) are in the
appropriate images.  The errors of the \(\gamma\)-equalities have
finite rank by the intertwining of the symbols.  The errors of
\eqref{affine:common-relations} have finite rank by their definition.
Kill these finitely many errors by a further finite-codimension
restriction.  The kernel over \(t=0\) is finite because each
\(\ker T_i\) is finite.  On growing prefixes, the finitely many
images of the residual \(v\)-equations, including the vertical
contributions, are eventually separated by restriction.  Thus
the finite spaces agree with the intrinsic spaces restricted by
support of \(t\), with probability tending to one.  For a
finite-codimension subspace of \(A^{(I)}\) its codimension on a
prefix eventually equals its full codimension, by exhaustion of
the finite quotient.  This proves stabilization.

On the masked restriction the \(\gamma\) equations are read by
\eqref{affine:gamma-test}.  With these imposed, the missing
differences in the \(t\) equations are determined by the cosets,
so the actual equations are read.  The \(v\) equations are visible
directly.  Put \(b=\dim\mathcal B_{I'}\).  The additional equations
annihilating the masks have rank exactly \(mb\) on \(Z_{I',n}\)
with probability tending to one.  There are at most \(mb\)
independent equations by \eqref{affine:common-relations}.  For any
nonzero combination of the \(mb\) evaluations on a basis, freeze
all but one mask whose coefficient is nonzero.  Its map on the
section just constructed has divergent rank since the corresponding
symbol is nonzero.  The probability of a specified value under a
fair Boolean input to a map of rank \(R\) is at most \(2^{-R}\),
by exposing all but \(R\) pivot bits.  Apply this to the transposed
map on the mask.  The finitely many choices give the claim.  Thus
the unmasked dimension is predicted as well.  Finally, the kernel
of projection to any one slot injects in the product of
\(\ker(T_i,\gamma_i)\) over the remaining slots.  Use
Lemma~\ref{affine:public} and the bounds on \(e_i\) to obtain the
codimension assertion.
\end{proof}

\section{Moment bounds}

In the next lemma we work on any positive probability piece with
the required rank decisions and the finitely many relevant \(u_{I'}\)
and \(e_i\) fixed.  We may use a finite uniform choice of names and
then condition on an event described in these named data.  In the
incidence identity this means inserting the normalized sum over
all choices, with the same choice in every term of a given test.
The masked data are read by the preceding lemmas.  Equivalently,
all the moment inequalities below hold with the indicator weight
of the piece.  Constants in \(O(k)\) may depend on that piece and
the fixed families but not on the moment order \(k\).  We take the
ordinary window limit at every fixed \(k\) first.  All vertical
counts in the inequalities are intrinsic counts.  Their moments
pass to these limits by \eqref{affine:vertical-moments} and
stabilization.  We may, in particular, restrict to pieces on which
the finite algebraic relations under examination have fixed outcomes.
These decisions are finite in number for any fixed finite family
and the discrete localizations are exhausted by increasing bounds.

Write \(N_{I'}^*\) for the number of tuples in \(Z_{I'}\) with
common \(t=0\), and \(N_i\) for the original count.  By the last
kernel bound in Lemma~\ref{affine:common-dimension},
\begin{equation}\label{affine:common-vertical}
             N_{I'}^*\le p^{O(1)}\min_{i\in I'}N_i .
\end{equation}

\begin{lemma}\label{affine:moment-bounds}
With \(\ell_{I'}=\ell(\mathcal B_{I'})\) and
\(\ell_{I',J'}=\ell(\mathcal B_{I'},\mathcal B_{J'})\), the lower
bounds on such pieces are
\begin{align}
 \E (N_{I'}^*)^k
       &\ge p^{\ell_{I'} k^2/2-O(k)},\label{affine:lower-one}\\
 \E (N_{I'}^*)^k(N_{J'}^*)^k
       &\ge p^{((\ell_{I'}+\ell_{J'})/2+\ell_{I',J'}) k^2-O(k)}
                       \label{affine:lower-two}
\end{align}
where \(I',J'\) may belong to distinct classes.
For a single slot let \(\ell=\ell(\mathcal B_{\{i\}})\),
\(\ell_0=\ell(\mathcal B_i^0)\).  Then
\begin{equation}\label{affine:upper-one}
 \E N_i^k \le
 p^{O(k)}\max_{0\le h\le k}
   p^{d_*h(k-h)+\min\{\ell h^2/2,\,\ell_0 h^2/2+ac h(k-h)\}} .
\end{equation}
For \(i,j\) in distinct classes of the same field degree \(d_*\),
if \(\ell_{\{i\}}=\ell_{\{j\}}=\ell_{\{i\},\{j\}}=0\), we have
\begin{equation}\label{affine:upper-two}
                         \E N_i^k N_j^k\le p^{d_* k^2/2+O(k)} .
\end{equation}
\end{lemma}

\begin{proof}
For the lower bound apply \eqref{affine:incidence-formula} with
\(k\) copies of the constraints defining \(Z_{I'}\).  Keep the
pattern \(P\) of \(k\) independent common \(A\)-valued inputs
in \eqref{affine:common-lift}.  In the sum on the right we may take
a linear section over a fixed finite-codimension subspace of those
inputs, as in Lemma~\ref{affine:common-dimension}, independently
in each copy.  In the two-family case take \(k\) such inputs in
each family.  The normalization is one factor \(p^{-an}\) per
input.  We can restrict the common sections further so that all
linear relations between the row-form symbols tested below, including
the transposed ones, hold exactly on pairs of these sections.  Each
error is a finite-rank bilinear form, killed by restricting either
variable to the kernel of its corresponding map.  Only the fixed
one- and two-family lists of symbols enter, regardless of \(k\).
To use a common numerical codimension bound, take any positive
subevent where these finitely many costs are bounded.  This last
restriction is made in a nonnegative sum \emph{after} applying
incidence.  The resulting loss in normalized size is \(p^{-O(k)}\).

On uniform independent inputs there, \(P(z)=\Gamma(z)=P\) except
for a fraction tending to zero.  The \(t\) assertion follows by
finite codimension.  On the \(\gamma\) side every test outside
the prescribed relations is nonzero on at least one of the free
variables at the symbol level by Lemma~\ref{affine:no-zero}.
Its vanishing probability tends to zero.  If
\(b=\dim\mathcal B_{I'}\), the \(v\) columns span dimension \(kb\)
in the one-family case, with the prescribed zero relations and
with all remaining combinations of weight tending to infinity in
probability.  Indeed each nonzero symbol gives a divergent rank on
the relevant free variable.  The same statement holds for two
families, with the sum of the two dimensions.  Thus one can use
\eqref{affine:dense-multiplier}, with multiplier \(p^{ak^2 b}\)
in the one-family case, and discard the exceptional fraction at
each fixed \(k\).

The equations \(t^{\mathsf t}v=0\) test each scalar component of
each free input against each scalar output of each free input.
For an ordered pair of inputs from the one family this gives
\(ab\) forms, the space \(A^*\otimes\mathcal B_{I'}\).
For the two orders of an unordered pair the number of independent
equations is at most
\[
                   2ab-\ell_{I'} .
\]
Indeed the intersection of the two oriented tensor spaces after
transposition is exactly \(\mathcal T(\mathcal B_{I'},\mathcal B_{I'})\),
and we imposed the symbol identities exactly.  For a pair from
different families the bound is
\(a\dim\mathcal B_{I'}+a\dim\mathcal B_{J'}-\ell_{I',J'}\).
Choose the inputs successively.  Each previous input gives at most
the stated number of linear equations.  The diagonal contributes
only a fixed number of homogeneous quadratic equations on each
new input.  On a vector space their common zero set has density
at least \(p^{-O(1)}\).  Indeed the polynomial
\(\prod_Q(1-Q^{p-1})\) over those equations is nonzero at zero.
A nonzero polynomial function of degree \(D\) over \(\F_p\) has
support of density at least \(p^{-D}\), by reducing powers with
\(x^p=x\) and inducting on the leading coefficient in one variable.
The exceptional fractions just discussed tend to zero at fixed
\(k\) and can be subtracted from these positive bounds.  Multiplying
by the incidence multiplier cancels the full ordered-pair cost,
leaving \(\ell_{I'}\) per unordered pair up to \(O(k)\) diagonal
terms, and \(\ell_{I',J'}\) per cross pair.  This proves
\eqref{affine:lower-one} and \eqref{affine:lower-two}.

For the upper bound fix a surviving pattern on \(k\) copies of
slot \(i\), with \(h\) pivots.  Its normalization is \(p^{-nah}\).
We can choose the pivot vectors freely in \(R_i\) and there are
at most \(p^{b_0}\) choices for each other vector given the required
\(t,\gamma\) values, by Lemma~\ref{affine:public}.  We explain in
detail how to bound the actual \(v\)-outputs associated with
relations of zero symbol, uniformly in \(k\).

For each pivot split its vector into a part in the projection of
\(Z_{\{i\},n}\) to \((i,1)\) and a part in a fixed complement.
The latter has bounded dimension by
Lemma~\ref{affine:common-dimension}.  Lift the first part by a
linear section into \(Z_{\{i\},n}\).  Generate each nonpivot
main part by summing, over pivots with nonzero coefficients, the
corresponding \((i,\alpha)\) entries of these lifts.  This realizes
the required \(t,\gamma\) relations on the main parts.  For the
remaining part in every slot the pair \((t,\gamma)\) lies in
the span of the finitely many scalar multiples of the image of
the fixed complement.  Its preimage has bounded dimension by
Lemma~\ref{affine:public}.  Hence all remaining scalar \(v\)-outputs
lie in a single space of bounded dimension independent of \(k\).

Let \(\mathcal B_P\subset\bigoplus_{j=1}^h\mathcal B_{\{i\}}\)
be the symbol space of scalar outputs on the \(h\) free pivot
variables induced by the coefficient rows of this pattern, and
write \(b=\dim\mathcal B_P\le ck\).  Explicitly its elements have
components
\[
           x\longmapsto\sum_l M_i(\alpha_{lj} x,u_l),
            \qquad 1\le j\le h,
\]
where \(l\) runs over the \(k\) slots and \(\alpha_{lj}\) are the
pivot coefficients.  For a zero symbol the actual combination
on the main parts vanishes, by \eqref{affine:common-relations}
at each pivot separately.  For every nonzero combination in this
space the corresponding actual output has weight tending to
infinity in probability on the uniform pivot main parts.  To see
this, the map of each pivot main part to its \(t\) has image of
finite codimension at a fixed intrinsic configuration.  Lifts with
the same \(t\) give errors in finite vertical spaces.  Therefore
any nonzero symbol still gives divergent rank there, and the
weight estimate used in Lemma~\ref{affine:row-uniform} applies
uniformly under additive shifts.  All estimates here may be made
first at fixed intrinsic data and fixed \(k\).  At a fixed window
the pivots in a common image and the remaining vectors in the
bounded-dimensional spaces just found give at most
\(p^{nah+O(k)}\) choices even if consistency of those remaining
vectors is dropped.  Thus the exceptional normalized count tends
to zero.  Equivalently one can first truncate the intrinsic vertical
dimensions in the nonnegative incidence sum, then use the crude
integrable bound at fixed \(k\) to remove the truncation.  No
vertical dimension enters the constant in \(O(k)\).

The rank of \(v\) is consequently at most \(b+O(1)\), with at most
\(O(1)\) dimensions of sparse combinations, up to a vanishing
normalized error.  Lemma~\ref{affine:binary} bounds the incidence
multiplier by \(p^{ahb+O(k)}\), and \(t^{\mathsf t}v=0\) is
necessary.  Keep just its equations testing the \(ah\) scalar pivot
inputs against \(b\) independent high outputs.  For each choice of
the bounded-dimensional residual vectors, the equations are quadratic
on the independent uniform main parts, with the same quadratic terms
up to finite-rank errors.  Indeed one can use their \(t\)-images
with finite-dimensional vertical fibers at the fixed configuration.
The restrictions to the images cost finite codimension and do not
affect the divergent ranks of polar combinations.  A combination
with nonzero polar symbol contributes \(o(1)\) by differencing,
uniformly in the lower-degree terms.  Fourier inversion of the
\(ahb\) equations cancels the factor \(p^{ahb}\), leaving at most
the number of combinations of zero polar symbol, up to the factor
\(p^{O(k)}\).

To bound the dimension of this last space, enlarge
\(\mathcal B_P\) to \(\bigoplus_{j=1}^h\mathcal B_{\{i\}}\).
For each off-diagonal unordered pair at most \(\ell\) dimensions
can cancel with its opposite orientation by the definition of
\(\mathcal T\).  The \(h\) diagonal blocks contribute \(O(k)\)
dimensions.  Alternatively start with the independent outputs
of the pivots themselves, \(\bigoplus_{j=1}^h\mathcal B_i^0\).
This gives at most \(\ell_0 h^2/2+O(k)\) cancellations, and the
nonpivots added at most \(c(k-h)\) outputs, hence at most
\(ahc(k-h)\) dimensions in the coefficient space.  Taking the
better bound and summing by \eqref{affine:pivot-count} proves
\eqref{affine:upper-one}.

For two distinct classes the same proof uses separate pivot sets
and residual spaces for the two singleton families.  There are at
most \(\ell_{\{i\},\{j\}}\) additional cancelling dimensions per
cross pair.  Under the hypotheses of \eqref{affine:upper-two} all
off-diagonal cancellations vanish.  For each class the pattern count
has logarithm at most \(d_* k^2/4+O(k)\) by
\eqref{affine:pivot-count}.  This proves \eqref{affine:upper-two}.
\end{proof}

\section{Rigidity and the transpose}

For a singleton, if \(\ell>0\) then \(\ell\ge d_*\).
In this case \(\ell_0=\ell\).  Indeed
\eqref{affine:common-vertical} and \eqref{affine:lower-one} require
a lower exponent \(\ell k^2/2-O(k)\) in \eqref{affine:upper-one}.
For \(h\le(1-\delta)k\) the first bound in its minimum gives at
most
\(\ell k^2/2-\ell\delta^2 k^2/2\) in the quadratic term, using
\(d_*\le\ell\).  If \(\ell_0<\ell\) then for small fixed
\(\delta>0\) the second bound gives a strict quadratic loss for all
\(h>(1-\delta)k\) as well.  This is impossible.

It follows that every nonzero transpose relation for this singleton
has the form
\begin{equation}\label{affine:transpose-pair}
             M_i(x,Ly)=M_i(y,L'x)^{\mathsf t}
                  \qquad (x,y\in A)
\end{equation}
with linear \(L,L':A\to S\).  Indeed the two spaces of relations
are nested and have equal dimension.  The two maps in any nonzero
relation are injective by Lemma~\ref{affine:no-zero}.  Consequently
\(a\le c\).  Since we chose the orientation with \(a\ge c\), we
have \(a=c\) and both are isomorphisms whenever \(\ell>0\).
Call a slot \emph{linked} in this case, and \emph{unlinked} if
\(\ell=0\).

We need to compare the two families of symbols with one another.
For this purpose write \(\mathbf M_i\) for the input-output symbol
\(V_i L_i:A\otimes U_0\to C\otimes U_0^*\), with \(L_i\) the
section in \eqref{affine:M}.

\begin{lemma}\label{affine:rigid}
Suppose \(B:A\to A\) and \(B':C\to C\) are invertible and
\[
                       \mathbf M_i B=B'\mathbf M_j
                       \quad\text{modulo finite rank}.
\]
Then \(D_i B=(B\otimes1)D_j\).  In fact every pair of intrinsic
vectors with \(V_i z_i=B'V_j z_j,\ T_i z_i=B T_j z_j\) has
\(\gamma_i(z_i)=B\gamma_j(z_j)\) almost surely.
\end{lemma}

\begin{proof}
Use all pairs and fixed coefficient choices for which the
indicated symbol identity holds.  This decision is predicted
in the projected names on \(J_H\) by
Remark~\ref{affine:rank-reading}.  On the compressed lists require
\(v_i=B'v_j\) and
\(t_i=B t_j\) modulo \(HA^m\).  With probability tending to one
the latter equality is then exact on all the matching pairs.
Otherwise a nonzero \(\Delta t\in HA^m\) has image under an actual
representative of \(\mathbf M_i\) in the sum of the two vertical
output spaces, after the indicated changes of coordinates, and
the image of the finite-rank discrepancy.  This is a space of
bounded dimension at each fixed intrinsic configuration, chosen
before the masks.  For each nonzero list of coefficients in \(A^m\)
one mask with nonzero coefficient gives divergent rank even after
quotienting by that space, by Lemma~\ref{affine:no-zero}.  The
fair-bit pivot bound in Lemma~\ref{affine:common-dimension} excludes
all the finitely many possibilities.  Here one may first bound
the finite ranks and dimensions, then exhaust those bounds.

On the projected space of matching pairs, which is predicted on
\(J_H\), the actual differences of missing coefficients must therefore
vanish with probability tending to one.  Under the conditional slope
law, any nonzero variation there would give probability at most
\(1/p\) of simultaneous vanishing.  Thus by
Lemma~\ref{affine:slope-haar} and \eqref{affine:gamma-test} the
indicated equality of \(\gamma\)'s holds simultaneously on all
these pairs up to an error of probability \(o(1)\).  A violation
for the actual uncompressed vectors would give a witness chosen
before the masks.  Both its \(v\)'s survive the masks with uniformly
positive probability by \eqref{affine:binary-basic}.  This proves
the assertion in finite windows up to a vanishing probability,
and hence intrinsically by exhaustion.  The matching pairs project
to a finite-codimension subspace of \(t_j\), by taking sections
where both images are defined and killing the finite-rank discrepancy.
The equality of the symbols follows.
\end{proof}

\begin{lemma}\label{affine:adjoint}
For a linked slot the dimension \(\ell\) is \(d_*\).
After identifying \(A\) and \(C\) with the same vector space over
\(\mathbb K\), the symbol \(\mathbf M_i\) has a
\(\mathbb K\)-linear representative \(M\) with
\[
              M^*=\epsilon M .
\]
Here \( *\) is conjugate transpose for an involution of \(\mathbb K\).
The types are symmetric in odd characteristic, alternating in
any characteristic, and Hermitian for a nontrivial involution.
We take \(\epsilon=1\) in the symmetric and Hermitian cases and
\(\epsilon=-1\) in the alternating case, with zero diagonal quadratic
form in the latter case.  The opposite-pair cancellations between
tests of all scalar \(v,t\) components are precisely the pairs
\begin{equation}\label{affine:trace-pair}
  l(v,t)=\operatorname{Tr}(u v^*t),\qquad
  l'(v,t)=-\epsilon\operatorname{Tr}(\bar u v^*t),
                         \qquad u\in\mathbb K ,
\end{equation}
meaning \(l(Mx,y)+l'(My,x)\) has zero symbol.  The trace is to
\(\F_p\) and the pairing sums also over the ordinary rows.
\end{lemma}

\begin{proof}
Take \(L,L'\) as in \eqref{affine:transpose-pair}, set
\(H(x,y)=M_i(x,Ly)\) and \(R=L^{-1}L'\).  We have
\[
                      H(x,y)=H(y,Rx)^{\mathsf t}.
\]
Let \(\mathscr E\) consist of the endomorphisms \(B\) of \(A\)
admitting \(B^\dagger\) with
\(H(Bx,y)=H(x,B^\dagger y)\).  The partner is unique and every
nonzero pair is invertible by Lemma~\ref{affine:no-zero}, hence
\(\mathscr E\) is a finite field.  The space of transpose pairs
has dimension \(\dim_{\F_p}\mathscr E\).  Indeed a relation
\(H(x,Vy)=H(y,W x)^{\mathsf t}\) is exactly the assertion
that \(V\) is the partner of \(R^{-1}W\).
Every scalar \(B\in\mathbb K\) is in this field.  Precompose the
first argument of the fixed transpose relation by \(B\).  This
is a relation for \(\mathcal B_{\{i\}}\) and hence is already one
for \(\mathcal B_i^0\), by equality of the two relation spaces.
This gives \(B^\dagger\).  Conversely each nonzero pair gives
the input-output identity of Lemma~\ref{affine:rigid} at the same
slot, hence \(B\in\mathbb K\).  This proves the dimension assertion.

Transposing twice gives \(H(x,y)=H(Rx,Ry)\), so \(R\in\mathbb K\)
with \(R^\dagger=R^{-1}\).  Applying the transpose relation to
\(H(Bx,y)=H(x,B^\dagger y)\) shows that \(B^\dagger\) itself
has partner \(RBR^{-1}=B\).  Thus the partner map is a field
involution \(u\mapsto\bar u\) and \(R\bar R=1\).
If the involution is trivial, \(R=\pm1\).  Otherwise replace \(L\)
by \(L\alpha\) with \(\alpha/\bar\alpha=R\), possible by cyclicity
of the multiplicative group of a finite field.  This makes \(R=1\).
Use a \(\mathbb K\)-basis of \(A\) and identify \(C\) by the
nondegenerate pairing
\(\langle v,Ly\rangle=\operatorname{Tr}(v^*y)\).
The partner relations imply \(\mathbb K\)-linearity of the
input-output symbol and the normalized transpose relation gives
\(M^*=\epsilon M\) modulo finite rank, by trace duality.

These identities admit simultaneous exact representatives.
One can average over \(\mathbb K^\times\) for linearity, since
its order is prime to \(p\).  Then restrict the two arguments of
the bilinear form to a common finite-codimension \(\mathbb K\)-space
on which all finite-rank discrepancies vanish, and extend by zero
on a complement.  This changes the map only in finite rank.
For a symmetric form in characteristic two the diagonal is the
square of a linear functional over the perfect field.  Subtract
the corresponding rank-one symmetric form to make it alternating.
Finally \eqref{affine:trace-pair} gives \(d_*\) independent cancelling
pairs.  There are no others by the dimension just proved and the
injectivity of the scalar-output symbol tests on \(\mathcal B_i^0\).
\end{proof}

\section{A common type on a restricted chart}

We record precisely how the several-word classification will be
used.  On a finite old chart with every list nonempty, give one
slot at each word a name by a uniform choice in the list.  All
calculations involving this choice mean the normalized sum over the
choices, as in Theorem~\ref{affine:incidence}.  Additional slots can
be kept in the joint space when evaluating the rank tests.

\begin{proposition}\label{affine:classes}
For any required chart size, take the initial old chart sufficiently
large.  Almost surely one can select a restriction of the required
size, using only the named finite rank decisions modulo finite rank,
with all the selected slots of one type and field degree.  The
following conclusions hold on the restriction.
\begin{enumerate}[label=(\roman*)]
\item In the unlinked case,
\(\ell(\mathcal B_{\mathcal C},\mathcal B_{\mathcal C'})=0\)
for all the classes of its slots, including \(\mathcal C=\mathcal C'\).
\item In the linked case, within each class all its
\(\mathbf M_i\) are one common symbol after the input identifications
by intertwiners and output identifications by fixed linear maps.
One can use the same normalization of
Lemma~\ref{affine:adjoint} throughout this class.
Between distinct classes there is no nonzero transpose relation.
\end{enumerate}
The restriction and all finite choices may be made by fixed rules
on the indicated data.
\end{proposition}

\begin{proof}
First pass to a large subchart of constant unary data by the
finite coloring theorem.  Record the algebraic decisions for the
symbols at one slot, including relations with its transpose, all
field actions and the zero tests on the scalar combinations in
\(\mathcal B_{\{i\}}\).  These use a fixed finite coloring.  Take
the same unary coordinate conventions on this subchart.
By Lemma~\ref{lem:parameter} make the spaces of relations of the
one-word symbols and their transposes on every copy of the required
parameter size constant, retaining a reservoir sufficiently large
for Lemma~\ref{lem:signed}.  All these relations take values in
the same vector space of row forms modulo finite rank.  In particular
a transpose relation between two words of any one such copy, with
its fixed coefficient maps, holds throughout the corresponding
parameter pattern.  Apply Lemma~\ref{lem:signed} to the two functions
of the words with those coefficients, using zero functions at the
other positions.  This gives that relation with both words replaced
by a single common word of the reservoir.  A nonzero side remains
nonzero by the unary decisions.  The argument applies to the
whole spaces \(\mathcal B_{\{i\}}\), since their elements use fixed
sums of the finitely many input multipliers and output components.
Consequently in the unlinked case every pair of singleton spaces
has zero transpose interaction.  In the linked case a nonzero
interaction is already between the unexpanded spaces, since
Lemma~\ref{affine:adjoint} makes input multiplication an output
change.  It uses two invertible maps by Lemma~\ref{affine:no-zero}
and \(a=c\).  Composing with the transpose relation of one slot
gives an input-output identity as in Lemma~\ref{affine:rigid}.
The two slots must therefore belong to the same class.

We show that these pair conclusions give the full assertions.
The argument is on a fixed selected chart.  Any positive-probability
failure could be restricted to a piece with all needed finite
decisions and normalized dimensions fixed, as in
Lemma~\ref{affine:moment-bounds}.  The chart selection uses only
such finite decisions, so those estimates apply.  Write \(d_*\)
for the common field degree.

In the unlinked case if \(\ell_{\mathcal C}>0\), it is at least
\(d_*\).  The lower bound \eqref{affine:lower-one} contradicts
\eqref{affine:common-vertical} and the upper bound
\(p^{d_* k^2/4+O(k)}\) from \eqref{affine:upper-one} on a singleton
in that class.  If \(\ell_{\mathcal C,\mathcal C'}>0\) for two
distinct classes it is likewise at least \(d_*\).
Use \eqref{affine:lower-two} and \eqref{affine:common-vertical}
against \eqref{affine:upper-two} on a pair of singletons, whose
interaction was excluded above.  This proves (i), including arbitrary
sums within each class.

In the linked case the singleton upper bound
\eqref{affine:upper-one} is \(p^{d_* k^2/2+O(k)}\).  Thus
\(\ell_{\mathcal C}\le d_*\) by \eqref{affine:lower-one} and
\eqref{affine:common-vertical}.  Every singleton already realizes
that dimension.  Their spaces of transpose relations therefore
agree in the common input coordinates of the class.  The columns
of any one nonzero transpose relation span the whole corresponding
\(\mathcal B_i^0\), since its coefficient maps are invertible.
Thus the \(\mathcal B_i^0\) in the class agree.  The equality
identifies their output coordinates by invertible linear maps
since \(u\mapsto M_i(\cdot,u)\) is injective.  Normalize this one
common symbol by Lemma~\ref{affine:adjoint}.  The adjoint field
is fixed by the common input scalar action.  An interaction between
different classes would now be one between unexpanded singleton
spaces, which was excluded.  This proves (ii).
\end{proof}

% --- affine6 ---
\chapter[Unlinked counts]{Conditional counts in the unlinked case}
\label{affine:unlinked}

Fix a finite chart and slots as in the unlinked conclusion of
Proposition~\ref{affine:classes}.  Keep the identifications in each
class \(\mathcal C\).  The field in that class is denoted by
\(\mathbb K_{\mathcal C}\), of order \(q_{\mathcal C}\).
Thus, including the case of the same class twice,
\begin{equation}\label{affine:no-transpose}
          \mathcal T(\mathcal B_{\mathcal C},
                               \mathcal B_{\mathcal C'})=0 .
\end{equation}
We shall describe precisely a collection of data on which we can
condition the count law.  When using names for the slots, averages
again mean the normalized sum over all the choices with their
transported names on the masks.  All the identities allow the
additional finite decisions used to select the chart.

\section{Linear equations and their finite images}

Use a list of \(k\) slots including repetitions and a space \(P\)
as in Lemma~\ref{affine:pivots}.  Put \(r'=\dim_{\F_p}P\) and
write its equations with \(h\) free variables \(x_l\in A\) as
\begin{equation}\label{affine:pattern}
           t_j=\sum_l b_{jl} x_l,\qquad r'=ah .
\end{equation}
There is one row for each slot \(j\), with coefficients in the
class field.  A coefficient is zero between different classes.
The same notation is used on all scalar row positions at once,
with \(x_l\in A^n\) in the finite windows.  Write \(i(j)\) for
the plane used by slot \(j\).

Let \(Z(P)\) be the space of tuples in the \(R_{i(j)}\) for which
both \(t\) and \(\gamma\) obey \eqref{affine:pattern}, using the
same coefficients and separate free variables in the two equations.
Thus \(P(z)\le P\) and \(\Gamma(z)\le P\).  For \(s'=(s_j)\in S^k\)
the scalar output on those variables has symbol
\[
       \left(x\longmapsto
                 \sum_j M_{i(j)}(b_{jl}x,s_j)\right)_{l=1}^h .
\]
Let \(\mathcal R\) be the kernel of this map in the \(s'\)-argument,
and put \(b=ck-\dim\mathcal R\).  On \(Z(P)\) take the linear map
\begin{equation}\label{affine:residual-map}
       z\longmapsto
              \left(\sum_j s_j\cdot V_{i(j)} z_j\right)_{s'\in
                                 \text{a basis of }\mathcal R}.
\end{equation}
Denote its kernel by \(Z^0(P)\) and its image by \(F(P)\).
Thus \(F(P)\) is a list of tuples of scalar labels, with each
tuple counted once.  Each coordinate of the map has finite rank by
the definition of \(\mathcal R\) and the finite vertical kernels.
Use a subscript \(n\) for the finite-window versions.

For a class \(\mathcal C\) use \(Z_{\mathcal C}\) of
\eqref{affine:common-lift}--\eqref{affine:common-relations}.
For each variable \(l\) in \eqref{affine:pattern} take an independent
copy of the corresponding \(Z_{\mathcal C}\).  Map their product
into the tuple space by adding in slot \(j\) the entries
\((i(j),b_{jl})\) for all \(l\) with \(b_{jl}\ne0\).
Write \(A(P)\) for this image.  We have
\[
                         A(P)\subset Z^0(P)\subset Z(P).
\]
Indeed every relation in \(\mathcal R\) vanishes on each variable
separately by \eqref{affine:common-relations}.  Each output
combination outside \(\mathcal R\) has infinite rank on \(A(P)\),
since at least one free variable has a nonzero symbol on a
finite-codimension domain.  The kernel of this insertion has dimension
at most \(h L_0 b_0\), with \(L_0\) the maximum number of slots
including field multiples in a class construction \(Z_{\mathcal C}\).
Indeed by the pivot entries a kernel tuple has common \(t,\gamma\)
both zero at every variable, so Lemma~\ref{affine:public} applies.
Conversely in \(Z(P)\) each nonpivot has at most \(p^{b_0}\)
choices for given pivots.  Consequently with \(h_{\mathcal C}\)
variables in class \(\mathcal C\),
\begin{align}
 -\sum_{\mathcal C} h_{\mathcal C}u_{\mathcal C}-hL_0 b_0
 &\le \dim Z_n^0(P)-nr' \notag\\
 &\le \dim Z_n(P)-nr'
   \le -\sum_{\text{pivots }j}e_{i(j)}+(k-h)b_0 .
                                      \label{affine:residual-dim}
\end{align}

All these normalized dimensions stabilize on an intrinsic
configuration.  The common \(t\)-images have finite codimension
on the free variables and the \(t\)-kernels are finite.  Restrictions
of \(v\) eventually separate the finite residual images, and every
one of their elements is obtained at some finite prefix.  Thus the
finite-window \(F_n(P)\) agree with the restrictions of the actual
finite list \(F(P)\), with probability tending to one.  This includes
\(h=0\).  In particular for \(P=0\) at a single slot the dimension
of \(F(P)\) is
\[
                         c_i=\dim\ker(T_i,\gamma_i)
\]
since \(V_i\) is injective on \(\ker T_i\).

\begin{lemma}\label{affine:residual-reading}
The normalized dimension of \(Z_n^0(P)\) is predicted on \(J_H\).
The same holds for the list of \(f\in F_n(P)\) with
\(H^{\mathsf t}f=0\) componentwise, including their actual finite
label entries.  These predictions use the projected names.
\end{lemma}

\begin{proof}
The restrictions of \(Z(P)\) and \(Z^0(P)\) with
\(H^{\mathsf t}v=0\) are read on \(J_H\) by testing the
\(\gamma\)-relations first and then the actual \(t\)-relations
as in \eqref{affine:gamma-test}.  The output map
\eqref{affine:residual-map} is read directly.  The map of all
individual \(v\)-charges on \(A_n(P)\) has rank \(mb\) with
probability tending to one.  Indeed its image is in the space of
charges satisfying the \(\mathcal R\)-relations.  Any additional
equation would vanish on the section of some free variable with
nonzero output symbol for at least one mask.  The pivot argument
of Lemma~\ref{affine:common-dimension} excludes this after freezing
the other masks.  Hence the visible dimension of \(Z_n^0(P)\)
is its dimension minus \(mb\).

The visible image of \(Z_n(P)\) consists exactly of the residuals
with zero charges.  For any lift of such a residual, its individual
\(v\)-charges satisfy the \(\mathcal R\)-relations.  Subtract an
element of \(A_n(P)\) with these same charges.  This leaves the
residual unchanged and gives a visible lift.  The opposite inclusion
is immediate.
\end{proof}

We shall condition on high rank decisions, the \(u_{I'}\) for
the classes and their nonempty subfamilies, the normalized dimensions of the \(Z_n^0(P)\) and the cardinalities
of the \(F(P)\), for every fixed finite order of test in the chosen
chart.  Denote this record by \(\mathcal E\), allowing the preceding
finite decisions on the entire reservoir used in selection.
We may first bound \(u_{\mathcal C}\) on each fixed chart using
its visible dimension, and then exhaust the bounds.  On such a
piece the relevant residual lists are bounded for each fixed
order by \eqref{affine:residual-dim}.  It is crucial that only
the zero-charge \emph{joint} list was read in the lemma.  No
readability assertion about a single component of a residual at
its own zero charge is needed.

\section{Sparse columns and the marker test}

We first verify a uniformity property of the remaining quadratic
equations.  Take \(h\) free variables, one per pivot, using the
product of the independent class lifts that gives \(A_n(P)\).
Choose \(b\) scalar outputs giving a basis of the symbols in the
output formula before \eqref{affine:residual-map}.  Pair each of the
\(r'=ah\) free scalar inputs with each of these \(b\) outputs by
the ordinary dot product on the \(n\) rows.  On uniform lifts these
\(r'b\) scalar values are jointly asymptotically uniform.  This
holds also after affine translations and restrictions of bounded
codimension on the input spaces, provided the restricted spaces
are nonempty.

Indeed consider a nonzero linear combination of these equations.
At some scalar component of a variable \(l\) the combination of
the \(b\) output symbols is nonzero, and it has nonzero dependence
on some free variable \(j\).  In the entire ordered \((j,l)\) block
each output as a function of the \(A\) input of \(j\) belongs to
\(\mathcal B_{\mathcal C(j)}\).  Cancellation with the opposite
block in the polar would give a nonzero member of
\(\mathcal T(\mathcal B_{\mathcal C(j)},\mathcal B_{\mathcal C(l)})\).
This includes \(j=l\) by adding the block to its own transpose.
It contradicts \eqref{affine:no-transpose}.  The polar rank
therefore diverges, also on the stated restrictions.  The
differencing bound of Lemma~\ref{affine:row-uniform} and Fourier
inversion prove the claim, uniformly in additive shifts and linear
terms.  We can use this calculation on any coset of \(A_n(P)\),
by sampling independent lifted variables and using the constant
fiber size of the insertion.

We shall insert markers chosen from the lists \(F(P')\) at any
fixed finite orders \(P'\).  Choose any fixed number of such
elements with repetitions allowed, summing over all choices, and
write \(f\) for the combined scalar columns.  These are precisely
additional columns permitted in Theorem~\ref{affine:incidence} by
Lemma~\ref{affine:residual-reading}.  For a fixed combined list
of full scalar labels write \(L_f\) for their span, \(L_f^{\rm fin}\)
for its finite-support part, and put
\[
           L_f^\#=L_f+U(L_f^{\rm fin})^\perp,\qquad
           d_f=\dim_{\F_p}L_f^\# .
\]
Here take the binary span on a finite set containing the support
of \(L_f^{\rm fin}\) and extend its annihilator by zero.  On
sufficiently long prefixes \(U(f)^\perp\) is exactly the
restriction of \(L_f^\#\), by \eqref{affine:completion}.  Indeed
each nonzero combination of complementary columns has diverging
weight off that finite support.  If we add \(b\) further columns
such that every combination involving a nonzero coefficient on
them has diverging weight, the new binary annihilator is the
direct sum of those columns and the restriction of \(L_f^\#\),
eventually.  This follows also from
\eqref{affine:binary-correction}.  We use the same assertion in
probability for random uniformly sampled inputs with divergent
ranks.

\begin{lemma}\label{affine:marker}
For every such tuple of markers, almost surely in each class,
\[
             \delta_{\mathcal C}(f)
                 =\dim_{\F_p}\big((Q\otimes L_f^\#)
                              \cap (T Z_{\mathcal C})^\perp\big)=0 ,
\]
where \(T\) takes the common \(t\) of \eqref{affine:common-lift}.
\end{lemma}

\begin{proof}
Work on a piece where the finite rank decisions needed here and
the \(u_{\mathcal C}\)'s are fixed.  Use a fixed bounded marker
selection as above.  Let \(Y_j\) count \(j\) vertical members of
\(Z_{\mathcal C}\) for which the common \(\gamma\)-values in
\eqref{affine:common-lift} have all \(aj\) scalar components
linearly independent in \(\mathscr K\).  This last test is read
by \eqref{affine:gamma-test}.  In the incidence formula it leaves
just the pattern \(P\) of \(j\) independent common \(A\)-variables.
Thus on the right we use \(j\) independent lifts from
\(Z_{\mathcal C,n}\).  The full spans for \(t,\gamma\) occur
with probability tending to one by the same finite-codimension
and no-zero argument as in Lemma~\ref{affine:moment-bounds}.
For \(b_1=\dim\mathcal B_{\mathcal C}\) the \(jb_1\) independent
output symbols have no nonzero bounded-weight combination on
generic uniform inputs, and the other output relations are exactly
zero.  By the preceding polar calculation, the multiplier
\(p^{aj^2 b_1}\) cancels the probability of the required quadratic
equations.  The remaining normalized count gives
\begin{equation}\label{affine:marker-first}
                       \E Y_j=\E p^{-j u_{\mathcal C}} .
\end{equation}
Here and in the next display the same piece is imposed under both
expectations.

With markers \(f\), the additional equations require each of the
\(a\) scalar columns of each common \(t\) to annihilate \(L_f^\#\).
On one lift this costs exactly
\(p^{-a d_f+\delta_{\mathcal C}(f)}\), by the dimension formula
for restriction of linear forms to \(T Z_{\mathcal C}\).
These dimensions stabilize on the growing prefixes since the
functionals in question form a fixed finite-dimensional space and
the domains exhaust the intrinsic space.  On the \(j\) independent
lifts the costs multiply.  They are constraints of bounded
codimension at each fixed \(j\), so the polar calculation is
unchanged.  The weight assertion for the high outputs remains
valid also after adding any combination of the marker columns.
Thus the extra incidence multiplier is \(p^{aj d_f}\), giving
\begin{equation}\label{affine:marker-second}
       \E\left[Y_j\sum_f1\right]
         =\E\left[p^{-j u_{\mathcal C}}
                              \sum_f p^{j\delta_{\mathcal C}(f)}\right] .
\end{equation}
The equalities are after taking the window limit at fixed \(j\).
The bounded marker lists and the moment bounds on the true counts
justify all replacements in probability, using the crude bound
from Lemma~\ref{affine:pivots} in the normalized sums.

The left side of \eqref{affine:marker-second} is at most a fixed
multiple of \eqref{affine:marker-first}, independent of \(j\).
Since \(u_{\mathcal C}\) is fixed on this piece, any positive
probability of a marker with \(\delta_{\mathcal C}(f)>0\) is
impossible on letting \(j\) increase.  Exhaust the pieces and take
all countably many finite tests.
\end{proof}

\section{Conditional moments}

\begin{lemma}\label{affine:unlinked-moments}
For any fixed list of slots with repetitions,
\begin{equation}\label{affine:unlinked-moment-eq}
       \E\left[\prod_j N_{i(j)}\mid\mathcal E\right]
             =\sum_{P\text{ as in }\eqref{affine:pattern}}
                       p^{\dim Z_n(P)-n\dim P}
\end{equation}
where the exponents are the eventual values.  One may also require
specified field-linear relations among the \(\gamma\)-values on
the left, summing the vertical tuples subject to them.  In this
case retain only \(P\) satisfying those same relations.
\end{lemma}

\begin{proof}
Apply Theorem~\ref{affine:incidence}.  First use the visible choices
of the rank data and normalized dimensions.  We can multiply by
arbitrary products of cardinalities of other residual lists by
appending markers as in the previous section.  For each surviving
\(P\) of Lemma~\ref{affine:pivots} use a coset of \(A_n(P)\)
inside \(Z_n(P)\).  The output combinations
\eqref{affine:residual-map} are fixed on that coset.  Append
them to the external markers as \(f'\).  This combined tuple is
among the choices of Lemma~\ref{affine:marker}, since those residuals
are the components of an element of \(F(P)\).  Thus
\(\delta_{\mathcal C}(f')=0\) in every class involved.

On this coset the two row spans \(P(z),\Gamma(z)\) equal \(P\)
with probability tending to one.  Indeed each functional outside
\(P^\perp\) tests a nonzero scalar component on at least one free
variable, of divergent rank for both \(t\) and \(\gamma\).
For the output columns take a basis of \(b\) high combinations.
The remaining outputs are in their span plus the residual columns.
Hence, outside vanishing probability on the coset, the binary
annihilator for the joint matrix of outputs and markers has
dimension \(b+d_{f'}\) and is the sum of the high columns and
\(L_{f'}^\#\).  The \(r'd_{f'}\) scalar equations from \(L_{f'}^\#\)
have probability precisely \(p^{-r'd_{f'}}\), also for the
translated coset, by Lemma~\ref{affine:marker} on the free lifts.
Here the columns of the full \(t\) span the same space as the
columns of its free pivot entries.  The remaining \(r'b\) equations
give \(p^{-r'b}+o(1)\) by the polar calculation.  Thus the incidence
multiplier cancels the entire cost.  The estimates are uniform
under additive shifts of the cosets at fixed intrinsic data.
This evaluates the term as the normalized size of \(Z_n(P)\)
times the number of marker choices, with an error tending to zero.
The domination in Lemma~\ref{affine:pivots} and the bounded
localizations of \eqref{affine:residual-dim} justify passage to
expectations.  Additional \(\gamma\)-equations are read directly,
and \(P=\Gamma(z)\) makes them precisely restrictions on \(P\).

Finally \(\dim Z_n(P)=\dim Z_n^0(P)+\log_p|F(P)|\) eventually.
Thus the indicated right side is \(\mathcal E\)-measurable.
Polynomial interpolation in the bounded list sizes gives all
tests of any finite number of the recorded cardinalities on a
bounded localization.  Increasing the bounds, and then using a
countable determining family for the full record, proves the
conditional assertion.
\end{proof}

\section{Realization by rectangular matrices}

We now convert these moments to a law of the principal counts.
Fix an intrinsic configuration on the full-measure set of the
preceding conclusions.  In a class write \(\mathbb K\) for its
field, \(q=p^{d_*}\) for its order, and define
\[
 \begin{split}
    U_n&=\operatorname{span}_{\mathbb K}
            \{\gamma_i(R_{i,n}):i\in\mathcal C\},\qquad W_n=A^n,\\
    E_i&=\{(\gamma_i z,T_i z):z\in R_{i,n}\}\subset U_n\oplus W_n,
       \qquad E_i^-=\bigcap_{\alpha\in\mathbb K^\times}\alpha E_i .
 \end{split}
\]
The space \(E_i\) is prime-linear, and \(E_i^-\) is
\(\mathbb K\)-linear.  The scalar action on \(\gamma\) acts on its
\(A\) component.  In these definitions we can equivalently take
the intrinsic spaces and restrict to the prefix on the \(t\) side.
Put
\[
     \Delta_i=\dim_{\F_p} E_i/E_i^-,\qquad
     m_i=\dim_{\mathbb K}W_n-\dim_{\mathbb K}E_i^-
                 =(e_i+c_i+\Delta_i)/d_* .
\]
These values stabilize and are \(\mathcal E\)-measurable.  Indeed
for the pattern of the slots \((i,\alpha)\) with one common input,
\begin{equation}\label{affine:rect-dimension}
             \dim_{\F_p} Z_n(P)
                  =\dim_{\F_p} E_i^-+(q-1)c_i ,
\end{equation}
since the common pair \((g,t)\) specifies all its scalar multiples
and they have fibers of dimension \(c_i\).  This and the lower
bound \(\dim Z_n(P)\ge an-u_{\{i\}}\) show that
\(|m_i|,\Delta_i\) are uniformly bounded when the singleton
integers \(u_{\{i\}}\) are bounded.  The projection of \(E_i^-\)
on \(U_n\) has dimension tending to infinity by
Lemma~\ref{affine:no-zero} and the bounded codimension.

On the original system include the auxiliary count
\[
                    K_i=|E_i^-\cap(U_n\oplus0)|
\]
at its stable value.  It is a power of \(q\) since \(E_i^-\) is
\(\mathbb K\)-linear.  It counts the tuples of vertical slots
\((i,\alpha)\) with common \(\gamma\) up to the scalars, divided
by \(p^{(q-1)c_i}\).  Thus all its mixed moments with the ordinary
counts are included in Lemma~\ref{affine:unlinked-moments}.

\begin{proposition}\label{affine:unlinked-law}
Conditionally on \(\mathcal E\), the joint law of the \(N_i\)
is the limit, on the fixed chart, of the following deterministic
geometries.  Take independent uniform \(\mathbb K_{\mathcal C}\)-linear
maps \(G_{\mathcal C}:U_n\to W_n\), one per class, and use their
graphs \(\Lambda_{\mathcal C}\).  The counts in the model are
\[
       N_i^*=p^{c_i}|E_i\cap\Lambda_{\mathcal C}|,\qquad
       K_i^*=|E_i^-\cap\Lambda_{\mathcal C}|.
\]
The auxiliary counts have the rectangular nullity marginal laws
of defect \(m_i\) in the limit.  This realization gives the
graph blocks of Theorem~\ref{frame:incidence}, with uniform local
bounds whenever the singleton \(u_{\{i\}}\) are uniformly bounded.
\end{proposition}

\begin{proof}
Expand a mixed moment in the model by tuples \(z_j\in R_{i(j),n}\).
The factor \(p^{c_i}\) exactly counts the fibers.  The equations
are \(G_{\mathcal C}\gamma_i(z)=T_i z\).  Group by the field-linear
relations among the \(\gamma\)-values in each class.  With
\(h_{\mathcal C}\) independent pivots the probability is
\[
         \prod_{\mathcal C}
             q_{\mathcal C}^{-h_{\mathcal C}\dim_{\mathbb K_{\mathcal C}}W_n}
                          =p^{-n\dim P}
\]
if the \(t\)-values satisfy the same relations, and zero otherwise.
The possible relation patterns are exactly
\eqref{affine:pattern}.  In \(Z_n(P)\) the pivot \(\gamma\)-values
are field-linearly independent outside a fraction tending to zero.
This follows already from the full scalar span for \(\gamma\)
proved in Lemma~\ref{affine:unlinked-moments}, since a nonzero
field-linear relation gives a nonzero scalar-component relation.
Thus we obtain exactly the limiting moments
\eqref{affine:unlinked-moment-eq}.  The auxiliary counts use the
same calculation with the additional \(\gamma\)-relations and
fiber division in \eqref{affine:rect-dimension}.

For each \(i\), project \(E_i^-\) onto its first coordinate \(Y_i\)
and let \(J_i\le W_n\) be its vertical subspace.  Modulo \(J_i\)
the relation is the graph of a fixed linear map on \(Y_i\).
Subtracting this map from \(G_{\mathcal C}\) restricted to \(Y_i\)
and projected to \(W_n/J_i\) gives a uniform rectangular map with
target dimension \(\dim_{\mathbb K}Y_i+m_i\).  Its kernel size is
\(K_i^*\), since there is one possible output on the original graph
for each input.  Its domain dimension tends to infinity.
Lemma~\ref{frame:count-tail} gives the nullity marginal and the
uniform tail at level \(q^j\) bounded by \(Cq^{-j^2+O(j)}\).
Moreover
\[
                1\le \frac{N_i^*}{p^{c_i}K_i^*}\le p^{\Delta_i},
\]
and this ratio is an integer, by partitioning \(E_i\) into cosets
of \(E_i^-\).  This gives tightness and uniform integrability of
all moments on the fixed configuration.

For completeness these moments determine the joint law even though
a principal count can be a power of \(p\) other than a power of
\(q\).  For a comparing law, the auxiliary marginal tails have the
same bounds by their moments of order \(2j\), as in
Lemma~\ref{frame:rectangular-moments}.  The finite set of possible
ratios for each slot is respected by equality of the second moment
of the polynomial
\[
                 \prod_{v=1}^{p^{\Delta_i}}(N_i-p^{c_i}v K_i).
\]
Apply the level-by-level argument of that lemma to the \(K_i\),
allowing also powers of the \(N_i\) in the remaining monomials.
H\"older still bounds the absolute level coefficients by
\(C q^{-\alpha j^2+O(j)}\) for some \(\alpha>1/2\), since all
moments of the other factors exist.  Thus the same power series
argument replaces powers of each \(K_i\) by its level indicators.
At fixed levels all the remaining counts have finite ranges, so
polynomial interpolation gives uniqueness.  This applies to the
actual conditional distribution and every subsequential model
limit.  The model moments have the prescribed values for almost
every underlying configuration with the specified record.
Consequently one can take any such realizing configuration for
almost every value of \(\mathcal E\), without conditioning on
additional coordinates of the configuration.  The asserted graph
bounds follow from the bounds on \(m_i,\Delta_i,c_i\) and the
divergent projected dimensions.
\end{proof}

% --- affine7 ---
\chapter[Linked counts]{Conditional counts in the linked case}
\label{affine:linked}

Assume now conclusion (ii) of Proposition~\ref{affine:classes}.
Work first with one class \(\mathcal C\) of the selected slots.
Use its field \(\mathbb K\) of order \(q=p^{d_*}\) and the common
input and output coordinates of Lemma~\ref{affine:adjoint}.
Thus \(A,C\) are identified with \(\mathbb K^b\), where
\(a=c=b d_*\).  The two coordinates \((v,t)\) on the finite window
belong to \(\mathbb K^N\oplus\mathbb K^N\) with \(N=bn\).
Write \( *\) for conjugate transpose with the indicated involution.
The spaces \(R_i\) are originally only \(\F_p\)-linear.  The
representative \(M\) of their common input-output symbol is
\(\mathbb K\)-linear and has the exact symmetry described there.

\section{The finite diagram}

Over \(i\) in the class and \(\alpha\in\mathbb K^\times\), put
\[
        R=\sum_{i,\alpha}\alpha R_i,\qquad
        U=\bigcap_{i,\alpha}\alpha R_i .
\]
Use the common ambient coordinates for the sum and intersection.
Both are \(\mathbb K\)-spaces, commensurable with each \(R_i\).
Indeed up to finite-codimension restrictions and finite-dimensional
errors all the spaces are the graph \(v=Mt\).  In particular there
is a common finite-codimension domain where its graph lies in
every \(\alpha R_i\).  We use the intrinsic convention with \(v\)
a full sequence and \(t\) finitely supported, and the corresponding
finite spaces with subscript \(n\).

In symmetric and Hermitian types take the form
\[
             \mathfrak b((v,t),(v',t'))=v^*t'-t^*v'.
\]
In alternating type take the quadratic form
\(\mathfrak q(v,t)=v^{\mathsf t}t\) and its polar
\(\mathfrak b\).  Put
\[
 R_0=U\cap R^\perp
       \quad\text{with the additional condition }\mathfrak q=0
                         \text{ in alternating type}.
\]
The additional condition is linear on the indicated radical.  It
is automatic in odd characteristic and in characteristic two the
square root of the quadratic form is linear there.  The form on
\(R\) has finite rank, since the graph of \(M\) is totally
isotropic or totally singular and has an intersection of finite
codimension with \(R\).  Consequently \(R_0\) has finite codimension
in \(R\).  Define
\[
        \Gamma=R_0^\perp/R_0,\qquad
        S'=R/R_0,\qquad S_i=R_i/R_0,\qquad
        m_0=N-\dim_{\mathbb K} R_{0,n}.
\]
The \(S_i\) need only be prime-linear.  We use the term
\emph{diagram} for these spaces with the induced forms and the
named inclusions.

\begin{lemma}\label{affine:diagram}
The integer \(m_0\) stabilizes.  The diagram is a split
nondegenerate space of dimension \(2m_0\) over \(\mathbb K\)
with the indicated subspaces, and the finite diagrams stabilize
up to the canonical identifications.  On the projected lists with
\(m\) masks, one recovers the whole diagram up to isometry on
\(J_H\) with probability tending to one.
\end{lemma}

\begin{proof}
First choose representatives of the finitely many cosets of \(U\)
in \(R\), together with expressions in the summands.  They have
finite \(t\)-support.  On large prefixes all such expressions
are present, and the finite vertical kernel of \(R\) is separated
by restricting \(v\).  Thus sums and intersections in the finite
windows agree with the intrinsic constructions restricted to
\(t\)-support in that window and then projected in \(v\).
For the radical, pairings on the finite-support inputs are unchanged
under this operation.  A fixed finite list of representatives
modulo the radical of the form on \(R\) suffices to test perpendicularity
inside \(R\), so the same stabilization holds for \(R_0\), including
its quadratic condition.  The image \(T R_0\) under projection
to \(t\) has finite codimension \(d'\), and its vertical kernel
has finite dimension \(k'\), both over \(\mathbb K\).  These
numbers stabilize on finite restrictions.  Thus \(m_0=d'-k'\).

For the perpendicular \(R_0^\perp\) the \(t\)-image is the
annihilator of that vertical kernel, and the vertical kernel is
the annihilator of \(T R_0\).  Indeed for such an admissible \(t\)
the resulting functional on \(T R_0\) extends to all finitely
supported inputs, giving \(v\).  This also shows stabilization
of the perpendicular in the finite windows by containment and
dimension, once its finite vertical kernel is separated.  The
quotient has dimension \(2m_0\), is nondegenerate by ordinary
finite-dimensional reduction, and has a totally isotropic or
singular vertical image of dimension \(m_0\).  It is split.
All finitely many quotient representatives are eventually present.
In particular the diagram agrees with the finite diagram on the
intrinsic matching events.

Projection by \(H\) is the reduction along the horizontal
space \(L=H A^m\) of dimension \(bm\) over \(\mathbb K\).  Impose
\(H^{\mathsf t}v=0\) and take \(t\) modulo \(L\).
With probability tending to one this reduction is injective on
the restricted pairs of \(R_{0,n}^\perp\).  Its only possible kernel
consists of \((0,t)\) with \(t\in L\).  The perpendicular differs
from the graph of \(M\) by bounded-dimensional data at the fixed
configuration.  Thus a nonzero such \(t\) would require the image
by \(M\) of a nonzero combination of the masks to lie in a
bounded-dimensional error space.  As in Lemma~\ref{affine:rigid},
the pivot bound and Lemma~\ref{affine:no-zero} exclude this.
Also \(H^{\mathsf t}v\) on \(R_{0,n}\) fills \(C^m\) with probability
tending to one.  Any nontrivial scalar equation on these evaluations
is excluded by freezing all but one nonzero mask coefficient and
using the transposed pivot bound on the corresponding high map.
These arguments can first fix bounds on all the finite defects and
then exhaust them.

The projected sum is precisely the span of the projected \(R_i\).
A sum with zero total \(v\)-charges can be corrected in each
summand by elements of \(R_{0,n}\) so that the charges vanish
separately, taking the last correction to be minus the sum of
the preceding ones.  Intersections are exact by injectivity.
The forms are unchanged on the restricted lifts and those lifts
still fill \(R_n/R_{0,n}\) by surjectivity of the charges on
\(R_{0,n}\).  Hence the radical and the extra quadratic condition
give the projection of \(R_{0,n}\).  Both the ambient half-dimension
and the core dimension lose \(bm\).  The projected perpendicular
is the perpendicular of the projected core, by containment and
dimension.  This gives the asserted isometry, including every
\(S_i\).  These constructions use just the projected lists and
the field and type identifications.
\end{proof}

There is also a one-slot version of the diagram.  Write
\(R_{0,i}\) for the core obtained from that slot alone and \(m_i\)
for its half-dimension defect.  In a common class \(R_0\subset R_{0,i}\).
Thus \(R_{0,i}/R_0\) is a totally isotropic or singular subspace
of dimension \(m_0-m_i\) contained in \(S_i\).  It extends to
a Lagrangian of \(\Gamma\).  Here and below a Lagrangian means a
maximal totally isotropic subspace in symmetric or Hermitian type,
or a maximal totally singular subspace in alternating type.  Both
have dimension \(m_0\) in this split space.  Since
\(\dim_{\F_p}R_{i,n}=an-e_i\), the excess dimension of \(S_i\)
over this contained subspace is \(d_*m_i-e_i\) over \(\F_p\).
Hence the distance of \(S_i\) to a Lagrangian over the prime
field is at most \(2d_*m_i-e_i\), independently of the common
\(m_0\).  A change of output coordinates used to identify a class
can affect the presentation of the one-slot form.  We will bound
the one-slot \(m_i\) for all the finitely many admissible
identifications.

\section{Parity in alternating type}

In alternating type include the function
\[
           \pi(L')=\dim_{\mathbb K}\ker(T|_{\widetilde L'})
                          \pmod 2
\]
on the Lagrangians \(L'\) of \(\Gamma\).  Here
\(\widetilde L'\) is the inverse image of \(L'\) in \(R_0^\perp\),
a maximal singular relation in the full finite windows, and the
vertical dimension stabilizes by the finite diagram construction.

\begin{lemma}\label{affine:parity}
The parity function is read on the projected diagram by adding
\(bm\) modulo two to the projected parity.  Moreover
\[
        \pi(L')-\pi(L'')\equiv m_0-\dim_{\mathbb K}(L'\cap L'')
                                                         \pmod2 .
\]
\end{lemma}

\begin{proof}
In a large finite window put \(D'=\widetilde L'\), \(Y=T D'\),
\(k_0=\dim_{\mathbb K}\ker(T|_{D'})\).  Its vertical kernel equals
\(Y^\perp\).  Write \(e=\dim L-\dim(L\cap Y)\) for the horizontal
mask space \(L\) above.  Imposing \(v\perp L\) costs \(e\)
dimensions on the vertical kernel.  For \(t\in L\cap Y\) the
remaining obstruction is precisely that the corresponding \(v\)
annihilate \(L\cap Y\), since the vertical kernel realizes every
functional on \(L\) vanishing there.  On \(Y\) the prescription
\(t\mapsto v|_Y\) is an alternating form by total singularity.
Thus the projected vertical dimension, using injectivity under
reduction, is \(k_0-e\) plus the radical dimension of the restriction
of this form to \(L\cap Y\).  The latter has parity \(bm-e\)
since alternating rank is even.  This proves the first assertion.

For two adjacent Lagrangians with common hyperplane, the vertical
space gives a singular line in the perpendicular of that hyperplane
modulo the hyperplane, by dimension.  Of the two singular lines
of this split plane exactly one is that line.  Thus their vertical
dimensions differ by one.  Apply this to the full lifts.  For
general \(L',L''\) quotient by their intersection and use dual
bases of the two complementary singular spaces.  Replacing the
basis vectors by their duals one at a time gives a path of length
\(m_0-\dim(L'\cap L'')\).  This proves the second assertion.
\end{proof}

When using named elements of \(\Gamma\), choose isometries to a
standard split space uniformly from the finite set of all such
isometries.  In an expectation sum over these choices with their
uniform weights.  The projected identification in
Lemma~\ref{affine:diagram} is a bijection on the choices and
Lemma~\ref{affine:parity} supplies the correction to the parity
record.  We can take fixed \(m_0\) pieces before such calculations.

\section{Extension of the slope law to the common space}

\begin{lemma}\label{affine:linked-extension}
Almost surely the actual maps \(\gamma_i\) extend to a common
\(\mathbb K\)-linear map on \(R\), denoted by \(\gamma\), with
\(\mathbb K\) acting on the \(A\) component of
\(A\otimes_{\F_p}\mathscr K\).  On pieces of bounded \(m_0\)
the incidence identity applies to tuples in \(R\) with this
variation map, and to their restrictions to specified cosets of
\(R_0\) in \(R\).  The same holds jointly for finitely many classes.
\end{lemma}

\begin{proof}
On the projected pairs every relation
\(\sum_{i,\alpha}\alpha\bar z_{i,\alpha}=0\), with
\(\bar z_{i,\alpha}\in\bar R_i\), lifts to the same relation
on the actual pairs by horizontal injectivity on the sum.
This is simultaneous on the whole space of projected relations.
In particular the missing \(t\) coefficients sum with those
multipliers to zero.  The relation space being tested is known
on \(J_H\).  By the whole-map Haar law a nonzero variation on
any such relation would give probability at least \(1-1/p\)
of failure.  Thus, up to probability \(o(1)\),
\[
                \sum_{i,\alpha}\alpha\gamma_i(z_{i,\alpha})=0
\]
on all those relations.  A violation on the uncompressed space
has a witness chosen before sampling the masks, with at most one
entry per slot and field multiplier by grouping equal coefficients.
The probability that every \(v\) of that witness annihilates the
masks is uniformly positive by \eqref{affine:binary-basic}.
Hence violations have probability tending to zero.  Exhaustion of
the intrinsic spaces proves exact extension.

Each projected vector in the sum can be decomposed into scalar
multiples of projected individual vectors by the proof of
Lemma~\ref{affine:diagram}.  Its hidden coefficients are the
corresponding sums of the original coefficients, using the
scalar-row section of the mask quotient.  The whole-map Haar
law passes through this linear operation.  All decompositions
give the same variation, by the relation statement above.
In particular \eqref{affine:gamma-test} holds with the extended
\(\gamma\), and membership in any specified \(R_0\) coset is
read by the diagram.  The projected vertical list has size at
most \(p^{ma}|\ker(T|_R)|\) per slot, where
\[
                   |\ker(T|_R)|\le q^{2m_0}N_i
                      \qquad(i\in\mathcal C).
\]
This follows by quotienting by \(R_0\).  Thus all moment bounds
needed for the proof of Theorem~\ref{affine:incidence} hold on
a fixed \(m_0\) piece, and all its steps apply unchanged.  The
symbols of \(V\) and \(\gamma\) on a section of this sum are
the common symbols, since restriction to \(R_0\) changes the
domain by finite codimension.  Thus Lemma~\ref{affine:pivots}
continues to apply.  All the arguments use the joint slope law,
so they apply to the enlarged spaces for different classes at
once.
\end{proof}

\section{The polar calculation}

For \(j\) independent uniform lifts from prescribed cosets of
\(R_{0,n}\) in \(R_n\), the scalar column equations
\(t^{\mathsf t}v=0\) have probability
\begin{equation}\label{affine:linked-polar}
       p^{-a^2 j^2}\,q^{j(j-1)/2+\eta j}+o(1)
\end{equation}
if the \(j\) labels in \(\Gamma\) span a totally isotropic or
singular space, and probability zero otherwise.  Here
\(\eta=0,1,1/2\) in symmetric, alternating, Hermitian types,
respectively.  This holds also on nonempty affine restrictions
of bounded codimension at fixed \(j\) within the specified cosets.

To verify it, apply scalar Fourier inversion to all \(a^2 j^2\)
equations.  On two distinct variables the combinations with
finite-rank polar block are the \(d_*\)-dimensional space of
trace tests in \eqref{affine:trace-pair}.  On one variable the
corresponding condition sets the two coefficient tests there
equal, so \(u=-\epsilon\bar u\).  This space has dimension
\(d_*\eta\) over the prime field.  On actual lifts the opposite
trace combination evaluates
\[
      \operatorname{Tr}\big(u(v_i^*t_j-\epsilon t_i^*v_j)\big).
\]
Its vanishing for all \(u\) is precisely the pair condition on
the labels.  The diagonal trace equations in alternating type
are exactly the singularity condition.  In Hermitian type they
require \(v_i^*t_i\) in the fixed field, since the annihilator
under absolute trace of the elements \(u=-\bar u\) is that fixed
field.  This is the diagonal isotropy condition.  These trace
values are fixed throughout the prescribed cosets, since the
core is perpendicular to \(R\) and singular in alternating type.
Thus if compatible all the cancelling frequency combinations
contribute one exactly.  Every other combination has divergent
polar rank on the free variables, also after the finite-codimension
restrictions.  The differencing estimate in
Lemma~\ref{affine:row-uniform} shows that each contributes \(o(1)\).
This proves \eqref{affine:linked-polar}.  For lists from several
classes there is no cross cancellation, by
Proposition~\ref{affine:classes}.  Thus the power of \(p\) in the
joint expression is that for all scalar equations, and the positive
\(q\)-factors multiply over the classes.

\section{No vertical vector of zero variation}

\begin{lemma}\label{affine:linked-zero}
On the enlarged space \(R\) almost surely
\(\ker(T,\gamma)=0\).
\end{lemma}

\begin{proof}
Work on a positive piece with fixed diagram and type and the
specified high rank decisions.  All expectations below include
the same piece.  Set \(W=\ker(T,\gamma)\) in \(R\).  By
Lemma~\ref{affine:public}, \(\dim_{\F_p}W\le b_0+2d_*m_0\),
since \(R/R_i\) has dimension at most \(2d_*m_0\) over \(\F_p\).
Let \(Y_j\) count \(j\) vertical elements of \(R_0\) whose
\(\gamma\)-values have all \(aj\) scalar components independent
in \(\mathscr K\).

By Lemma~\ref{affine:linked-extension} the incidence identity
applies, and the \(\gamma\) test leaves just \(P=A^j\).
Each uniform lift in \(R_{0,n}\) has normalized density \(q^{-m_0}\)
against a full \(t\) variable, since its cardinality is
\(q^{N-m_0}\).  On independent uniform lifts the \(t,\gamma\)
spans are full with probability tending to one and all nonzero
combinations of the \(aj\) scalar \(v\)-columns have weight
tending to infinity in probability.  This follows from
Lemma~\ref{affine:no-zero} on the finite-codimension core, as in
the proof of Lemma~\ref{affine:moment-bounds}.  In particular
the multiplier \(p^{a^2j^2}\) of \eqref{affine:dense-multiplier}
cancels the negative power in \eqref{affine:linked-polar}, giving
\begin{equation}\label{affine:linked-first}
                 \E Y_j=\E q^{-m_0 j+j(j-1)/2+\eta j}.
\end{equation}

Mark one additional nonzero \(w\in W\).  This is an allowed
extra slot.  On the vertical list impose \(\gamma(w)=0\) and
\(Vw\ne0\), both readable.  In the surviving pattern on the
right the \(t\) of this extra slot is zero since its variation is
zero.  For each such \(w\) let
\[
          L_w=U(Vw)^\perp,\quad d_w=\dim_{\F_p} L_w,\qquad
          \delta_w=\dim_{\F_p}
                     \big((Q\otimes L_w)\cap (T R_{0,n})^\perp\big)
\]
in the window.  The binary annihilator of the enlarged output
matrix is the direct sum of \(L_w\) and the \(aj\) independent
scalar outputs with probability tending to one.  Indeed all
combinations involving a nonzero coefficient on those \(aj\)
columns have divergent weight even after the fixed shifts by
marker columns.  Apply \eqref{affine:binary-correction} to the
joint and marker matrices.  The resulting extra equations on each
free \(t\) therefore have probability
\(p^{-a d_w+\delta_w}\).  The remaining polar calculation is
unchanged on these linear restrictions and the extra incidence
factor is \(p^{aj d_w}\).

We have \(\delta_w\ge d_*\).  The \(\mathbb K\)-linear functional
\(t\mapsto (Vw)^*t\) vanishes on \(T R_{0,n}\) by perpendicularity
since \(Tw=0\), and it is onto \(\mathbb K\) on the entire input
space since \(Vw\ne0\).  Its \(d_*\) independent scalar components
use only the scalar columns of \(Vw\), contained in \(L_w\).
Consequently the second incidence evaluation gives
\begin{equation}\label{affine:linked-second}
 \E[\,Y_j(|W|-1)\,]\ \ge\
       \E\left[q^{-m_0j+j(j-1)/2+\eta j}\,q^j
                         \1_{\{W\ne0\}}\right].
\end{equation}
Only a lower bound on the fixed-data contribution is needed here,
so no choice of limiting bases for \(L_w\) is necessary.  The
calculation is at each fixed \(j\) and fixed intrinsic data on
the right of the incidence identity.  The moment bounds for \(R\)
in Lemma~\ref{affine:linked-extension} justify the finite
replacements, and the vertical spaces and \(\gamma\)-relations
stabilize.  The left side of \eqref{affine:linked-second} is
bounded by a fixed multiple of \eqref{affine:linked-first},
independent of \(j\).  Since \(m_0\) and the type were fixed,
letting \(j\) increase proves the lemma.
\end{proof}

\section{Determining the linked law}

In this case the record \(\mathcal E\) consists of the indicated
rank decisions and selection data, the diagrams of the selected
classes with the chosen isometries to standard spaces, and the
parity functions where needed.  One can use discrete pieces with
\(m_0\) bounded per class, and exhaust them.  Only diagrams with
their marked subspaces and forms are included.  The position of
the original vertical subspace in a diagram is not recorded.

For \(u\in S'=R/R_0\) let \(K_u\) count the vertical elements
of \(R\) in that coset.  They are stabilized counts, each zero
or \(K_0\), and \(K_0\) is a power of \(q\).  For every original
slot,
\begin{equation}\label{affine:linked-counts}
                          N_i=\sum_{u\in S_i} K_u .
\end{equation}

\begin{proposition}\label{affine:linked-law}
Conditionally on \(\mathcal E\) the joint law of the counts
\eqref{affine:linked-counts} is given by the independent linked
blocks of Theorem~\ref{frame:incidence}, using the diagram in each
class.  The local distances to Lagrangians are uniformly bounded
whenever the one-slot defects \(m_i\) are uniformly bounded.
\end{proposition}

\begin{proof}
For \(u_1,\ldots,u_k\in S'\), if their span fails the indicated
isotropy or singularity condition then the product of the \(K_{u_i}\)
vanishes, by verticality.  Otherwise we claim
\begin{equation}\label{affine:linked-moment-eq}
 \E\left[\prod_{i=1}^k K_{u_i}\ \middle|\ \mathcal E\right]
      =\sum_{\substack{L\le\mathbb K^k\\ L\supseteq P_u}}
                    q^{-m_0 l+l(l-1)/2+\eta l},
                         \qquad l=\dim_{\mathbb K} L
\end{equation}
with \(P_u\) the column space of the row matrix of the \(u_i\)
in \(\mathbb K\)-coordinates.

Use the incidence identity for \(R\) with the prescribed cosets.
The pattern of Lemma~\ref{affine:pivots} is
\(P=A\otimes_{\mathbb K} L\), the convention being that the field
relations on \(L\) are ordinary linear relations without conjugation.
For each such relation the same linear combination of the \(t\)'s
and of the \(\gamma\)'s vanishes.  By exact scalar linearity of the
extension and Lemma~\ref{affine:linked-zero}, that combination of
the \(z\)'s vanishes.  Thus the pattern requires \(L\supseteq P_u\).
Choose \(l\) pivot coordinates and use independent uniform lifts
of their prescribed \(R_0\)-cosets.  Every nonpivot is their
specified field-linear combination and has the correct label.
Conversely these lifts give \(P(z)=\Gamma(z)=P\) with probability
tending to one by the high component ranks on the core.
The normalized size is \(q^{-m_0 l}\).  The \(al\) scalar pivot
output columns are generically independent, with no nonzero
low-weight combination.  The \(t\)- and \(v\)-columns at the
nonpivots are prime-linear combinations of those at the pivots
since the field multiplications act by fixed prime-linear maps.
So it suffices to test all scalar equations on the pivots.
Formula~\eqref{affine:linked-polar} with \(j=l\) gives the stated
factor after cancellation of \(p^{a^2 l^2}\).  Summing proves
\eqref{affine:linked-moment-eq} on each fixed record.  This use of
the record as a weight is justified by the projected diagram and
parity predictions, with uniform averaging over the finite choices
of isometries.  For several classes the patterns split, and
the cross equations have no polar cancellation, so the same
calculation gives the product of these moments.

These are the moments in Lemma~\ref{frame:linked-moments}.  We
verify the extra parity hypothesis there.  In alternating type
fix the parity of the model matrix size to be \(\pi(L_h)\), where
\(L_h\) is the horizontal Lagrangian of the standard diagram.
Suppose that present indices in \(S'\) span a Lagrangian \(L'\)
of \(\Gamma\).  The vertical image of \(R_0^\perp\) is a
Lagrangian of dimension \(m_0\) containing their span, so is
exactly \(L'\).  Hence
\[
                     \log_q K_0\equiv \pi(L')-m_0\pmod 2 .
\]
Indeed the projection of the vertical kernel of
\(\widetilde L'\) onto \(L'\) is onto, with kernel the vertical
part of \(R_0\).  By Lemma~\ref{affine:parity} this is exactly the
model parity at that Lagrangian.  To see the sign convention,
both \(\pi(L')\) and the dimension of the first-coordinate
projection of \(L'\) change parity across every adjacency, and
at \(L_h\) the latter dimension is \(m_0\).
This check needs no indices beyond \(S'\).  Joint moment uniqueness
in Lemma~\ref{frame:linked-moments} proves the conditional law
including independence of the blocks.  Finally use the one-slot
distance bound following Lemma~\ref{affine:diagram}.
\end{proof}

% --- affine8 ---
\chapter{Exclusion of positive affine energy}
\label{affine:conclusion}

We finish the proof of Theorem~\ref{affine:exclude}.  The data used
to obtain the conditional count laws have two other roles.  First
they preserve the one-word law of the sampled response.  Second
the full pin field sees these data, even with the chosen direction
identified on the original system.  We use the second fact to
obtain a uniform lower bound for a correlation with that response.

\section{Uniform bounds before selecting a chart}

Work first at the single unmarked prototype.  Keep the activation
\(\Xi\) of Chapter~\ref{affine:orientation}, imposing the following
additional bounds on the slots of that list.
\begin{enumerate}[label=(\roman*)]
\item Bound \(|u_{\{i\}}|\) in Lemma~\ref{affine:common-dimension}
for the singleton classes, including all their scalar multiples
used in that construction.
\item Bound the half-dimension defect \(m_i\) of every applicable
one-slot diagram in Chapter~\ref{affine:linked}.  Use all the finite
field coordinate identifications and types for which the one-slot
symbol has the required adjoint symmetry.
\end{enumerate}
There are only finitely many possible identifications of the fixed
coefficient spaces, and all applicable defects are finite.  Increase
the bounds until this refinement still has positive probability.
Write \(\Xi'\) for the resulting event.  It is determined by
strong limits of equivariant one-word statistics.  Indeed use
Theorem~\ref{affine:intrinsic}, Lemma~\ref{affine:intrinsic-slope},
Remark~\ref{affine:rank-reading} and
Lemmas~\ref{affine:common-dimension} and~\ref{affine:diagram}.
They also give a prediction of the bit \(\1_{\Xi'}\) on \(J_H\)
at every fixed sufficiently large mask length.  Hence this bit
belongs to \(J\) by Lemma~\ref{affine:zero-reading}, using the
zero label and no ordinary marks.  This application uses just the
symmetric test on the entire list.

Take a desired chart size and a reservoir size large enough for
Proposition~\ref{affine:classes}.  Use Lemma~\ref{affine:transport-history}
at depth zero and Lemma~\ref{affine:support} with the value one
of the bit.  They give an actual parameter restriction on a
larger chart in \(\mathcal V\) to that reservoir size for which
the event
\begin{equation}\label{affine:saturated}
            \Xi'_w=1\quad\text{at every word of the reservoir}
\end{equation}
has positive probability.  Indeed pointwise approximation within
less than one forces the value one.  Absorb any additional
prescribed raw contacts with sites outside the finite old patch
into this positive probability assertion.  The contacts are
common to all the words, and prescribing them has a nonsingular
pullback.  Thus positive probability of the pulled-back event
implies positive probability of the event using the actual common
contacts.  The old settings can therefore be taken to change
only the internal inputs of that finite patch.

Keep the original active sites \(O^+\) and the original global
projections in \(g\), evaluating at each fixed old word.  All statements made for
the unmarked prototype about these one-word limits transfer to the
chosen words by the copying and bounded pullback arguments at the
end of Chapter~\ref{affine:orientation} and after
Lemma~\ref{affine:intrinsic-slope}.  In particular the one-word
defects on \(O^+\) obey the stated bounds on
\eqref{affine:saturated}, also when the slot occurs in a joint
calculation.  We use the joint slopes on \(I\) for comparisons
involving different words.  We always do the mask calculations
with the original measure, using \eqref{affine:saturated} as a
weight.  Its probability can depend on the reservoir.

\section{A single conditioning record}

Give the direction lists uniform names at each word, independently
given the source.  For example take a uniformly random ordering of
each list and use its first member as the selected slot.  Ignore
empty lists off \eqref{affine:saturated}.  On that event select a
chart of the desired size by Proposition~\ref{affine:classes}.
The choices of subchart, type, and common coefficient coordinates
can all be made from the named rank decisions in that proposition.
For a linked diagram use also a uniform identification with the
standard split space as in Chapter~\ref{affine:linked}.  Use all
this extra randomness independently of the sampled output given
the source.

We specify the record \(\mathcal E\) used in
Propositions~\ref{affine:unlinked-law} and~\ref{affine:linked-law}.
Record the activation bits, list lengths, the named size exponents
\(e_i\), and the named finite decisions modulo finite rank on the
reservoir needed for the selections.  Keep also the one-word bounds
and the indicated selection, with defaults outside the event.
On the selected chart include the following data.
\begin{enumerate}[label=(\roman*)]
\item In the unlinked case keep the \(u_{I'}\) of the classes and
their nonempty subfamilies, the
stabilized normalized dimensions of the \(Z_n^0(P)\), and the
cardinalities of the \(F(P)\) for the countably many tests of
Chapter~\ref{affine:unlinked}.
\item In the linked case keep the finite diagrams in the chosen
standard coordinates, with the parity functions where required.
\end{enumerate}
Names here label the entries of the indicated data.  We do not
reveal the association of the names with the actual direction
codes, any private affine intercepts, or the vertical subspaces of
the diagrams.  All records are in standard Borel spaces.

\begin{lemma}\label{affine:record}
On \eqref{affine:saturated} the following statements hold for
almost every value of the record.
\begin{enumerate}[label=(\alph*)]
\item The sampled responses satisfy the original constraints and
each has law \(\mu\).
\item The conditional law of the selected counts \(N_i\) is given
by Proposition~\ref{affine:unlinked-law} or
Proposition~\ref{affine:linked-law}, with bounds uniform in the
desired chart size.
\end{enumerate}
Moreover, given the source, the conditional mean of a bounded
test of the record multiplied by a bounded function of the selected
counts is in \(D\cap\mathcal I_A\) and invariant under all fresh
\(S\)-translations.  Here the test vanishes off
\eqref{affine:saturated}.
\end{lemma}

\begin{proof}
For (a) we show that the source conditional mean of each bounded
joint record test is in \(\mathcal A_\infty\) of
Chapter~\ref{affine:adaptive-chapter}, defined on \(O^+\).  Write
this mean as the normalized sum over the compatible name and
isometry choices.  First work with finitely many recorded entries
and bound any relevant \(u_{\mathcal C}\) and diagram dimensions
by using their discrete level pieces.  On a fixed chart, these
localizations exhaust the desired records.  All the entries other
than the cardinalities \(|F(P)|\) are read on \(J_H\) in projected
names, with error probability tending to zero.  This follows
from the preceding one-word readings and the same joint rank,
dimension and diagram lemmas, together with Lemma~\ref{affine:parity}.
In these sums the transported choices are in bijection with the
original choices.  The normalized sums of tests of these entries
therefore belong to \(J\) by the zero-label case of
Lemma~\ref{affine:zero-reading}.

On such pieces each of the finitely many relevant \(F(P)\) is
bounded in size by \eqref{affine:residual-dim}.  To allow a product
of their cardinalities, use the list consisting, for each choice
of names on that piece, of all tuples drawn from these residual
lists, with repetitions as prescribed.  Concatenate the scalar
columns of the tuple as its label.  Attach the remaining finite
record tests and the normalization weights as extra data.  Take
the counting measure over the choices, extending to the empty
list off the piece and padding the number of columns if necessary.
This gives a bounded finite list equivariant for the active design.  In fact
every entry uses the intrinsic construction and every choice of
names occurs, so no ordering of the actual ordinary coordinates
is part of the test.  At zero charge for the concatenated label
the list is read in projected names by
Lemma~\ref{affine:residual-reading}.  This includes any fixed
cylinder of its labels by stabilization of the residual images.
The predictions of the whole bounded list on these cylinders have
vanishing mean squared error.  Lemma~\ref{affine:zero-reading} and
Theorem~\ref{affine:adaptive} therefore give membership in
\(\mathcal A_\infty\), including the sum of the indicated weights.
Polynomial interpolation permits any joint test of the bounded
sizes.  Exhaust the localizations and use a determining algebra for
the countable record.  This proves the source conditional mean
assertion for all tests.  Apply the last observation of
Chapter~\ref{affine:adaptive-chapter} to the kernel of
Chapter~\ref{affine:orientation}.  Each fixed old word can be used
as exterior on \(O^+\) and the same output is sampled on the whole
reservoir.  The constraints persist under disintegration and
restriction.  This proves (a).

For (b) use precisely the same normalized sums for every moment
test.  The decisions on the reservoir are permissible weights in
Theorem~\ref{affine:incidence}, since their readings are on \(J_H\).
In the unlinked case the extra cardinalities use the joint marker
test of Lemmas~\ref{affine:marker} and~\ref{affine:unlinked-moments}.
In particular the zero-charge condition on all appended columns
enters that incidence calculation.  In the linked case the named
diagram and parity weights were included in
Proposition~\ref{affine:linked-law}.  Thus the two propositions
apply conditionally on exactly the record above.  The required
local bounds follow from the choices in \(\Xi'\) and the fixed
bounds on the \(e_i\) and in Lemma~\ref{affine:public}.

For the last assertion we can use the actual direction codes.
They are in \(D\) by Chapter~\ref{affine:slopes}, as are the
intrinsic relation spaces by Lemma~\ref{affine:intrinsic-slope}.
The activation and the remaining data, including \(N_i\), use
these objects only.  Each is invariant under fresh time translations,
which translate planes without changing their directions.  They
are also invariant under the original \(A\)-shifts on all ordinary
rows.  Indeed \(g\) is in \(\mathcal I_A\), the old operations
commute with those shifts and the projections used for the slope
laws commute with them as well.  Concretely the true slope maps
are calculated from the directions, and their conditional laws
on \(J_H\) inherit these invariances.  Uniqueness passes them
to the intrinsic spaces.  The full pin field here is the same
\(D\) used for \(g\) and in \(J_H\) on the fresh family.  Taking
the conditional expectation over the additional finite choices
gives the stated membership and invariances.  This argument needs
no assertion that actual direction codes lie in the adaptive
field.
\end{proof}

\section{A count detected at every word}

For each fixed \(L\) there is a number \(\delta_L>0\), independent
of the chart size and record, such that almost surely on
\eqref{affine:saturated} at every selected slot
\begin{equation}\label{affine:tail}
                    \Prob(N_i\ge L\mid\mathcal E)\ge\delta_L.
\end{equation}
Indeed in the unlinked case \(N_i\ge K_i\) and the latter has
the rectangular nullity law of Proposition~\ref{affine:unlinked-law}
in cardinality form.  There are only finitely many possible fields
and defects.  Use Lemma~\ref{frame:count-tail}.  In the linked case
the principal count sums \(q^j\1_{\{u\in\mathcal L'\}}\) over
\(S_i\), with \(\mathcal L'\) the model subspace of
Lemma~\ref{frame:linked-moments}.  There is a Lagrangian \(S_i^*\)
at bounded prime-field distance, say at most \(B\).  Hence
\[
            |S_i\cap\mathcal L'|\ \ge\
                     p^{-B}|S_i^*\cap\mathcal L'|
\]
by intersecting also with \(S_i^*\).  The corresponding count on
\(S_i^*\) has the full linked kernel law, by taking that Lagrangian
to the horizontal by an isometry as in Theorem~\ref{frame:incidence}.
The possible parity switch is harmless, since both parities have
positive tails at any fixed level by Lemma~\ref{frame:count-tail}.
This proves \eqref{affine:tail} even when the common diagram
dimension is unbounded.

Write \(Z(X)=|Y(X)|^8\).  We claim that for every selected slot
at its indicated word \(w\),
\begin{equation}\label{affine:detector}
  \E[\,\1_{\{N_i\ge L\}} Z(X_w)\mid\mathcal E\,]
     \ \ge\ \frac{c_3^2 L}{(C_0')^2}
                           \Prob(N_i\ge L\mid\mathcal E)
\end{equation}
on \eqref{affine:saturated}.  Fix the actual word of the reservoir
by splitting according to the restriction, which belongs to the
record.  Multiply by a nonnegative bounded record test on this
piece.  Let \(W\) denote the conditional mean on the source of
that test times \(\1_{\{N_i\ge L\}}\).  At growing windows \(V\)
of fresh rows, \eqref{affine:vertical-moments} and the intrinsic
matches imply
\[
 \begin{split}
 c_3^2 L\,\E W
 &\le \liminf_V \E\left[W\,\E_{s\in S^V}
                           (U_s g_w(\mathrm{total}))^2\right] \\
 &\le \liminf_V \E\left[W\,\E_{s\in S^V}
           P_{D_C\cap\mathcal I_A} U_s |f_w|^4\right].
 \end{split}
\]
For the first inequality the finite plane has the required time
index and mass outside vanishing error probability on the named
event.  The right side of the finite bound is independent of the
name, so averaging gives the asserted lower bound, with errors
tending to zero.  For the second use Jensen, the global formula
for the posterior total and commutation with the old setting.
By Lemma~\ref{affine:record} and \(D\subset D_C\) the last
expectation is \(\E[W |f_w|^4]\) for every \(V\).  Use
\eqref{affine:jensen}, and the independence of the name choices
and the output given the source.  This proves
\eqref{affine:detector} by testing, simultaneously for the finitely
many words.

Choose \(L\) so large that \(c_3^2 L/(C_0')^2-\mu Z\ge1\).
Together \eqref{affine:tail} and \eqref{affine:detector} give a
pairing of the centered test \(Z-\mu Z\) with
\(\1_{\{N_i\ge L\}}\) of at least \(\delta_L\) at every word.
Take a bounded continuous approximation of \(Z\) in \(L^1(\mu)\)
with error less than \(\delta_L/4\).  Centering this test retains
a pairing of at least \(\delta_L/2\) by
Lemma~\ref{affine:record}(a).  The same test works for all charts.

\begin{proof}[Completion of the proof of Theorem~\ref{affine:exclude}]
For each desired size take a record value on
\eqref{affine:saturated} with all the preceding conditional conclusions,
possible since the event has positive probability.  Restrict the
conditional response law to the chart selected by that record.
It is legal, with the given extreme one-word law \(\mu\).
By Lemma~\ref{affine:record}(b) the count law on this chart has
the deterministic block description of Theorem~\ref{frame:incidence},
or is a limit of those laws on this fixed chart.  In the latter
case the realizing configurations of Proposition~\ref{affine:unlinked-law}
are used to represent the count law alone.  The conditional coupling
with the response is the one just obtained from the record.  All
local bounds are uniform and there is one selected count per word.
The uniform positive pairings with the centered bounded continuous
test contradict Theorem~\ref{frame:incidence} as the desired sizes
increase.  This excludes \eqref{affine:positive}.
\end{proof}

% --- hidden1 ---
\chapter[Proper time groups]{A harmonic atom on a proper time group}\label{hidden:setup}

This chapter and the next two treat a possible atom after the
harmonic construction. We show that an atom along a nonzero time
subgroup leads to positive energy on the whole time group. We use
the actual finite abelian groups throughout. No splitting of a
subgroup or of a quotient map is required.

\section{Inputs and the assertion}

Use nonzero finite abelian groups $A,S$ with duals $Q,C$,
respectively, and write
\[
                   F=A\oplus S,\qquad \widehat F=Q\oplus C.
\]
Group operations, including those on dual groups, are written
additively. Character evaluations are written multiplicatively.
Let $\mathscr I=J$ be the shifted $r$-rows of the block system
of \cref{lem:block-realization,lem:temporary}, with the inputs unmarked. We use permutation
invariance across copies of each block size, and within each
block. A patch below consists of all internal shift rows of a
finite list of whole blocks. An infinite subpool of blocks
will contain infinitely many copies of each size, and growing
patches in it exhaust all its rows. Any fixed patch can
therefore be copied disjointly infinitely often in every
such subpool. A shift uses finitely many rows. Use the
positive harmonic measure and its scalar observation
\begin{equation}\label{hidden:h}
    g=M_C^i P_{D_C\cap I_A}\nu,\quad i\ge1,\qquad
    h=\sum_{\lambda\in Q^{\mathscr I}}\eta(\lambda)g(\{\lambda\}).
\end{equation}
Only atoms occur in the sum. The total mass has all finite moments,
and $\eta$ is a Haar character on the countable group of labels
including the atoms of the translates under consideration. The
genuine shift action $U$ on the lift uses $A$ to multiply the
summands by their labels and $S$ to translate the masses, keeping
the character fixed. We use $I_T$ for invariance under shifts by
a subgroup $T$ on the indicated rows and $I_{T,V}$ for invariance
on just $V$. For $s\in S$ write $I_s=I_{\langle s\rangle}$.
The following are the inputs from the harmonic and comparison
arguments.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $0\ne s\in S$ and $0\ne a\in A$, the image of
$P_{I_s}g$ by coordinatewise evaluation at $a$ is diffuse almost
surely. The projection here acts on cylinder masses. In particular
$P_{I_s}g$ is diffuse.
\item For a nonzero $T\le S$ the original projected mass
$P_{D_C\cap I_{\widetilde T}}|f_0|^2$ is lower-measurable, where
$\widetilde T$ denotes the preimage in the original group $G$
of $T\le S=G/A$ and $f_0$ is the probe defining $\nu$.
Here $\nu$ has total mass $P_{I_A}|f_0|^2$. This is the strict
product conclusion of Lemma~\ref{lem:strict-product}, with
size bound
$|G|^2/(|C||A||T|)=|G|/|T|<|G|$.
Use the original lower conditional response law, and that $f_0$
is the conditional mean on the source of a fixed finite
linear combination of the sampled centered observations with
bounded conditional second moments on the lower field.
\item For reserve cuts use the compensated comparisons of
Lemmas~\ref{lem:star}, \ref{lem:local-range},
\ref{lem:bypass} and~\ref{lem:zero-extension}. We specify the
finite comparisons and the full diagonal input below. The latter
uses Lemma~\ref{compact:posterior}, including the hypotheses on
the bounded-cutoff vectors there.
\end{enumerate}

For an observation $v$ and a finite row set $V$ define
\[
 \mathcal U_{T,V}(v)=
       \E_{t,t'\in T^V}\E\,
            v\,\overline{U_t v}\,\overline{U_{t'}v}\,U_{t+t'}v .
\]
An absolute $T$ atom means that the limit on exhausting
$\mathscr I$ is positive. This is the ordinary fourth-power
criterion, with no additional base beyond the invariants.

\begin{theorem}\label{hidden:exclude}
Under the indicated hypotheses, if $h$ has an absolute atom on
some nonzero $T\le S$, it has an absolute $S$ atom. In particular
it then satisfies the positive energy condition
\eqref{affine:positive} with $g^0=g$ and $S_0=S$.
\end{theorem}

For the last implication, expand the parallelogram product in
\eqref{hidden:h} and integrate $\eta$. The surviving terms have
alternating sum zero on the full labels and are nonnegative.
Use a common independent uniform time translation on the
window and then coarsen to the window labels. This gives the
asserted energy lower bound. For the first assertion, assume
for a contradiction that $0<T<S$ is maximal with an absolute
atom. Write
\[
                              B=S/T.
\]
In particular $B\ne0$. From here on $B$ denotes this quotient,
and $\widehat B$ is viewed as a subgroup of $C$.

\section{A reserve cut}

We recall two elementary facts about the absolute atom criterion.
For any $v\in L^4$,
\[
       \mathcal U_{T,V}(v)
                  =\sum_{\lambda\in\widehat T^V}
                                      \E|P^{T,V}_\lambda v|^4
\]
by Fourier inversion on the finite orbit, where $P^{T,V}_\lambda$
is the normalized character projection. These averages decrease
on increasing $V$. Indeed for either increment, with the other
fixed, the average is the quadratic form of an invariant projection
applied to the product of two translates. One can enlarge the two
increment subgroups in turn.

The limit is the expected sum of squared atom masses of the
random spectral measure with cylinder masses
$P_{I_T}|P^{T,V}_\lambda v|^2$. For the upper bound, group the
nonnegative squared moduli on the finer window $V$ by their
restrictions to a fixed $W\subset V$. Each grouped sum is
$P_{I_{T,V}}|P^{T,W}_\lambda v|^2$ by finite Parseval on the
orbit. The sum of the squares of these grouped sums bounds the
fourth-power sum. First exhaust $V$ and then $W$. For the lower
bound use conditional Jensen on the individual terms. The cylinder
masses are consistent by averaging out the distinct frequencies,
and the decreasing cylinder collision probabilities converge to
the squared atom sums. Absence of atoms of this measure defines
a closed linear subspace even in $L^2$. For linear combinations
use the squared triangle bound on each cylinder. For closure
use that changing $v$ to $v'$ changes the random measure in
expected total variation by at most
$(\|v\|_2+\|v'\|_2)\|v-v'\|_2$, by Cauchy--Schwarz and Parseval
on every finite prefix and then exhaustion.

For every nonzero $(a,s)\in F$ the invariant projection of $h$
along its cyclic subgroup vanishes. If $s\ne0$, average the
autocorrelation over shifts on a growing window. Haar integration
requires equal labels in the two factors. Dropping the unit
phases and retaining equality only on a fixed smaller prefix
bounds the result in absolute value by the corresponding expected
cylinder collision for $g$ and its time translate. After averaging
and exhausting the window this is the sum of squared norms of
the cylinder masses of $P_{I_s}g$. It tends to zero by (i). If
$s=0$, averaging the character selects labels identically trivial
at $a$, of zero mass by (i) on taking expectation.

It follows that the spectral frequency array of $h$ generates
$\widehat F$ almost surely for its spectral measure. Otherwise
all frequencies annihilate some common nonzero element of $F$,
one of finitely many choices. On any separate infinite reserve
subpool, designate one row in each block. Every occurring
frequency occurs on infinitely many of the designated rows
almost surely. Indeed compare each fixed row with the
designated rows of infinitely many other blocks of its own
size, by exchangeability of this part of the spectral law. In an exchangeable sequence
the event that a specified entry has a value occurring only
finitely often has probability zero, by symmetry and counting.
Apply this simultaneously to the countably many rows.

Take a fixed finite reserve of rows with prescribed frequencies
giving sufficiently many spare copies of generators and of all
required charges $(0,c)$, $c\in C$. A charge can be furnished
by switching a list of the actual rows together. Repetitions of
each generating value supply bounded disjoint lists for all these
choices and leave a spare set realizing every residue. Take
a growing list exhausting the designated reserve rows and
require every charge actually occurring on the list to occur
at least $4|F|+2$ times. Since the charge
alphabet is finite, the spectral mass of successful choices
tends to the full mass along growing reserves. Thus the sum of
successful cuts approximates $h$ in $L^2$. By closedness of the
no-atom subspace one fixed successful cut $f$ has an absolute
$T$ atom. On a separate infinite subpool write $I$ for
its shift rows. The atom persists on $I$, since
restricting the increments only increases the fourth-power
averages. Below $V$ increases to $I$ along complete finite
patches. The pool $O$ of unshifted sites remains available
for every fresh comparison.

Here and below reserve cuts can be written on the countable
list of full atom labels. A cut specifying $\ell$ on the
$A$ part of the reserve and $v$ on the $S$ part gives the
coefficient
\[
       \1_{\{\lambda|_{\rm reserve}=\ell\}}\,
                \eta(\lambda)P^{S,\rm reserve}_v g(\{\lambda\}).
\]
The finite sum in this projection translates the masses at
fixed labels. Aggregate the coefficients with equal restrictions
$\zeta=\lambda|_I$ and denote their sum by $z_\zeta$. Define
\[
        f=\sum_\zeta z_\zeta,\qquad
        \mu_1=\sum_\zeta |z_\zeta|\delta_\zeta,\qquad
        G_0=\mu_1(\mathrm{total}).
\]
This aggregation allows coinciding restrictions without any
identification of full labels. For $A$ shifts on $I$ the
coefficients transform by $\zeta$, and the positive measure
is bounded by the restriction to $I$ of a finite average of
fixed reserve time translates of $g$. The total mass has all
finite moments.

The projected diffuseness in (i) holds on $I$ for these
dominating measures and for $\mu_1$. For the original unmarked
measure one can compute every finite label and time test inside
$I$ by exchangeability. More precisely use the sum of squared
norms of projected cylinder masses on a fixed label window,
with the projection taken on a larger finite time window.
First exhaust time and then increase the label window.
The finite values can be copied into $I$ with all incidences
unchanged. The projections on $I$ in these statements act
also on the extended system, since on the original variables
they are limits of the same averages. Translates commute with
them, and positive domination gives the result for $\mu_1$.

We also have a deterministic bound
\begin{equation}\label{hidden:bound}
                             P_{I_T}G_0\le K .
\end{equation}
Indeed on the original $g(\mathrm{total})$ the projection using
$I$ alone equals the one on all ordinary rows. The invariant
subspaces are nested and the squared norms of the projections
agree by exchangeability on complete finite patches. Before
the positive probability-preserving multiplier $M_C^i$, the
projected mass is the lower variable in (ii), by commutation
of the projections. Its bound follows by pairing with the
indicators of its upper level sets. On these lower-measurable
sets the mean of $|f_0|^2$ is bounded by the conditional
second-moment bound times the squared sum of absolute
coefficients in the response expansion of $f_0$, using
conditional Jensen first for its sampling kernel. Since the
level sets belong to the projecting field too, this bounds
the variable itself. The positive multiplier commutes with
time and preserves the bound. Use finally the domination by
a probability average of translates.

\section{The comparison input on the cut}\label{hidden:comparison}

Take $m\ge2$ Boolean masks $H_1,\ldots,H_m$ on $V$, with
$H_0=0$. Overlaps are allowed. Use just the raw assignments
$0,H_1,\ldots,H_m$ with the reserve rows. Denote the vector
of all actual reserve bits by $n$ and its total prescribed
$Q\oplus C$ charge by $\sigma(n)$. The following are generated
low fields in the increasing common zero background on $I$.
In each comparison below $n,n'$ specify the pin displacement
$n'-n$, with \emph{all unchanged pin entries free} as in
\cref{lem:star}. In particular the low ratio is required
to be the same at all common values of those entries.
Other unmentioned common entries are also free.
\begin{itemize}
\item $D$ compares $(0,n)$ with $(0,n')$ whenever
$\sigma(n)-\sigma(n')\in 0\oplus C$.
\item $\mathcal C_e$, for $e\in C^m$ and $e_0=0$, compares
$(i,n)$ with $(j,n')$ whenever
\[
                 (0,e_i)+\sigma(n)=(0,e_j)+\sigma(n').
\]
Here $(i,n)$ uses assignment $H_i$.
\item $\mathcal B_i'$ compares $0$ and $H_i$ for every
common reserve setting. Put
$\mathcal B_i=\bigcap_{j\ne i,\ j\ge1}\mathcal B_j'$.
The field $\mathcal B_{ij}$ uses the comparisons for masks
outside $i,j$ as well as the change $H_i$ to $H_j$ at every
common reserve setting.
\end{itemize}
Thus a specified list furnishing one reserve charge can be
switched with every other individual reserve bit at any common
value. The projections commute, and paths of comparisons can
be composed by Lemmas~\ref{lem:local-range}, \ref{lem:bypass}
and~\ref{lem:zero-extension}. A finite cut $P^{A,V}_\lambda f$
with $\lambda(H_i)=0$ for all $i$, followed by the
$S^m$-frequency cut $e$ on the masks, belongs to
$\mathcal C_e$, also after time translation. Here
$\lambda(H_i)=\sum_{j\in V}(H_i)_j\lambda_j$.
This is the equal-displacement test of Lemma~\ref{lem:star}
on a full finite cut, summed over the compatible cuts. It
requires no raw setting for the sum of overlapping masks.
The corresponding single-mask assertion holds with the other
mask frequencies unrestricted.

For $0\ne c\in\widehat B$ of prime order use the enlarged field
$D_c^\circ$ of the cyclic pin group generated by $(0,c)$,
with the increasing zero background on $I$, independent of the
masks. Equivalently one imposes the neutral pin comparisons and
a specified reserve switch for $(0,c)$ with spare pins, by
\cref{lem:star}(i). On the relative square over this field we use
\begin{equation}\label{hidden:posterior}
                 J_F(f\otimes\bar f)=0 ,
\end{equation}
where $J_F$ projects to the diagonal invariants for $F$ on
$I$. This is the full posterior conclusion of
Lemma~\ref{compact:posterior} under the harmonic cutoff hypotheses
there. To pass from the bounded positive-band approximations
to \eqref{hidden:h} apply the same fixed reserve cut to each.
The desired vanishing is closed under $L^2$ convergence here.
For detail, the norm of the difference of the corresponding
diagonals in $L^1$ of the relative square is bounded by
$(\|v\|_2+\|v'\|_2)\|v-v'\|_2$ for inputs $v,v'$, by
Cauchy--Schwarz and the marginal laws. Conditional expectation
is $L^1$ contractive and the final input has fourth moment.
The generated-field memberships of the cut variables pass by
$L^2$ closure. This specifies the use of (iii).

\section{The compressed time table}

Choose the $m$ masks by independent fair bits at each row and
column. Denote by $Hv$ the ordinary shift with entries
$\sum_i(H_i)_j v_i$ at $j$, for any group-valued $v$.
Discard placements in which some column has no row where just
that column is one. At fixed $m$ the discarded probability tends
to zero. On the remaining placements $H$ is injective on all the
groups in use, also after taking the quotient by $T$. Our limits
are first $V\uparrow I$ with $m$ fixed, then $m\to\infty$.
Errors denoted $o_V(1)$ may depend on $m$ and tend to zero in
the first limit.

Write
\[
     N=|T|^{|V|},\qquad N_0=N/|Q|^m,\qquad q=|B|^m,\qquad
     \mathcal L=T^V+H(S^m)\le S^V .
\]
Then $|\mathcal L|=Nq$. The index group is
\[
        \mathcal A_H=(T^V/H(T^m))\times
              \{\lambda\in Q^V:\lambda(H)=0\}.
\]
Write $z=(\dot t,\lambda)$ in this group and choose a
deterministic representative $t$ for each $\dot t$. In a slot
$u\in B^m$ the points counted at $z$ are at the times
\begin{equation}\label{hidden:times}
              t+Hv,\qquad v\in S^m,\quad v\bmod T=u .
\end{equation}
Every time in $\mathcal L$ occurs exactly once at its
corresponding $\dot t,v$. At a threshold $\tau>0$ use the
finite counting measure
\[
                  \Pi=\sum_{\zeta:\,|z_\zeta|\ge\tau}\delta_\zeta .
\]
Let $L(z,u)$ count, over the times \eqref{hidden:times}, all
atoms of the translated $\Pi$ in the cylinder $[\lambda]$ on $V$.

We first record two consequences of projected diffuseness.

\begin{lemma}\label{hidden:charge}
Take a fixed number of positive measures dominated by constant
multiples of $\mu_1$, with separate deterministic time translations
allowed, including translations depending on the window.
Sample labels with their product masses after further independent
uniform times in $T^V$. For every nonzero character on the group
of their label tuples at one row, the number of rows in $V$
where the character is not one tends to infinity in integrated
product mass. This means that for every fixed bound the integrated
mass of tuples below that bound tends to zero. The assertion is
uniform in the initial deterministic translations. It still holds
with factors bounded by products of a fixed number of translated
total masses having uniformly bounded moments of every order.
\end{lemma}

\begin{proof}
Restrict the labels first to a smaller fixed patch. The independent
time averages of the cylinder masses there tend in every finite
$L^p$ to their $I_T$ averages up to the respective initial
translations, by commutation and invariance of norms. It suffices
by domination to use $\mu_1$ throughout. A nontrivial character
of a tuple is nontrivial on at least one label. The corresponding
projection of $P_{I_T}\mu_1$ is diffuse, since $T$ contains a
nonzero cyclic direction and the extra averaging preserves
diffuseness by the squared cylinder estimate. The largest mass
in a Hamming ball of a fixed radius $R$ in this projected
measure on growing prefixes tends to zero in mean. Its square
is bounded by the product mass of pairs at distance at most $2R$,
which decreases to zero by diffuseness, since each infinite
sequence has only countably many finite modifications. This
bound is uniform in the center determined by the other labels.
The initial translations preserve the norms of these bounds.
Use H\"older and the total-mass moments to handle the other
labels, and make the smaller patch arbitrarily large. The
additional total-mass factors in the assertion can first be
truncated and then restored by H\"older.
\end{proof}

For measures sampled as in Lemma~\ref{hidden:charge} independently
of $H$, joint mask charges are therefore uniform in integrated
product mass, up to $o_V(1)$ at fixed $m$. More precisely the
integrated absolute discrepancy of the mask probability at any
given charge from the uniform probability tends to zero. Expand
in characters on the finite charge group. Any nontrivial term
includes a column testing a nontrivial tuple character. On each
row where it is nontrivial the independent fair bit contributes
a factor of modulus at most some $\rho<1$, proving the assertion.

\begin{lemma}\label{hidden:cross}
For distinct fixed $v,v'\in S^m$,
\[
     \E_H\E\sum_{\lambda\in Q^V}
     (U_{Hv}\mu_1)([\lambda])\,(U_{Hv'}\mu_1)([\lambda])
                                  \longrightarrow0 .
\]
\end{lemma}

\begin{proof}
By stationarity subtract the first time. Take a nonzero coordinate
$s$ of $v'-v$. In the time spectrum the mean multiplier of the
remaining shift has modulus at most $\rho^j$, for some $\rho<1$,
on a frequency nontrivial at $s$ on $j$ rows in $V$. This follows
by averaging just that column of fair bits. This upper bound is
the multiplier of the mean invariant projection for $\langle s\rangle$
on a random thinning $R$ of $V$ of retention $1-\rho$. Apply the
spectral bound to each cylinder autocorrelation. The expression
in the lemma is at most
\[
              \E_R\sum_\lambda
                       \|P_{I_{s,R}}\mu_1([\lambda])\|_2^2 .
\]
By positivity, Jensen and commutation this is bounded by the
same expression with $g$ in place of $\mu_1$, since the latter
is dominated by an average of fixed translates. With probability
tending to one the thinning contains the whole row set of a
patch of any prescribed fixed list of block sizes, by
independent disjoint trials. Reduce the time projection to that
patch alone, then coarsen the labels to the same patch. Both
steps increase the upper bound by projection order and positivity,
respectively. The result has the unmarked value on the
prescribed patch by exchangeability of block copies. As these
patches exhaust the shift rows this tends
to zero, since we can first coarsen the labels to any fixed
smaller patch, exhaust time, and then refine the labels using
(i). On failure use the second moment of the total mass.
\end{proof}

For each $u$ and any chosen lift $\widetilde u\in S^m$,
\begin{equation}\label{hidden:capacity}
       \frac1{N_0}\sum_z L(z,u)=
            U_{H\widetilde u}P_{I_T}\Pi(\mathrm{total})+o_V(1)
                             \quad\text{in integrated } L^2 .
\end{equation}
The main term is at most $K/\tau$ by \eqref{hidden:bound}.
Indeed the left side is
\[
    |Q|^m\E_{t\in T^V}\sum_{\lambda(H)=0}
                      (U_{H\widetilde u+t}\Pi)([\lambda]).
\]
Remove the common translation at fixed masks in the squared
error by stationarity. Replacing the zero charge test by
$|Q|^{-m}$ costs $o_V(1)$ in squared norm by expanding the
square and using the joint charge conclusion for two
independent times, with $\Pi\le\mu_1/\tau$. The unrestricted
average converges by the mean ergodic theorem. Normalized
totals have bounded moments of every fixed order at fixed $m$
by Jensen. The discarded placements are harmless by these bounds.

For a sufficiently small continuity threshold $\tau>0$ we have
\begin{equation}\label{hidden:energy}
 \liminf_{V\uparrow I}
  \frac1{qN_0^3}\E_H\E\sum_{u\in B^m}
       \sum_{z_1-z_2-z_3+z_4=0}\prod_{j=1}^4 L(z_j,u)
                               \ge\delta>0 ,
\end{equation}
with $\delta$ independent of $m$. Here continuity means that
the expected number of coefficients of modulus exactly $\tau$
is zero. Such thresholds are available since above every
positive level the expected count is finite. To prove the bound
start with the positive lower limit of $\mathcal U_{T,V}(f)$.
Insert a common uniform time in $T^V$ and a common $A^V$
translation by stationarity. The four times satisfy the
parallelogram relation, with the first three independent and
uniform. In the expansion in $z_\zeta$ the $A$ average enforces
the alternating relation on the prefix labels on $V$. Taking
absolute values gives a positive four-mass upper bound. Restrict
the masses in it to moduli between $2\tau$ and a fixed large
constant. This costs arbitrarily little uniformly in $V$ by
H\"older and dominated convergence for the omitted mass of
the absolutely summable list. Thus the uncompressed count with
$\Pi$, summed over these time and prefix relations and divided
by $N^3$, has a positive lower bound.

In a fixed slot translate the whole sample by $H\widetilde u$.
By stationarity at fixed $H$ this does not change the expected
bound. The probability that all the first three labels have
zero mask charge is $|Q|^{-3m}$ up to an integrated $o_V(1)$
error by Lemma~\ref{hidden:charge} after removing the common
translation. The extra fourth measure can be bounded by its
total in this error estimate. The fourth charge is then zero
automatically. Passing to the $z$ variables in the slot
preserves all these relations and counts, allowing additional
terms by positivity. This proves \eqref{hidden:energy} since
$N^3|Q|^{-3m}=N_0^3$.

\section{One point at each occupied index}

We may keep just indices $z$ with exactly one atom counted
over all slots, putting a unit point there and recording its
address $v_z\in S^m$ from \eqref{hidden:times}, with slot
$u_z=v_z\bmod T$. The expected number of discarded occurrences
is $o_V(N_0q)$ at fixed $m$. To see this, within one translated
measure the sum over cylinders of the mass other than their
largest atom tends to zero in $L^1$. Retain first a finite
atom list, eventually in distinct cylinders, and use domination
by the total mass. This remains true at each index by
stationarity at fixed mask placements. Between distinct $v$
values use Lemma~\ref{hidden:cross}, subtracting the common
time $t$ by stationarity. Each collision of $\tau$-heavy atoms
costs at least $\tau^2$ in the corresponding cross product.
Summing over the boundedly many $v$ at fixed $m$ and the
time representatives proves the assertion.

These discards preserve the capacity bound in probability
and the energy lower bound. For detail, let $D_z$ be the
discarded multiplicity at $z$, and let $L_{\rm tot}(z)$
be the total original multiplicity there. In a quartet with
one prescribed bad occurrence, weight the other three by
$L_{\rm tot}$. Sum freely over the next two indices and use
the relation to determine the fourth. To justify neglecting
large fourth multiplicities, one may truncate first at a
fixed large bound on the total count at each of the four
corresponding time representatives, summing over its $|S|^m$
possible lifts. The normalized contribution from truncation
is uniformly small at fixed $m$. Indeed the first three time
classes range freely, the fourth is fixed by their relation,
and taking any three parametrizes all four. Dropping the
label constraints bounds the label sums by the product of
these four total counts. Under this finite uniform triple
average and the sample law each total count has bounded
moments of all orders, by stationarity and the mass bound.
H\"older controls the tails. In the truncated sum a prescribed
bad point leaves at most a fixed constant times $N^2$ in
weight, so the assertion follows from $\E\sum_z D_z=o_V(N_0q)$.
This also justifies the same operation for any later removal
of a negligible number of points.

% --- hidden2 ---
\chapter[Conditional addresses]{Conditional distributions of the addresses}\label{hidden:addresses}

\section{Predictions by compensated comparisons}

Put $p_\lambda=P^{A,V}_\lambda f$ for a prefix $\lambda\in Q^V$.
Thus $p_\lambda$ is the sum of $z_\zeta$ over that cylinder.
For $e\in C^m$ and $z=(\dot t,\lambda)\in\mathcal A_H$ let
\begin{equation}\label{hidden:table}
          X_{e,z}=\sum_{v\in S^m}\overline{e(v)}
                                      U_{t+Hv}p_\lambda .
\end{equation}
Since $\lambda(H)=0$, this belongs to $\mathcal C_e$ by
Section~\ref{hidden:comparison}. Let $E_z$ be the event that
$z$ carries the unique point retained at the end of
Chapter~\ref{hidden:setup}. For each such point there is a
complex number $\theta_z$ of modulus at least $\tau$, namely
its translated atom coefficient, with
\begin{align}
 \E_H\E\sum_z \1_{E_z}
      |X_{e,z}-\theta_z\overline{e(v_z)}|
                              &=o_V(N_0q),\label{hidden:approx}\\
 \E_H\E\sum_z
     |\1_{\{|X_{e,z}|\ge\tau\}}-\1_{E_z}|
                              &=o_V(N_0q).\label{hidden:flags}
\end{align}
For the first estimate use again the mass other than the largest
atom within a cylinder. The competing mass on other translates
at a retained point is at most $\tau^{-1}$ times the corresponding
cross products, controlled by Lemma~\ref{hidden:cross}. In fact
the same comparisons with an arbitrarily small fixed lower
threshold show that the sum of mass other than the largest
coefficient at each $z$ over \emph{all} its translates is
$o_V(N_0q)$ in mean. Indeed the total mass below the smaller
threshold is arbitrarily small after normalization at fixed $m$
by absolute summability, while collisions above it have vanishing
scaled count and their mass is controlled by truncating total
masses as in Chapter~\ref{hidden:setup}. The modulus of each
displayed sum differs from the largest modulus by at most this
competing mass. Use first a small interval about $\tau$ and then
continuity of its expected count to get \eqref{hidden:flags}.
All bounds hold simultaneously for the finitely many $e$.

Define the common field
\[
              \mathcal J=D\cap\bigcap_{i=1}^m\mathcal B_i'.
\]
We work at fixed masks when discussing fields, including the
mask choice when taking conditional laws. We will call a finite
valued variable predictable on a field if there is a version
measurable on it up to $o_V(N_0q)$ summed expected errors over
the indices. Predictions on occupied points may use a fixed
default off them. Predictions available separately on each of
a fixed number of commuting fields are available on the
intersection. Indeed the squared distance to the intersection
for each indicator is at most the sum of the squared distances
to the fields, by commutation of the orthogonal projections.
Round the resulting conditional probabilities to the largest
one, with deterministic tie breaking. This costs at most a
constant times the sum of those squared errors. All these
statements are at fixed $m$.

\begin{lemma}\label{hidden:predict}
The point flags $E_z$ are predictable on $\mathcal J$.
The individual coordinates $v_{z,i}$ are predictable on
$D\cap\mathcal B_i$, and the sums $v_{z,i}+v_{z,j}$ for
$i\ne j$ on $\mathcal B_{ij}$.
\end{lemma}

\begin{proof}
By \eqref{hidden:flags} the point flags are predictable in
every $\mathcal C_e$. Their intersection is contained in
$\mathcal J$. For a reserve pair $n,n'$ of charge difference
$(0,d)$ at assignment zero, compare $(0,n)$ to $(i,n')$
using $e_i=d$, and then to $(0,n')$ using $e_i=0$.
These paths yield $D$, and all the uncompensated changes
are included as well. Conversely $\mathcal J$ suffices for
all these comparisons by composition. The inclusions of
generated fields use the path rule at common zero background
and commutation, as in Section~\ref{hidden:comparison}.

Let $e_i(c)$ denote the list with $c\in C$ in position $i$
only. For the character $\overline{c(v_{z,i})}$ take the
ratio of \eqref{hidden:table} for $e_i(c)$ and $0$, and round
to the nearest permitted character value. Use the predicted
flag and any default if the denominator vanishes. By
\eqref{hidden:approx} and the lower modulus bound the summed
error is negligible. Both expressions use the uncompensated
comparisons at every position outside $i$. For the prediction
in $D$, take $j\ne i$. Replace the two lists by
$e_i(c)+e_j(d)$ and $e_j(d)$ for each $d\in C$. These predict
the same ratio, and both expressions belong to the field
testing the $d$-compensated change at $j$. Intersect over $d$
and use the path above to get $D$. The analogous ratio with
$e_i(c)+e_j(c)$ and $0$ tests the sum of the two address
coordinates and belongs to $\mathcal B_{ij}$ since the
assignments $i,j$ have the same compensation. There are only
finitely many characters and they distinguish the addresses.
\end{proof}

We pass to a $\mathcal J$-measurable set $Z$ of indices for
which the conditional prediction errors are uniformly small.
Take the predicted flags and discard indices on which the
sum of all the conditional errors just obtained, including
errors in membership, exceeds a threshold decreasing sufficiently
slowly to zero. By Markov's inequality the expected number lost
is $o_V(N_0 q)$. On $Z$ use the true full addresses, with a
fixed default on a discrepancy. Thus changes of the point
set cost $o_V(N_0q)$ in mean. Fix a constant $C_0>K/\tau+2$.
From \eqref{hidden:capacity} and the discrepancy bound, with
probability tending to one all actual slots on $Z$ have
size at most $(C_0-1)N_0$. We may discard whole $\mathcal J$
environments on which the conditional probability of exceeding
$C_0N_0$ in any slot is not small, using again a sufficiently
slowly decreasing threshold. Also discard environments with
$|Z|>2 C_0N_0q$. The discarded probabilities tend to zero,
and the scaled sizes are uniformly integrable by the original
total count bounds and the vanishing $L^1$ discrepancy.
The original energy loss is negligible by the count estimate
at the end of Chapter~\ref{hidden:setup}. On the retained
sets accidental added points cannot lower the energy. In
summary we now have
\begin{equation}\label{hidden:Z}
 \begin{gathered}
  |Z|\le 2C_0N_0q,\qquad
  \Prob\big(\max_u |\{z\in Z:u_z=u\}|>C_0N_0
                                     \mid\mathcal J\big)=o_V(1),\\
  \liminf_{V\uparrow I}\frac1{qN_0^3}
   \E\sum_{\substack{z_1,\ldots,z_4\in Z\\z_1-z_2-z_3+z_4=0}}
             \1_{\{u_{z_1}=u_{z_2}=u_{z_3}=u_{z_4}\}}\ge\delta .
 \end{gathered}
\end{equation}
The conditional bound is uniform on retained environments,
and expectation now includes the masks. We put $Z=\varnothing$
on discarded environments.

\section{The exact description on short lists}

For any fixed length $l$, uniformly on tuples of $l$ points in $Z$,
the conditional law of their $m$ address rows in $S^l$ is within
$o_V(1)$ in total variation of the following exact type. There
is a subgroup $K'\le S^l$ and the rows are independent uniform
elements of cosets of $K'$, with a possibly different coset for
each row.

To prove this, the path rule gives
\[
 D\cap\mathcal B_i\cap\mathcal B_i'=\mathcal J,\qquad
 D\cap\mathcal B_i\cap\mathcal B_{ij}=\mathcal J .
\]
For the second equality the missing change is given by the
path $0\to H_j\to H_i$. The paired fields in each intersection
are relatively independent over $\mathcal J$, since their
conditional projections commute. Predict the $i$-th row of
a tuple on $D\cap\mathcal B_i$ and all other rows on
$\mathcal B_i'$. By Lemma~\ref{hidden:predict} and the conditional
error cutoff, each row is independent of the others jointly up
to uniform vanishing error. Likewise the sum of two rows is
independent of either one up to vanishing error, using the
second intersection and the sum prediction. These comparisons
work for tuples selected by $\mathcal J$ since the approximation
bounds hold for each such index conditionally.

For an exact law with these properties the rows are independent.
Independence of their sum from one of a pair forces the
distribution of the other to be invariant under all differences
of support points of the first. Reversing the roles shows that
their generated difference subgroups coincide and each
distribution is uniform on its coset. This holds for every
pair. Compactness of the finite probability simplex proves
the approximation just claimed, uniformly since the bounds on
the independence errors are uniform. For fixed $m$ and a fixed
maximum tuple length there are only finitely many possible
exact laws, with positive separation between distinct ones.
For sufficiently large $V$ the approximating laws are thus
uniquely determined, $\mathcal J$-measurable and consistent on
subtuples and permutations. Only bounded-length uses of this
consistency will occur, with the bound fixed before $V$ grows.

Project to $B$. For points $z_1,\ldots,z_l$ write the exact
slot law as
\begin{equation}\label{hidden:cosets}
                 u_{z_j}=b_j+\rho_j(L),\qquad
                       L=(L_1,\ldots,L_m).
\end{equation}
Here $K\le B^l$ is the projected row subgroup,
$\rho_j:K\to B$ is coordinate projection applied rowwise
and the $L_i$ are independent uniform on $K$. The $b_j$
are offsets in $B^m$ for this tuple. The truth of a relation
$\sum_j\rho_j^*c_j=0$, for $c_j\in\widehat B$, is intrinsic
to the law. It says that the corresponding character of the
tuple is deterministic on each row. Consequences of several
such relations can be used together by considering the law
on the union of their tuples. There is no need for common
offsets across the whole index set.

\section{No large class for a single character}

Fix $c\in\widehat B$ nonzero of prime order. On $Z$ put
$z_j\sim z_{j'}$ if
\begin{equation}\label{hidden:equiv}
                            \rho_j^*c=\rho_{j'}^*c
\end{equation}
in their exact pair law. Equivalently $c(u_{z_j}-u_{z_{j'}})$
is deterministic on all rows of that law. Triple consistency
gives an equivalence relation.

\begin{proposition}\label{hidden:no-heavy}
For the equivalence classes $\mathcal R$,
\[
    \lim_{m\to\infty}\limsup_{V\uparrow I}
       \E\sum_{\mathcal R}
               \left(\frac{|\mathcal R|}{N_0 q}\right)^2=0.
\]
\end{proposition}

\begin{proof}
Use $M=H_1$. For $x\in\mathcal L$ and $\lambda(H)=0$ define
\[
   X(x,\lambda)=\E_{s\in S}U_{x+Ms}p_\lambda,\qquad
   Y(x,\lambda)=\E_{s\in S}\overline{c(s)}\,U_{x+Ms}p_\lambda .
\]
We also use $c$ on $S$ by lifting from $B$. The $X$ variables
belong to $\mathcal B_1'$ and the $Y$ variables to the field of
the first change with every $c$ compensation together with
the neutral pin comparisons at zero, by
Section~\ref{hidden:comparison}. The intersection of these two
fields is contained in $D_c^\circ$. Indeed compose a compensated
first change using a reserve switch for $(0,c)$ with the
uncompensated change in reverse, retaining every untouched
pin bit free. Then use \cref{lem:star}(i). In particular the projection
of $Y(x,\lambda)\overline{Y(x',\lambda')}$ to $\mathcal B_1'$
has norm at most its projection norm to $D_c^\circ$, by
commutation.

For $x,x'$ uniform independently in $\mathcal L$ their slot
difference $d\in B^m$ is uniform. Call $d$ rich if each element
of $B$ occurs at least four times outside its first coordinate.
Consider the nonnegative number
\begin{equation}\label{hidden:P}
 \begin{split}
 P_{V,m}={}& |Q|^{2m}\E_H\E_{x,x'\in\mathcal L}
      \1_{\{d\ {\rm rich}\}}
     \sum_{\lambda(H)=\lambda'(H)=0}\\[-2mm]
 &\hspace{16mm}
     \|P_{D_c^\circ}
          (Y(x,\lambda)\overline{Y(x',\lambda')})\|_2^2 ,
 \end{split}
\end{equation}
set to zero for the discarded mask placements.

\paragraph{Upper bound.}
Apply Jensen to the two averages over $M$ in $Y$. The resulting
translations of $x,x'$ preserve their uniform laws and do not
change richness outside the first coordinate. Thus an upper
bound uses $U_xp_\lambda$ and $U_{x'}p_{\lambda'}$ in place
of the $Y$ variables. Write
\[
     x=t+H\widetilde u,\qquad x'=t'+H\widetilde u'
\]
with independent uniform $t,t'\in T^V$, $u,u'\in B^m$ and
fixed lifts of the latter. Extend this upper bound to all
mask placements using the same formula. For fixed $d=u-u'$
the mean over $t,t'$ of each squared projection norm now
depends on $H$ only through $w=Hd\in B^V$. Indeed common time
translation preserves the norm and the time difference is
uniform on the coset of $T^V$ specified by $w$. Here it is
important that $D_c^\circ$ is independent of the masks, and
that $p_\lambda$ is a cut on actual rows.

Conditional on $w$ the mask rows are independent and uniform
in the fibers
$\{h\in\{0,1\}^m:\sum_i d_i h_i=w_j\}$. On any such fiber
the mean of $\prod_i a_i^{h_i}$, for roots of unity $a_i$
of the fixed exponent under consideration, has modulus less
than one unless $a_i=\phi(d_i)$ for a character $\phi$ of
$B$. Indeed constancy on the fiber first gives equal
coefficients for equal $d_i$, by exchanging two positions
and completing their required sum with a spare position.
Compare two positions to a single position with the sum
of their $d$-values, completing the common residue with a
spare position. This gives multiplicativity, including at
zero. Richness supplies distinct positions even for repeated
values. At fixed $m$ the strict bound away from one can be
chosen uniformly since there are finitely many possibilities.

Expand the charge conditions on $\lambda,\lambda'$ in Fourier
lists $\alpha,\alpha'\in A^m$. At a row with values $(y,y')\in Q^2$
the coefficients just considered are $a_i=y(\alpha_i)y'(\alpha_i')$.
The set of pairs for which they factor through $d$ as above
is a subgroup of $Q^2$. It is proper unless both lists are
obtained by evaluating homomorphisms $B\to A$ at the $d_i$,
since taking either $y$ or $y'$ trivial and varying the other
tests all the additive identities separately. Thus there are
at most $|\operatorname{Hom}(B,A)|^2$ exceptional Fourier lists.
In every other case some nontrivial character of $Q^2$ vanishes
additively on the proper subgroup.

It follows that if every nontrivial character of the pair of
labels is nontrivial on at least $j$ rows, the conditional
probability of the two zero mask charges given $w$ is at most
\[
             |Q|^{-2m}|\operatorname{Hom}(B,A)|^2+\rho_m^j
                       \qquad(\rho_m<1).
\]
The pairs failing this condition have negligible contribution
to the unmasked matrix of projection norms for fixed $m,j$.
Indeed bound those squared norms by the integrals of
$|U_xp_\lambda|^2|U_{x'}p_{\lambda'}|^2$. Each modulus is
bounded by its translated cylinder mass of $\mu_1$. Use
Lemma~\ref{hidden:charge} at the two independent $T^V$ times,
bounding the extra powers by total masses. The estimate is
uniform over separate time translations, so it applies to
every $w$. The unmasked total is bounded uniformly by the
fourth moments of the masses. Exhaust $V$ then increase $j$,
with $m$ fixed. The normalization $|Q|^{2m}$ therefore costs
at most the fixed factor $|\operatorname{Hom}(B,A)|^2$
in the upper limit when removing the charge restrictions.

After also dropping richness we have the identity at fixed $H$
\begin{align*}
 &\E_{x,x'\in\mathcal L}\sum_{\lambda,\lambda'}
   \|P_{D_c^\circ}
       ((U_x p_\lambda)\overline{U_{x'}p_{\lambda'}})\|_2^2\\
 &\hspace{24mm}
 =\|J_{A^V\oplus\mathcal L}(f\otimes\bar f)\|^2_
                                {L^2(\Omega^2_{D_c^\circ})}.
\end{align*}
It follows from Parseval in the two independent $A^V$ shifts
and the relative-square identity for the average over all the
shifts. The representation by $t,u$ is uniform on $\mathcal L$
even for deficient placements, since each coset of $T^V$ has
the same number of preimages. The mean over $H$ of the right
side tends to zero in the successive limits. Indeed the
$A^V\oplus T^V$ average kills frequencies nontrivial there.
For any remaining frequency nontrivial on $V$, fixing all
but one row on which it is nontrivial gives probability at
most $2^{-m}$ of annihilating all the independent mask shifts.
Equivalently, each additional column is a fair choice between
two distinct values of a character sum when its other entries
are fixed. The spectral theorem and exhaustion of $V$ now give
the claim by \eqref{hidden:posterior}. We have proved
\begin{equation}\label{hidden:P-zero}
                \lim_{m\to\infty}\limsup_{V\uparrow I}P_{V,m}=0 .
\end{equation}

\paragraph{Lower bound.}
For a good placement each $x$ has the unique expression
$x=t+Hw$ with $t$ the chosen representative of its time class
and $w\in S^m$. For $z=(\dot t,\lambda)\in Z$ call it a hit
at $x$ when
\[
                            w_i=v_{z,i}\quad(i>1).
\]
The event is predictable on $\mathcal B_1'$ by
Lemma~\ref{hidden:predict}, since $\mathcal B_i\subset\mathcal B_1'$
for $i>1$. At a true retained hit $X$ and $Y$ above have,
up to the errors of \eqref{hidden:approx}, common magnitude at
least $\tau/|S|$ and phase ratio
\[
                 \overline{c(v_{z,1}-w_1)}.
\]
Indeed their first-column sums each contain the one dominant
coefficient and the other terms are bounded by the same competing
mass as in that estimate. In a pair of hits with $z\sim z'$
the ratio of the $Y$ product in \eqref{hidden:P} to the
corresponding $X$ product is therefore predicted on
$\mathcal B_1'$. The factor $c(v_{z,1}-v_{z',1})$ is determined
in the exact pair law by \eqref{hidden:equiv}, and its
prediction uses only $\mathcal J$. All remaining corrections
are the known $w,w'$ factors. The use of full $S$ addresses
at the other positions is essential here.

To check the normalizations use the index measure in
\eqref{hidden:P}, including the two sums, the mask and time
averages and $|Q|^{2m}$, together with the sample measure.
Before the richness condition the measure of equivalent hit
pairs is
\begin{equation}\label{hidden:hit-mass}
                  |S|^2\E\sum_{\mathcal R}
                         (|\mathcal R|/(N_0 q))^2 .
\end{equation}
There are exactly $|S|$ choices per point and
$|\mathcal L|=Nq$. At fixed $m$ the total index measure from
pairs in $Z$ even without hits is bounded by
$|S|^{2m}(2C_0)^2$. Thus the uniform conditional hit and
phase prediction errors are negligible for each fixed $m$.
The summed errors at the retained points, including any
membership discrepancies, are negligible on this measure
too by \eqref{hidden:approx}, \eqref{hidden:flags} and the
bound on $|Z|$. The loss from imposing richness tends to zero
in the successive limits. Indeed on hits the slot differences
outside coordinate one are the corresponding differences of
the actual slots. On the event of the capacity bound in
\eqref{hidden:Z}, a given difference accounts for at most
$q(C_0N_0)^2$ point pairs. The non-rich differences number
$o(q)$ as $m$ grows by the elementary law of large numbers.
The capacity failure contributes $o_V(1)$ at fixed $m$.

Use as a test the unit phase of the $X$ product times the
predicted ratio on predicted equivalent hits with rich
difference, zero elsewhere, taking any default phase at zero.
It is $\mathcal B_1'$-measurable at each index. Its integrated
squared norm is bounded uniformly in the successive limits by
\eqref{hidden:hit-mass} and \eqref{hidden:Z}. The real part of
its pairing with the $Y$ product is at least
$(\tau/(2|S|))^2$ times the rich equivalent hit measure, up
to vanishing errors at fixed $m$. This follows by first using
a sufficiently small accuracy relative to $\tau/|S|$ in the
two amplitude comparisons. Erroneous indices cost $o_V(1)$
by Cauchy--Schwarz, since the integrated square of the $Y$
product is bounded at fixed $m$ by Jensen and the total mass
fourth moments. By the projection inequality at the beginning
of the proof this pairing is bounded by the test norm times
$P_{V,m}^{1/2}$. Equations \eqref{hidden:hit-mass} and
\eqref{hidden:P-zero} prove the proposition.
\end{proof}

% --- hidden3 ---
\chapter[Exclusion by the address count]{Exclusion by the address count}\label{hidden:count}

\section{Restrictions to subgroups}

For a nonzero subgroup $D_1\le\widehat B$, partition $Z$ into
classes of points with equal projected addresses modulo
$D_1^\perp\le B$ on every row in the exact pair law. This is
an equivalence relation by consistency. It includes equalities
of the character maps on $D_1$ as well as equality of the
corresponding offsets. For $\epsilon>0$ call such a class
large when its size is at least
\begin{equation}\label{hidden:large}
                           \epsilon N_0 |D_1^\perp|^m .
\end{equation}

\begin{lemma}\label{hidden:restriction-small}
For each $\epsilon>0$ the expected number of points belonging
to any large class for any nonzero $D_1$, divided by $N_0q$,
tends to zero in the successive limits.
\end{lemma}

\begin{proof}
Take one $D_1$. Otherwise, by the deterministic total bound
in \eqref{hidden:Z}, on a family of $\mathcal J$ environments
of probability bounded below a positive fraction on this
scale lies in large classes. For every prime-order
$0\ne c\in D_1$ the maximum size of a class in
\eqref{hidden:equiv} divided by $N_0q$ tends to zero in
probability by Proposition~\ref{hidden:no-heavy}.

Fix $k$ with $k\epsilon>2C_0$. On the indicated environments
outside probabilities tending to zero we can select
representatives of $k$ large classes whose maps $\rho_j^*|_{D_1}$
are injective with images in direct sum in their joint exact
model. Indeed failure to add a candidate point gives a nonzero
$c\in D_1$ whose image is a sum of images of prescribed elements
of $D_1$ at the earlier representatives. Multiply the relation
by an integer making $c$ have prime order, changing the earlier
elements accordingly. For each such $c$ and each list of earlier
elements all solutions lie in one class of \eqref{hidden:equiv},
by comparing two solutions in a joint model with the earlier
representatives. There are a bounded number of such lists, so
these excluded points cannot cover the large classes under
consideration. A previously selected class is also excluded by
the direct-sum condition. This uses only tuple lengths at most
$k+2$, with the thresholds for the conditional laws taken at
fixed $k,m$. The selections can be made $\mathcal J$-measurably
by a finite ordering.

The probability in the exact law that all the selected addresses
are zero modulo $D_1^\perp$ in all rows is $|D_1|^{-mk}$.
Indeed the joint map onto the product of the quotients is
surjective by duality and the stated independence of the dual
images. Thus the event has probability bounded below for
fixed $k,m$ in the actual conditional law, with approximation
errors tending to zero before $m$ increases. Conditional on
this event, all but a vanishing expected fraction of each
selected class have the same restricted address, using the
uniform pair errors divided by this lower probability. But
the total capacity of the $|D_1^\perp|^m$ slots so specified
is at most $C_0 N_0|D_1^\perp|^m$ with conditional probability
tending to one by \eqref{hidden:Z}, also after this conditioning.
Using \eqref{hidden:large} and the choice of $k$ is a
contradiction. There are finitely many $D_1$.
\end{proof}

\section{Mixed slot relations}

Write $\Delta B$ for the diagonal in $B^4$. For
$R\le B^4/\Delta B$ define
\begin{equation}\label{hidden:mixed}
   M_R=\frac{1}{N_0^3 q |R|^m}
          \sum_{\substack{z_1,\ldots,z_4\in Z\\
                          z_1-z_2-z_3+z_4=0}}
    \1_{\{(u_{z_1},\ldots,u_{z_4})\bmod\Delta B\in R
                                     \text{ on each row}\}} .
\end{equation}
An isolated move is a class of a tuple supported on one slot,
with a nonzero entry there.

\begin{lemma}\label{hidden:mixed-small}
We have $\lim_{m\to\infty}\limsup_{V\uparrow I}\E M_R=0$
in either of the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $R$ contains an isolated move.
\item The inverse image of $R$ in $B^4$ is the kernel of a map
$(u_j)\mapsto\sum_{j=1}^4 L_j u_j$ with each $L_j$ an automorphism
of $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (ii) one has $|R|=|B|^2$. Fourier inversion and H\"older
bound this count by the count with the ordinary alternating
relation in the slot variables. Indeed take the indicator of
the points $(z,u_z)$ in $\mathcal A_H\times B^m$. In the Fourier
expansion of the two equations each of the four factors is
the transform of this same indicator at a bijective change of
the dual variables, using the alternating sign on the first
and the adjoint automorphism on the second. The product sum
is bounded by the fourth power sum with the same normalizing
factor, which counts the alternating relations. Its denominator
in \eqref{hidden:mixed} is unchanged. Hence in case (ii) it
suffices to treat this ordinary relation.

There are $q|R|^m$ possible ordered slot tuples satisfying the
given condition. Except on the capacity failure of
\eqref{hidden:Z}, each accounts for at most $C_0^3 N_0^3$
quartets by choosing three points. The failure itself has
negligible effect at fixed $m$ by the bound on $|Z|$ and
the fact that three indices determine the fourth. We may
likewise discard all the point discrepancies of
Chapter~\ref{hidden:addresses} at fixed $m$, at expected cost
$o_V(1)$ in \eqref{hidden:mixed}, by charging at most $|Z|^2$
quartets per possible position of an erroneous point. Thus
upper estimates may use the actual retained points of
Chapter~\ref{hidden:setup}.

For (i), except for a fraction tending to zero as $m$ grows,
an allowed tuple has a row equal to a chosen isolated move
after subtracting a common entry. This follows by independent
uniform sampling of the rows of a tuple in the inverse image
of $R$. For the alternating relation choose some $0\ne b\in B$.
After subtracting the first slot in each row, a typical tuple
has distinct rows $j,k$ in which the second and third slots
are respectively $(b,0)$ and $(0,b)$. Again the exceptional
fraction tends to zero. By the capacity bound we need only
prove vanishing after the $V$ limit for each fixed $m$ and
each of these typical tuples.

\paragraph{Lifting a tuple.}
Choose fixed lifts of the slots to $S^m$. In the special
rows just described subtract the common entry first by a
common time translation and take the lifts $0\mapsto0$,
$b\mapsto s$ with $s\notin T$ for a nonzero move $b$.
Other choices of lifts can be absorbed in $T$ displacements.
The index relation says that for actual times of those slots
the $T^V$ parts satisfy the parallelogram relation up to a
term $Hc$ for some $c\in T^m$. For an upper bound take the
sum over these finitely many $c$ at fixed $m$. The map from
the representatives and full addresses to the actual times
is injective in each slot by the good placement condition.
Thus we may use all $T^V$ parts satisfying that relation.
They are given by three independent times and the resulting
fourth. Dividing this time sum by $N_0^3$ instead of $N^3$
costs only the fixed factor $|Q|^{3m}$.

Drop the charge conditions and bound each actual count by
the corresponding translated $\mu_1/\tau$, hence by a finite
sum of translates of $g/\tau$. Keep the label relation only
on a fixed finite patch $W\subset I$, using positivity.
We can remove the good placement restriction after this
upper bound, so the mask entries again have their full
independent laws. Fourier inversion of the remaining label
condition gives a product of four translates, with alternating
conjugations, of
\[
                 f_a=\int\lambda(a)\,dg(\lambda),
                             \qquad a\ \text{uniform in }A^W .
\]
All these variables have uniformly bounded moments of every
fixed order by the total mass of $g$. Fixed time translations
from the domination are permitted separately in the four
positions. We bound the resulting averages for arbitrary
such choices.

\paragraph{The isolated move.}
Put the full discrepancy $Hc$ in the isolated time, with
the appropriate sign. Average over the special mask column
$H_j$. Only that time varies with it, by the shift
$H_j(s\pm c_j)$, with $s\pm c_j\ne0$. By Cauchy--Schwarz
against the other three factors the bound, up to fixed moment
constants, is the square root of
\[
                \E_a\|\E_{H_j}U_{H_j(s\pm c_j)} f_a\|_2^2 .
\]
All independent fixed shifts of this last factor disappear
by stationarity. The squared shift multiplier is bounded by
the mean projection onto invariance in the direction
$s\pm c_j$ on a thinning of $V$ of fixed positive retention,
by the character estimate of Lemma~\ref{hidden:cross}.

Here is the complete-patch argument for this bound. For any
fixed patch size choose a finite number of disjoint trials
in $I$ so the probability that the thinning contains no
whole trial patch is arbitrarily small. Take $V$ large enough
to include those patches. On success reduce the projection
to the first successful patch and on failure use the fixed
moment bound. Now increase $W$ through complete patches of
$I$ containing the trials. On a fixed successful patch the
average over $a$ tends to the squared norm of the corresponding
invariant projection of $h$. Indeed for each of the fixed
shifts it imposes equality of the labels on $W$ in the
two-mass integral. By exchangeability of copies of each
block size its value is the same with the shift on a
fixed canonical copy and the enlarged patch copied into
the full block system, preserving all incidences. We may
choose the enlarged copies to exhaust that system, since
every block size occurs infinitely often in $I$. Thus
the limit equals the integral
with equality of the \emph{full} labels, which is the Haar
calculation for $h$. This argument uses $g$ after the fixed
translations have disappeared. It does not require that
agreement of labels on $I$ imply agreement everywhere.
There are only finitely many trial patches at each step.
The resulting bound tends to zero as the trial size tends
to infinity by the invariant vanishing proved for
\eqref{hidden:h}. This settles (i).

\paragraph{The alternating relation.}
By stationarity take the first time as zero, and use two
independent uniform $T^V$ times $t,t'$ as increments, putting
the discrepancy $Hc$ in the fourth slot. Hold the columns
except $H_j,H_k$ fixed. With $x=(t,H_j)$ and $y=(t',H_k)$
independent, the four factors have the form
\[
               F_0,\qquad F_1(x),\qquad F_2(y),
                            \qquad F_3(x,y),
\]
where the sample and $a$ are understood. The last is
\[
             F_3(x,y)
                =U_{t+t'+H_j(s+c_j)+H_k(s+c_k)+v} f_a
\]
with $v$ fixed in this averaging. In fact the alternating
relation gives $b$ in both special rows for the fourth
slot. The signs of $c_j,c_k$ can be absorbed in the choice
of $c$. Apply Cauchy--Schwarz first outside the $y$ average
against $F_0 F_1$, and then outside the $x$ average against
$F_2(y)\overline{F_2(y')}$. This gives
\begin{align*}
 |\E F_0 F_1 F_2 F_3|^4
   \le C\,\E F_3(x,y)\overline{F_3(x',y)}
                   \overline{F_3(x,y')}F_3(x',y')
\end{align*}
with the independent primed copies and a uniform constant
from fourth moments. One may average in $a$ by Jensen.
Stationarity removes $v$ and the common starting point in
the last expression. The two difference distributions are
independent copies of the difference of uniform $T^V$ time
plus a fair mask times $s$, since $c_j,c_k$ are absorbed
by the uniform $T^V$ shifts.

Each difference multiplier is nonnegative and bounded above
by the mean invariant projection for $T+\langle s\rangle$
on a random thinning of fixed positive retention. Indeed it
vanishes on frequencies nontrivial on $T^V$ and otherwise
has modulus at most $\rho^l$, $\rho<1$, for nontriviality
at $s$ on $l$ rows. At a fixed opposite difference the
parallelogram average in this axis is a quadratic form of
that multiplier on a product of two translates. Thus the
two multipliers can be replaced successively by the upper
bounds, and the two thinnings reduced to their intersection
by the same monotonicity. Use the complete-patch argument
of the preceding paragraph in that intersection. For each
fixed trial patch the average over $a$ now imposes the
alternating relation on $W$ in a positive four-mass integral.
By exchangeability of copies and exhaustion on canonical patches,
it tends to the integral with the full alternating relation.
The full relation forces all the labels to be atoms up to a
null set, since fixing any three prescribes the fourth and
the measures are finite. Thus this integral is exactly
$\mathcal U_{T+\langle s\rangle,\mathrm{patch}}(h)$ by Haar
orthogonality. It tends to zero with the patch size by
maximality of $T$. This proves (ii), and hence the lemma.
\end{proof}

\section{Counting the remaining quartets}

For four indices in $Z$ satisfying $z_1-z_2-z_3+z_4=0$ take
the exact tuple law \eqref{hidden:cosets}. Let $R$ be the image
of its row subgroup in $B^4/\Delta B$. The conditional probability
that all four slots are equal is either zero or $|R|^{-m}$
up to $o_V(1)$ uniformly at fixed $m$. In the latter case the
row cosets modulo the diagonal all equal $R$, so the actual
slot tuple belongs to $R$ modulo the diagonal on every row
except with conditional probability $o_V(1)$. There are at most
$|Z|^3$ index quartets. Thus for each $R$ of the types in
Lemma~\ref{hidden:mixed-small} the corresponding contribution
to the normalized expectation in \eqref{hidden:Z} is bounded
by $\E M_R+o_V(1)$ at fixed $m$. These contributions vanish
in the successive limits, and there are finitely many $R$.

If $R$ has no isolated move, projection onto any two of the
differences relative to a third slot is injective. Its kernel
could otherwise change just the remaining slot. Thus
$|R|\le |B|^2$. In case of equality the two differences
relative to slot one can be specified arbitrarily and the
remaining one is a homomorphism of the first two. Its two
coefficients are injective and hence automorphisms by absence
of isolated moves. The coefficient on slot one on restoring
the common address must likewise be injective. This is
case (ii) of Lemma~\ref{hidden:mixed-small}. It remains to
treat the subgroups with $|R|<|B|^2$ and no isolated move.

For a fixed $\epsilon>0$ discard all points in large restriction
classes of \eqref{hidden:large}. The decision is
$\mathcal J$-measurable. It costs a vanishing amount in
\eqref{hidden:Z} by Lemma~\ref{hidden:restriction-small},
since on capacity success at most $(C_0 N_0)^2$ equal-slot
quartets contain a prescribed point in a prescribed position.
The capacity failure is again negligible at fixed $m$.
For a remaining $R$ put
\[
 \begin{split}
   B_1&=\{u_2-u_1:(u_j)\bmod\Delta B\in R\},\\
   B_2&=\{u_3-u_1:(u_j)\bmod\Delta B\in R,\ u_2=u_1\}.
 \end{split}
\]
Then $|R|=|B_1||B_2|$ by the injectivity above, and at least
one of $B_1,B_2$ is proper.

Choose the first point in at most $2 C_0 N_0 q$ ways.
For a quartet with positive exact coincidence probability
the second point agrees with the first modulo $B_1$ on
every row of their exact pair law. Thus there are at most
$\epsilon N_0 |B_1|^m$ choices for it if $B_1$ is proper,
by \eqref{hidden:large} with $D_1=B_1^\perp$, and at most
$2C_0N_0 |B_1|^m$ otherwise. Given the first two, any two
possible third points agree modulo $B_2$ on every row of
their joint law. Indeed compare the two possible quartets
in the exact law on their union and subtract the relations
in $R$, leaving zero differences at the first two positions.
This needs only consistency on six points. Thus the number
of third choices has the same bound with $B_2$ in place of
$B_1$. The fourth point is determined by the index relation.
Multiplying these estimates by the conditional probability
$|R|^{-m}$ and dividing by $N_0^3 q$ bounds the contribution
by $O_{C_0}(\epsilon)$ for $0<\epsilon<1$. The uniform
probability errors still give $o_V(1)$ at fixed $m$.
Take the successive limits, sum over the finite subgroup
list, and then let $\epsilon\downarrow0$. This contradicts
the positive lower bound in \eqref{hidden:Z}, completing
the proof of Theorem~\ref{hidden:exclude}.

\part{Atomic labels and the end of the induction}
% --- harmonic4 ---
\chapter[The compact alternatives on the lift]{The compact alternatives on the harmonic lift}
\label{harmonic:alternatives}

We now exclude a low relative kernel on an old pin whose
charge is nonzero in $Q$. The compact statements use two
different sets of pins. First we work with a full generating
reserve and prove the full-group posterior estimate without
any affine input. This permits the use of the proper-time
and affine results. We then return to the old pin list,
which need only generate $Q\oplus0$ on the lift.

Use the color conventions of \cref{compact:operators}.
There is an infinite color of shift blocks for masks,
with rows denoted by $I$, the separate pool $O$ for fresh
comparisons, and another infinite color of shift blocks
for reserves and fixed marks. Each infinite color contains
infinitely many copies of each block size. We write $J_T$ for diagonal invariance on $I$
along $T\le F$ in the indicated relative square. A superscript
$\circ$ uses the increasing common zero backgrounds on $I$.
All unmarked conclusions can also be used at a fixed old
setting by the stable trajectory restriction in
\cref{lem:mixed,lem:mixed-harmonic,lem:stable-powers}.
All fixed changes at a designated list of marks are kept
when a joint law there is needed.

\section{Full-group posteriors}

\begin{lemma}\label{harmonic:full}
Take a successful reserve cut $p$ of $H_P$, with a
repeated generating list for $\widehat F$ on the reserve,
off the mask color. One may include the old pins with their
charges in $Q\oplus0$. On the square over the enlarged
pin field $D_c^\circ$ of a nonzero $c\in\widehat F$,
\begin{equation}\label{harmonic:full-group}
                        J_F(p\otimes\bar p)=0 .
\end{equation}
It suffices to use the corresponding fixed reserve switches
for $c$ as in \cref{compact:posterior}. This also holds
with the same reserve cut of $h_i$.
\end{lemma}

\begin{proof}
Use the pin fields on the harmonic system with this list.
On the square, let $\mathcal B_c^\circ$ denote the enlarged
generated comparison field. The free simultaneous low
operator applied to $J_F(p\otimes\bar p)$ vanishes by
\cref{compact:swap}. In fact the first alternative would
require the nonzero pin group to be in $F^\perp=0$.
The second alternative would give \eqref{eq:prep-pin}
on a stable lower system, excluded by
\cref{lem:visible-atom}. Here we use the two support statements of
\cref{harmonic:support}. The primary dictionary on $O$
has a derivative through $F$. Each finite frequency cut
on the shift blocks has the prescribed link span with
that frequency, including the same fixed reserve
charges, and uniform nuisance bounds per coordinate.
The transfer at zero offsets on a fixed additional block
uses \cref{lem:mixed-harmonic,comparison:block}. The approximation in
\cref{lem:visible-atom} is \eqref{harmonic:haar-norm}
followed by the finite reserve cut. All moment conditions
hold by \cref{harmonic:moments}. The sampled chart bounds
for the approximating combinations use
\eqref{eq:mixed-major} on the individual translates as
in \cref{lem:replica-preparation}.

The invariant kernel is unmarked in the mask color and
all-moment. The vanishing just obtained thus gives
zero projection to $\mathcal B_c^\circ$ by
\eqref{eq:compact:bypass}. The right hand side of
\eqref{eq:compact:posterior} vanishes by
\cref{lem:posterior-diffuse} with both invariant groups
equal to $F$ and the pin group nonzero. Equivalently
use the last part of the proof following
\cref{compact:posterior}, applying \cref{lem:visible-atom}
to \eqref{eq:prep-shift}. The full invariance on the
mask color there agrees with the unmarked one off the
fixed cylinder sites, using the full cuts on the sites
of the cylinder as in that proof. This gives
\eqref{harmonic:full-group}.

If the pin comparison is realized by selected switches,
the argument can be made on the trajectory of $p$ with
the relevant raw entries. It belongs to all the neutral
pin fields by \cref{harmonic:support,lem:star} and
stability. On this trajectory the additional switch
and all comparisons of the cyclic charge group give
the same generated field by \cref{lem:star}(i).
This applies also on the relative powers by
\cref{lem:stable-powers}, since the neutral memberships
pull back from each coordinate. For a fixed reserve
cut of $h_i$ pass to the limit with that cut on the
cutoffs for $t^i$. The diagonals converge in $L^1$
on the relative square, since for any two inputs
$p,p'$ their $L^1$ difference there is bounded by
\[
                (\|p\|_2+\|p'\|_2)\|p-p'\|_2 .
\]
This uses just the marginal laws. The invariant
projection is $L^1$ contractive. This proves the
last assertion.
\end{proof}

\section{The absolute time alternative}

\begin{lemma}\label{harmonic:time}
No $h_i$ has an absolute atom on a subgroup
$0\ne T\le F$ satisfying $T\cap(A\oplus0)=0$.
The same result holds for $H_P$ and its fixed reserve
projections, in each case also on the ordinary rows
of a separate infinite mask color.
\end{lemma}

\begin{proof}
If $S=0$ there is no such $T$. Assume $S\ne0$.
First we verify that the full time energy
\eqref{affine:positive} is impossible for $g^0=g_i$
in the notation of \cref{affine:orientation}.
Use \cref{affine:exclude} with the following inputs.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \Cref{harmonic:diffuse} gives the original
invariant diffuseness. In particular one may further
project to the invariants of all of $S$ by Jensen.
\item Successful finite frequency cuts exist with
arbitrarily small total error by
\cref{harmonic:generate}. The reserve field memberships
for these cuts of $h_i$ follow from
\cref{harmonic:support}. The same result with the
two axes renamed is automatic, since the group and
the full frequency label do not change.
\item For either choice of frequency group $A'$ and
complementary time group $S'$ in $F$, put
$C'=\widehat {S'}$. Apply
\cref{lem:posterior-diffuse} to the successful reserve
cut of the cutoff approximations with the invariant
group $A'$, further projecting either along a nonzero
time direction or onto a pin group strictly containing
$C'$. This gives \eqref{affine:diffuseness} also with
the increasing zeros wherever used. The final assertion
of that lemma passes diffuseness to the same fixed
reserve cut of $h_i$ by $L^2$ approximation. The lower
membership of the total-mass projection needed in
\eqref{affine:public-bound} passes by $L^1$ convergence
of the projected squares.
\item The old settings and their sampling use
\cref{lem:mixed-harmonic} and \eqref{affine:jensen}.
On the active trajectory the ordinary generated low
fields for the $d$ test and the links fixed on fewer
than $r$ sites contain these inputs. Indeed each
cutoff has a bounded dictionary of grade $s$, so
on more than $s$ fresh slots its link is proper.
Use \cref{lem:bias-cutoff} and closure for $h_i$.
The fields are stable under all the operations used
to generate the trajectory, including the conditional
projections by \cref{lem:bypass}. On the mixed system
use the restrictions in \cref{lem:mixed-harmonic},
with common extra settings included before taking
the restriction.
\end{enumerate}
This verifies the hypotheses, so the full energy
cannot be positive.

By \cref{hidden:exclude} this rules out every absolute
atom of $h_i$ on a nonzero subgroup of $S$. To check
its extra hypotheses, the full-group estimate on
the reserve is \cref{harmonic:full}. The lower
membership of $P_{D_C\cap I_{\widetilde T}}|f_0|^2$
for the preimage $\widetilde T$ of a nonzero subgroup
of $S$ is \cref{lem:strict-product} with
$|C|>|\widetilde T^\perp|$. The conditional response
means and the bound after applying $M_C^i$ use
\cref{lem:mixed-lower} and the Markov property.
The remaining diffuseness and comparison properties
are the ones just checked.

Every $T$ in the lemma is the graph of a homomorphism
from its nonzero image in $S$ to $A$. Expand the
finite fourth average on $T$ in \eqref{harmonic:h}
and integrate the Haar character. It keeps the
quadruples with alternating sum of labels zero.
The factors from the graph homomorphism have modulus
one and the products of masses are nonnegative.
Dropping these factors gives the fourth average on
the image in $S$ as an upper bound. The expansions
are absolutely integrable by the fourth moments of
the masses. Thus the fourth criterion gives the
claim on $T$. On any infinite subpool of shift blocks
the original finite fourth sums have the same laws
by exchangeability of the block copies.
Absence of absolute atoms is closed and linear in
$L^2$ and preserved by commuting shifts, as seen
from the total variation bound on conditional spectral
measures in \cref{lem:posterior-diffuse}. This proves
the other assertions.
\end{proof}

\section{Vanishing on the old pin square}

For $0\ne b\in Q$ use only the old pins $N$, viewed as
having charges in $Q\oplus0$. Write $D_b^*$ for their
generated field on the lift with charges in
$\langle b\rangle\oplus0$, with the increasing zero
background on $I$. In the original notation the underlying
list of displacements has charge in
$C+\langle b\rangle$. Let $\Gamma_b^*$ be the square
over $D_b^*$ and $\mathcal B_b^*$ the corresponding
generated field there, with the same convention. These
stars need only the group $Q$ for the old pin residues.
The compact argument on ordinary frequencies uses the
whole group $\widehat F$.

\begin{lemma}\label{harmonic:vanish}
For every $0\ne T\le F$ and every $i\ge1$,
\[
          P_{\mathcal B_b^*}J_T(h_i\otimes\bar h_i)=0
                              \qquad\text{on }\Gamma_b^* .
\]
\end{lemma}

\begin{proof}
First let $0\ne a\in A$. The unprojected diagonal
invariant kernel satisfies
\begin{equation}\label{harmonic:a-vanish}
                    J_{\langle a\rangle}(h_i\otimes\bar h_i)=0
                                      \qquad\text{on }\Gamma_b^* .
\end{equation}
Indeed a finite average over these artificial shifts
keeps only labels with equal evaluations at $a$ on
the averaging window. Its $L^1$ norm is bounded by the
expected matching mass product of the two projected
measures. By relative independence this is the sum
of squared norms of their cylinder masses conditioned
on $D_b^*$. These projections on the underlying data
use precisely the original generated field by stable
restriction, hence tend to zero by
\cref{harmonic:diffuse}. Here we use the assertion
on the mask color itself. It follows also by enlarging
the allowable zero rows to all shift rows on one
copy before using block exchangeability and then decreasing
the field of projection. This proves
\eqref{harmonic:a-vanish}. It holds for linear
combinations of the positive powers by the same
bound with their summed positive measures, hence
for the cutoffs $H_P$ by the $L^1$ estimate in
\cref{harmonic:full}. The same is true after a fixed
reserve cut. For example use the closed subspace
criterion following \eqref{eq:compact:mix}, with
the translations on the reserve commuting with the
shift action and preserving the base.

Suppose the displayed conclusion of the lemma fails
for some $T$. It still fails for one cutoff $H_P$
approximating $h_i$, since both projections are
$L^1$ contractive. Approximate that cutoff by the
orthogonal sum of successful reserve cuts off the
mask color. For some single successful reserve cut
$p$ we have
\[
                    P_{\mathcal B_b^*}J_T(p\otimes\bar p)\ne0 .
\]
In detail, the projected kernel on any finite list of
cuts is positive as a block matrix by
\cref{compact:module} followed by invariant averaging.
If every diagonal vanishes the entire block vanishes.
Pass from finite sums by the same $L^1$ estimate.
This justifies the selection of $p$.

Restrict to the trajectory of $p$ retaining its raw
data, fixed settings and shifts. The reserve can be
included among the permanent pins for this calculation.
Indeed the restricted trajectory belongs to the
neutral field of the combined pin list, by
\cref{harmonic:support}, stability and generation.
On such a trajectory the generated field of the old
list for $b$ equals that of the combined list for
$(b,0)$. To see this at each zero-background stage,
intersect with the combined neutral field and use
one representative of $b$ on the old pins with spare
pins, applying \cref{lem:star}(i) to each list.
Both fields reduce there to the same additional
comparison. Take the increasing join. The restriction
of the relative square is the intrinsic one by
\cref{lem:stable-powers}. On this restricted square
the same neutral memberships hold by pullback and
products, so the generated field projections on the
square agree as well. This argument uses equality
of the generated fields, without any assertion that
their positive bias multipliers coincide.

The kernel $J_T(p\otimes\bar p)$ is unmarked in the
mask color. By \eqref{eq:compact:bypass} it has
nonzero projection to the free simultaneous low space
on this square. Apply \cref{compact:swap} with the
combined pins, now generating all of $\widehat F$.
Take a maximal subgroup $T'\supset T$ still giving
the nonvanishing. By \eqref{harmonic:a-vanish}
it meets $A\oplus0$ trivially. The absolute atom
alternative is impossible by \cref{harmonic:time}.
The remaining alternative contradicts
\cref{lem:visible-atom} as in the proof of
\cref{harmonic:full}. This proves the lemma.
\end{proof}

\begin{proposition}\label{harmonic:compact}
For every $0\ne b\in Q$ and $i\ge1$,
\[
                    P_{\mathcal B_b^*}(h_i\otimes\bar h_i)=0.
\]
The conclusion holds for finite linear combinations of the
$h_i$ and their fixed translates, settings and frequency
cuts on the harmonic trajectory, with the same pin and
background fields on the square.
\end{proposition}

\begin{proof}
Apply \cref{compact:exclusion} with $B=\langle b\rangle
\oplus0\le\widehat F$. Its vanishing hypothesis holds
by \cref{harmonic:vanish} and
\eqref{eq:compact:bypass}. The full-group posteriors
on successful reserve cuts at every nonzero prime
order charge are \cref{harmonic:full}. For clarity
about the comparison hypotheses, the stars for
$x\in B^m$ in \eqref{eq:compact:star-input} are the
stars on the old pins with residue group $Q$.
The prescribed frequencies there have zero $C$
component. Their compensation is therefore equality
in the whole $\widehat F$ and follows from
\cref{harmonic:support,lem:star}. All uncompensated
swaps between equal frequencies and flips at zero
hold for arbitrary frequencies in $\widehat F$ by
the same full link formula. The single-copy support
memberships for the approximating probes persist
under the reserve cuts by commutation. The zero
diagonal invariant hypotheses on their common list
follow by the closed subspace argument after
\eqref{eq:compact:mix}. Old settings use the
intrinsic one-word laws of \cref{lem:mixed-harmonic}.

The sampling is by $K_i=M_C^iP_{D_C\cap I_A}$,
followed by the fixed mixture of the original response
kernels representing the conditional linear combination
$f_0$. Namely $|h_i|\le K_i|f_0|^2$,
so the fourth moment statistic of the original
response, multiplied by the fourth power of the sum
of the absolute coefficients of $f_0$, gives
\eqref{eq:compact:detector} by Jensen on both kernels. The
right side of this estimate is invariant under the
artificial translations. Indeed the response kernel
ignores the added character and projections onto the
trajectory and then onto the indicated stable field
commute with these translations. This gives
\eqref{eq:compact:envelope}. The low memberships
and restriction hypotheses were verified for the
affine input above. Thus \cref{compact:exclusion}
gives the desired vanishing by
\eqref{eq:compact:bypass}.

For any finite list of translates under the genuine
action and of physical changes, the generated
projection on the square commutes with their common
action on both coordinates. This gives the diagonal
vanishing for each translated input, also for common
forcings by the indicator formula. Use block positivity
in \cref{compact:module} to obtain the result for
their finite linear combinations. The argument here
uses the generated projection, so the added marks
in a frequency cut need not be disjoint from the
mask color. For an old setting with additional fixed
exterior entries one may first use the corresponding
single-word trajectory, then stable restriction on
the square.

The same conclusion is available for one transcript with
temporary shifts on a finite eligible patch as in
\cref{core:germs}, extended by zero off the prescribed
raw event. Indeed take the corresponding extra blocks
off the mask color. Use the conclusion just proved in
the enlarged system at these fixed translates, and
restrict to the event of zero initial offsets there.
The base contains these offset indicators, so each
relative square restricts to the square over the
restricted base. The generated comparison projection
also commutes with those indicators. The measure
identifications of \eqref{eq:germ-projection} and
\cref{lem:germ-reading} preserve both the masses and
the Haar law on the needed lists, including all their
finite raw evaluations and the shifts on the mask
color. Thus \cref{comparison:block,lem:stable-powers}
transfer the asserted vanishing. The event indicators
used for eligibility are themselves in the base.
One may also use the compensated field memberships of
\cref{harmonic:support} on any mask in this color for
these same transcripts, by the identical restriction
on the one-copy system.
\end{proof}

% --- harmonic5 ---
\chapter[No relations between distinct atoms]{No relations between distinct atomic labels}
\label{harmonic:no-relations}

In this chapter return to the original system and
\eqref{harmonic:gi}. Use all the shift rows in $J$ for
the increasing zero convention, and write $D=D_E^\circ$
on that system. One can also use an infinite mask color
for this convention if only the labels on that color
are in question. We work on one copy or on the square
$\Gamma$ over $D$. Include any countable list of
transcripts of the positive powers as in
\cref{core:germs}, and all their finite time translates.
All projections used on such a list concern the same
underlying pin system. For transcripts at temporary
shifts impose the indicated eligibility events and
use zero measures elsewhere. The conditional image
diffuseness of \cref{harmonic:diffuse} over $D$
holds also for these transcripts. In the enlarged
block system it holds on deleting the extra blocks
from the labels, and hence after restricting the
increasing common zeros to the original mask rows,
which only shrinks the projecting field. Use this
assertion at the specified translate and then restrict
to zero initial offsets on the extra blocks. These
offsets and the eventual eligibility indicators belong
to the comparison fields. Transfer by
\cref{comparison:block,lem:stable-powers} as in the
proof of \cref{lem:germ-reading}.

\section{An increase of the base}

We give a useful consequence of the generated field
rules. Use a system with all the comparison operations,
a fixed nonzero pin charge $b$ and the increasing zero
convention on a mask color. Here the pin group may
be the old $Q$ on the lift. Denote the corresponding
pin field on one copy by $D_b^*$ and its analogue on
any relative square by $\mathcal B_b^*$. Assume the
stable fields used as bases below contain the common
raw entries and are invariant under the symmetries
off the fixed marks. The fresh pool is disjoint from
the mask color.

\begin{lemma}\label{harmonic:base}
Suppose $U_0,U_1$ are stable fields with commuting
projections, $U_0\cap U_1\subset D_b^*$, and $p$ is
an all-moment $U_1$-measurable vector with finitely
many marks. If
\[
               P_{\mathcal B_b^*}(p\otimes\bar p)\ne0
                        \quad\text{over }U_0 ,
\]
then the same holds over $D_b^*$.
\end{lemma}

\begin{proof}
Some finite zero-background stage already gives a
nonzero generated field projection. By \cref{lem:bypass}
the corresponding product of positive bias operators
has strictly positive quadratic form on $p\otimes\bar p$.
For every fixed stage these operators are strong limits
of averages using the finite endpoint comparisons on
disjoint fresh placements, by
\cref{comparison:compression,lem:bias-cutoff}. A
single such joint comparison, with endpoint assignments
$z_1,z_0$ and placements off the marks, gives the
scalar
\[
                  \big\|P_{U_0}
                       (p[z_1]\overline{p[z_0]})\big\|_2^2 .
\]
This follows by the conditional product formula,
including the common raw indicators. As the endpoint
product belongs to $U_1$, this equals the same expression
with $U_0\cap U_1$ in place of $U_0$, and is therefore
at most the expression with $D_b^*$ in that place.
Take the same averages on the enlarged base. Their
limit is positive, proving the lemma. The finite
background stage here need not be free.
\end{proof}

\section{The column subgroup}

\begin{theorem}\label{harmonic:relations}
Almost surely the following holds simultaneously for
every finite list of distinct labels $l_1,\ldots,l_j$
occurring as atoms of the indicated transcripts on
one copy or on $\Gamma$. After deleting any finite
set of shift blocks the remaining column tuples
\[
                         (l_1(R),\ldots,l_j(R))
\]
generate $Q^j$. In particular no nonzero additive
character of $Q^j$ vanishes row by row on all these
tuples. Also no label of one copy on $\Gamma$ occurs
in the other copy.
\end{theorem}

\begin{proof}
The last assertion follows directly from conditional
independence over $D$ and diffuseness of $P_D g_i$,
by \cref{harmonic:diffuse} and further projection.
Use the same statement on all fixed translates, and
test common mass by the diagonal of the product.
For the first assertion put $L\le Q^j$ equal to
the intersection of the subgroups obtained after all
finite site deletions. As in the proof of
\cref{lem:germ-reading}, the intersection is attained
and every element of $L$ is realized as a sum on a
Boolean mask off arbitrarily prescribed finite sites.
Every column tuple belongs to $L$, by that lemma
applied to the annihilating characters. These statements
on $\Gamma$ use \cref{lem:stable-powers} for the
one-coordinate restrictions. The field $D$ is
invariant under permutations of copies of each
shift block size.

If the result fails, pass to a minimal sublist with
proper $L$, and fix the list of transcripts, the slots
of copies, and $L$ on an event of positive probability.
Finite lists of atoms can be specified by measurable
enumeration. Each projection deleting one coordinate
is onto the corresponding product. The no-singleton
argument in \cref{lem:germ-reading} shows that $L$
contains no nonzero tuple supported at one coordinate.
For clarity, if such a tuple occurs, a fixed mask
realizing it would put the positive compressed measure
in its distinguished slot into a nonzero charge star
and the others into the zero star. A nonzero annihilating
character has nonzero coefficient in every slot.
The indicated image of the distinguished measure is
diffuse after projection onto the intersection of the
two stars by \cref{harmonic:diffuse}. The countable
other atoms and conditional independence preclude
the relation. For $j=1$ the conclusion also follows
directly from diffuseness of the nontrivial projected
images at the fixed zero sequence.

Thus for $j\ge2$ every projection deleting one
coordinate is an isomorphism. In particular
\begin{equation}\label{harmonic:graph}
                        l_1=\sum_{k=2}^j T_k l_k ,
                  \qquad T_k\in\operatorname{Aut}(Q).
\end{equation}
Indeed the first coordinate is a homomorphism of the
others, and each of its component maps has zero
kernel by the no-singleton condition. If $j=2$,
use a row where the two distinct labels differ.
The two compressed measures for that single row
are in different stars. Their intersection is
contained in the larger pin field of the nonzero
difference by \cref{lem:star}, with this row as
common zero background. As above the conditional
mean of the first measure is diffuse there, while
each atom of the second specifies just one possible
label for the first in \eqref{harmonic:graph}. This
excludes $j=2$.

Suppose $j\ge3$ and choose an element $0\ne b\in Q$
of prime order. Use two disjoint masks $M,N'$ with
the following respective label sums:
\[
 \begin{array}{c|cccc}
         &1&2&3& k>3\\ \hline
       M &b&T_2^{-1}b&0&0\\
       N'&b&0&T_3^{-1}b&0 .
 \end{array}
\]
Both tuples belong to $L$, so we may fix such masks
on an event of positive probability. They may be
chosen off all the original marks. Use an infinite
mask color of shift blocks containing their sites,
disjoint from the fixed old marks, with the pool $O$
for fresh comparisons and another infinite color for
reserves. Each of these block colors contains infinitely
many copies of every size.
The pin base of the original $\Gamma$, if used,
continues to be $D$. The mask color just chosen is
for the following additional comparisons.

On this one-copy or two-copy system now add a single
Haar character $\eta$ of the common label group of the
transcripts from all the slots, closed under
endomorphisms as in \cref{core:germs}. Use the
ordinary raw actions on the system, leaving the
character unchanged on its labels. Each individual
slot, including all its transforms and its restriction
of $\eta$, has the original harmonic law. Replacing
$\eta(l)$ there by $\eta(T_k l)$ also gives that law
for the comparisons: an automorphism preserves all
the additive relations and acts bijectively on the
common group. We use such a replacement only in
the auxiliary slots. The projection to a single
harmonic trajectory intertwines the raw operations
and the comparisons. In particular the corresponding
one-copy and relative product restriction rules of
\cref{lem:stable-powers} apply on this common
extension. The marked density condition follows
as in \cref{core:germs} using each transcript in turn.

Construct the following variables, where a time
average is a uniform average over all time shifts
on the indicated masks, independently on disjoint
masks. In a slot with measure $g'$ and automorphism
$T$, a variable with charge conditions is formed
by retaining the terms of
$\sum_l\eta(Tl)g'(\{l\})$ with those charges and
then taking the time average.
\begin{itemize}
\item Use slot $1$ with $T$ the identity, require
charge $b$ on each of $M,N'$, and average on both.
Denote the result by $p$.
\item Use slot $2$ with $T_2$, require charge zero
on $N'$ and average there. Denote this by $q$.
\item For every $k\ge3$ use $T_k$, require charge
zero on $M$ and average there. Let $w$ be the product
of the resulting variables.
\end{itemize}
All have all moments. Haar integration gives
\begin{equation}\label{harmonic:relation-score}
                           \E p\,\bar q\,\bar w>0 .
\end{equation}
Indeed each expanded summand after integration is a
nonnegative mass product times its relation indicator,
and the unshifted term includes the positive event
of \eqref{harmonic:graph} with the indicated masks.
Absolute integrability follows from the mass bounds.

Write $\mathcal C_{M,y}$ for the star of a single
mask on the lift, with the old pins of group $Q$
and increasing common zeros on the mask color.
By \cref{harmonic:support} and the finite cuts,
\[
          p\in\mathcal C_{M,b}\cap\mathcal C_{N',b},
        \qquad q\in\mathcal C_{N',0},\qquad
                w\in\mathcal C_{M,0}.
\]
We write a field membership for the measurability of
a variable. For example at $M$ the artificial charge
cut of the first slot and its time average give full
charge $(b,0)$ on the mask, and the cuts on $N'$ are
further commuting translations and sums. In the
auxiliary slots the tested charge is zero and we
use the corresponding relabeled harmonic trajectory.
All memberships are on the common extension.

By \eqref{harmonic:relation-score} the conditional
expectation of $p\bar q$ onto $\mathcal C_{M,0}$
is nonzero. On the relative square of the common
extension over $\mathcal C_{M,0}$ this gives
\[
         \langle p\otimes\bar p,q\otimes\bar q\rangle
                    =\|P_{\mathcal C_{M,0}}(p\bar q)\|_2^2>0 .
\]
The two kernels belong to the stars on the square for
$N'$ at $b$ and zero respectively, by pullback.
Those stars have commuting projections and
intersection contained in the enlarged generated
field $\mathcal B_b^*$ by \cref{lem:star}. It follows
that $p\otimes\bar p$ has nonzero projection onto
$\mathcal B_b^*$. Applying \cref{harmonic:base} with
$U_0=\mathcal C_{M,0}$ and $U_1=\mathcal C_{M,b}$
gives nonzero projection on the square over $D_b^*$.
The base and the generated projection on the latter
square restrict to the intrinsic ones for slot $1$
by \cref{lem:stable-powers}. But $p$ is a finite sum
of translates of a single positive-power harmonic
probe at a fixed setting. This contradicts
\cref{harmonic:compact} and completes the proof.
\end{proof}

% --- harmonic6 ---
\chapter[The jump process]{A conditional Poisson law from the mask comparisons}
\label{harmonic:point-process}

We return to the original system. In this chapter and
the next, put
\[
                 \mathcal D_B=D_{C+B}^\circ\quad(B\le Q),
                   \qquad \mathcal D=\mathcal D_Q .
\]
Here $C+B$ is the preimage of $B$ in $E$ and the
increasing zero backgrounds use all shift rows in $J$.
Write $\mathcal D_y=\mathcal D_{\langle y\rangle}$
for an element $y\in Q$. The projections commute and
$\mathcal D_B\cap\mathcal D_{B'}=\mathcal D_{B+B'}$
by \cref{lem:star,lem:bypass}. Work on the $I_A$
factor for the genuine residual time action by $S$.
Restrictions of the fields and relative squares to
this factor use \cref{lem:stable-powers}. We continue
to denote the time action by $U$.

\section{The measures to be marked}

Use a countable list of positive random measures
$G_i$ on $\Lambda_0=Q^{\mathscr I}$. The list can
contain all the following.
\begin{itemize}
\item Use the $g_i$, $i\ge1$, and any of their
transcripts at fixed shifts on $J$ or finite raw
settings, including settings of any finite old
chart. No temporary translations on the old words
are needed in this list.
\item For a row $R$ in such an old chart, if it is
eligible, take the reading on the active set enlarged
by $R$ as in \cref{core:germs}. Restrict the reading
to a prescribed value of the label on $R$, then
project the resulting measure onto $\Lambda_0$.
At an ineligible setting put zero for this additional
measure.
\end{itemize}
The second kind is a submeasure of the corresponding
measure of the first kind. For a label of positive
mass at the transcript the reading is unique by
\cref{lem:germ-reading}. Thus the vector of masses
of these measures at a given label gives every
needed additional row value. This works at all the
old words simultaneously, with no prescription of
a label at a row where it is nowhere required.

All masses have all moments. We can use
\cref{harmonic:diffuse,harmonic:relations} for this
list, by domination for the submeasures. For every
nonzero proper $B<Q$ the image of
$P_{\mathcal D_B}G_i$ in $(Q/B)^{\mathscr I}$ is
diffuse. Indeed one nonzero character of the
quotient suffices. For any nonzero $B\le Q$ and
any nonzero character of $Q$, the corresponding
image of $P_{\mathcal D_B}G_i$ is diffuse. The same
statements hold for positive finite sums.

For a finite list form the marked point measure
\begin{equation}\label{harmonic:jump}
     a(l)=(G_i(\{l\}))_i,\qquad
     \mathcal N=\sum_{l:\ a(l)\ne0}\delta_{(l,a(l))}.
\end{equation}
Retain the full mark vector at a label, with zeros
for the measures not seeing the label. Every region
$\sum_i a_i\ge t>0$ has a finite count with all
moments.

\begin{theorem}\label{harmonic:poisson}
Conditionally on $\mathcal D$ the point measure
\eqref{harmonic:jump} is Poisson of intensity
$P_{\mathcal D}\mathcal N$. This holds for the
countable list by restriction to finite sublists and
discarding zero marks.
\end{theorem}

We prove the theorem by a moment calculation on
the actual atoms. This requires control of nonlinear
functions of a mark. Only the resulting finite
counts, rather than the original masses, will be
identified by their moments.

\section{Compressed measurements of a mark}

For a Boolean mask $M$ and a charge $y\in Q$ write
$\mathcal C_{M,y}=C^C_y$ for the single-mask star
in the original group, with the increasing zero
background. For positive measures on the list we have
\begin{equation}\label{harmonic:measure-compress}
               \left.\sum_{u\in S}U_{uM}G_i
                                  \right|_{l(M)=y}
                         \text{ measurable in }\mathcal C_{M,y}.
\end{equation}
Measurability refers to all cylinder masses. This is
\eqref{harmonic:compression}. For a restricted reading
one first uses the active trajectory with the indicated
old row adjoined. The extra cut there is a further
assignment of frequencies in the two original slots.
All mask rows are ordinary, and neither the invariant
projection on the larger family nor the restriction
at the old row affects the equal-charge calculation.
Fixed raw events and changes commute with the projections.
We have
\begin{equation}\label{harmonic:mask-intersection}
 \mathcal C_{M,y}\cap\mathcal C_{M,0}\subset\mathcal D_y
\end{equation}
by \cref{lem:star}.

We record also the variant with $M=M_1-M_2$ for
disjoint Boolean masks. At a fresh $s$-set compare
the ordinary states $M_2$ and $M_1$ with the pins
at any pair of settings $n,n'$ satisfying
\[
                       \sigma(n'-n)=-y\pmod C .
\]
Use the field generated by the simultaneous low
space for all these comparisons, with the common
zero background off the record increased as before.
In this paragraph denote this field again by
$\mathcal C_{M,y}$. Then
\eqref{harmonic:measure-compress} holds for this
signed $M$, and
\begin{equation}\label{harmonic:swaps}
             D_E\cap\mathcal C_{M,y}\subset B(M_2,M_1) .
\end{equation}
The $D_E$ on the left here is the \emph{free}
field, and $B(M_2,M_1)$ is the uncompensated
comparison with the increasing ordinary zero
background and all pin entries free.

To verify the first assertion, at a full cut retain
only the two original labels $X,X'$ having
$X M=X'M=\widetilde y$ in $E$, with
$\widetilde y\bmod C=y$. Their product has the
low comparisons for $\sigma(n'-n)=-\widetilde y$
by \cref{lem:local-range}. After projection to
$D_C$ it has the comparisons for every indicated
pair modulo $C$. To see the uniformity in all unchanged
pin bits, apply the pin calculation of
\eqref{comparison:star-form} to the free $D_C$ tests.
After a common low rephasing of the pin bits the
local unit vector at ordinary state $M_j$ is
$W_j(z)$, where $z=\sigma(n)\bmod C$ and the unmentioned
entries are suppressed. Use one displacement of charge
$-\widetilde y$ with spare pins. The ratio from $W_2(z)$
to $W_1(z-y)$ is then a single low phase at every $z$
and every value of the unmentioned entries. Restoring
the pin phases gives each displacement of charge
$-y$ modulo $C$, with its ratio independent of the
unchanged bits. Use \cref{lem:bypass} for the simultaneous
low conditions. The resulting field is common
to all the summands. For \eqref{harmonic:swaps},
in the simultaneous low description every pin setting
is obtained from a fixed one by a low ratio independent
of the ordinary state, since $D_E$ uses free
comparisons. The compensated comparison at any one
allowed pair thus gives the uncompensated ratio at
the fixed setting. The same ratio holds at every
common pin setting by cancellation. This gives
\eqref{harmonic:swaps} first with a fixed ordinary
record and then on the increasing join. Masks with
one empty support are allowed, with the evident
interpretation for a vacuous comparison.

For a nonnegative measurable $\phi$ on the mark
space with
\[
                       \phi(l,a)\le c\sum_i a_i
\]
put
\[
                         G_\phi=\sum_{l:\ a(l)\ne0}
                                          \phi(l,a(l))\delta_l .
\]
Include arbitrary fixed label restrictions in $\phi$.
When using signed measures below we allow finite linear
combinations of these inputs and their projections
onto the $\mathcal D_B$. Total variation norms of
all these inputs have all finite moments.

\begin{lemma}\label{harmonic:mark-compress}
Take a growing exhaustion $V_n$ by row patches. Make
$M$ by independent inclusion of each row there with
a fixed probability in $(0,1)$. One may instead give
each row an independent sign in $\{-1,0,1\}$ with
a fixed law of full support. In either case one may
use the partitions of \cref{compact:decay}, choosing
the coefficient independently on each part and
giving it to all rows of that part. For $G_\phi$, and for
the indicated signed measures, the left hand side
of \eqref{harmonic:measure-compress} has an approximation
by a $\mathcal C_{M,y}$-measurable measure whose
total variation error tends to zero in every finite
$L^q$, including the average over $M$.
\end{lemma}

\begin{proof}
We first note the diffuseness after thinning used
here and later. For $0\ne u\in S$, and any finite
sum $G_*$ of measures in the list, the additional
projection to invariants of $\langle u\rangle$-shifts
supported on an iid set of rows of any fixed positive
retention is almost surely diffuse. Here the projection
is made on $G_*$ itself. To see this first dominate
the restricted readings by the unmarked measures
before their finite changes. For each $\epsilon>0$
take a fixed cylinder partition and then a sufficiently
large finite averaging window on which the sum of
squared invariant cylinder norms is below $\epsilon$,
using \cref{harmonic:diffuse}. There are infinitely
many disjoint copies of the whole test, using the
same list of block sizes, with the same bound by
exchangeability of copies. Almost surely some
copy has all its rows retained. Enlarging the averaging
window and refining the partition can only decrease
this sum, by contraction and positivity. Finitely
many fixed shifts commute with the averages. A fixed
forcing costs at most its squared operator norm
and can be applied after the comparison. Use a countable
list of accuracies. This proves the assertion for
each measure and hence for any fixed finite sum by
Cauchy--Schwarz. If $S=0$ all estimates below involving
a nonzero time direction are vacuous.

Take $G_*=\sum_i G_i$. For $0\ne u\in S$,
\begin{equation}\label{harmonic:no-overlap}
           \E_M\E\sum_l G_*(\{l\})\,
                              (U_{uM}G_*)(\{l\})\longrightarrow0 .
\end{equation}
Bound the coincidence by equality on a fixed cylinder
partition. On the finite shift spectrum of $V_n$ the
averaging multiplier for $U_{uM}$ has modulus at most
$\rho^j$ for some $\rho<1$, where $j$ is the number of
rows with nontrivial character on $u$. This follows
from the independent coefficients with both zero and
one possible and the fixed finite group. This bound
is the probability that a thinning of retention
$1-\rho$ misses all those rows. Thus the quadratic
form for each cylinder is bounded in absolute value
by the expected squared norm after projection to
$\langle u\rangle$ invariance on the retained rows
of $V_n$. In the partition version count only rows
in blocks partitioned into singletons, using the
trivial multiplier bound one on every other part.
Thin only these singleton blocks, independently on
each row there. They still contain infinitely many
disjoint copies of each fixed block list so the
same thinning conclusion holds. First exhaust $V_n$,
then refine the fixed cylinders and use this conclusion. This proves
\eqref{harmonic:no-overlap}. It also applies to any
pair of different translates in the time sum, by
invariance of the law. With the common sum of
minima of the two atom masses in place of the product
sum, the conclusion still holds in every finite
$L^q$. In $L^1$ remove the tails of atoms of size
below $t$, and use the product sum divided by $t$
on the rest. The expected tails tend to zero as
$t\downarrow0$, uniformly for each translate.
The all-moment bounds give the other norms.

For $\phi$ uniformly Lipschitz in $a$ with value
zero at $a=0$, apply the nonlinear atom operation
to the vector of the positive compressed measures
\eqref{harmonic:measure-compress} itself. At each
label keep first the largest contributing vector in
$\ell^1$ norm. The difference between the nonlinear
function on the sum and the sum of its values is
bounded by twice its Lipschitz constant times the
sum of the smaller norms. The latter are bounded
by the sum of the preceding pairwise minima. This
proves the approximation. For general $\phi$
approximate $\phi/\sum_i a_i$ by bounded functions
uniformly Lipschitz in $a$, with bounded support
in $a$, in the finite measure $(\sum_i a_i)\,d\E
\mathcal N$. These approximations may be bounded
by $c$ and taken, for instance, as finite combinations
of label cylinder indicators and continuous piecewise
linear functions on bounded boxes. Multiply by
$\sum_i a_i$ to obtain the preceding Lipschitz
case. The initial error in expected total variation
bounds the error on every translated and restricted
measure. Interpolation uses the common all-moment
bound. Taking a diagonal choice gives the stated
approximation, also by measurable enumerations of
the atoms of the compressed measures. Finally
conditional projection onto $\mathcal D_B$ commutes
with the time shifts and the star projections, and
the norm of the projected error is bounded by the
conditional expectation of its total variation.
This proves the signed version.
\end{proof}

\section{A test in one slot}

Write $X$ for the underlying space or for the relative
square over $\mathcal D$, with its diagonal shifts.
In an integral
\begin{equation}\label{harmonic:single-slot}
                         \E_X\prod_{i=1}^m h_i(\Lambda_0)
\end{equation}
each $h_i$ here denotes a signed input measure of the
preceding kind, in its assigned copy. This local use
of $h_i$ is separate from \eqref{harmonic:h}. Suppose
that for a proper subgroup $B<Q$ the first input
satisfies
\begin{equation}\label{harmonic:center-assumption}
                    P_{\mathcal D_y}h_1=0
                                  \qquad(y\in Q\setminus B).
\end{equation}
We will prove vanishing of \eqref{harmonic:single-slot}
in either of two situations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The image of the total variation $|h_1|$ in
$(Q/B)^{\mathscr I}$ is diffuse almost surely.
\item $B=0$. In each copy the inputs are actual
marked measures $G_\phi$ on disjoint fixed label
cylinders. One may replace any of these measures
by its difference from its $\mathcal D$ projection.
Signs and conjugations are allowed. The disjointness
within each copy refers to the different slots before
any repetitions in the estimates below.
\end{enumerate}

Fix $k$. Independently assign each row of $V_n$
uniformly to one of $k$ buckets or omission. Denote
the Boolean masks by $H_1,\ldots,H_k$. For a label
$l$ write $l(H)\in Q^k$ for its sums there, and
$Ht=\sum_j t_jH_j$ for the time shift with
$t\in S^k$. For each slot expand by the sums
$y_i\in Q^k$ and finite time frequency $v_i\in C^k$,
using the terms
\[
               \E_{t\in S^k} e(-v_i(t))
                        U_{Ht}h_i\{l:l(H)=y_i\}.
\]
Summing in all these indices recovers the input.

If for some $J\subseteq[k]$ one has
\begin{equation}\label{harmonic:forbidden}
     v_i(J)=0\ \text{for all }i,\quad
     y_i(J)=0\ (i>1),\qquad y_1(J)\notin B ,
\end{equation}
the corresponding term of the integral tends to
zero after averaging in the masks, with $k$ fixed.
Here a parenthesis $J$ denotes summation over $J$.
Use $M=\bigcup_{j\in J}H_j$. The time projections
are unchanged upon first averaging over shifts by
$uM$, $u\in S$. The mask $M$ has the iid law of
\cref{harmonic:mark-compress} since $J$ is nonempty.
The first slot therefore has distance tending to zero
in every finite averaged norm from the corresponding
star at $y_1(J)$, the other slots from the star at
zero. The restriction to the other bucket sums
uses just a bounded deterministic test of the
compressed measures, and shifts preserve the fields.
By \eqref{harmonic:center-assumption} the first
variable has zero projection to $\mathcal D_{y_1(J)}$.
By commutation and \eqref{harmonic:mask-intersection}
its projection onto the star at zero tends to zero.
On the square one can first project the product
in the other copy to $\mathcal D$. This keeps the
zero-star membership of the approximants. Now use
the one-copy calculation and H\"older to control
all errors. An empty random mask creates no extra
term, since then the prescribed nonzero label is
impossible.

Here are details of how to use the remaining terms
without a large cost in the number of buckets. Fix
a common exponent $e_0$ of the groups in use and
an embedding $\iota:Q/B\hookrightarrow
(\frac1{e_0}\Z/\Z)^d$ for some finite $d$ in this
calculation. Form the columns
\[
                    (y_{i,j},v_{i,j})_{1\le i\le m}
                                 \in (Q\times C)^m .
\]
Delete all column types occurring less than $e_0$
times. At most $K=(e_0-1)|Q\times C|^m$ columns
are deleted. Every element of the subgroup spanned
by the remaining columns is obtainable on a subset
of them, by reducing multiplicities modulo $e_0$.
The absence of \eqref{harmonic:forbidden} means
that on this subgroup the first label modulo $B$
is a homomorphism of the other labels and all the
time frequencies. Indeed it is zero on the kernel
of the latter coordinates. Compose with $\iota$
and extend each character to the whole group of
those coordinates. Existence follows by adjoining
one generator at a time and taking roots, with
order dividing the exponent. We obtain one of a
fixed finite list of equations
\begin{equation}\label{harmonic:eq-list}
                   L(y,v)=\sum_i\alpha_i y_i
                                      +\sum_i\beta_i^*v_i=0
\end{equation}
on each column except at most $K$. Here the range
is the dual of $(\Z/e_0\Z)^d$, $\alpha_1$ is the
specified embedding after quotient and the other
$\alpha_i$ are homomorphisms from $Q$. Each
$\beta_i$ maps $(\Z/e_0\Z)^d$ to $S$.

Choose $K+1$ distinct numbers $\rho_j\in(0,1)$
and real numbers $c_j$ such that
\[
               m_0(a)=\sum_{j=0}^K c_j\rho_j^a=1
                                            \quad(0\le a\le K),
\]
by the Vandermonde matrix. For each equation in
the fixed list let $w(L)$ count the columns where
it fails. In the original expansion insert
\[
                      1-\prod_L(1-m_0(w(L))).
\]
It equals one on all remaining terms. The error
tends to zero at each fixed $k$ by
\eqref{harmonic:forbidden}, since there are only
finitely many terms then. After expansion the
inserted factor is a fixed finite linear combination
of products of $\rho^{w(L)}$, each product using at
least one equation. Such a factor is a character
average against independent random variables on the
$k$ columns, with law $\rho\delta_0+(1-\rho)$ times
uniform in the sense of a mixture with those two
weights. Combining the equations uses a finite
product group $T$ with iid full-support values on
the $k$ buckets. Applying finite Fourier inversion
in each time variable thus gives terms of the form
\begin{equation}\label{harmonic:osc}
       \E_{w,X}\prod_i
              \int e(\langle w,\alpha_i l\rangle)
                                      (U_{\beta_i w}h_i)(dl).
\end{equation}
The maps are now $\alpha_i:Q\to\widehat T$ and
$\beta_i:T\to S$, the concatenated maps for the chosen
equations. In particular $\ker\alpha_1=B$.
The pairing sums over the rows of $V_n$. Each row
of $w$ receives the value in its bucket, with zero
on omission. Conditional on the bucket values, the
rows are iid with the empirical distribution of
those values and one extra zero. With probability
tending to one as $k\to\infty$ this law has full
support on $T$. We will show that
\eqref{harmonic:osc} tends to zero as $n\to\infty$
for every fixed full-support row law. This suffices
by the uniform bound by the product moments, taking
$n\to\infty$ first for the finite choices at each
$k$, and then $k\to\infty$. The number of terms
and their coefficients after insertion are bounded
independently of $k$.

\section{Removing different time shifts}

Write the full-support law as a mixture with positive
weight on the uniform law. Generate an iid infinite
set $R$ indicating the uniform choices of rows.
Condition on $R$. Then the law of $w$ is invariant
under every translation supported on $R\cap V_n$.
We use the following almost sure properties of $R$,
also for every fixed finite time translate.
\begin{itemize}
\item Any of the diffuse images in (i), and those
of the $\mathcal D$ subtractions under each nonzero
character in (ii), remain diffuse on $R$.
Condition on the random measure and draw two labels
independently from its normalized image when it has
positive mass. The sequences differ infinitely often
almost surely, since a finite-modification class is
countable. An independent thinning retains a difference
almost surely. Integrate and use countability.
For the $\mathcal D$ subtractions use domination by
a constant times the projected sum of the original
measures.
\item The no-relation assertion of
\cref{harmonic:relations} holds on $R$. Each nonzero
character combination on distinct occurring labels
is nonzero on infinitely many rows before thinning,
so this follows by conditioning on the countable
lists of atoms. The same applies to the disjointness
of labels between the copies on the relative square.
\item The conditional means of the original positive
measures on $\langle u\rangle$ invariants on $R$
are diffuse for $0\ne u\in S$, by the thinning
argument in \cref{harmonic:mark-compress}.
\end{itemize}

Group the slots of \eqref{harmonic:osc} by equality
of the maps $\beta_i$. We eliminate every group
except the group of the first slot. One group
requires two uses of Cauchy--Schwarz. We give the
calculation, since an absolute value retained inside
the integral over $X$ would prevent the next change
of time origin.

Fix a finite $W\subset R$ with $W\subset V_n$ and use
successive independent uniform shifts in $T^W$.
Subtract the map $\beta_0$ of a group to be removed
from the time maps of all slots, by a common change
of variable in $X$ for each fixed $w$. The measures
in that group are now fixed at the base point $x$.
Combine their labels into a tuple $l^0$, with
$\gamma=\sum_{i:\beta_i=\beta_0}\alpha_i l_i$.
Use $G(w,x)$ for the remaining product. If the
current integral is $I_0$, Cauchy--Schwarz against
the product of the total variations in the
removed group yields
\[
      |I_0|^2\le C_0\E_x\int
                 |\E_w e(\langle w,\gamma\rangle)G(w,x)|^2
                                        \,d\mu_x(l^0),
\]
where $\mu_x$ is this product measure and $C_0$ is
bounded by a fixed product moment. For $h$ uniform
on $T^W$, the inner square is bounded by
\begin{align*}
   \E_w\left|\E_h e(\langle h,\gamma\rangle)G(w+h,x)\right|^2
      &=\E_{h,w}e(\langle h,\gamma\rangle)
                                    G(w+h,x)\overline{G(w,x)} .
\end{align*}
The equality uses translation invariance on $W$.
Integration in $l^0$ gives a weight depending on
$h,x$ only, bounded by $\mu_x(\mathrm{total})$,
uniformly in $L^2$. Apply Cauchy--Schwarz again
in $h,x$ to obtain, with
$G_h(w,x)=G(w+h,x)\overline{G(w,x)}$,
\begin{align}
          |I_0|^4
            &\le C_1\E_{h,x}|\E_w G_h(w,x)|^2 \notag\\
            &\le C_1\E_{h,h',w,x}
                  G_h(w+h',x)\overline{G_h(w,x)} .
                                      \label{harmonic:twice}
\end{align}
The last inequality is the same uniform-shift
calculation with zero phase and an independent $h'$.
The constants in this step depend only on fixed
moments of the mass bounds. In particular the new
integral for fixed $h,h'$ has no residual weight
depending on the removed group.

Expand \eqref{harmonic:twice}. Each surviving slot
has four copies with arguments
$w+\epsilon h+\epsilon'h'$, $\epsilon,\epsilon'\in\{0,1\}$.
Additional phases involving the fixed shifts belong
inside the corresponding measures, independent of $w$
and of modulus one. Conjugation changes the signs of
the old phases. Thus we can repeat the calculation.
Taking absolute values of the scalar integrals at
each fixed derivative list and using Jensen, we
bound a fixed positive power of the starting modulus
by a constant times the average of the absolute
values of the final scalar integrals. All shifts
introduced at every step can be independent uniform
variables on the same $T^W$.

When only the group of the first slot remains,
subtract its common time map. There is no dependence
on $w$ except in the phases. For each copy of a
remaining slot, the fixed time translation of its
measure now has the form
\begin{equation}\label{harmonic:time-list}
          \sum_j(\beta_1-\beta_{o_j})
                              (\epsilon_j h_j+\epsilon'_j h'_j),
\end{equation}
where $o_j$ is one of the slots removed at step $j$.
Here the maps are the original maps. Indeed at that
step all remaining maps have just had the map of
that group subtracted, giving this difference on
the surviving group. The earlier fixed translations
are retained.

Averaging $w$ on $R\cap V_n$ forces the sum of the
surviving signed characters of the labels to vanish
there. Bound the remaining modulus by the integral
of this indicator against the product of the translated
total variations, then let $n\to\infty$ at fixed
$W$ and fixed shifts. The indicator decreases to
equality on $R$, and the bound is integrable by
the mass hypotheses.

In case (i) a single copy of the distinguished slot
has diffuse image on $R$ under $\alpha_1$, since
its kernel is $B$. Integrate this coordinate last
for each base point. This gives zero. In case (ii)
expand the signed measures into the actual marked
measures and their conditional projections. Any
projection term in a slot with nonzero coefficient
also gives zero because it has diffuse image under
that coefficient. Indeed composing the coefficient
with a suitable evaluation in $T$ gives a nonzero
character of $Q$. Terms of coefficient zero can be
ignored in the equation. For the remaining actual
atoms the no-relation property on $R$ implies that
the label of a given copy of the first slot must
occur again, since its own coefficient is nonzero.
No other slot of the same underlying copy can give
that label by the disjoint cylinders. A slot of
the other copy cannot do so by the disjointness
on the square. Thus a different repetition of the
first slot has to give the same label.

For two distinct repetitions the difference of
their time shifts in \eqref{harmonic:time-list}
contains at least one independent uniform variable
through the nonzero map
$\pm(\beta_1-\beta_{o_j})$. Its law is uniform on
a subgroup of shifts containing
$\langle u\rangle^W$ for some nonzero $u\in S$.
Average the collision mass of these two terms,
dominating their marks by a constant times the
original sum of positive measures. The common
time translation can be removed by invariance,
leaving only the difference. Equality of the
two labels is bounded by equality on any fixed
prefix. On that prefix the integrated collision
average is bounded by the sum of squared norms
of the cylinder masses projected onto invariants
of $\langle u\rangle^W$, since averaging over
the larger subgroup is a smaller projection.
Exhaust $W$ in $R$, then refine the prefix. This
bound tends to zero by the thinning assertion.
The other factors in the product have uniformly
bounded moments of all finite orders, as does the
collision mass, so interpolation and H\"older
give the same vanishing with these factors present.
There are only finitely many possible pairs of
repetitions. If no group was removed, there are
no such pairs. This proves the desired limit for
almost every $R$ and hence in the original average.
It finishes the proof of the two vanishing criteria
for \eqref{harmonic:single-slot}.

\section{The conditional factorial moments}

We first show, for each marked measure $h=G_\phi$,
\begin{equation}\label{harmonic:all-b}
                        P_{\mathcal D_B}h=P_{\mathcal D}h
                                            \qquad(0\ne B\le Q).
\end{equation}
Use descending induction, with the equality immediate
for $B=Q$. At a proper nonzero $B$ put
$p=P_{\mathcal D_B}h-P_{\mathcal D}h$.
For $y\notin B$, the intersection rule and the
strictly larger case give $P_{\mathcal D_y}p=0$.
The image of $|p|$ modulo $B$ is diffuse by the
domination of $h$ and the projected diffuseness
of the positive list. Thus criterion (i) applied
to the squared modulus of each cylinder mass of
$p$ gives zero. Restriction to a fixed cylinder
commutes with the projections on measures. This
proves \eqref{harmonic:all-b}.

Now take actual nonnegative marked measures $p_1,
\ldots,p_m$ restricted to disjoint fixed label
cylinders. By \eqref{harmonic:all-b} the first
input $p_1-P_{\mathcal D}p_1$ satisfies
\eqref{harmonic:center-assumption} with $B=0$.
Apply criterion (ii) to the square, giving
\[
         \left\|P_{\mathcal D}\left[
             (p_1-P_{\mathcal D}p_1)(\Lambda_0)
                    \prod_{j=2}^m p_j(\Lambda_0)\right]\right\|_2^2=0 .
\]
Induction in $m$ gives factorization into conditional
means on the disjoint cylinders.

On a finite-count region $\sum_i a_i\ge t>0$ take
the marks to be arbitrary indicators of measurable
sets there. They satisfy the required linear bound
with constant $1/t$. Tuples with distinct labels
are exhausted by tuples with distinct prefixes on
a common finite window. The conditional intensity
on this region has diffuse label marginal, by the
domination by the projected sum of positive measures.
Its product powers therefore give zero mass to
coincidences. The actual process has at most one
point at each label. By summing the factorization
on distinct cylinders and increasing the prefix,
we have every conditional factorial moment measure
equal to the corresponding power of the conditional
intensity. Use first a countable determining ring
of sets to impose these statements simultaneously.

On almost every conditional fiber the total count
on this region has the Poisson factorial moments
of a finite rate. The expansion of $(1+t')^N$ for
$t'\ge0$ by its nonnegative factorial series gives
finite exponential moments of this count. The joint
factorial series on any finite disjoint partition
therefore determines the joint law and gives
independent Poisson counts of the indicated rates.
Exhaust the finite-count regions. For a countable
list of measures use the countable exhaustion by
positive thresholds on finite sublists, and finite
tests of marks on larger sublists. These determine
the law by monotone classes. This proves
\cref{harmonic:poisson}.

% --- harmonic7 ---
\chapter[Lower intensities]{The conditional intensities are lower observables}
\label{harmonic:intensity}

\section{What must be kept from the point process}

We will retain the vector of positive masses at each
old word and the old row readings. The labels on the
infinite active set were needed to identify coincident
atoms and to prove \cref{harmonic:poisson}. We can now
forget these infinite labels. This permits the use
of a free projection in the following argument.

Take a finite list of the measures of
\cref{harmonic:point-process} unmarked on $O$ and on
the shift blocks. They may involve arbitrary fixed old words
on the unrestricted sites, including the restricted
readings there. For a Borel function of the masses with
$0\le\phi(a)\le c\sum_i a_i$ put
\[
                  h=\sum_{l:\ a(l)\ne0}\phi(a(l)),
                                 \qquad m=P_{\mathcal D} h .
\]
Let $\mathcal Z$ be the stable field generated by
finitely marked lower witnesses, including the raw
entries as in \cref{lem:mixed-lower}. We use all
required placements and finite translates.

\begin{lemma}\label{harmonic:intensity-lower}
The variable $m$ is lower measurable, that is,
$m\in L^2(\mathcal Z)$. This holds on the mixed
system with all the indicated old marks. In particular
the conditional law given $\mathcal D$ of any of
these marked point processes after forgetting the
infinite labels is measurable in
$\mathcal Z\cap\mathcal D$.
\end{lemma}

\begin{proof}
Work first on the trajectory of the indicated fixed
list. It uses $O$ for the fresh comparisons and $J$
for shifts and masks. Its law is invariant under
permutations of $O$ and permutations of equal-size
blocks. All raw inputs
needed for the comparisons are included. It is
contained in the ordinary generated low field at
$d$ and the generated low fields for links at
fewer than $r$ fixed sites. Indeed on the original
probe and its full cuts each such link has more
than $s$ free slots and hence a proper formula.
These memberships hold for all finite changes,
frequency projections, products, the invariant
averages, the pin projections and positive powers.
Use stability, \cref{lem:bypass} and commutation
with the shifts. The same reasoning applies to
the restricted readings using the active set with
the extra old sites adjoined. Fixed common settings
and their raw indicators pose no further conditions.
Thus every cylinder mass in question belongs to
these fields and so do the atom operations, by
measurability. We may take the stable trajectory
generated by these data, the comparison inputs
and their finite translates. Both $h$ and $m$
belong to it and have all moments.

As $h$ is unmarked on the shift blocks, \cref{lem:zero-extension}
gives
\begin{equation}\label{harmonic:free-m}
                             m=P_{D_E}h
\end{equation}
with the free field. We verify
\eqref{eq:compact:small-range} for $m$ with number
of values $|C|$. To avoid conflict with $m$ write
$k$ for the number of mask categories. Allocate
parts of the fixed partitions independently as in
\cref{compact:decay}, including omission as an
additional category. For two
different categories $i,j$, put $L=M_i-M_j$ and let
$I_L$ denote averaging the shifts by $uL$ for
$u\in S$. Its finite shift projection commutes with
the comparisons. By the signed version of
\cref{harmonic:mark-compress}, after summing the
charges $y$ and dividing by $|S|$, $I_L h$ is
approximated in mean square over the masks by a sum
of terms in their respective $\mathcal C_{L,y}$.
Apply the free projection in \eqref{harmonic:free-m}.
It commutes with these field projections. By
\eqref{harmonic:swaps} the sum after projection is
in $B(M_j,M_i)$. Thus
\begin{equation}\label{harmonic:swap-decay}
          \E_M\|(1-P_{B(M_j,M_i)})I_L m\|_2^2
                                                \longrightarrow0 .
\end{equation}

At a placement split $m$ at the time frequencies
$v\in C^k$ for the $k$ masks. On a frequency with
$v_i=v_j$ the corresponding $I_L$ is one. Hence
that frequency part of $m$ has distance tending
to zero in averaged square to the intersection
of $L^2(B(M_j,M_i))$ over all its equal pairs.
Indeed use \eqref{harmonic:swap-decay}, projection
to the frequency and the bound for the complement
of a product of finitely many commuting orthogonal
projections. Summing over the fixed finite list
of frequencies proves
\eqref{eq:compact:small-range}. All estimates hold
with any further fixed sites avoided in the growing
patch, by moving blocks of each size to fresh copies.
When $S=0$
there is just one frequency and the argument still
applies.

Apply \cref{compact:width}, with the width comparison
$|C|<|G|$. That lemma uses just the ordinary generated
low memberships and the comparison fields in the
criterion. In particular the time action used to
verify its hypothesis need only have supplied the
stated number of labels. It gives lower witnesses
for $m$ on this ordinary trajectory. To interpret
them on the mixed system, the finite list of old
words and the extra sites in the readings remain
as marks. Jointly retain all the corresponding
fixed versions of the physical probe. A new active
patch can be adjoined simultaneously to these
trajectories with its contacts to the marked
unrestricted sites at the complete lower background
and binary upper alphabet. Each eligible reading
then uses its own old row and this same additional
patch. For the other marked words one retains the
old entries at their specified common settings.
Thus the restriction and transfer in
\cref{lem:mixed,cor:mixed-type} apply to the
joint list. Equivalently approximate the functions
of these trajectories by finite records and move
the fresh sites of those records away from the
test. All the fixed translates of a finite list
of witnesses can use the same active contact
prescription to new sites, as in
\cref{lem:mixed-lower}. If there are earlier
equalities $R_\alpha$, take $\mathcal Z$ generated
using lower witnesses on the indicated trajectories,
including their permitted placements and translates.
These witnesses respect $R_\alpha$ on unrestricted
sites off their marks. In fact approximate each
witness in $L^2$ by bounded functions of finite
trajectory records, moving the extra sites of
the records off the switch. All raw entries in
the approximants are common, and all the measure
coordinates agree at the two settings by
\cref{harmonic:atoms}. The two forcings act
boundedly on $L^2$. Thus one can use any of the
prescribed proper settings in these equalities,
regardless of the active background. The active
contacts required to the union of a finite list
of transported marks may be prescribed once when
placing the new chart. This proves the first
assertion.

For the last assertion take indicators on regions
of marks whose total mass is bounded below by a
positive constant, using a countable determining
ring. The conditional rates are precisely quantities
$m$ of the kind just proved lower. Use exhaustion
and \cref{harmonic:poisson}. The conditional law is
therefore unchanged upon conditioning instead on
$\mathcal Z\cap\mathcal D$. This includes a countable
list of positive powers at every old word and all
readings needed on a fixed finite old chart. The
same assertion holds after any deterministic measurable
map of the retained marks.
\end{proof}

\section{A whole chart with row tags}

Here are details of the marks we use. On an old chart
let the index $w$ range over its words. Use the
measures $g_{i,w}$ at these settings for all $i\ge1$
and the additional measures with prescribed values
at each eligible old $r$-row. Keep the following data
at a point of their joint jump process:
\begin{itemize}
\item the vector $z_w=(g_{i,w}(\{l\}))_{i\ge1}$ at
each word, with the all-zero value allowed,
\item one label in $Q$ at every old $r$-row, equal
to the reading if some word with nonzero $z_w$
requires it, otherwise zero.
\end{itemize}
Every needed reading can be taken from the retained
mass vector of the additional measures, because its
entry is positive at the correct value and zero at
the others. The choices agree at a row by
\cref{lem:germ-reading}. Thus this is a measurable
map of the masses without the infinite label.
Discard points with all $z_w$ zero. The resulting
counting measure, allowing multiplicities, is
conditionally Poisson of its projected intensity
given
\[
                             \mathcal J=\mathcal Z\cap\mathcal D .
\]
Indeed images of a Poisson measure are Poisson by
the disjoint-count description, and all the required
rates are $\mathcal J$-measurable by
\cref{harmonic:intensity-lower}. Only the $r$-row
tags are required. Give the labels of smaller
nonempty sets trivial groups.

Choose a sequence of gaps $\delta_j\downarrow0$ in
the complement of $K$ in
\cref{harmonic:lift}, decreasing sufficiently rapidly
that for $P_j(t)=t^2\1_{\{t\ge\delta_j\}}$ one has
\[
              \sum_j\int |z_{P_j}-z_2|^2\,d\mathfrak m<\infty
\]
by \eqref{harmonic:haar-norm}. Here $z_2$ denotes the
second positive power. Use the signed real functions
$v_j=z_{P_j}$ of the one-word mark $z$. These functions
have finite moments of orders $q\ge2$ on the one-word
intensity by \cref{harmonic:moments}. For every
parameter restriction, if its transversal tag sums
are zero at every retained $r$-row, then almost every
point of the intensity satisfies
\begin{equation}\label{harmonic:point-rule}
                     (v_j(z_{Lw}))_{w\in W_m}\in\mathcal V_{j,m}
                                      \qquad\text{for each }j .
\end{equation}
Here $L:W_m\to W_n$ is the parameter map in question,
and $\mathcal V_{j,m}$ is the real linear space imposing
$\mathcal D_{P_j}(0)$ at every complete eligible
primary test in $W_m$, with every common exterior.
Include in this linear space also every earlier
equality $R_\alpha$ at its prescribed proper settings.
Impose the requirements on all further parameter
restrictions, with all permitted offsets of any
earlier dummy alphabets.

To check this, at a fine test where all the word
marks of the point vanish, the vector is zero.
Otherwise every row of that test has the reading
at any word seeing the point. Thus the tags there
are the required ones in \cref{harmonic:individual}.
After substitution the relevant sums are exactly
the aggregated tags by \eqref{harmonic:tag}. In the
rooted alphabet a complete test on the restricted
chart uses the complete lower background on the
union of the corresponding blocks, and all entries
not varying at size $d$ are held common. Consequently
the fine span and the aggregation rule apply.
Equivalently use the parameter restriction statement
in \cref{harmonic:individual}. The earlier
equalities hold on individual marks, since the
underlying masses agree label by label at the
two words, and $z_{P_j}$ is a function of this
sequence, zero at the zero sequence. On a
restriction perform the changes at the physical
transversal cells one at a time. The other cells
stay in the common exterior at each step. These
identities permit all the dummy offsets. The
tags themselves were assigned to the whole
physical chart, and a further restriction still
has zero transversal sums by composition. These
are simultaneous
almost sure conditions on all the points of the
actual process. Hence they hold for its conditional
intensity almost surely, by taking the expected
number of violations on finite-rate regions.

\section{Selection of one-word laws}

We give the conditioning argument before any change
of the point process. Denote by $\rho$ the random
one-word intensity given $\mathcal J$ on nonzero marks
$z$, forgetting all row tags. Let $\mathcal N_w$ be
the one-word counting measure and $\rho_w$ its intensity
at the word $w$. Define, on the current one-word
system and at all words,
\begin{equation}\label{harmonic:detectors}
     T_w=\int z_2\,d\mathcal N_w,\qquad
     Y_{j,w}=\int v_j\, (d\mathcal N_w-d\rho_w).
\end{equation}
The signed integrals are the usual compensated Poisson
integrals, defined in conditional $L^2$. For simple
functions of finite-rate support their squared norm
is the integral of the square by independence, and
one passes to $L^2$ limits. The positive integral
is finite by its first moment. At one word it is
bounded by
\begin{equation}\label{harmonic:detect-bound}
              T\le g_2(\mathrm{total})=K_2 |f_0|^2,
                        \qquad K_2=M_C^2P_{D_C\cap I_A}.
\end{equation}

Use a sample of the entire response chart by $K_2$
followed by the mixture of the kernels giving
$f_0=\E[\sum_\alpha c_\alpha Y_\alpha\mid\text{original source}]$,
where $Y_\alpha$ are the corresponding sampled
copies of the original response coordinate $Y$.
Choose the kernel with weight proportional to $|c_\alpha|$.
Write $X$ for the sampled response and
$L_0=(\sum_\alpha|c_\alpha|)^2$. Then
\begin{equation}\label{harmonic:distinguish}
              \E[|Y(X)|^2\mid\text{source}]\ge T/L_0
\end{equation}
by \eqref{harmonic:detect-bound}, conditional Jensen and
Cauchy--Schwarz.
The same holds at every word by commutation. Here the
source includes the marked point process, an actual
function of the underlying measures. No resampling of
those marks is made in \eqref{harmonic:distinguish}.

The field $\mathcal J$ is stable, and its conditional
projection commutes with all finite operations at
the old words. These statements follow from stability
of the two fields, both containing the raw entries.
One may take the original ambient fields throughout,
restricting to $I_A$ just for the calculation of the
time projections in \cref{harmonic:point-process}.
The comparison projections on functions of this
factor have the same values by stable restriction.
In particular the conditional point-process conclusion
holds also on taking the original ambient
$\mathcal D$, and then the indicated intersection
on the original space. The settings of an individual old word use the
physical raw operations on the original base. No
group action on the unrestricted shift positions is
used to obtain the masses there.
It follows that the one-word conditional laws of
$(X,T,(Y_j)_j)$, conditional intensity integrals and
all the moment records below are evaluations of the
same $\mathcal J$-measurable profile. For example
one can first use simple mark functions on finite
carriers. The expectation of a test of the sampled
response is obtained by applying the fixed sampling
kernel before conditioning on $\mathcal J$.
Pass to the limits in the integrals by the
one-word moment bounds. The profile is unmarked
on the unrestricted sites before the settings are
applied.

At almost every profile the response marginal is
$\mu$ by \cref{lem:mixed-lower}. We have, almost surely,
\begin{equation}\label{harmonic:rate-properties}
 \begin{gathered}
       \int z_2\,d\rho<\infty,\qquad
       \int z_2^2\,d\rho<\infty,\\
       \int |v_j|^q\,d\rho<\infty\quad(j\ge1,\ q\ge2
                                                \text{ integer}),\\
       \sum_j\int|v_j-z_2|^2\,d\rho<\infty .
 \end{gathered}
\end{equation}
These follow by taking expectations and using the
corresponding one-word bounds. Thus in its conditional
law
\begin{equation}\label{harmonic:detector-limit}
             Y_j\longrightarrow T-\int z_2\,d\rho
                                                 \quad\text{in }L^2 .
\end{equation}
Each $Y_j$ there has all moments. On $|v_j|>1$
this follows from the finite-rate Poisson sum and
\eqref{harmonic:rate-properties}. On $|v_j|\le1$
the exponential moments of each fixed real multiple
of the compensated sum are finite, since
$e^{t u}-1-tu$ is bounded by a constant times $u^2$
there. Apply the Poisson generating function to finite
truncations and Fatou to an almost surely converging
subsequence.

Choose a profile with positive rate of $\{z_2\ge a\}$
for some fixed $a>0$, possible by
\cref{harmonic:positive}. Require all the preceding
almost sure properties and the conditional inequalities
from \eqref{harmonic:distinguish}, using for instance
the countable positive integer thresholds for $T$.
The conditional law of $T$ is unbounded because of
the positive-rate Poisson count. Choose an integer
$t>L_0\int |Y|^2\,d\mu$. On this profile
\begin{equation}\label{harmonic:nonindependence}
      \E[|Y(X)|^2\1_{\{T>t\}}]\ \ge\
                (t/L_0)\Prob(T>t)
           \ >\ \left(\int |Y|^2\,d\mu\right)\Prob(T>t).
\end{equation}
The expectations in this display are for the selected
law. In particular $X$ cannot be independent of the
sequence $(Y_j)_j$ by \eqref{harmonic:detector-limit}.

We specify exactly the finite-chart consequences of
this selection. Include the conditional laws of the
response with the signed integrals in
\eqref{harmonic:detectors}, and for every $j,k$ the
numbers
\[
        \int v_j^2\,d\rho,\qquad
        \int v_j^2\1_{\{0<|v_j|<1/k\}\cup\{|v_j|>k\}}\,d\rho .
\]
Use a countable determining list for the laws.
The profile can be taken at a support point of each
finite marginal of these data. By \cref{lem:mixed-lower},
on an actual restriction to a chart of any desired
size we can make these data arbitrarily close to the
profile at every word with positive probability.
The neighborhood event can be taken in $\mathcal J$,
since the finite-setting operations preserve this
field. Choose a value of $\mathcal J$ there where
the conditional Poisson description and all
prescribed almost sure properties hold. In using a
parameter restriction first form the point process
on the whole finite chart, then retain the selected
words and aggregate the tags. Discard points where
all retained marks vanish. This preserves the
individual intensity integrals and all required
subspace conditions by composition, so the same
selection applies. There are only countably many
fixed restrictions in question.

This supplies a sequence of charts of growing sizes
with \emph{deterministic} intensities on each chart,
coupled to the sampled response satisfying its closed
hereditary conditions. The one-word laws of
$(X,(Y_j)_j)$ converge uniformly over words to the
selected law on every fixed finite list. One can
use weak law neighborhoods for these tests. Also,
for each fixed $j$ the squared-weight integrals
are uniformly bounded and
\begin{equation}\label{harmonic:small-tail}
     \lim_{k\to\infty}\sup\int v_j^2
                 \1_{\{0<|v_j|<1/k\}\cup\{|v_j|>k\}}\,d\rho_w=0 .
\end{equation}
Indeed first control the tail at a fixed large
index from \eqref{harmonic:rate-properties}, then use
the converging records for all sufficiently late
charts, and finally enlarge the index for the
finitely many earlier charts. The same reasoning
gives the uniform mass bound on the squares. No
claim about uniform total intensity near the zero
mark is needed.

% --- harmonic8 ---
\chapter[Excluding an absolute atom]{Compensated integrals and exclusion of an absolute atom}
\label{harmonic:end}

\section{The signed version of the Poisson argument}

The point weights \eqref{harmonic:point-rule} have a
linear constraint on each neutral chart. They need
not be nonnegative or integrable at the small marks.
The changes of intensity in \cref{frame:pois-obs}
must account for the compensators as well. We give
the details.

\begin{lemma}\label{harmonic:compensated}
Suppose the hypotheses for parameter charts and
labeled Poisson measures in \cref{frame:poisson}
hold with the following changes. There is a countable
list of signed real weights $v_{j,w}$. Their squared
integrals are bounded, and \eqref{harmonic:small-tail}
holds, for each $j$ uniformly over words and charts.
The variables observed at the words are
\[
                      Y_{j,w}=\int v_{j,w}\,(dN-d\nu).
\]
The neutral subspace condition
\eqref{eq:frame:neutral-subspace} holds for each
weight with its own spaces $\mathcal V_{j,m}$.
Then a common limiting one-word law of
$(X,(Y_j)_j)$ obtained by parameter extraction
admits in each dimension a chart law with the
original response constraints, this same one-word
law, and
\[
                        (Y_{j,w})_{w\in W_m}
                                \in\mathcal V_{j,m}
\]
for every $j$ almost surely. All the corresponding
conditions on subcharts hold simultaneously.
\end{lemma}

\begin{proof}
Follow the count construction of
\cref{frame:pois-obs} with the following codes.
At stage $k$ include, for each of the first $k$
weights, the integer
\[
                a_k=\left\lfloor
                   \frac{2^k|v|}{1+|v|}\right\rfloor
\]
and the sign when this integer is nonzero. Include
also the independent list of code coordinates
obtained there from contractions of the response
tests. No probabilistic independence of coordinates
is required. The carriers of all the weight symbols
at a fixed stage have uniformly bounded intensity
by the squared integral bound, since a nonzero
symbol requires $|v|\ge 1/(2^k-1)$. Thus all the
finite stage extractions of \cref{frame:pois-obs}
apply. Denote the resulting canonical family of
intensities on codes and group labels by $\Lambda_m$,
its common nonzero one-word code intensity by
$\rho$, and the coupled point measure by
$\mathcal N_m$. We use a different letter for
the code than for the original mark when necessary.
In particular each $v_j$ is now a function of this
code, extended by zero at zero.

We verify the recovery and the predictor assertions
needed here. For each fixed weight put
\[
       v^{(k)}=\operatorname{sgn}(v)
                      \min\left\{k,\frac{a_k}{2^k-a_k}\right\}
\]
when its symbol has been included and is nonzero,
and zero otherwise. These are step functions of
the finite codes. Their absolute values increase
to the recovered absolute value. The compactified
weight $v/(1+|v|)$ is recovered by the signed
dyadic fractions with uniform error at most
$2^{-k}$ for $k$ after the weight was included.
The squared integral of the error $v-v^{(k)}$
before extraction tends to zero uniformly. Use
\eqref{harmonic:small-tail} at the two ends and
uniform convergence on each intervening compact
interval away from zero, whose intensity is
bounded. The same bounds pass to the limit by
first testing $|v^{(l)}-v^{(k)}|^2$ for fixed
$l\ge k$ and then increasing $l$. Thus each
recovered weight is finite almost everywhere.
On any finite stage carrier the subspace conditions
pass by closedness on the finite-valued locus,
since the label tests are clopen and the maps to
the compactified weights are continuous there.
An exhaustion gives all the required subspace
conditions for $\Lambda_m$.

The compensated integrals on the canonical process
now retain the limiting one-word laws by the
Poisson isometry and the finite stage laws of the
counts and responses. The predictor identity
\eqref{eq:frame:pois-predict} holds with the new
codes. Indeed the response contraction estimates
\eqref{eq:frame:pois-test} still hold: the retained
code subspaces contain the very same quantized
singular vectors, and projection of any indicator
still lies between zero and one with no increase of
its integral. The limiting count tests on finite
carriers and their conditional projections therefore
pass exactly as in the proof of that identity. In
particular the full conditional response kernel at
a word is a common function of the count field
of its own code, with labels forgotten.

Fix $m$ and write $\Lambda=\Lambda_m$.
Let $E_{w,k}$ denote the carrier of the first $k$
stages at $w$, and let $D_k=\bigcup_w E_{w,k}$.
These sets have finite intensity. By
\cref{frame:neutralize}, choose a canonical edited
family of intensities with the same one-word $\rho$,
boundedly dominated in every dimension, whose
member $\Lambda'$ here satisfies
\begin{equation}\label{harmonic:bad-mass}
   \int_{D_k\cap\{\text{some label nonzero}\}}
                        |v_{j,w}|^2\,d\Lambda'<1/k
                 \qquad(w\in W_m,\ j\le k).
\end{equation}
Indeed first truncate the squares at a common
large constant, using the same integrable squares
under the one-word measure for the tails. There
are only finitely many tests at this step.
Then make the mass of the indicated bad set as
small as needed.

Apply \eqref{eq:frame:separation} to this edit and
$D_k$. As proved there, one can use a new Poisson
measure with intensity $\widetilde\Lambda$ equal to
$\Lambda'$ on $D_k$, absolutely continuous in law
with respect to the original process, and with
total variation errors at the individual count
fields below $1/k$. Keep the conditional law of
the full response chart given the point process.
By the predictor identity the same total variation
bounds hold jointly at each word with its response.
Write $\widetilde{\mathcal N}$ for the new process.
All the original response constraints persist.

For $j\le k$ use as the new variables
\[
       Y'_{j,w}=
         \int_{D_k\cap\{\text{all labels zero}\}}
                 v_{j,w}\,(d\widetilde{\mathcal N}-d\Lambda').
\]
The integration set is common to all words. Both
the finite sum and its compensator satisfy the
prescribed subspace conditions, including on every
restriction, by linearity and the pointwise property
of $\Lambda$, which holds also for $\Lambda'$.
All weights here are integrable on this finite
carrier by Cauchy--Schwarz.

For comparison use the one-word compensated integral
on $E_{w,k}$ with respect to the new counts and the
original one-word compensator there. This compensator
is exactly the integral for $\Lambda'$ on $E_{w,k}$,
since it is a carrier of the single code at $w$ and
$\Lambda'$ has the same one-word measure. As both
integration sets lie in $D_k$, the squared $L^2$
difference of this comparison integral from $Y'_{j,w}$
is bounded by
\[
                      1/k+\int_{E_{w,k}^c}|v_{j,w}|^2\,d\Lambda'
\]
by the Poisson isometry on the symmetric difference
and \eqref{harmonic:bad-mass}. The last term tends
to zero for each fixed $j$ by the common $\rho$,
since outside all the stages that weight vanishes.
The comparison integral and response have law
within $1/k$ in total variation of their original
one-word counterparts. The original one-word
integral truncated to this carrier tends to
$Y_{j,w}$ in $L^2$. These estimates apply at once
on every fixed finite list.

Put any later coordinates temporarily equal to zero.
Take a subsequential weak limit at fixed dimension.
Tightness follows from the one-word conclusions and
countability, and all the required subspaces are
closed. This proves the lemma.
\end{proof}

\section{The contradiction}

\begin{theorem}\label{harmonic:exclusion}
In the ordinary model of \cref{harmonic:atoms},
assume the lower induction and the extreme response
and translate hypotheses of \cref{lem:visible-atom}.
The original probe $f_0$ cannot have an absolute
spectral atom for any nonzero subgroup of $G$.
\end{theorem}

\begin{proof}
If there is such an atom choose $A$ maximal as
in \cref{harmonic:atoms}. By
\cref{harmonic:positive} there is a positive-rate
selection in \cref{harmonic:intensity}. Take the
charts there. The deterministic marked intensities
and their signed weights meet the hypotheses of
\cref{harmonic:compensated} by
\eqref{harmonic:point-rule} and
\eqref{harmonic:small-tail}. If using the finest alphabet
as in \cref{frame:geometry}, pull back each subspace
along the letter projection, imposing equality on each
fiber. The point weights at the lifted words already
have this equality, and the labels sum on the same
transversals. The restrictions with further allowed
offsets are among the conditions in the original subspaces.
Thus all the resulting chart laws descend to the required
word sets. In particular after
any parameter map with zero row tags the subspace
requirements concern the entire restricted vector.
The result gives charts in every dimension with
the selected common one-word law of $(X,(Y_j)_j)$
and with all the required subspace conditions.

Each $Y_j$ has all moments in this law. On further
stationary charts it is a lower coordinate, since
$\mathcal V_{j,m}$ imposes the zero-tag dictionary
of \eqref{harmonic:tag}. In detail take parameter
law limits by \cref{lem:parameter} retaining the
closed response and subspace constraints on all
restrictions. One-word tightness and the countable
list give joint limits and the same common one-word
law. Symmetrizing the singleton restrictions preserves
the constraints with arbitrary disjoint blocks.
Apply \cref{compact:stationary-width} to each
coordinate. Its bound is $|S|<|G|$, using the
preimage of $A\oplus0$ under the group map in
\cref{harmonic:support}. The transfer to complete
eligible tests is the one in \cref{cor:mixed-type}.
There are countably many coordinates with their own
fixed bounds, which are allowed in the lower
alignment, or one may treat each finite list
separately.

Aligning by \cref{lem:alignment} and using extremality
therefore makes $X$ independent of the entire
sequence $(Y_j)_j$ in the selected one-word law.
Indeed after alignment each finite list is constant
over the words, and conditioning on that list gives
attainable response laws with barycenter $\mu$.
This contradicts \eqref{harmonic:detector-limit}
and \eqref{harmonic:nonindependence}. Thus the
original atom is impossible.
\end{proof}

% --- core-end ---
\chapter{Completion of the induction}
\label{core:completion}

\section{The positive-grade step}

We now assemble the alternatives, specifying which
relative square occurs in each.  Recall the input at
the end of \cref{core:entrance}.  In the least failing
positive complexity $(s,w)$ we have $|G|=w\ge2$,
$E=\widehat G$, and $r=d-s\ge1$.  The response law
$\mu$ is extreme and $Y$ is its centered all-moment
coordinate.  The ordinary probe $f$ is nonzero.
On every finite window of the genuine shifts on
\[
                     J=\bigcup_{m,j}\binom{L_{m,j}}r
\]
it has the full simultaneous primary and pin
representation of \cref{lem:block-realization}.  All
fresh comparisons use $O$.  The unrestricted old
charts are on $V$.  We have lower alignment for all
smaller complexities with every required older or
added auxiliary alphabet.  The applications to
marked observations use \cref{lem:mixed-lower}.
In particular lowering with a product group of
order $w^2$ uses the comparison and width lemmas for
that group.  It invokes lower \emph{alignment} only
after passing to a single copy with width below $w$.

Here are the common inputs to the three exclusion
arguments.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each finite list of old words is evaluated by
changes of the same physical table and with the same
calibration on the separate permanent marks.  Every
one-word trajectory under the active comparisons and
shifts has its original law by
\cref{lem:mixed,lem:temporary}.  Its restrictions to
the indicated stable factors and their relative powers
are intrinsic by \cref{lem:bypass,lem:stable-powers}.
This applies to the individual words in a list even
when the joint list has to retain all of their marked
settings.  The ordinary probe has \eqref{comparison:primary}
on every full cut by the link formula
\eqref{eq:compact:width-link}.  The group map in
\eqref{eq:compact:joint-dictionary} is the identity.
Fewer than $r$ marked sites in a primary link leave
more than $s$ free slots.  Each term then splits
these slots into proper factors.  Thus the ordinary
generated low fields for those links and for the
primary comparison contain the probe trajectory,
by \cref{lem:bias-cutoff,lem:bypass}.  The same
reasoning holds with any fixed changes off the
fresh comparison sites.
\item The repeated generating charges of the
permanent pins realize every required displacement
with spare copies.  We use the list of all neutral
comparisons and all those of charge in the subgroup
specified in each argument.  Equivalent generating
lists with spare representatives are allowed by
\cref{lem:star}.  In particular the compensated
memberships and the cancellations for equal or
zero sums in \eqref{eq:compact:star-input} hold
by that lemma and the finite frequency expansions.
Additional private rows within an active block
have the actual derivative labels by
\cref{lem:block-realization}.  Enlarging the finite
primary test to contain both these rows and any
ordinary sites therefore uses the same presentation.
\item For the sampling requirements use the kernels
in \eqref{eq:link-mean}, which sample a whole old
chart each.  They give \eqref{eq:conditional-original}
and \eqref{diffuse:conditional-output}.  In particular
one can take the finite list of separate samples
even when several old words are being examined.
For a single nonnegative detector put
$c=\sum_\nu|c_\nu|>0$ and choose the index
$\nu$ with probabilities $|c_\nu|/c$, once for the
whole chart.  Conditional Jensen gives
\eqref{eq:compact:detector} with $c^2|Y|^2$.
When an additional posterior kernel is used for
a positive-power harmonic probe, use $c^4|Y|^4$
with that kernel composed before the choice of
the old response.  This gives the bound and
envelope in \cref{compact:bounds}, since the
artificial character multiplication does not
affect this response kernel.  All these statistics
have every finite moment.  The conditional mean
on a smaller retained trajectory is legitimate
by the tower property.  The old response, even
when sampled, has the stated extreme marginal
given the lower fields by \cref{lem:mixed-lower}.
Only $Y$ and the probes constructed from it are
required to carry the earlier equalities.
\end{enumerate}

\begin{theorem}\label{thm:positive-grade}
The least failing positive complexity cannot exist.
\end{theorem}

\begin{proof}
We first exclude absolute atoms of $f$ along every
nonzero subgroup of $G$, using
\cref{harmonic:exclusion}.  To make the dependencies
explicit, the ordinary form of \cref{lem:visible-atom}
uses the single-copy preparation and
\cref{compact:replica}.  In particular it gives
\cref{lem:posterior-diffuse} for the ordinary probe,
with the necessary extra contact prescriptions by
\cref{compact:marked}.  If $A$ were maximal with
an absolute atom, that ordinary estimate supplies
\cref{harmonic:diffuse}.  The covering in
\cref{harmonic:cover} then applies to the calibrated
cuts, and \cref{core:germs} supplies the harmonic
trajectories and compact outputs.  The extension of
\cref{lem:visible-atom,lem:posterior-diffuse} to the
finite cutoffs and their reserve cuts now uses
\cref{harmonic:support}, \eqref{eq:mixed-major}
and the $L^2$ approximation \eqref{harmonic:haar-norm}.
The new shift group $A\oplus(G/A)$ still has order
$w$.  Thus all the lower hypotheses used for that
extension are available at the present induction
step.  This verifies the inputs to the absolute
atom exclusion without assuming the conclusion
of the positive-grade step for a new group of the
same order.

Consequently for every $0\ne a\in G$ the mean
fourth power of the directional $U^2$ norm vanishes
in the limit.  This is \eqref{eq:compact:fourth-atom}
and Parseval for the finite group of shifts by
$\langle a\rangle$ on a finite window.  It also holds
on any color of blocks containing infinitely many
copies of each size, by permutation of the finite
tests.  It holds on the trajectory of each old word
by the restriction rule.

Fix now a prime-order $b\in E$, put $B=\langle b\rangle$
and use the enlarged square over $D_B^\circ$ of
\cref{compact:operators}, with one infinite mask color.
Let $F=f\otimes\bar f$.  For each $0\ne T\le G$ we
claim
\[
                         M_B J_T F=0 .
\]
Indeed otherwise \cref{compact:swap} would give either
an absolute atom on this color, already excluded, or
a nonzero pin test \eqref{eq:prep-pin} over a stable
lower field, excluded by the ordinary case of
\cref{lem:visible-atom}.  This argument concerns the
simultaneous free bias operator on the enlarged square.
It applies for every such $b$ and each required old
word, keeping the same mask color.

We check the additional reserve hypothesis for
\cref{compact:exclusion}.  On the square for each
prime-order $c\in E$ the preceding vanishing with
$T=G$ gives zero projection of the invariant kernel
to the generated comparison field by
\eqref{eq:compact:bypass}, since it is unmarked on
the mask blocks and has all moments.  The right
side of \eqref{eq:compact:posterior} is zero by
absence of absolute atoms in each indicated cyclic
direction.  The conditioning there is coarser
than the corresponding cyclic invariant field.
Thus \cref{compact:posterior} gives
\eqref{eq:compact:foreign}.  We have the necessary
compensated comparisons on the permanent pins
themselves.  The same argument works in each
one-word restriction, and fixed changes away
from the mask color are allowed by
\cref{compact:operators}.  This verifies the
ordinary reserve condition for the list of probes.
All the other support and sampling hypotheses were
verified above.

It follows by \cref{compact:exclusion} that
$M_B F=0$ on the enlarged square.  Its free bias
image has the same norm on the square over the
free $D_B$ for this unmarked probe, by the
zero-background restriction in \cref{compact:operators}.
Thus \eqref{diffuse:nocompact} holds for each
prime-order charge, also at the indicated old words.
This last assertion has no diagonal invariant
projection in it.  Choose a real or imaginary
component of $f$ of positive second moment.  Its
directional fourth averages still vanish by the
triangle inequality for the finite $U^2$ norm
and conjugation.  The hypotheses of
\cref{diffuse:conclusion} are now satisfied, which
is the final contradiction.
\end{proof}

\section{Return to words}

\begin{proof}[Proof of \cref{prop:pair}]
Take the strict-enlargement hypotheses.  Failure of
the proposition gives a failure of the constancy
assertion by \cref{prop:entrance}.  This is impossible
at zero type by \cref{lem:zero-type}, and at positive
grade by \cref{thm:positive-grade}.  At $d=1$ there is
only the zero type.  This proves the proposition for
every prefix and template dimension.
\end{proof}

\begin{proof}[Proof of \cref{thm:rooted}]
Induct on height, using at each height induction on
\eqref{eq:outer-order} simultaneously for all the
auxiliary alphabets.  With just one class,
\cref{lem:one-class} proves $T(R)$, including the
initial case of the inner induction.  Otherwise
\cref{prop:pair} holds by the strict-enlargement
hypothesis.  By \cref{arity:upgrade} and
\cref{prop:outer-reduction} this proves $T(R)$.
The assertion for uniform density follows by
\cref{lem:dense-entry}.  The coding at the start
of \cref{core:hierarchy} yields the stated polynomial
density Hales--Jewett conclusion for ordered powers.
\end{proof}

\backmatter
\bookmarksetup{startatroot}
% --- notation ---
\chapter*{Notation and conventions}
\markboth{Notation and conventions}{}
\addcontentsline{toc}{chapter}{Notation and conventions}
\label{index:conventions}

This index points to definitions and to the results specifying
their use. Symbols are local to the arguments in which they
occur. For example \(w\) is often a word when the width has
already been fixed, and \(J\) can denote either a set of rows
or a conditioning field. A field of events means a
\(\sigma\)-field, with equality understood modulo null sets.

\guidesection{Working conventions}

\paragraph{Finite sets and functions.}
We write \([n]=\{1,\ldots,n\}\), \(\binom Sd\) for the set of
\(d\)-element subsets of \(S\), and \(A^S\) for maps \(S\to A\).
Inclusions allow equality unless specified to be strict.
\(\E_{x\in S}\) is an average with uniform probability, and
unqualified sums are counting sums. Probability normalization
is used for function norms and inner products on finite
groups unless specified otherwise. Operator traces use the
sum over an orthonormal basis. In particular the trace of
the identity on a space of dimension \(D\) is \(D\).
The setting of several coordinates is always simultaneous
when written as a single assignment.

\paragraph{Probability and limits.}
Spaces carrying conditional laws can be taken standard Borel.
Product records on countable sets use the product
\(\sigma\)-field. We use regular conditional distributions,
including joint distributions of countable lists. Identities
in such distributions hold almost surely. When only
countably many tests and settings are needed we use the
intersection of their sets of full measure. Laws on metric
spaces have the weak topology unless indicated otherwise.
An all-moment vector belongs to \(L^p\) for every finite
\(p\ge1\). Tests of weak convergence involving an unbounded
continuous function are used with uniform integrability.
For general probability and functional analysis background
see~\cite{Kallenberg,Conway}.

A relative power \(\Omega^a_{\mathcal D}\) has the law obtained
by drawing the common data \(\mathcal D\) once and then
sampling \(a\) times independently from the conditional
law. For example on the relative square,
\[
    \int h_1\otimes h_2
       =\int (P_{\mathcal D}h_1)(P_{\mathcal D}h_2),
       \qquad P_{\mathcal D}h=\E(h\mid\mathcal D).
\]
We use the tensor notation for the function of the ordered
pair, including its displayed conjugations. In particular
\(h\otimes\bar h\) is the corresponding positive rank-at-most-one
kernel on each conditional space. When a probability kernel
\(K\) is applied to a function \(h\), \(Kh\) is the integral
of \(h\) with respect to the output law at the specified input.

\paragraph{Fourier analysis.}
\(\T=\R/\Z\) and \(e(x)=\exp(2\pi\mathrm i x)\).
For a finite abelian group \(G\), \(E=\widehat G\) denotes
its group of characters. In additive notation a character is
a map \(x:G\to\T\), and its value in multiplicative notation
is \(e(x(g))\). Thus \(x(g)=0\) in the former notation
becomes \(x(g)=1\) in the latter. The convention in a
calculation is specified locally. For \(A\le G\),
\(A^\perp\) is its annihilator in \(E\). Actions on a
countable set \(J\) of rows by \(G^{(J)}\) use the
finite-support direct sum. Its dual is the product \(E^J\).
Pairings of a finite frequency with a vector of arguments sum
the coordinate evaluations in additive notation.

Complex Hilbert space inner products are linear in the first
argument. Thus the Fourier coefficient at \(\xi\) in additive
notation is \(\E_t f(t)e(-\xi(t))\). For a finite field \(K\)
of characteristic \(p\) we use the character
\(\psi_K(x)=e({\rm Tr}_{K/\F_p}(x)/p)\), with any integer
representative of the trace. For the finite-field matrix
calculations \(x^*\) is transpose with the indicated
involution, possibly trivial. In Hermitian type \(x^*y\)
is conjugate-linear in the first argument. Alternating forms
have zero diagonal also in characteristic two.

\guidesection{Words, laws and comparisons}

\paragraph{Words and maps.}
\(\mathcal V_n\) is the space of ordered arrays and
\(\Psi\) the embedding of \eqref{eq:main-map}.
\(L_i,P_j,W_n\) denote the level alphabets, ancestor
maps and cells model in \cref{core:hierarchy}. The
auxiliary alphabet \(A_j\) occurs at all levels up to \(j\).
An allowed map can translate it on each individual cell.
A plain map has no such offsets. A map is ordered when its
blocks are successive. The exterior comprises all cells
meeting the complement of the active union. For the
parameter Ramsey result and the use of the finest alphabet
see \cref{frame:ramsey,lem:parameter}. For background on
the ordinary selection of homogeneous sets see~\cite{Ramsey}.

\paragraph{Response, classes and prefixes.}
\(R_\alpha\) is the class of a leaf and \(y(w)\) the list of
classes of the singleton entries of a word. The earlier
equalities, their order \eqref{eq:outer-order}, the assertion
\(T(R)\), and the passage from density to attainable laws are
in \cref{core:hierarchy}. \(X_w\) denotes the response at
\(w\) and \(\mu\) an attainable one-word law. For the prefix
space \(B_q\), constraints \(\mathcal C^{(q)}\), and
attainable laws \(K_q^0\) see \cref{lem:prefix}. Activation
and separation are defined at \cref{prop:pair}.
Stationary chart laws are consistent for all the indicated
ordered maps including every common exterior. Exchangeable
laws are invariant under relabeling. For the marker systems
used to pass from two to several words see
\cref{arity:chapter,arity:projections,arity:diagonal-ch}.
For matched coefficients and the resulting characters
see \cref{arity:tags,arity:perfect,arity:group}.

\paragraph{Primary comparisons.}
The background leaf is \(\beta\), the top letters are
\(a\notin R_\beta\) and \(b=P_d(\beta)\), and the bit
coding is \(a=0,b=1\). Grade \(s\) and width \(w\) belong
to the second induction in \cref{core:entrance}.
\(Y\) is the scalar response coordinate under test.
See \cref{comparison:inverse,comparison:exchangeable,frame:phase-model}
for proper products, bias and symmetric formulas.
The dictionary of coefficients \(\beta_D\), labels \(k_I\)
and full derivatives \(x_R\) is given in
\eqref{eq:compact:width-form} and
\eqref{eq:compact:whole-derivative}. Here \(I\) has size
\(s\) and \(R\) has size \(r=d-s\). A width bound is on
group order. Bounds on numbers of terms and denominators
are held fixed separately.

\paragraph{Raw data and operators.}
Forcing \(u\) at specified raw entries gives the value
\(h[u]\). \(\Pi_u\) is multiplication by the indicator
of the setting and \(T_{u,v}\) the comparison before
placing on fresh sites. For the limiting \(C_{u,v}\)
see \cref{comparison:compression}. A vector marked on
a finite list is invariant under the site permutations
fixing this list, respecting the colors and block structure
in use. For the use of positive matrices to represent
the simultaneous comparisons see
\cref{frame:canonical-ch,comparison:local-matrices}.
Related representation principles in the settings of
exchangeable graphs and positive matrices are discussed
in~\cite{DJ,CFS}. The representation used here is proved
for the indicated arrays and settings.

\paragraph{Low spaces and fields.}
For the bias operator \(M\), its nonzero spectral part
\(L\) and the generated field see \cref{lem:bias-cutoff,lem:bypass}.
A low comparison refers to the bounded proper descriptions
detected by this operator, with the bound allowed to grow
when taking the full positive spectral part. For pullbacks
and integrations in relative powers see
\cref{lem:stable-powers}. \(D_K\) uses pin displacements
of charge in \(K\) and \(D_b\) means \(D_{\langle b\rangle}\).
\(B(a,b)\) is the field of an ordinary change, \(C_x^K\)
the field of the compensated changes in
\cref{comparison:charges}. The increasing zero convention
is denoted by a superscript \(\circ\) when needed. Its
relation to free comparisons is in \cref{lem:zero-extension}.

\guidesection{Shift systems and the final alternatives}

\paragraph{The physical setting.}
\(O\) is the infinite set of sites used for fresh comparisons.
\(V\) is the set used for unrestricted words, also written
\(\mathcal V\) in the affine calculation. \(O^+\) includes
the additional blocks \(L_{n,j}\). \(J\), also written \(I\)
or \(\mathscr I\), consists of their internal \(r\)-sets,
sometimes restricted to a specified color of blocks.
The permanent rows \(N\) with charges \(\sigma_j\) are
kept separate. See \cref{core:model,affine:frame-chapter,core:link}
for these sets, the ordinary probe \(f\) and the
measure-preserving action \(U\). For the sampling kernels
and a list of old words see \eqref{eq:link-mean} and
\eqref{eq:conditional-original}. A frequency cut is a
projection onto a specified character of the shifts along
a finite list. A mask is a set of rows, also denoted by
its characteristic vector, on which a common shift or
comparison can be applied.

\paragraph{Lowering and kernels.}
Lower witnesses and the preservation of \(\mu\) upon
conditioning are treated in \cref{lem:mixed-lower}.
\(I_T\) is the field invariant under shifts by \(T\)
and \(J_T\) the projection invariant under the diagonal
action on a relative power. See \cref{compact:operators}
for \(\Gamma=\Omega^2_{D_B^\circ}\), the comparison
projection on the square and the corresponding compact
operators. The order reduction for products is in
\cref{lem:strict-product,compact:strict-gated}. For the
two-copy descent, lower scores and diffuse projected
measures see
\cref{compact:replica,lem:visible-atom,lem:posterior-diffuse}.
The address formula with offsets \(b_j\) and coefficients
\(c_{\alpha j}\) is in \cref{compact:frame}. The two
possibilities for the factorial moments and the point
labels are in \cref{compact:energy,compact:tag}.

\paragraph{Incidences and marked points.}
The field classes, frames and evaluation rules are in
\cref{frame:classes}. The nullity parameter \(\eta\),
products \(g_j\) and limiting masses are in
\cref{frame:nullity}. For the matrix models see
\cref{frame:angular}. Marks \(z_w\) at words and labels
\(\chi_S\) on sets, with their different rules under
restriction, are defined in \cref{frame:neutral}.
The neutral subspace condition for Poisson integrals is
\eqref{eq:frame:neutral-subspace}.

\paragraph{The diffuse calculation.}
\(F(t)\) is a trajectory and \(S_L\) the pattern average
\eqref{diffuse:SL}. For balance see \cref{diffuse:balance}.
For the associated tests on two masks see
\cref{diffuse:two-mask,diffuse:conditioning}.
The roles in a product and their bases are in
\cref{diffuse:split}. \(W_{a,b}\) is a Weyl operator and
\(\alpha(g)\) the maximum overlap with a pure ray
(\cref{diffuse:weyl}). The graph averages \(a_t\),
their punctures and the extracted tests \(W\) are in
\cref{diffuse:graph,diffuse:extraction}. For the
adjoint field \(K\), common Weyl spaces and the finite
quotient called the logical space see \cref{diffuse:geometry}.
For the tests at zero, state variables \(r,J\)
and the field \(X_c\) see
\cref{diffuse:point,diffuse:reference-laws,diffuse:determination}.
Here \(r\) is an intersection dimension. The product
readings used on the original chart are specified in
\cref{diffuse:detected}.

\paragraph{Harmonic and affine calculations.}
The ordinary probe is now \(f_0\). With \(A\) maximal
admitting an absolute atom of \(\nu_A\), write
\(C=A^\perp\), \(Q=\widehat A\), \(S=G/A\),
\(F=A\oplus S\). See \cref{harmonic:atoms} for
\(g,g_i\) and \cref{core:germs,harmonic:lift,harmonic:joint}
for the character \(\eta\), the variables \(h_i,H_P\)
and their supports. In \cref{affine:orientation} a
subscript \(0\) denotes the original choice of axes,
before choosing an orientation. The slope readings,
incidence formula and classification are in
\cref{affine:slopes,affine:incidence-chapter,affine:classification}.
For partial time groups \(T\) and the quotient \(B=S/T\)
see \cref{hidden:setup}. The order in which invariant,
time and compact estimates are used is specified in
\cref{harmonic:alternatives}. The point measure
\eqref{harmonic:jump}, its intensity and the compensated
integrals are treated in
\cref{harmonic:point-process,harmonic:intensity,harmonic:end}.

\bookmarksetup{startatroot}
% --- refs ---
\renewcommand{\bibname}{References}

\end{document}